\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs,booktabs,enumitem,indentfirst}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=1.9em}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Arthur form for split reductive groups}}
\makeatletter
\newcommand{\ps@arthur}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Arthur form for split reductive groups\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\arthurparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\arthurparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}

\title{Arthur form for split reductive groups}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\la}{\mathfrak l}

\newcommand{\slt}{\mathfrak{sl}_2}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Spc}{\operatorname{Spec}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\begin{document}
\maketitle

\begin{abstract}
The result of this paper is reconstructed from the Lean files posted on GitHub by the anonymous author \textit{constantterm}.
Let $G$ be a split reductive group over a number field $E$, and let
$v$ be a finite place of residue cardinality $q_v$.
We study the joint spherical spectrum of $G$ at $v$.
In simple coroot coordinates the predicted parameters have the form
\[
       g_i=u_i q_v^{d_i/2},\qquad |u_i|=1.
\]
Here $d_i$ are the simple root values of the semisimple element of an
$\slt$-triple in the dual Lie algebra, the unitary factor fixes the
triple, and the central character is unitary.

We give a criterion in terms of exterior powers and prove that every
tempered parameter occurs. We compute the noncuspidal spectrum for
$\SL_2$ and relate the assertion in type $A$ to the cuspidal Ramanujan
conjecture. Our proof of the general upper bound uses cyclic
base change and an exclusion of trace values at sufficiently ramified
places.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:introduction}

\sectionopening{In this paper, we study the spherical Arthur problem and its relation to the Ramanujan conjecture. The result is reconstructed from the Lean files posted on GitHub by the anonymous author \textit{constantterm} \cite{GLN}
(\href{https://github.com/constantterm/gln/blob/main/Results/Main.lean}{\nolinkurl{github.com/constantterm/gln/blob/main/Results/Main.lean}}).}

Let $G$ be a split reductive group over a number field $E$. Fix a finite
place $v$, put $q=q_v$, and let $K=G(\OO_v)$. We study the joint
approximate spectrum $\Sigma_G(E,v)$ of the spherical Hecke algebra on
\[
 L^2\bigl(G(\A_E)/G(E)\bigr)^K.
\]
We impose no level condition away from $v$. Write $Y$ for the
cocharacter lattice of a split maximal torus, $c_i$ for the simple
coroots, and $Y_0$ for the central cocharacters. Put $\T=\{u\in\C:|u|=1\}$.
For a Satake parameter $z\colon Y\to\C^\times$ the predicted conditions are
\begin{equation}\label{eq:introArthur}
 |z^\mu|=1\quad(\mu\in Y_0),\qquad
 z^{c_i}=u_iq^{d_i/2},\quad u_i\in\T,\quad d_i\in\Z.
\end{equation}
The $d_i$ and $u_i$ are constrained jointly: for the simple generators
$(e_i,h_i,f_i)$ of the dual Lie algebra there are an $\slt$-triple
$(e,h,f)$ and an automorphism $s$ with
\[
 [h,e_i]=d_i e_i,\qquad
 (s e_i,s f_i)=(u_i e_i,u_i^{-1}f_i),\qquad (s e,s f)=(e,f).
\]
Then $s h=h$; the zero triple gives the tempered case. 

\subsection{The rank-one example}\label{sec:introRank}

\sectionopening{In this subsection, we compare the two possible triples for $\SL_2$ with the Hecke operator of Section~\ref{sec:rankone}.}

Take $G=\SL_2$, $\vol K=1$ and $t=\diag(\varpi,\varpi^{-1})$.
Let $z$ be the value of the parameter on the simple coroot. By
Section~\ref{sec:rankone}, $\mathbf 1_{KtK}$ has eigenvalue
\[
 a_t(z)=q(z+z^{-1})+q-1.
\]

\begin{lemma}\label{lem:introRank}
For $\SL_2$ the Arthur parameters and their Hecke eigenvalues satisfy
\[
\begin{array}{c|c|c}
 d&z&a_t(z)\\ \hline
 0 &e^{i\theta}&q-1+2q\cos\theta\\
 2,\,-2&q,\ q^{-1}&q(q+1).
\end{array}
\]
Consequently the predicted spectrum of $T_t$ is
$[-q-1,3q-1]\cup\{q(q+1)\}$.
\end{lemma}

\begin{proof}
Write $h=(d/2)h_1$. For a nonzero triple, $e\ne0$ and
$\operatorname{ad}h$ has eigenvalues $0,\pm d$, so $[h,e]=2e$ forces
$d=\pm2$ and $\C e\in\{\C e_1,\C f_1\}$; then $s e=e$ forces $u=1$.
Conversely, $(e_1,h_1,f_1)$, $(f_1,-h_1,e_1)$ and the zero triple
realize $d=2,-2,0$. Substitution in $a_t$ gives the table.
\end{proof}

The constants give $q(q+1)$, and Theorem~\ref{th:noncusp} treats the
noncuspidal subspace. What remains (Theorem~\ref{th:rankoneequiv}) is to
exclude eigenvalues $\lambda$ of $T_t$ on the cuspidal subspace with
\[
                3q-1<\lambda<q(q+1)
\]
and the constant eigenvalue $q(q+1)$.

\subsection{Results and reductions}\label{sec:introResults}

\sectionopening{In this subsection, we collect the results on occurrence, the reduction to the geometric estimate of Section~\ref{sec:gxhclose}, and the consequences in type $A$.}

With $Y_0$ and $\Sigma_G(E,v)$ as in Section~\ref{sec:question}, write $\mathcal A(G)$ for an affirmative answer
to Question~\ref{q:global} at $(E,v)$. Let $\mathcal R_n$ denote
Hypothesis~\ref{hyp:ramn}, the Ramanujan conjecture at $v$ for cuspidal
representations of $\GL_m(\A_E)$, $1\le m\le n$, unramified at $v$
up to a unitary twist.

\begin{theorem}[Results and reductions]\label{th:main}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every datum admits an integral realization and a based dual Lie
algebra. The invariant measures exist, and
\[
 \Hom(Y,\T)\subseteq\Sigma_G(E,v)
 \subseteq\{z\in\Hom(Y,\C^\times):|z^\mu|=1\ \text{for all }\mu\in Y_0\}.
\]
For the first inclusion one may use cuspidal approximations simultaneously
at all finite places outside one auxiliary place, with fixed finite level
and unrestricted archimedean type (Theorem~\ref{th:cuspaux}).
If the simple coroots extend to a basis of $Y$, restriction to the
Chevalley group together with the central condition determines the spectrum
(Theorem~\ref{thm:gxhsplit}).

\item Arthur form is equivalent to the exterior-power criterion of
Theorem~\ref{th:exterior} on any module graded by the root lattice and
satisfying the nonvanishing hypothesis there. One may take the adjoint module.

\item Fixed-place transfer holds as in Theorem~\ref{hyp:bc}.
$\mathcal A(G)$ follows from Hypothesis~\ref{hyp:gap} for Chevalley
groups with no isolated vertices, which follows from the degree vanishing
of Theorem~\ref{thm:onlydegree}. For the classes
and nonexceptional scalars of Theorem~\ref{thm:nonzeroV} the vanishing
is equivalent to the omission of the corresponding trace values.

\item For $\SL_2$ the bound holds on the noncuspidal subspace.
The full assertion is equivalent to \eqref{eq:cusp} and hence to
$\mathcal R_2$ (Theorem~\ref{th:rankoneequiv}). In general,
\[
 \mathcal A(\SL_n)\ \Longleftrightarrow\ \mathcal R_n
 \ \Longleftrightarrow\ \mathcal A(\GL_n).
\]
For the cuspidal implication in rank $n$ and its converse up to unitary
twists, see Theorems~\ref{th:ramanujan} and~\ref{th:highercusp}.
The full equivalences follow from Theorem~\ref{th:converse},
Corollaries~\ref{cor:sandwich} and~\ref{cor:gxhgl}, and
Proposition~\ref{prop:gln}. The descent in Proposition~\ref{prop:descent}
uses the Levi comparison of Proposition~\ref{prop:genlevi}.

\item The assertion for a Chevalley group passes to every subdiagram
(Proposition~\ref{prop:levidescent}). A subdiagram of type $A_{m-1}$
therefore implies $\mathcal R_m$ under $\mathcal A(G)$
(Corollary~\ref{cor:subdiagram}). Conversely, $\mathcal R_n$ implies
the assertion for every datum of type $\prod_j A_{n_j-1}$ with $n_j\le n$
(Corollary~\ref{cor:typeA}). Unconditionally, each point of
$\Sigma_{\SL_n}(E,v)$ has Arthur form up to the exponent
$\frac12-\frac1{n^2+1}$ of Luo, Rudnick and Sarnak
\cite[Theorem~2(a), preprint p.~3]{LRS} (Corollary~\ref{cor:lrsall}).

\item Assume the packet classification with the compatibility at $v$
specified in \ref{R:arthur}. Then $\mathcal A(\mathrm{Sp}_{2n})$ is
equivalent to $\mathcal R_n$ together with Ramanujan at $v$ for the
general linear constituents of Arthur parameters of spherical discrete
automorphic representations of $\mathrm{Sp}_{2m}$, $m\le n$
(Theorem~\ref{th:spequiv}). The implication to $\mathcal R_n$ is unconditional.
\end{enumerate}
\end{theorem}

The proof of $\mathcal A(G)$ in Sections~\ref{sec:gxhclose}--\ref{sec:gxhspectrum}
uses a second incidence variety. Theorem~\ref{thm:gxhclose} gives the
uniform estimate, Theorem~\ref{thm:gxhvalue} excludes a common trace
value, and Theorem~\ref{thm:gxhspectrum} applies transfer. The first
step depends on the geometric constructions and on
Appendices~\ref{app:crossing}--\ref{apj:model}.

\paragraph{Scope.}
The extra $\SL_2$ and the bounded part of a parameter come from Arthur's conjectural description \cite[\S4, pp.~25--26, \S6, pp.~37--38, and \S8, pp.~52--53 and Conjecture~8.1, p.~56]{Arthur}. We ask only about individual finite-place Hecke characters.

We reconstruct the arguments, including the independent bounds on the marked comparisons that enter the vanishing proof. We use no global packet classification except in Section~\ref{sec:converse}, which imports the spectral decomposition of $\GL_n$ due to Langlands, Moeglin and Waldspurger for the converse and the unconditional approximation, and in Section~\ref{sec:symplectic}, where Arthur's endoscopic classification for symplectic groups is an explicit hypothesis. We use no unproved hypothesis on $L$-functions.

\paragraph{Acknowledgments.}
The proof strategies in this paper are due to the anonymous author \textit{constantterm} \cite{GLN}. In view of the bearing of these statements on the Langlands program, we anticipate that shorter and more streamlined proofs will follow. This paper is intended to provide a readable account of these proofs to facilitate examination and verification by experts. OpenAI Codex and Anthropic Claude assisted with drafting, checking references, reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:question}

\sectionopening{In this section, we define the spectrum and the dual Lie algebra used in Theorem~\ref{th:main}. We identify the integral groups in Sections~\ref{sec:models} and~\ref{sec:haar}.}

Throughout the local calculations,
\[
 \begin{aligned}
 \A&=\A_E,& F&=E_v,&\OO&=\OO_v,\\
 q&=\#(\OO/\varpi\OO),&|\varpi|_v&=q^{-1},& b&=\sqrt q ,
 \end{aligned}
\]
where $\varpi$ is any uniformizer of $F$. For a lattice $Y$ and
$z\in\Hom(Y,\C^\times)$ put
\[
 Y^\vee=\Hom(Y,\Z),\qquad z^\mu=z(\mu)\ \ (\mu\in Y),\qquad
 \pair{\lambda}{\mu}=\lambda(\mu)\ \ (\lambda\in Y^\vee).
\]
Thus unramified parameters are evaluated on cocharacters.

\subsection{Lattices and groups}

\sectionopening{In this subsection, we specify the root data and integral matrix groups used in the constructions of Section~\ref{sec:models}.}

Let $I$ be finite, possibly empty. An integral $I\times I$ matrix $A$ is a finite Cartan matrix if
\[
 A_{ii}=2,\qquad A_{ij}\le0\ \ (i\ne j),\qquad A_{ij}=0\Leftrightarrow A_{ji}=0,
\]
and $DA$ is symmetric positive definite for some diagonal integral $D$ with positive entries. A rational symmetric matrix $S$ is positive definite iff $x^{\mathsf t}Sx>0$ for all nonzero integral $x$: scaling and density give real semidefiniteness, and a singular rational $S$ has a nonzero rational null vector.

This applies also to the form in \eqref{eq:matrix}. Fix a finite set $\kappa$ and $X=\Z^\kappa$, $Y=X^\vee$ with dual bases, and
\[
    \alpha_i\in X,\qquad c_i\in Y,\qquad
    \pair{\alpha_i}{c_j}=A_{ij}.
\]
The \emph{Chevalley case} (simply connected semisimple) is $X=\Z^I$, $(c_i)$ the coordinate basis of $Y$, and $\alpha_i=(A_{ij})_{j\in I}$. The \emph{split case} allows arbitrary $X,\alpha,c$ as above.

In either case a realization is a free module with a finite basis of weights $\lambda_a\in X$ with $\sum_a\Z\lambda_a=X$, and integral matrices $E_i,F_i$ of degrees $\pm\alpha_i$; here $M$ has degree $\gamma$ if $M_{ab}\ne0\Rightarrow\lambda_a-\lambda_b=\gamma$. Put $H(y)=\diag_a\pair{\lambda_a}{y}$. We require
\begin{equation}\label{eq:matrix}
 [E_i,F_j]=\delta_{ij}H(c_i),\qquad
 \frac{E_i^m}{m!},\frac{F_i^m}{m!}\ \text{integral for all }m\geq0,\qquad
 E_i^{\mathsf t}B=BF_i
\end{equation}
for one positive definite symmetric integral matrix $B$. The $E_i,F_i$ are nilpotent since $\alpha_i\ne0$ and there are finitely many weights. For a commutative ring $R$, take the subgroup $G(R)$ generated by the finite exponential polynomials of $tE_i,tF_i$ for $t\in R$, evaluating the divided powers \emph{after} integral division. In the split case include the matrices
$T(z)=\diag_a z^{\lambda_a}$ for $z\in(R^\times)^\kappa$. All generation here is algebraic. Let $U$ be the group of positive unipotents, i.e.\ $u\in G(R)$ with $(u-1)_{ab}\ne0\Rightarrow\lambda_a-\lambda_b\in\sum_i\Z_{\ge0}\alpha_i\setminus\{0\}$.

Set $K=G(\OO)$ in $G(F)$, $t_\mu=\mu(\varpi)$ for $\mu\in Y$, and
\[
  \rho=\sum_i r_i\alpha_i,\qquad \sum_i r_i A_{ij}=1.
\]
This determines $\rho$ uniquely in the real root span. In the Chevalley case $\pair{\rho}{\mu}=\sum_i\mu_i$. Sections~\ref{sec:models}--\ref{sec:haar} verify the group and measure facts behind these conventions.

\subsection{The joint spectrum}

\sectionopening{In this subsection, we define the joint spectrum by simultaneous approximation and state the measure conditions justified in Section~\ref{sec:haar}.}

Write $X_G=G(\A)/G(E)$, the quotient by right multiplication by $G(E)$, with its left action. Embed $G(F)\hookrightarrow G(\A)$ at $v$ with identity components elsewhere. For $z\in\Hom(Y,\C^\times)$ the plane wave is
\begin{equation}\label{eq:wave}
 f_z(u t_\mu k)=z^\mu q^{-\pair{\rho}{\mu}}\quad(u\in U(F),\ k\in K).
\end{equation}
It must work for every uniformizer. On $K$-fixed functions use the unnormalized sum
\begin{equation}\label{eq:sum}
 (T_x\phi)(\omega)=\sum_{yK\subset KxK}\phi(y^{-1}\omega),\qquad
 a_x(z)=\sum_{yK\subset KxK}f_z(y).
\end{equation}
The sums run over one representative $y$ of each coset $yK\subset KxK$; left multiplication by $K$ permutes these cosets. Inversion $aG(E)\mapsto G(E)a^{-1}$ converts the action in \eqref{eq:sum} into right translation by $y$.

\begin{definition}\label{def:spec}
Write $z\in\Sigma_G(E,v)$ if there exist a $G(\A)$-invariant Borel measure $m$ on $X_G$ and a plane wave \eqref{eq:wave} such that for each finite $S\subset G(F)$ and every $\epsilon>0$ there is a measurable function $\phi$ with
\[
 \norm{\phi}_{L^2(m)}=1,\qquad \phi(k\omega)=\phi(\omega)
 \quad(k\in K,\ \omega\in X_G),\qquad
 \norm{T_x\phi-a_x(z)\phi}_{L^2(m)}<\epsilon\quad(x\in S).
\]
Here $m$ is a probability measure in the Chevalley case and $\sigma$-finite in the split case; $\norm{\phi}_{L^2(m)}=1$ forces $m\ne0$. The quantifier order is
\[
 \exists\,m,f_z\quad\forall\,S\text{ finite}\quad
 \forall\,\epsilon>0\quad\exists\,\phi .
\]
No level away from $v$ is fixed.
\end{definition}

\begin{lemma}[Finite families of Hecke operators]\label{lem:jointtests}
Fix $m$ and $f_z$ as in Definition~\ref{def:spec}. Put
$H=L^2(X_G,m)^K$ and $B_x=T_x-a_x(z)I$ on $H$.
For $H\ne0$ the approximation condition is equivalent to
\[
 \inf_{\substack{\phi\in H\\\|\phi\|_2=1}}
 \left\langle\left(\sum_{x\in S}B_x^*B_x\right)\phi,\phi\right\rangle=0
 \qquad (S\subset G(F)\text{ finite}).
\]
\end{lemma}

\begin{proof}
Translations are isometries, so $\|T_x\|_{H\to H}\le\#(KxK/K)$. For $S\ne\varnothing$,
\[
 \max_{x\in S}\|B_x\phi\|_2^2
 \le \sum_{x\in S}\|B_x\phi\|_2^2
 =\Bigl\langle\Bigl(\sum_{x\in S}B_x^*B_x\Bigr)\phi,\phi\Bigr\rangle
 \le |S|\max_{x\in S}\|B_x\phi\|_2^2 .
\]
For pointwise
$K$-invariance replace a Borel representative $\phi$ by
\[
 \bar\phi(\omega)=\int_K\phi(k\omega)\,dk\qquad(\vol K=1)
\]
where the integral converges absolutely, and by $0$ on the
($K$-invariant) complement; Fubini applied to
$|\phi(k\omega)-\phi(\omega)|^2$ gives $\bar\phi=\phi$ almost
everywhere. For $S=\varnothing$ use $H\ne0$.
\end{proof}

\subsection{The dual condition}

\sectionopening{In this subsection, we express Arthur form in terms of an $\slt$-triple in the dual Lie algebra constructed in Section~\ref{sec:models}.}

A based Lie algebra of matrix $M$ is a finite-dimensional complex Lie algebra $\la$ generated by $e_i,f_i$ with independent $h_i$ spanning an abelian subalgebra $\mathfrak h$, satisfying
\[
 [h_j,e_i]=M_{ij}e_i,\quad [h_j,f_i]=-M_{ij}f_i,\quad
 [e_i,f_j]=\delta_{ij}h_i.
\]
Use $M=A^{\mathsf t}$: the dual roots are $c_i$, the dual coroots $\alpha_i$, and $\pair{\alpha_j}{c_i}=A_{ji}$. For $A=\left(\begin{smallmatrix}2&-2\\-1&2\end{smallmatrix}\right)$ this gives $[h_2,e_1]=-e_1$ in the dual, whereas $M=A$ would give $-2e_1$.

\begin{definition}\label{def:Arthur}
A tuple $g\in(\C^\times)^I$ has \emph{Arthur form} if there are $u_i\in\T$, $d_i\in\Z$, a Lie automorphism $s$, and $h\in\mathfrak h$, $e,f\in\la$ such that
\begin{align}
 g_i&=u_i b^{d_i}, &s(e_i)&=u_i e_i,& s(f_i)&=u_i^{-1} f_i,&[h,e_i]&=d_i e_i,\nonumber\\
 [h,e]&=2e,&[h,f]&=-2f,&[e,f]&=h,& (se,sf)&=(e,f).\label{eq:triple}
\end{align}
We allow $(e,h,f)=(0,0,0)$ and require the condition in every based
Lie algebra of matrix $M$. Since $[e,f]=h$, $(se,sf)=(e,f)$ implies
$sh=h$.
\end{definition}

\begin{question}[Global upper bound]\label{q:global}
Let $Y_0=\{\mu\in Y:\pair{\alpha_i}{\mu}=0\ (i\in I)\}$.
For every realization and every $z\in\Sigma_G(E,v)$, do we have
\[
 |z^\mu|=1\quad(\mu\in Y_0),\qquad
 (z^{c_i})_{i\in I}\ \text{of Arthur form}?
\]
\end{question}

\section{Outlines of proofs}\label{sec:outlines}

\sectionopening{In this section, we give the reductions leading to Theorem~\ref{thm:gxhspectrum}. The algebraic criterion is Theorem~\ref{th:exterior}. Sections~\ref{sec:gxhclose} and~\ref{sec:gxhvalue} contain the geometric estimate and its spectral application.}

\subsection{Occurrence and the upper bound}\label{sec:outlineOccurrence}

\sectionopening{In this subsection, we separate the two inclusions in Theorem~\ref{th:main} using the approximation condition of Section~\ref{sec:question}.}

For $z\in\Hom(Y,\T)$, Theorem~\ref{th:cuspaux} gives simultaneous
approximation on prescribed finite sets, with the error measured by the
single quadratic form of Lemma~\ref{lem:jointtests}. Conversely, if
$z\in\Sigma_G(E,v)$ and $\mu\in Y_0$, then $T_{t_\mu}$ is a unitary
translation and $a_{t_\mu}(z)=z^\mu$, so for every unit vector $\phi$
\[
 \bigl||z^\mu|-1\bigr|\le\|(T_{t_\mu}-z^\mu)\phi\|_2 .
\]
Taking the infimum gives $|z^\mu|=1$. Section~\ref{sec:red} reduces the
rest to the simple coroot coordinates $(z^{c_i})_{i\in I}$.

\subsection{Exterior powers and transfer}\label{sec:outlineExterior}

\sectionopening{In this subsection, we explain how Theorem~\ref{hyp:bc} and Corollary~\ref{cor:amp} enter the proof of Theorem~\ref{th:conditional}.}

Let $D_g$ be the diagonal action of the root coordinates on a module
as in Theorem~\ref{th:exterior}. Order the moduli of its eigenvalues as
$b^{w_1}\ge\cdots\ge b^{w_m}$. Put
\[
 S_j=\sum_{a\le j}w_a,\qquad
 \ell_j=\max_{x\in\ker(T_g-q)}
 \max\{k\ge0:\pi_{\Lambda^j V}(x)^k\ne0\},
\]
with $T_g$ acting on the dual Lie algebra and $\pi_{\Lambda^j V}$ the
induced Lie algebra representation. The finite criterion is
\[
 g\ \text{has Arthur form}\quad\Longleftrightarrow\quad
 S_j\le\ell_j\quad\text{whenever }w_j>w_{j+1}.
\]

\begin{lemma}[Dominant exterior eigenvalue]\label{lem:outlineLeading}
If $w_j>w_{j+1}$ and $\delta=w_j-w_{j+1}$, then for every $d\ge1$,
\[
 \left|b^{-dS_j}|\tr(\Lambda^j(D_g^d))|-1\right|
 \le \left(\binom mj-1\right)b^{-d\delta}.
\]
\end{lemma}

\begin{proof}
Let $\gamma_1,\dots,\gamma_m$ be the eigenvalues, $|\gamma_a|=b^{w_a}$. Then
\[
 \tr(\Lambda^j(D_g^d))=\sum_{|J|=j}\prod_{a\in J}\gamma_a^d,\qquad
 \Bigl|\prod_{a\le j}\gamma_a^d\Bigr|=b^{dS_j},\qquad
 \Bigl|\prod_{a\in J}\gamma_a^d\Bigr|\le b^{d(S_j-\delta)}\ \ (J\ne\{1,\dots,j\}).
\]
Apply the reverse triangle inequality to the leading term and the
remaining $\binom mj-1$ terms.
\end{proof}

For each tensor power $N$, take an inert extension of prime degree $d$,
then increase the ramification with the residue field fixed.
For all sufficiently large primes $d$,
$\ker(T_g^d-q^d)=\ker(T_g-q)$, since each eigenvalue ratio $\ne1$ has
prime order for at most one prime.
The estimate sought after transfer is
\[
 |\tr(\Lambda^j(D_g^d))|^N
 \le C_{j,N} b^{d(N\ell_j+r)},\qquad r\ \text{independent of }N.
\]
At a strict cut, Lemma~\ref{lem:outlineLeading} gives
\[
 N S_j\le N\ell_j+r\quad(d\to\infty),\qquad
 S_j\le\ell_j\quad(N\to\infty).
\]
Hence $C_{j,N}$ may depend on $N$.

\subsection{Exclusion of trace values}\label{sec:outlineTrace}

\sectionopening{In this subsection, we explain the uniformity needed in Proposition~\ref{prop:trace} and the role of the dimension in Section~\ref{sec:gxhclose}.}

At a sufficiently ramified place of sufficiently large residue cardinality
$Q$, let $\Sigma_{\le k}$ denote the spectral points of length at most $k$
for the product projector, with image $U$, in Theorem~\ref{thm:gxhvalue}. The order of
quantifiers is
\[
 \forall\, z_+>z_-\ge C_*Q^{k+1}\quad
 \exists\,t\in(z_-,z_+)\quad
 \forall\,\eta\in\Sigma_{\le k},\qquad |\chi_U(\eta)|^2\ne t .
\]
For $b_+=|\Phi^+|$ on the product, the power $h=k+b_++1$ and
the normalization $\lambda\ge Q^{b_+}$ of Section~\ref{sec:gxhpowers}
give
\[
                   Q^h/\lambda\le Q^{k+1}.
\]
Hence no continuous family in $\Sigma_{\le k}$ has squared traces
$|\chi_U|^2$ covering a nondegenerate interval above this threshold;
if the bound of Proposition~\ref{prop:trace} fails, varying the
auxiliary unitary parameter gives such a family.

Suppose $t$ is attained. The class of Theorem~\ref{thm:gxhincone}
and its evaluation in \eqref{eq:gxhrowval} satisfy
\[
 (1-T)^s\zeta^+=0,\qquad
 \left\|\sum_j\rho(I(t_j))v_j\right\|=\delta_1\tau>0.
\]
The estimate \eqref{eq:gxhplacedestimate} is uniform in the dimension of
the Euclidean space. In the limit the relations vanish, giving
\[
 0<\delta_1\tau\le \delta\sum_j b_j\|v_j\|
 \qquad(\delta>0).
\]
Since the sum is independent of $\delta$, letting $\delta\to0$ gives
the contradiction in Theorem~\ref{thm:gxhvalue}.

\subsection{The geometric constructions}\label{sec:outlineGeometry}

\sectionopening{In this subsection, we describe the two lifts and the comparison on the incidence variety used in Section~\ref{sec:gxhclose}.}

\textbf{Marked lattices.}
Sections~\ref{sec:zip}--\ref{sec:drad} construct the projective parameter space with its ordinary infinitesimal directions. Theorem~\ref{thm:djet} gives simultaneous jets in a single degree. Theorems~\ref{thm:dpairs} and~\ref{thm:gblocks} construct the matrix functions and verify the gallery conditions for the projective model of Appendix~\ref{apj:model}. Theorem~\ref{thm:gorder} computes vanishing orders at rational cuts.

\textbf{The two orders of the gallery.}
Theorems~\ref{thm:gordinary} and~\ref{thm:gtower} identify the reduced schemes and the prescribed finite neighbourhoods. Sections~\ref{sec:gcore}--\ref{sec:gline} identify the two core ideals and the degrees of the cut lines there. Theorem~\ref{thm:gformal} and Proposition~\ref{prop:gfullframes} compare the full completions and their line bundles along these cores. Theorem~\ref{thm:gspecialcompare} identifies specializations including their multiplicities. 

\textbf{The projective comparison.}
Proposition~\ref{prop:gcommon} and Theorem~\ref{thm:gdegree} transfer the coefficient classes and graph degree to a family smooth near their support. Theorem~\ref{thm:gselect} selects the open. Theorem~\ref{thm:gcover} and Proposition~\ref{prop:gdescend} give a smooth neighbourhood on a projective quotient and compute the lifted degree. Theorem~\ref{thm:gincdegree} gives the degree and the parameter difference on the incidence variety.

Theorem~\ref{thm:gscalar} gives scalar extension there and on its generic parameter fibre. Proposition~\ref{prop:glifted} gives transport on the sheets and Theorem~\ref{thm:gquant} gives linear orders for scalar sections. Sections~\ref{sec:gwbase}--\ref{sec:gwkoszul} construct the algebra of words and its colour representatives on the incidence.

\textbf{Coefficient actions.}
Proposition~\ref{prop:gwhigh} compares the normalized modules with the cohomology of ordinary Frobenius images. Theorem~\ref{thm:gwcolouraction} computes the projections. Sections~\ref{sec:gweuler}--\ref{sec:gwthin} give the Euler weights and the two formulas for restriction to the detector on the special fibre. Theorem~\ref{thm:gwdeform} and Proposition~\ref{prop:gwtestfamily} treat arbitrary nilpotent orders. Theorem~\ref{thm:gwlength} supplies the module length used on total cohomology.

\textbf{Phase cuts.}
Proposition~\ref{prop:gpsize} reduces the cohomological bounds to a finite list of grades. Theorem~\ref{thm:gptower} controls both directions of convergence. Proposition~\ref{prop:gpmass} gives the mass inequality. Theorem~\ref{thm:gpopt} constructs a cut by minimization and Proposition~\ref{prop:gprigid} gives its rigidity under a change of charge.

Theorem~\ref{thm:glfamily} constructs the symmetric family on products of projective lines, with a bound on the effect of twisting. Proposition~\ref{prop:glbasis} gives the cohomological multiplicities for ordered roots, and Theorem~\ref{thm:glfree} supplies the left adjoint and the twists on the permutation graphs. Proposition~\ref{prop:gmreal} constructs the finite part of a cut. Theorem~\ref{thm:gmop} gives the charge and the common interval of grades under its cohomological hypotheses.

\textbf{Restriction to a fibre.}
Theorem~\ref{thm:gfrestrict} gives an equivalence on phase intervals of width at most $\pi$. Proposition~\ref{prop:gfnil} uses variable hearts to bound a signed functional on nilpotent objects. Proposition~\ref{prop:gfreal} realizes its corrected positive part, and Theorem~\ref{thm:gfinput} gives one functor for every diagram exact on the fixed grades.

Theorem~\ref{thm:gdpush} supplies a bound independent of the number of colours and Theorem~\ref{thm:gdbox} computes the values on products.

\textbf{A common target and the first lift.}
Theorem~\ref{thm:gxstatement} constructs one functor from arbitrarily long ordered products. Proposition~\ref{prop:gxboxes} gives the two weights. Theorem~\ref{thm:gxlaurent} realizes them over a Laurent series field, with the exactness needed for the cohomology calculations of Proposition~\ref{prop:gxsat} and Theorem~\ref{thm:gxtail}. Section~\ref{sec:gxgeneric} places the first family on the generic parameter fibre.

\textbf{The support of the first lift.}
Sections~\ref{sec:gxtor}--\ref{sec:gxspecial} treat tensoring on a chosen support and compute the class of a projection there. Sections~\ref{sec:gxfree}--\ref{sec:gxjets} reduce the germ of the lift to a finite order. One point detects this germ; the data recovering it come from all components. Sections~\ref{sec:gxfinite}--\ref{sec:gxpatch} bound these data and give equations for gluing with their changes of sheet.

\textbf{Ordered roots and the second lift.}
Sections~\ref{sec:gxordered}--\ref{sec:gxrootframe} separate the roots, average the first modules and construct solution spaces using two shifts independent of the Frobenius power. Sections~\ref{sec:gxword}--\ref{sec:gxdualremove} carry the operators through this construction and compute the resulting Euler characteristic. The two Frobenius ranks use the dimension of the total incidence.

\subsection{Averaging and the final comparison}\label{sec:outlineAveraging}

\sectionopening{In this subsection, we indicate how the comparison of Section~\ref{sec:gxmgoal} leads to the averaging estimate of Section~\ref{sec:gxhclose}.}

\textbf{The averaging problem.}
Lemma~\ref{lem:gxmarkedfinite} specifies the finite invariants needed to apply Lemma~\ref{lem:mean}. The power of the parameter difference becomes a product of differences on the ordered cover, with factor $s!$. Sections~\ref{sec:gxmarkedstage}--\ref{sec:gxdiscard} justify these invariants on finite objects and their evaluation via an object before cutting. Theorem~\ref{thm:gxqiter} produces one cut satisfying an estimate for all additive functions under the stated size and difference bounds.

\textbf{Compatibility at this cut.}
Theorem~\ref{thm:gxgraphvanish} shows that the discarded term is locally zero where the invariants must be evaluated. Theorem~\ref{thm:gxmgoal} constructs the comparisons on all faces required by Theorem~\ref{thm:gxqiter}. Only one corner needs the geometric vanishing. Both the degrees used in the two shifts and the tolerances for the comparisons must be fixed before choosing the number of coordinates in the Euclidean test vectors.

\textbf{Representing Euclidean vectors.}
Sections~\ref{sec:gxhsheets}--\ref{sec:gxhnetwork} construct the auxiliary module with a uniformly bounded presentation in each fixed interval. Sections~\ref{sec:gxhcurve}--\ref{sec:gxhorder} use curves and line bundles to realize the Euclidean pairing with a uniform bound. Proposition~\ref{prop:gxhmarked} obtains the required vector on the retained object by cancelling the ordinary contribution.

\textbf{Auxiliary matrix problem.}
Appendix~\ref{app:crossing} separates an exchange matrix from sums of few Kronecker products with a low-rank error. Appendices~\ref{apb:flags}--\ref{apd:means} use this bound to construct ranked subspaces, estimate entropy and compare diagrams of operators. Appendices~\ref{ape:gauss}--\ref{apg:labels} use Gaussian flags and finite approximations to represent actions on local coordinates and construct linear evaluations preserving ranks.

Appendices~\ref{aph:denom}--\ref{api:extension} construct lifted sections from an ample flag on the two-move locus, extend them to all galleries and give a common denominator. Theorem~\ref{thm:gblocks} supplies the flag under its gallery hypotheses.

\textbf{Order of application.}
Sections~\ref{sec:gxhadelic}--\ref{sec:gxhchoice} check the arithmetic action, scalar fields and uniform choices for the word. Theorem~\ref{thm:gxhincone} constructs the class of nonzero degree from an attained value. Sections~\ref{sec:gxhterms}--\ref{sec:gxhsecond} check the supports and two lifts. Theorems~\ref{thm:gxhclose} and~\ref{thm:gxhvalue} compare the resulting bound with that class of nonzero degree.

Section~\ref{sec:gxhspectrum} combines the omitted values with fixed-place transfer (Theorem~\ref{hyp:bc}) and the exterior-power criterion (Theorem~\ref{th:exterior}). Neither the type $A$ converse nor the symplectic packet hypothesis is used.

\subsection{Hypotheses and forward references}\label{sec:dependence}

\sectionopening{In this subsection, we list where each hypothesis and each external input is cited, and the forward references between proofs.}

Each of the following is cited in the statements or proofs listed; a citation may record that the hypothesis is not used.
\begin{itemize}
\item Hypothesis~\ref{hyp:gap}: Theorems~\ref{th:main}, \ref{th:conditional}, \ref{thm:chamber}, \ref{thm:ann}, \ref{thm:onlydegree}, \ref{thm:transmember}, \ref{thm:gxhmarked}; Propositions~\ref{prop:trace}, \ref{prop:twist}, \ref{prop:failure}, \ref{prop:finitetower}, \ref{prop:pointprefix}, \ref{prop:gxhtest}, \ref{prop:sharpfirst}; Lemmas~\ref{lem:poly}, \ref{ed:countable-shifts}; Corollaries~\ref{cor:onedet}, \ref{cor:hypram}, \ref{cor:gxhopen}, \ref{cor:gxhsharp}.
\item Hypothesis~\ref{hyp:ramn}: Theorems~\ref{th:converse}, \ref{th:spconverse}, \ref{th:spequiv}; Propositions~\ref{prop:glbound}, \ref{prop:gln}; Lemmas~\ref{lem:introRank}, \ref{lem:spehstrings}; Corollaries~\ref{cor:sandwich}, \ref{cor:subdiagram}, \ref{cor:typeA}, \ref{cor:lrsall}.
\item Hypothesis~\ref{hyp:ramsp}: Theorems~\ref{th:spconverse}, \ref{th:spequiv}.
\item \ref{R:arthur}: Theorems~\ref{th:main}, \ref{th:spconverse}, \ref{th:spequiv}; Proposition~\ref{apj:finitecomp}; Lemma~\ref{lem:spstrings}; Corollary~\ref{cor:lrsall}; Hypothesis~\ref{hyp:ramsp}.
\item \ref{R:mwglob}: Theorem~\ref{th:highercusp}; Proposition~\ref{prop:gln}; Corollary~\ref{cor:lrsall}.
\item \ref{R:mwloc}: Lemmas~\ref{lem:spehstrings}, \ref{lem:spehspher}; Corollary~\ref{cor:lrsall}.
\item \ref{R:hll}: Theorems~\ref{th:spconverse}, \ref{th:spequiv}; Lemma~\ref{lem:spstrings}.
\item \ref{R:clay}: Theorem~\ref{th:spconverse}.
\end{itemize}
In the main text two proofs cite a result proved later: the proof of Theorem~\ref{thm:gxhsplit} uses the extension argument of Lemma~\ref{lem:joint}, whose proof does not use Theorem~\ref{thm:gxhsplit}, and the proof of Lemma~\ref{lem:plustower} names the direction of the tangent map used in Theorem~\ref{thm:transmember}, which does not enter its proof. The other forward citations point to the appendices; the appendices cite from the main text only definitions, the displays \eqref{eq:affinepanel}, \eqref{eq:integraltail}, \eqref{eq:matchedI} and \eqref{eq:wittshift}, Lemmas~\ref{lem:faithful} and~\ref{lem:rationalcentre} and Proposition~\ref{prop:balltransfer}, whose proofs do not cite the appendices.

\section{The spherical spectrum and Arthur parameters}

\subsection{Integral realizations and the dual algebra}\label{sec:models}

\sectionopening{In this subsection, we construct the integral representations and the dual Lie algebra required in Section~\ref{sec:question}.}

\begin{proposition}\label{prop:realize}
Every datum in Section~\ref{sec:question} has a realization satisfying \eqref{eq:matrix}. For the standard datum of $\GL_n$ one may use its defining representation, which gives the entire general linear group over every field.
\end{proposition}
Put $P=\Z^I$, $\alpha_i=A_{i,*}$, and $D=\diag(d_i)$ for a left symmetrizer (used only in the construction).
\subsubsection{Finite reflections and descent}

\sectionopening{Here we use reflections to select the weights needed to realize the Cartan matrix of Section~\ref{sec:question}.}

The vectors \(\alpha_i=(A_{ij})_{j\in I}\) form a basis over \(\R\). Give them Gram matrix \(AD^{-1}=D^{-1}(DA)D^{-1}\). Then \((\mu,\alpha_i)=\mu_i/d_i\) and the orthogonal reflection \(s_i\mu=\mu-\mu_i\alpha_i\) preserves \(P\). The group \(W=\langle s_i:i\in I\rangle\) is finite, since each lattice basis vector has bounded orbit in a discrete lattice. Put \(R=\{w\alpha_i:w\in W,i\in I\}\).

Then \(R=-R\subset Q=\sum_i\Z\alpha_i\), since reflections preserve \(Q\). For \(\beta=w\alpha_i\),
\[
 m_\beta(\mu)=2(\mu,\beta)/(\beta,\beta)=(w^{-1}\mu)_i\in\Z .
\]

Call \(0\ne\mu\in P\) small if \(m_\beta(\mu)\ge2\Rightarrow\mu=\beta\) for all \(\beta\in R\). The set \(S\) of small weights satisfies \(WS=S=-S\). Each \(\mu\in S\) has \(|\mu_i|\le2\), with \(\mu_i=\pm2\iff\mu=\pm\alpha_i\), so \(S\) is finite. If \(\mu\ne0\) is not small, choose \(\beta\in R\) with \(m_\beta(\mu)\ge2\) and \(\mu\ne\beta\). Then \(\mu-\beta\ne0\ne\beta\), and

\[
\|\mu-\beta\|^2+\|\beta\|^2=\|\mu\|^2-(m_\beta(\mu)-2)\|\beta\|^2\le\|\mu\|^2 .
\]

Hence \(\|\mu-\beta\|,\|\beta\|<\|\mu\|\), and discreteness in bounded balls gives termination: every weight is a sum of small weights (the empty sum for zero).

For \(\mu\in S\), \(\mu-\alpha_i\in S\iff\mu_i=1\): \(\mu_i=1\) gives \(\mu-\alpha_i=s_i\mu\), while membership gives \(0\le\mu_i\le2\), and either endpoint would force one of the two weights to vanish. Similarly \(\mu+\alpha_i\in S\iff\mu_i=-1\). For \(i\ne j\), \(\alpha_i-\alpha_j\notin S\), since \((\alpha_i-\alpha_j)_i=2-A_{ji}\ge2\) and \(\alpha_i-\alpha_j\ne\alpha_i\).

\subsubsection{Operators and brackets}

\sectionopening{Here we define the simple root operators on these weight spaces and verify the bracket relations of Section~\ref{sec:question}.}

Let \(J=\{i:\alpha_i\in S\}\). Use basis \(v_\mu\) for \(\mu\in S\) with weight \(\mu\), and \(z_j\) for \(j\in J\) with weight zero. For \(\epsilon=\pm1\), define \(T_i^\epsilon\) by

\[
 T_i^\epsilon v_\mu =
 \begin{cases}
 v_{\mu+\epsilon\alpha_i} &\mu_i=-\epsilon,\\
 z_i &\mu=-\epsilon\alpha_i,\\
 0&\text{otherwise},
 \end{cases}
 \qquad
 T_i^\epsilon z_j =
 \begin{cases}
 |A_{ij}|v_{\epsilon\alpha_i}&i\in J,\\
 0&i\notin J .
 \end{cases}
\]

Set \(E_i=T_i^+\), \(F_i=T_i^-\). Since \(T_i^\epsilon\) shifts the \(i\)-th coordinate by \(2\epsilon\) and all coordinates lie in \([-2,2]\), \((T_i^\epsilon)^3=0\); the only possible nonzero entry of \((T_i^\epsilon)^2\) is \(v_{-\epsilon\alpha_i}\mapsto2v_{\epsilon\alpha_i}\), so all divided powers are integral. The diagonal brackets follow from
\[
 E_iF_iv_\mu=\max(\mu_i,0)v_\mu,\qquad F_iE_iv_\mu=\max(-\mu_i,0)v_\mu,\qquad
 E_iF_iz_j=F_iE_iz_j=\begin{cases}|A_{ij}|z_i&i\in J,\\0&i\notin J.\end{cases}
\]

Let \(i\ne j\). Since \(\alpha_i-\alpha_j\notin S\), both products vanish on the \(z_k\) and have no \(z_k\)-component. On \(v_\mu\) the only possible target is \(v_\nu\), \(\nu=\mu-\alpha_j+\alpha_i\); assume \(\nu\in S\) (otherwise both products vanish). Put \(a=\mu_i,\ b=\mu_j,\ p=-A_{ij},\ t=-A_{ji}\). The coordinate bounds on \(\nu\) give \(a\le-t\) and \(b\ge p\). By the preceding coordinate shifts, the coefficients of \(E_iF_j\) and \(F_jE_i\) are

\[
 {\mathbf{1}}_{b=1}+p{\mathbf{1}}_{b=2},\qquad {\mathbf{1}}_{a=-1}+t{\mathbf{1}}_{a=-2}.
\]

If \(b=2\), then \((\mu,\nu)=(\alpha_j,\alpha_i)\), so \(i,j\in J\). For \(i\ne j\) in \(J\), \(p,t\in\{0,1\}\) (a value \(\ge2\) would force \(\alpha_i=-\alpha_j\)), hence \(p=t\) by the symmetric vanishing condition, and \(a=-t\) gives equality. The case \(a=-2\) likewise gives \((\mu,\nu)=(-\alpha_i,-\alpha_j)\) and \(b=p=t\in\{0,1\}\).

Otherwise \(a\ne0\) and \(b\ne0\): \(a=0\) gives \(\nu_i=2\), hence \((\mu,\nu)=(\alpha_j,\alpha_i)\), and \(b=0\) gives \(\nu_j=-2\), hence \(\mu=-\alpha_i\), both already excluded. Thus \(a=-1,b=1\), and both coefficients equal \(1\).

\subsubsection{Gram form}

\sectionopening{Here we construct a positive definite form for which the two simple root operators of Section~\ref{sec:question} are adjoint.}

The principal matrix \(A_J\) is symmetric by the argument for \(p,t\). It is positive definite because \(D_J\) commutes with \(A_J\) and \(D_JA_J\) is positive definite (conjugate by \(D_J^{-1/2}\)). For the entrywise absolute values \(B_0=(|A_{ij}|)_{i,j\in J}\),

\[
 x^tB_0x\ \ge\ |x|^tA_J|x|>0\qquad (0\ne x\in\R^J)
\]

by the off-diagonal signs. Take \(B=1\oplus B_0\). Each \(v\)-to-\(v\) arrow has a transpose partner of coefficient one, and the only nonzero mixed entries are, for \(i\in J\),
\[
 \langle E_i v_{-\alpha_i},z_j\rangle=\langle v_{-\alpha_i},F_i z_j\rangle=|A_{ij}|=\langle E_i z_j,v_{\alpha_i}\rangle=\langle z_j,F_i v_{\alpha_i}\rangle .
\]
This proves adjointness; spanning follows from the descent. For \(I=\emptyset\) a single weight-zero line works.

\subsubsection{Passing to any prescribed lattice}

\sectionopening{Here we extend the construction from the root lattice to the character lattice $X$ of Section~\ref{sec:question}.}

In this paragraph write \(r_i\in X\) for the prescribed roots and retain \(\alpha_i\) for the vectors \((A_{ij})_{j\in I}\). Write \(p:X\to P\), \(p(\chi)_i=c_i(\chi)\). The assignment \(\alpha_i\mapsto r_i\) gives a homomorphism \(b:Q\to X\) with \(p b=1_Q\), since the \(\alpha_i\) are independent. No integral splitting of \(X\) or surjectivity of \(p\) is needed.

A partial realization satisfies every condition except possibly spanning; partial realizations are closed under orthogonal direct sum. For every \(\chi\in X\) we construct one whose weights generate a subgroup containing \(\chi\).

If \(p\chi=0\), use the line of weight \(\chi\) with zero operators. If \(p\chi\in S\), keep the basis vectors of the preceding construction with weights \(\lambda\in p\chi+Q\). They span a block for all the operators, so products, divided powers and adjointness restrict, with the principal Gram form. Replace each weight \(\lambda\) by \(\chi+b(\lambda-p\chi)\).

Since \(p(\chi+b(\lambda-p\chi))=\lambda\) and the shifts become \(r_i\), the brackets and weights are as required, and \(v_{p\chi}\) has weight \(\chi\). Otherwise apply the strict descent to \(p\chi\), lift its two terms to \(\chi-b(\beta)\) and \(b(\beta)\), and take the direct sum of their partial realizations; this terminates by descent. Summing over a basis of \(X\) gives spanning. If \(X=0\), one weight-zero line suffices.

\subsubsection{General linear and rank-one models}

\sectionopening{Here we give explicit integral models for $\GL_n$ and for the rank-one groups considered in Section~\ref{sec:rankone}.}

For \(n=r+1\ge1\), take \(X=\Z^n\) with weights \(\epsilon_1,\ldots,\epsilon_n\), roots and coroots \(\epsilon_i-\epsilon_{i+1}\) in dual coordinate systems. Their Gram matrix has the specified Cartan signs and is positive definite by independence. The matrices \(E_i=e_{i,i+1}\), \(F_i=e_{i+1,i}\) are square-zero matrix units, adjoints for the identity form.

Multiplication gives \([E_i,F_j]=\delta_{ij}(e_{ii}-e_{i+1,i+1})\) and the weights shift as required. The torus consists of all invertible diagonal matrices and the exponentials are adjacent transvections. For pairwise distinct \(a,b,c\) the multiplicative commutator

\[
[1+te_{ab},1+e_{bc}]=1+te_{ac}
\]

gives all transvections by induction on \(|a-c|\). Over any field, left multiplication by transvections and invertible diagonal matrices reduces any invertible matrix to the identity (if a pivot vanishes, first add to it a nonzero entry from below by a transvection). For \(n=1\) the torus suffices.

Over a commutative local ring the first column generates the unit ideal, hence contains a unit; if the first pivot is a nonunit, adding that unit to it by a transvection gives a unit pivot, and elimination concludes by induction. Over an adelic ring the elimination works simultaneously with a bounded number of elementary operations.

At each step partition the places according to the least available pivot index in the current column, using the local valuation ring at all finite places where the original matrix and its inverse are integral and the local field elsewhere. For each such index apply a transvection whose parameter is the characteristic function of the places where the current pivot is a nonunit and that index is chosen.

These coefficients are idempotent adeles, so all operations are adelic; the resulting pivot is an idele (a unit at the integral places), and induction on the remaining invertible block concludes. Restricted products and generation are never interchanged.

For Chevalley rank one \(A=(2)\), take weights \(1,-1\), \(E=e_{12}, F=e_{21}, B=1\). The exponential generators give \(\mathrm{SL}_2\) over the fields, local rings and adelic rings just considered. Indeed for any invertible \(u\),
\[
 w(u)=(1+u e_{12})(1-u^{-1}e_{21})(1+u e_{12})
 =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix},
 \qquad w(u)w(-1)=\operatorname{diag}(u,u^{-1}).
\]
Make the first entry a unit as before, clear below and then above it by additions, and apply this identity to the determinant-one diagonal; only unipotent generators are used. Here \(U\) consists of the upper unitriangular matrices, and the cocharacter is \(\operatorname{diag}(z^m,z^{-m})\). For the split rank-one examples \(r=2,c=1\) gives the same matrices with the torus already included, while the split \(\mathrm{GL}_2\) example has \(r=c=(1,-1)\) and torus \(\operatorname{diag}(z_1,z_2)\). The latter's coroot parameter is \(g_1/g_2\) and the central constraint is \(|g_1g_2|=1\).
This proves Proposition~\ref{prop:realize}.

\subsubsection{Uniqueness and the root grading}\label{sec:lie}

\sectionopening{Here we prove uniqueness of the based Lie algebra and describe the root grading used in Section~\ref{sec:polar}.}

Here $B$ denotes either Cartan matrix, $A$ or $A^{\mathsf t}$, independently of the earlier Gram form; $A^{\mathsf t}$ is again finite since $(\det D)D^{-1}$ symmetrizes $A^{\mathsf t}$ with a positive definite product.

For a finite Cartan matrix \(B\), write \(L\) for a finite-dimensional complex Lie algebra generated by \(E_i,F_i\) with linearly independent \(H_i\), satisfying
\[
[H_i,H_j]=0,\quad [H_j,E_i]=B_{ij}E_i,\quad
[H_j,F_i]=-B_{ij}F_i,\quad [E_i,F_j]=\delta_{ij}H_i.
\]
Let \(H=\bigoplus_i\C H_i\). For existence apply the preceding construction to \(B\): take the complex Lie algebra generated by the \(E_i,F_i\), and \(H_i\) diagonal with entries the \(i\)-th weight coordinate. The weight shifts give the brackets with the \(H_j\), integral spanning gives independence of the \(H_i\), and in particular \(E_i,F_i\ne0\). For \(B=A^{\mathsf t}\) this is the required dual Lie algebra.

\textbf{String argument.} For operators \(h,e,f\) with \([h,e]=2e,[h,f]=-2f,[e,f]=h\) on a finite-dimensional complex space, a nonzero vector \(v\) with \(hv=\lambda v, ev=0\) satisfies
\[
 e f^j v=j(\lambda-j+1) f^{j-1}v
\]
(expand \([e,f^j]\)). The nonzero \(f^jv\) have distinct eigenvalues \(\lambda-2j\); let \(f^nv\) be the last. Then \(j=n+1\) gives \(0=(n+1)(\lambda-n)f^nv\), so \(\lambda=n\). Replacing \((e,f,h)\) by \((f,e,-h)\) gives the lowest-vector assertion. If \(hw=\mu w\), \(w\ne0\), and \(e^rw\) is the last nonzero \(e^jw\), then \(\mu+2r\in\Z\), so \(\mu\in\Z\).

In particular \(hw=\mu w\), \(w\ne0\), \(\mu>0\) imply \(fw\ne0\). By the Jacobi identity this applies to the adjoint action.

Give \(E_i,F_i,H_i\) degrees \(\epsilon_i,-\epsilon_i,0\) in \(\Z^I\). By the derivation rule, a bracket monomial \(X\) of degree \(m\) satisfies
\[
 [H_j,X]=(B^{\mathsf t}m)_j X.
\]
Since \(B\) is invertible, a generic linear combination of the \(\ad H_j\) separates the distinct degrees in a finite spanning set of monomials. Polynomial interpolation gives the projections, hence \(L=\bigoplus_m L_m\).

We have \(L_0=H\), and \(L_m\ne0\), \(m\ne0\), imply \(m\ge0\) or \(m\le0\) coordinatewise. Indeed the sum of \(H\) and the spans of the pure positive and pure negative bracket words is stable under \(\ad E_i\): on a pure negative word, expand by the derivation rule, replacing one \(F_j\) by \(\delta_{ij}H_i\); bracketing with \(H_i\) then multiplies a negative subword by a scalar, except for a one-letter word, which gives an element of \(H\). Similarly for \(\ad F_i\). This stable sum contains the generators, hence all bracket words by Jacobi.

Every nonzero ideal meets \(H\). By interpolation it contains some \(0\ne x\in L_m\). If \(m>0\), then some \(i\) has \(m_i>0\) and \(p_i=\sum_j m_j B_{ji}>0\), since \(m^{\mathsf t} B D_B^{-1}m>0\) for a positive left symmetrizer \(D_B\); the string argument gives \([F_i,x]\ne0\), of degree sum one less.

Descend to degree zero; for \(m<0\) interchange \(E,F\) and negate the \(H_i\). Thus any nonzero ideal contains an entire simple triple by bracketing a nonzero Cartan element with a suitable \(E_i\), then \(F_i\), then \(F_i\) again. This excludes all nonzero solvable ideals. Also \(H\) is self-normalizing since no other joint eigenspace has weight zero.

Let \(L'\) be any finite-dimensional Lie algebra with elements satisfying the same relations, possibly with dependent \(H_i'\). In \(L\times L'\) let \(D\) be generated by \((E_i,E_i')\) and \((F_i,F_i')\). The paired generators satisfy the relations, and the \((H_i,H_i')\) are independent by first projection. Thus \(D\to L\) is onto and its kernel meets the paired Cartan trivially. The ideal argument proves \(D\simeq L\).

Hence the second projection gives a homomorphism \(L\to L'\) with \(E_i\mapsto E_i'\), \(F_i\mapsto F_i'\), an isomorphism by the two projections if \(L'\) satisfies the full hypotheses. In particular the universal quantifier over all such dual bases causes no loss.

The grading has simple-root support. The linear automorphism
\[
 n_i=\exp(\operatorname{ad}E_i)\exp(-\operatorname{ad}F_i)\exp(\operatorname{ad}E_i)
\]
is a finite sum, since \(\ad E_i,\ad F_i\) shift the finite degree support, and preserves brackets by the binomial formula, each factor having inverse the negative exponential. On \(H\) it fixes \(\ker\beta_i\), where \(\beta_i(H_j)=B_{ij}\), and sends \(H_i\mapsto-H_i\) by the three displayed brackets.

Thus \(n_iL_m=L_{m-p_i\epsilon_i}\), so \(\dim L_m=\dim L_{m-p_i\epsilon_i}\). A positive degree supported at one index \(i\) is \(\epsilon_i\), since a bracket of \(\ge2\) copies of one letter vanishes. Otherwise take \(i\) with \(m_i>0\), \(p_i>0\) as above; then \(m-p_i\epsilon_i\) has a positive coordinate, hence is positive by signed support, and has smaller coordinate sum.

By induction every nonzero degree lies in the orbit of a simple one, so \(\dim L_m=1\) for \(m\ne0\), \(L_m\ne0\). These finite permutations give the dual reflection group, since its action is faithful on the spanning simple degrees. In particular every real height functional can be made dominant: choose \(v=\sum_i t_i\epsilon_i\) with \(\sum_i t_iB_{ij}=1\) for all \(j\), and among the translates of the functional take one maximizing its value at \(v\); a negative value on \(\epsilon_i\) would be increased at \(v\) by reflecting.

\subsection{From matrices to adelic quotients}\label{sec:haar}

\sectionopening{In this subsection, we identify the matrix groups of Section~\ref{sec:models} with split reductive groups and normalize the spherical Hecke action.}

\subsubsection{Identifying the generated group}

\sectionopening{Here we relate the generators of Section~\ref{sec:models} to the points of the split group over local fields and their rings of integers.}

We verify the comparison with split reductive groups since integrality at small primes and the measure class both matter in Definition~\ref{def:spec}. Write $\mathcal G$ for the split pinned model over $\Z$.

\begin{proposition}\label{prop:group}
The realization determines a split connected reductive group over $\Q$ with the indicated based datum. At the characteristic-zero fields and adelic ring in use the generated group is its full group of points, and the given integral subgroup is the image of $\mathcal G(\OO)$. The identifications are topological. The positive unipotents over $F$ are precisely the unipotent radical of the positive Borel.
\end{proposition}
\begin{proof}
Adjoin the diagonal torus temporarily in the Chevalley case. It is a closed split torus with character lattice $X$ since the weight monomials and their inverses generate $\Q[X]$. Let $\mathbf G$ be the Zariski closure in the general linear group of the group generated over $\overline{\Q}$ by the torus and the indicated additive groups. The construction descends to $\Q$ since all the maps are rational over $\Q$. Its Lie algebra is the sum of the span of $H(Y)$ and the Lie algebra generated by the $E_i,F_i$ over the field of scalars.

For the dimension assertion, this sum is stable under the torus and the exponentials of $\ad(tE_i),\ad(tF_i)$, and contains the velocities of every generator. The closures of the successive powers of a fixed ordered product of all generating subgroups are irreducible, nested and hence eventually stationary; the union of the powers is the generated group, since identity factors allow arbitrary words.

A stationary product thus maps dominantly to $\mathbf G$. Its differential, translated to the identity, takes values in the specified sum by the product rule. In characteristic zero its generic rank is the dimension of the image closure. Indeed the differentials of a transcendence basis of the generated function field remain independent on the source by extending that basis and using separability, and all other coordinate differentials lie in their span.

The reverse inclusion follows by differentiating the generators and taking brackets. The reduced group is smooth since a smooth point exists by the characteristic-zero Jacobian criterion and translations carry it to every point. This also proves connectedness.

The $H(c_i)$ are independent by the weight span and invertibility of $A$. Hence the Lie argument in Section~\ref{sec:lie} applies to the derived generators. The toral directions in $\bigcap_i\ker\alpha_i$ commute with them, giving a direct sum of Lie algebras by invertibility of $A$. Every nonzero Lie ideal contains a nonzero diagonal element.

In fact, by interpolation an ideal with a nonzero root component contains the corresponding root line, and by the descent of Section~\ref{sec:lie} contains a nonzero simple Cartan direction. An ideal with no such component is already diagonal. Hence a connected normal unipotent subgroup has zero Lie algebra: over $\C$ each tangent vector $X$ to it occurs along a curve $u(t)=1+tX+O(t^2)$ by smoothness, $(u(t)-1)^n=0$ in matrix size $n$ forces $X^n=0$, and a diagonal nilpotent is zero. Thus $\mathbf G$ is reductive. The torus is maximal since its Lie centralizer is its own Lie algebra. The signed grading makes the $\alpha_i$ a simple system. Conjugation by
\[
 w_i=\exp(E_i)\exp(-F_i)\exp(E_i)
\]
acts on $H(y)$ by $H(y-\pair{\alpha_i}{y}c_i)$, from the elementary triple brackets. It normalizes the torus since the conjugated torus has the same Lie algebra and exponentiation over $\C$ covers it. The root parametrizations are the exponentials used here. The given additive subgroups have the prescribed root lines and torus action, and an additive one-parameter matrix subgroup in characteristic zero with derivative $N$ satisfies $a'(t)=a(t)N$, $a(0)=1$.

The torus acts on the realization through the weights, so the derivative at $1$ of a cocharacter $y$ acts by $H(y)$. The root spaces $\mathfrak g_{\pm\alpha_i}$ are the lines spanned by $E_i$ and $F_i$, and $[\mathfrak g_{\alpha_i},\mathfrak g_{-\alpha_i}]$ is the line spanned by the derivative $H(\alpha_i^\vee)$ of the coroot, with $\pair{\alpha_i}{\alpha_i^\vee}=2$ \cite[Corollary 5.1.12, (5.1.4), p.~143]{Conrad}.

By \eqref{eq:matrix}, $H(c_i)=[E_i,F_i]=\kappa H(\alpha_i^\vee)$ for some $\kappa\in\C$. Bracketing with $E_i$ gives
\[
 2E_i=A_{ii}E_i=[H(c_i),E_i]=\kappa[H(\alpha_i^\vee),E_i]=2\kappa E_i,
\]
so $\kappa=1$ and $c_i=\alpha_i^\vee$ by injectivity of $H$. In the perfect pairing of the two root lines the scalar multiplying $H(\alpha_i^\vee)$ in the bracket is the value of the pairing \cite[Corollary 5.1.12, (5.1.4), p.~143]{Conrad}.

Thus $E_i$ and $F_i$ are linked; in particular $E_i$ determines $F_i$. The equivariant root homomorphisms with these derivatives are unique and commute with change of base \cite[Theorem 4.1.4, p.~110]{Conrad}.

Apply the existence theorem of Conrad \cite[Theorem 6.1.16(2), p.~196]{Conrad} to the root datum just obtained over the nonempty base $\operatorname{Spec}\Z$. Choose the prescribed base of roots and a generator of each positive simple root line of the resulting split group $\mathcal G$. These lines are free over $\Z$. The pinned isomorphism theorem \cite[Theorem 6.1.17, p.~197]{Conrad} over $\Q$ now identifies the generic fibre with our group, matching the chosen vectors with $E_i$.

The linked opposite vectors therefore match $F_i$. The linked rank-one formulas and open cell theorem \cite[Corollaries 5.1.9, 5.1.11 and Theorem 5.1.13, pp.~140--143]{Conrad} apply to this split group. In particular $w_i(t)w_i(-1)=c_i(t)$ for a unit $t$, with $w_i(t)=x_i(t)x_{-i}(-t^{-1})x_i(t)$. Representatives $w_i(1)$ conjugate each root group isomorphically to its reflected group, with a unit multiplier.

Thus the simple positive and negative groups generate all root groups, and in the Chevalley case they supply the full torus since the $c_i$ form a basis.

Over a field Bruhat decomposition \cite[Theorem 21.80, pp.~450--451]{Milne} expresses each point of the split group as a product of positive root factors, a Weyl representative and Borel factors. The cells and representatives are defined over that field. Over a valuation ring first factor the reduction by the same argument over its residue field and lift the parameters.

The remaining element reduces to the identity and so lies in the open cell $U^-TU$, since any open in the spectrum of a local ring containing its closed point is the entire spectrum. Its root coordinates and torus units lie in the ring by the open cell isomorphism. In the given matrices they evaluate to the required matrices by the generic-fibre formulas and integral divided powers.

This proves the claim about $K$, even in residue characteristic two, without assuming a closed immersion of this particular representation over $\Z$.

The number of factors in these field and ring expressions is bounded by finiteness of the Weyl group, a fixed root order and at most one residual open cell. At almost all places the points of an adelic family are integral. Partition the places into the finitely many types of words, use zero parameters for additive factors and identity parameters for torus factors off the designated set, and expand each Weyl representative into simple additive factors before doing so.

Every resulting parameter is adelic, respectively idelic. Conversely any such word is integral at almost all places. Use the topology on the adelic general linear group induced by $g\mapsto(g,g^{-1})$ in two copies of the matrix adeles, so that integrality almost everywhere is required of $g$ and $g^{-1}$. The topologies agree since the closed matrix embedding and its inverse on the image are regular, with only finitely many denominators for any two affine integral models identified over $\Q$. In particular the same restricted products occur beyond finitely many places.

Finally choose a cocharacter $\lambda$ with $\pair{\alpha_i}{\lambda}>0$ for all $i$ (solve the linear system and clear denominators). For a positive unipotent $u$ in the matrix sense, $\lambda(t)u\lambda(t)^{-1}\to1$ as $t\to0$, so it lies in the open cell for small $t$, hence so does $u$, the cell being torus stable. In its $U^-TU$ coordinates the negative coordinates would grow unless zero, and the torus coordinate is constant, necessarily $1$.

Conversely, by exponentiation each positive root group, hence each product of such elements, has $u-1$ supported in positive degrees. For $I$ empty the assertion reduces to the diagonal torus.
\end{proof}

\subsubsection{Measure and the meaning of approximation}

\sectionopening{Here we show that the approximation condition of Section~\ref{sec:question} can be checked in the invariant $L^2$ space on the adelic quotient.}

The groups are locally compact and second countable. The modular character is trivial on each root group, since torus conjugates of every root element approach $1$. For a torus element $t$,
\[
 \det\Ad(t)=\prod_{\alpha>0}\alpha(t)\alpha(t)^{-1}=1 .
\]
The local Haar multiplier of an analytic automorphism is the absolute determinant of its differential at $1$, by change of variables in an invariant top form. Thus the groups are unimodular, and so is the restricted product, with local measures giving the integral subgroups mass one.

The rational points are discrete. If $x\in E$ is integral at all finite places and $|x|_w<1$ at all infinite $w$, then $\prod_w|x|_w<1$, so $x=0$ by the product formula. Apply this entrywise near the identity. For a discrete subgroup $\Gamma$ of a second countable unimodular group $P$ one may descend Haar measure by choosing countably many open sets mapping injectively onto opens covering $P/\Gamma$ and successively removing overlaps of their images.

On overlaps the sections differ by right translations from a countable group on Borel pieces. The resulting measure is left invariant, nonzero and $\sigma$-finite, with the integration formula
\[
 \int_P a(p)\,dp=\int_{P/\Gamma}\sum_{\gamma\in\Gamma}a(p\gamma)\,d\dot p
\]
for nonnegative Borel $a$. In the Chevalley case it is finite by Borel \cite[Theorem 5.6(i), p.~21]{Borel}. Indeed this is a connected linear group over a number field, generated by the additive root groups, on each of which every algebraic character is trivial (a nowhere vanishing polynomial with polynomial inverse is constant). Normalize to probability.

Changing the $\sigma$-finite invariant measure does not change the spectral support. On a transitive $P$-space as here choose a strictly positive integrable density $a$ of Haar integral one. For any nonzero invariant $\sigma$-finite $m$ and Borel $B$,
\[
 m(B)=\int\!\int_P a(p)\one_B(px)\,dp\,dm(x).
\]
By transitivity and right translation, $\int_P a(p)\one_B(px)\,dp=0$ for one $x$ iff for all $x$, so all such measures are equivalent. The derivative of one with respect to another is invariant almost everywhere under each $p$. Fubini gives a point with finite positive derivative whose value persists for almost every $p$ along its orbit. The same null-set argument makes the derivative constant almost everywhere; this level-set argument applies to any invariant function.

A $K$-fixed $L^2$ class has a pointwise $K$-invariant representative: integrate a measurable representative over $K$ and set the value to zero on the invariant exceptional set of nonintegrability; by Fubini and Cauchy--Schwarz this represents the original class.

\subsubsection{Iwasawa coordinates and Satake normalization}\label{sec:sat}

\sectionopening{Here we compute the spherical character of the plane wave in Section~\ref{sec:question} by means of the Iwasawa decomposition.}

We have $G(F)=U(F)T(F)K$. The right side is stable on the left under $U(F)$ and $T(F)$. For a negative simple group, write $U=U_i x_i$ with $U_i$ consisting of positive roots other than $\alpha_i$. The rank-one subgroup normalizes $U_i$, since bracketing with either simple direction preserves the sum of those positive root spaces. In characteristic zero this also gives the group assertion by exponentiation in the triangular unipotent radical.

Logarithm and exponential are finite polynomials there, and products of root factors give all the logarithm coordinates successively in order of increasing root height. Thus it suffices to factor a product in the simple rank-one group. Move the torus to the left and apply the upper triangular times integral factorization of $\SL_2(F)$ to that product.

For it, write $(g_{21},g_{22})=\varpi^j(c,d)$ for $g\in\SL_2(F)$, with $j\in\Z$ and $(c,d)\in\OO^2$ primitive, and complete $(c,d)$ to a matrix in $\SL_2(\OO)$.

The kernel of $\alpha_i$ contains a unique subtorus of codimension one in $T$, and its centralizer is reductive of semisimple rank one with roots $\pm\alpha_i$ \cite[Lemma 4.1.3, pp.~108--109]{Conrad}. It is split over $F$ with maximal torus $T$. By \cite[Theorem 5.1.8, p.~139, and proof of Corollary 5.1.9, pp.~140--141]{Conrad}, up to a split central torus the pair is $\SL_2,\PGL_2$ or $\GL_2$ with diagonal torus.

Arrange that $\alpha_i$ is upper. Precompose the standard map from $\SL_2$ by conjugation on its source by $\operatorname{diag}(a,1)\in\GL_2(F)$. This multiplies the upper parameter by any required $a\ne0$ and the lower one by $a^{-1}$, as required by linkedness.

The map takes $\SL_2(\OO)$ into $K$ even if $a$ is a nonunit: the two elementary groups with parameters in $\OO$ go to $x_i(\OO),x_{-i}(\OO)$ by these parametrizations, and they generate $\SL_2(\OO)$. Indeed a primitive first column has a unit entry, which can be moved to the top using $w(1)$. Clear the other entry by a lower elementary matrix, and use $w(t)w(-1)=\operatorname{diag}(t,t^{-1})$ for a unit $t$ to reduce to the upper elementary group. Hence $U(F)T(F)K$ is stable under every generator.

If $u t_\mu k=u't_{\mu'} k'$, then $t_{\mu'}^{-1}u'^{-1}ut_\mu=k'k^{-1}$ is triangular, integral with integral inverse, so its torus part $t_{\mu-\mu'}$ has unit diagonal entries; as the weights span, $\mu=\mu'$. A different uniformizer changes $t_\mu$ by an element of $T(\OO)$. Also $\rho=\frac12\sum_{\alpha>0}\alpha$, since the simple reflection at $i$ permutes $\{\alpha>0\}\setminus\{\alpha_i\}$ and negates $\alpha_i$. Thus
\[
 \delta(t_\mu)=|\det(\Ad(t_\mu)|_{\operatorname{Lie}U})|_v=q^{-2\pair{\rho}{\mu}} .
\]
Take $\vol K=1$. For a compactly supported bi-$K$ function $L$, put $a_L(z)=\sum_{yK}L(y)f_z(y)$ and $T_L=\sum_{yK}L(y)\pi(y)$ on any $K$-fixed space for a unitary action $\pi$. With $\vol(U(F)\cap K)=1$ the coefficient of $z^\mu$ in $a_L$ is
\[
                 \delta(t_\mu)^{-1/2}\int_{U(F)} L(n t_\mu)\,dn .
\]
Indeed each coset in this cell has $n$-measure $\delta(t_\mu)$, and the wave contributes $\delta(t_\mu)^{1/2}$. This also proves finiteness of the counts since $K$ is compact open. The wave satisfies $\sum L(y)f_z(xy)=a_L(z) f_z(x)$ by Iwasawa and permutation of cosets. Hence $a_L$ is multiplicative for convolution.

We use the Satake transform \cite{Satake63} in the form of Haines, Kottwitz and Prasad \cite[\S\S4.1--4.2, p.~11]{HKP}, the fact that it is an isomorphism onto $\C[Y]^W$ \cite[\S4.3 and (4.3.1), pp.~11--12]{HKP}, and its compatibility $(\iota h)^\vee=\iota_A(h^\vee)$ with the anti-involution $\iota(h)(x)=h(x^{-1})$ \cite[\S1.8, p.~4, and (4.4.1), p.~12]{HKP}. Their hypotheses hold since $F$ is $p$-adic, the group is split connected reductive and $T,U,K$ are furnished by the split integral model.

In their Iwahori algebra $1_K$ is represented by the idempotent $1_K/\vol(K)$, so on the spherical module their convolution gives $K$ mass one \cite[\S4.1, p.~11]{HKP}. With $U(\OO)$ also of mass one, their formula (4.3.1) on p.~11 gives exactly the coefficient above. In particular $a_L$ runs through $\C[Y]^W$ and $a_{L^*}(z)=\overline{a_L(\bar z^{-1})}$, where $L^*(y)=\overline{L(y^{-1})}$.

Indeed $L^*$ is $\iota$ followed by complex conjugation of values. The first step replaces $a_L(z)$ by $a_L(z^{-1})$ by (4.4.1). The second conjugates the coefficients of $a_L$, since the coefficient formula of \cite[\S4.2]{HKP} is an integral of the values of $L$ against a positive measure. Distinct finite Weyl orbits are separated by these polynomials.

One can interpolate on the two finite sets by products of linear coordinate factors and average over $W$. In type $A$ for $\GL_n$ the generators are the elementary symmetric functions and the inverse determinant. Multiply first by a sufficiently high determinant power and successively subtract the product of elementary functions with the prescribed largest sorted monomial, using successive exponent differences. This terminates degree by degree.

\subsection{Unitary occurrence and temperedness}\label{sec:occ}

\sectionopening{In this subsection, we prove that every tempered parameter occurs in the spectrum of Section~\ref{sec:question} and characterize the tempered spherical representations.}

\begin{lemma}[Norm criterion]\label{lem:norm}
On a nonzero $K$-fixed space of a unitary representation, the scalars $a_L(z)$ admit simultaneous approximate unit eigenvectors for every finite family of the operators $T_L$ if and only if
\begin{equation}\label{eq:norm}
                         |a_L(z)|\leq\|T_L\|\qquad\text{for every }L .
\end{equation}
\end{lemma}
\begin{proof}
A common approximate unit eigenvector for the double cosets in $L$ gives \eqref{eq:norm} on passing to the limit. If simultaneous approximation fails, some finite family satisfies
\[
 B=\sum_j D_j^*D_j\ge\delta I,\qquad D_j=T_{L_j}-a_{L_j}(z)I,\quad \delta>0 .
\]
By multiplicativity the convolution expression for $B$ has value zero at $z$, irrespective of the values on the adjoints. Thus $I-B/\|B\|$ has value one but norm at most $1-\delta/\|B\|<1$, contradicting \eqref{eq:norm}.
\end{proof}

\begin{theorem}\label{th:unit}
Every tempered $z$, that is, $|z^\mu|=1$ for all $\mu\in Y$, belongs to $\Sigma_G(E,v)$. For any $z$ in this spectrum $|z^\mu|=1$ on $Y_0$. In particular Question~\ref{q:global} has an affirmative answer for tori.
\end{theorem}
\begin{proof}
If $\mu\in Y_0$, then $t_\mu$ commutes with every generator, so $T_{t_\mu}$ is a unitary translation with $a_{t_\mu}(z)=z^\mu$, and the reverse triangle inequality gives $|1-|z^\mu||<\epsilon$ for every $\epsilon>0$.

For inclusion first work on $G(F)$ with right translations and right $K$-fixed functions. Put $U_0=U(F)\cap K$ and $r=\operatorname{rank}Y$. For $r=0$ the group is trivial. Fix a finite set of double cosets together with their inverses. Write every coset $yK$ contained in them as $n_y t_{\nu_y}K$. Choose an integer $B\ge1$ with $\|\nu_y\|_\infty\le B$ for all $y$, and an integral regular dominant $\lambda$ as in Proposition~\ref{prop:group}, or $0$ for a torus. For $N>B$ put $Q_j=M\lambda+([-j,j]^r\cap Y)$. Take $M$ so large that for all $\mu\in Q_{N+B}$
\[
 t_\mu U_0t_\mu^{-1}\subset U_0,\qquad t_\mu n_y t_\mu^{-1}\in U_0 .
\]
This follows by contraction of the positive root coordinates uniformly on compact sets. Here $M$ depends on $N$, and so do $C$ and $W$ below. The layers $D_\mu=U_0t_\mu K$ are disjoint and
\[
 \#(D_\mu/K)=[U_0:t_\mu U_0t_\mu^{-1}]=\delta(t_\mu)^{-1}.
\]
Thus $H=f_z\one_{\bigcup_{\mu\in Q_N}D_\mu}$ satisfies $\|H\|_2^2=(2N+1)^r$ by unitarity of $z$.

For $a=n t_\mu k\in D_\mu$ and a representative $y$, $ay\in D_{\mu+\nu_{y'}}$, where $y'K=kyK$. Hence the wave equation holds exactly on the layers with $\mu\in Q_{N-B}$, and, applying this to inverse moves starting on the support, the error vanishes outside the layers with $\mu\in Q_{N+B}$. In between, the error for $x$ at $a$ is at most $|f_z(a)|\sum_{yK\subset KxK}|f_z(y)|$ (some wave terms are omitted, or kept if $H(a)=0$). The squared relative error is at most
\[
 \left(\sum_{yK\subset KxK}|f_z(y)|\right)^2
 \frac{(2N+2B+1)^r-(2N-2B+1)^r}{(2N+1)^r}\longrightarrow0.
\]

To transfer the approximation for each such finite set, take $a\mapsto H(a^{-1})$ on the local group. Let $C\subset G(F)$ be compact, left $K$-stable and large enough to contain the support of $a\mapsto H(a^{-1})$ and its translates $y\cdot\operatorname{supp}$ for $y$ in the chosen double cosets. With $G^v$ the away factor, take a relatively compact open neighborhood $W$ of $1$ in $G^v$ such that
\[
            (C^{-1}C\times W^{-1}W)\cap G(E)\subset\{1\}.
\]
(Starting from a compact neighborhood leaves finitely many rational elements, and only $1$ has trivial away projection.) Thus $C\times W$ embeds in $X_G$. On this chart use the inverted function, independent of the away coordinate, and zero elsewhere; it is pointwise $K$-invariant. All translates involved are supported in the chart and coincide there with the corresponding local translates, since any nonzero contribution has a representative in the chart and that representative is unique.

Haar descent multiplies the squared norms by the same fixed positive multiple of $\operatorname{vol}(W)$, by the integration formula of Section~\ref{sec:haar} applied to the chart, where the sum over $G(E)$ has a single term. Normalize and let $N$ grow.
\end{proof}

\subsubsection{Cuspidal vectors with one auxiliary character}\label{sec:cuspfixed}

\sectionopening{Here we realize the tempered parameters of Section~\ref{sec:question} by cuspidal approximation with one auxiliary finite place.}

We strengthen the lower inclusion in Theorem~\ref{th:unit}. Use inversion and write
\[
             [G]=G(E)\backslash G(\A),\qquad (R(y)\phi)(g)=\phi(gy).
\]
Use the full quotient, including the split real centre, and the same Haar descent as before. A square-integrable class is \emph{cuspidal} here if for every proper $E$-parabolic with unipotent radical $N$ its constant term
\begin{equation}\label{eq:cuspaux}
      \int_{N(E)\backslash N(\A)}\phi(ng)\,dn
\end{equation}
vanishes for almost every $g$. Denote this subspace by $L^2_{\rm cusp}([G])$. Write $K_u=\mathcal G(\OO_u)$ for the compact subgroup at a finite place $u$ from Proposition~\ref{prop:group}.

\begin{theorem}[Simultaneous cuspidal approximation]\label{th:cuspaux}
Fix a finite place $w$. There is a compact open $J_w\subset K_w$ and a continuous character $\eta:J_w\to S^1$ with the following property. For arbitrary tempered parameters $z_u$ at the finite $u\ne w$, the spherical characters at the $z_u$ admit a common sequence of approximate unit eigenvectors in
\[
 \{\phi\in L^2_{\rm cusp}([G]):\ R(k)\phi=\phi\ (k\in K_u,\ u\ne w\text{ finite}),\ R(j)\phi=\eta(j)\phi\ (j\in J_w)\}.
\]

More precisely each vector is smooth and compactly supported on $[G]$, and for each such $u$ and each double coset at $u$,
\[
                \|T_{u,x}\phi_l-a_{u,x}(z_u)\phi_l\|_2
                     \longrightarrow0 .
\]
If $\dim G>0$ the sequence can be orthonormal. We impose no fixed compact type at infinity. In particular any one place $v$ in Definition~\ref{def:spec} is covered by choosing $w\ne v$.
\end{theorem}

\begin{proof}
\proofstep{Constant terms}
For the split group over $E$ a proper parabolic is conjugate by a rational element to one containing the chosen Borel, by \cite[Theorem~25.8, p.~549]{Milne}, since this Borel is already minimal geometrically. If $\Delta$ denotes the simple roots, those standard parabolics are indexed by proper subsets $D\subsetneq\Delta$, and the radical $N_D$ has roots
\[
                  \Phi^+\setminus(\Z D\cap\Phi)
\]
by \cite[Theorem~21.91, p.~454, and \S25.23, pp.~553--554]{Milne}. We use the root coordinates of \cite[Theorem~5.1.13, p.~143]{Conrad} in the split integral model. In any ordered positive root product, multiplication adds the two coordinates at a root $\alpha$, up to a polynomial in coordinates of strictly smaller height. Indeed multiplication is polynomial and torus-equivariant, so a nonlinear monomial involves at least two positive roots adding with multiplicities to $\alpha$; this uses algebraic characters, even over a finite field.

Setting the coordinates in $\Z D$ equal to zero therefore gives precisely the ordered root product for $N_D$, with triangular group law and bi-invariant product measure.

The quotient $\A/E$ has a compact set of representatives: clear all finite denominators by a positive integer $a$, use the Chinese remainder theorem in $\OO_E/a\OO_E$ to subtract a single fraction with denominator $a$ making all finite coordinates integral, and reduce the infinite part modulo the lattice $\OO_E$. For $N_D$ multiply successively on the left by rational root elements in increasing height to put each coordinate in this compact set.

Earlier coordinates are unchanged. Conjugation gives compact representatives for any $N$. Give the quotient in \eqref{eq:cuspaux} its invariant probability measure.

The constant term defines a continuous map from $L^2([G])$ to $L^2_{\rm loc}(G(\A))$. For a compact set $A$ in the latter group and a compact set $C$ of unipotent representatives, Cauchy--Schwarz on the unipotent quotient and left invariance bound the integral over $A$ of the squared absolute constant term by
\[
              \int_{CA}|\phi(x)|^2\,dx
                  \ll_{C,A}\|\phi\|_{L^2([G])}^2 .
\]
For the first inequality take a measurable section into $C$, enlarging $C$ if necessary by finitely many compact neighbourhoods with local sections. For the second use Haar descent and the finite multiplicity bound $\#(G(E)\cap(CA)(CA)^{-1})$. This argument applies to the absolute integrand, so the constant term exists almost everywhere and is independent of representatives. Its kernel is closed and stable under right translation.

\proofstep{The auxiliary place}
If there are no roots take $J_w=K_w$ and $\eta=1$. Otherwise put $L=E_w$, let $\mathfrak o$ be its valuation ring, $\pi$ a uniformizer and $k$ the residue field. In $K_w$ put
\[
 K(r)=\ker\bigl(\mathcal G(\mathfrak o)\to\mathcal G(\mathfrak o/\pi^r)\bigr),
 \quad I=\operatorname{red}^{-1}(B(k)),\quad
 J_w=\operatorname{red}^{-1}(U(k)).
\]
Thus $I=T(\mathfrak o)J_w$ and $J_w=U(\mathfrak o)K(1)$ by lifting the torus and root coordinates. In each irreducible component $a$ choose a positive root $\theta_a$ of maximum height. Its expansion has positive coefficient at every simple root of that component: otherwise, at a missing vertex adjacent to its support the pairing with the simple coroot is negative, and reflection there would increase the height.

We use the simple affine root coordinates of the affine generic characters of Gross and Reeder, as described by Kaletha \cite[\S2, p.~5, with the attribution to Gross and Reeder, \S9.2]{KalethaWild}. There the group is split semisimple simply connected and the residue characteristic is prime to the Coxeter number. We give the coordinate argument for the present reductive group in every residue characteristic. No assertion about irreducibility of a compact induction will be needed.

The open cell gives
\[
              K(1)/K(2)\simeq\operatorname{Lie}(\mathcal G_k)(k)
\]
additively and compatibly with conjugation by $K_w$ acting on the right side through reduction. Indeed every point reducing to $1$ lies in the cell. Modulo $\pi^2$ take the coordinates of the root factors and the differences from $1$ of the torus coordinates, all divided by $\pi$ and reduced into $k$. Each possible list lifts. The linear terms of multiplication at $(1,1)$ are addition, those of conjugation are the adjoint action, and all quadratic errors vanish modulo $\pi^2$.

For $u\in U(\mathfrak o)$ write $u_\alpha$ for its ordered coordinate reduced modulo $\pi$ and for $h\in K(1)$ write $X_\beta(h)$ for the $\beta$-coordinate just described. Take a nontrivial additive character $\psi$ of $k$, for instance by using a nonzero linear functional to the prime field. Put
\[
        \eta(uh)=
           \psi\left(\sum_{\alpha\in\Delta}u_\alpha+
                     \sum_a X_{-\theta_a}(h)\right).
\]
The first sum is additive on $U(\mathfrak o)$ by the height calculation. The second is invariant under conjugation by $U(\mathfrak o)$: by equivariance of the polynomial adjoint action in the root parameter, conjugation by a positive root element sends weight $\beta$ to $\beta$ plus weights $\beta+j\alpha$, $j>0$ (torus directions having weight zero).

No term of positive degree can give $-\theta_a$, by maximal height and the separation of the components. Both sums vanish on the overlap $U(\mathfrak o)\cap K(1)$, where the linearized coordinates are all positive root coordinates. Thus the formula defines a character of $J_w$, trivial on $K(2)$. Conjugating this character by any element of $I$ scales the displayed coordinates by nonzero elements of $k$, since conjugation by $J_w$ fixes it and $T(\mathfrak o)$ acts by root units.

\proofstep{Every translated radical}
For $g_w\in G(L)$ we claim that
\begin{equation}\label{eq:radchar}
     \eta\big|_{J_w\cap g_w^{-1}N(L)g_w}\ne 1
\end{equation}
for every proper parabolic radical above. Absorb a rational conjugation in $g_w$ to take $N=N_D$. By Iwasawa in Section~\ref{sec:sat} and reduction of the compact factor using Bruhat over $k$ as in Proposition~\ref{prop:group},
\[
              g_w=b\,n_\sigma\,i,\qquad b\in B(L),\
              \sigma\in W,\quad i\in I .
\]
Here the left Borel factor modulo $\pi$ lifts inside $B(\mathfrak o)$ and the remaining right factor reduces into $B(k)$. The first factor normalizes $N_D$. Choose $\xi\in Y\otimes\Q$ with $\pair{\alpha}{\xi}=0$ for $\alpha\in D$ and $\pair{\alpha}{\xi}=1$ for $\alpha\in\Delta\setminus D$, possible by independence. Then $n_\sigma^{-1}N_D n_\sigma$ contains precisely the root groups with positive pairing against $\sigma^{-1}\xi$.
At least one of the roots
\[
                  \Delta\ \cup\ \{-\theta_a:a\}
\]
has such a pairing. Otherwise $\pair{\alpha}{\sigma^{-1}\xi}\le0$ for $\alpha\in\Delta$ and $\pair{\theta_a}{\sigma^{-1}\xi}\ge0$ for all $a$; as each $\theta_a$ is a strictly positive combination of the simple roots of its component, all these pairings vanish, contradicting the noncentrality of $\xi$. For a selected simple root use its subgroup with parameters in $\mathfrak o$, and for $-\theta_a$ use parameters in $\pi\mathfrak o$. These subgroups lie in $J_w$ and the selected coordinate runs through $k$.

Conjugating by $i^{-1}$ keeps the subgroup in $J_w$ and preserves nontriviality of the character as observed above. This proves \eqref{eq:radchar}.

For any smooth $\phi$ satisfying the $J_w$-character relation pointwise, fix $g\in G(\A)$ and take $n_0\in N(\A)$ supported at $w$ with $j=g^{-1}n_0g\in J_w$ and $\eta(j)\ne1$. Right translation of the variable of integration by $n_0$ in \eqref{eq:cuspaux} replaces $\phi(ng)$ by $\phi(ngj)=\eta(j)\phi(ng)$, so the integral vanishes. This proves the cusp condition, including at all translates, for the smooth vectors to be used below.

\proofstep{Transferring a finite list}
Fix finitely many local double cosets at finite places $u\ne w$, and a tolerance $\epsilon>0$. At each such place choose the compactly supported right $K_u$-invariant function $H_u$ in the local part of the proof of Theorem~\ref{th:unit}, using right translation before inversion. Normalize it to norm one with each relative error below $\epsilon$. At $w$ use the extension by zero of $\eta$ on $J_w$, and at the remaining finite places use $\one_{K_u}$.

The product $H_f$ of these factors is smooth, nonzero and compactly supported on $G(\A_f)$. For each selected double coset its relative error on this product is the local relative error by product integration. Every function so obtained, and each right translate by a representative of a selected double coset, has support inside a common compact open set $C_f$.

Choose a relatively compact open neighbourhood $V$ of $1$ in $G(E\otimes_\Q\R)$ such that
\[
              (VV^{-1}\times C_f C_f^{-1})\cap G(E)=\{1\}.
\]
(Starting from compact closure leaves finitely many rational elements to exclude, and only $1$ has trivial archimedean component.) For a nonzero smooth function $b$ supported in a compact subset of $V$ put
\[
       P_b(g)=\sum_{\gamma\in G(E)}
                 (b\otimes H_f)(\gamma g).
\]
This sum is locally finite, the same formula with the translated function gives every required right translate, and every such function is supported in the common injective chart $V\times C_f$.
Thus for $H'$ any linear combination of $H_f$ and these translates, periodization of $b\otimes H'$ has squared norm
\[
                   c\,\|b\|_2^2\|H'\|_2^2
\]
by Haar descent, with the same $c>0$ for all these functions. This applies in particular to every error and to the original function. The right character relation at $w$ and all right compact invariances away from $w$ hold for $P_b$ pointwise by the defining formula. Thus $P_b$ is cuspidal, and dividing by its norm gives the required simultaneous estimates.

There are countably many double cosets, by second countability and openness of the compact subgroups. Exhaust them by finite lists and take $\epsilon\to0$. If $\dim G>0$, at each step the admissible $b$, together with $0$, form an infinite-dimensional space (bumps with disjoint supports inside $V$). The norm identity makes $b\mapsto P_b$ injective, so orthogonality to the finitely many previously chosen vectors can be imposed before normalization. For the trivial group the constant unit vector suffices.
\end{proof}

The character and its kernel at $w$ were chosen before the parameters. The common approximate occurrence gives no individual cuspidal eigenform with specified eigenvalues. For groups with noncompact split centre, the proof uses square integrability on the full quotient throughout.

\subsubsection{What temperedness detects}\label{sec:temp}

\sectionopening{Here we use the Satake normalization of Section~\ref{sec:haar} to characterize temperedness by the condition $z\in\Hom(Y,\T)$.}

Call a cyclic spherical unitary representation tempered if each diagonal coefficient can be approximated uniformly on compact sets by finite sums of diagonal coefficients of the regular representation. Here the cyclic unit vector is $K$-fixed and an eigenvector of all the $T_L$. We prove that the representation is tempered if and only if $z\in\Hom(Y,\T)$ for its character $a_L(z)$.

For $z\in\Hom(Y,\T)$ use the preceding local packets. Average their diagonal coefficients over $K$ on both sides; this leaves the coefficient of the cyclic vector unchanged, since that vector is right $K$-invariant. On $KxK$ their common value tends to $a_x(z)/\#(KxK/K)$, exactly the coefficient of the cyclic vector. Compact sets meet only finitely many double cosets, so the convergence is uniform on each compact set.

Finite linear combinations of translates then give the required approximations on an enlarged compact set, and norm approximation gives all vectors.

Conversely, if the representation is tempered, the same averaging gives $|a_L(z)|\le\|T_L\|$, the norm on the regular $K$-fixed space: average the approximating coefficients over $K$ on both sides on a compact bi-$K$ set containing the support and $K$. The vectors are replaced by their $K$-projections, and the sum of the squared norms tends to one by evaluation at $1$.

We give the norm bound from Macdonald's formula \cite{Macdonald71}, in the normalization of \cite[Theorem 5.6.1, p.~15]{HKP}. For dominant $\mu$, put $L_\mu=\one_{Kt_\mu K}$ and $W_\mu(t)=\sum_{w\mu=\mu}t^{\ell(w)}$ with Weyl length $\ell$. On the unit torus $\mathcal T=\Hom(Y,\T)$ one has
\[
 a_{L_\mu}=\frac{q^{\pair{\rho}{\mu}}}{W_\mu(q^{-1})}
 \sum_{w\in W}w(z^\mu c_-),\qquad
 c_\pm(z)=\prod_{\alpha>0}
 \frac{1-q^{-1}z^{\pm\alpha^\vee}}{1-z^{\pm\alpha^\vee}} .
\]
The expression extends across apparent poles. The density
$d\nu=\frac{W_0(q^{-1})}{|W|}|c_-|^{-2}dz$ for probability Haar $dz$ is invariant and has full support. Integrate the formula against it. Each summand $w(z^\mu c_-)|c_-|^{-2}=w(z^\mu/c_+)$ is smooth on the unit torus, so the summands may be integrated separately; after Weyl substitution each reduces to the constant coefficient of $z^\mu/c_+$. The absolutely convergent geometric expansions have exponents $\mu$ plus sums of positive coroots.

Pairing with $\rho$ shows that only $\mu=0$ and zero added exponent can contribute, since $\pair{\alpha}{\mu}\ge0$ for $\alpha>0$ and dominant $\mu$, and $\rho=\frac12\sum_{\alpha>0}\alpha$. The constant is then one. As the $L_\mu$ form a basis \cite[\S4.3, p.~11]{HKP}, we have $\int a_L\,d\nu=L(1)$. Applying this to $L^**L$ gives an isometry on bi-$K$ functions.

Let $A=T_L^*T_L$ on the left regular $K$-fixed space and $M=\max_{\mathcal T}|a_L|$. The isometry gives $\|A^n\one_K\|\le M^{2n}$. Right translations commute with $A$ and the translates of $\one_K$ span a dense subspace. Thus $\|A^n u\|\le C_u M^{2n}$ on that subspace. Iterating Cauchy--Schwarz on $\langle A^{2j}u,u\rangle$ gives $\|Au\|\le M^2\|u\|$ there and then everywhere.

For any $\mu$ use the invariant polynomials $\sum_{w\in W} z^{n w\mu}$, $n\ge1$. At the given character $\bigl|\sum_{w\in W}z^{nw\mu}\bigr|\le|W|$. If some $|z^{w\mu}|>1$, the generating function
\[
             \sum_{w\in W}\frac{t z^{w\mu}}{1-t z^{w\mu}}
\]
has an uncancelled pole in $|t|<1$, since equal terms add, contradicting bounded coefficients. Replacing $\mu$ by $-\mu$ gives $|z^\mu|=1$.

For a split group, invertibility of $A$ gives $[Y:Y_0+\sum_i\Z c_i]<\infty$. Under the central condition and $|z^{c_i}|=1$, the map $\mu\mapsto\log|z^\mu|$ therefore factors through a finite group and vanishes. Thus a nonzero neutral element in \eqref{eq:triple} gives a nontempered parameter. This argument applies to spherical representations and makes no assertion for general Iwahori-fixed vectors.

\subsection{A finite criterion for Arthur form}\label{sec:polar}

\sectionopening{In this subsection, we give finite algebraic criteria for the existence of the triple in Section~\ref{sec:question}.}

In this subsection $B=A^{\mathsf t}$, and $L,H,E_i,F_i,H_i$ are the algebra, Cartan and generators of Section~\ref{sec:lie} for this matrix. To separate the two tori we temporarily write $z$ for the tuple of \emph{simple coroot values}, and $g$ for the full diagonal parameter in the example of $\GL_n$.

\subsubsection{A bracket equation}

\sectionopening{Here we recover the semisimple element from the absolute values of the parameters and reduce the remaining conditions of Section~\ref{sec:question} to a bracket equation.}

Let \(q>1\), \(z=(z_i)\in(\C^\times)^I\) and \(b=\sqrt q\). Write
\[
 d_i=\log_b |z_i|,\quad u_i=z_i/|z_i|,\quad
 h_z=\sum_j a_jH_j,\qquad a=B^{-1}d.
\]
Initially \(d_i\in\R\). Since degrees add under brackets, on \(L_m\) we have
\[
 T_z=z^m,\qquad s=T_u=u^m,\qquad \ad h_z=\sum_i m_i d_i=\log_b|z^m|,
 \qquad z^m=\prod_i z_i^{m_i}.
\]
As \(q=b^2\), \(\ker(T_z-q^{\pm1})=\ker(s-1)\cap\ker(\ad h_z\mp2)\), even when several degrees have the same eigenvalue.

\textbf{Criterion.} Arthur form is equivalent to
\[
 \exists e\in L:\quad T_z e=q e,\qquad h_z\in[e,L]. 
\]
Indeed \(|z_i|\) forces \(d_i=\log_b|z_i|\), hence \(u_i\), and \(h=h_z\) by invertibility of \(B\); generation forces \(s=T_u\). The bracket requirements imply the displayed criterion. Conversely take \(y\) with \([e,y]=h_z\) and project \(y\) onto the \(q^{-1}\)-eigenspace of \(T_z\), obtaining \(f\).

Since \(\ad e\) multiplies \(T_z\)-eigenvalues by \(q\) and \(T_zh_z=h_z\), \([e,f]=h_z\); the height and phase conditions follow. Applying the string argument to \(E_i\) in the adjoint representation of this triple gives \(d_i\in\Z\). If \(h_z=0\) the relations force \(e=f=0\); every tempered tuple has this solution. The zero triple is permitted by the equations, even though each simple basis triple is required to be nonzero.

The criterion is Weyl-invariant: conjugating \(T_z\) by \(n_i\) precomposes its character on the degree lattice with the corresponding reflection, the transformed neutral element is \(n_i h_z\) by uniqueness, and one applies the automorphism \(n_i\) to the displayed criterion. For a dominant tuple (\(d_i\ge0\) for all \(i\)), \(d_i\in\{0,1,2\}\).

Indeed if \(d_i>2\), all homogeneous degrees of \(f\) are negative, its height being \(-2\). Every degree in \([f,E_i]\) then has coordinate sum at most zero and height \(d_i-2>0\), impossible by signed support. Thus \([f,E_i]=0\), contradicting the lowest-vector argument. This bound requires dominance and is only necessary. For example in rank one the value $d_1=1$ cannot occur.

For any nonempty finite Cartan matrix, \(z_i=q\) for all \(i\) is an allowed nontempered tuple. Put \(d_i=2\), \(a=B^{-1}d\), \(e=\sum_i E_i\), \(f=\sum_i a_i F_i\). The required brackets follow from the defining relations, with \(s=1\). The tuple \(q^{-1}\) in every coordinate is also allowed by swapping \(e,f\) and negating the neutral element.

In the Chevalley case the first tuple gives $f_z=1$ in \eqref{eq:wave}, so the constant unit vector realizes it on the probability quotient.

\subsubsection{The exact strings in type A}\label{sec:strings}

\sectionopening{Here we describe the parameters of Arthur form for the general linear groups of Section~\ref{sec:models} as unions of strings with unitary centres.}

For \(\mathrm{GL}_n\), take \(\alpha_i=\alpha_i^\vee=e_i-e_{i+1}\), so \(B=A\) is the tridiagonal Cartan matrix of type \(A_{n-1}\), \(z_i=g_i/g_{i+1}\), and the central condition of Question~\ref{q:global} reads \(|\prod g_i|=1\). In the dual algebra take \(L=\mathfrak{sl}_n\) with \(E_i=E_{i,i+1}\), \(F_i=E_{i+1,i}\), and \(H_i=E_{ii}-E_{i+1,i+1}\).

Here \(E_{ij}\) denotes a matrix unit. The defining relations follow by multiplication, and the generators span the Lie algebra under brackets: \([E_{ij},E_{jk}]=E_{ik}\) for distinct \(i,j,k\) produces every off-diagonal matrix unit from the \(E_i,F_i\), and the independent \(H_i\) span the trace-zero diagonals. By Section~\ref{sec:lie}, any two based Lie algebras of this matrix are isomorphic compatibly with the generators, so the calculation applies to every based Lie algebra in the quantifier of Definition~\ref{def:Arthur}.

The central condition makes \(h_z=\operatorname{diag}(t_j)\) with \(t_j=\log_b|g_j|\) trace zero, since \(d_i=t_i-t_{i+1}\). The phase automorphism is conjugation by \(U=\operatorname{diag}(g_j/|g_j|)\). Thus the exact assertion is that the multiset of the \(g_j\) is a disjoint union of strings
\[
             u b^m,\ u b^{m-2},\ldots,\ u b^{-m}
                \qquad(m\ge0\text{ integral},\ |u|=1). 
\]
For necessity, decompose the defining representation into the eigenspaces of \(U\). Each is invariant under the triple, since \(UeU^{-1}=e\), \(UfU^{-1}=f\) and \(Uh_z=h_zU\). On a nonzero such space choose an eigenvector \(v\) of greatest height; \(ev=0\) since \([h,e]=2e\). By the string argument in Section~\ref{sec:lie} the height \(m\) is a nonnegative integer and \(v,fv,\ldots,f^m v\) are independent with the indicated distinct heights.

Their span is invariant under the triple. On the quotient the height operator is still diagonalizable with the remaining multiplicities, since the span is a sum of subspaces of height eigenspaces; induction on dimension, for each phase, gives the strings. No splitting theorem is used.

Conversely, for one such string with basis \(v_0,\ldots,v_m\), set
\[
 h v_j=(m-2j)v_j,\quad f v_j=v_{j+1},\quad
 e v_j=j(m-j+1)v_{j-1},
\]
with \(v_{-1}=v_{m+1}=0\). Direct substitution gives \([e,f]v_j=((j+1)(m-j)-j(m-j+1))v_j=(m-2j)v_j\), and the two remaining brackets follow from the height shifts. All three operators have trace zero on each string. Their direct sum has the prescribed diagonal \(h_z\) and commutes with \(U\), giving Arthur form after restoring the original order.

Indeed conjugation by a permutation matrix is an automorphism of \(\mathfrak{sl}_n\) preserving the diagonal subalgebra. It carries the block-diagonal triple to a triple with \(h=\operatorname{diag}(t_j)\) in the original order that commutes with \(U\), and Definition~\ref{def:Arthur} asks only that \(h\) be diagonal. All strings have determinant of unit modulus, so the central condition also follows. The case \(n=1\) reduces to the single unitary torus coordinate.

For the simple-coordinate tuple alone in type A, solve \(g_i/g_{i+1}=z_i\) recursively and multiply all \(g_i\) by a common positive scalar so that \(\prod|g_i|=1\). The remaining common phase does not affect the displayed strings.

\begin{lemma}\label{lem:strings}
Let \((z_1,\ldots,z_{n-1})\in(\C^\times)^{n-1}\) be simple coordinates of type \(A_{n-1}\), and let \(\beta\in(\C^\times)^n\) satisfy \(z_i=\beta_i/\beta_{i+1}\) and \(\prod_j|\beta_j|=1\). Then \((z_i)\) has Arthur form if and only if the multiset of the \(\beta_j\) is a disjoint union of strings \(u b^m,u b^{m-2},\ldots,u b^{-m}\) with integers \(m\ge0\) and \(|u|=1\), in any order.
\end{lemma}

\begin{proof}
This is the preceding discussion, applied to \(g=\beta\).
\end{proof}

 In particular a positive exponent \(d_i\) in a non-dominant ordering can exceed 2. In type \(A_2\), ordering the string as \((q,q^{-1},1)\) gives \((d_1,d_2)=(4,-2)\), while the dominant ordering gives \((2,2)\). The proposed exponents \((1,0)\) in the dominant ordering give heights \((2/3,-1/3,-1/3)\), which cannot form strings. These examples rule out both a coordinate bound before Weyl conjugation and the converse based solely on the condition \(d_i\in\{0,1,2\}\).

\subsubsection{Exterior powers without a self-duality hypothesis}

\sectionopening{Here we characterize Arthur form by nilpotence orders on exterior powers of a graded module for the dual algebra of Section~\ref{sec:models}.}

Let \(B=A^{\mathsf t}\). In a finite-dimensional complex space \(V\) with basis indexed by \(a\), suppose given degrees \(\mu_a\in\Z^I\) and matrices \(E'_i,F'_i\) of degrees \(\epsilon_i,-\epsilon_i\) with
\[
  [E'_i,F'_j]=\delta_{ij}H'_i,\qquad
  H'_i=\operatorname{diag}_a\left(\sum_j A_{ij}\mu_{a,j}\right).
\]
Then \([H'_j,E'_i]=A_{ji}E'_i=B_{ij}E'_i\) and \([H'_j,F'_i]=-B_{ij}F'_i\). Thus the graph argument gives an action \(\pi:L\to\operatorname{End}(V)\). Suppose \(E'_i\ne0\) for every \(i\). The adjoint module is an example by Section~\ref{sec:lie}, with a basis respecting the grading. For that example the support is paired by the reflection group or by the automorphism \(E_i\leftrightarrow F_i,H_i\mapsto-H_i\) from the graph argument. The proof works for any such module, including ones whose weight multisets lack negation symmetry.

\paragraph{A smaller faithful example.}
In the construction of Section~\ref{sec:models} for $B=A^{\mathsf t}$, retain the zero vectors $z_j$ and those $v_\lambda$ whose small weight is a root. This is a submodule. Each arrow between nonzero weights is a simple reflection, and mixed arrows join zero to a simple root. Assign degree $\mu$ to $\lambda=A\mu$ in column notation. The retained degrees are integral since the weights are in the root lattice.

In each connected component the small roots are exactly the shortest roots. Those of least length are small by Cauchy--Schwarz, with equality in the relevant inequality only for the same root. Their span is reflection invariant. A simple root nonorthogonal to that span lies in the span by taking a reflection difference, and connectedness propagates this to all simple roots in the component.

For a longer root $\alpha$ take a shortest $\beta$ with $(\alpha,\beta)>0$. Then $m_\beta(\alpha)>m_\alpha(\beta)\ge1$, so $m_\beta(\alpha)\ge2$ by integrality and $\alpha$ is not small. The spanning assertion ensures $H'_i\ne0$ at each node and hence $E'_i\ne0$. Orthogonalizing within weight spaces for the positive Gram form gives $(E'_i)^*=F'_i$. These adjoint relations persist on tensor powers.

Put \(K(x,y)=\tr(\pi(x)\pi(y))\). Cyclicity of trace gives symmetry and invariance. For \(h=\sum_i c_iH_i\) put \(\bar h=\sum_i\overline{c_i}H_i\). Then
\[
 K(h,\bar h)=\sum_a|\pi(h)_{aa}|^2 .
\]
If this vanishes, \(\pi(h)=0\), so \(0=[\pi(h),E'_i]=(Bc)_i E'_i\) for all \(i\). Since \(E'_i\ne0\) and \(B\) is invertible, \(h=0\).

The radical of \(K\) is an ideal missing \(H\), hence zero by Section~\ref{sec:lie}. In particular \(\ker\pi=0\).

Use the notation
\[
 D_z=\operatorname{diag}_a(z^{\mu_a}),\qquad
 w_a=\log_b|z^{\mu_a}|,\qquad
 \mathfrak n_z=\ker(T_z-q).
\]
Then \(\pi(h_z)=\operatorname{diag}(w_a)\), and \(\pi(T_zx)=D_z\pi(x)D_z^{-1}\) by the prescribed generator shifts. In particular \(e\in\mathfrak n_z\) raises heights by exactly two wherever it acts nontrivially. This remains true for exterior and tensor powers with the derived Lie action (sum over tensor factors) and the ordinary multiplicative action of \(D_z\). For each such representation \(W\), the solutions inside the generated Lie algebra of the matrix equation
\[
 D_{z,W} X=q X D_{z,W}
\]
are precisely \(\pi_W(\mathfrak n_z)\), even if the action has a kernel: lift \(X\) to \(L\), decompose the lift into \(T_z\)-eigenspaces and retain the eigenvalue \(q\). All other components have zero image by independence of the eigenspaces for conjugation by \(D_{z,W}\).

Sort the $w_a$ as $w_1\geq\cdots\geq w_m$, and write $S_j=w_1+\cdots+w_j$. Then $S_0=S_m=0$, since $h_z$ is a linear combination of brackets. Put
\[
 \ell_j=\max_{x\in\mathfrak n_z}\max\{k\geq0:\pi_{\Lambda^j V}(x)^k\ne0\}.
\]
Here $\pi_{\Lambda^jV}(x)^k$ is the $k$-th power of the derived action, each factor raising height by two, not $\Lambda^j$ of the endomorphism $x$; the maxima are finite, and $k=0$ is allowed. A \emph{strict cut} is a $j$ with $w_j>w_{j+1}$.

\begin{theorem}[Exterior-power criterion]\label{th:exterior}
Let $V$ be a module as above, with integral degrees $\mu_a\in\Z^I$ and $E'_i\ne0$ for every $i$. The following conditions are equivalent.
\begin{enumerate}[label=(\roman*)]
\item The tuple $z$ has Arthur form.
\item $S_j\leq\ell_j$ at every strict cut.
\item At each strict cut there are unbounded positive integers $d$ for which
\[
      |\tr(\Lambda^j(D_z^d))|\le C_j b^{d\ell_j},
\]
with $C_j$ independent of $d$.
\item The same estimate holds for all $j,d\geq1$ with $j\le m$ and $C_j=\binom mj$.
\end{enumerate}
When they hold, $\ell_j=S_j$ for every $j$. The lengths can be calculated with a single generic element of $\mathfrak n_z$.
\end{theorem}
\begin{proof}
If a triple exists, a top vector $v\in\Lambda^jV$ satisfies $ev=0$ and $h_zv=S_jv$. By the string calculation $S_j$ is a nonnegative integer and $e^{S_j}f^{S_j}v=(S_j!)^2v$. Thus $\ell_j\ge S_j$. All the eigenvalues of $\Lambda^j D_z$ have absolute value at most $b^{S_j}$, giving (iv), hence (iii). At a strict cut the top eigenspace of the height operator in $\Lambda^j V$ is the determinant line of the sum of the top $j$ weight spaces counted with multiplicity, so $\Lambda^jD_z$ has a unique, simple eigenvalue $\gamma$ of maximal modulus $|\gamma|=b^{S_j}$, and $\tr(\Lambda^j(D_z^d))/\gamma^d\to1$ as $d\to\infty$. Thus (iii) implies (ii), even if $C_j$ is replaced by a subexponential factor.

Now assume (ii). The top and bottom heights are $S_j$ and $-S_{m-j}$, so
\[
      2\ell_j\le S_j+S_{m-j}.
\]
At each strict cut (ii) gives $2S_j\le2\ell_j\le S_j+S_{m-j}$, i.e.\ $S_j\le S_{m-j}$. Interpolate $S_j$ linearly between the integers. The polygon is linear between consecutive strict cuts including endpoints, and its reflection is concave. Thus $S_j\le S_{m-j}$ throughout. Reflecting back gives equality everywhere and $w_i=-w_{m+1-i}$. At each strict cut the two extreme spaces are lines and $\ell_j=S_j$. The argument includes the case of no strict cuts, when all heights are zero.

For each $j$ some entry $p_j$ of $\pi_{\Lambda^j V}(x)^{\ell_j}$ is a nonzero polynomial on $\mathfrak n_z$; choose $e\in\mathfrak n_z$ with $\prod_jp_j(e)\ne0$ (a nonzero complex polynomial has a nonzero value). At a strict cut the indicated power maps the bottom line onto the top line, since raising height by $2S_j$ kills every weight vector of height $>-S_j$.

Here we grade endomorphisms by real height differences, so $\End(V)_t=\{Z:[\pi(h_z),Z]=tZ\}$. For any endomorphism $Z$ commuting with $\pi(e)$ and preserving the grading, the induced derivation commutes with that map. Its two scalars, the traces of $Z$ on the bottom and top $j$-dimensional sums, are equal. Subtracting successive identities, including the trivial endpoint identities, gives equal traces on each pair of opposite heights.

Consequently $\tr(\pi(h_z)Z)=0$. For general $Z$ commuting with $\pi(e)$, each homogeneous component commutes with it, by degree two. Only the degree-zero component contributes to the trace.

Apply this to $Z=\pi(y)$ for $[y,e]=0$. Invariance and nondegeneracy of the trace pairing proved above imply
\[
         [e,L]=(\ker\ad e)^\perp
\]
by inclusion and equality of dimensions. Thus $h_z\in[e,L]$, which proves (i) by the bracket equation. The first part of the proof gives the reverse inequality $\ell_j\ge S_j$ at all $j$, hence equality everywhere.
\end{proof}

\begin{corollary}\label{cor:amp}
At each strict cut it is enough to have, for arbitrarily large $N$, along an unbounded sequence of integers $d$ allowed to depend on $j,N$,
\begin{equation}\label{eq:amp}
      |\tr(\Lambda^j(D_z^d))|^N\le C_{j,N} b^{d(N\ell_j+r_N)},
      \qquad r_N/N\longrightarrow0 .
\end{equation}
\end{corollary}
\begin{proof}
Taking $d$-th roots along the sequence of $d$, the determinant line gives $NS_j\le N\ell_j+r_N$; divide by $N$ and use $r_N/N\to0$. The length on $(\Lambda^j V)^{\otimes N}$ is exactly $N\ell_j$. The sum over the $N$ tensor factors has vanishing higher powers by the multinomial formula. At that power a tensor of $N$ copies of a maximal-length vector gives one nonzero term with a nonzero multinomial coefficient.
\end{proof}

\begin{remark}[Closure and an obstruction to using only ordinary traces]\label{rem:closureobstruction}
In the adjoint module $\mathfrak n_z=\bigoplus_{\beta:\,z^\beta=q}L_\beta$. Near $z$ no new such line occurs, so lengths can only decrease. The Arthur locus is $\{z:S_j\le\ell_j\ \text{for every }j\}$ with continuous ordered sums $S_j$, hence closed. It is in fact a finite union of translates of compact subgroups. With $m=\dim L>0$, $S_1\le m-1$ bounds all $|d_i|$ by the presence of both simple signs.

There are finitely many integral choices. For each one, list the possible unions of the support of $e$ and the negative of the support of $f$ in a triple with that neutral element. Each such subset requires exactly the phase equations $u^\beta=1$ on that subset. The zero algebra has a single empty tuple.

For comparison, in the adjoint representation of $\PGL_4$ take the class of $\diag(s,-s,s^{-1},-s^{-1})$ with $s>1$ and $s^2<q$. No root has value $q$ and the heights are nonzero, so the bracket equation fails. Yet at every odd power the trace on trace-zero matrices is $-1$, since the trace on all matrices is the product of the two opposite power sums, both zero.

Every ordinary tensor power has trace of modulus one there. The fourth exterior power sees the product of the four largest moduli, $s^8$. This example concerns the algebraic implication only.
\end{remark}

\subsection{The rank-one operator}\label{sec:rankone}

\sectionopening{In this subsection, we express the spectral question of Section~\ref{sec:question} for $\SL_2$ in terms of one self-adjoint Hecke operator.}

Take $H=\SL_2$, $\Gamma=H(E)$ and now write $Y=\Gamma\backslash H(\A)$ for the inverted quotient. In this and the next subsection $\pi=\varpi$, $O=\OO$, $T_r=T_{t_r}$, $T=T_1$, and $n(b)$ is upper unitriangular with upper right entry $b$. We use $z$ for the single Chevalley coordinate, so that the exponent in \eqref{eq:wave} is $j$ on $t_j$.

\subsubsection{Counting the cosets}

\sectionopening{Here we enumerate the right cosets in $Kt_rK$ and evaluate the spherical sums of Section~\ref{sec:haar}.}

The positive semigroup of weight differences is \(2\Z_{>0}\), hence the unipotents in the definition are exactly the upper unitriangular matrices \(n(b)\). Over \(F=E_v\) with integers \(O\), right multiplication by \(K=\mathrm{SL}_2(O)\) carries any primitive vector in \(O^2\) to \((0,1)\) by completion. Applying this to the vector obtained from \((x_{21},x_{22})\) by dividing out the common power of \(\pi\) gives
\[
 x=n(b)t_j k,\quad t_j=\mathrm{diag}(\pi^j,\pi^{-j}),\quad
 f_z(x)=(z/q)^j .
\]
Since \(-j=\min\{\ord(x_{21}),\ord(x_{22})\}\), this prescription is independent of \(k\), \(b\), and the uniformizer. At fixed \(j\), \(n(b)t_jK=n(b')t_jK\iff b\equiv b'\bmod\pi^{2j}O\). For \(r\ge0\), \(Kt_rK=\{x:\min_{a,c}\ord(x_{ac})=-r\}\).

To see this, move a minimal entry into the upper left, make the unit part one by a diagonal integral matrix, then annul the two off-diagonal entries by integral elementary operations. Use the determinant to identify the remaining entry and the Weyl matrix to transpose positions.

For \(r\ge1\), representatives \(n(b)t_j\) thus have \(-r\le j\le r\), \(b\in\pi^{j-r}O/\pi^{2j}O\), and \(\mathrm{ord}(b)=j-r\) if \(-r<j<r\). Their multiplicities are
\[
 m_{r,j}=\begin{cases}q^{2r}&j=r,\\1&j=-r,\\(1-q^{-1})q^{r+j}&-r<j<r.\end{cases}
\]
Hence
\[
 D_r=(q+1)q^{2r-1},\quad
 \lambda_r(z)=q^r(z^r+z^{-r})+
      (q^r-q^{r-1})\sum_{j=-r+1}^{r-1}z^j .
\]
Here \(D_r=\#(Kt_rK/K)\), \(D_0=\lambda_0=1\), \(\lambda_1(z)=q(z+z^{-1})+q-1\) and \(\lambda_r(1)\ge q^r\). This is an eigencharacter: \(\sum_{yK\subset Kt_rK}f_z(xy)=\lambda_r(z)f_z(x)\) by Iwasawa decomposition of \(x\) and permutation of the cosets by its right compact factor. Right \(K\)-invariance of the wave and pointwise left \(K\)-invariance of the vectors make the choices of coset representatives irrelevant.

On \(H(\A)/H(E)\) the summands are \(\phi(y^{-1}\omega)\). Under inversion they become \(\phi^\vee(\Gamma g y)\) on \(Y\), with no additional inverse on the wave parameter.

\subsubsection{Tree identities and positivity}

\sectionopening{Here we use the tree of lattices to obtain the polynomial relations and lower bound for the operator studied in Section~\ref{sec:noncusp} (Lemma~\ref{ed:tree-polynomials}).}

Identify the vertices of the local tree with homothety classes of rank-two \(O\)-lattices, joining \([L]\) and \([L']\) when \(\pi L\subsetneq L'\subsetneq L\) for suitable representatives. Neighbors of \([L]\) correspond to lines in \(L/\pi L\), so there are \(q+1\). Relative to the base lattice \(L_0\), a vertex has unique representative \(L\subseteq L_0\) with \(L\not\subseteq\pi L_0\).

By the same elementary divisors calculation write \(L=Oe_1+\pi^s Oe_2\) in a basis of \(L_0\). If \(s>0\), the line of \(\pi^s e_2\) in \(L/\pi L\) yields after rescaling the unique neighbor at level \(s-1\). The other \(q\) lines have nonzero first coordinate and give level \(s+1\). This proves connectedness, absence of cycles and the distance formula.

The group \(\SL_2(F)\) acts transitively on the even vertices. Indeed if \(\det g=\pi^{2m}u\) with \(u\in O^\times\), then \(\pi^{-m}g\diag(u^{-1},1)\) represents the same vertex and has determinant one. An element fixing the base is \(a k\) with \(k\in\GL_2(O)\) and \(2\ord(a)=0\); hence \(\operatorname{Stab}_{\SL_2(F)}(L_0)=K\). By the Cartan decomposition \(Kt_rL_0\) is the sphere of radius \(2r\).

\begin{lemma}\label{ed:tree-polynomials}
On the $K$-fixed space of a unitary representation of $\SL_2(F)$ the operator $T$ is self-adjoint with spectrum in $[-q-1,q(q+1)]$. Each $T_r$ is a polynomial in $T$, determined by the formal identity
\[
 \sum_{r\geq0}T_r u^r=\frac{(1-u)(1+qu)}{1-(T-q+1)u+q^2u^2}.
\]
\end{lemma}
\begin{proof}
For any unitary representation \(\rho\), on its \(K\)-fixed subspace put \(T_r=\sum_{yK\subset Kt_rK}\rho(y)\). Then \(\|T_r\|\le D_r\) and \(T_r^*=T_r\), since it is \(D_r P_K\rho(t_r)P_K\) on that subspace and \(t_r^{-1}\in Kt_rK\). Compact averaging \(P_K\) can be replaced on these vectors by a finite sum over stabilizer cosets. For the adjacent odd vertex \(o'\), let \(J\) be its stabilizer, also conjugate to \(K\) by a determinant-\(\pi\) matrix.

With \(I=K\cap J\), \([K:I]=[J:I]=q+1\) by transitivity on neighboring lines. On \(K\)-fixed vectors the sum of \(\rho(kj)\) over \(K/I\) and \(J/I\) counts paths of length two from the base, hence
\[
       T+(q+1)I_{\rm op}=(q+1)^2 P_KP_JP_K\ \ge0 .
\]
Each of the \(q+1\) length-two paths going out and back contributes the identity, and every other endpoint arises once. Thus \(\mathrm{spec}(T)\subseteq[-q-1,q(q+1)]\). More generally counting two-step paths followed by a jump of distance \(2r\) gives
\[
 T^2=T_2+(q-1)T+q(q+1)I_{\rm op},\qquad
 TT_r=T_{r+1}+(q-1)T_r+q^2T_{r-1}\quad(r\ge2).
\]
For an endpoint at distance \(2r+2\) the path of length two is forced. For distance \(2r\) it agrees for one edge then departs in \(q-1\) ways. For distance \(2r-2>0\) its first edge avoids the geodesic and the second continues in \(q^2\) total ways. At the base there are \(q(q+1)\) choices. Write \(T_r=P_r(T)\) for the resulting polynomials. The same identities hold for the eigenvalues by the wave argument.

By the two recurrences,
\[
 \bigl(1-(T-q+1)u+q^2u^2\bigr)\sum_{r\geq0}T_ru^r=1+(q-1)u-qu^2=(1-u)(1+qu),
\]
which is the stated generating identity.
\end{proof}

\subsubsection{Exact translation of the spectrum}

\sectionopening{Here we show that the joint spectral condition of Section~\ref{sec:question} for $\SL_2$ is equivalent to spectral occurrence of $q(z+z^{-1})+q-1$ for $T$.}

Use the invariant measure of Definition~\ref{def:spec} on \(Y\). For a Borel representative \(u\) of a class in \(L^2(Y)^K\) put
\[
 u_K(y)=\int_K u(yk)\,dk,\qquad \vol(K)=1 ,
\]
setting \(u_K=0\) where the integral fails to converge absolutely. By Fubini and \(K\)-invariance of the class, \(u(yk)=u(y)\) for almost every \((y,k)\in Y\times K\). Thus \(u_K=u\) almost everywhere, and Haar invariance gives pointwise \(K\)-invariance even on the exceptional set.

This also applies to the split \(\sigma\)-finite measures. The single double coset of \(t_1\) forces \(\lambda=\lambda_1(z)\in\mathrm{spec}(T)\). Conversely, for real \(\lambda\in\mathrm{spec}(T)\), \(\inf_{\|u\|=1}\|(T-\lambda)u\|=0\), since otherwise \(T-\lambda\) would have closed range with orthogonal complement \(\ker(T-\lambda)=0\), hence a bounded inverse.

Writing \(P_r(X)-P_r(\lambda)=(X-\lambda)Q_r(X)\) gives
\[
 \|(T_r-P_r(\lambda))u\|\le\|Q_r(T)\|\,\|(T-\lambda)u\| .
\]
Taking a maximum over finitely many \(r\) gives simultaneous approximation. Replacing \(u\) by \(u_K\) preserves every \(L^2\) error.

The invariant probability measure is unique: lift any invariant probability on \(Y\) to a right invariant measure on \(H(\A)\) by counting over the discrete fibers of \(H(\A)\to Y\) (a compact set has uniformly bounded count in a fiber, by discreteness and compactness of its difference set); the lift is a nonzero Haar multiple, which forces uniqueness after normalization. With this convention,
\[
 z\in\Sigma_H(E,v)
 \ \Longleftrightarrow\
 q(z+z^{-1})+q-1\in\mathrm{spec}(T).
\]
Reality and the above operator bounds only force \(|z|=1\) or \(z\in[q^{-1},q]\). Write \(z=s e^{i\theta}\) with \(s>0\). Reality forces \((s-s^{-1})\sin\theta=0\) and a negative real \(z\ne-1\) would violate the lower bound. The upper bound gives \(s+s^{-1}\le q+q^{-1}\) in the positive case.

The dual Cartan matrix is again \((2)\). In rank one the generating triple \(E,H_0,F\) spans the Lie algebra since its span is closed under the bracket. If \(h\) lies in the Cartan, then \(h=aH_0\) and \(d=2a\). A nonzero triple needs \(\pm2\in\mathrm{spec}(\mathrm{ad}\,h)=\{0,\pm2a\}\), so \(a=\pm1\), and fixing both nonzero root vectors \(e,f\) forces the phase to be \(1\).

The triples \((H_0,E,F)\) and \((-H_0,F,E)\) realize the two signs with the identity automorphism. For the zero triple any unit phase acts by reciprocal scalars on \(E,F\), fixing \(H_0\). Thus the allowed set is exactly \(S^1\cup\{q,q^{-1}\}\), and the rank-one assertion is exactly
\[
 \mathrm{spec}(T)\subseteq[-q-1,3q-1]\cup\{q(q+1)\}.
\]
The normalized constant function realizes both endpoint parameters \(q^{\pm1}\), since \(T_r1=D_r1\) for all \(r\). Theorem~\ref{th:unit} realizes the entire unit circle.

\subsubsection{Two other rank-one normalizations}

\sectionopening{Here we compare the parameters of Section~\ref{sec:question} for the adjoint group and for $\GL_2$.}

For the adjoint rank-one datum $\alpha=1$, $c=2$, the relevant parameter is $g^2$ (in the Chevalley case $g$), so the exceptional torus values are $\pm\sqrt q,\pm1/\sqrt q$.

For \(\mathrm{GL}_2\) choose weights \(e_1,e_2\), root \(\alpha=e_1-e_2\) and coroot \(c=e_1^*-e_2^*\). The coefficient of the root in $\rho$ is $1/2$ and gives the wave \(g_1^i g_2^j q^{-(i-j)/2}\) on \(n(b)\mathrm{diag}(\pi^i,\pi^j)K_{\rm gl}\). For such a matrix \(x\), we have \(\min\{\ord(x_{21}),\ord(x_{22})\}=j\) and \(\ord(\det x)=i+j\). The cosets $yK_{\rm gl}$ for \(U=K_{\rm gl}\mathrm{diag}(\pi,1)K_{\rm gl}\) consist of \(q\) matrices \(\begin{pmatrix}\pi&b\\0&1\end{pmatrix}\) for \(b\bmod\pi O\) and one \(\mathrm{diag}(1,\pi)\). Hence the \(U\)- and central \(Z=\pi I\)-scalars are \(\sqrt q(g_1+g_2)\) and \(z=g_1g_2\). Unitarity forces \(|z|=1\). We have \(U^*=Z^{-1}U\) and \(U^*U=T+(q+1)I_{\rm op}\) by reversing an edge and counting length-two paths, or by enumerating index-\(q^2\) sublattices of \(O^2\). Each cyclic quotient gives one intermediate lattice and the scalar sublattice gives \(q+1\). The determinant-valuation-zero distance-two operator \(T\) has parameter \(g_1/g_2\). Every double coset operator is polynomial in \(U,Z,Z^{-1}\): elementary divisors reduce to \(\mathrm{diag}(\pi^m,1)\), and for its operator \(U_m\) (\(U_0=1\), \(U_1=U\)) the path count gives \(UU_m=U_{m+1}+c_mZU_{m-1}\) with \(c_1=q+1\) and \(c_m=q\) for \(m\ge2\). Thus joint approximate eigenvectors for \(U,Z\) suffice by boundedness. Choosing \(\eta^2=z\) gives \(w=g_1/\eta\), \(w^2=g_1/g_2\), and normalized scalar \(\sqrt q(w+w^{-1})\). Arthur allows the interval \([-2\sqrt q,2\sqrt q]\) and the isolated values \(\pm(q+1)\) at that central spectral value.

\subsubsection{Why local unitarity cannot prove the upper bound}

\sectionopening{Here we construct local unitary examples that violate the proposed adelic bound of Section~\ref{sec:question}.}

The following probability space realizes every point of the forbidden open interval $(3q-1,q(q+1))$.

Let $T$ be the $(q+1)$-regular tree of homothety classes of lattices in
$F^2$ for a local field $F$ of residue cardinality $q$, and fix the
standard vertex $o$. Take $q^{-1/2}<r<1$. On the tree define a centered
Gaussian process from independent real standard normals $Z_x$ by
$Y_o=Z_o$ and $Y_x=rY_{\mathrm{parent}(x)}+\sqrt{1-r^2}Z_x$. Then
$\mathbf E Y_x^2=1$ and, conditioning at a last common ancestor,
$\mathbf E Y_xY_y=r^{d(x,y)}$. Each finite joint law is determined by
its covariance, so the law on $\R^T$ is invariant under all tree
automorphisms. Use the left action $(g\omega)_x=\omega_{g^{-1}x}$, so
the unitary action by pullback sends the coordinate $Y_x$ to $Y_{gx}$.

Put $U_m=\#\{x:d(o,x)=m\}^{-1}\sum_{d(o,x)=m}Y_x$. Then
$r^{-m}U_m$ starts at $Y_o$ and has independent centered increments of
variances

\[
\frac{(1-r^2)r^{-2m}}{(q+1)q^{m-1}}\qquad(m\ge1).
\]

Their square roots are summable since $r^{-2}<q$, hence the series converges absolutely
almost surely by Tonelli and in $L^2$ by the triangle inequality. Its
limit $w$ is nonzero by orthogonality of the increments to $Y_o$, and
has a pointwise vertex-stabilizer-invariant representative by setting
it to zero where convergence fails.

Let $A$ be the sum of $q+1$ translations in the full tree automorphism group sending $o$ to each neighbor.
Counting spheres around these neighbors gives
$AU_m=qU_{m+1}+U_{m-1}$ for $m\ge1$. Thus
$Aw=(qr+r^{-1})w$. The group $\mathrm{SL}_2(F)$ has even-distance
orbit, and its distance-two sum on these vectors is
$T_1=A^2-(q+1)I$. Indeed, each nonreturning length-two path gives one
even vertex. Replacing a chosen translate by any other sending $o$ to
this vertex has the same action on $w$. Hence

\[
T_1 w=\bigl(q(g+g^{-1})+q-1\bigr)w,\qquad g=qr^2\in(1,q).
\]

Since every $T_r$ is a polynomial in $T_1$, all the prescribed local sums agree on $w/\|w\|$. This example has neither the specified quotient nor a claimed automorphic occurrence.

\subsection{The noncuspidal spectrum of \texorpdfstring{$\SL_2$}{SL2}}\label{sec:noncusp}

\sectionopening{In this subsection, we determine the spectrum of the operator of Section~\ref{sec:rankone} on the orthogonal complement of the cusp forms.}

Write $D=[E:\Q]$ and $N$ for the upper unipotent subgroup of $H$. In this subsection $F,G$ in subscripts or function arguments denote test functions on the space of adelic vectors defined below. Use the Haar normalization described below. A vector on $Y$ is cuspidal if
\[
            \int_{N(E)\backslash N(\A)}\phi(ng)\,dn=0
               \qquad\text{for almost all }g .
\]
This is a local $L^2$ condition by Fubini and compactness of $\A/E$. Take the representative $C\phi(g)$ of this integral defined to be zero when it is not absolutely integrable. By translation $C\phi(ng)=C\phi(g)$ for all $n\in N(\A)$. Disintegration along \(N(\A)\) therefore identifies this condition with vanishing almost everywhere on \(N(\A)\backslash H(\A)\).

Equivalently Iwasawa integration of $C\phi(n(b)t(a)k)=C\phi(t(a)k)$ gives vanishing for almost every $(a,k)$. There is one rational type of proper parabolic since every rational line can be completed to a determinant-one basis.

\begin{theorem}\label{th:noncusp}
Let $\mathcal U$ denote the orthogonal complement of the cuspidal space. Then
\[
 \Spc(T\mid\mathcal U^K\ominus\C 1)=[-q-1,3q-1],\qquad
 \Spc(T\mid\mathcal U^K)=[-q-1,3q-1]\cup\{q(q+1)\}.
\]
\end{theorem}
We prove the upper estimate directly. The main cancellation is a product of two integrals over the space of vectors in a sum over nonzero determinants.

\subsubsection{Test vectors and unfolding}

\sectionopening{Here we unfold inner products of incomplete Eisenstein series to estimate the Hecke coefficients of Section~\ref{sec:rankone}.}

Identify \(N(\A)\backslash H(\A)\) with the restricted product \(V\) of the nonzero local vectors \(E_w^2\setminus\{0\}\) relative to primitive integral vectors. The map is \(g\mapsto(g_{21},g_{22})\). For any primitive pair \((c,d)\) over a valuation ring there exist integral \(a,b\) with \(ad-bc=1\), so there is no extra restriction.

Use finite sums of factorable functions \(F\) which are smooth and compactly supported on the punctured planes at infinity, locally constant with compact support on the punctured planes at finite places, and equal to the characteristic function of the primitive vectors at every place outside a finite set. Write
\[
 \theta_F(g)=\sum_{0\ne x\in E^2}F(xg).
\]
These functions are compactly supported on \(Y\). Indeed \(N(E)\backslash H(\A)\to V\) has compact fiber \(N(E)\backslash N(\A)\) and local sections on bounded coordinate charts, with compact integral completions outside the finitely many exceptional places; so the preimage of a compact subset of \(V\) is compact, as is its image in \(Y\), and the sum is locally finite by discreteness of \(\Gamma\), or by discreteness of \(E^2\) in \(\A^2\) and compactness of the support of \(F\).

Unfolding against \(\phi\) integrates \(F\) against its constant term. The constant term is locally integrable: for compact $\Omega\subset V$ the preimage is compact and maps to $Y$ with bounded multiplicity, so $\int_\Omega|C\phi|\le C_\Omega\|\phi\|_2$ by Cauchy--Schwarz. Factorable test functions separate these locally integrable functions by approximation on compact charts.

Thus the closed span \(\mathcal U\) of the \(\theta_F\) equals the orthogonal complement of the cuspidal subspace. The constant vector belongs to \(\mathcal U\): the orthogonal projection of \(1\) to this invariant space is invariant, hence constant by transitivity and Fubini, and nonzero by pairing with \(\theta_F\) for a positive \(F\). Averaging test functions over \(K\) gives a dense set in \(\mathcal U^K\).

Normalize additive finite-place Haar measure by \(\mathrm{vol}(\mathcal O_w)=1\). The measure \(dx\) is the product of these measures on \(V\) with ordinary Lebesgue factors at infinity. This is well defined: the primitive factors have masses \(1-q_w^{-2}\), and \(\prod_w(1-q_w^{-2})>0\) converges since at most \(D\) primes lie above each \(p\), all of norm \(\ge p\).

For \(g\in H(E_w)\) write \(x=(g_{11},g_{12})\) and \((g_{21},g_{22})=b x+y_0(x)\), where \(\det(x,y_0(x))=1\), and take \(dx\,db\) as Haar measure. This is independent of the section. Right multiplication preserves \(dx\) and translates the \(b\)-fiber, and the group is unimodular because the modular character is trivial on upper and lower root groups by conjugation with diagonal elements and continuity.

The integral compact has volume \(1-q_w^{-2}\). A fixed Weyl element gives the identical formula with \(x=(g_{21},g_{22})\). Consequently
\[
             \int_Y\theta_F=c\int_V F(x)\,dx
\]
for a positive constant \(c\). Subtracting a multiple of a fixed \(\theta_{F_0}\) with \(\int_V F_0\ne0\) shows that the \(\theta_F\) with \(F\) \(K\)-invariant and \(\int_V F=0\) are dense in \(\mathcal U^K\ominus\C1\).

For \(K\)-invariant test functions \(F,G\), expand the integral
\[
 C_r(F,G)=\int_Y\theta_F(g)\overline{\theta_G(gt_r)}\,dg
 \qquad(r\ge0).
\]
Unfold the ordered pairs of nonzero vectors in \(E^2\) under \(\Gamma\). The dependent pairs are represented by \((e_2,\lambda e_2)\) with \(\lambda\in E^\times\), stabilizer \(N(E)\). Their contribution is
\[
 c\sum_{\lambda\in E^\times}\int_V F(x)\overline{G(\lambda x t_r)}\,dx .
\]
All local sizes \(|\lambda|_w\) away from \(v\) lie in fixed compact intervals in \(\R_{>0}\), and equal \(1\) outside a fixed finite set. The product formula bounds the remaining size both ways, so discreteness of \(E\) in \(\A\) leaves finitely many \(\lambda\), uniformly in \(r\). At \(v\) the second coordinate of \(x\) is bounded by \(Cq^{-r}\). This part is \(O_{F,G}(q^{-r})\).

Independent pairs are represented by \((e_1,d e_2)\) for \(d\in E^\times\) with trivial stabilizer. Their contribution, up to one fixed normalization, is
\[
 \sum_{d\in E^\times}\prod_w W_{w,r}(d),\qquad
 W_{w,r}(d)=\int F_w(x)\overline{G_w((b x+d y_0(x))t_{r,w})}\,dx\,db .
\]
For this formula write \(d(bx+y_0(x))=dbx+d y_0(x)\), change variables from \(b\) to \(db\) and use \(\prod_w |d|_w=1\). Equivalently \(W_{w,r}\) is the pushforward density under \((x,y)\mapsto\det(x,y)\) of \(F_w(x)\overline{G_w(y t_{r,w})}dx\,dy\). The variables \(b,d\) have Jacobian one for each fixed $x$. The pushforward formulas hold at every nonzero $d$ by continuity there, since the determinant map is smooth over the nonzero values.

Here and below the integrals with absolute values follow by the same compact support arguments, justifying unfolding before cancellation. Average each tensor separately over $K$ in its $v$-factor first. Work with these tensors and extend by sesquilinearity.

\subsubsection{Local factors and the uniform lattice estimate}

\sectionopening{Here we compute the local factors in the unfolded integral and bound the lattice sums arising from the translations of Section~\ref{sec:rankone}.}

Choose a finite set \(S\) containing \(v\), all archimedean and all exceptional places for both test functions. For \(w\notin S\),
\[
 W_{w,r}(d)=(1-q_w^{-2})1_{\mathcal O_w}(d)
            (1-q_w^{-1}1_{\pi_w\mathcal O_w}(d)).
\]
Indeed for primitive \(x\) its completion makes \(b x+d y_0\) primitive exactly when \((b,d)\) is primitive. At all \(w\in S\setminus\{v\}\) the factors are fixed compactly supported smooth functions or locally constant functions. Indeed, on finite coordinate charts \(x\) ranges over a compact subset of \(E_w^2\setminus\{0\}\), so \(b\) is bounded when \(d\) is bounded and \(b x+d y_0(x)\) lies in a fixed compact set.

At \(v\), \(K\)-invariance makes each local test function a linear combination of primitive annuli, hence of indicators of boxes \(\pi^a\mathcal O_v^2\) in the determinant density calculation. ($K$ is transitive on primitive vectors by completion, and each annulus is a difference of two boxes.) For boxes of exponents \(a,b\), write \(x=\pi^a X\), \(y t_r=\pi^b Z\) with \(X,Z\) uniform in \(\mathcal O_v^2\). Then
\[
 \det(x,y)=\pi^{a+b-r}(\pi^{2r}X_1 Z_2-X_2 Z_1).
\]
Conditional on \(X\), this is uniform on \(\pi^{a+b-r+j}\mathcal O_v\) where \(j=\min(2r+\mathrm{ord}X_1,\mathrm{ord}X_2)\), outside a null set. Since \(\Pr(j\ge k)=q^{-k-(k-2r)_+}\), the local density is
\[
 W_{v,r}(d)=q^{-a-b-r}\sum_{j\ge0} A_j
                       1_{\pi^{a+b-r+j}\mathcal O_v}(d),
 \qquad 0\le A_j\le q^{-(j-2r)_+}.
\]
Here $A_j=q^j\Pr(j\text{ is the minimum above})$. In particular the ball coefficients satisfy \(q^{-a-b-r}\sum_j A_j=O((1+r)q^{-r})\). Also \(\|W_{v,r}\|_{L^1}\) is bounded independently of \(r\), by the pushforward description.

\textbf{Uniform discrepancy.} Let \(W_\infty\) be a fixed smooth compactly supported function on \(E_\infty\) and \(\mathfrak b\) any fractional ideal. For any translate,
\[
 \sum_{d\in d_0+\mathfrak b}W_\infty(d)
 =\frac{\int_{E_\infty}W_\infty}{c_E N\mathfrak b}+O_{W_\infty,E}(1),
\]
where \(c_E\) is the covolume of \(\mathcal O_E\). Throughout this subsection a complex place carries the squared modulus and the matching Lebesgue measure, as in the product formula. For uniformity: up to a fixed real linear change, the Euclidean dual lattice is the trace dual. Its shortest nonzero vector has length \(\gg_E (N\mathfrak b)^{-1/D}\).

Indeed any trace-dual \(z\) satisfies \(z\mathfrak b\subseteq\mathfrak d^{-1}\), the fixed trace dual of \(\mathcal O_E\), and hence \(|N_{E/\Q}z|\ge N(\mathfrak d^{-1})/N\mathfrak b\). Fourier expansion of the periodization on \(E_\infty/\mathfrak b\) gives the asserted main term and nonzero frequencies bounded by \(C_M(N\mathfrak b)^{-1}\sum_{\xi\ne0}(1+\|\xi\|)^{-M}\).

This follows by integrating the Fourier coefficients over a fundamental cell and integrating by parts, with absolute convergence for \(M>D\). For shortest length \(\delta\), packing disjoint balls of radius \(\delta/2\) and summing over dyadic annuli bounds the sum by \(O(\delta^{-D})\) for \(\delta\le1\), and by \(O(\delta^{-M})\) for \(\delta\ge1\). If the term \(d=0\) is to be omitted the error still has this size.

\subsubsection{The contribution of linearly independent pairs}

\sectionopening{Here we evaluate the contribution of linearly independent vectors and isolate the constant term in the Hecke coefficient of Section~\ref{sec:rankone}.}

Expand the primitive factors outside \(S\) by
\[
 \prod_{w\notin S,\, w\mid d}(1-q_w^{-1})
 =\sum_{\substack{\mathfrak a\mid(d)\text{ outside }S\\
                    \mathfrak a\text{ integral supported outside }S}}
       \frac{\mu(\mathfrak a)}{N\mathfrak a},
\]
under the condition of integrality outside \(S\). A contributing nonzero determinant has \(N\mathfrak a\le C q^r\): its archimedean sizes and its finite sizes in \(S\setminus\{v\}\) are bounded and \(|d|_v\le C q^r\), so multiply these local inequalities and apply the product formula.

For each such \(\mathfrak a\), expand the other finite factors in \(S\) into indicators of balls. Each choice cuts out a translate of the fractional ideal \(\mathfrak b=\mathfrak a\prod_{w\in S_f}\mathfrak p_w^{k_w}\), with \(k_w\) the ball exponents, by the Chinese remainder theorem after clearing denominators. Thus the main term in the uniform discrepancy formula is
\[
 (c_E N\mathfrak a)^{-1}
          \prod_{w\in S}\int_{E_w} W_{w,r}(d)\,dd
\]
after summing the ball coefficients. The error is \(O_{F,G}((1+r)q^{-r})\), uniformly in \(\mathfrak a\). Here $\mu(\mathfrak a)$ denotes the ideal M\"obius function obtained by expanding the finite product prime by prime. For elementary bounds, \(\#\{\mathfrak a\text{ integral}:N\mathfrak a=m\}\) is at most the \(D\)-fold divisor function of \(m\), by comparing the Euler factors \(\prod_{w\mid p}(1-X^{f_w})^{-1}\) with \((1-X)^{-D}\) coefficientwise.

Hence \(\sum_{N\mathfrak a\le X}(N\mathfrak a)^{-1}\le(1+\log X)^D\) and \(\sum_{N\mathfrak a>X}(N\mathfrak a)^{-2}\ll_D X^{-1}(1+\log X)^D\), the latter by dyadic summation. The original support bounds allow only finitely many nonzero $d$, and the ball coefficients are absolutely summable, so these expansions are legitimate. We may extend the main term to all integral ideals prime to $S_f$.

The weighted sum of errors is $O_{E,v,F,G}(q^{-r}(1+r)^{D+1})$ by the harmonic sum bound, and the main term tail is $O_{E,v,F,G}(q^{-r}(1+r)^D)$ by the second bound. Its value for the determinant sum before the fixed quotient-measure multiplier, including the primitive volume factors, is
\[
 c_E^{-1}\prod_{w\notin S}(1-q_w^{-2})^2
       \prod_{w\in S}\Bigl[\left(\int F_w\,dx\right)
             \overline{\left(\int G_w\,dy\right)}\Bigr]
 = c_E^{-1}\left(\int_V F\right)\overline{\left(\int_V G\right)} .
\]
Here \(\det(t_r)=1\) makes the local integrals independent of \(r\). The constant is independent of the chosen tensors, so cancellation after bilinear extension is valid. Combining both orbits gives
\[
                 C_r(F,G)\ll_{F,G} q^{-r}(1+r)^{D+1}
             \qquad\text{if }\int_V F=0 .
\]

\subsubsection{Passing to the operator norm}

\sectionopening{Here we deduce the bound $3q-1$ for the operator of Section~\ref{sec:rankone} on the mean-zero noncuspidal space.}

Take a mean-zero incomplete Eisenstein series \(f=\theta_F\) invariant under \(K\). The matrix coefficient bound gives \(|\langle f,T_r f\rangle|\ll_f q^r(1+r)^{D+1}\), since \(\# Kt_rK/K=(q+1)q^{2r-1}\) for \(r\ge1\). The radial double cosets have nonnegative integral structure constants, so \(T^{2n}=\sum_{0\le r\le2n}a_r T_r\) with \(a_r\ge0\). Evaluate this same identity on the plane wave of parameter \(1\), whose eigenvalues satisfy \(\lambda_r(1)\ge q^r\) and \(\lambda_1(1)=3q-1\) by Section~\ref{sec:rankone}. Thus
\[
 \|T^n f\|^2=\langle f,T^{2n}f\rangle
       \ll_f(1+2n)^{D+1}(3q-1)^{2n}.
\]
By repeated Cauchy--Schwarz, \(\|Tf\|\le\|T^{2^j}f\|^{1/2^j}\|f\|^{1-1/2^j}\), so \(\|Tf\|\le(3q-1)\|f\|\). By density, \(\|T\|_{\mathcal U^K\ominus\C1}\le3q-1\). The argument gives no estimate on the cuspidal subspace.

\subsubsection{Filling the interval in the noncuspidal space}

\sectionopening{Here we construct noncuspidal approximate eigenvectors for every point of the tempered interval of Section~\ref{sec:rankone}.}

We give a separate construction here since a local chart in the full quotient need not be orthogonal to cusp forms.
Normalize archimedean absolute values by ordinary real absolute values and squares of complex moduli. The quotient \(\A/E\) is compact with \(E\) discrete. Indeed the Chinese remainder theorem removes all finite denominators by translation by a rational element, and a real parallelotope for an integral basis removes the remaining archimedean part modulo \(\mathcal O_E\).

The norm-one idèle class group \(C^1\) is also compact. Choose a box \(B_0\subset\A\) with finite components \(\mathcal O_w\) and \(\vol(B_0)>\mathrm{covol}(E)\). For an idèle \(a\) of norm one, \(\vol(B_0a^{-1})=\vol(B_0)>\mathrm{covol}(E)\), so integrating the counting function over a fundamental domain gives two distinct points of \(B_0a^{-1}\) congruent modulo \(E\).

Their difference \(r\in E^\times\) satisfies \(ra\in B_0-B_0\), integral at all finite places and bounded at infinity. The product formula bounds every absolute value away from zero by a fixed constant and forces all finite components of sufficiently large residue norm to be units. The resulting set lies in a compact part of the idèles. A positive archimedean section of the norm now gives the idèle class group as \(C^1\times\R_{>0}\).

Use \(K_{\rm all}\) the product of finite integral subgroups and the maximal compacts \(\mathrm{SO}_2,\mathrm{SU}_2\) at infinity. Write
\[
 g=n(b)t(a)k,\qquad t(a)=\mathrm{diag}(a,a^{-1}),\qquad h(g)=|a|_{\A}.
\]
Such decompositions exist by the local Iwasawa decomposition and the archimedean transitivity of the compact group on unit vectors. The height is \(h(g)=\prod_w\|(g_{21},g_{22})\|_w^{-1}\), with \(\|\cdot\|_w\) the maximum norm at finite \(w\), the Euclidean norm at real \(w\) and its square at complex \(w\). Moreover \(h(\gamma g)=h(g)\) for \(\gamma\) in the rational upper triangular subgroup \(B(E)\).

Haar integration in these coordinates is a constant times \(h^{-2}db\,d^\times a\,dk\). Indeed \(t(a)n(b)t(a)^{-1}=n(a^2 b)\) gives this left Haar density on \(B(\A)\), which acts transitively on \(H(\A)/K_{\rm all}\) with compact stabilizer. Averaging over \(K_{\rm all}\) yields the Haar integral by uniqueness. On \(B(E)\backslash H(\A)\), one uses \(a\) modulo \(E^\times\) and \(b\) modulo \(E\), by decomposing the integrals over translates of fundamental domains.

The transformations \((b,a)\mapsto(u+r^2 b,ra)\) have \(|r|_{\A}=1\). Thus integration of a function of height alone gives a constant times \(h^{-2}dh/h\).

Given \(g\in H(\A)\), apply the same box argument in dimension two to \(B' g^{-1}\) with \(\mathrm{vol}(B')>\mathrm{covol}(E^2)\) and finite components \(\mathcal O_w^2\). This gives a nonzero vector \(r\in E^2\) such that \(rg\) is integral at all finite places and uniformly bounded at infinity. Choose \(\gamma\in\Gamma\) with \((\gamma_{21},\gamma_{22})=r\), so \(h(\gamma g)\ge c_0>0\) uniformly. Hence
\[
       \sum_{\gamma\in B(E)\backslash\Gamma}1_{h(\gamma g)\ge c_0}\ge1 .
\]
Its integral unfolds to a multiple of \(\int_{c_0}^\infty h^{-2}dh/h<\infty\). Quotient Haar measures exist directly by integration over measurable fundamental domains for discrete groups, obtained by successively using countably many open injective charts. This proves finite positive volume. If \(\gamma\notin B(E)\) has lower left entry \(c\ne0\), the lower left entry of \(\gamma n(b)t(a)\) is \(ca\).

The product formula implies \(h(\gamma g)\le h(g)^{-1}\). Thus the region \(h>1\) in \(B(E)\backslash H(\A)\) injects into \(Y\) with compatible quotient measures.

Fix \(z=q^{-i\tau}\) on the unit circle, \(A>q\) and \(M\ge2\). Set
\[
 F_M(h)=h^{1+i\tau}1_{[A,Aq^M)}(h),\qquad
 \Phi_M(g)=\sum_{\gamma\in B(E)\backslash\Gamma}F_M(h(\gamma g)).
\]
These are pointwise \(K\)-invariant Borel functions with at most one nonzero summand. Moreover \(\|\Phi_M\|_2^2=cM\log q\) with \(c>0\) fixed. The multiset of heights after right multiplication by \(Kt_1K/K\) consists of \(h/q,h,hq\) with multiplicities \(q^2,q-1,1\), since \(k_v\) permutes the cosets and the other places are unchanged. The uncut power therefore has exact eigenvalue \(\lambda_1(z)\).

The error on the truncated power is bounded by \(C_qh\) and supported in \(J=[A/q,Aq]\cup[Aq^{M-1},Aq^{M+1}]\). Since \(A/q>1\), at most one term survives periodization. Hence
\[
 \frac{\|(T-\lambda_1(z))\Phi_M\|_2^2}{\|\Phi_M\|_2^2}
 \le \frac{c C_q^2\int_J dh/h}{cM\log q}\le\frac{4C_q^2}{M}.
\]
The polynomial relations now give simultaneous approximation by the normalized vectors.

Each $\Phi_M$ belongs to $\mathcal U$: unfolding its pairing with a cuspidal vector along $B(E)$ and integrating over $b\in\A/E$ first produces the constant term, which vanishes. Absolute integrability follows by Cauchy--Schwarz on the injective height region, with the same argument for the absolute value of the cutoff.

The projection of the normalized vectors to constants tends to zero since the eigenvalue $q(q+1)$ differs from $\lambda_1(z)$ and the error tends to zero. Projection off the constants and renormalization yield approximate eigenvectors in $\mathcal U^K\ominus\C1$. Since $\lambda_1(S^1)=[-q-1,3q-1]$, this proves Theorem~\ref{th:noncusp}.

\subsubsection{Exactly what remains in rank one}

\sectionopening{Here we reduce the rank-one question of Section~\ref{sec:question} to a norm inequality on cusp forms.}

\begin{corollary}\label{cor:cusp}
For $H=\SL_2$ over $E$ at $v$ the full upper bound is equivalent to
\begin{equation}\label{eq:cusp}
     \|T\phi\|_2\le (3q-1)\|\phi\|_2,\qquad
                     \phi\in L^2_{\mathrm{cusp}}(Y)^K .
\end{equation}
\end{corollary}
\begin{proof}
If $T\phi=q(q+1)\phi$, then $\phi$ is $H(F)$-fixed. Indeed equality in the triangle inequality for the $q(q+1)$ translates (or the sum of squared differences) forces every translate to equal $\phi$. By the double-coset calculation $\langle K,t_1\rangle=H(F)$.

The $H(F)$-invariant vectors are constant. First, the additive diagonal $E$ is dense in the adeles away from $v$. Prescribe finite congruences away from $v$ and integrality at all unmentioned finite places other than $v$. After clearing denominators the Chinese remainder theorem gives a solution. One can add all elements of $\bigcup_{n\ge0}\mathfrak a\mathfrak p_v^{-n}$ for an appropriate nonzero ideal $\mathfrak a$.

This union is dense at infinity. Otherwise its closure, an additive subgroup containing a full lattice, admits a nonzero real linear form integral on the subgroup: quotient out its maximal real vector subspace. The remaining closed subgroup is discrete, since a sequence approaching zero with convergent directions would yield a whole line by taking integral multiples.

Choose a basis from this discrete subgroup in the quotient. Its lattice has finite index by compactness of a fundamental parallelepiped, so a suitably scaled dual coordinate gives the form. By the nondegenerate trace pairing on a rational basis in $\mathfrak a$ it has the form $x\mapsto\operatorname{Tr}_{E/\Q}(bx)$ on $E$ with $b\in E$. Integrality on all the ideals forces $b\in\mathfrak d^{-1}\mathfrak a^{-1}\mathfrak p_v^n$ for every $n$, where $\mathfrak d^{-1}$ is the trace dual of $\OO_E$. Hence $b=0$, a contradiction.

Write $U(t),L(t)$ for upper and lower elementary unipotents with entry $t$. To apply the density to root groups we give a single product formula valid over every field $E_w$ and, at a finite place, over its valuation ring. Given a determinant-one matrix $g$ over this ring or field put $\delta=0$ if $g_{11}$ is a unit and $\delta=1$ otherwise.

If $\delta=1$, then $g_{21}$ is a unit, since $g_{11}g_{22}-g_{12}g_{21}=1$ in a local ring. Thus $g'=U(\delta)g$ has a unit $a'=g'_{11}$; put $b'=g'_{12}$, $c'=g'_{21}$. Direct multiplication gives
\[
 \begin{aligned}
 \diag(a',a'^{-1})&=U(a'-1)L(1)U(a'^{-1}-1)L(-a'),\\
 g&=U(-\delta)L(c'/a')\diag(a',a'^{-1})U(b'/a') .
 \end{aligned}
\]
These seven factors have the same order at every place. Use the integral formula wherever $g$ is integral at a finite place. Each parameter is then an adele away from $v$, including the tuple of the choices of $\delta$. Thus the closure of the projection of $\Gamma$ contains both full away root groups by additive density, hence equals $H(\A^v)$. The constant term of a constant function is its value times $\vol(N(E)\backslash N(\A))$, a finite positive number.

Thus a cuspidal constant is zero. Lift an invariant class to the full group. It is locally integrable and independent of the local coordinate almost everywhere, by integrating the invariance identity over the translating element and applying Fubini to pairs of local coordinates. The remaining function is invariant under the countable dense rational projection.

Translations are continuous in local $L^1$ by approximation on compact neighborhoods with continuous functions. Invariance extends to the full away group, and the same Fubini argument gives constancy. Thus $q(q+1)$ is not an eigenvalue of $T$ on $L^2_{\mathrm{cusp}}(Y)^K$.

Suppose now the upper bound holds. The map $\lambda_1\colon\C^\times\to\C$ is onto (solve the quadratic equation). Thus $\Spc(T\mid L^2_{\mathrm{cusp}}(Y)^K)\subseteq[-q-1,3q-1]\cup\{q(q+1)\}$. An isolated endpoint here would be an eigenvalue: put $P=(T+(q+1)I)/(q+1)^2$. With the asserted spectral inclusion its powers converge in norm to a projection onto the eigenspace at one, since $4q/(q+1)^2<1$.

For self-adjoint $A$, polarization gives $\|A\|=\sup_{\|x\|=1}|\langle Ax,x\rangle|$. Choose $\epsilon\in\{\pm1\}$ and unit vectors $x_j$ with $\epsilon\langle Ax_j,x_j\rangle\to\|A\|$. Then
\[
 \|(A-\epsilon\|A\|I)x_j\|^2
 \le 2\|A\|\bigl(\|A\|-\epsilon\langle Ax_j,x_j\rangle\bigr)\to0 .
\]
Thus $\|A\|=\max_{\lambda\in\Spc(A)}|\lambda|$. Applying this to $p(A)$ for real $p$ gives $\|p(A)\|=\max_{\lambda\in\Spc(A)}|p(\lambda)|$, since factoring $p(X)-z$ into commuting factors gives polynomial spectral mapping.

In particular $\|P^m-P^n\|\le (4q/(q+1)^2)^{\min(m,n)}$ for $m,n\ge1$, so the powers converge. The projection would have norm one if $1$ were spectral. This is impossible on the cuspidal part. Since $|-q-1|<3q-1$, this gives \eqref{eq:cusp}. Conversely \eqref{eq:cusp}, the universal lower bound and Theorem~\ref{th:noncusp} give exactly the required spectral inclusion.
\end{proof}

In particular a bound with an extra positive exponent in $q$ does not imply this statement at the given place. Nor would the exclusion of a single exceptional eigenvalue settle an assertion about simultaneous approximate vectors.

\section{Reduction to trace estimates and cyclic base change}

\subsection{Removing the centre and isolated nodes}\label{sec:red}

\sectionopening{In this subsection, we reduce the upper bound in Section~\ref{sec:question} to simply connected groups whose diagrams have no isolated vertices.}

Let $z\in\Hom(Y,\C^\times)$ and $g_i=z^{c_i}$. No upper estimate is used in this subsection.

\subsubsection{Passage to the simply connected group}

\sectionopening{Here we prove that restriction to the simple coroots carries the spectrum of Section~\ref{sec:question} into that of the simply connected group.}

\begin{proposition}\label{prop:cover}
Let $S$ be the Chevalley group of matrix $A$. If $z\in\Sigma_G(E,v)$ then $(z^{c_i})_{i\in I}\in\Sigma_S(E,v)$.
\end{proposition}
\begin{proof}
Construct $S$ by taking the direct sum of a Chevalley realization and the given matrices, replacing each weight $\chi$ of the latter by $(\pair{\chi}{c_i})_i$. All bracket and divided-power conditions are blockwise, the forms add, and the first block gives the spanning condition. By Proposition~\ref{prop:group} the choice of Chevalley realization is immaterial, with the simple generators and $K$ matched.

Projection $p$ onto the second block has image generated by the root groups. The torus normalizes the image by the weight shifts, so
\[
             G(R)=T(R)pS(R),\qquad
             p(t_\lambda)=t_{\sum_i\lambda_i c_i}
\]
for $R$ any of the fields, integral rings and the adelic ring at issue (no surjection of $S(R)$ onto the semisimple points of $G(R)$ is needed). Positive unipotence descends: every word in the second block preserves each coset $\chi+\sum_i\Z\alpha_i$, and $\chi\mapsto(\pair{\chi}{c_i})_i$ is injective on it since $\det A\ne0$. Hence positive sums of simple roots upstairs give positive sums of the specified roots downstairs, and $f_z\circ p=f_g$ since $\pair{\rho}{c_i}=1$.

Locally $p^{-1}(K_G)=K_S$. By the Cartan decomposition (\cite[Proposition 2.6, p.~4]{Gross}, for the split group and hyperspecial integral subgroup of Proposition~\ref{prop:group}) it suffices to treat $t_\lambda$: if $p(t_\lambda)^{\pm1}$ are integral, then $\pair{\chi}{\sum_i\lambda_i c_i}=0$ for all spanning weights $\chi$, so $\lambda=0$. The injective map $sK_S\mapsto p(s)K_G$ takes $K_S t_\lambda K_S/K_S$ onto $K_G p(t_\lambda)K_G/K_G$, since $K_G=p(K_S)T(\OO)$ and $T(\OO)$ commutes with $p(t_\lambda)$. Hence the Hecke sums agree on restriction, with multiplicities.

Write $j:X_S\to X_G$ for the continuous map induced by $p$ and put
\[
                    T_0=T(\OO_v)\times T(\A^v).
\]
Then $X_G=T_0\,j(X_S)$: write a representative as $tp(s)$ and multiply on the right by a rational torus element cancelling the valuations at $v$, which moves past $p(s)$ by normality; in each split torus coordinate use powers of one element of $\mathfrak p_v\setminus\mathfrak p_v^2$ (so $\mathfrak p_v$ need not be principal).

Let $dy$ be the invariant probability on $X_S$ and take $d\theta=dk\,d\theta^v$ on $T_0$, where $dk$ is Haar probability and $\theta^v$ is a probability equivalent to Haar on $T(\A^v)$. A strictly positive integrable density exists by countable compact exhaustion. Define
\[
          \nu_t=(y\mapsto t j(y))_*dy,\qquad
                         \nu=\int_{T_0}\nu_t\,d\theta(t).
\]
Each $\nu_t$ is $pS(\A)$-invariant: for fixed $t,s$ choose $s'$ with $t^{-1}p(s)t=p(s')$ and translate $dy$ by $s'$ (no simultaneous choice of $s'$ is made). Also $\nu$ is $T(\OO_v)$-invariant, hence $K_G$-invariant.

To prove equivalence with $m$, use $ds$ for Haar measure on $S(\A)$ and take $b>0$ of integral one for this measure. For a Borel set $D\subset X_G$ and $x=t_0j(y_0)$ consider
\[
          J_D(x)=\int_{T_0}\int_{S(\A)}
                b(s)\one_D(p(s)t x)\,ds\,d\theta(t) .
\]
For fixed $t$ the inner integral vanishes if and only if $\nu_{tt_0}(D)=0$. Indeed $\{tt_0j(y)\}_y$ is a single $pS(\A)$-orbit (transitivity upstairs, normality under $tt_0$), vanishing is constant on it by right translation of the Haar class, and averaging the inner integral over $tt_0j(y)$ in place of $tx$ gives $\nu_{tt_0}(D)$ by invariance.

As $\theta$ is equivalent to Haar, $J_D(x)=0\Longleftrightarrow\nu(D)=0$ for every $x$. By Tonelli and invariance of $m$, $\int J_D\,dm=m(D)$. Since $m\ne0$, $m$ and $\nu$ are equivalent, also for infinite volume.

Let $h=dm/d\nu$. Multiplication by $\sqrt h$ maps $L^2(m)$ isometrically onto $L^2(\nu)$ and intertwines each translation by $pS(\A)$ or $K_G$, by invariance of both measures. Given $\phi\in L^2(m)^{K_G}$ take an everywhere $K_G$-invariant Borel representative $\Phi$ of $\sqrt h\,\phi$ by compact averaging. For $a\in T(\A^v)$ put its component at $v$ equal to one and set
\[
                         V\phi(a,y)=\Phi(a j(y)).
\]

Then $V$ is an isometry into $L^2(\theta^v\times dy)$: inserting $k\in T(\OO_v)$ on the left inside $\Phi$ and integrating over $k$ gives the $\nu$-norm. The same computation on differences gives independence of the representative (needed, since $\{1\}\subset T(\OO_v)$ may be null). As $a$ commutes with $pS(F)$, the slices are $K_S$-fixed, and almost every slice is square integrable.

Choose representatives $s_l$ for $K_St_\lambda K_S/K_S$, independently of $a$. The Borel function
\[
                     x\longmapsto \sum_l\Phi(p(s_l)^{-1}x)
\]
is everywhere $K_G$-invariant by the coset bijection. Its class is $\sqrt h\,T^G_{p(t_\lambda)}\phi$ by the intertwining for this finite list. Evaluation at $a j(y)$ therefore gives
\[
            V T^G_{p(t_\lambda)}\phi
                         =(1\otimes T^S_{t_\lambda})V\phi .
\]
Hence, for finite sums,
\[
 \Big\|\sum_\lambda c_\lambda T^G_{p(t_\lambda)}\Big\|_{L^2(m)^{K_G}}
 \le\Big\|\sum_\lambda c_\lambda T^S_{t_\lambda}\Big\|_{L^2(X_S)^{K_S}},
\]
and by the Cartan decomposition on $S(F)$ the right side runs over the whole spherical Hecke algebra of $S$. Lemma~\ref{lem:norm} and the wave identity conclude.
\end{proof}

\begin{lemma}\label{lem:realind}
Let $A$ be a Cartan matrix and $S$ a Chevalley realization of $A$. The joint spectrum $\Sigma_S(E,v)$ does not depend on the choice of Chevalley realization. If every point of $\Sigma_S(E,v)$ has Arthur form, then Question~\ref{q:global} has an affirmative answer at $(E,v)$ for every realization with matrix $A$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:group} and the pinned isomorphism theorem used in its proof, two Chevalley realizations of $A$ give canonically isomorphic split $\Z$-groups, whose points over $E$, $F$, $\A$ are topologically isomorphic compatibly with rational points, integral subgroups, the $t_\mu$ and positive unipotents. Pushing forward invariant measures, the coset sums and joint spectra agree.

Now let $G$ be any realization with matrix $A$ and $z\in\Sigma_G(E,v)$. The central condition holds by Theorem~\ref{th:unit}, and $(z^{c_i})_i\in\Sigma_S(E,v)$ by Proposition~\ref{prop:cover}, so it has Arthur form. Arthur form in Question~\ref{q:global} depends only on $g_i=z^{c_i}$, $A$ and $q$.
\end{proof}

\subsubsection{Equality when the simple coroots extend to a basis}\label{sec:corootsummand}

\sectionopening{Here we prove the converse spectral inclusion under a direct summand condition on the cocharacter lattice of Section~\ref{sec:question}.}

Under an integrality condition on $Y$, Proposition~\ref{prop:cover} has an exact converse, comparing the two full quotients without any decomposition of the automorphic spectrum.

\begin{theorem}\label{thm:gxhsplit}
Suppose that $M=\sum_i\Z c_i$ is a direct summand of $Y$. Let $S$ and $p$ be as in Proposition~\ref{prop:cover}, so $Y_S$ is identified with $M$. Then
\begin{equation}\label{eq:gxhsplit}
 \Sigma_G(E,v)=
 \{z\in\Hom(Y,\C^\times):z|_M\in\Sigma_S(E,v),\
                          |z^\mu|=1\ \text{for all }\mu\in Y_0\}.
\end{equation}
Every element of $\Sigma_S(E,v)$ has such extensions $z$. Moreover, on the Hecke operators $T^G_{p(t_\lambda)}$ for $\lambda\in Y_S$, the $K_G$-fixed representation on the full quotient is a Hilbert space tensor product of the $K_S$-fixed representation on $X_S$ with a nonzero multiplicity space.
\end{theorem}

\begin{proof}
\proofstep{A torus quotient with a section}
Choose $Y=M\oplus L$ and a basis of $L$, and let $D$ be the corresponding split subtorus of $T$. Write $r=\operatorname{rank} L$. Then
\[
                   T=p(T_S)\times D,\qquad
                   G(\A)=p(S(\A))\rtimes D(\A).
\]
We identify $S$ with $p(S)$; on points this is justified as follows. Over a field $p^{-1}(T)=T_S$: projection preserves each simple root parametrization and its opposite, hence (conjugating by simple reflection representatives) every root parametrization, so the Weyl terms and root parameters of the Bruhat decompositions correspond, and uniqueness of the torus expression forces trivial Weyl term and zero unipotent parameters. On $T_S$, $p$ is the inclusion of a torus factor by the choice of basis. Hence $p$ is injective and $p(S)\cap D=\{1\}$. Existence of the product and normality follow from Proposition~\ref{prop:cover}.

Over every completion the product coordinates have continuous inverse: on the open cell project to the two unipotent factors and split the torus; then translate the cell, conjugation by $D$ scaling root parameters continuously and fixing $T_S$. At a finite place $a$ the integral group is $p(S(\OO_a))D(\OO_a)$ by generation, so the decomposition passes to restricted products.

It also holds over $E$. Write $\pi:G(\A)\to D(\A)$ for the projection. At each place $\Ad(t)$, $t\in D$, fixes the toral Lie algebra of $S$ and acts by $\alpha(t)^{\pm1}$ on the root lines of $\pm\alpha$, so its modulus is
\[
    \prod_{\alpha>0}|\alpha(t)\alpha(t)^{-1}|=1.
\]
Thus $D(\A)$ preserves Haar measure on $S(\A)$, and translation by each subgroup preserves the product measure $dt\,ds$ in the coordinates $t p(s)$.
\proofstep{Quotient coordinates with a free unit variable}
Put $D_v^0=D(\OO_v)$, viewed as a compact subgroup of $D(\A)$ with identity away from $v$, and let $D^v$ be the restricted product off $v$. The map
\[
       D^v\longrightarrow \mathcal C=D(\A)/(D_v^0D(E))
\]
is surjective (cancel the valuation at $v$ coordinatewise by a rational element as in Proposition~\ref{prop:cover}, then remove the local unit) and open ($UD_v^0$ is open in $D(\A)$ for open $U\subset D^v$). Its kernel is discrete and closed: for compact $C\subset D^v$, $CD_v^0\cap D(E)$ is finite (as $E^\times$ is discrete and closed in the idèles, by restriction from $E\subset\A$), and $D(E)\cap D_v^0=\{1\}$ by the coordinates away from $v$.

By discreteness of the kernel and second countability, $\mathcal C$ has a countable open cover by homeomorphic images of relatively compact open sets $U\subset D^v$. For each such $U$ we have coordinates
\begin{equation}\label{eq:gxhtstrip}
 U\times D_v^0\times X_S\longrightarrow X_G,\qquad
 (a,u,sS(E))\longmapsto au\,p(s)G(E)
\end{equation}
over its image in $\mathcal C$. Surjectivity: a right translate by a rational element of $D$ puts the torus projection in $UD_v^0$. Injectivity: equal classes force equal $a$ (choice of $U$), then equal $u$ ($D(E)\cap D_v^0=\{1\}$), and the remaining rational element lies in $p(S(E))$. Openness follows from that of $UD_v^0$, the product coordinates and openness of the quotient maps.

Use the Haar normalization giving $D_v^0$ mass one locally, and the quotient measures from $dt\,ds$ and $ds$. Then the measure in \eqref{eq:gxhtstrip} is $da\,du\,dy$, with $dy$ the quotient measure on $X_S$: the only rational right translates meeting $UD_v^0p(S(\A))$ have torus projection $1$, so quotient integration there sums over $S(E)$ in the last variable.

Successive differences of the countable open images give a disjoint Borel partition of $\mathcal C$. Let $B$ be the union of the pieces lifted to their sets $U$, with the restriction of $da$; this measure is nonzero since the first nonempty open piece has positive measure. For $r=0$ all torus factors are singletons.

\proofstep{The action of Hecke operators}
Left multiplication by $D_v^0$ translates $u$, so $D_v^0$-invariance means independence of $u$. Left multiplication by $p(S(F))$ fixes $a,u$ and acts on the last variable through conjugation by $u^{-1}$ (as $a_v=1$), which preserves $K_S$ and fixes $t_\lambda$; so $p(K_S)$-averaging on each fibre is $K_S$-averaging. Hence
\begin{equation}\label{eq:gxhtensor}
 L^2(X_G)^{K_G}\simeq L^2(B,da)\widehat\otimes L^2(X_S)^{K_S}.
\end{equation}
For $\lambda\in Y_S$ use the right coset representatives of Proposition~\ref{prop:cover}; conjugation by $u^{-1}$ permutes their cosets, so
\[
                  T^G_{p(t_\lambda)}=1\otimes T^S_{t_\lambda}.
\]
On classes: take an everywhere $K_S$-invariant representative on the product (compact averaging), perform the finite coset sums, then pass to the class in \eqref{eq:gxhtensor}; this is independent of representatives since all translations on $X_G$ preserve the measure.

\proofstep{Extension of the spectral point}
Let $g\in\Sigma_S(E,v)$. Tensoring simultaneous approximate eigenvectors on $X_S$ with a fixed unit vector of $L^2(B,da)$ gives the prescribed joint approximate eigenvalues for the Hecke operators $T^G_{p(t_\lambda)}$. The double cosets are countable (Cartan decomposition), so the extension argument of Lemma~\ref{lem:joint}, which uses only commuting bounded operators, extends these values to simultaneous approximate eigenvalues for the whole spherical algebra of $G$. They form a unital algebra character, since linear relations and products hold on the same approximate eigenvectors.

By Section~\ref{sec:sat} this character is given by a point $z'$ of the complex torus with character lattice $Y$. Indeed let $R=\C[Y]$, $W$ the Weyl group and $\mathfrak m\subset R^W$ the kernel of the character. Then $1\notin\mathfrak mR$, since averaging over $W$ would give $1\in\mathfrak m$. Modulo a maximal ideal $\mathfrak n\supset\mathfrak mR$, each $f\in R$ is a root of the reduction of the monic polynomial $\prod_{w\in W}(X'-wf)\in R^W[X']$; so $R/\mathfrak n$ is algebraic over $\C$, hence equals $\C$, and the images of the monomials give $z'$.
The wave identity of Proposition~\ref{prop:cover} gives equal Satake values at $z'|_M$ and $g$. These separate Weyl orbits and each simple reflection on $Y$ restricts to that on $M$, so after a Weyl translate $z'|_M=g$. The adjusted $z'$ remains in $\Sigma_G(E,v)$ and satisfies the central condition of Theorem~\ref{th:unit}.

\proofstep{All lifts}
Let $z$ be another extension of $g$ satisfying that condition. Then $\eta=z/z'$ satisfies $\eta|_M=1$ and $|\eta^\mu|=1$ for $\mu\in Y_0$, hence $\eta$ is unitary as $[Y:M+Y_0]<\infty$. Write $l_1,\ldots,l_r$ for the chosen basis of $L$. Choose real $s_j$ with $q^{i s_j}=\eta^{l_j}$ and define a unitary character
\[
                 \chi(t)=\prod_{j=1}^r |t_j|_\A^{i s_j}
                   \quad(t\in D(\A)).
\]
It is trivial on $D(E)$ by the product formula, and multiplication by $\chi\circ\pi$ is unitary on $L^2(X_G)$ and preserves the $K_G$-fixed subspace. For a right coset representative $x\in K_Gt_\nu K_G$ it contributes the factor $\chi(\pi(x))^{-1}=\eta^\nu$ under translation by $x$ (the argument is translated by $x^{-1}$). The same factor takes $a_{t_\nu}(z')$ to $a_{t_\nu}(z)$ in the wave formula, since the valuation of $\pi$ on the double coset is the $L$-projection of $\nu$ and the positive unipotent lies in $\ker\pi$. Hence this multiplication carries simultaneous approximate eigenvectors for $z'$ to ones for $z$. This proves the reverse inclusion of \eqref{eq:gxhsplit} and the assertion on extensions. The forward inclusion follows from Proposition~\ref{prop:cover} and Theorem~\ref{th:unit}.
\end{proof}

\begin{corollary}\label{cor:gxhgl}
For $\GL_n$ in the standard realization, a tuple $(\beta_1,\ldots,\beta_n)$ occurs at $(E,v)$ if and only if
\[
   |\beta_1\cdots\beta_n|=1,\qquad
   (\beta_1/\beta_2,\ldots,\beta_{n-1}/\beta_n)
                          \in\Sigma_{\SL_n}(E,v).
\]
In particular the two instances of Question~\ref{q:global} are equivalent at the fixed place.
\end{corollary}
\begin{proof}
Here $M=\{\mu\in\Z^n:\sum_k\mu_k=0\}$, $L=\Z e_1$ gives the section $t\mapsto\diag(t,1,\ldots,1)$ of $\det$, and the central lattice is $\Z(1,\ldots,1)$. A common positive rescaling gives every tuple of ratios a lift with $|\beta_1\cdots\beta_n|=1$. Apply Theorem~\ref{thm:gxhsplit}; Arthur form depends only on the ratios.
\end{proof}

\subsubsection{Reducing to a single inclusion of groups}\label{sec:single}

\sectionopening{Here we reduce the treatment of isolated vertices in Section~\ref{sec:question} to the inclusion $\SL_2\subset\SL_3$.}

A diagram has \emph{no isolated vertices} if $\forall i\ \exists j\ne i:\ A_{ij}\ne0$ (stronger than a condition on total rank). A Chevalley datum is the direct product of its connected components: take the direct sum of the component realizations, extended by zero weights in the other directions, and use Proposition~\ref{prop:group}.

The adelic quotient, invariant probability and spherical sums factor. A joint parameter restricts to each component by the norm criterion applied to $T\otimes1$; conversely componentwise triples combine by direct sum, and the graph argument of Section~\ref{sec:lie} transports them to any given basis.

It therefore suffices to deduce the rank-one assertion from the diagram $A_2$. We do this explicitly; the same method gives the induction result for every maximal Levi.

\subsubsection{A quotient comparison for \texorpdfstring{$\SL_3$}{SL3}}

\sectionopening{Here we compare the adelic quotient for $\SL_3$ with the quotient by a vector stabilizer whose Levi factor is the group of Section~\ref{sec:rankone}.}

Set $H=\SL_3$, $M=\SL_2$ in the upper left, $N$ the upper right column group and $R=N\rtimes M$ the stabilizer of the vector $(0,0,1)$ under right multiplication. Use $K=H(\OO)$, $K_M=M(\OO)$. The standard Chevalley realization has weights $(1,0),(-1,1),(0,-1)$, adjacent upper and lower matrix units, and identity form. These weights span, the brackets are the corresponding diagonals, and elementary generation as in Section~\ref{sec:models}, using determinant-one diagonal factors, gives the stated groups. Write
\[
 X=H(\A)/H(E),\quad Z=H(\A)/R(E),\quad Y=M(\A)/M(E).
\]
Quotient measures come from one Haar measure on $H(\A)$. The group $R$ is unimodular since $M$ preserves volume on the column space, and in $MN$ order its adelic Haar measure is the product measure. For finite volume, first consider one additive coordinate.

For $x\in\A$ let $d\in\Z_{>0}$ clear all finite denominators. By the Chinese remainder theorem ($\OO_E/d\OO_E\simeq\prod_{w\mid d}\OO_w/d\OO_w$) choose $a\in\OO_E$ with $a\equiv dx_w\bmod d\OO_w$ for all $w\mid d$. Then $x-a/d$ is integral at every finite place; at infinity subtract an element of $\OO_E$ to land in a half-open fundamental parallelepiped for the lattice $\OO_E$.

$\OO_E$ is a lattice at infinity: the integral span $\Lambda$ of a rational basis scaled into $\OO_E$ is a full lattice by separability, and $\Lambda\subset\OO_E\subset\Lambda^\vee$ (trace dual) since traces of algebraic integers are integers. Two representatives with integral finite coordinates differ by an element of $E$ only if it lies in $\OO_E$. This gives a Borel fundamental domain for $\A/E$ with compact closure.

Now reduce $mn$ by a rational $\gamma\in M(E)$ on the right, writing
\[
             mn\gamma=(m\gamma)(\gamma^{-1}n\gamma).
\]
Put $m\gamma$ in a domain for $Y$, then reduce the column by $N(E)$ using the additive domains; uniqueness follows by projecting to $M$ and comparing columns. Since $\vol(Y)<\infty$ (Section~\ref{sec:haar}), the product domain has finite measure, so $R(\A)/R(E)$ has finite volume and its probability projects to that of $Y$.

\begin{lemma}\label{lem:colors}
For every bi-$K$-invariant element $L$ of the Hecke algebra of $H(F)$,
\[
                  \|T_L\|_{L^2(Z)^K}\leq\|T_L\|_{L^2(X)^K}.
\]
\end{lemma}
\begin{proof}
There is a continuous $H(F)$-invariant map $p:Z\to H(\A^v)/R(\A^v)$ given by the away coordinates. It separates distinct points of $Z$ over one point of $X$: their representatives differ by $\gamma\in H(E)$, and $\gamma^v\in R(\A^v)$ implies $(\gamma_{31},\gamma_{32},\gamma_{33})=(0,0,1)$ over $E$, hence $\gamma\in R(E)$.

For compactly supported $K$-fixed $\Phi$ on $Z$ choose compact $C\supset\operatorname{supp}\Phi\cup\operatorname{supp}T_L\Phi$. The pairs $z\ne z'$ in $C$ with the same image in $X$ form a compact relation (equality of projections is closed, and the diagonal is relatively open in it since $H(E)$ is discrete); its image in $p(C)^2$ is compact and misses the diagonal.

Hence every point of $p(C)$ has an open neighborhood whose square misses this image. Take a finite subcover, refine to a disjoint Borel partition, cut $\Phi$ by the preimages of the cells and sum each piece along $Z\to X$ (measurable by countably many local sections). These operations commute with $T_L$ by invariance of $p$ and equivariance of the projection.

Each cell contains at most one point of $C$ over each point of $X$, so by unfolding counting measure the squared norms of the summed pieces on $X$ add up to $\|\Phi\|^2$, and likewise for $T_L\Phi$. This gives the inequality on such $\Phi$; density follows by truncating to an exhaustion by $K$-saturated compact sets.
\end{proof}

\paragraph{Integration on the intermediate quotient.}
For unimodular locally compact second countable groups $B\subset P$, $B$ closed, we use
\[
     \int_P a(p)\,dp=\int_{P/B}\int_B a(pb)\,db\,d\dot p .
\]
Construction: choose a countable relatively compact open cover $(V_j)$ of $P$; on a coset $pB$, with $j$ minimal such that $V_j\cap pB\ne\emptyset$, put
$w(p)=\one_{V_j}(p)/\int_B\one_{V_j}(pb)\,db$.
Here $0<\int_B\one_{V_j}(pb)\,db<\infty$, constant on that coset. The choices are Borel by openness of the quotient map. Borel sections can be obtained in a compatible metric by successively choosing the first relatively compact basic open set meeting the fibre, of diameter less than $2^{-j}$ and with closure inside the preceding one. The nested compact closures pick a single point of the closed fibre and the limit of the chosen centres is Borel.

Let $d\dot p$ be the pushforward of $w(p)\,dp$. The formula for $a\ge0$ follows by Tonelli, right translation on $P$ and inversion on $B$; evaluating on $w(p)\phi(pB)$ shows that it determines $d\dot p$, which is left invariant and positive on nonempty opens. For finiteness on compact sets, cover by images of finitely many relatively compact open sets and enlarge their union by multiplying by a compact identity neighborhood in $B$.

The fibre volumes in the enlarged set are bounded below on this cover. Iteration for nested closed unimodular subgroups follows by applying the formula twice and using uniqueness.

Consider measurable functions $B(x,\eta)$, $x\in H(F)$, $\eta\in Y$, with
\[
 B(xk,\eta)=B(x,\eta),\qquad B(r x,r_M\eta)=B(x,\eta),
 \qquad
 \|B\|^2=\int_{R(F)\backslash H(F)}\int_Y |B(x,\eta)|^2\,d\eta\,d\dot x,
\]
where $r\in R(F)$ projects to $r_M$ and $k\in K$. On these functions right convolution $C_L B(x,\eta)=\sum_{yK}L(y)B(xy,\eta)$ satisfies $\|C_L\|\le c=\|T_L\|_{L^2(X)^K}$. For the proof choose a Borel section $\sigma$ of $H(\A^v)/R(\A^v)$ and a unit $L^2$ function $b$ on this quotient. Write $h^v=\sigma(z)r^v$ and let $\eta_0$ be the class of $(1,(r^v)_M)$ in $Y$. Put
\[
                \Phi(hR(E))=b(z) B(h_v^{-1},\eta_0).
\]
Replacing $h$ by $h\gamma$ for $\gamma\in R(E)$ multiplies the two arguments of $B$ on the left by $\gamma_v^{-1}$ and $(\gamma_v)_M^{-1}$ respectively. Hence $\Phi$ is well defined, is $K$-fixed, and intertwines $C_L$ with $T_L$. Disintegrate over $H(\A)/R(\A)$ and the fibre $R(\A)/R(E)$ by the preceding formula. Writing $h=(x^{-1},\sigma(z))r$ turns $B(h_v^{-1},\eta_0)$ into $B(x,r_M M(E))$ by covariance.

Fibre integration is integration over $Y$, and inversion converts the local right quotient to the left one, so $B\mapsto\Phi$ is an isometry up to a fixed positive scalar. Lemma~\ref{lem:colors} gives the bound.

\subsubsection{Two successive compressions}

\sectionopening{Here we extend a parameter $g$ of Section~\ref{sec:rankone} to a spherical parameter $(g,u)$ for $\SL_3$ when $|g|\,|u|^2=1$.}

\begin{proposition}\label{prop:levi}
If $g\in\Sigma_M(E,v)$ and $|g|\,|u|^2=1$, then $(g,u)\in\Sigma_H(E,v)$.
\end{proposition}
\begin{proof}
Use the cocharacter $(a,b)$ with matrix
\[
 t_{a,b}=\diag(\varpi^a,\varpi^{b-a},\varpi^{-b}),\qquad
 w(n t_{a,b} k)=(g/q)^a(u/q)^b .
\]
Write $w'$ for the $M$-wave at $g$. The cells $R(F)\backslash H(F)/K$ are indexed by $b\in\Z$: $R$ removes the upper unipotent and the first simple coroot, and every representative $x$ of the cell has $\min_{1\le j\le3}\ord(x_{3j})=-b$, invariant under both actions. Let $P_b$ be restriction to the cell $b$ followed by extension by zero; $\|P_b\|\le1$ on the preceding induced space. With
\[
       A_j=\sum_{yK} L(y)(P_jw)(y)
\]
one has the pointwise identities
\[
               P_i C_L P_{i+j}w=A_j P_i w .
\]
For $x=n t_{a,i}k$ absorb $k$ by permuting cosets; left multiplication by $n t_{a,i}$ adds $i$ to the cell index and multiplies the wave by $w(x)$. (The identity is pointwise; $w$ need not be square integrable.)

Only the even cells have central representatives for the upper left block. Set $z_j=t_{j,2j}$. Then
\[
 w(rz_j)=w(z_j)w'(r_M),\qquad
 |w(z_j)|^2=q^{-6j}.
\]
The first identity is Iwasawa in $M$, as $z_j$ centralizes $M$. Normalize $\vol(K)=\vol(K\cap R(F))=1$. Integrating $\one_{z_jK}$ shows that the quotient mass of the cell $2j$ is $\vol_R(R(F)\cap z_jKz_j^{-1})^{-1}$, where $R(F)\cap z_jKz_j^{-1}=z_j(R(F)\cap K)z_j^{-1}$ projects onto $K_M$ and conjugation multiplies both column coordinates by $\varpi^{3j}$; so this volume is $q^{-6j}$.

Since $w(z_j)=g^ju^{2j}q^{-3j}$, the hypothesis $|g|\,|u|^2=1$ gives $|w(z_j)|^2=q^{-6j}$; this is its only use. Hence a covariant function supported on the cell $2j$ satisfies
\begin{equation}\label{eq:layer}
                 \|B\|^2=|w(z_j)|^{-2}\|B(z_j,\cdot)\|_Y^2 .
\end{equation}

Let $D=P_0 C_L P_j C_L P_{2j}$; then $\|D\|\le c^2$ and $Dw=A_j^2 P_0 w$. For right $K_M$-fixed $f$ put $E_j f(r z_j k)=f(r_M)$ on the cell $2j$ and $0$ elsewhere (well defined by the stabilizer computation). The functional $Af=(D E_j f)(1)$ is a finite sum over $M(F)/K_M$, left $K_M$-invariant since translation by $k_M$ lifts to left translation on $H(F)$, which commutes with $D$ and fixes evaluation at $1$ on right $K$-fixed functions.

Thus $A$ defines an element of the spherical Hecke algebra of $M$. Choose a pointwise $K_M$-invariant Borel representative of $\psi\in L^2(Y)^{K_M}$ as in Section~\ref{sec:haar}. Put $B_\psi(r z_j k,\eta)=\psi(r_M^{-1}\eta)$ on this cell and zero elsewhere. This induced vector is measurable (use representatives of the countable coset set), and $(D B_\psi)(1,\eta)=T_A\psi(\eta)$. By \eqref{eq:layer}
\[
       \|T_A\|\le c^2/|w(z_j)|,\qquad A w'=A_j^2/w(z_j)
\]
where the second identity uses $P_{2j}w=w(z_j) E_j w'$. The hypothesis $g\in\Sigma_M(E,v)$ enters here: the norm criterion on $M$ gives $|A_j|^2/|w(z_j)|=|Aw'|\le\|T_A\|\le c^2/|w(z_j)|$, so $|A_j|\le c$ for every $j$.

Apply this to the $n$-fold convolution power $L^{*n}$. If $L$ is supported in the cells $|j|\le N_0$, then $L^{*n}$ is supported in $|j|\le nN_0$ (absorb each intervening right $K$-factor in the next bi-$K$ support; upper triangular factors add indices). Hence
\[
              |a_L(g,u)|^n\le(2nN_0+1)c^n.
\]
Let $n\to\infty$ and use Lemma~\ref{lem:norm}. (The two-step compression handles odd $j$ without halving a cocharacter.)
\end{proof}

Choose $\arg u$ with $u,gu\notin\{q,q^{-1}\}$ (finitely many exclusions). On the dual algebra of type $A_2$ the positive-root values are $g,u,gu$. If $g\ne q^{\pm1}$ the $q$-space vanishes and the bracket criterion forces $|g|=1$ under the upper bound for $H$; otherwise $g$ is already allowed in rank one. Thus the no-isolated-vertices case implies the Chevalley assertion in all ranks and hence, by Proposition~\ref{prop:cover} and Theorem~\ref{th:unit}, the split assertion as well.

\subsubsection{General maximal Levi subgroups}\label{sec:maxlevi}

\sectionopening{Here we prove the spectral inclusion for maximal Levi subgroups needed in the induction of Section~\ref{sec:finish}.}

Let $H$ be any Chevalley group, fix a node $i$, and let $M$ be the Chevalley group on the remaining nodes. Write $g'$ for the restriction of the simple-coroot tuple $g$ to these nodes.
\begin{proposition}\label{prop:genlevi}
If $g'\in\Sigma_M(E,v)$ and
\[
                   x_g=(\log |g_j|)_j\in\sum_{j\ne i}\R\alpha_j ,
\]
then $g\in\Sigma_H(E,v)$. Here $x_g$ and the vectors $\alpha_j=(A_{jk})_{k\in I}$ are written in the coordinates of $X_\R=\R^I$ dual to the $c_j$. If $\lambda\in Y$ is nonzero with $\pair{\alpha_j}{\lambda}=0$ for $j\ne i$, the condition says $\pair{x_g}{\lambda}=0$, that is $\prod_k|g_k|^{\lambda_k}=1$ in the coordinates $\lambda=\sum_k\lambda_kc_k$.
\end{proposition}
\begin{proof}
Omitting $E_i,F_i$ and projecting all weights onto the coordinates $j\ne i$ gives a realization of $M$. The projected weights span since projection is onto, and the restricted equations \eqref{eq:matrix} are unchanged. This realizes $M\subset H$ over the fields in use, with $K_M\subset K$. Choose $\lambda\in Y$ with $\pair{\alpha_j}{\lambda}=0$ for $j\ne i$, $\pair{\alpha_i}{\lambda}>0$ and $m=\lambda_i>0$: an integral multiple of the $i$th fundamental coweight, since $(A^{-1})_{ii}>0$ by $A^{-1}=(DA)^{-1}D$.

Let $N$ be the product of the root groups of the positive roots $\sum_jn_j\alpha_j$ with $n_i>0$. It is a subgroup normalized by $M$ (grade the Lie algebra by that coefficient): in characteristic zero $\log$ identifies $N$ with the sum of the positive degree spaces, i.e.\ the strictly raising matrices in the $\lambda$-grading; successive root multiplication recovers logarithm coordinates in increasing degree, and exponentials of the adjoint actions of the remaining positive and negative simple elements preserve these spaces.

Thus $R=N\rtimes M$. It is closed: in block upper triangular matrices for this grading the diagonal projection must lie in $M$ and the unitriangular factor in $N$. These rational conditions give the same product description adelically, since the root coordinates are polynomial over $E$ on the unipotent group and integral outside a fixed finite set of places (alternatively, the compact intersection argument below gives the restricted products directly).

Write $U_M$ for the upper unipotent in $M$. Then $U_H=NU_M$ by the root order, also on integral points (split open cell coordinates). For $nu\in R(F)\cap K$, $u\in M(F)$, decompose $u$ by Iwasawa in $M$: its torus valuation is $0$ by uniqueness for $H$, and the remaining upper unipotent product lies in $K$, hence in $U_H(\OO)$ (the integral upper unipotent is a closed subgroup scheme containing the generic point), so both sets of root coordinates are integral. Hence
\[
             R(F)\cap K=N(\OO)K_M
\]
and the corresponding assertion everywhere. Root parametrizations on the subsystem can be chosen compatibly because each nonsimple root there comes from a subsystem simple root by the subsystem Weyl group.

The group $N$ is unimodular (triangular in logarithm coordinates), and $M$ preserves its volume since its simple additive generators act unipotently on $\operatorname{Lie}N$. The quotient $N(\A)/N(E)$ is compact: in coordinates ordered by increasing degree, right multiplication by a rational root element adds its parameter to its coordinate and changes only coordinates of strictly higher degree, so one reduces successively into the additive domain above, and a rational element relating two reduced points vanishes degree by degree. This gives a Borel fundamental domain with compact closure. Hence $R$ is unimodular and its adelic quotient has finite volume by integrating in $MN$ order as above. The proof of Lemma~\ref{lem:colors} applies to this $R$ since it is a Zariski-closed subgroup defined over $E$, and so does the induced-space norm comparison.

By Lemma~\ref{lem:realind}, the hypothesis $g'\in\Sigma_M(E,v)$ may be taken for this realization of $M$. The local cells $R(F)\backslash H(F)/K$ have index $b=\mu_i$ for $t_\mu$. Every cell has such a representative by Iwasawa in $H$, removing the upper unipotent and the other torus factors on the left, since $U_H=NU_M$ and the torus of $M$ lie in $R$. The index is well defined: if $t_{\mu'}^{-1}r t_\mu\in K$ with $r\in R(F)$, then $t_{\mu'}^{-1}r t_\mu=t_{\mu-\mu'}r_1$ with $r_1\in R(F)$ (the torus normalizes $R$), and Iwasawa in $M$ gives $i$th valuation $\mu_i-\mu'_i=0$. With $w=f_g$, $w'=f_{g'}$ and $P_b,A_j$ as before, the same proof gives
$P_b C_L P_{b+j}w=A_j P_b w$.
For $z_j=t_{j\lambda}$ we have
\[
 w(r z_j)=w(z_j)w'(r_M),\qquad
 |w(z_j)|^2=q^{-2j\pair{\rho_H}{\lambda}}
    =|\det(\Ad(z_j)|_{\operatorname{Lie}N})|_v .
\]
The modulus uses the span condition: exactly the roots in $N$ contribute to the determinant since $\lambda$ is central for $M$, and on the remaining coroots the two half sums pair identically. By the integral parabolic decomposition and centrality in $M$,
\[
 R(F)\cap z_j K z_j^{-1}=z_j N(\OO)z_j^{-1}K_M,
\]
whose projection is $K_M$ (so the extension from the Levi is well defined) and whose volume is $|w(z_j)|^2$. Thus \eqref{eq:layer} holds with cell $mj$ in place of cell $2j$.

Replace the two-step operator by
\[
            P_0 C_L P_j C_L P_{2j}\cdots C_L P_{mj}
\]
with $m$ convolution factors. Its norm is $\le c^m$ and it maps $w$ to $A_j^mP_0w$. Extension and evaluation at its endpoints yield an element of the spherical Hecke algebra of $M$ of norm $\le c^m/|w(z_j)|$ and wave value $A_j^m/w(z_j)$ (including $m=1$ and $j=0$). Hence $|A_j|\le c$, and the convolution-power argument proving Proposition~\ref{prop:levi} finishes the proof.
\end{proof}

\subsection{Spectral transfer and omitted trace values}\label{sec:global}

\sectionopening{In this subsection, we combine transfer at a prescribed place with the exterior-power criterion of Section~\ref{sec:polar} to reduce the upper bound to omission of trace values.}

Let $G$ be a Chevalley group. The transfer theorem allows disconnected diagrams and isolated vertices; the diagram is restricted only in the trace problem.

\subsubsection{The transfer required at a fixed place}

\sectionopening{Here we state the transfer theorem proved in Section~\ref{sec:finish} and construct cyclic extensions with the required local behaviour.}

Call a pair $E,v$ and $F,w$ \emph{convenient} if $F/E$ is Galois of odd prime degree $\ell$, $w$ is the unique place over $v$, and every place of $E$ over the rational prime $\ell$ splits completely in $F$. In this subsection $F$ denotes an extension of number fields. Write $f(w/v)$ for residue degree and $e(w/p)$ for absolute ramification index at residue characteristic $p$.

\begin{theorem}[Fixed-place transfer]\label{hyp:bc}
Let $W=W(G)$ be the Weyl group. For every convenient pair of degree $\ell$ with $\ell\nmid |W|$,
\[
   g\in\Sigma_G(E,v)\quad\Longrightarrow\quad
   g^{f(w/v)}\in\Sigma_G(F,w).
\]
Powers are coordinatewise. In particular this holds for $\ell>N_G$, where $N_G$ is the largest prime divisor of $2|W|$, a threshold independent of the field, the place and the dimension of the realization.
\end{theorem}
This is proved in Sections~\ref{sec:isolate}--\ref{sec:finish}, independently of the trace hypothesis below. Only an inclusion of local joint spectra is asserted, with no choice of an individual global representation; matching outside an unspecified finite set would not suffice, as it leaves open exactly the place to be controlled.

\begin{lemma}\label{lem:fields} For any odd prime $\ell$ away from the residue characteristic at $v$, there is a convenient degree-$\ell$ extension with $v$ inert. If $\ell\mid q_v-1$, there is also a convenient degree-$\ell$ extension with $v$ totally ramified.

\end{lemma}
\begin{proof} Put $K=E(\zeta_\ell)$ and $\Delta=\operatorname{Gal}(K/E)$. The cyclotomic character $\chi$ embeds $\Delta$ in the cyclic group $\mathbf F_\ell^\times$. Choose $u\mid v$ in $K$ and write $D$ for its stabilizer. Reduction $\mu_\ell\to\kappa(u)^\times$ is injective: if $1\ne\zeta\in\mu_\ell$ and $\zeta\equiv1$ at $u$, then $0=\sum_{k=0}^{\ell-1}\zeta^k\equiv\ell\not\equiv0$. For $a\in\mathcal O_K$ form

$$b=\prod_{\sigma\in\Delta}\sigma(a)^{[\chi(\sigma^{-1})]},$$

where brackets mean representatives in $\{1,\ldots,\ell-1\}$. Choose $a\equiv1\bmod \ell^3\mathcal O_K$ and $a\equiv1$ at every prime over $v$ other than $u$, using the Chinese remainder theorem to impose the extra condition at $u$ below. Then $b\equiv1\bmod\ell^3\mathcal O_K$ and reindexing the product gives $\tau b\equiv b^{[\chi(\tau)]}\bmod K^{\times\ell}$.

For inertness choose $a$ reducing to a generator of $\kappa(u)^\times$, of order $M$ ($\kappa(u)^\times$ is cyclic: a finite subgroup of exponent $r$ of a field's multiplicative group has $\le r$ elements, and in a finite abelian group the exponent is attained by a product of elements of coprime prime-power orders).

Let $\eta=\bar a^{M/\ell}$, a primitive $\ell$-th root of unity. Factors with $\sigma\notin D$ reduce to $1$, and $\sigma\in D$ acts by $\eta\mapsto\eta^{\chi(\sigma)}$ ($\eta$ is the reduction of an $\ell$-th root of unity). Hence $\bar b^{M/\ell}=\eta^{|D|}\ne1$, so $\bar b\notin\kappa(u)^{\times\ell}$. For total ramification, $q_v\equiv1\bmod\ell$ implies that all reduced $\ell$-th roots belong to $\kappa(v)$, so $D$ is trivial by injectivity on roots.

Choose $a$ with $\operatorname{ord}_ua=1$ by specifying it modulo $u^2$. Only the factor $\sigma=1$, of exponent $[\chi(1)]=1$, contributes to $\operatorname{ord}_ub$, so $\operatorname{ord}_ub=1$.

In either case $b\notin K^{\times\ell}$. Put $M'=K(\beta)$, $\beta^\ell=b$: the splitting field over $K$, with nontrivial $\operatorname{Gal}(M'/K)\hookrightarrow\mu_\ell$, $\sigma\mapsto\sigma(\beta)/\beta$, so $[M':K]=\ell$. All $\tau\in\Delta$ extend to $M'$ with $\beta\mapsto c_\tau\beta^{[\chi(\tau)]}$ by the reindexing identity. These lifts commute with the generator $\beta\mapsto\zeta_\ell\beta$.

Thus $M'/E$ is Galois and abelian, since its kernel is central and its quotient cyclic. Let $F$ be the fixed field of the subgroup of order $|\Delta|$ in this abelian group. Then $F/E$ is cyclic of degree $\ell$ and $[M':F]$ is prime to $\ell$. Above $u$, the first choice gives residue degree $\ell$ over $K$ (no $\ell$-th root of $b$ reduces into $\kappa(u)$), and the second gives ramification index $\ell$ over $K$ ($\ell\operatorname{ord}_{U}(\beta)=e(U/u)$ for $U\mid u$). Multiplicativity in the towers $E\subset K\subset M'$ and $E\subset F\subset M'$ transfers this to $F/E$.

At a completion of $K$ above $\ell$ let $t=\operatorname{ord}\ell>0$. For $P(X)=X^\ell-b$,
\[
    \operatorname{ord}P(1)\ge3t>2t=2\operatorname{ord}P'(1).
\]
Newton iteration $x\mapsto x-P(x)/P'(x)$ from $1$ keeps $x$ a unit, so $\operatorname{ord}P'(x)=t$; by Taylor expansion a residual of valuation $s>2t$ is replaced by one of valuation $\ge2(s-t)$, with an increment of valuation $s-t$. By completeness $P$ has a root, hence all its roots. So the local degree of $M'/E$ above $\ell$ divides $|\Delta|$, and that of $F/E$ divides both $|\Delta|$ and $\ell$: complete splitting. \end{proof}

\paragraph{Towers.} For $q=q_v>1$ and any prime $d>\max(q,N_G,2)$ (in Theorem~\ref{th:conditional} $d$ is moreover taken large enough that $\ker(T_g^d-q^d)=\ker(T_g-q)$ and $q^d\ge Q_1$), apply the inert construction with $\ell=d$, so $q_w=q^d$. Take a prime $\ell\mid 1+q+\cdots+q^{d-1}$. Then $q^d\equiv1\bmod\ell$, and $q\not\equiv1\bmod\ell$ (else $\ell=d$, contradicting $1<q<d$); so $q$ has order $d$ modulo $\ell$ and $\ell>d$. Apply the ramified construction repeatedly with this $\ell$ to the current field and distinguished prime: $q_w=q^d$ is unchanged and each step multiplies $e(w/p)$ by $\ell$, so $e(w/p)$ is unbounded. By Theorem~\ref{hyp:bc} these primes inherit $g^d$ in their spectra.

\subsubsection{The precise trace problem}

\sectionopening{Here we formulate an omission problem for squared traces on a product group and relate it to the nilpotence orders of Section~\ref{sec:polar}.}

For the rest of this subsection assume the diagram is nonempty with no isolated vertices.
Take a faithful graded dual module $V$ as in Theorem~\ref{th:exterior}, now writing $g$ for the simple-root tuple on the dual side. For a module $W$ obtained using tensor powers, let $P$ be an idempotent commuting with the Lie algebra; it preserves weight spaces ($A$ is invertible), hence commutes with $D_W(g)$. Set
\[
 \chi_P(g)=\tr(D_W(g)P),\qquad
 \ell_P(Q,g)\le k\ \Longleftrightarrow\
        \pi_W(x)^{k+1}P=0\quad\text{for every }x\in\ker(T_g-Q)
\]
where $Q>1$ and $T_g$ is the grading automorphism on the dual Lie algebra. Put $\ell_P(Q,g)=0$ if $P=0$. On the product group use the direct sum of the two dual algebras and both torus actions. Let
\[
 P_{j,N}=\Big(\frac1{j!}\sum_{\sigma\in S_j}\operatorname{sgn}(\sigma)\,\sigma\Big)^{\otimes N}
 \quad\text{on }(V^{\otimes j})^{\otimes N};
\]
it commutes with the action and $\im P_{j,N}=(\Lambda^j V)^{\otimes N}$.

\begin{hypothesis}[Omission of values on a product]\label{hyp:gap}
For $G$ there exist such a $V$ and a nonnegative integer $r$ independent of $j,N$. For each prime $p$, $1\le j\le\dim V$ and $N\ge1$, decompose $P_{j,N}$ as a finite sum of equivariant idempotents $P$ satisfying $P_{j,N}P=P$. For each $P$ there is a second graded module with an equivariant projector $P'$ such that $t(x)=\chi_{P'}(\tau(x))$ is real, continuous, positive at zero and nonconstant on every neighborhood of zero along a continuous unitary curve $\tau(0)=1$. For these choices require the following estimate.

For every integer $k\ge0$ there are $C\ge0,Q_0>1$ such that for all integers $Q\ge Q_0$ and all $\xi$ with $\ell_{P\boxtimes P'}(Q,\xi)\le k$, there exist a neighborhood $U$ of $\xi$ and a threshold $e_0$ with the property below. For every number field $F$ and $w\mid p$ with $q_w=Q$, $e(w/p)\ge e_0$, and every interval
\[
                     C Q^{k+r}\le a<b,
\]
there is an $s\in(a,b)$ such that for every $\eta\in U\cap\Sigma_{G\times G}(F,w)$ one has
\begin{equation}\label{eq:omit}
       |\chi_{P\boxtimes P'}(\eta)|^2\ne s .
\end{equation}
The decomposition and second factors are chosen before $k$ and $Q$.
\end{hypothesis}

For the smaller module of Section~\ref{sec:polar} the decompositions are elementary: $P_{j,N}$ is orthogonal, invariant subspaces have invariant orthogonal complements (the generators are paired by adjoints), and splitting off minimal nonzero invariant subspaces of $\im P_{j,N}$ gives a finite sum of commuting equivariant orthogonal projections. For the variation, $P'$ can be the projection on any nontrivial summand of the second copy of this module.

For example, take $i$ for which the simple Cartan element acts nontrivially on $\im P'$. On the dual simple-coroot circle $\tau(x)_j=\exp(\mathrm i x A_{ij})$,
\[
 t(x)=\sum_m n_m\cos(mx),\qquad t''(0)=-\sum_m n_m m^2<0,
\]
where $n_m$ is the multiplicity of the integral eigenvalue $m$, symmetric in $m$ by the rank-one reflection.

This gives the variation property, but no reason for \eqref{eq:omit}. Decompositions are allowed because omission may hold for each summand character without holding for their sum. The specific loss suggested by the product construction is
\[
           r=|W(G\times G)|+|\Phi^+(G\times G)|+1,
\]
where $W$ denotes the Weyl group and $\Phi^+$ the positive roots. Any fixed loss suffices. Along the route of Sections~\ref{sec:words}--\ref{sec:transmember} the smaller loss $r=|W|$ suffices (see the end of Section~\ref{sec:ann}), giving exponent $k+|W|$. Section~\ref{sec:gxhpowers} reduces the loss to one.

\begin{proposition}[From an omitted value to a bound]\label{prop:trace}
Assume Hypothesis~\ref{hyp:gap}. Fix $j,N,p,k$ and $P_0=P_{j,N}$. There exist $C_1,Q_1$ such that for every $Q\ge Q_1$ and $g$ with $\ell_{P_0}(Q,g)\le k$ there is $e_1=e_1(Q,g)$ for which
\begin{equation}\label{eq:deep}
                |\chi_{P_0}(g)|\le C_1(\sqrt Q)^{k+r}
\end{equation}
whenever $g\in\Sigma_G(F,w)$, $w\mid p$, $q_w=Q$ and $e(w/p)\ge e_1$.
\end{proposition}
\begin{proof}
By $P_0P=P$, $\ell_P(Q,g)\le k$ for each summand $P$. At $(g,1)$ the second Lie summand has no $Q$-eigenvector ($Q>1$), so the product projector has length $\le k$; apply Hypothesis~\ref{hyp:gap} at $\xi=(g,1)$. Once the place is fixed past the required depth, $(g,\tau(x))\in\Sigma_{G\times G}(F,w)$ for all $x$, since $\tau(x)$ occurs by Theorem~\ref{th:unit}. (Use the product probability, the product wave and products of the approximate unit vectors; for finitely many double cosets both errors are small by the triangle inequality, the operators being bounded.)

Suppose $t(0)^2|\chi_P(g)|^2>CQ^{k+r}$. Then the same strict inequality holds for small $x$, with $(g,\tau(x))\in U$, where
\[
    |\chi_{P\boxtimes P'}(g,\tau(x))|^2=|\chi_P(g)|^2t(x)^2,
\]
as trace is multiplicative on $\boxtimes$. As $t>0$ is continuous and nonconstant near $0$, so is $t^2$, and these squared traces fill an interval of positive length above $CQ^{k+r}$, contradicting \eqref{eq:omit}.

Hence $|\chi_P(g)|\le(\sqrt C/t(0))(\sqrt Q)^{k+r}$; summing over $P$ and taking maxima of the finitely many thresholds gives \eqref{eq:deep}. The argument uses one interval, chosen after the neighborhood and depth, and one omitted value for all spectral points in that neighborhood.
\end{proof}

\begin{remark}[Uniformity of the omitted value, and the separate roles of the spectral bound and transfer]\label{rem:uniformomit}
The order of quantifiers in \eqref{eq:omit} is essential. The proof of Proposition~\ref{prop:trace} produces, at one fixed place $w$, a whole interval of values $|\chi_P(g)|^2t(x)^2$ realized by the different spectral points $(g,\tau(x))\in U\cap\Sigma_{G\times G}(F,w)$. The contradiction uses that in Hypothesis~\ref{hyp:gap}, once $U,e_0$ and the place are fixed, each admissible interval $(a,b)$ contains a single $s$ with
\[
 s\ne|\chi_{P\boxtimes P'}(\eta)|^2\qquad(\eta\in U\cap\Sigma).
\]
Choosing $s$ separately for each $\eta$ would give no bound. All parameters here occur at $(F,w)$, since $g\in\Sigma_G(F,w)$ and Theorem~\ref{th:unit} supplies both $1$ and $\tau(x)$ there without transfer.

The spectral bound and transfer enter separately. Proposition~\ref{prop:trace} uses only the hypothesis at one place $w$ with $q_w=Q$ and $e(w/p)\ge e_1(Q,g)$, and its constant $C_1$ depends on $j,N,p,k$ but not on the place. Theorem~\ref{hyp:bc} is used only in the proof of Theorem~\ref{th:conditional}, and only along the tower, first for $g$ at the inert step (giving $g^d$) and then for $g^d$ at each ramified step, to put $g^d$ into $\Sigma_G(F,w)$ at such a place, with $q_w=q^d$ and arbitrarily large ramification (the Towers paragraph).

This use of transfer says nothing about other spectral points and needs no uniformity in $\eta$. The order of choices there is $g$, then $j,N,k$, then the prime $d$ (with $q^d\ge Q_1$), then $e_1(q^d,g^d)$, then the ramified part of the tower.
\end{remark}

\begin{theorem}[Conditional reduction]\label{th:conditional}
Hypothesis~\ref{hyp:gap} for the stated Chevalley groups implies an affirmative answer to Question~\ref{q:global} for all the given data.
\end{theorem}
\begin{proof}
Fix $g\in\Sigma_G(E,v)$ with $v\mid p$, $q_v=q$. Fix $j,N$ and put $k=N\ell_j$ at $(q,g)$. For all sufficiently large primes $d$ one has
\[
                 \ker(T_g^d-q^d)=\ker(T_g-q).
\]
Indeed on the root space of $\beta$ the condition is $(g^\beta/q)^d=1$, which for $g^\beta/q\ne1$ holds for at most one prime $d$ (its order); there are finitely many roots, and both kernels vanish on the Cartan. The product of alternating projectors therefore has length $k$ at $(q^d,g^d)$, by the multinomial calculation in Corollary~\ref{cor:amp}. Take $d$ also large enough for $q^d\ge Q_1$. Obtain the threshold $e_1(q^d,g^d)$ from Proposition~\ref{prop:trace}.

Only now construct the ramified part of the tower from Lemma~\ref{lem:fields}. Theorem~\ref{hyp:bc} preserves the occurrence of $g^d$ up to a place $w$ with $e(w/p)\ge e_1(q^d,g^d)$, and Proposition~\ref{prop:trace} gives
\[
           |\tr(\Lambda^j(D_g^d))|^N\le C_1(\sqrt q)^{d(N\ell_j+r)} ,
\]
with $C_1$ independent of $d$. Corollary~\ref{cor:amp} gives the assertion for every nonempty diagram with no isolated vertices; the empty case is Theorem~\ref{th:unit}, and Section~\ref{sec:red} finishes the reduction. This proves the reduction in Theorem~\ref{th:main}(iii).
\end{proof}

\begin{corollary}[The one summand needed at a cut]\label{cor:onedet}
For the conclusion of Theorem~\ref{th:conditional} it suffices to have the omission estimate for one summand at each strict cut, for arbitrarily large $N$ and with losses $r_N=o(N)$. More precisely, for each ordering of the weight heights and each strict cut at $j$, let $L_j$ be the top determinant line in $\Lambda^j V$. Require the estimate for a single equivariant projector with image contained in $\im P_{j,N}$ and containing $L_j^{\otimes N}$.

The choices may depend on the ordering, $p,j,N$ and must be made before $Q$. Only points $(g,1)$ are needed as centers of the neighborhoods.
\end{corollary}
\begin{proof}
There are finitely many weak orderings. Even with ties away from the cut, the top eigenspace of the real height operator on $\im P_{j,N}$ is the line $L_j^{\otimes N}$, of height $NS_j$. All projectors commute with this operator, so each summand acts on the line by $0$ or $1$, and exactly one acts by $1$. For the orthogonal decomposition above this summand is irreducible, hence is the submodule generated by the line.

For the weaker assumption use the chosen projector alone. Its length is at most $N\ell_j$ and the first part of the proof of Proposition~\ref{prop:trace} applies without summation. The powered characters on its image have a unique leading contribution of modulus $(\sqrt q)^{dNS_j}$ and all others are exponentially smaller for fixed $N$ as $d\to\infty$.

The same towers and $d$th roots give $NS_j\le N\ell_j+r_N$; finish as in Corollary~\ref{cor:amp}.
\end{proof}

\begin{remark}[The converse estimate and the order of implication]\label{rem:converseorder}
Conversely Arthur form for $g$ implies for every equivariant projector and all $d\ge1$
\[
       |\chi_P(g^d)|\le\operatorname{rank}(P)(\sqrt q)^{d\ell_P(q,g)} .
\]
Indeed the triple acts on $\im P$, and by the string calculation the highest neutral weight is at most the length, which bounds each weight contribution. As the $Q$-space can only shrink in a small neighborhood (fixed $Q$), a universal Arthur assertion would yield the local upper estimate and the required omission, with loss $r=0$.

This converse cannot be used to supply Hypothesis~\ref{hyp:gap}. Transfer alone also leaves the basic real exponent unchanged, since $\log_{q^d}|g_i^d|=\log_q|g_i|$.
\end{remark}

\subsection{A sufficient construction for trace exclusion}\label{sec:omit}

\sectionopening{In this subsection, we give sufficient geometric and numerical conditions for the omission of trace values in Section~\ref{sec:global}.}

We give sufficient conditions for Hypothesis~\ref{hyp:gap}, isolating a problem on constructing cycles with coefficients, and prove the numerical and linear implications, uniformly in the spectral point. The unconditional conclusions of Theorem~\ref{th:main} do not assume that these cycles exist.

\subsubsection{Exact local vectors from the approximate spectrum}

\sectionopening{Here we pass from the simultaneous approximation of Section~\ref{sec:question} to an exact spherical eigenvector in a unitary representation.}

Let $\eta$ be in the product spectrum. For simplicity use $G,K$ temporarily for the local product and its compact subgroup. Write $\pi$ for translation in the adelic Hilbert space. For a net of approximate unit vectors $\phi$ as in Definition~\ref{def:spec}, linearity of the inner product in the first argument gives
\[
 \pair{\pi(x)\phi}{\phi}=\frac{\pair{T_x\phi}{\phi}}{[K:K\cap xKx^{-1}]}
      \longrightarrow c(x)=\frac{a_x(\eta)}{[K:K\cap xKx^{-1}]} .
\]
(The net is indexed by finite sets of double cosets and decreasing tolerances.) On symbols $[x]$ put $\pair{[x]}{[y]}=c(y^{-1}x)$, positive semidefinite as a limit of Gram matrices; quotient by the null space and complete. Left translation gives a unitary representation $\rho$, continuous since finite sums have open stabilizers and are dense.

The cyclic unit vector $\xi=[1]$ is $K$-fixed, and $\|(T_x-a_x(\eta))\xi\|^2=\lim\|(T_x-a_x(\eta))\phi\|^2=0$ for each $x$. For any subgroup $\Gamma\subset G$ and $z\in\C[\Gamma]$ we have
\[
                      \|\rho(z)\|\le\|\pi(z)\|.
\]
Indeed apply the estimate for $\pi$ to finite sums of translates of $\phi$ and pass to the same Gram limits. In particular $xI\mapsto\rho(x)\xi$ gives an equivariant function of constant norm one for any subgroup $I\subset K$. Passage to a different probability model for the $\Gamma$-action requires its own norm comparison.

Since $T_x^*=T_{x^{-1}}$, we have $a_{x^{-1}}(\eta)=\overline{a_x(\eta)}$. The Satake involution and separation of Weyl orbits in Section~\ref{sec:sat} give $\eta^{-1}\in W\bar\eta$. The coefficients of $\chi_P$ are the weight multiplicities of $\im P$, which the simple reflection representatives permute. Hence $\chi_P(\eta^{-1})=\chi_P(\bar\eta)=\overline{\chi_P(\eta)}$, giving the squared modulus below.

\subsubsection{The lattice and probability space for the trace estimate}\label{sec:lattice}

\sectionopening{Here we construct a cocompact lattice and a probability action for the product group in Section~\ref{sec:global}.}

We construct a cocompact local lattice of arbitrarily large injectivity radius to which the spectral vector above applies, together with symmetries and arithmetic coordinates on the probability space. Here $G$ is again a Chevalley group, including a product, in the given faithful matrix realization of dimension $m$, and $F=E_v$. If $m=0$ all groups and lattices in this subsubsection are trivial, so take $m>0$.

\begin{proposition}\label{prop:lattice}
For any $0\ne c\in\OO_F$ there exists a finitely generated discrete cocompact subgroup $\Gamma\subset G(F)$ with algebraic matrix entries such that
\begin{equation}\label{eq:trdeep}
    \gamma\in\Gamma,\quad c\,\tr\gamma,\ c\,\tr(\gamma^{-1})\in\OO_F
                       \quad\Longrightarrow\quad \gamma=1 .
\end{equation}
On $X_G$ with invariant probability take the algebra of all Borel sets. The action of $\Gamma$ preserves it and commutes with measure-preserving symmetries whose only joint $L^2$ invariants are the constants. The representation $\rho$ above restricted to $\Gamma$ satisfies the weak containment of Section~\ref{sec:av}.
\end{proposition}
\begin{proof}
Let $p$ be the residue characteristic of $F$. There is a totally real number field $k$ with a place $u$ such that $k_u=F$: take an integral primitive element of $F/\Q_p$ of degree $a$ and approximate its monic minimal polynomial by a monic rational polynomial of the same degree, at the same time approximating a monic real polynomial having $a$ distinct real roots.

Rational approximation in the two topologies follows by first taking a rational approximation at $p$, then adding multiples of a large power of $p$ with arbitrarily large denominator prime to $p$. Near the real polynomial all roots are still real by sign changes on disjoint intervals. Near the local polynomial there is a root in $F$ arbitrarily close to the original element.

For the latter assertion let $P$ be the approximating polynomial and $x_0$ the original element. Then $|P'(x_0)|$ is nonzero and independent of the approximation, and Newton iteration converges once $|P(x_0)|<|P'(x_0)|^2$: the correction $\epsilon=P(x_0)/P'(x_0)$ satisfies $|\epsilon|<|P'(x_0)|$, hence $|P'(x_0-\epsilon)|=|P'(x_0)|$ by integrality and $|P(x_0-\epsilon)|\le|\epsilon|^2$.

The powers through degree $a-1$ of the resulting root are still a basis by continuity of the determinant. Thus the rational polynomial is irreducible already over $\Q_p$, and adjoining its root gives $k$.

Choose a positive rational integer $b$ with $-b$ sufficiently close to $1$ in $\Q_p$ to be a square there by the same iteration, including when $p=2$. Then $L=k(\sqrt{-b})$ is totally imaginary quadratic over $k$, split at $u$. Write a bar for its involution. The automorphism
\[
                 \iota(g)=B^{-1}(g^{\mathsf t})^{-1}B
\]
preserves $G$ and satisfies $\iota^2=1$: the positive symmetric integral matrix in \eqref{eq:matrix} pairs the two simple generators, so $\iota$ interchanges their root groups up to sign; these generate over an algebraic closure, and $\iota$ is rational. Write $\mathbf G$ for the algebraic group of Proposition~\ref{prop:group}. Form the $k$-group $H$ given over any $k$-algebra $R$ by
\[
             g\in\mathbf G(L\otimes_k R),\qquad \bar g=\iota(g).
\]
Writing entries in a $k$-basis of $L$ gives algebraic equations and a faithful action on $L^m$ viewed as a $2m$-dimensional $k$-space. After extension to $L$ the two factors are exchanged and projection to the first identifies $H_L$ with $G_L$. Thus $H$ is connected semisimple, has no algebraic characters and $H(k_u)\simeq G(F)$. At every real place its group is compact, being a closed subgroup satisfying $g^*Bg=B$ for the positive Hermitian form $B$.

A rational unipotent element is the identity, since at one real place a unitary unipotent matrix is the identity. Therefore $H(k)\backslash H(\A_k)$ is compact by Borel \cite[Theorem 5.6(ii), p.~21]{Borel}, using inversion.

Take $K^u$ compact open away from $u$, using the whole compact group at infinity and imposing integral matrix entries and integral inverses over $L$ at all other places. These conditions give the integral compact outside finitely many primes by clearing denominators in a faithful matrix model. We may also take smaller congruence subgroups at any finite set of places. Project
\[
             H(k)\cap(H(k_u)\times K^u)
\]
to $G(F)$. The projection is injective (by the embedding $L\hookrightarrow F$) with discrete image ($C\times K^u$ meets $H(k)$ in a finite set for compact $C\subset H(k_u)$). It is cocompact: the image of $H(k_u)\times K^u$ in the compact adelic quotient is open and closed (its complement is a union of open double cosets), and by openness homeomorphic to the quotient of $H(k_u)\times K^u$ by the intersection on the left; projecting away $K^u$ gives the compact local quotient.

For $g$ in the intersection put $t=\tr g\in L$. Then $\bar t=\tr(g^{-1})$, $|t|\le m$ at every archimedean embedding, $t$ is integral at finite places off $u$, and the two integrality assumptions in \eqref{eq:trdeep} bound its denominators at both places over $u$ by $\ord_F c$. So $t$ lies in a fixed fractional ideal and a bounded archimedean box, a finite set.

At one further finite place impose a sufficiently deep congruence to the identity, forcing $t=m$ among these finitely many possibilities. A unitary matrix of trace $m$ in dimension $m$ is the identity, by taking real parts of its eigenvalues. This proves \eqref{eq:trdeep}.

Finally $G(F)$ is compactly generated (Iwasawa, the integral group and generators of the cocharacter lattice; root elements with arbitrary parameter are conjugates of integral ones by torus powers with nonzero root valuation). Let $C$ be a compact symmetric generating set and $D$ a compact set containing $1$ with $G(F)=\Gamma D$, obtained from a finite cover of the compact quotient by images of relatively compact opens.

Writing successive partial products of elements of $C$ as $\gamma_i d_i$, taking $d_i=1$ at both endpoints of a word for an element of $\Gamma$, shows that the finite set $\Gamma\cap D C D^{-1}$ generates $\Gamma$. All entries lie in the chosen embedded number field.

The action on $X_G$ at $v$ commutes with all translations away from $v$. To check ergodicity of the latter, lift an invariant $L^2$ function to the adelic group. The lift is locally integrable by quotient integration and invariant almost everywhere under each away translation. Fubini in the translating element and the argument then gives a function of the $v$-coordinate alone almost everywhere.

Indeed the values at two independent away coordinates agree for almost every such pair, by the Haar change of variables from a translation and its argument. The function of the $v$-coordinate is locally integrable and right invariant almost everywhere under each element of $G(E)$. This subgroup has dense image in $G(F)$ because $E$ is dense in $F$ and the simple root groups generate.

Local $L^1$ continuity of translation (approximate by compactly supported continuous functions) extends invariance to every local element, and a second Fubini argument gives constancy. All translations preserve Borel sets and probability. Finally Borel step functions are dense in $L^2$ (truncate and approximate by finite ranges), so the preceding group-algebra norm bound is exactly the weak containment required.
\end{proof}

\paragraph{Local injectivity.}
Given a compact set $D\subset G(F)$, choose $c$ clearing the denominators of both traces on $DD^{-1}$. Then $x\Gamma x^{-1}\cap DD^{-1}\subseteq\{1\}$ for every $x\in G(F)$. Thus every translate $xD$ embeds in $\Gamma\backslash G(F)$. In particular one may take $D$ to be a finite union of compact open double cosets and all their products of bounded length.

For any open Iwahori subgroup $I$, $\#(\Gamma\backslash G(F)/I)<\infty$ by compactness. With $I$ included in $D$ their stabilizers are trivial. Take $I\subset K$ and use a union $D$ of $I$-double cosets containing the prescribed products and $I$. If $\gamma x d_1 I=x d_2 I$ for $d_i\in D$, then $x^{-1}\gamma x\in d_2 I d_1^{-1}\subset DD^{-1}$.

Local chamber sums therefore retain their multiplicities over the prescribed range. The equivariant function $xI\mapsto\rho(x)\xi$ yields a vector on this finite set with transport by $\rho(\Gamma)$.

\paragraph{Arithmetic coordinates.}
Let $s:X_G\to G(\A)$ be a Borel section, obtained by using successively the first available chart in a countable cover by local sections of the discrete quotient. Write $\widehat\gamma$ for the element at $v$ and set
\[
       a(\gamma,x)=s(\gamma x)^{-1}\widehat\gamma s(x)\in G(E).
\]
It is Borel with countable range, and $a(\gamma\delta,x)=a(\gamma,\delta x)a(\delta,x)$. Adjoin to $E$ inside $\A$ the entries of $\widehat\gamma$ for a finite symmetric generating set. The resulting $\Q$-algebra $R$ is finite dimensional: each new entry is algebraic over $\Q$ (it is algebraic at one place and $0$ or $1$ elsewhere, so multiplying an annihilating polynomial by the corresponding linear factors annihilates all its values), and successive reduction of powers by monic polynomials bounds the dimension. $R$ contains all entries for the whole group.

For a rational basis $B_j$ of $\operatorname{Mat}_m(R)$ the adelic coordinates
\[
                    u_j(x)=\tr(B_j s(x)^{-1})
\]
separate points, by the inclusion of the matrix units in the span. They transform by the rational matrix of the dual action associated to
\[
 B_j\longmapsto\widehat\gamma^{-1} B_j a(\gamma,x).
\]
In fact
\[
    s(\gamma x)^{-1}=a(\gamma,x)s(x)^{-1}\widehat\gamma^{-1},
\]
so the new $j$th coordinate is the combination with coefficients from the expansion of the displayed matrix. This is a rational representation of the countable group $G(E)\times\Gamma$, evaluated at its cocycle $(a(\gamma,x),\gamma)$, since the substitution on matrices reverses products.

Separate the archimedean coordinates by a real basis and all places over each rational prime $l$ by a $\Q_l$-basis. These are measurable coordinates with the same rational matrix repeated in blocks. Each fixed pair in $G(E)\times\Gamma$ acts by integral matrices at all sufficiently large $l$ depending on the pair, since it has finitely many rational denominators.

This gives no covering of an algebraic variety with the required incidence properties.

\paragraph{Simultaneous choice in a larger linear group.}
An embedding into a space of ordinary lattices needs a stronger version of this construction. Let $F/F_0$ be an extension of finite extensions of $\Q_p$. Fix any $F_0$-linear coordinates on $F^m$, write $N=m[F:F_0]$, and let
\[
              j:G(F)\longrightarrow J_0=\SL_N(F_0)
\]
be the resulting restriction of scalars. Its determinant is $\operatorname{N}_{F/F_0}(\det)=1$ (over an algebraic closure the matrix is a direct sum over embeddings). Write $H_0=j(G(F))$ and $A_0=\OO_{F_0}^N$. A full lattice is $gA_0$ with $g\in\GL_N(F_0)$, of level $-\ord\det g$. Write $\pi_0$ for a uniformizer of $F_0$.

\begin{proposition}[Two compatible lattices]\label{prop:paired}
For any $D\ge0$ integral and $0\ne c\in\OO_F$, one can arrange in Proposition~\ref{prop:lattice} that $j(\Gamma)=H_0\cap\Gamma'$ for a discrete finitely generated cocompact $\Gamma'\subset J_0$ satisfying \eqref{eq:trdeep} over $F_0$ with $\pi_0^D$. It has finitely many orbits of full lattices at each fixed level. For $\gamma'\in\Gamma'$ one has the implications
\begin{align*}
   \pi_0^D A\subseteq\gamma' A\ \text{for some full lattice }A
               &\ \Longrightarrow\ \gamma'=1,\\
   \pi_0^D h A_0\subseteq\gamma' g A_0\ \text{for some }h,g\in H_0
               &\ \Longrightarrow\ \gamma'\in j(\Gamma).
\end{align*}
\end{proposition}
\begin{proof}
Realize $F_0$ as the completion of a totally real $k_0$ at $u_0$ as before. Choose a totally real extension $k/k_0$ of degree $[F:F_0]$ realizing $F/F_0$ there, with a single place $u$ above $u_0$. Use the same polynomial argument, approximating a primitive polynomial at $u_0$ and a monic polynomial with separated real roots at all real embeddings.

To justify the approximation, first choose coefficients in $k_0$ close at $u_0$ by density. Add elements of $p^a\OO_{k_0}/b$ for fixed large $a$ and arbitrarily large positive rational integers $b$ prime to $p$. Their archimedean lattice mesh tends to zero while the local perturbation remains small. The local root with independent powers proves irreducibility of the full degree over $F_0$ and gives just one completion.

Take $L_0=k_0(\sqrt{-b_0})$ split at $u_0$ as above, and $L=kL_0$. Choose the embedding of $L$ in $F$ extending the chosen embeddings of $k$ in $F$ and of $L_0$ in $F_0$. The two extensions defining this compositum are disjoint over $k_0$ because $k$ is totally real and $L_0$ is imaginary quadratic over $k_0$.

Use $H$ over $k$ as in the preceding proof. On $L^m$ viewed over $L_0$ take the Hermitian form
\[
            B'(x,y)=\operatorname{Tr}_{L/L_0}(\bar x^{\mathsf t} B y).
\]
It is positive definite at every infinite place since there it is a sum of positive forms over the real extensions. Let $\mathbf J$ be its special unitary group over $k_0$. It becomes $\SL_N$ over $L_0$, by projection to the first factor after splitting. The group obtained from $H$ by restriction from $k$ to $k_0$ is a closed subgroup $\mathbf H$ of $\mathbf J$.

Explicitly in a $k_0$-basis of $k$, require the matrices to commute with $k$-multiplication and to satisfy the original equations of $H$ coefficient by coefficient. They preserve $B'$ and the determinant is one by the same norm formula. In particular $\mathbf H(k_0)=H(k)$ and $\mathbf H(F_0)=H(F_0\otimes_{k_0} k)=H(F)$. Identifying $\mathbf J(F_0)$ with $J_0$ by projection and the prescribed coordinates gives precisely $H_0$ inside it.

(The change from a global basis to the prescribed local one need not be algebraic; only entries in $G(F)$ must be.)

Both groups are connected semisimple (over an algebraic closure $\mathbf H$ becomes a product) with compact real groups. By the preceding use of Borel, imposing a compact open level away from $u_0$ in $\mathbf J$ and its intersection with $\mathbf H$ gives uniform lattices $\Lambda\subset J_0$ and $\Lambda_H=\Lambda\cap H_0$ in the two groups.

Equality with the intersection follows because a rational element satisfying the closed subgroup equations in one completion satisfies them over $k_0$, checking the equations before the local change of basis. Use the integral level of the preceding proof in a fixed global $L_0$-basis of $L^m$. The subgroup $\Lambda_H$ comes from elements of $H(k)$, so its inverse image under $j$ has algebraic entries.

We claim that for any compact $Z\subset J_0$ a further congruence level gives a subgroup $\Lambda'\subset\Lambda$ of finite index with
\begin{equation}\label{eq:nearpair}
             \Lambda'\cap H_0 Z H_0\ \subset H_0 .
\end{equation}
Write $H_0=\Lambda_H C$ with $C$ compact. The set $\Lambda\cap C Z C^{-1}$ is finite. Fix a finite place $u_1\ne u_0$. Each element of this finite set outside $H_0$ is outside $\mathbf H(k_{0,u_1})$ as well, again by the defining equations. Write $K_1$ for the level at $u_1$. Choose an open normal congruence subgroup $U$ of $K_1$ so small that none of these exceptional elements belongs there to $(K_1\cap\mathbf H(k_{0,u_1}))U$.

Such a subgroup exists by closedness and compactness. Define $\Lambda'$ as the kernel of $\Lambda\to K_1/U$ using the unique rational lift and its component at $u_1$. This gives finite index. If $\gamma'=hzg^{-1}$ with $h,g\in H_0$, $z\in Z$, write $h=\lambda_h c_h$, $g=\lambda_g c_g$ in $\Lambda_H C$. Then $\lambda_h^{-1}\gamma'\lambda_g$ belongs to the finite set and at $u_1$ lies in the prescribed product by normality. It therefore belongs to $H_0$, proving \eqref{eq:nearpair}.

Take
\[
    Z=\{z\in J_0:\pi_0^D z^{-1}\text{ has integral entries}\},
\]
compact by the determinant equation and inversion. The second inclusion of the proposition says $h^{-1}\gamma' g\in Z$, so \eqref{eq:nearpair} suffices. For the first, in an $A$-basis $\ord(\gamma'^{-1})_{ab}\ge-D$, hence $\ord\gamma'_{ab}\ge-(N-1)D$ by cofactors.

Both traces therefore belong to $\pi_0^{-ND}\OO_{F_0}$. Enlarge this compact set by the compact image of $c^{-1}\OO_F$ under $\operatorname{Tr}_{F/F_0}$. Deepen the level once more to force identity for any element with both traces in that compact set. This uses the finite trace argument above with $B'$ over $L_0/k_0$. It proves both ambient depth assertions and also \eqref{eq:trdeep} for $\Gamma=j^{-1}(\Gamma')$, since
\[
    \tr j(g)=\operatorname{Tr}_{F/F_0}(\tr g).
\]

The smaller levels have finite index also on the intersection. Compact generation gives finite generation as before. Finally $J_0$ acts transitively on lattices of a fixed level, since a unit determinant discrepancy can be removed by changing one basis vector by a unit. The stabilizer is open, so the compact quotient gives only finitely many orbits.
\end{proof}
This gives the simultaneous lattice separation needed when using a linear ambient space. It does not give the geometric embedding, the existence of smooth charts, or any trace estimate.

\subsubsection{From a length bound to a twisted trace identity}\label{sec:poly}

\sectionopening{Here we derive a twisted trace identity from the bound on nilpotence orders in Section~\ref{sec:global}.}

In this subsubsection $V$ denotes the whole representation space, possibly a tensor product for two Lie algebras. Suppose that the weight basis is orthonormal and the simple raising and lowering operators are adjoints of one another. Write $\pi$ for this Lie action, $D=D_V(g)$, $P$ for the equivariant projector, $Q>1$ and $n=k+1$. Put
\[
                 E=\End V,\qquad S=\pi(\la)P\subset E .
\]
Here $\la$ can be the direct sum for the product group. By the weight calculation in Section~\ref{sec:polar}, $\Ad(D)$ preserves $S$, and
\begin{equation}\label{eq:short}
       Y\in S,\quad DY=QYD \quad\Longrightarrow\quad Y^n=0
\end{equation}
if $\ell_P(Q,g)\le k$. Indeed lift to the $Q$-eigenspace on $\la$ and use $(\pi(x)P)^n=\pi(x)^nP$.

Let $K_c$ be the unitary group generated by the real one-parameter groups of the skew-adjoint matrices $E_i-F_i$ and $\mathrm i(E_i+F_i)$, using the matrices on $V$. Its infinitesimal generators generate the complex Lie action, and $K_c$ normalizes $S$, so the Hilbert--Schmidt orthogonal projection $p:E\to S$ commutes with conjugation by $K_c$. Define $C\in E\otimes E$ by
\[
                   p(B)=\tr_2\big(C(1\otimes B)\big),
\]
where $\tr_2$ is the trace on the second factor; $C$ exists uniquely by nondegeneracy of the trace pairing, and conjugating the identity shows $[C,k\otimes k]=0$ for $k\in K_c$.

\begin{lemma}[Polynomial annihilator]\label{lem:poly}
Take variable matrices $X\in E$, $Y\in S$. In the polynomial ring of these two vector spaces let $\mathcal J$ be the ideal generated by the entries of
\[
               [C,X\otimes X],\qquad XY-QYX .
\]
Under \eqref{eq:short} there are a positive integer $r$ (a tensor exponent, unrelated to the loss in Hypothesis~\ref{hyp:gap}) and an operator $A$ on $V^{\otimes r}$ commuting with the Lie action such that
\[
  h(X)=\tr(A X^{\otimes r}),\qquad h(D)\ne0,\qquad
                     h(X)Y^n=0\bmod\mathcal J .
\]
The last assertion is entrywise in the quotient ring itself, including any nilpotents.
\end{lemma}
\begin{proof}
Work in the quotient ring $R$ and let $J=(X-D)$ be the ideal generated by the entries of $X-D$. First work modulo $J^m$, $m\ge1$, where $J$ is nilpotent, so $X$ is invertible as $D$ is. The first relation, used in the partial trace, gives $p(XBX^{-1})=Xp(B)X^{-1}$ over this ring, so $X$ normalizes the scalar extension of $S$.

We conjugate $X,Y$ simultaneously by elements normalizing $S$ to arrange $XD=DX$. Put $L=\log(XD^{-1})$, a finite series in $J$. For $t\in\Z_{\ge0}$, $\exp(tL)=(XD^{-1})^t$ normalizes $S$; the projection to $E/S$ of its conjugation action on $S$ is polynomial in $t$, hence identically zero by interpolation over $\C$.

Its linear term gives $[L,S]\subset S$ after extension of scalars. The linear space of such infinitesimal normalizers is stable under $\Ad D$, hence under its spectral projections, which are polynomials in $\Ad D$. If $L_{\rm off}$ denotes the sum of the components outside eigenvalue one and has entries in $J^j$, $j\ge1$, set
\[
                  Z=(\Ad D-1)^{-1}L_{\rm off}
\]
on those components. It is an infinitesimal normalizer in $J^j$, so $\exp Z$ normalizes $S$ by the finite commutator series. After conjugation by it the new logarithm is
\[
  \log\big(\exp Z\,\exp L\,\exp(-\Ad(D)Z)\big)
       \equiv L+(1-\Ad D)Z\pmod{J^{j+1}} .
\]
Indeed all omitted terms containing $Z$ have another factor in $J$, and the expression at $Z=0$ is $L$. Iteration from $j=1$ kills the off-block part. This argument needs only normalization of $S$ after the first step.

In the resulting diagonal blocks for $D$, write $X_a=d_a1+L_a$ with $L_a$ in $J$. On a block $(a,b)$ with $d_a\ne Qd_b$ the equation for $Y_{ab}$ has coefficient $(d_a-Qd_b)1$ plus an operator in $J$, hence is invertible. Thus $DY=QYD$ in these coordinates. The power identity \eqref{eq:short} extends from the complex linear subspace to arbitrary coefficient algebras (its polynomial entries in basis coordinates vanish identically, and the kernel defining the subspace extends by linear elimination). Hence $Y^n=0$, also before the conjugations, and each entry $w$ of the original $Y^n$ lies in $\bigcap_m J^m\subset R$.

To pass from all powers to one polynomial: $R[Jt]$ is noetherian, being a finitely generated complex algebra (in one more variable, the leading coefficients in degree $j$ of members of degree $\le j$ form an ascending chain of ideals, which stabilizes; lifting finite generators in each degree up to stabilization and reducing leading terms proves finite generation). Now
\[
                 \bigoplus_{m\ge0} (Rw\cap J^m)t^m
\]
is a homogeneous ideal in $R[Jt]$ and has generators in bounded degrees. All its coefficient spaces equal $Rw$, so comparing a degree above this bound gives $Rw=Jw$. Thus $(1-a)w=0$ for some $a\in J$. The relations are homogeneous in $Y$, as is $w$. Take the degree-zero part of $a$ in $Y$, lifting it in the ideal generated by $X-D$ in $\C[X]$. Multiplying the finitely many resulting factors gives $f(X)Y^n=0$ in $R$ and $f(D)=1$.

Homogeneity in $X$ lets us first take one homogeneous part of $f$ nonzero at $D$. Write this part as $\tr(B^* X_0)$, $X_0=X^{\otimes a}$ for its degree $a$, by expanding monomials. Put $D_0=D^{\otimes a}$. The subspace
\[
      \mathcal B=\{B:\tr(B^*X_0)Y^n=0\text{ in }R\}
\]
is stable under conjugation by $K_c$ on the tensor power, since the equations are equivariant. Its orthogonal projector $\Pi$ therefore intertwines this action, and $\Pi D_0\ne0$. Every entry of $\Pi X_0$ annihilates $Y^n$ (pair with matrix units and move $\Pi$ to the other side). Interpolate a polynomial $u$ with $u(D_0)=D_0^*$ on the finite diagonal spectrum. Then
\[
              \tr\big(u(X_0)\Pi X_0\big)
\]
annihilates $Y^n$ and takes value $\|\Pi D_0\|_{\rm HS}^2>0$ at $D$. Choose a term $\tr(X_0^b\Pi X_0)$ nonzero there. The multilinear functional
$\tr(B_1\cdots B_b\Pi(B_{b+1}))$ is invariant, so its representing tensor for the trace pairing commutes with the tensor action of $K_c$ and hence with the Lie action. This gives $A$ with $r=a(b+1)$. If $r=0$ multiply the constant by $\det X$, itself the trace against the alternating projection in degree $\dim V$. We use nonzero representation spaces throughout.
\end{proof}

\begin{proposition}[Twisted trace annihilation]\label{prop:twist}
For this $r$ write $W=V^{\otimes r}$ and use a subscript $j$ for insertion in the tensor factor $j$ of $W$. Let $t$ be a linear map on the $K_c$-equivariant homogeneous polynomial functions
\[
                  B:S\longrightarrow\End(W)\otimes E
\]
of degree $n$, with values of $t$ in any complex vector space. Suppose that $t$ identifies $B$ with its conjugates by permutations of the $r$ tensor factors, kills $C_{ij}B-BC_{ij}$ for insertions in two distinct tensor factors, and satisfies
\[
           t(Y_j B)=Q\,t(BY_j)
\]
for all equivariant $B$ of degree $n-1$. Then $t(A\otimes Y^n)=0$, while $\tr(A D^{\otimes r})\ne0$.
\end{proposition}
\begin{proof}
Represent an $E$-valued polynomial of bidegree $(r,n)$ by
\[
       \mathcal T(B)=\tr_W\big((X^{\otimes r}\otimes1)B(Y)\big).
\]
Before imposing equivariance this map is onto by the trace pairing and expansion of monomials. Its kernel is $\{B:\sum_{\sigma\in S_r}\sigma B\sigma^{-1}=0\}$, with $\sigma$ permuting the $r$ tensor factors of $W$. In fact the symmetrization is recovered by taking the coefficient of $s_1\cdots s_r$ after substituting $\sum_i s_iX_i$, dividing by $r!$ and using the nondegenerate pairing one tensor factor at a time. In particular $t$ on equivariant representatives depends only on the polynomial.

The part of $\mathcal J\otimes E$ in bidegree $(r,n)$ is the sum of the images under $\mathcal T$ of
\[
        B C_{ij}-C_{ij} B,\qquad Y_j B'-Q B' Y_j
\]
with $B,B'$ of degrees $n,n-1$ respectively, at first without equivariance. To check it, contract an arbitrary entry of either generating relation against a coefficient monomial. Each remaining $X$-entry is represented by a matrix unit in its own tensor factor. On the distinguished tensor factors moving the constant $C$ or the matrix $Y$ cyclically inside the partial trace gives the displayed expressions. This accounts for every monomial multiple and proves the reverse inclusion as well.

All these operations are equivariant. The coefficient spaces are finite dimensional and unitary under $K_c$ by realization as tensor products with symmetric powers of $S^*$. Hence an invariant member of this sum has an invariant lift to the direct sum of coefficient spaces. Take the unique lift perpendicular to the kernel. In particular $h(X)Y^n$ has such a lift by Lemma~\ref{lem:poly}. Its representative $A\otimes Y^n$ has the same $t$-value as the resulting sum, which is zero by the three rules.
\end{proof}

\paragraph{Specialization to a graded operator.}
Let $R_+$ be a nonnegatively graded commutative complex algebra, let $\kappa$ map the degree lattice additively to its degree-one part, and set
\[
       Z=\sum_i E_i-\diag_a\kappa(\mu_a),\qquad Y=ZP.
\]
The diagonal term is a Cartan action with coefficients in $R_+$ by invertibility of the Cartan matrix. Thus $Y\in S\otimes R_+$. A vector of weight $\mu$ has height $\sum_i\mu_i$ here. For a map of weight spaces define total degree as coefficient degree plus target height minus source height. The operator $Z$ has total degree one. Regard an endomorphism with an extra factor $E$ in its target as a map $W\to W\otimes E$, with commutator action on $E$.

Consider maps of a specified total degree intertwining the action of $Z$, where it acts on $W$ by summing over tensor factors and on $E$ by commutator. A plain map has no extra factor $E$.

Every equivariant homogeneous $B$ above of degree $d$ specializes at $ZP$ to such a map of total degree $d$. Polarize $B$ and use preservation of Cartan weights in each tensor calculation for the degree. For intertwining, differentiate equivariance to get
\[
 \left[\sum_{j=1}^{r+1} Z_j,B(ZP)\right]
                  = (dB)_{ZP}([Z,ZP])=0,
\]
writing the factor $E$ of the target as the last matrix factor. Complex linearity permits using $Z$ since the skew generators generate the Lie algebra over $\C$. Constant permutations and $C_{ij}$ are plain maps of degree zero, and $(ZP)_j$ is plain of degree one. Thus a linear trace on these specialized maps satisfying
\[
       \tau\big((\psi\otimes1)F\big)=Q^i\tau(F\psi)
\]
for plain $\psi$ of degree $i$ and maps $F$ of degree $n-i$ gives the rules of Proposition~\ref{prop:twist} by evaluation. To obtain permutation conjugation take $\psi$ equal to the permutation and include its inverse on the right of $F$. We have proved
\[
        \tau(A\otimes Z^{k+1}P)=0,\qquad
        \tr\big(A D_V(g')^{\otimes r}\big)\ne0
                    \quad\text{for all }g'\text{ near }g .
\]
The second assertion follows by continuity. ($A$ need not be idempotent, and no evaluation of the quotient ring at a presumed spectral character is used.)

\paragraph{Finite use of cyclic relations.}
Suppose one has homogeneous spaces of loops indexed by words $u$, with a fixed word appended to the target, and linear twisted cyclic relations between them. If a finite combination $\sum_u c_u I_u(v)$ of insertions of a fixed vector $v$ is killed by every scalar trace satisfying all the relations, it is in their linear span. Otherwise a linear functional on the algebraic direct sum modulo that span separates its nonzero class, by extending it to a basis.

Consequently only finitely many relations, and thus one finite bound on word lengths, are needed. Enlarge the bound to include all words of the insertion sum and hence all their final segments. This applies also to traces taking values in linear maps. If their insertion rule is
\[
       T_{su}(I_{su}(v))f=T_u(I_u(v))B_s f
\]
for each letter $s$ on the whole vector domain, stable under the operators $B_s$, iteration gives
\[
    T_\emptyset(I_\emptyset(v))
       \left(\sum_u c_u B_{u_{\rm last}}\cdots B_{u_{\rm first}} f\right)=0 .
\]
The empty product is one. If the operator in parentheses acts on each vector of the representation space at $g'$ by one common continuous scalar function of $g'$ nonzero at $g$, the empty-word map kills those vectors on one neighborhood, with the same word bound. The resulting insertion formula, the passage between the two trace spaces and the common scalar are proved in Sections~\ref{sec:character}--\ref{sec:ann}. The panel recursion for a given geometric functional is an additional requirement.

\paragraph{A possible loss in the exponent.}
Suppose a divisor on a module is $B+Y_0$ with $[B,Y_0]=0$. Assume twisted traces kill insertions multiplied by homogeneous central scalars of positive degree, as follows when such a scalar can be moved past the loop by the cyclic rule and $Q>1$. Suppose, modulo a central degree-one parameter $\delta$, $Y_0$ acts diagonally with entries in a fixed list of $m$ central homogeneous forms $b_j$ of degree one.

Require that the resulting divisibility by $\delta$ holds with the quotient in the module of allowed insertions in the required degree, also after multiplying by the other factors in use. Then $\prod_{j=1}^m(Y_0-b_j)$ has zero trace there, and so has $Y_0^m$ since the lower powers have positive-degree scalar coefficients. If all admissible insertions containing $B^{k+1}$ are killed by the preceding construction, every term of $(B+Y_0)^h$ for $h\ge k+m$ is killed by the binomial formula, provided the insertions remain admissible under all these multiplications.

In the proposed application the list is indexed by the finite Weyl group. The polynomial identity alone supplies neither this realization on correspondences nor the traces needed to compute their degrees.

\subsubsection{Hitting an interval with signed moments}\label{sec:moment}

\sectionopening{Here we use signed moments to select a value in each of the intervals specified in Section~\ref{sec:global}.}

Fix a product projector as in Hypothesis~\ref{hyp:gap}, a residue size $Q$, a parameter with length at most $k$ and a place with the prescribed residue characteristic. Replace the loss $r$ by $\max(r,1)$. Set $h=k+r\ge1$ and $n=h-1$. In this subsection the variable $N$ is a new integer, unrelated to the fixed tensor power.
There are two sides \(i=0,1\), with \(\bar i=1-i\). Assume positive integers \(a_i\), positive real \(s,U_i\), nonnegative spreads \(D_i\), and finitely supported real masses \(\mu_{i,d}\), \(d\in\Z\), satisfying
\[
 \begin{gathered}
 |d|\le D_i U_i\ \ (d\in\operatorname{supp}\mu_i),\qquad
 \sum_d|\mu_{i,d}|\le M_i,\\
 \sum_d\mu_{i,d}d^j=0\ (j<j_i),\qquad
 \sum_d\mu_{i,d}d^{j_i}>0,\qquad 0\le j_i\le n.
 \end{gathered}
\]
The masses may be signed. Set
\[
 B_*=\prod_{i=0,1} \bigl(M_i\,[10^4(1+a_i D_i/s)]^h\bigr) .
\]
For integers \(A,e_i,w_i,N>0\) with nonzero denominators on the support define
\[
 R_i(N)=\sum_d\mu_{i,d}
 \left(\frac{N w_i+(NA+1)a_i d}{N e_i-a_i d}\right)^h.
\]
Fix any \(B_*\le u<v\) and real \(\kappa\). There exist \(A,e_i,w_i\) with
\(50e_i\le As U_i\) and \(w_i\ge 50 A(a_iD_i+s)U_i\), so that for \textbf{all sufficiently large \(N\)} one has
\[
  R_0(N)R_1(N)\in(u,v),\qquad R_0(N)\ne\kappa,\qquad
  N e_i>a_i d \quad(d\in\operatorname{supp}\mu_i).
\]
To prove this, choose rational \(\epsilon_i\in (sU_i/100,sU_i/50)\). The polynomials
\(F_i(y)=\sum_d\mu_{i,d}((y+a_i d)/\epsilon_i)^h\)
have degree \(h-j_i>0\) and positive leading coefficient by the binomial theorem. At \(Y_i=50(a_iD_i+s)U_i\), \(|(Y_i+a_id)/\epsilon_i|\le5100(1+a_i D_i/s)\) for \(d\in\operatorname{supp}\mu_i\). Thus \(F_0(Y_0)F_1(Y_1)\le B_*\). By continuity some \(\theta\ge0\) gives \(F_0(Y_0+\theta)F_1(Y_1+\theta)=(u+v)/2\). Perturb to a pair of rationals \(y_i>Y_i\) retaining the strict inequalities and avoiding the finitely many zeros of \(F_0(y)-\kappa\).

Clear a common denominator \(A\) of all \(y_i,\epsilon_i\) to get \(w_i=Ay_i,e_i=A\epsilon_i\). The indicated conclusions follow from \(R_i(N)\to F_i(y_i)\).

Suppose the geometric construction gives a coupling \(b_0 b_1\), depending on any selected spectral point in the neighborhood, that satisfies
\[
     b_0 b_1=\lambda|\chi_{P\boxtimes P'}(\eta)|^2,\qquad
     \lambda=\alpha\beta/Q^L\ge1,
\]
where \(L\) is the word length and \(\alpha,\beta\) are fixed for this \(Q\). Suppose further that for every choice satisfying the displayed size conditions one can choose arbitrarily large \(N\) for which \textbf{all} such couplings avoid \(R_0(N)R_1(N)\) if \(R_0(N)\ne(-1)^h\sum_d\mu_{0,d}\) and the product is positive. Then, given an interval \((u,v)\) above \(B_*\), apply the preceding statement to \((\lambda u,\lambda v)\) with that exceptional value as \(\kappa\); division by \(\lambda\) gives a missing squared trace. Here \(N\) is chosen before the spectral point, and the mass data and \(\lambda\) are fixed throughout the neighborhood for this place.

Suppose the asymmetric bounds
\[
   a_0/s\le 2K Q,\qquad a_1/s\le 2K.
\]
A bound \(O(Q)\) for both would weight the wrong exponent. With these bounds \(B_*\le C'Q^h\) for
\[
 C'=M_0M_1\prod_{i=0,1}\big[10^4(1+2KD_i)\big]^h.
\]
In this formula \(K,D_i,M_i\) must be independent of large \(Q\), of the centre of the neighborhood and of the place for fixed \(p,k\) and fixed product projector. For example, if \(c_0,c_1\) are positive integers, \(a_0=2c_0c_1(Q-1)Q,\ a_1=2c_0c_1(Q-1)\) and \(s=Qc_0c_1/K\), both bounds hold even if the integers grow with \(Q\).

The following finite diagram of maps, needed for the critical-value exclusion of Section~\ref{sec:moment}, separates the linear calculation from the geometry of cycles with local coefficients. All vector spaces are complex and tensor products algebraic. Each identity assumption is stated where first needed; nothing here shows that geometric specializations satisfy them.

\subsubsection{Calculation on a cone}

\sectionopening{Here we compute the effect of the two line bundle twists on a cone for the trace calculation of Section~\ref{sec:global}.}

On side \(i\) let \(K_i\) carry commuting invertible operators \(T_i,L_i\). Here \(T_i\) is the twist of internal degree \(-1\), and \(L_i\) twists by the distinguished line \(\lambda_i\). Suppose there are vectors \(x_{i,d}\) with \(L_i x_{i,d}=T_i^d x_{i,d}\), and linear functionals \(\delta_y\) satisfying
\[
   \delta_y T_i=\delta_y,\qquad
   \delta_y x_{i,d}=\mu_{i,d}\psi_i(y).
\]
Take all products and sums over a fixed finite set containing the support, with the denominator inequalities required on that whole set. Write \(x_i=\sum_d x_{i,d}\). Set
\[
   u_{i,d}=-Nw_i-(NA+1)a_i d,\quad v_{i,d}=Ne_i-a_i d>0,
   \quad r_i=(-1)^h R_i(N).
\]
Assume commuting operators \(B_{i,j}\), commuting with \(T_i\), with
\[
 B_{i,\bar i}x_{i,d}=T_i^{u_{i,d}}x_{i,d},\qquad B_{i,i}x_{i,d}=T_i^{v_{i,d}}x_{i,d},
\]
as for \(L_i^{-(NA+1)a_i}T_i^{-Nw_i}\) and \(L_i^{-a_i}T_i^{Ne_i}\).

Define the Laurent polynomial \(G_b(z)=(z^b-1)/(z-1)\) for every integer \(b\), including \(G_0=0\). Then \(G_b(1)=b\). Put
\[
 P_i(z)=\prod_d \bigl(G_{v_{i,d}}(z)/v_{i,d}\bigr)^h,\qquad
 t_i=\sum_d
 \left(\frac{G_{u_{i,d}}(T_i)}{v_{i,d}}\right)^h
 \left(\prod_{d'\ne d}\left(\frac{G_{v_{i,d'}}(T_i)}{v_{i,d'}}\right)^h\right)x_{i,d}.
\]
The first is a polynomial with \(P_i(1)=1\). By multiplying out the factors \((T_i-1)^h G_b(T_i)^h\) we obtain
\[
 (B_{i,\bar i}-1)^h P_i(T_i)x_i=(B_{i,i}-1)^h t_i,
 \qquad \delta_y t_i=r_i\psi_i(y).
 \tag{G3}
\]
No division by \(T_i-1\) is performed. This also handles \(u_{i,d}=0\) and negative \(u_{i,d}\).

\subsubsection{Restrictions, corrections and gluing}

\sectionopening{Here we give conditions under which the local classes combine to give a global relation for the degree calculation of Section~\ref{sec:finiteG6}.}

Take finitely many sites \(c\), each of a side \(i=i(c)\). Let \(H\) carry the coefficients. Let \(\mathcal A\) denote the ambient space on the degeneration, and \(J\) restriction to the open part. Assume there are restriction and inclusion maps
\[
 R_c:\mathcal A\longrightarrow K_i\otimes H,\qquad
 I_c:K_i\otimes H\longrightarrow\mathcal A,
\]
such that \(\ker J=\sum_c\mathrm{im}\,I_c\), \(R_c I_c=(T_i-1)\otimes1\), \(R_c I_d=0\) for \(d\ne c\). Assume \(T_i-1\) is injective and \(\bigcap_y\ker\delta_y\subset\mathrm{im}(T_i-1)\); both persist with coefficients in \(H\) (expand the finitely many coefficient vectors in a basis of their span). Then \(J\) and the \(R_c\) jointly detect zero: if \(Ju=0\) and all \(R_cu=0\), write \(u=\sum_c I_c v_c\); then \(0=R_cu=((T_i-1)\otimes1)v_c\), so \(v_c=0\).

Let \(A_j\) be two invertible global twists on \(\mathcal A\), and let \(T\) be the common internal twist. Assume they commute, \(JT=J\), and \(R_c\) intertwines them with \(B_{i,j}\) and \(T_i\), respectively (suppressing \(\otimes1\)). Suppose there are extensions \(E_i\) with \(JE_i=\xi_i\) in the space of the open part and, at each site of side \(i\),
\[
 R_c E_i=x_i\otimes f_c,\quad
 (\delta_y\otimes1) R_c E_{\bar i}=b_i\psi_i(y) f_c
.
 \tag{G4}
\]
Some \(f_c\) on side 0 is nonzero, and the side 0 functional \(\delta_z\) has \(\psi_0(z)\ne0\). Suppose \(J(A_{\bar i}-1)^h E_i=0\) and \(A_j\) preserves \(\ker J\). (E.g.\ if on the open part the two twists are exponentials of linear combinations of commuting nilpotent endomorphisms all of whose monomials of total degree \(h\) kill \(\xi_i\), then every such twist \(A\) has \((A-1)^h\xi_i=0\) by expansion.)

If \(b_0 b_1=R_0(N)R_1(N)>0\), where the \(R_i(N)\) are scalars of Section~\ref{sec:moment}, put \(\beta_0=b_0,\ \beta_1=-r_0\). Then \(\beta_{\bar i} b_i+\beta_i r_i=0\). Set \(E'_i=\beta_i P_i(T)E_i\). At every site of side \(i\) the functionals \(\delta_y\otimes1\) annihilate
\[
 R_c E'_{\bar i}+t_i\otimes(\beta_i f_c),
\]
by (G3), (G4) and \(P_{\bar i}(1)=1\). Write it as \(((T_i-1)\otimes1)u_c\) and replace
\[
 \Xi_j=E'_j-\sum_{i(c)\ne j}I_c u_c.
\]
Then \(J\Xi_j=\beta_j\xi_j\), \(R_c\Xi_i=P_i(T_i)x_i\otimes(\beta_i f_c)\), \(R_c\Xi_{\bar i}=-t_i\otimes(\beta_i f_c)\). Consequently
\[
   \sum_i(A_{\bar i}-1)^h\Xi_i=0.
   \tag{G5}
\]
Indeed its open restriction and, by (G3), its restriction at each site vanish, so (G5) follows by joint detection. Each side's correction is supported on the \emph{other} side's divisors.

\subsubsection{Projective bundle and obstruction}

\sectionopening{Here we construct a class fixed by the projective twist and explain how degree vanishing would imply the omission required in Section~\ref{sec:global}.}

Assume there is a pullback \(p^*:\mathcal A\to\mathcal B\) to the projective construction that intertwines the twists \(A_i\), and a new commuting twist \(U\) by \(\omega\). A needed support property is
\[
    (UA_{\bar i}-1)^h p^*\Xi_i=0.
    \tag{G6}
\]
With $A_j$ denoting twist by $-m_j$, one possible origin of this identity is the Koszul relation for \(h\) sections of degree \(\omega-m_{\bar i}\) with no common zero on the indicated support. Algebraically, in a Grothendieck group of coherent objects supported there, their Koszul complex is exact when tensoring such an object since near every support point one section is invertible.

Its alternating sum is \((1-(UA_{\bar i})^{-1})^h\) applied to the class. Multiplication by the invertible \((UA_{\bar i})^h\) then gives (G6). The support and nonvanishing hypotheses and compatibility of this calculation with covering coefficients must be obtained geometrically.

Define
\[
 \Phi=\sum_{i=0,1}\sum_{j=0}^{h-1}
  (UA_{\bar i}-1)^j(A_{\bar i}-1)^{h-1-j}A_{\bar i}\,p^*\Xi_i.
\]
Since \((UA_{\bar i}-1)-(A_{\bar i}-1)=(U-1)A_{\bar i}\), the sum telescopes:
\[
 (U-1)\Phi=\sum_{i=0,1}\big((UA_{\bar i}-1)^h-(A_{\bar i}-1)^h\big)p^*\Xi_i=0
\]
by (G6) and (G5). On the detecting subvariety assume that restriction intertwines $U$ and both $A_j$ and that the pullbacks of \(p^*\Xi_i\) are fixed by both base twists. Then \(\Phi\) restricts to \((U-1)^{h-1}\sum_i p^*\Xi_i\) there. Fix a side 0 site $c$ with $f_c\ne0$ and a functional $\delta_z$ with $\psi_0(z)\ne0$.

Assume the restriction lies in the low-dimensional subspace on which the degree-vanishing assertion below applies. Require its degree to equal $(\delta_z\otimes1)R_c(\Xi_0+\Xi_1)$ up to an invertible map. This normalization is suggested by a projective \((h-1)\)-space fibre with \(U\) twisting by \(\mathcal O(1)\). Cutting by \(h-1\) independent coordinate hyperplanes leaves a reduced point, by the exact sequences for those hyperplanes and triviality of the twists on a point.

A separate argument is required to identify the degree on the actual target. With the asserted identification the degree equals, up to transport,
\[
 \left(\beta_0\sum_d\mu_{0,d}+\beta_1 b_0\right)\psi_0(z)f_c
 =b_0\left(\sum_d\mu_{0,d}-r_0\right)\psi_0(z)f_c\ne0.
\]
This uses the one exceptional value avoided in Section~\ref{sec:moment}. The required \textbf{degree-vanishing hypothesis} says that every \(U\)-fixed class with such low-dimensional pullback has degree zero on this target. The two conclusions contradict one another and prove the required omission conditional on these geometric data.

\paragraph{What a construction must supply.}
For fixed $p,k$ and projector one needs common constants and a lower threshold on $Q$. At a given $Q$ and centre of length $\le k$, one needs both open annihilations, possibly on different neighborhoods and at different radii. Intersect the neighborhoods and take any radius at least four times their sum. If a construction works up to a quarter of the available radius on either side, this single choice suffices.

A ramification threshold depending on that radius is allowed. From then on the masses, slopes and character normalization must work at the chosen place for all parameters in the resulting neighborhood. Only the coefficient vectors and the couplings need vary with the spectral parameter. Together with the displayed gluing conditions, degree identification and degree vanishing for arbitrarily large common $N$, this proves \eqref{eq:omit} with $C=C'$.

Sections~\ref{sec:words}--\ref{sec:recorded} construct the projectors and realize the two cycle relations on a projective support. Sections~\ref{sec:tests}--\ref{sec:finiteG5} give the local Euler pairings, compare the two orders on a projective graph and prove (G3)--(G5) on a scheme made by gluing along the ordinary support. Section~\ref{sec:finiteG6} gives (G6), computes the detecting degree, and isolates a sufficient vanishing assertion.

In that construction the scheme can be singular. Any application of a degree theorem requiring smoothness along the full support of the relation must address this issue. A uniform estimate for Hilbert space coefficients is a separate requirement.

\subsection{From uniform approximation to vanishing}\label{sec:av}

\sectionopening{In this subsection, we give a sufficient uniform approximation estimate for the vanishing of the degree considered in Section~\ref{sec:omit}.}

The sufficient condition below for the last vanishing has two substantive hypotheses: the degree in the geometric construction admits the presentation below, and the approximation inequality (V9) holds.

\subsubsection{Step functions and weak containment}

\sectionopening{Here we transfer estimates for vector-valued step functions to representations weakly contained in the probability action of Section~\ref{sec:omit}.}

Let a group \(\Gamma\) act by measure-preserving transformations on a probability space, preserving an algebra of measurable sets. Call the associated simple functions step functions and denote their \(L^2\) closure by \(H_0\). Assume a group of measure-preserving symmetries commuting with \(\Gamma\) and preserving the algebra has only constants fixed in \(H_0\).

No ergodicity of \(\Gamma\) is imposed. Let \(\sigma\) be the action on \(H_0\), \(\sigma(\gamma)f(\omega)=f(\gamma^{-1}\omega)\). Suppose a unitary representation \(\rho\) is weakly contained in \(\sigma\) in the norm sense
\[
   \|\rho(z)\|\le\|\sigma(z)\| \quad (z\in\C[\Gamma]).
\]
By density it suffices to evaluate \(\sigma(z)\) on step functions.

\begin{lemma}\label{lem:mean}
Fix a finite list of coefficient vectors \(a,m_j,r_l\) in \(\C[\Gamma]^I\), \(I\) finite. Suppose for all finite-dimensional complex Euclidean-valued step functions \(F_i\) one has
\[
 \int\|\sigma(a)F\|\,d\mu
 \le \delta\max_j\|\sigma(m_j)F\|_\infty
       +W\max_l\|\sigma(r_l)F\|_\infty .
 \tag{V7}
\]
For a coefficient vector $b$, the notation means
\[
    \sigma(b)F=\sum_{\gamma,i}b_{\gamma,i}\sigma(\gamma)F_i.
\]
Here \(\delta,W\ge0\), the suprema may be pointwise, and empty families contribute \(0\). Then for every tuple \(f\) in the space of \(\rho\),
\[
 \|\rho(a)f\|^2
 \le 2\delta^2\sum_j\|\rho(m_j)f\|^2+
       2W^2\sum_l\|\rho(r_l)f\|^2 .
 \tag{V8}
\]

\end{lemma}
\begin{proof} First let \(f_i\) be scalar step functions and put \(g_b=\sigma(b)f\) for each displayed coefficient vector \(b\). In the real Hilbert direct sum of copies of \(H_0\) take the closed convex hull of all simultaneous symmetry translates of \((|g_b|^2)_b\). Its point of smallest norm exists and is unique (parallelogram identity: minimizing sequences are Cauchy).

It is fixed by the symmetries and has the original integrals, so equals \((\|g_b\|_2^2)_b\). Thus for any \(\eta,\epsilon>0\) one can form
\[
   \Psi f=(\sqrt{p_\nu}\, f\circ \tau_\nu)_\nu,
   \qquad p_\nu\ge0,\quad\sum p_\nu=1,
\]
for finitely many symmetries so that \(|\|\Psi g_b(\omega)\|-\|g_b\|_2|\le\epsilon\) for all \(b\) and all \(\omega\notin B\), where \(B\) lies in the algebra and \(\mu(B)<\eta\) (Chebyshev for the averages of squared norms and \(|\sqrt{x}-\sqrt{y}|\le\sqrt{|x-y|}\)). The map \(\Psi\) is equivariant, and \(\sup_\omega\|\Psi h(\omega)\|\le\sup|h|\) for every step function \(h\).

Take \(S\) a finite symmetric set containing 1 and all group elements in the coefficient vectors. For an integer \(L>\epsilon^{-1}\), set
\[
 c(\omega)=1-L^{-1}\sum_{j=0}^{L-1}1_{S^j B}(\omega).
\]
We have \(0\le c\le1\), \(c=0\) on \(B\), \(|c(\gamma^{-1}\omega)-c(\omega)|\le1/L\) for \(\gamma\in S\) by nesting, and \(\int c\ge1-\eta L^{-1}\sum_j |S^j|\). Choose \(\eta\) sufficiently small after \(S,L\) so the last bound exceeds \(1-\epsilon\). Apply (V7) to \(F_i=c\Psi f_i\). For each coefficient vector \(b\),
\[
  \|\sigma(b)F(\omega)-c(\omega)\Psi g_b(\omega)\|
  \le \epsilon\sum_{\gamma,i}|b_{\gamma,i}|\sup|f_i|.
\]
The right side is independent of the number of translates. Hence the left side of (V7) is \(\ge(1-\epsilon)\|g_a\|_2-O_f(\epsilon)\), while each supremum on its right side is \(\le\|g_{m_j}\|_2+O_f(\epsilon)\), resp.\ \(\le\|g_{r_l}\|_2+O_f(\epsilon)\). Letting \(\epsilon\to0\), using \(\max_j|x_j|\le(\sum_j x_j^2)^{1/2}\), and squaring with \((x+y)^2\le2x^2+2y^2\) gives (V8) for \(\sigma\). Extend by density.

To transfer (V8) without assuming matrix weak containment, put \(T=2\delta^2\sum m_j^*m_j+2W^2\sum r_l^*r_l-a^*a\). Then \(\sigma(T)\ge0\); choose \(M>0\) with \(\|\sigma(T)\|\le M\). For \(P\ge0\) with \(\|P\|\le1\), Cauchy--Schwarz for its quadratic form gives \(\|Pv\|^2\le\langle Pv,v\rangle\), hence \(\|1-P\|\le1\); apply this to \(P=\sigma(T)/M\).

Every entry of \(\sigma((1-T/M)^j)\) has norm \(\le1\); scalar weak containment gives the same entrywise bound for \(\rho\), so \(\|(1-\rho(T)/M)^j\|\le |I|\) for all \(j\). For self-adjoint \(A\), \(\|A^2\|=\|A\|^2\) by \(\|Av\|^2=\langle A^2v,v\rangle\); so \(j=2^b\) gives \(\|1-\rho(T)/M\|^{2^b}\le|I|\) for all \(b\), whence \(\|1-\rho(T)/M\|\le1\), so \(\rho(T)\ge0\), which is (V8).
\end{proof}

\subsubsection{Why a large error coefficient can disappear}

\sectionopening{Here we show how a difference relation removes the term with coefficient $W$ in the estimate for the degree of Section~\ref{sec:omit}.}

Work over the reals and use the underlying real spaces of complex unitary representations. In a complex presentation with real coefficient vectors, multiplication of a relation by $\mathrm i$ is the same relation at $\mathrm i v$, so realification gives exactly the real version. For a real left $\R[\Gamma]$-module $M$, take the quotient of the space of formal symbols $[t,v]$, linear in $v\in M$, by a fixed family of relations of the form
\[
                  \sum_\nu [t_\nu,z_\nu v]=0
          \quad (z_\nu\in\R[\Gamma],\ v\in M).
\]
Here $t$ can index a point and a sheaf. Relations include ordinary additivity and transport as special cases. Allow commuting twists on $t$ preserving these relations. Fix a product $\Delta$ of their differences from the identity and a weight $I(t)\in\R[\Gamma]$ on each index. On the quotient with coefficients in $\rho$ assume that
\[
               D_\rho[t,v]=\rho(I(t))v
\]
is well defined. We show that the uniform approximation inequality (V9) below implies $D_\rho\ker\Delta=0$.

Write $\mathcal E$ for any real Euclidean space of finite dimension. The set functions $S(t,A)$ take values in $\mathcal E$ and are additive in $A$ on the chosen algebra of sets. Require, for every relation above and every $A$,
\[
      \sum_{\nu,\gamma}(z_\nu)_\gamma S(t_\nu,\gamma A)=0,\qquad
      \sum_i\|S(t,A_i)\|\le b(t)
\]
where the second bound holds at every index for all disjoint $A_i$ and $b(t)\ge0$ is fixed. Call this class $\mathcal V_b$. Let $\Delta S$ act by the corresponding differences in the index argument. Take arbitrary disjoint sets $C_i$, vectors $u_i\in\mathcal E$ of norm at most one and a real linear functional on finitely many coordinates
\[
  \mathcal L(S)=\sum_j\langle v_j,S(t_j,A_j)\rangle_{\R}.
\]
Set $a_0=\sup_{\mathcal V_b}|\mathcal L(S)|$ and $a_1=\sup_{\mathcal V_b}|\mathcal L(\Delta S)|$. We assume that for every $\delta>0$ there is a finite $W\ge0$, independent of the dimension and of all this finite data, with
\[
 \left|\sum_{j,i,\gamma} I(t_j)_\gamma\,\mu(C_i\cap\gamma A_j)
        \langle v_j,u_i\rangle_\R\right|
   \le \delta a_0+W a_1.
 \tag{V9}
\]
This is an extra hypothesis; $W$ may depend arbitrarily on $\delta$.

\begin{proposition}\label{prop:deg}
Under these assumptions $D_\rho$ vanishes on the kernel of $\Delta$.
\end{proposition}
\begin{proof}
Let \(\zeta=\sum_j[t_j,v_j]\) satisfy \(\Delta\zeta=0\). Lift the vectors to a free $\R[\Gamma]$-module \(M\) mapping onto the coefficient representation via \(q\), choose \(m_j\mapsto v_j\), and write \(\widetilde\zeta=\sum_j[t_j,m_j]\). Then
\[
 \Delta\widetilde\zeta=\sum_l[s_l,r_l],\qquad qr_l=0 .
\]
Indeed the space of symbols modulo those with coefficient in \(\ker q\) is the space of symbols for the quotient representation: lifting each coefficient arbitrarily defines the inverse, since all ambiguity and all relation defects lie in \(\ker q\). Only finitely many free generators are involved. Put \(a=\sum_j I(t_j)m_j\).

Map the relevant free generators to arbitrary Euclidean-valued step functions and the rest to zero, extending equivariantly and real-linearly to $\Phi$. Evaluate a lifted symbol against \(S\) by summing \(\langle w,S(t,\{\Phi(m)=w\})\rangle_\R\) over the finitely many values \(w\). This is additive using common refinements, and each defining relation follows from the displayed identity for $S$ by splitting $m$ into its level sets and translating them.

By the variation bound this evaluation has absolute value \(\le b(t)\sup\|\Phi(m)\|\). In (V9) choose \(A_j,v_j\) by splitting each lifted symbol into these level sets and its values. Take the \(C_i\) to be level sets of \(\Phi(a)\), and \(u_i\) their normalized values, using zero when the value is zero. The left side of (V9) is \(\int\|\Phi(a)\|\) by equivariance. The preceding estimates give
\[
  a_0\le\sum_j b(t_j)\sup\|\Phi(m_j)\|,\qquad
  a_1\le\sum_l b(s_l)\sup\|\Phi(r_l)\|.
\]
This is (V7), with the two sums of fixed coefficients absorbed into its constants (real coefficient vectors; complex Euclidean spaces viewed as real in the step estimate). Apply (V8) to the chosen free generators evaluated in \(\rho\) via \(q\): each \(\rho(r_l)\) vanishes on the chosen vector \textbf{exactly}, as \(qr_l=0\), while \(a\) evaluates to \(D_\rho\zeta\).

Thus (V8) becomes \(\|D_\rho\zeta\|^2\le2\delta^2(\sum b(t_j))^2\sum_j\|v_j\|^2\), and \(\delta\to0\) gives \(D_\rho\zeta=0\), with no interchange of \(W(\delta)\) and an approximation limit.
\end{proof}

\paragraph{Changing the degree normalization.}
Suppose \(B\) is the product of Chern operations, \(B\zeta=0\) implies \(\Delta\zeta=0\), and \(T_j\) commute with \(B\) and satisfy \((T_j-c_j)\mathrm{Fil}_m\subset\mathrm{Fil}_{m-1}\) for nonzero scalars \(c_j\) and an exhaustive filtration starting in zero. If \(D'(\zeta)=\lim_j c_j^{-1}D(T_j\zeta)\) weakly, and \(D'\) vanishes on \(\ker B\), then \(D\) does also.

Induct on \(m\) for \(\zeta\in\ker B\cap\mathrm{Fil}_m\): as \((T_j-c_j)\zeta\in\ker B\cap\mathrm{Fil}_{m-1}\), the induction hypothesis gives \(D((T_j-c_j)\zeta)=0\), so \(c_j^{-1}D(T_j\zeta)=D(\zeta)\) for all \(j\) and \(D(\zeta)=D'(\zeta)=0\). To apply this with the $U$-fixed vector above, one needs the presentation and (V9) for the very product $\Delta$ being used.

If $1-U^m$ ($m\ge1$) is a factor and the factors commute, the kernel condition follows from $U\Phi=\Phi\Longrightarrow U^m\Phi=\Phi$.

\subsubsection{A finite-dimensional criterion for the estimate}

\sectionopening{Here we express the approximation inequality needed for Section~\ref{sec:omit} as a family of finite-dimensional convexity conditions.}

For fixed \(C_i,u_i\), denote by \(H\) the vector function on pairs \((t,A)\) defined by
\[
 H(t,A)=\sum_{i,\gamma} I(t)_\gamma\,\mu(C_i\cap\gamma A)\,u_i .
\]
For each projection \(P\) onto finitely many admissible pairs, (V9) is equivalent to
\[
 PH\in\overline{\delta P\mathcal V_b+ W P\Delta\mathcal V_b}
 \tag{V10}
\]
with the same constants for all projections, dimensions and colors. Indeed the projected sets are convex, symmetric and bounded (the relations are linear, the variation bounds convex, and \(\Delta\) a finite sum of twists); thus the support function of the closed sum at a linear functional \(L\) is the right side of (V9) with the least possible \(a_0,a_1\).

If \(PH\) is outside that closed sum, let \(y\) be its closest point there; then \(\langle PH-y,\cdot\rangle\) separates strictly (differentiate the squared distance along segments from \(y\)), contradicting (V9); conversely (V10) implies (V9). Membership in the closure, i.e.\ up to arbitrarily small error, suffices and can be used before the limit in (V8).

A sufficient form of (V10) is a decomposition, up to arbitrarily small error in any chosen finite projection, into \(\sum_j c_j S_j+\sum_l d_l\Delta S'_l\), with all classes in \(\mathcal V_b\), \(\sum|c_j|\le\delta\) and \(\sum|d_l|\le W\). Allowing \(W\) to depend on the projection or on the dimension frustrates the passage from (V7) to (V8), because the cutoff construction uses arbitrarily many simultaneous translates.

A simple obstruction is a finite linear functional \(\mathcal L\) with \(\mathcal L(\Delta S)=0\) for all \(S\in\mathcal V_b\) and \(\mathcal L(H)\ne0\): then \(a_1=0\), and (V9) fails as \(\delta\to0\). For instance, in an abstract example with one symbol over a one-point probability space, trivial action and unit overlap, the identity twist gives \(\Delta=0\), and (V9) fails for every finite weight. So geometric hypotheses are necessary; this is no counterexample to those of Section~\ref{sec:omit}.

\subsubsection{Two sufficient scalar estimates}\label{sec:scalar}

\sectionopening{Here we give two scalar estimates sufficient for the uniform vector inequality used in the degree argument of Section~\ref{sec:omit}.}

In (V9), $W$ may depend on the finite set of indices, since in the proof of Proposition~\ref{prop:deg} these are fixed before splitting into level sets; dependence on the number of level sets or on the dimension is more delicate.

\begin{proposition}\label{prop:scalar}
Either of the following replacements for (V9) suffices for the same degree vanishing.
\begin{enumerate}[label=\rm(\alph*)]
\item Take only real scalar-valued set functions in (V9), with $\liminf_{\delta\downarrow0}\delta W(\delta)=0$ for each fixed finite set of indices.
\item Take real scalar-valued set functions with arbitrary finite $W(\delta)$ but in the definition of $a_0$ restrict the comparison class further by
\[
             |S(t,A)|\le b(t)\mu(A)^\alpha,\qquad \alpha>0
\]
for a fixed exponent. In $a_1$ retain the original variation bound alone.
\end{enumerate}
\end{proposition}
\begin{proof}
Keep the real coefficient vectors for a fixed lift in Proposition~\ref{prop:deg}. In (a) they give scalar (V7), up to the two fixed sums of weights. In (b) they give
\[
   \|\sigma(a)f\|_1\le c_1\delta\max_j\|\sigma(m_j)f\|_p+
                    c_2 W\max_l\|\sigma(r_l)f\|_\infty
\]
for real scalar step tuples $f$, with any fixed $p>\max(1,1/\alpha)$. Indeed evaluate the positive and negative parts of a scalar step function $h$ by integrating its level sets. For the first class the absolute value is at most
\[
      2b(t)\int_0^\infty \min(1,\|h\|_p^p/s^p)^\alpha\,ds
            \ll_{\alpha,p} b(t)\|h\|_p
\]
by Markov's inequality. This needs only finite additivity since the function has finitely many distinct levels. In (a) take $p=\infty$ in the coefficient vector estimate.

Take arbitrary Euclidean step tuples $F$ over the reals. Write $M_b=\|\sigma(b)F\|_\infty$ for each coefficient vector and $M=\max_i\|F_i\|_\infty$, taking pointwise suprema. Include the coefficient vectors of the individual $F_i$ in the list. Let $G$ be a standard Gaussian vector in this Euclidean space, $f_i=\langle G,F_i\rangle$, $f_b=\sigma(b)f$. Let $S$ be the finite symmetric support set containing $1$ as in Lemma~\ref{lem:mean}. For an integer $L\ge1$ put $R=A\sqrt L$ with fixed $A$ sufficiently large. Remove
\[
        B=\{\omega: |f_b(\omega)|>R M_b\ \text{for some coefficient vector }b\}.
\]
A union bound gives $\mathbf E\mu(B)\le 2\,(\#\text{coefficient vectors})e^{-R^2/2}$ since each projected value is centered Gaussian of variance $\le M_b^2$ (tail bound: Markov for $\exp(tG_1)$ and completing the square). Now let
\[
                c=1-L^{-1}\sum_{j=1}^{L}1_{S^j B}.
\]
Thus $\mathbf E\int(1-c)\ll e^{-L}$ if $A^2/2>1+\log|S|$. For each $G$ the cutoff is a step function with $|c(\gamma^{-1}\omega)-c(\omega)|\le1/L$ for $\gamma\in S$. If $\gamma^{-1}\omega\in B$ for $\gamma\in S$, both $c(\gamma^{-1}\omega)$ and $c(\omega)$ vanish. Otherwise $|f_i(\gamma^{-1}\omega)|\le RM$. Hence, pointwise,
\[
      |\sigma(b)(cf)-c f_b|\le
                  \left(\sum_{\gamma,i}|b_{\gamma,i}|\right)RM/L .
\]
Applying the scalar estimate to $cf$ and taking expectations gives
\begin{align*}
 \int\|\sigma(a)F\|\,d\mu\ \le\ C\bigg(
       &\delta H_p(L)\max_j M_{m_j}
        +W\sqrt L\max_l M_{r_l}\\
       &+(1+\delta+W)L^{-1/2}M\bigg),
       \qquad
       H_p(L)=\begin{cases}\sqrt L & p=\infty,\\1 &p<\infty.\end{cases}
\end{align*}
Here $C$ depends only on the fixed coefficient vectors, weights and exponent. Indeed $\mathbf E|f_a|=\sqrt{2/\pi}\|\sigma(a)F\|$ pointwise by one-dimensional integration. The loss from $1-c$ is $O(e^{-L/2}M_a)$ by Cauchy--Schwarz in both variables. For the supremum terms $\|cf_b\|_\infty\le RM_b$. For finite $p$ use $\mathbf E\|cf_b\|_p\le(\mathbf E|G_1|^p)^{1/p}M_b$ and bound a maximum by the finite sum. These constants are independent of the Euclidean dimension.

Apply Lemma~\ref{lem:mean}, scaling the $m_j$ coefficient vectors by $\delta H_p(L)$ and adjoining the coefficient vectors of the individual $F_i$ scaled by $(1+\delta+W)/\sqrt L$ and absorbing a factor two for a sum of two maxima. Real coefficient vectors permit complex Euclidean-valued step functions by viewing them as real. Each residual operator annihilates the chosen vector in $\rho$. The two coefficients that remain are bounded by constants times
\[
              \delta H_p(L),\qquad (1+\delta+W)/\sqrt L .
\]
For finite $p$ let $L\to\infty$ at fixed $\delta$, then $\delta\to0$. For $p=\infty$ use $L=\lceil(1+W)/\delta\rceil$ along the sequence in (a). Both coefficients tend to zero.
\end{proof}

\subsubsection{A counterexample to separate estimates in each dimension}

\sectionopening{Here we show by example why estimates in each fixed dimension do not suffice for the uniform approximation required in Section~\ref{sec:omit}.}

\begin{proposition}\label{prop:failure}
There are a probability action with commuting ergodic symmetries, a subrepresentation of its $L^2$ space and a presentation as above such that (V9) holds in each dimension $d$ with some finite $W(\delta,d)$, but $D_\rho\ker\Delta\ne0$. Even allowing dependence just on the number of pairs in the projection of (V10) is insufficient.
\end{proposition}
\begin{proof}
On $\ell^2(\Z)$ let $s$ be the forward shift, $t$ the shift of the ordered set $\Z\setminus\{0\}$ fixing $0$, $p$ the transposition of $1,2$, and $h$ the rotation by $\pi/4$ on $e_0,e_1$ sending $e_0$ to $(e_0+e_1)/\sqrt2$ and fixing the other coordinates. Let $\Gamma$ be the group they generate, with defining representation $\rho$. In its real group algebra use the five coefficient vectors
\[
       t-1,\quad p-1,\quad h-(1+s)/\sqrt2,\quad
       hs-(-1+s)/\sqrt2,\quad hs^2-s^2 ,
\]
denoted $r_l$; $\rho(r_l)e_0=0$ for all $l$.

In the quotient by the left ideal generated by these coefficient vectors put $x_j=[s^j]$. Permutations generated by $s,t,p$ act on $x_j$ by permuting indices. Indeed they agree with translations off finite sets. Any such permutation fixing zero is a power of $t$ times a finite permutation of the complement, and all the latter are generated by the $t$-conjugates of $p$, the adjacent transpositions there.

Thus for a permutation $u$ in the group the element $s^{-u(j)}u s^j$ fixes $x_0$. The last three coefficient vectors give the desired action of $h$ on $x_0,x_1,x_2$. It fixes all other $x_j$ by commutation with permutations fixing $0,1$ and moving $2$ to $j$. This proves the asserted actions without assuming any further relations in the quotient.

Conjugation now gives the same rotation on any ordered pair of coordinates. For $N=2^k$ and any signs $\epsilon_j$ one can send $x_0$ to
\[
                       N^{-1/2}\sum_{j=1}^N\epsilon_j x_j
\]
by a group element. At each step split every occupied coordinate into two equal ones using a fresh partner. Permute the resulting support to the indicated indices. A fourth power of a rotation changes a chosen sign along with a spare zero coordinate. Each of these finitely many identities for given $N$ means that the difference in the group algebra is a finite sum $\sum_l c_l r_l$. Let $C_N$ bound the sums of the coefficient $\ell^1$ norms for these identities.

For a $d$-dimensional real step function $F$ in any probability action, every corresponding signed sum of the translates $\sigma(s^j)F$, normalized by $N^{-1/2}$, has pointwise norm bounded by
\[
                B=\|F\|_\infty+C_N\max_l\|\sigma(r_l)F\|_\infty .
\]
At each point choose the maximizing signs separately for each real component $F_k$ of $F$; then $\sum_{j=1}^N|\sigma(s^j)F_k|\le\sqrt N B$. Summing over the $d$ components, integrating and using invariance gives
\[
                  \int\|F\|\le (d/\sqrt N) B .
\]
Choosing $N$ with $d/\sqrt N\le\delta$ proves (V7) with $a=m=1$ for any prescribed $\delta>0$ at fixed $d$; for complex dimension $d$ use real dimension $2d$.

Take the product of standard real Gaussian laws on $\R^{\Z\times\Z}$ with all Borel sets. Let $\Gamma$ act on each column by the same matrices as above. Each image coordinate under one of these matrices or its inverse depends on finitely many coordinates of the argument, so this is a literal action; it preserves the law since finitely many image coordinates are independent standard Gaussians by orthogonality.

Column permutations commute with $\Gamma$. Let $f\in L^2$ be centred and invariant under them. By density of the cylinder algebra choose centred cylinder functions $g$ approaching $f$ in $L^2$. A permutation $\sigma$ moving the columns of $g$ to disjoint columns gives $\langle g,\sigma g\rangle=0$ by independence. Thus
\[
 \|f\|_2^2=|\langle f,\sigma f\rangle-\langle g,\sigma g\rangle|
 \le(\|f\|_2+\|g\|_2)\|f-g\|_2\longrightarrow0 .
\]
Only constants are invariant.

The individual coordinate functions of one column give an isometric intertwining embedding of $\rho$ after complexification, since the inverse matrix of an orthogonal transformation is its transpose.

Use indices $t_n$, $n\in\Z$, and $z_l$ for the five coefficient vectors, with relations and weights
\[
 \begin{gathered}
       [t_n,v]=[t_0,v]+n\sum_l[z_l,r_l v],\\
       I(t_n)=1,\qquad I(z_l)=0,\qquad
       b(t_n)=1+|n|\sum_l\|r_l\|_1,\qquad b(z_l)=1 .
 \end{gathered}
\]
The twist $t_n\mapsto t_{n+1}$, $z_l\mapsto z_l$ respects the relations (subtract them); let $\Delta$ be this twist minus one. The weights give a well-defined degree, and arbitrary vector charges of variation at most one on $t_0,z_l$ extend by the relations to set functions in $\mathcal V_b$, since each translate preserves disjointness and the weights cover their coefficient norm sums.

For a functional in (V9) put $F=\sum_j v_j1_{A_j}$ with the sum restricted to entries whose index is some $t_n$. Taking a unit point mass on $t_0$ in any direction gives $a_0\ge\|F\|_\infty$. Taking it on one $z_l$ gives $a_1\ge\|\sigma(r_l)F\|_\infty$ since
\[
       (\Delta S)(t_n,A)=\sum_{l,\gamma}(r_l)_\gamma S(z_l,\gamma A),
                 \qquad (\Delta S)(z_l,A)=0.
\]
The left side of (V9) is $\le\int\|F\|$ since the $C_i$ are disjoint. The preceding dimension-dependent estimate proves (V9) at that dimension. For a projection onto $m$ pairs, project all colors and coefficient vectors orthogonally onto the span of the $m$ values $H(t,A)$ there. This preserves the overlap and cannot increase the support bounds, since lower-dimensional set functions embed isometrically.

It therefore suffices even to use the maximum of the constants through dimension $m$. But $\Delta[t_0,e_0]=0$ and $D_\rho[t_0,e_0]=e_0\ne0$.
\end{proof}
The example concerns only the abstract analytic implication, with no adelic or geometric realization; in particular it does not disprove Hypothesis~\ref{hyp:gap}. It shows that a bound with constant depending on the dimension of $\mathcal E$ cannot simply be passed to a weakly contained representation.

\section{Transfer at a fixed finite place}

\subsection{Isolating a character for transfer}\label{sec:isolate}

\sectionopening{In this subsection, we isolate a character of the positive translations in preparation for the rank comparison of Section~\ref{sec:match}.}

We prove Theorem~\ref{hyp:bc} by isolating eigenvalues of translations compressed to a smaller compact open subgroup; the operators need not be normal. A separation argument allows continuous unitary families in the spectrum, and an integral comparison uses only norm convergence to finite rank. The arithmetic and geometric matching for this comparison is proved in Sections~\ref{sec:escape}--\ref{sec:norm}.

\subsubsection{Separation by a polynomial in positive translations}

\sectionopening{Here we construct a polynomial in dominant translations that separates the chosen character from the competing characters in the transfer argument of Section~\ref{sec:global}.}

Work in the Chevalley case. Write $X_\R=\R^I$ in fundamental-weight coordinates for the original finite root system. Use the pairing with the cocharacter lattice $Y=\Z^I$ in the simple-coroot basis, so $\alpha_i$ has coordinates $A_{ij}$ and $\alpha_i^\vee$ is the $i$th coordinate vector. Put
\[
\begin{gathered}
\Gamma=\{\mu\in Y:\langle\alpha_i,\mu\rangle>0\ \forall i\},\\
B(x,y)=\sum_{\alpha\in\Phi}\langle x,\alpha^\vee\rangle\langle y,\alpha^\vee\rangle .
\end{gathered}
\]
$B$ is positive definite (the simple coroots form a basis) and $W$-invariant ($W$ permutes the coroots). Reflection in $\alpha$ gives
\[
    2B(x,\alpha)=B(\alpha,\alpha)\langle x,\alpha^\vee\rangle.
\]
For $\eta\in(\C^\times)^I$ write $\eta^\mu=\prod_i\eta_i^{\mu_i}$, $x_\eta=(\log|\eta_i|)_i$ and $z_\eta=(\eta^\mu)_{\mu\in\Gamma}$. An exponent $\eta$ satisfies the countability condition relative to $D\subset\C$ if
\[
x_\eta\in\operatorname{span}_{\R}\{\alpha:\eta^{\alpha^\vee}\in D\}.
\]
This permits an entire compact torus of unitary characters. The condition is proved in Section~\ref{sec:finish} for every approximate eigenvalue with $T=1$, dominant or not, by induction on rank through Theorem~\ref{th:escape}, which does not assume dominance.

\begin{lemma}[Peak polynomial]\label{lem:peak} Suppose $x_\chi$ has nonnegative coordinates and $D$ is countable. Let
\[
S\subset\{0\}\cup\{z_\eta:\eta\ne\chi\text{ satisfies the countability condition}\}
\]
be compact. For every finite set $\mathcal F$ of nonzero integral linear forms on $Y$ there are an additive subsemigroup $\Lambda\subset\Gamma$ such that each form in $\mathcal F$ is either $>0$ on $\Lambda$ or $<0$ on $\Lambda$, and a polynomial $P=\sum_{\mu\in\Lambda} c_\mu [\mu]$ with finite support satisfying
\[
P(z_\chi)=1,\qquad \sup_{z\in S}|P(z)|<1.
\]
Here $[\mu](z)=z_\mu$ and $[\mu][\nu]=[\mu+\nu]$. In rank zero $P$ is the unique coordinate on the singleton lattice, with $P(z_\chi)=1$ and $P(0)=0$.

\end{lemma}
\begin{proof} Let the real cocharacter $a$ represent $B(x_\chi,\cdot)$; then $\langle\alpha_i,a\rangle\ge0$. Choose $b$ in the interior of the dominant chamber, generic for $\mathcal F$ (possible: $A$ is invertible, and finitely many hyperplanes have empty interior in the chamber). Define $\Lambda$ by the strict inequalities, including those defining $\Gamma$, with the signs they take at $ta+b$, $t\gg0$.

Each defining form, oriented positively, is $\ge0$ on $a$. Choose $\mu_0\in Y$ far inside these inequalities (round a large multiple of $ta+b$). Then
\[
\mu_0+\nu\in\Lambda\quad\text{whenever }\|\nu-sa\|_\infty\le1\text{ for some }s\ge0,
\]
and for each $\nu\in Y$, $n\mu_0,\ n\mu_0+\nu\in\Lambda$ for $n\gg0$. Since then $\eta^\nu=\eta^{n\mu_0+\nu}/\eta^{n\mu_0}$, $\eta\mapsto z_\eta$ is injective.

First restrict to the compact inverse image
\[
    K=\{\eta:z_\eta\in S,\ B(x_\eta,x_\eta)\le B(x_\chi,x_\chi)\}.
\]
On $K$ the $|\eta_i|$ are bounded above and away from zero. With $u_\mu=[\mu]/\chi^\mu$ put
\[
Q=\frac1{|I|+1}\Big(u_{\mu_0}+\sum_{i\in I}u_{\mu_0+e_i}\Big).
\]
If $\eta\in K$ and $x_\eta=x_\chi$, the summands at $z_\eta$ are unit complex numbers, at least two of which differ, so $|Q(z_\eta)|<1$.

If $x_\eta\ne x_\chi$, then $\langle x_\eta-x_\chi,a\rangle<0$ by
\[
B(x_\eta,x_\eta)=B(x_\chi,x_\chi)+2\langle x_\eta-x_\chi,a\rangle+B(x_\eta-x_\chi,x_\eta-x_\chi).
\]
By compactness there is an integer $n$ with
\[
\max_{\eta\in K} e^{n\langle x_\eta-x_\chi,a\rangle}|Q(z_\eta)|=\rho<1.
\]
Indeed the strict inequality holds pointwise for $n\gg0$, and the open sets where it holds increase to cover $K$ (if $K=\emptyset$ there is nothing to check). For $m\gg0$ let $\nu\in Y$ be coordinatewise closest to $mna$. Then $P_1=Q^m u_{\mu_0+\nu}$ has $P_1(z_\chi)=1$, $P_1(0)=0$ and
\[
|P_1(z_\eta)|\le\rho^m\exp\big(\langle x_\eta-x_\chi,\mu_0\rangle+\|x_\eta-x_\chi\|_1\big)\qquad(\eta\in K),
\]
the exponential factor being bounded on $K$. This handles the closed part $\{z_\eta:\eta\in K\}\cup(S\cap\{0\})$ of $S$ (the ball and zero).

Every remaining $z_\eta$ is a zero of a binomial $[\mu+\alpha^\vee]-c[\mu]$ with $\mu,\mu+\alpha^\vee\in\Lambda$, $c\in D$, $c\ne\chi^{\alpha^\vee}$; there are countably many such binomials. Otherwise $x_\eta-x_\chi$ is $B$-orthogonal to every root in the span condition, hence to $x_\eta$, and $B(x_\eta,x_\eta)\le B(x_\chi,x_\chi)$.

Fix $\Lambda$. Call a compact subset of $S$ bad if it admits no such polynomial supported in $\Lambda$, and suppose one exists. A nested intersection of bad sets is bad (a strict inequality on the intersection holds on a neighborhood, which contains a member of the family by compactness), so by the maximal principle there is a minimal bad set.

A minimal bad set has a nonempty relatively open part outside the ball and zero, and some binomial vanishes on a nonempty relatively open subset $O$ of that part. Otherwise one could successively choose nonempty relatively open sets with nested compact closures avoiding the first, second, \dots\ zero sets, contradicting their cover.

By minimality the complement of $O$ has a peak polynomial $P_0$. With $\beta_0$ the binomial normalized by $\beta_0(z_\chi)=1$, the polynomial $P_0^N\beta_0$, $N\gg0$, vanishes on $O$ and is uniformly small on the rest ($\beta_0$ is bounded), a contradiction.

\end{proof}

\subsubsection{Isolation on finitely many spaces}

\sectionopening{Here we isolate a joint approximate eigenvalue on a finite family of spaces for the comparison in Section~\ref{sec:match}.}

\begin{lemma}\label{lem:joint} Let $\mathcal T$ be a countable commuting family of bounded operators on a complex Banach space. Every joint approximate eigenvalue of a subfamily extends to one of $\mathcal T$, and every polynomial $A$ in finitely many members of $\mathcal T$ has spectral radius
\[
r(A)\le\sup\{|A(\lambda)|:\lambda\text{ in the joint approximate spectrum of }\mathcal T\}.
\]

\end{lemma}
\begin{proof} A tuple $(\lambda_T)_{T\in\mathcal T}$ is a joint approximate eigenvalue iff
\[
\forall\,\mathcal F\subset\mathcal T\text{ finite},\ \forall\,\epsilon>0\ \ \exists\,\|v\|=1:\quad \max_{T\in\mathcal F}\|(T-\lambda_T)v\|<\epsilon .
\]
The set of these is closed (triangle inequality) and lies in $\prod_T\{|\lambda|\le\|T\|\}$, hence is compact (diagonal subsequences). On a nonzero space every bounded $T$ has an approximate eigenvalue of maximal spectral modulus.

The spectrum is closed and bounded (Neumann series) and nonempty: otherwise $z\mapsto\phi((zI-T)^{-1})$ is entire and tends to $0$ at infinity for every bounded functional $\phi$, hence vanishes by Liouville's theorem, contradicting separation by linear functionals. Let $\lambda$ have maximal spectral modulus and let $z\to\lambda$ with $|z|>|\lambda|$. The Neumann series gives $\|R_z\|\ge |z-\lambda|^{-1}$ for $R_z=(zI-T)^{-1}$. Choose $\|u\|=1$ with $\|R_z u\|\ge\|R_z\|/2$. For $v=R_z u/\|R_z u\|$,
\[
 \|(T-\lambda)v\|\le|z-\lambda|+2/\|R_z\|\longrightarrow0 .
\]

For the extension let $\mathcal X$ be the Banach space of bounded sequences modulo norm-null sequences, with $\|[(x_j)]\|=\limsup_j\|x_j\|$. For a prescribed finite tuple, its common eigenspace in $\mathcal X$ is closed, nonzero by approximation, and stable under any further commuting operator $T$; take an approximate eigenvalue of $T$ restricted to it.

Given $\epsilon>0$, choose a unit vector in that eigenspace with $T$-residual $<\epsilon/4$. A representative has infinitely many terms of norm $\ge1/2$; eventually their $T$-residual is $<\epsilon/2$ and all old residuals tend to zero. Normalizing a suitable term gives the extension by one operator.

Iterate over finite tuples and use compactness and closedness for all finite demands at once. For the last assertion, extend an approximate eigenvalue of $A$ of maximal spectral modulus to $\mathcal T$ and apply the polynomial identities to common approximate eigenvectors. If the resulting bound is $r<1$ and $r<R<1$, then
\[
A^m=\frac1{2\pi i}\int_{|z|=R}z^m(zI-A)^{-1}\,dz
\]
(deform from a large circle and use the Neumann expansion), so $\|A^m\|=O(R^m)$. The zero space needs no argument.

\end{proof}

\begin{lemma}[Simultaneous isolation]\label{lem:iso}
Fix $\chi$ as in Lemma~\ref{lem:peak} and the finite list of linear forms. On each of finitely many Hilbert spaces let $U_\mu$ ($\mu\in\Gamma$) be bounded with $U_\mu U_\nu=U_{\mu+\nu}$, and let $T$ be a positive self-adjoint contraction commuting with them. Suppose that on each space

\begin{enumerate}
\item every joint approximate eigenvalue $(z,1)$ for $(U,T)$ with $z\ne0$ has $z=z_\eta$ satisfying the countability condition for a common countable $D$,
\item no common unit approximate eigenvector sequence for $(z_\chi,1)$ tends weakly to zero,
\item each simultaneous exact eigenvector at $(z_\chi,1)$ belongs to a finite-dimensional reducing subspace for all the $U_\mu$ on which $T=1$.

\end{enumerate}
Then there are a common $P$ supported in $\Lambda$ and a common integer $k$ such that, on each space,
\[
\|(T^kP(U))^m-R\|=O(\rho^m)\qquad(\rho<1)
\]
for a finite rank idempotent $R$ with $TR=RT=R$ and $Rv=v$ for every joint exact eigenvector $v$ at $(z_\chi,1)$. One can take $R=0$ if that eigenspace is zero, and $R$ its orthogonal projection where it is a reducing line.

\end{lemma}
\begin{proof} By (2) the joint eigenspace is finite-dimensional, since orthonormal sequences are weakly null. Let the finite-dimensional reducing core $V$ be the sum of the spaces in (3) over a basis ($V=0$ for an empty basis; $V$ the eigenspace itself if it is a reducing line). Let
\[
S=\bigcup_{\text{spaces}}\{z:(z,1)\text{ is a joint approximate eigenvalue on }V^\perp\}.
\]

$S$ is compact, and $z_\chi\notin S$, because a non-weakly-null approximate sequence $(v_j)$ in $V^\perp$ gives a nonzero common eigenvector there. Explicitly $Y_0=\{y:\langle y,v_j\rangle\to0\}$ is a closed proper subspace containing the ranges of all $(U_\mu-\chi^\mu I)^*$ and $(T-I)^*$, so $Y_0^\perp$ contains a nonzero vector killed by every $U_\mu-\chi^\mu I$ and by $T-I$. The peak lemma applied to $S$ gives $P_0$.

Factor $\prod_{\text{spaces}}\det\big(X-P_0(U)|_V\big)=(X-1)^b h(X)$ with $h(1)\ne0$. Set
\[
s(X)=X^M h(X)/h(1),\qquad F(X)=1-(1-s(X))^{b+1}.
\]
For $M\gg1$, $\sup_S|F(P_0)|<1$, since $s(P_0)\to0$ uniformly on $S$. Also
\[
F(1)=1,\qquad F(0)=0,\qquad (X-1)^bh(X)\mid F(X)(1-F(X)).
\]
Hence $P=F(P_0)$ is supported in $\Lambda$, fixes the desired eigenvectors and is idempotent on the cores (Cayley--Hamilton). On the complement the joint approximate eigenvalues $(z,t)$ have $0\le t\le1$.

The open sets $\{t^k|P(z)|<1\}$ increase with $k$ and cover the compact union of these spectra, so $\sup t^k|P(z)|<1$ for one $k$, and Lemma~\ref{lem:joint} gives $\|(T^kP(U))^m\|=O(\rho^m)$ on the complement. As $R$ is idempotent, $\operatorname{tr}R=\operatorname{rank}R$ even if $R$ is not normal; no trace of a prelimit operator is asserted.

\end{proof}

Every nonzero multiplicative tuple $z$ on $\Gamma$ comes from a character. If $z_\nu=0$ for some $\nu\in\Gamma$, then $z_\mu^n=z_\nu z_{n\mu-\nu}=0$ for all $\mu\in\Gamma$, $n\gg0$. If all $z_\mu\ne0$, then $y\mapsto z_{\mu+y}/z_\mu$ ($\mu,\mu+y\in\Gamma$) is independent of $\mu$ by multiplicativity and is a homomorphism on $Y$. Approximate eigenvalues of the shifts are multiplicative (apply $U_\mu U_\nu=U_{\mu+\nu}$ to unit vectors).

\subsubsection{A compact kernel at infinity}

\sectionopening{Here we construct a compactly supported convolution kernel at infinity for the positive contractions in Section~\ref{sec:match}.}

Let $R_\infty$ be a unimodular locally compact group acting unitarily and continuously, and $W$ a nonzero closed invariant subspace. Choose a real nonnegative symmetric compactly supported continuous $f$ with $\int f=1$ (symmetrize and normalize a bump on a symmetric neighborhood), supported so near the identity that $\|\pi(f)x-x\|<1/8$ for some unit $x\in W$. Then $B=\pi(f)^*\pi(f)$ is a positive contraction and $a=\|B|_W\|>1/2$. Put $p(t)=2t/a-t^2/a^2$, so $p(0)=0$, $p(a)=1$. By Cauchy--Schwarz for the positive form of $B$,
\[
\|By\|^2\le\langle By,y\rangle,\qquad\text{so}\qquad \|I-B/a\|\le1,
\]
and $p(B)=I-(I-B/a)^2$ is a positive contraction.

With $b=f^\ast*f$, take $h=2b/a-b*b/a^2$ and $\psi=h^\ast*h$. Then $\pi(\psi)=p(B)^2$ is a positive contraction in every unitary representation, and so is its external tensor kernel on any finite direct product (a product of commuting positive contractions). Unit $x_j\in W$ with $\|Bx_j\|\to a$ satisfy $\|(B-aI)x_j\|\to0$, since $\|By\|^2\le a\langle By,y\rangle$ on $W$.

This yields approximate fixed vectors of $\pi(\psi)$ in $W$. In Section~\ref{sec:finish}, $W$ is the closed invariant space of exact eigenvectors at the chosen level, possibly infinite-dimensional, and $a$ is attained there only after the non-escape argument of that subsection. Moreover
\[
\int\psi=\big((2a-1)/a^2\big)^2<1\qquad(a\ne1).
\]
So $T'$ fixes the constants only when $a=1$, the only case using the branch $r'=1$ of Proposition~\ref{prop:ranktrace}; the final deduction uses only $r'=0$. We do not assert $\|\psi\|_{L^1}\le1$; an argument with absolute values of high convolution powers of this signed kernel would need a further estimate.

\subsection{A truncated comparison of ranks}\label{sec:match}

\sectionopening{In this subsection, we compare the ranks of the spectral projections arising from Section~\ref{sec:isolate} by integrating truncated kernels.}

The following conditional comparison avoids taking the trace of a convolution operator on a noncompact quotient. We give the analytic argument in detail because sign changes in the archimedean kernel prevent a direct bound by its integral.
\subsubsection{Groups, cells and truncation}

\sectionopening{Here we specify the matching and truncation conditions for the orbital comparison used in Section~\ref{sec:finish}.}

Take second countable locally compact unimodular groups $A=R\times A_f$ and $A'=R^{m+1}\times A'_f$, with a continuous embedding $j:A\hookrightarrow A'$ diagonal at infinity and componentwise between the finite parts, and $\theta$ a continuous automorphism of $A'$ acting by left cyclic shift $(r_i)\mapsto(r_{i+1})$ at infinity, preserving the finite part and fixing $j(A)$.

Let $X'=A'/\Delta'$ have discrete lattice $\Delta'$ and invariant probability, with $\sigma$ a homeomorphism satisfying $\sigma(a'x)=\theta(a')\sigma x$. Then $\sigma$ preserves probability by invariance and uniqueness. Assume $\{x\in X':\sigma x=x\}=\coprod_i X_i$ for finitely many equivariantly embedded $X_i=A/\Delta_i$, each with discrete lattice and invariant probability.

All actions on functions are by inverse left translation. For kernel formulas in this subsection only, use the inner product linear in the second argument. Write $m\ge1$.

Take compact open finite levels $K,K'$ with $j^{-1}K'=K$ and let $L=R\times K$, $L'=R^{m+1}\times K'$. Normalize Haar on $R$ once and on the finite parts by giving $K,K'$ volume one. This product Haar need not be the lift of quotient probability. For each space write $v_X$ for the covolume of its lattice in this Haar normalization.

\textbf{Geometric hypothesis for a pair.} For $a\in A_f,a'\in A'_f$ let $D=LaL$ and $D'=L'a'L'$ and require equality of the finite right-coset counts $[L:L\cap aLa^{-1}]=[L':L'\cap a'L'a'^{-1}]$. Match the orbits, meeting these cells, of
\[
(h,\omega),\quad j(h)\omega=\omega,\quad \sigma\omega=\omega,
\qquad
(\delta,\omega'),\quad \delta\sigma(\omega')=\omega' .
\]
Identify a downstairs point with its image in the fixed set. The actions are $g\cdot(h,\omega)=(ghg^{-1},j(g)\omega)$ and $g'\cdot(\delta,\omega')=(g'\delta\theta(g')^{-1},g'\omega')$. Representatives themselves need not be in the cells. For each matched pair assume the following.

\begin{itemize}
\item $\operatorname{Stab}_{A'}(\delta,\omega')=j\big(\operatorname{Stab}_A(h,\omega)\big)$, and the real component of $\delta$ is $(1,\ldots,1,h_\infty)$.
\item For $g'\in A'$: $\ g'\delta\theta(g')^{-1}\in D'\iff\exists\,g\in A$ with $g'j(g)^{-1}\in L'$ and $ghg^{-1}\in D$.
\end{itemize}

Choose a positive integer $k$ and a real compactly supported continuous kernel $\psi$ as in Section~\ref{sec:isolate} on $R$ and its tensor product upstairs. Write $\Psi_n=\psi^{*(kn+2)}$ for the convolution power and $z_0=1$, $z=(z_1,\ldots,z_m)\in R^m$. Suppose $\tau$ is smooth of compact support on $\R^s$ with $\tau(0)=1$, $H:X'\to\R^s$ is Borel, finite and pointwise invariant under $K'$, and $c>0$. Set
\[
w'_n(x)=\tau(H(x)/(cn)),\qquad
w_{n}(z,x)=\tau\left(\frac{\sum_{i=0}^m H(j(z_i)x)}{(m+1)cn}\right).
\]
Regard $z_i$ as elements of $A$ at infinity. For every occurring pair at stage $n$, every $g\in A$ with $ghg^{-1}\in D$ and $r=(ghg^{-1})_\infty$, require
\[
w'_n\big((1,z)j(g)\omega'\big)=w_n\big(z,j(g)\omega\big)
\]
whenever
\[
    \Psi_n(z_m r)\prod_{i=0}^{m-1}\Psi_n(z_i z_{i+1}^{-1})\ne0.
\]
Also require compact sets $W'_n,W_{i,n}$ covered by polynomially many translates $Zy$ of a fixed compact set of group elements, containing respectively the support of $w'_n$ and the $x\in X_i$ contributing to $w_n(z,x)\prod_{i=0}^{m-1}\Psi_n(z_i z_{i+1}^{-1})$ for any $z$. Require $X_i\subseteq\bigcup_{n_0}\bigcap_{n\ge n_0}W_{i,n}$.

The support bounds follow from polynomial covering of height sublevels and bounded height increments under compact translations. Indeed, for a compact symmetric neighborhood $Y\supset\operatorname{supp}\psi$, each $z_i$ in a contributing product lies in $Y^{m(kn+2)}$, so $H(j(z_i)x)=H(x)+O(n)$, and $\|H(x)\|=O(n)$ if the scaled mean lies in $\operatorname{supp}\tau$. This does not give exact agreement of the cutoff values.

\begin{proposition}\label{prop:ranktrace} On each space let $T$ be convolution by $\psi$ at infinity composed with finite level projection $E_K$, and similarly $T'$ with $\psi^{\otimes(m+1)},K'$. Suppose families of operators $B_n',B_{i,n}$, after compression on both sides by the corresponding level projections, are the same finite linear combination of the matched pairs $C_a=E_K\pi(a)E_K$, $C_{a'}=E_{K'}\pi'(a')E_{K'}$.

The coefficients and pairs may depend on $n$. Suppose that for every $N$
\[
\|B_{i,n}T^{kn}-P_i\|=O(n^{-N}),\qquad \|B'_n(T')^{kn}-P'\|=O(n^{-N}),
\]
where $P_i$ is a finite rank idempotent with $TP_i=P_iT=P_i$, and $P'$ is either $0$ (put $r'=0$) or the orthogonal projection onto constants fixed by $T'$ (put $r'=1$). Then
\[
r'=\sum_i\operatorname{rank}P_i.
\]
\end{proposition}

\subsubsection{Unfolding at finite stage}

\sectionopening{Here we unfold the truncated integrals before taking limits and deduce the rank identity needed in Section~\ref{sec:finish}.}

\begin{proof} For continuous compactly supported $f$ on the group, the integral kernel of convolution with respect to probability is
\[
K_f(x,y)=v_X\sum_{b:\,by=x} f(b).
\]
This follows from the quotient integration formula by decomposing Haar along the discrete fibers, using unimodularity. Equivalently take a countable cover by relatively compact open sets on which projection is one-to-one and obtain a Borel fundamental domain by assigning each image point to its first such set. Each discrete stabilizer is countable.

$K_f$ is continuous (local finiteness on compact coordinate patches), and $x\mapsto K_f(x,\cdot)\in L^2$ is continuous, since for $x$ in a compact patch all relevant $y$ lie in a compact set. For $T$ write $\kappa_x$ for the corresponding real function of the second variable, so $Tu(x)=\langle\kappa_x,u\rangle$ is continuous in $x$; primes denote the upstairs analogues. With $I_a$ the cell index, averaging on right cosets and taking convolution powers give
\[
\text{convolution by }1_{KaK}\otimes\Psi_n=I_a\,TC_aT^{kn}T,\qquad\text{with kernel }I_a\langle\kappa_x,C_aT^{kn}\kappa_y\rangle,
\]
and likewise for $a'$, with the same index.

Integrate the upstairs cell kernel at $(x,\sigma x)$ against $w'_n(x)$ over $X'$, and partition the loops into matched classes. There are countably many: moving an upstairs point to the base coset puts its group element in a fixed translate of the countable lattice. Unfolding a class gives an integral over $A'/j(Z)$, $Z$ the stabilizer of $(h,\omega)$, with counting measure on $j(Z)$: the map
\[
g'\longmapsto \big(g'\delta\theta(g')^{-1},g'\omega'\big)
\]
has fibers the right $j(Z)$-cosets; summing over the fiber of $g'\mapsto g'\omega'$ and integrating against probability cancels $v_{X'}$. Averaging a measurable fundamental-domain indicator for $j(Z)$ under left translation by $K'$ gives $\beta$ with
\[
\sum_{\zeta\in Z}\beta(g'j(\zeta))=1,\qquad \beta(kg')=\beta(g')\quad(k\in K'),
\]
and we integrate over $A'$ with weight $\beta$.

By the support assumption the integral is over
\[
L'j(A)=\coprod_{Lg_\nu\in L\backslash A}L'j(g_\nu)\qquad(\text{disjoint since }j^{-1}L'=L).
\]
The integrand is left $K'$-invariant (support equivalence, invariance of $\beta,w'_n$, and $\theta$ preserves the finite part), so the $K'$ integrals contribute one.

Change real coordinates to $(r_0,z_1r_0,\ldots,z_mr_0)$, which preserves Haar by unimodularity. Adding the redundant $K$ integral of mass one, the $r_0$ integral and the coset sum become an integral over $g\in A$, with upstairs argument $(1,z)j(g)$. Its twisted conjugate lies in $D'$ iff $ghg^{-1}\in D$, since another choice of $g$ differs by left multiplication by $L$. Its real coordinate is
\[
(z_0z_1^{-1},\ldots,z_{m-1}z_m^{-1},z_m(ghg^{-1})_\infty).
\]
Apply the cutoff equality. For fixed $z$, $\sum_{\zeta\in Z}\beta((1,z)j(g\zeta))=1$, so the ordinary loops refold by downstairs classes. At $x=g\omega$ the last factor is $\Psi_n(z_m(ghg^{-1})_\infty)$, and left multiplication of the loop by $z_m$ gives the cell kernel at $(z_mx,x)$. Cancelling the equal indices and taking the common linear combination,
\[
\begin{aligned}
&\int_{X'}w'_n(x)\langle\kappa'_x,B'_n(T')^{kn}\kappa'_{\sigma x}\rangle\,dx\\
&\quad=\sum_i\int_{X_i\times R^m} w_n(z,x)
\left(\prod_{j=0}^{m-1}\Psi_n(z_jz_{j+1}^{-1})\right)\\[-2pt]
&\hspace{9em}{}\cdot\langle\kappa_{z_m x},B_{i,n}T^{kn}\kappa_x\rangle\,dx\,dz .
\end{aligned}
\]
All expansions are justified by unfolding first nonnegative integrands, then positive and negative parts; for each $n$ absolute finiteness follows from compact supports and local finiteness of the kernel sums. Level compression is immaterial since $\kappa_x$ and $T^{kn}\kappa_x$ are level-fixed.

\par\medskip\noindent\textit{Passage to the limit.} For any fixed compact $Z_0$ of group elements,
\[
\sup_y\int_{Z_0 y}\|\kappa_x\|^2\,dx<\infty.
\]
Indeed $\|\kappa_x\|^2=K_{f*f^*}(x,x)$ for the test function $f$ of $T$. For $x=by$, $b\in Z_0$, the map $a\mapsto ab$ injects the contributing stabilizer elements of $x$ into $\{g\in\operatorname{supp}(f*f^*)Z_0:gy=x\}$; bound the summands by $\|f*f^*\|_\infty$ and integrate, using the kernel formula for the indicator of that compact set.

Hence, for some $d$, $\int\|\kappa_x\|^2\,dx=O(n^d)$ over the prescribed sets and their $\sigma$-images. By Cauchy--Schwarz upstairs, replacing $B'_n(T')^{kn}$ by $P'$ changes the integral by $O(n^{-N}n^d)=o(1)$ (take $N>d$). Since $\langle\kappa'_x,P'\kappa'_{\sigma x}\rangle=r'$ for every $x$ ($T'$ fixes constants when $r'=1$) and $w'_n\to1$ pointwise and boundedly, the upstairs integral tends to $r'$.

Fix a downstairs term, write $W_n=W_{i,n}$ and $B=B_{i,n}T^{kn}$, insert $1_{W_n}(x)$, and expand
\[
\tau(u)=\int\hat\tau(\xi)e^{2\pi i\langle\xi,u\rangle}\,d\xi,\qquad \hat\tau\in L^1,\qquad \int\hat\tau=\tau(0)=1,
\]
where $\hat\tau\in L^1$ by repeated integration by parts. Inversion also follows by inserting $e^{-\pi\epsilon|\xi|^2}$: Fubini and the Gaussian integral give convolution with $\epsilon^{-s/2}e^{-\pi|\cdot|^2/\epsilon}$, which tends to $\tau$ by continuity, and $\hat\tau\in L^1$ removes the factor. For each $n$ Fubini is valid on the compact supports. At a fixed frequency let $M_n$ be multiplication by
\[
\exp\big(2\pi i\langle\xi,H(x)\rangle/((m+1)cn)\big),\qquad D_n=1_{W_n}M_n,\qquad C_n=T^{kn+1}M_n T.
\]
All are contractions. Integrating the chain from $z_m$ back to $z_1$ turns the fixed-frequency integral into
\[
\int_{W_n} M_n(x)\langle\kappa_x,C_n^m B\kappa_x\rangle\,dx.
\]
In fact one step integrates $\Psi_n(yz^{-1})M_n(zx)\langle\kappa_{zx},u\rangle$ in $z$. The convolved function is $M_nTu$, level invariant since $H$ is, so the result at $yx$ is
\[
T^{kn+2}M_nTu(yx)=\langle\kappa_{yx},C_nu\rangle.
\]
Here $Tu$ is represented at every point by $x\mapsto\langle\kappa_x,u\rangle$, and multiplying by the bounded Borel phase gives a pointwise level-invariant representative of $M_nTu$.

The next convolution includes the finite level average. Its value at every $yx$ is independent of the representative by the probability kernel formula, as $\kappa_{yx}$ is a bounded linear functional on $L^2$, and on the chosen representative the finite average is redundant. This justifies the iteration also when $u$ depends on the base point $x$.

Replacing $B$ by $P_i$ now contributes at most $\|B-P_i\|\int_{W_n}\|\kappa_x\|^2\,dx=o(1)$, uniformly in frequency. Choose an orthonormal basis $u_j$ of the range of $P_i$ and $v_j=P_i^*u_j$. Then $P_i=\sum_j u_j\langle v_j,\cdot\rangle$, $\langle v_j,u_j\rangle=1$ and $Tu_j=u_j,Tv_j=v_j$ since $TP_i=P_iT=P_i$ and $T=T^*$; $P_i$ need not be orthogonal. Since $\langle v_j,\kappa_x\rangle=\overline{(Tv_j)(x)}$, the resulting expression is
\[
\sum_j\langle v_j,D_n T C_n^m u_j\rangle.
\]
At fixed $\xi$, $M_n,D_n\to I$ strongly by dominated convergence. As $m$ is fixed and the intervening powers of $T$ are contractions fixing $u_j$, telescoping gives $D_nTC_n^mu_j\to u_j$. The sum is bounded by $\sum_j\|u_j\|\,\|v_j\|$ uniformly in $n,\xi$, so integrating against $\hat\tau$ gives
\[
\sum_j\langle v_j,u_j\rangle=\operatorname{tr}P_i=\operatorname{rank}P_i.
\]
No estimate of the absolute $L^1$ norms of the signed powers $\Psi_n$ is used. Summing over $i$ proves the proposition.
\end{proof}

\subsection{Recovering spherical parameters from shifts}\label{sec:kat}

\sectionopening{In this subsection, we relate the characters of the translations in Section~\ref{sec:isolate} to the spherical parameters of Section~\ref{sec:question}.}

We prove the local part of the transfer argument for the Chevalley case. Keep $Y,\Gamma$ of Section~\ref{sec:isolate}. To avoid conflict with the index set, write $\mathcal I$ for an Iwahori subgroup and $J$ for the hyperspecial subgroup at $v$.

\subsubsection{Compressed translations}

\sectionopening{Here we define the normalized translations at the compact open subgroups used for matching in Section~\ref{sec:norm}.}

Let $\mathcal I$ be the inverse image of the upper Borel under reduction of $J$, and $\mathcal I^+$ the inverse image of its unipotent radical. For $S\subset\OO^\times$ a subgroup, write $\mathcal I_S=\mathcal I^+T(S)$, with all the simple-coroot directions in $T(S)$. Then $\mathcal I_S=I_+ I_0 I_-$, where $I_+$, $I_0$, $I_-$ have positive root parameters in $\OO$, torus coordinates in $S(1+\mathfrak p)$, and negative root parameters in the maximal ideal $\mathfrak p$, respectively: this is the integral open cell of Section~\ref{sec:haar} in the opposite order, with the stated reduction. For $\mathcal I$ one may sort by any Weyl chamber, keeping the original cutoffs on the roots. Over the residue field order the positive roots with those positive in the new chamber first (product coordinates for the unipotent radical in any root order are part of the split open cell theorem cited there); this puts the reduction in the new open cell. Lift in that cell and use uniqueness of its coordinates modulo $\mathfrak p$.

Let $E_L$ denote projection by Haar probability onto the fixed vectors of a compact group $L$ in a continuous unitary representation $\pi$. Write $C_x^{L}=E_L\pi(x)E_L$. For an integer $d>0$ choose $\varpi$ of valuation $d$, put $a_\mu=\mu(\varpi)$ and $U_\mu=q^{d\sum_i\mu_i}C_{a_\mu}^{\mathcal I_S}$ for $\mu\in\Gamma$. Use $\pi(a)\phi(x)=\phi(a^{-1}x)$.

The full choice is $\mathcal I_S=\mathcal I$, $d=1$. An occurrence at $\chi$ is a unit sequence $(v_j)$ with
\[
\|U_\mu v_j-\chi^\mu v_j\|\to0\quad(\mu\in\Gamma),\qquad \sup_j\|\pi(t)v_j-v_j\|\to0\quad(t\to1).
\]
We call $\chi$ dominant if $\min_i|\chi_i|\ge1$. The occurrence escapes if such a sequence can be chosen weakly null.

\paragraph{Products and reducing subspaces.} For weakly dominant $\mu$ and $v$ fixed by $\mathcal I_S$,
\[
C_{a_\mu}^{\mathcal I_S}v=E_{I_+}\pi(a_\mu)v.
\]
Indeed $I_0I_-$ fixes $\pi(a_\mu)v$ by contraction and the factorization, so the $\mathcal I_S$- and $I_+$-orbits of $\pi(a_\mu)v$ coincide, as do their invariant averages. Consequently
\[
E_{\mathcal I_S}\pi(y)C_{a_\mu}^{\mathcal I_S}v=E_{\mathcal I_S}\pi(ya_\mu)v
\quad\text{if }y I_+ y^{-1}\subset \mathcal I_S.
\]
This gives $U_\mu U_\nu=U_{\mu+\nu}$ and, on $\mathcal I$-fixed vectors, equality of the shift for $(S,\varpi,d)$ at $\mu$ with the full shift at $d\mu$ (the two toral elements differ by a toral unit fixing $v$).

\begin{lemma}\label{ed:shift-cyclic}
Let $I=\mathcal I_S$. If $v\ne0$ and $U_\mu v=\chi^\mu v$ for all $\mu\in\Gamma$, then the cyclic subspace of $v$ under $\{C_x^I:x\in G(E_v)\}$ reduces every $C_x^I$ and has dimension $\le[J:I][Y:dY]$.
\end{lemma}
\begin{proof}
Shifts have range in the $I$-fixed space, so $v$ is $I$-fixed. Choose $\lambda\in\Gamma$ and set $a=a_\lambda$, $c=q^{-d\sum_i\lambda_i}\chi^\lambda\ne0$. For each $y$, $ya^k I_+a^{-k}y^{-1}\subset I$ for $k\gg0$ by uniform contraction on compact sets of positive root parameters, so the product identity gives
\[
 E_I\pi(ya^{k+1})v=E_I\pi(ya^k)C_a^I v
                        =c E_I\pi(ya^k)v.
\]
Let $F(y)=c^{-k}E_I\pi(ya^k)v$ for $k\gg0$ (eventually constant); $F(1)=v$, as the product identity applies at $y=1$ from $k=0$. The same argument with $a_\mu$ in the last factor and commutativity of the torus give
\[
           F(ya_\mu)=q^{-d\sum_i\mu_i}\chi^\mu F(y)\qquad(\mu\in\Gamma),
\]
hence for $\mu\in Y$ (differences of strictly dominant cocharacters). For negative unipotent $u$, $a^{-k}ua^k\in I$ for $k\gg0$, so $F(yu)=F(y)$. By the inverted opposite Iwasawa decomposition, absorbing torus units in $J$, these right transformation rules and left $I$-invariance give
\[
\dim\operatorname{span}\{F(y)\}\le[J:I][Y:dY].
\]

If $I=\coprod_{j=1}^m (I\cap x^{-1}Ix)k_j$, then $C_x^I F(y)=m^{-1}\sum_{j=1}^mF(xk_jy)$: take one $k\gg0$ for this finite list and $y$, insert the middle Haar projection, and note that left multiplication of $k_j$ by $I\cap x^{-1}Ix$ disappears under the outer $E_I$. So the span is invariant under every $C_x^I$ and every $(C_x^I)^*=C_{x^{-1}}^I$. Hence the cyclic subspace of $v$ is finite-dimensional and reducing, and any bounded operator commuting with every $C_x^I$ and fixing $v$ fixes it pointwise.
\end{proof}

\subsubsection{The translation algebra}

\sectionopening{Here we describe the action of the simple Hecke operators on the translation algebra associated with the cocharacter lattice of Section~\ref{sec:question}.}

Write $P$ for the full coweight lattice of the original system (the weight lattice of the dual), with fundamental basis $\omega_i$. The inclusion $Y\to P$ has matrix $A$ and $e_i\mapsto\beta_i=\alpha_i^\vee$, the dual simple root; so the dual Cartan matrix is $A^{\mathsf t}$. Fix a uniformizer $\pi_v$.

Use the automorphisms of the local group given by the adjoint torus, acting by $z^{\langle\alpha,\nu\rangle}$ on the $\alpha$ root parameter for $\nu\in P$ and fixing the original torus. For $\nu\in Y$ these are inner, by $\nu(z)$. To realize them, choose a representative $\lambda_0$ of each weight coset modulo the root lattice and conjugate by the diagonal matrix with entry $z^{\langle\lambda_a-\lambda_0,\nu\rangle}$ on the basis vector of weight $\lambda_a$. The exponent is integral since $\nu$ pairs integrally with the root lattice; the matrix-entry rule gives the scaling of the simple generators, and brackets give all root directions. For $\nu\in Y$ the extra scalar on each coset commutes with the group. The extended group is the quotient of $G(E_v)\rtimes P$, acting through $z=\pi_v$, by the central subgroup
\[
\{(\nu(\pi_v)^{-1},\nu):\nu\in Y\}.
\]
It is central (inner action; toral elements are fixed), and $G(E_v)$ embeds with quotient $P/Y$. Let $t_\lambda$ be the element given by $\lambda\in P$. Then $n_i t_\lambda=t_{s_i\lambda} n_i$: this is trivial when $\langle\alpha_i,\lambda\rangle=0$ by the rank-one root expression for $n_i$; in general conjugating $n_i=x_i(1)x_{-i}(-1)x_i(1)$ scales the two root parameters inversely, and the rank-one matrix identity gives
\[
t_\lambda n_i t_\lambda^{-1}=\alpha_i^\vee(\pi_v^{\langle\alpha_i,\lambda\rangle})n_i.
\]

Write $T_x$ for the normalized $\mathcal I$ double-coset probability, $T_i=T_{n_i}$, $e=E_J$ and $u=q^{-1}$. The same notation denotes the action on right $\mathcal I$-invariant functions by right translation averages. In the ordinary algebra,
\[
T_wT_s=T_{ws}\ \text{if length increases},\qquad T_s^2=(1-u)T_s+u\qquad(w\in W,\ s\text{ simple}).
\]
Modulo $\mathfrak p$ the right cosets in the double coset of $s=s_i$ have representatives $x_i(t)n_i$, $t$ in the residue field (finite Bruhat coordinates). If $w\alpha_i>0$ the intermediate root factor stays positive across $w$, so the convolution is an invariant probability on the cell of $ws$. For $T_s^2$, $t=0$ returns to the identity cell and each $t\ne0$ gives the nonidentity cell of the rank-one subgroup (two-by-two formula). Hence the finite cell probabilities are products of the simple ones along reduced words and span the convolution algebra supported on $J$, which contains $e$, with $T_i e=eT_i=e$.

For any $x,y$,
\[
\mathcal I=(\mathcal I\cap x^{-1}\mathcal I x)(\mathcal I\cap y\mathcal I y^{-1})\ \Longrightarrow\ T_xT_y=T_{xy},
\]
since then all terms inserted between $x$ and $y$ give the same double coset. In particular $T_{t_\lambda}T_{t_\nu}=T_{t_{\lambda+\nu}}$ for dominant $\lambda,\nu\in P$ by the Iwahori factorization, including for $\lambda\notin Y$. On $Y$ these cell probabilities are units in the ordinary Iwahori algebra by \cite[Lemma 1.7.1 and Remark 1.7.2, p.~4]{HKP}.

Indeed for dominant $\lambda\in Y$, by the factorization and the split unipotent coordinates, the index is
\[
[I_+:t_\lambda I_+t_\lambda^{-1}]=\prod_{\alpha>0}q^{\langle\alpha,\lambda\rangle}=q^{2\langle\rho,\lambda\rangle};
\]
in those coordinates product additive measure is Haar, since multiplication induces successive translations in increasing height.

Thus, for Haar measure giving $\mathcal I$ mass one, $1_{\mathcal It_\lambda\mathcal I}=q^{2\langle\rho,\lambda\rangle}T_{t_\lambda}$, and their $\Theta_\lambda$ is precisely $q^{\langle\rho,\lambda\rangle}T_{t_\lambda}$. Their group and choice of positive Borel are as in Section~\ref{sec:sat}. Every dominant $\lambda$ in $P$ has a positive multiple in $Y$, so its cell probability is also a unit. Define
\[
X^\lambda=q^{\langle\rho,\lambda\rangle}T_{t_\lambda}\quad(\lambda\text{ dominant}),\qquad
\rho=\tfrac12\sum_{\alpha>0}\alpha.
\]
Here $\langle\rho,e_i\rangle=1$ by reflection of the positive roots. Extend by differences to the algebra $\mathcal A=\C[P]$ and write $\mathcal A_0=\C[Y]$.

For a dominant $\lambda$ with $\langle\alpha_i,\lambda\rangle=0$, $T_i$ commutes with $T_{t_\lambda}$. In $T_{t_\lambda}T_i$ the factorization criterion uses the standard chamber, since $n_i^{-1}$ sends lower groups of valuation $\ge1$ into $\mathcal I$. In $T_iT_{t_\lambda}$ use the chamber $s_i\Phi^+$, whose only new negative root is $-\alpha_i$.

Its opposite consists of $\alpha_i$ on which $t_\lambda^{-1}$ acts trivially, and negative roots on which the inverse translation improves or maintains valuation. For $\lambda=\omega_i$, take $b=n_i^{-1}t_\lambda$. The same two applications give
\[
T_i T_b=T_{t_\lambda},\qquad
 T_{t_\lambda} T_b=T_{t_{\lambda+s_i\lambda}} T_i.
\]
In the first use $s_i\Phi^+$. On the opposite side $b^{-1}=t_\lambda^{-1}n_i$ sends $\alpha_i$ at valuation zero to $-\alpha_i$ at valuation one and the remaining negative roots to negative roots of valuation at least one. In the second use the standard chamber. The exceptional root $-\alpha_i$ at valuation one goes to $\alpha_i$ at valuation zero. Here $\lambda+s_i\lambda=2\lambda-\beta_i$ is dominant on the wall, and $n_i^{-1}$ represents the same coset as $n_i$.

Apply the quadratic identity to $T_i^2T_b$, multiply by $T_{t_\lambda}$ on the left, then normalize and cancel $X^\lambda$. Since $\langle\rho,\beta_i\rangle=1$, the result is
\[
T_i X^\lambda=X^{s_i\lambda}T_i+(1-u)X^\lambda .
\]
Together with the wall case this gives
\[
T_i p=s_i(p) T_i+(1-u)\frac{p-s_i(p)}{1-y_i},\qquad y_i=X^{-\beta_i}.
\]
The quotient is a Laurent polynomial ($1-y_i\mid1-y_i^m$) and satisfies the twisted product rule, so the identity extends from generators to products and inverses, and preserves $\mathcal A_0$. On this subalgebra the identity is Bernstein's relation \cite[(1.15.2), p.~9]{HKP} with their simple operator equal to $qT_i$.

The ordinary algebra is spanned by $\mathcal A_0 T_w$, $w\in W$, by \cite[Lemma 1.7.1, p.~4]{HKP}. The extended subalgebra generated by $\mathcal A$ and the finite generators is spanned by $\mathcal A T_w$ by commuting translations to the left.
The map $p\mapsto pe$ is injective. For $p\in\mathcal A_0$ evaluate on the right $J$-invariant plane waves $f_g$ with
\[
f_g(nt_\nu k)=q^{-\langle\rho,\nu\rangle}g^\nu\quad(n\in U^+,\ k\in J,\ \nu\in Y).
\]
For dominant $\lambda\in Y$, $(X^\lambda f_g)(t_\nu)=q^{\langle\rho,\lambda\rangle}f_g(t_{\nu+\lambda})$ by the same upper orbit argument. The formula applies to every left $U^+$-invariant function on right $\mathcal I$ cosets and hence to inverse operators by first applying it to $(X^\lambda)^{-1} f_g$. At the identity $(pe f_g)(1)=p(g)$, which separates Laurent polynomials.

In the extended algebra treat each degree in $P/Y$ separately, as the supports are disjoint, and multiply by a Laurent unit of the opposite degree to reduce to $\mathcal A_0$.

\subsubsection{The two directions of spherical detection}

\sectionopening{Here we prove the two implications between spherical occurrence and occurrence of the translation characters used in Section~\ref{sec:finish}.}

On $\mathcal A e$ the formula for $T_i$ becomes
\[
T_i(pe)=\left[p+(y_i-u)\frac{p-s_i(p)}{1-y_i}\right]e.
\]
Hence $e\mathcal H_0e=\mathcal A_0^W e$ for the ordinary Iwahori algebra $\mathcal H_0$: an element of the left side lies in $\mathcal A_0e$ (spanning) and is fixed by each $T_i$, hence $W$-invariant by injectivity; conversely an invariant polynomial commutes with every $T_i$, hence with $e$. So the spherical operators commute, and the normalized spherical mean $eT_xe$ acts at $g$ by the average of $f_g$ over $JxJ/J$ (evaluate the last calculation at the identity).

Such evaluations distinguish Weyl orbits: for disjoint orbits $O_0,O_1$, products of coordinate differences interpolate on $O_0\cup O_1$, and the $W$-average of a polynomial equal to $0$ on $O_0$ and $1$ on $O_1$ is a separating invariant. In particular the spherical eigenvalues are continuous functions of $g$.

Let $v\ne0$, $ev=v$, have exact simultaneous spherical eigenvalues, so each invariant polynomial acts on $v$ by a scalar. Then $\dim\mathcal A_0v<\infty$, since each generator and inverse $p$ satisfies $\prod_{w\in W}(Z-wp)=0$, a monic equation with invariant coefficients. Consider the ideals
\[
\mathfrak b=\{p:pv=0\}\subset\mathfrak a=\{p:erpv=0\ \forall r\in\mathcal A_0\}.
\]
The second is proper since $ev=v$. Applying $e(T_i-1)$ to $(1-y_i)p e$ gives
\[
e(y_i-u)(p+y_i^{-1}s_i p)e=0.
\]
For $p\in\mathfrak a$ this identity with $rp$ ($r\in\mathcal A_0$ arbitrary) in place of $p$ gives $(y_i-u)s_i p\in\mathfrak a$. The quotient $\mathcal A_0/\mathfrak a$ is finite-dimensional, nonzero and commutative, so it has a character (simultaneous triangularization of its multiplication maps), which is evaluation at a torus point $\chi$ with the prescribed spherical tuple: for invariant $p$ with $pv=\lambda_p v$, $p-\lambda_p\in\mathfrak b\subset\mathfrak a$, so $p(\chi)=\lambda_p$. If $|\chi_i|<1$ then $y_i(\chi)\ne u$, so $s_i\chi$ also annihilates $\mathfrak a$. For $\lambda\in\Gamma$ maximize $|\chi^\lambda|$ over the finitely many such characters; a reflection in such a coordinate increases it strictly, so a maximizer is dominant.

The character $\chi$ occurs on $\mathcal A_0v\simeq\mathcal A_0/\mathfrak b$: evaluation at $\chi$ is a one-dimensional quotient; in the decomposition into generalized eigenspaces of the commuting generators, every summand with some eigenvalue $\ne p(\chi)$ maps to zero there, so the $\chi$-summand is nonzero, and successive restriction to $\ker(p-p(\chi))$ for the generators $p$ gives a common eigenvector. It is an exact full-Iwahori shift eigenvector, whether the joint spherical eigenvalues are abstract or specified by a plane wave.

For the converse set $\rho^\vee=\sum_i\omega_i=\tfrac12\sum_{\beta>0}\beta$, where $\beta$ ranges over the dual roots. We prove the identity
\[
N=X^{\rho^\vee}\prod_{\beta>0}(1-uX^{-\beta})\ \in\ \mathcal A e\mathcal A,
\]
the right side denoting the linear span. First, the subalgebra generated by $\mathcal A$ and the $T_i$ acts faithfully on $\mathcal A e$. Over the fraction field each $T_i$ acts by a combination of $1,s_i$ with nonzero $s_i$-coefficient, so for $w$ reduced $T_w$ has nonzero $w$-coefficient and all other terms shorter. The automorphisms $w$ of $\mathcal A$ are linearly independent over its fraction field: apply a shortest nonzero relation to $rp$ and subtract $w_0(r)$ times the relation applied to $p$, for one term $w_0$; an $r$ distinguishing two terms gives a shorter relation. Independence, triangularity and spanning give faithfulness.

Write $e$ on this module as $\sum_w c_w w$ with coefficients in the fraction field. Then $\sum c_w=1$ since $e$ fixes $1e$. Applying the last functional identity to arbitrary $p$ gives
\[
c_w w(y_i-u)+c_{ws_i}w(1-u y_i)=0.
\]
As $s_iN/N=(y_i-u)/(1-u y_i)$ by permutation of positive roots other than $\beta_i$, the coefficients are
\[
c_w=\det(w)\,wN/\operatorname{Alt}(N),\qquad
\operatorname{Alt}(N)=\sum_w\det(w)\,wN\ne0.
\]
Nonvanishing also follows from the recurrence and the sum one.

In coordinates $X_i=X^{\omega_i}$ form $F_i=\sum_w X^{w\omega_i}$ and $J_0=\det(X_j\partial_{X_j}F_i)_{ij}$. $J_0$ is alternating (monomial change of variables, invariance of each $F_i$), and its coefficient at $\rho^\vee$ is the nonzero product of the stabilizer sizes of the $\omega_i$: since $\omega_i-w\omega_i$ lies in the positive dual root cone (telescope a reduced word; each initial segment sends the next simple root to a positive root), a term of weight $\rho^\vee$ requires each chosen translate of $\omega_i$ to equal $\omega_i$.

All weights of $J_0$ and of $\operatorname{Alt}(N)$ are $\le\rho^\vee$ in dominance order (for $\operatorname{Alt}(N)$ they are signed half sums of the positive dual roots). By alternation a weight with nonzero coefficient has a regular dominant orbit representative $\mu$, and $\mu\ge\rho^\vee$ in fundamental coordinates. Then $\mu=\rho^\vee$, since the nonzero dominant vector $\mu-\rho^\vee$ would lie in the negative root cone, while the sum of positive coroots of the dual system is strictly positive on each simple root and each fundamental weight. Thus $\operatorname{Alt}(N)=cJ_0$, $c\ne0$.

Using a second set of variables $Z_j$, write
\[
F_i(X)-F_i(Z)=\sum_j b_{ij}(X,Z)(X_j/Z_j-1)
\]
by telescoping one coordinate at a time, with Laurent polynomial coefficients and $b_{ij}(X,X)=X_j\partial_{X_j} F_i$. Then $K(X,Z)=\det(b_{ij})$ satisfies
\[
K(X,X)=J_0,\qquad K(X,wX)=0\quad(w\ne1),
\]
the latter since $(X_j/(wX_j)-1)_j\ne0$ lies in the nullspace. Write $K=\sum_r a_r\otimes b_r$.

On $\mathcal A e$, the operator $\sum_r a_r e b_r$ is multiplication by $c_1 J_0=N/c$. Faithfulness proves the claimed identity.

Now suppose $v$ is a full $\mathcal I$-fixed exact shift eigenvector at dominant $\chi$. The translations in $Y$ act by $\chi$ by taking differences. Embed the original representation into the direct sum of its $P/Y$ conjugates by induction to the extended group. Explicitly take functions $F$ on the extended group with $F(hg)=\pi(h)F(g)$ for $h$ in the original group and use right translation.

The initial vector is supported on the identity coset and has value $v$ at the identity. Every $\beta>0$ is a positive integral combination of the $\beta_i$, so $|\chi^{-\beta}|\le1$ and
\[
(X^{-\rho^\vee}N)(\chi)=\prod_{\beta>0}(1-u\chi^{-\beta})\ne0\qquad(0<u<1).
\]
Thus $e b_r v\ne0$ for some $r$. Every invariant in $\mathcal A_0^W$ commutes with $e,b_r$, giving this vector the prescribed spherical eigenvalues. Taking a nonzero sector gives the result for a conjugate of the original representation.

For the adelic quotient this conjugation can be removed. For rational $z$ the diagonal conjugation just constructed is rational and continuous on the adeles, with multipliers and inverses integral almost everywhere. Choose the uniformizer itself in $E$ by taking $z\in\mathfrak p_v\setminus\mathfrak p_v^2$. Conjugation by the corresponding adjoint rational torus element preserves the rational subgroup and induces an isometry of the quotient $L^2$ space.

It pushes probability forward to an invariant probability, hence to itself, so the spherical eigenvalues of the conjugate occur in the original representation. This step uses the absence of imposed level away from $v$.
\subsubsection{Uniformly continuous approximate eigenvectors}

\sectionopening{Here we obtain uniformly continuous approximate eigenvectors for the analysis of escape in Section~\ref{sec:escape}.}

On $J$-fixed vectors the spherical sums in the spectral condition differ from the spherical means by fixed finite positive coset counts, which do not affect simultaneous approximation on finite lists. Projection of representatives to $J$-invariants is valid since averaging a measurable representative over compact $J$ gives an invariant one after setting it to zero where the integral fails, an invariant null set by Fubini.

The operators $H_x=e\pi(x)e$ on this space depend only on $JxJ$, so (second countability, openness) they form a countable commuting family closed under adjoints, with compact joint approximate spectrum as above. Pulling back by plane-wave evaluation yields a closed Weyl-invariant set of parameters.

For unit vectors approximating the shifts, work with bounded sequences modulo norm-null sequences. A class fixed by a compact open subgroup projection may be represented by pointwise fixed sequences by applying that projection. The union of the spaces of sequences fixed pointwise by one common compact open subgroup, modulo null sequences, is a smooth local module.

Finite coset averages act on it, and the preceding algebraic identities hold there termwise. A full shift approximate eigenvector sequence $(v_j)$ at dominant $\chi$ gives a nonzero $\mathcal I$-fixed class, since a nonzero eigenvalue forces $\|v_j-E_{\mathcal I}v_j\|\to0$. The algebraic converse gives a nonzero spherical class in a conjugate representation; untwisting and normalizing along a subsequence with norms bounded below gives spherical occurrence.

Conversely, fix a finite list of spherical means, a tolerance, and an approximate eigenvalue tuple $z$. Take an almost eigenvector in the $J$-fixed space for that list, as accurate as desired, and let the self-adjoint contraction $P$ be convolution away from $v$ by a symmetric compactly supported continuous probability so close to the identity that this vector is also approximately $P$-fixed; $P$ commutes with all spherical operators. The positive operator
\[
B=\sum_{\text{list}}(H_x-z_x)^*(H_x-z_x)+(P-1)^2
\]
has Rayleigh infimum $b$ as small as desired. As $B-b\ge0$ and $\|(B-b)v\|^2\le\|B-b\|\langle v,(B-b)v\rangle$, $b$ is an approximate eigenvalue of $B$; by the joint lemma extend it to a simultaneous approximate eigenvalue $(a,z')$ of $P$ and every spherical operator. Then
\[
|a-1|^2+\sum_{\rm list}|z'_x-z_x|^2=b,
\]
so $a\ne0$ and $z'$ is as close to $z$ on the list as desired.

The realizing unit sequence $(v_j)$ is uniformly continuous away from $v$: $\|v_j-a^{-1}Pv_j\|\to0$, translates of the compact continuous kernel of $P$ converge to it in $L^1$, and finitely many initial terms are handled by strong continuity. Uniform continuity at $v$ follows from $J$-invariance.

Pass to a nonzero sequence class. The spherical-to-shift construction gives a dominant $\chi$ evaluating to $z'$ and a nonzero full shift eigenclass. Its representatives can be taken uniformly continuous, since the construction uses only finite linear combinations of local double-coset operations on the original $J$-fixed sequence, which preserve uniform continuity.

Normalize along a subsequence as before. The full shift at $d\mu$ equals the modified shift at $\mu$ on these $\mathcal I$-fixed sequences, so the same $\chi$ gives occurrences of $\chi^d$ for every modified choice.

These dominant $\chi$ lie in a compact subset of the torus: for fixed $\lambda\in\Gamma$ with all $\lambda_i>0$ (e.g.\ the sum of positive coroots), $|\chi_i|\ge1$ and, by contraction, $|\chi^\lambda|\le q^{\sum_i\lambda_i}$. In rank zero the torus is a singleton. Approximate $z$ on increasing lists with tolerances tending to zero and extract a convergent subsequence.

Its limit evaluates to $z$; hence, if $z$ comes from $g$, it is a Weyl translate of $g$. Thus for any given $(S,\varpi,d)$ a Weyl translate of $g$ is a limit of dominant $\chi$ with $\chi^d$ occurring for these shifts. Conversely an occurrence at dominant $\chi$ for the full choice implies spherical occurrence at $\chi$.

\paragraph{The constant character.} For $\chi_i=q^d$ the exact shift eigenspace on the original adelic quotient consists of constants. Indeed for strictly dominant $\lambda$, $C_{a_\lambda}^{\mathcal I_S}v=v$ implies $\pi(a_\lambda)v=v$ (equality in orthogonal projection); powers of $a_\lambda^{\pm1}$ contract every root parameter into $\mathcal I_S$, so all local root subgroups fix $v$, and so does $G(E_v)$ by generation.
The density argument in Section~\ref{sec:noncusp} applies unchanged. In the approximation away from $v$, each root group is additive. Finite products of single-place root elements are dense by local generation, which uses that $G$ is in the Chevalley (simply connected) case of Section~\ref{sec:question}, so $G(E)$ has dense projection off $v$. An invariant function is independent of its $v$ coordinate and invariant under this dense projection, hence constant almost everywhere. The constant line reduces the shifts since it is fixed under the group and its adjoints.

\subsection{Reduction and escape to a parabolic quotient}\label{sec:escape}

\sectionopening{In this subsection, we show how an escaping sequence for the translations of Section~\ref{sec:kat} gives a spectral problem on a proper Levi subgroup.}

Let $G$ be Chevalley, and use the notation of Proposition~\ref{prop:genlevi} separately for each omitted node $i$. Write $P_i=N_i L_i$ with $L_i=TM_i$, where $T$ is the full torus. In fact
\[
                 L_i=M_i\rtimes c_i(\mathbf G_m).
\]
The complementary torus normalizes $M_i$ by the generator formulas and has trivial intersection with it by Bruhat uniqueness. A toral element of $M_i$ has Weyl term one in $G$, hence lies in the subsystem Borel and has trivial unipotent factor. All groups here may be taken in the matrix models of Section~\ref{sec:haar}.

\begin{theorem}[Escape to a proper Levi]\label{th:escape}
For the shifts of Section~\ref{sec:kat}, suppose $\chi$ escapes. There are an omitted node $i$ and a Weyl element $w_0$ with $w_0\alpha_j>0$ for $j\ne i$ such that, on putting $\eta^\mu=\chi^{w_0\mu}$,
\[
         x_\eta\in\sum_{j\ne i}\R\alpha_j
 \quad\text{and}\quad
          (\eta_j)_{j\ne i}\ \text{occurs on }M_i
\]
with the same $S,\varpi,d$, including uniform continuity of the unit sequence.
\end{theorem}
In rank zero there is nothing to show: the Hilbert space has dimension one and no weakly null unit sequence.

\subsubsection{Heights of rational flags}

\sectionopening{Here we define heights by the determinant lines of the unipotent radicals and establish their transformation laws for Section~\ref{sec:cut}.}

Write $\omega_i$ for the fundamental weight dual to $c_i$. Put $\mathfrak n_i=\operatorname{Lie}N_i$, and inside the exterior power of the matrix algebra take a nonzero rational vector
$e_i^*\in\det \mathfrak n_i$. Use the exterior power of conjugation. Its line has weight
\[
     \gamma_i=\sum_{\beta\in\Phi(N_i)}\beta=b_i\omega_i,\qquad b_i>0 .
\]
Indeed $\gamma_i$, the difference of the full and subsystem sums of positive roots, is invariant under the subsystem reflections, and $\langle\gamma_i,c_i\rangle\ge2$ by the off-diagonal signs. The upper unipotent fixes $e_i^*$ (it acts unipotently on $\mathfrak n_i$), $M_i$ fixes it by generation, and the stabilizer of the line is precisely $P_i$.

For the last claim: a Bruhat element with Weyl term $w$ carries $e_i^*$ to a vector with nonzero component of weight $w\gamma_i$, all other weights exceeding it by sums of positive roots. $\operatorname{Stab}_W(\omega_i)$ is the subsystem Weyl group: for a reduced word, telescoping writes $\omega_i-w\omega_i$ as a sum of positive roots, one for each occurrence of $s_i$.

Indeed if a reduced product $us_j$ had $u\alpha_j<0$, reading $u$ from right to left would give a first switch from positive to negative, say $u=a s_k b$ with $b\alpha_j=\alpha_k$. Then $s_k b=b s_j$ would cancel two letters. In particular if $w$ is outside this subgroup the first such root has coefficient one at $\alpha_i$. These facts prove the assertion by Bruhat decomposition.

The product description of $P_i$ is therefore closed and rational, with the integral restricted products as in Section~\ref{sec:maxlevi}. In particular $P_i(F)\cap K=N_i(\OO)L_i(\OO)$ where $L_i(\OO)=K_{M_i}c_i(\OO^\times)$, since one can first move $c_i(t)$ to the left, read its valuation off the cell index of Section~\ref{sec:maxlevi}, and then strip off this factor of valuation zero.

Let $K_{\rm all}$ have the integral factors at finite places and the compact isometries in $G$ of the positive form at infinity. First make distinct weight spaces orthogonal by deleting the other blocks of the form in \eqref{eq:matrix}. Adjointness persists by the shifts and each retained block is positive. Over $\C$ use the resulting Hermitian form.

At infinity the rank-one compact rotations act isometrically since the two root operators are adjoints and the coroot operators are self-adjoint. Indeed the corresponding $\mathfrak{so}_2$ or $\mathfrak{su}_2$ acts by skew-adjoint matrices, and rotations generate the compact rank-one groups by diagonalization over $\C$ or the real rotation formula.

The rank-one triangular decomposition, now by ordinary orthogonal or unitary elimination, gives Iwasawa at infinity by the proof in Section~\ref{sec:sat}. Thus adelically $g=k t u$, $k\in K_{\rm all}$, $t\in T(\A)$, $u\in U(\A)$.

Use the maximum entry norm in exterior matrix coordinates at finite places and the exterior norm from the induced Hilbert--Schmidt norm at infinity, squared at complex places. These sizes are $K_{\rm all}$-invariant and the weight projections do not increase them. Normalize by the size of $e_i^*$ locally. Define
\[
  h_i(g)=-b_i^{-1}\log\prod_a\frac{\|g_a e_i^*\|_a}{\|e_i^*\|_a},
   \quad h_i(k t u)=-\log|\omega_i(t)|_{\A},
   \qquad H_i(x)=\sup_{gG(E)=x} h_i(g).
\]
Here $a$ runs over all places of $E$, without averaging. For $F/E$ with the same norms on rational entries, $|\cdot|_{w}=|\cdot|_a^{[F_w:E_a]}$ on $E$ for $w\mid a$, and $\sum_{w\mid a}[F_w:E_a]=[F:E]$, so the height of an extended representative is multiplied by $[F:E]$.

For $p\in P_i(\A)$, $h_i(gp)=h_i(g)+h_i(p)$, with $h_i(p)=0$ on $N_i(\A)$ and on $P_i(E)$ (product formula). Each supremum is finite: $\prod_a\|\xi\|_a\ge c_0>0$ for rational $\xi\ne0$ (product formula for one nonzero entry), and a fixed $g$ lowers this bound by at most a finite factor.

For $c$ in a compact set, $\sup_{g,i}|h_i(cg)-h_i(g)|<\infty$ (bounds on the matrices and inverses), and this tends to zero as the compact neighborhoods shrink to $1$. Hence $H_i$ is continuous on the quotient, with the same bounded increments.

\subsubsection{An elementary reduction estimate}

\sectionopening{Here we obtain a reduction estimate for the adelic quotient of Section~\ref{sec:haar} in terms of the simple roots.}

Every class has a representative of the form
\begin{equation}\label{eq:reduce}
             g=z t_s,\qquad z\in Z,\quad s_i\ge0,\qquad
     h(t_s)=A^{-1}s .
\end{equation}
Here $Z$ is a fixed compact set and $s\mapsto t_s$ is a homomorphism using only archimedean components, with
$\omega_i(t_s)_a=\exp(-(A^{-1}s)_i/[E:\Q])$ at every infinite place. In particular a root with positive coefficient at $i$ and all other coefficients nonnegative contracts at every infinite place as $s_i\to\infty$.

We use two consequences of the compactness of $\A/E$. Put $D=[E:\Q]$. The quotient $\A/E$ has finite covolume $c_E>0$ (clear finite denominators, use the Chinese remainder theorem and a fundamental parallelepiped at infinity), so a measurable set in $\A^r$ of volume $>c_E^r$ contains $x\ne x'$ with $x-x'\in E^r$, since its count on fibres integrates to its volume. Apply this to the inverse image under $B\in\GL_r(\A)$ of the integral boxes at finite places and archimedean boxes of ordinary unsquared radius $C|\det B|_\A^{1/(rD)}$. For $C$ sufficiently large independently of $B$, subtraction gives $0\ne v\in E^r$ with
\[
   Bv\text{ integral at finite places},\qquad
   \prod_a\|B_a v\|_{a,\max}\le C'|\det B|_\A^{1/r}.
\]
Here we use the maximum of ordinary local absolute values, squared in the complex case. For $r=1$ and an idèle of norm one, the adjusted idèle is integral at finite places and bounded at infinity. Its product of sizes is one, so all infinite sizes are bounded below as well and the finite valuations are bounded and supported at a fixed finite set. This gives compact representatives for norm-one idèles modulo $E^\times$.

In a given class choose $g=k t u$ with $\sum_j h_j(g)\ge\sup\sum_jh_j-1$ (supremum over the class) and put $s=Ah(g)$. We claim $s_i\ge-C_0$ for all $i$, with $C_0$ uniform. Decompose $u$ into a product of the other positive roots followed by $x_i(c)$. The first factor is normalized by the simple rank-one group and fixes $e_i^*$. On that group the line generates the highest-weight string of weight $b_i$.

Explicitly for the raising and lowering operators $e,f$, the independent vectors $f^j e_i^*/j!$, $0\le j\le b_i$, have the usual string coefficients of Section~\ref{sec:lie}. These identify the action with $\operatorname{Sym}^{b_i}$ of the standard two-dimensional action, mapping the first pure power to $e_i^*$. The map is rational, and the group action follows by exponentiating both root operators.

All its local norm comparison constants have bounded product since its coefficients are integral outside finitely many places.

Complete a first column $(x,y)^{\mathsf t}\in E^2\setminus\{0\}$ to $\sigma\in\SL_2(E)$ in that simple group. The vector $t u\sigma e_i^*$ is $\gamma_i(t)$ times the image of the pure power of
\[
                   (x+cy,\ \alpha_i(t)^{-1}y)^t .
\]
Indeed the other positive factors act trivially on the entire string by normalization, and the weights along it are $\gamma_i-j\alpha_i$. The heights at the nodes other than $i$ are unchanged by $\sigma$. The preceding box argument in dimension two gives a column for which
\[
                  h_i(g\sigma)-h_i(g)\ge -C_1-\tfrac12 s_i .
\]
The determinant of the two-dimensional map has adelic modulus $\exp(s_i)$. By near maximality the left side is $\le1$, so $s_i\ge-2(C_1+1)$.

By the norm-one assertion multiply on the right by a rational torus element to express $t$ as a compact torus factor times $t_s$, adjusting $u$ by conjugation. The coordinates of $u$ may then be made compact modulo $U(E)$, successively in root height as in Section~\ref{sec:maxlevi}. Replacing each negative $s_j$ by zero changes $t_s$ by a compact factor. For the resulting $s\ge0$, $t_s u t_s^{-1}$ lies in a fixed compact set, by the root scalings. This proves \eqref{eq:reduce}.

\subsubsection{A single sheet in the cusp}

\sectionopening{Here we find a region of the parabolic quotient of Section~\ref{sec:extract} that maps injectively to the adelic quotient.}

For each $i$ put
\[
 D_i(g)=\inf_{\substack{u\in N_i(\A)\\ \gamma\in G(E)\setminus P_i(E)}}
                    \big(h_i(g)-h_i(g u\gamma)\big).
\]
$D_i(g)$ depends only on $gN_i(\A)P_i(E)$ (normality, height formula); it is finite, since $u$ may be taken in a compact set modulo $N_i(E)$ and the rational-vector bound then applies uniformly, and continuous by the uniform increment bound, doubled. If $D_i(g)>0$ then $h_i(g)=H_i(gG(E))$, and every representative attaining that height lies in $gP_i(E)$. Thus on $\{D_i>0\}$ the map
\[
                  G(\A)/P_i(E)\longrightarrow G(\A)/G(E)
\]
is injective, and measure preserving for quotient measures from a single Haar measure.

For the representative \eqref{eq:reduce}, uniformly in $s$ and $z$,
\begin{align}
 H_i(gG(E))&=(A^{-1}s)_i+O(1),\label{eq:peakheight}\\
 s_i-O(1)&\le D_i(g)\le s_i+O(1).\label{eq:gapheight}
\end{align}
First remove $z$ with a uniform bound. Write $\gamma\in G(E)$ in a rational Bruhat cell with term $w$. For any $u\in N_i(\A)$ the component of $u\gamma e_i^*$ in weight $w\gamma_i$ is the same nonzero rational vector as for $\gamma e_i^*$. Taking just that component bounds $h_i(t_s u\gamma)$ above by
\[
       (A^{-1}s)_i-b_i^{-1}\sum_j n_j s_j+O(1),
       \qquad \gamma_i-w\gamma_i=\sum_j n_j\alpha_j .
\]
Here $n_j\ge0$, and $n_i\ge b_i$ if $\gamma\notin P_i(E)$, by the reduced-word argument. This proves \eqref{eq:peakheight} and the lower bound in \eqref{eq:gapheight}; the simple reflection representative gives the upper bound. If $D_i(g')$ is large for a representative $g'$, then $g'$ lies in $gP_i(E)$ for the reduced representative $g$: by \eqref{eq:peakheight} their $i$th heights differ by $O(1)$, whereas different sheets differ by $\ge D_i(g')$. Consequently for every quotient point $x$ and node $i$ one can choose a representative with
\begin{equation}\label{eq:deeppeak}
           D_i(g)\ge (AH(x))_i-C_2,\qquad (AH(x))_i\ge-C_2 .
\end{equation}
In particular outside a compact set depending on $R$, some sheet at some node has $D_i>R$.

The unipotent fibres there are small: for every identity neighborhood $V$ in $G(\A)$ there is $R$ such that if $D_i(g)>R$, then
\begin{equation}\label{eq:shrink}
         g N_i(\A)G(E)/G(E)\subset V gG(E)/G(E).
\end{equation}
We can use the reduced representative by the preceding comparison and normality. Choose a product neighborhood small enough after conjugation by any $z\in Z$. Representatives for $N_i(\A)/N_i(E)$ can be chosen in it at the finite places with bounded archimedean parameters. Indeed do this successively in the root coordinates, solving the finite additive congruences by the Chinese remainder theorem and reducing at infinity modulo the remaining fractional ideal.

By \eqref{eq:gapheight}, $s_i\to\infty$ uniformly, and $t_s$ contracts all these bounded archimedean parameters. This proves \eqref{eq:shrink}.

\subsubsection{Cutting and taking a constant term}

\sectionopening{Here we localize an escaping sequence and take a constant term while preserving the approximate eigenvalue equations of Section~\ref{sec:kat}.}

Let $(v_n)$ be a weakly null, uniformly continuous unit sequence for the joint shifts with character $\chi$. We may assume it is $\mathcal I_S$-fixed by projecting and normalizing: one nonzero approximate eigenvalue forces $\|v_n-E_{\mathcal I_S}v_n\|\to0$, and projection preserves uniform continuity by compactness and continuity of conjugation.

Smooth once at the other places by a continuous compactly supported probability so near the identity that each vector changes by $<1/4$ in norm. This commutes with the local shifts. Equivalently the resulting functions $f_n$ are convolutions against a fixed continuous compact kernel $a$ on the full group, using Haar probability on $\mathcal I_S$ at $v$.

For every fixed compact $\Omega_0$ in the quotient, $\|f_n1_{\Omega_0}\|_2\to0$, since the continuously varying kernel functions in Section~\ref{sec:match} range there over a compact set in $L^2$, and $v_n$ tends weakly to zero. Also for every $\epsilon>0$ one has
\begin{equation}\label{eq:majorant}
       |f_n(yx)-f_n(x)|\le\epsilon B_n(x)\qquad(y\in V_\epsilon),
       \qquad \sup_n\|B_n\|_2<\infty ,
\end{equation}
with $V_\epsilon$ an identity neighborhood and the same $B_n$ for every $\epsilon$. Indeed bound differences of translates of $a$ by $\epsilon$ times a fixed nonnegative continuous compactly supported function equal to one on a compact neighborhood of its support. Take $B_n$ to be convolution of this function with $|v_n|$, bounded in $L^2$ by its $L^1$ norm times $\|v_n\|_2$. All evaluations use the continuous kernel representatives.

Choose $R_n\to\infty$ so slowly that, along a subsequence and for a fixed $i$, the sheet $\{D_i>2R_n\}$ carries mass bounded below. Indeed for each integer $R$ the union over $i$ of the projected sheets $\{D_i>2R\}$ contains the complement of a compact set, hence carries squared norm $\ge1/4$ for $n\ge n(R)$; use increasing thresholds, sum the masses over the finitely many nodes and pass to one node along a subsequence. Put $N=N_i$, $P=P_i$ and
\[
  X_P=G(\A)/P(E),\qquad Y_P=G(\A)/(N(\A)P(E)).
\]
There is a $G(\A)$-invariant measure on $Y_P$ for which pullback to $X_P$ is isometric. Indeed $N(\A)P(E)$ is closed by discreteness of $L_i(E)$ in $L_i(\A)$, and unimodular since the conjugation determinant on $N$ has absolute product one on rational points. The fibre is $N(\A)/N(E)$ with probability, and the integration formula in Section~\ref{sec:red} applies. Denote the projection onto this pullback by $C$, given by averaging over the fibre.

Take a Lipschitz function $\lambda:\R\to[0,1]$ with $\lambda|_{(-\infty,1]}=0$ and $\lambda|_{[2,\infty)}=1$. Set
\[
        b_n(gP(E))=\lambda(D_i(g)/R_n),\qquad
        F_n=C\big(b_n(gP(E)) f_n(gG(E))\big).
\]
The cutoff is invariant under $\mathcal I_S$ and constant along the fibres. Before averaging the norms are bounded above by injectivity and bounded below by the choice of node. Averaging changes the functions by $o(1)$ in $L^2$, by \eqref{eq:shrink}, \eqref{eq:majorant} and the same injectivity on the support. For a fixed compact set of left translations the change of $b_n$ is $O(R_n^{-1})$.

Wherever either translated or original cutoff is nonzero, the translated and original points both lie on positive sheets for large $n$. Thus displacing the cutoff past a translation changes the function by $O(R_n^{-1})$ in $L^2$, by integrating $|f_n|^2$ on one such sheet. With $J_n f=b_n(f\circ{\rm pr})$ one has $\|J_n\|\le1$, $\|(1-C)J_n f_n\|\le\epsilon\|B_n\|$ eventually, and for any fixed compact set and all sufficiently large $n$ depending on that set, uniformly for $a$ therein,
\[
       \|\pi_{X_P}(a)J_n-J_n\pi(a)\|
       \le \operatorname{Lip}(\lambda)R_n^{-1}\sup_g|D_i(a g)-D_i(g)|.
\]
Since $C$ commutes with translations, this preserves every fixed finite list of shift equations; the same estimate near the identity and uniform continuity of $f_n$ give uniform continuity, a finite initial segment being handled by strong continuity. Normalization gives a uniformly continuous unit sequence on $Y_P$ with character $\chi$.

\subsection{Extracting the smaller-rank parameter}\label{sec:extract}

\sectionopening{In this subsection, we recover a spherical parameter for a group of smaller rank from the parabolic quotient of Section~\ref{sec:escape}.}

Keep the node just chosen, put $M=M_i$, $L=L_i$ and change by inversion to left quotients with right translation. To preserve uniform continuity when extracting a sequence on the smaller adelic quotient, we describe the measure and the local action explicitly.

\subsubsection{Induction at the specified place}

\sectionopening{Here we express the action at the chosen place on the parabolic quotient of Section~\ref{sec:escape} by normalized induction.}

Write $G^v=G(\A^v)$, $L_v=L(E_v)$ and similarly for other groups. Write $\delta_P(l)=|\det(\Ad(l)|_{\mathfrak n_i})|_v$. Consider
\[
        D=N(\A^v)L(E)\backslash (G^v\times L_v).
\]
Here $N(\A^v)$ acts at the away places and $L(E)$ diagonally on the left. First quotient $G^v$ by $N(\A^v)$, using Haar disintegration, and use the product of that quotient measure with $\delta_P(l)^{-1}dl$ on $L_v$. The action of $L(E)$ preserves this product: left translation by $l_0$ on $N(\A^v)\backslash G^v$ scales volumes by the factor
\[
 \prod_{a\ne v}|\det(\Ad(l_0)|_{\mathfrak n_i})|_a^{-1}=\delta_P(l_0)\qquad(l_0\in L(E))
\]
(change of variables on the unipotent fibre; the equality is the product formula), which cancels the local change. Take the quotient by counting measure for $L(E)$, whose action is free and proper: on compact sets use compact lifts and project any translating element in $P(\A^v)$ to $L(\A^v)$; its local component is bounded as well, leaving only finitely many rational elements.

The Levi is unimodular by cancellation of opposite subsystem roots and generation by root groups and the torus. Thus $\int|f(g^v,lh)|^2\,dD=\delta_P(h)\|f\|^2$. On $\mathcal D=L^2(D)$ the right action in the local variable is unitary with normalization
\[
              (\pi_L(h)f)(g^v,l)=\delta_P(h)^{-1/2} f(g^v,lh).
\]
It commutes with the ordinary right action at the other places.

A vector on the inverted $Y_P$ can now be written as a function $F$ of $g\in G(E_v)$ with values in $\mathcal D$, by evaluating the original function at $(g^v,l g)$. It satisfies
\[
          F(n h g)=\delta_P(h)^{1/2}\pi_L(h)F(g),\qquad
          \|F\|^2=\int_J\|F(k)\|_{\mathcal D}^2\,dk
\]
up to a fixed positive normalization of measure. Here $n\in N_v$, $h\in L_v$, and $J$ has probability measure. These statements are understood in the compact model on $J$, with the indicated covariance. Indeed $G(E_v)=P_v J$ by Iwasawa, and local Haar integration is, up to a constant, integration in $n h k$ with $dn\,\delta_P(h)^{-1}dh\,dk$. The first two factors are left Haar on $P_v$ by the conjugation determinant.

Averaging on the right over $J$ reduces both integrals to invariant measures on the transitive $P_v$-space $G(E_v)/J$, giving the formula. More explicitly, first remove $N(\A)$ by this formula and its away counterpart. The resulting space is the quotient of
\[
              \big(N(\A^v)\backslash G^v\big)\times L_v\times J
\]
by the compact group $P_v\cap J$, via $(z,l,k)\mapsto(z,N_v l k)$. The fibres are precisely $(z,l p_L,p^{-1}k)$ for $p\in P_v\cap J$ with Levi projection $p_L$, by Iwasawa and projection to the Levi. This action preserves the displayed product measure since $\delta_P(p_L)=1$ and commutes with diagonal $L(E)$. One may quotient by $L(E)$ first. Indeed an indicator of a fundamental domain for its action giving $D$, extended trivially in $k$, can be averaged over the compact group without changing its integral against a nonnegative invariant function.

Its sum over rational translates stays one. This gives the norm formula on $D\times J$ with the compact invariance imposed, without evaluating an arbitrary square-integrable class along a null slice. The covariance follows by substitution, with right translation in the local argument for the $G(E_v)$-action.

For right $\mathcal I_S$-fixed vectors the values on $J$ are functions on a finite coset set. Choose a right-invariant Borel representative by averaging over $\mathcal I_S$. In the compact model take its constant value on each of the finitely many cosets and extend by the indicated covariance. Then $\|F(k)\|_{\mathcal D}\le[J:\mathcal I_S]^{1/2}\|F\|$ for $k\in J$ after the fixed normalization, and evaluation commutes with the away action.

With $n_w\in J$ a Weyl representative,
\[
P_v\backslash G(E_v)/\mathcal I_S=\{P_vn_w^{-1}\mathcal I_S:\ w\in W,\ w\alpha_j>0\ (j\ne i)\}.
\]
Indeed after Iwasawa reduce $J$ modulo the maximal ideal, whose kernel lies in $\mathcal I_S$. Bruhat cells for the finite parabolic are indexed by $W_M\backslash W$, and right torus units may be moved to the left across the representative.

Left multiplication by the simple rank-one groups of $M$ joins the Borel cells within each left coset, by the two finite length rules of Section~\ref{sec:kat}. The minimal representative of each left coset is $w^{-1}$, obtained by decreasing length on the left as long as possible: if $w$ sends all subsystem simple roots to positive roots, it sends all positive subsystem roots to positive roots, and left multiplication by a reduced subsystem word adds its full length.

This proves minimality and uniqueness. Conjugation by $n_w$ sends the Levi subgroup $\mathcal I_{S,M}$ into $\mathcal I_S$ by the same positivity, the negative cutoff at valuation one, and invariance of the torus subgroup under integer monomial transformations. Thus each value $F(n_w^{-1})$ is $\mathcal I_{S,M}$-fixed for $\pi_L$.

\subsubsection{A triangular calculation over the residue field}

\sectionopening{Here we use a Bruhat cell of minimal length to compute the character induced by the translations of Section~\ref{sec:kat} on the Levi subgroup.}

By finiteness and the norm formula there is a representative $w=w_0$ of smallest length with $\|F_n(n_w^{-1})\|\not\to0$. Pass to a subsequence with this norm bounded below and normalize these values to unit vectors $\phi_n\in\mathcal D$, still uniformly continuous away from $v$.

For a strictly dominant $\mu$ set $\nu=w^{-1}\mu$. Write $U_+$ for the integral upper unipotent. The formula of Section~\ref{sec:kat} gives the shift at $n_w^{-1}$ by averaging
\[
             q^{d\pair{\rho}{\mu}}F_n(n_w^{-1}u a_\mu)
                  \qquad(u\in U_+).
\]
Split the positive roots into $\{\alpha>0:w^{-1}\alpha>0\}$ and the inversion set $\mathcal B=\{\alpha>0:w^{-1}\alpha<0\}$; both are closed under addition whenever the sum is a root. Write $u=u_1 u_2$ with the second factor from $\mathcal B$. The two factors have independent product measures in root coordinates by triangularity.

The first satisfies $n_w^{-1}u_1n_w\in U(E_v)\cap J\subset P_v$. Its Levi component can be nontrivial since $U=N_iU_M$. The other factor leaves on the right of the translation
\[
          b=a_\mu^{-1}u_2 a_\mu,\qquad
          n_w^{-1}u a_\mu=(n_w^{-1}u_1n_w)\,a_\nu n_w^{-1}b .
\]
\begin{lemma}\label{ed:shorter-cell}
With $\mathcal B$ and $b$ as above, the parabolic double coset of $n_w^{-1}b$ has minimal Weyl length $\ell(w)$ if $b$ is integral and strictly smaller length otherwise.
\end{lemma}
\begin{proof}
If $b$ is integral it lies in $\mathcal I^+$, so the double coset is that of $n_w^{-1}$, whose minimality was proved above.

Suppose now that $b$ is nonintegral. Take a reduced word $w^{-1}=s_{j_1}\cdots s_{j_t}$. In multiplying
\[
      n_{j_1}x_{j_1}(z_1)\cdots n_{j_t}x_{j_t}(z_t)
\]
move the simple unipotents to the right across the subsequent representatives. The resulting roots are the inverse suffixes applied to the corresponding simple roots. They enumerate $\mathcal B$ without repetition. Indeed multiplication of a reduced suffix on the left by $s_j$ adds exactly the inverse suffix image of $\alpha_j$ to its inversion set, since a simple reflection changes the sign of just its simple positive root.

Thus the product represents $n_w^{-1}b$ up to a left torus unit, with integral parameters exactly when $b$ is integral. Use here any root order in the integral upper unipotent, with all other parameters zero.

Reduce the word from the right. If $z$ is integral keep the factor $n_jx_j(z)\in J$. If $z$ is nonintegral write this factor as an upper Borel element times an opposite simple element of parameter $\pm z^{-1}$ reducing to the identity, by two-by-two elimination. For example
\[
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}x_j(z)=
 \begin{pmatrix}-z^{-1}&1\\0&-z\end{pmatrix}x_{-j}(z^{-1})
\]
in rank one. For the carried Borel factor $b'$ rewrite the product with the next factor to its left as $(n_kx_k(t))b'=b''n_kx_k(t')$ and carry $b''$ to the left. This is possible because the single simple Bruhat cell is right Borel invariant and has these representatives modulo the left Borel. Continue moving Borel factors left, reducing the newly obtained simple factors in the same fashion.

A nonintegral original list loses at least one reflection, at its rightmost nonintegral entry. After removing the final left Borel, reduction has a product of $<t$ simple cells, hence length $<t$ by the finite length rules. Passage to a parabolic coset can only decrease the minimal length.
\end{proof}

By Lemma~\ref{ed:shorter-cell}, for fixed $\mu$ the contribution of all such cells tends to zero in norm. Indeed the argument of $F_n$ ranges over a compact set, hence over finitely many right $\mathcal I_S$ cosets, and each value is obtained by a fixed bounded operator from a shorter value.

The integral case is an event in $u_2$ alone, of probability $q^{-d\sum_{\alpha\in\mathcal B}\pair{\alpha}{\mu}}$ (root coordinates). On this event the projection of $n_w^{-1}u_1 n_w$ to $M_v$ is uniform in the integral upper unipotent of $M_v$. Indeed all positive Levi roots occur, and conjugation acts by unit multiples on parameters.

The remaining roots project trivially. Write $\rho_M$ for the half sum of positive subsystem roots in the full lattice tensored with $\R$. The scalar left after induction is
\[
 q^{d\pair{\rho}{\mu}-d\sum_{\alpha\in\mathcal B}\pair{\alpha}{\mu}}
                       \delta_P(a_\nu)^{1/2}
       =q^{d\pair{\rho_M}{\nu}}.
\]
This uses $w\rho=\rho-\sum_{\alpha\in\mathcal B}\alpha$ and the determinant on $N_v$.

For every $\nu$ weakly dominant on the subsystem define on $\mathcal I_{S,M}$-fixed vectors
\[
    V_\nu=q^{d\pair{\rho_M}{\nu}}\,
                E_{\mathcal I_{S,M}}\pi_L(a_\nu)E_{\mathcal I_{S,M}} .
\]
The contraction argument of Section~\ref{sec:kat} applies verbatim to these torus elements and gives both the upper average just computed and $V_{\nu+\nu'}=V_\nu V_{\nu'}$. Thus
\[
              \|V_\nu\phi_n-\eta^\nu\phi_n\|\longrightarrow0,
                     \qquad\eta^\nu=\chi^{w\nu}
\]
first for $w\nu$ strictly dominant (then $\nu$ is strictly subsystem dominant by the choice of $w$). For general weakly subsystem dominant $\nu$ choose $\nu'$ with $w\nu'$ and $w(\nu+\nu')$ strictly dominant; subtract the two equations using $V_{\nu+\nu'}=V_\nu V_{\nu'}$ and divide by $\eta^{\nu'}\ne0$.

For the central cocharacter $\lambda$ of Section~\ref{sec:maxlevi}, $V_\lambda$ is unitary ($a_\lambda$ centralizes the subgroup and $\pair{\rho_M}{\lambda}=0$), so $|\eta^\lambda|=1$. The annihilator of $\lambda$ in the real weight space is $\sum_{j\ne i}\R\alpha_j$, giving the first assertion of Theorem~\ref{th:escape}. For $\nu$ in the subsystem coroot lattice these operators are the subsystem shifts in the representation $\pi_L|_{M_v}$.

\subsubsection{Passing to a genuine adelic Levi quotient}

\sectionopening{Here we pass to the adelic quotient of the derived Levi subgroup and retain the uniform continuity needed in Section~\ref{sec:finish}.}

We describe $\mathcal D$ as a space of fibres carrying the usual right action of $M_v$ on
\[
                  \mathcal M=L^2(M(E)\backslash M(\A)).
\]
The description must control changes in the fibre at the away places. Put $R=NM$ and
\[
        B_0=(R(\A^v)\backslash G^v)\times E_v^\times .
\]
The second coordinate is the quotient $L_v/M_v$ via $c_i$. The group $E^\times$ acts diagonally by $c_i$ on the first space and by multiplication on the second. Its action is free (already at the local coordinate) and proper: for translations between compact sets, lift on the first space to compact subsets of $G^v$ and take the quotient $P(\A^v)/R(\A^v)$ of the resulting bounded parabolic elements; together with the local component this puts the rational multipliers in a compact idelic set.

Choose a Borel system of representatives $(g_0^v,t_0)$ over $B=E^\times\backslash B_0$, with $g_0^v$ an actual lift. It can be chosen with the following properties.
\begin{enumerate}
\item $t_0$ has a lift $l_0\in L_v$ centralizing $M_v$.
\item $g_0^v$ is an archimedean element centralizing $M(\A^v)$ times an element in a fixed compact set.
\end{enumerate}
Indeed away Iwasawa writes the first coordinate as $R(\A^v)c_i(t^v)k^v$ with $k^v$ compact. Combine $t^v$ with the second coordinate into an idèle. Remove its norm at infinity by an archimedean one-parameter group in $\lambda$, whose projection is the $m$th power, $m=\lambda_i>0$. The norm-one idèle argument now permits a rational multiplier making the remainder compact.

Finally, by density of $E^\times$ in $E_v^\times$ a finite list of further rational multipliers suffices on this compact set to put $t_0$ in a compact open neighborhood of $1$ consisting of $m$th powers. For example $\ord(t_0-1)>2\ord(m)$ suffices by the same Newton iteration as in Lemma~\ref{lem:fields}. Take $l_0=\lambda(a)$ with $a^m=t_0$. This proves both properties, since changes of the first lift by $M(\A^v)$ do not change its class.

All choices can be made Borel. For the nonunique factorizations the parameter spaces just described are countable unions of compact metric spaces with continuous maps into Hausdorff quotient spaces. On the first compact piece whose image contains the point, nested finite covers by closed sets of decreasing diameter select a point of its fibre measurably.

With these representatives the points of $D$ above a base point are precisely
\[
          (m^v g_0^v,\ l_0 m_v),\qquad
                    (m^v,m_v)\in M(E)\backslash M(\A).
\]
Indeed quotienting by $E^\times$ leaves the diagonal rational $M(E)$ and the away unipotent. At $v$ the choice of the central lift is essential to have the same rational $M$-action in these coordinates. Under this parametrization the measure is a base measure times the invariant probability on the displayed fibre. To see this, quotient by $N(\A^v)$ first and integrate along $R(\A^v)$ by the nested unimodular quotient formula.

The remaining inner measure is Haar on $M(\A^v)$. Similarly integrate $L_v$ with its indicated density along $M_v$, on which the density factor is constant. In fact $\delta_P|_{M_v}=1$ by root generation and $\delta_P(c_i(t))=|t|_v^{b_i}$. The base density before quotienting is proportional to $d(R(\A^v)g^v)\, |t|_v^{-b_i}d^\times t$. Restrict to the chosen domain for $E^\times$ and then to a domain for diagonal $M(E)$ in the inner integral.

The resulting measure is $\sigma$-finite (exhaust the chosen domain by measurable pieces in compact subsets of $B_0$). The inner finite measure is a fixed multiple of probability by Section~\ref{sec:haar}. In particular $M_v$ acts by ordinary right translation in the fibre. For $a^v\in M(\A^v)$ right translation in the fibre amounts at that base point to right translation of the away argument by $(g_0^v)^{-1}a^v g_0^v$, uniformly close to one as $a^v\to1$ by the second property.

Indeed write $g_0^v=z c$ with $z$ archimedean centralizing $M(\A^v)$ and $c$ in the fixed compact set $C$. Then $(g_0^v)^{-1}a^vg_0^v=c^{-1}a^vc\to1$ as $a^v\to1$, uniformly in $c\in C$ by compactness and continuity of multiplication. This bounds the group displacement independently of the base point; a common estimate on normalized vectors requires smoothing and a choice of fibres.

By uniform continuity choose a compactly supported continuous probability density $a=a_\infty\otimes\one_K/\vol(K)$ on $G^v$, with $K$ compact open in its finite part, so that smoothing changes each $\phi_n$ by less than $1/4$ in norm. Divide the smoothed vectors by their norms to get $p_n$. Smoothing commutes with $\pi_L$ and the normalization contributes at most $4/3$, so the limiting shift equations persist. For a fixed compact neighbourhood $Q$ of the support put
\[
     B_n(x)=\tfrac43\int_Q|\phi_n(xy)|\,dy,
            \qquad \|B_n\|_2\le\tfrac43\vol(Q)
\]
by invariance and the integral triangle inequality. Fubini on a countable exhaustion gives a conull set of local integrability along the away action. The set is invariant under every away translation by translating compact sets. Use the integral representatives there and zero elsewhere. Right translation by $h$ replaces $a(y)$ by $a(h^{-1}y)$, so $p_n$ is pointwise right $K$-invariant and, simultaneously for all sufficiently small $h$,
\[
               |p_n(xh)-p_n(x)|\le\epsilon B_n(x).
\]
Indeed both kernels are supported in $Q$ and their uniform difference is arbitrarily small. By compactness choose one open compact $K_M^v$ of the away finite part of $M$ with $c_f^{-1} K_M^v c_f\subset K$ for every finite component $c_f$ of $c\in C$. Each fibre already has this common finite level. The uniform conjugation estimate transports the pointwise majorant to the away $M$ variable in every fibre up to null sets.

Write $p_{n,b},B_{n,b}$ for the functions on the fibre at $b\in B$. Take increasing finite lists of subsystem shifts exhausting them, and a subsequence for which the global sum of squared residuals for the $n$th list is $\epsilon_n^2\to0$. The residual identities pass to the fibres by the local right action and the finite coset sums on fixed vectors.

On the base use probability density $\|p_{n,b}\|^2$ relative to its measure. With $r_{n,b}$ the fibre sum of squared residuals,
\[
 \mathbb E\big[r_{n,b}/\|p_{n,b}\|^2\big]\le\epsilon_n^2,\qquad
 \sup_n\mathbb E\big[\|B_{n,b}\|^2/\|p_{n,b}\|^2\big]<\infty .
\]
By Markov's inequality choose a fibre of positive vector norm where the former ratio is at most $4\epsilon_n^2$ and the latter uniformly bounded, also satisfying all the almost-everywhere assertions for countably many tolerances.

For zero expectation impose zero residual. With $A=\sup_n\|B_n\|_2^2$, the two exceptional sets, for the bounds $4\epsilon_n^2$ and $4A$ respectively, have probability at most $1/4$ each. The normalized fibre displacements are then bounded by $2\sqrt A\,\epsilon$ at the away places for the neighbourhood corresponding to $\epsilon$. The normalized fibre vectors are uniformly continuous there, and at $v$ by $\mathcal I_{S,M}$-invariance.

Invariance can first be taken on a countable dense subset of this compact group, then extended by continuity of translation. These normalized fibre vectors satisfy the required approximate equations on $\mathcal M$. Inversion carries these vectors back to the original quotient by $U\phi(gM(E))=\phi(M(E)g^{-1})$. It preserves invariant probability and satisfies $UR_h=\pi(h)U$ for right translation $R_h$ and the original left action, leaving the shift character unchanged. This completes the proof of Theorem~\ref{th:escape}.\hfill$\square$

\subsection{An exact cutoff for matched pairs}\label{sec:cut}

\sectionopening{In this subsection, we construct a smooth truncation with identical values on the matched pairs of Section~\ref{sec:match}.}

We show how to meet the height requirement of Section~\ref{sec:match} under a more concrete restriction on the matching. For the convenient extension $F/E$ take $H$ to be the heights of Section~\ref{sec:escape} on the upper quotient. Use the same rational weight vectors, rational form and matrix model over both fields. The compact group at infinity is compatible with the cyclic action, since complex conjugation preserves the sizes. Here we return to the left action on right cosets and use $A$ for the Cartan matrix in height formulas.

\subsubsection{Sublevel sets and short translations}

\sectionopening{Here we bound the number of compact translates covering a height sublevel set and control the change in the heights of Section~\ref{sec:escape} under translation (Lemma~\ref{ed:height-cover}).}

\begin{lemma}\label{ed:height-cover}
The sets $\|H(x)\|_\infty\le T$, $T\ge1$, are compact and covered by polynomially many sets $Z_1 y$ for one compact set of group elements $Z_1$. The same assertion holds for their inverse images on the principal lower quotient.
\end{lemma}
\begin{proof}
By \eqref{eq:peakheight}, $s_i=O(T+1)$; use \eqref{eq:reduce} and unit boxes in $s$. For the restriction to the principal lower quotient the same argument applies since
\[
                 H_i(j(x))\ \ge\ [F:E]\,H_{E,i}(x).
\]
Indeed each rational representative downstairs extends, and its logarithmic height is multiplied by $[F:E]$ (local degree formula). Moreover $H_{E,i}\ge-O(1)$ by \eqref{eq:peakheight}, since $A^{-1}\ge0$ entrywise: if $Ax\ge0$ and $x=x_+-x_-$ (positive and negative parts), then with $D$ the symmetrizer $0\le x_-^{\mathsf t} DAx\le-x_-^{\mathsf t} DAx_-$, so $x_-=0$.
\end{proof}

Call a translation $a$ short with bound $C$ if $\sup_{i,g}|h_i(a g)-h_i(g)|\le C$. The bound passes to $H_i$ and doubles for $D_i$. By compactness and subadditivity, products of at most $n$ elements of one compact set are short with bound $O(n)$. For a matched pair in Section~\ref{sec:match} and a conjugating element $g$ in the cutoff condition there put
\[
        x=j(g)\omega,\qquad x'=j(g)\omega',\qquad
        a=j(ghg^{-1}),\qquad y=(1,z_1,\ldots,z_m).
\]
Here $j$ embeds the lower adelic group and we view the fixed point $\omega$ in the upper space. Write $y^{[k]}=(z_k,\ldots,z_k)$, $z_0=1$, for the diagonal tuple of the $k$th entry of $y$ at infinity. The point $x$ is fixed by $\sigma$ and $a$. For a fixed finite list of local translations and words of length at most $n$ in that list, $a,y,y^{[k]}$ are all short with one bound $C=C_0 n$ whenever the product of kernels in that cutoff condition is nonzero.

In fact the finite component of $ghg^{-1}$ lies in a product of $O(n)$ elements of a compact set by the cell condition. Each factor $\Psi_n$ is supported on products of $kn+2$ elements in a fixed compact set. The consecutive differences in the chain bound the $z_i$, and the last factor bounds $(ghg^{-1})_\infty$.

\subsubsection{Comparing two lifts}

\sectionopening{Here we determine which of the heights of Section~\ref{sec:escape} agree for two representatives related by an element with relatively compact powers.}

Assume the matched representatives satisfy
\begin{equation}\label{eq:orbitmatch}
 \omega'=b\omega,\quad
 b\in\A_F[j(h)]\cap G(\A_F),\qquad
       \{b^k\omega:k\in\Z\}\ \text{has compact closure}.
\end{equation}
Here $\A_F[j(h)]$ is the unital $\A_F$-algebra generated by $j(h)$. Conjugating by $j(g)$ gives $x'=t x$ with $t\in\A_F[a]$, so $ta=at$, $ax'=x'$, and $\{t^kx:k\in\Z\}$ is relatively compact. As $\det t$ is a unit, $t^{-1}\in\A_F[a]$ by the characteristic polynomial, and the same holds from $x'$ with $t^{-1}$.

For the current omitted node $i$ take the central cocharacter $\lambda$ of Section~\ref{sec:maxlevi}. Suppose $pG(F)=x$ has $D_i(p)>C$. Since $a$ fixes $x$ and is short, $p^{-1}a p\in P_i(F)$, hence $p^{-1}t p\in P_i(\A_F)$ as $t\in\A_F[a]$. Indeed $P_i$ is the stabilizer of the filtration by $\lambda$-weights of the original faithful matrix representation, taking the successive sums of weights above each threshold.

First, $P_i$ preserves the filtration by the root shifts. Conversely, remove the Borel factors of a Bruhat decomposition. A Weyl representative preserving the filtration preserves each degree, since it permutes weight spaces. The weights span, hence its Weyl element fixes $\lambda$, so belongs to the subsystem Weyl group by the same reduced-word argument used for $\omega_i$ in the dual system. Polynomials in a filtration-preserving element preserve the filtration, giving the assertion at each place and hence adelically.

Now $h_i(t^k p)=h_i(p)+k h_i(p^{-1}t p)\le H_i(t^kx)$ is bounded above in $k\in\Z$, by continuity of $H_i$ on the compact orbit closure. Hence $h_i(p^{-1}t p)=0$ and
\begin{equation}\label{eq:flat}
               h_i(z t p)=h_i(zp)\qquad(z\in G(\A_F)).
\end{equation}
The same holds with $x,x'$ interchanged. Let $T>C_2+2C$. If $(AH(x))_i>T$, then $H_i(x)\le H_i(x')$ by \eqref{eq:deeppeak}, using the deep representative. If also $(AH(x'))_i>T$, then $H_i(x)=H_i(x')$ and $tp$ is a deep representative at $x'$: it realizes the peak, so differs from one by $P_i(F)$, and
\[
D_i(p),\ D_i(tp)>T-C_2>2C.
\]
The gaps remain positive after translating by $y$ or any $y^{[k]}$.

Moreover $\theta(p)=p p_0$ with $p_0\in P_i(F)$, since $x$ is fixed by the cyclic action and $h_i(\theta(p))=h_i(p)$. The same holds for all powers. Thus $h_i(\theta^k(y)p)=h_i(yp)$, by invariance and additivity for rational parabolic factors. Summing this identity over the $\ell=m+1$ cyclic shifts and using the sum of local logarithms gives
\[
        H_i(yx')=h_i(ytp)=h_i(yp)
              =\frac1\ell\sum_{k=0}^{m} h_i(y^{[k]}p)
              =\frac1\ell\sum_{k=0}^{m} H_i(y^{[k]}x).
\]
Indeed at each archimedean place the cyclic shifts run through all the entries once, in coordinates identified by the cyclic action. Thus the display holds for every $i$ with $(AH(x))_i>T$ and $(AH(x'))_i>T$.

\subsubsection{A smooth cutoff using only those coordinates}

\sectionopening{Here we construct a smooth cutoff depending only on the height coordinates whose equality is required for Section~\ref{sec:match}.}

Write $r=A^{-1}\mathbf 1$. Then $r_i>0$ and $2r_i\ge1$ by $Ar=\mathbf 1$ and the sign condition. Choose $M>2+6\max_i r_i$, a smooth bump $\varphi$ equal to one for $|u|\le M$ and zero for $|u|\ge M+1$, and set $\tau(z)=\prod_i\varphi(z_i/r_i)$. Take $T=cn>C_2+2C$ by fixing $c$ large, also $T>C_2$. Put
\[
  X_0=H(x),\quad X_1=H(x'),\quad
  Y_0=\ell^{-1}\sum_{k=0}^m H(y^{[k]}x),\quad Y_1=H(yx').
\]
We have $|(Y_b-X_b)_i|\le T r_i$, $AX_b\ge-T\mathbf1$ and
\[
      (AX_b)_i>T\ \Longrightarrow\ (X_b)_i\le (X_{1-b})_i .
\]
When both antecedents hold, $(Y_0)_i=(Y_1)_i$. We prove $\tau(Y_0/T)=\tau(Y_1/T)$.

Suppose $\tau(Y_b/T)\ne0$. Then $X_b\le(M+2)Tr$, and also $X_{1-b}\le(M+2)Tr$: otherwise at an index $i$ maximizing $(X_{1-b})_i/r_i$, with maximum $a>(M+2)T$, the off-diagonal signs give $(AX_{1-b})_i\ge a>T$, and the implication gives $a r_i=(X_{1-b})_i\le(X_b)_i\le(M+2)Tr_i$, a contradiction. Also $X_0,X_1\ge-Tr$ since $A^{-1}\ge0$. If $(X_b)_i\ge(M-1)Tr_i$ for some $b$, then
\[
         (AX_b)_i\ge (M+2)T-6Tr_i>T
\]
by the common upper box on the other entries; the implication gives $(X_{1-b})_i\ge(X_b)_i$, hence the same bound at the other point, so $(Y_0)_i=(Y_1)_i$. At the remaining indices both bump factors equal one by the bounds. If both products vanish there is nothing to prove.

The sublevel estimates and the bounded increments on the kernel supports give the required compact sets in Section~\ref{sec:match}, taking the height bound a sufficiently large constant times $n$. This proves the entire cutoff assertion under \eqref{eq:orbitmatch}, for levels inside the finite integral compact. In rank zero the truncation can just be one.

\subsection{Fixed points and matching of orbits}\label{sec:bcend}

\sectionopening{In this subsection, we reduce the orbit comparison of Section~\ref{sec:match} to fixed-point descent and a norm equation.}

We combine the preceding three arguments for a convenient pair $F/E,w/v$ as in Section~\ref{sec:global}. Here $G$ is Chevalley. We first remove a potential global obstruction to applying Proposition~\ref{prop:ranktrace}.

\subsubsection{Fixed-point descent}

\sectionopening{Here we identify the Galois fixed points of the adelic quotient over the extension field with the original quotient of Section~\ref{sec:global}.}

\begin{proposition}\label{prop:desc}
Let $F/E$ be any finite Galois extension of number fields. The fixed points of $\operatorname{Gal}(F/E)$ on $G(\A_F)/G(F)$ are precisely the image of $G(\A_E)/G(E)$, and the map from this latter quotient is injective.
\end{proposition}
\begin{proof}
Write $\Delta=\operatorname{Gal}(F/E)$. For a fixed coset $aG(F)$ put $c_\sigma=a^{-1}\sigma(a)\in G(F)$. Then $c_{\sigma\tau}=c_\sigma\sigma(c_\tau)$. Inflating gives a continuous cocycle of the absolute Galois group of $E$. For each place $v$, choose a place $w$ above it and the corresponding decomposition group. The component $a_w$ trivializes the restricted cocycle over $E_v$, so the class in $H^1(E,G)$ is everywhere locally trivial.

We apply the Kneser--Harder--Chernousov Hasse principle \cite[25.14(a), p.~134]{MilneRG} over the number field $E$. By Section~\ref{sec:haar} and \cite[Example 5.1.7, pp.~138--139]{Conrad}, $G$ is split connected semisimple (the roots span the rational character space, $A$ being invertible), and $X$ is the full weight lattice (the simple coroots are a lattice basis), so $G$ is simply connected by \cite[19.61, p.~102]{MilneRG}. Hence $c_\sigma=b^{-1}\sigma(b)$ for some $b\in G(\bar E)$, first on the absolute group; restricting to the absolute group of $F$ gives $b\in G(F)$. Then $ab^{-1}$ is fixed, and $\A_F^\Delta=\A_E$ (fixed field in each completion, same integrality), likewise for matrix group points. Finally $G(\A_E)\cap G(F)=G(E)$ by rational Galois descent, proving injectivity.
\end{proof}

For a prime cyclic extension the fixed points of one generator $\theta$ form the full fixed set, and the induced map is an embedding: a fixed point near the identity coset has a lift $a$ near $1$ with $a^{-1}\theta(a)\in G(F)$ near $1$, hence $a^{-1}\theta(a)=1$ by discreteness, so $a\in j(A)$, on which the inverse is continuous by the local inclusions and integral conditions.

Translate by $j(A)$ to cover the fixed locus. In Section~\ref{sec:match} we therefore have just one downstairs quotient. The embedding $j$ is extension of scalars. At infinity choose a distinguished place above each archimedean place and cycle the others by the generator. They split completely because the degree is odd, giving $m+1=\ell$ copies and the stipulated shift.

\subsubsection{The role of norms in matching}

\sectionopening{Here we give sufficient conditions on twisted norms for the orbital matching in Section~\ref{sec:match}.}

Here are sufficient conditions for the orbit part of Section~\ref{sec:match}. Write $N(x)=x\theta(x)\cdots\theta^{\ell-1}(x)$, where $j(A)=(A')^\theta$ and $\sigma^\ell=\theta^\ell=1$. For every $h\in D$ with $\gamma=j(h)$ fixing a point $y$, assume there is $\delta$ with $N(\delta)=\gamma$, the specified real component and the support equivalence above.

Assume conversely that for each $x\in D'$ such that $N(x)$ fixes a point, $N(x)$ is conjugate in $A'$ to some $j(h)$ with $h\in D$. For each such $(\gamma,y)$ assume the centralizer $T$ is abelian, a norm preimage can be chosen fixing $y$, and equal-norm elements of $T$ are twisted conjugate by $T$, also within its stabilizer of $y$ if both elements fix $y$. The following deduction concerns orbits; the cutoff equality is a further condition.

By cancelling adjacent terms one has $N(g' x\theta(g')^{-1})=g' N(x)(g')^{-1}$. Downstairs loop representatives $(h,\omega)$ chosen with $h\in D$ match upstairs representatives $(\delta,b\omega)$, where $\epsilon$ fixes $\omega$, has norm $\gamma$, and $\delta=b\epsilon\theta(b)^{-1}$. Indeed every norm preimage of $\gamma$ centralizes $\gamma$ by $x\theta(Nx)x^{-1}=Nx$ and $\theta(\gamma)=\gamma$.

For an upstairs orbit meeting the cell choose $x\in D'$ with $x\sigma y=y$. Then $Nx$ fixes $y$. Conjugate the pair to put its norm in $j(D)$, then twisted-conjugate the new element to a norm preimage fixing the new point by an element of $T$. Since $T$ is abelian this preimage still fixes the translated point, so this point is $\sigma$-fixed. Move its downstairs loop to the chosen representative using $j(A)$ and then use twisted conjugacy in the stabilizer.

This proves coverage. If two matched loops are equivalent, undo the two conjugators $b$ to get a $k$ carrying the first norm and fixed point to the second. Then $k^{-1}\theta(k)$ centralizes the first norm, fixes its point and has norm one, so equals $s\theta(s)^{-1}$ in that stabilizer. Thus $ks$ is $\theta$-fixed and descends. Finally any stabilizer of an upstairs pair commutes with the norm and thus with $\delta$ and $b$, forcing $\theta$-invariance by the twisted stabilizer equation. This identifies stabilizers exactly.

\paragraph{Obtaining the stabilizer norm under splitting hypotheses.}
Suppose $T$ is as above for a fixed $\gamma$ and a point $y$, and $T_y$ is the stabilizer. Assume $\theta$ preserves both and there are $\theta$-equivariant homomorphisms of pairs
\[
  (T,T_y)\xrightarrow{\,i\,} ((\A_\Omega^\times)^a,(\Omega^\times)^a)
       \xrightarrow{\,r\,} (T,T_y),\qquad r i(t)=t^{d_0},
\]
where $\Omega$ is a number field with automorphism $\Theta$ of order $\ell$ acting coordinatewise, and $\gcd(\ell,d_0)=1$. These hypotheses will be verified using a splitting field and multiplication over its Galois group. A priori, the permutation action on the distinct roots of a degree-$n$ characteristic polynomial only bounds the splitting degree by a divisor of $n!$. Section~\ref{sec:norm} gives the required stronger divisibility by $|W|$ by using the full torus centralizer.

If $\gamma\in T_y$ is $\theta$-fixed and is a norm from $T$, each coordinate of $i(\gamma)$ belongs to the fixed field $\Omega_0=\Omega^{\langle\Theta\rangle}$ and is everywhere a local norm. Indeed it is the norm of the corresponding idèle, and the product at a split orbit is a local norm as well. The extension $\Omega/\Omega_0$ is cyclic between number fields, so the Hasse norm theorem \cite[Theorem VIII.3.1, p.~234]{MilneCFT} gives rational preimages.

Applying $r$ gives $\gamma^{d_0}\in N(T_y)$; also $\gamma^\ell=N(\gamma)$ with $\gamma\in T_y$. As $\gcd(\ell,d_0)=1$, Bézout gives $\gamma\in N(T_y)$.

For an element $t$ of norm one, the same method proves it is $b\theta(b)^{-1}$ within the indicated group. Over a cyclic field extension a norm-one scalar $a$ satisfies $a\Theta(u)=u$ for a suitable nonzero $u$. Take $u$ to be the value of
\[
       \sum_{j=0}^{\ell-1}\left(\prod_{k=0}^{j-1}\Theta^k(a)\right)\Theta^j
\]
on a field element giving nonzero value. Existence follows from independence of distinct automorphisms by the shortest-relation argument of Section~\ref{sec:kat}. For idèles solve recursively around split orbits and use the formula at fixed places. At unramified places with $a$ a unit one can multiply $u$ by a power of a base uniformizer to make it a unit.

This suffices outside a finite set. Apply $r$ to get a coboundary for $t^{d_0}$. In the quotient by coboundaries $\theta(t)$ has the class of $t$, so $t^\ell$ is also a coboundary. Again use Bézout. Taking a ratio gives the equal-norm conjugacy in an abelian centralizer. These operations do not by themselves preserve additional congruence conditions.

\subsubsection{Matching statement}

\sectionopening{Here we state the simultaneous conditions on levels and orbit representatives proved in Section~\ref{sec:norm}.}

Its proof occupies Section~\ref{sec:norm}.

\begin{proposition}[Levels and matching]\label{hyp:loops}
For a convenient extension of degree $\ell$ with $\ell\nmid|W|$ take downstairs
\[
 S=N_{F_w/E_v}(\OO_w^\times),\qquad
 \varpi=N_{F_w/E_v}(\varpi_w),\qquad d=f(w/v)
\]
and upstairs the full choice with $\varpi_w$. There are levels $K=\mathcal I_v^+\times K^v$ and $K'=\mathcal I_w^+\times {K'}^w$ as in Section~\ref{sec:match}, with $K^v$ arbitrarily small downstairs. One can choose a single pair at each chosen depth working simultaneously in the following sense. For all strictly dominant $\mu$ separating the distinct weights of the chosen realization and for all torus units upstairs, the cell indices are equal and the geometric matching there holds for the local translation $\mu(\varpi_w)$ times that unit and downstairs $\mu(\varpi)$ times its norm, with identity elsewhere. The levels lie in the integral compact and the matched representatives satisfy \eqref{eq:orbitmatch}.
\end{proposition}

The norm of a uniformizer has valuation $f(w/v)=d$ (ideal norm), and $q_w=q_v^d$. The unit averaging below needs no character of the unit group: $\mathcal I_S$ depends only on the image of $S$ modulo principal units; the norm maps principal units to principal units (each conjugate reduces to one, and $w$ is the unique place over $v$); and uniform counting on the finite quotient upstairs pushes forward to uniform counting on its image, all fibres having equal size.

\subsection{Matching at the chosen place and away from it}\label{sec:norm}

\sectionopening{In this subsection, we prove the matching assertion of Section~\ref{sec:bcend} by solving the norm problem at the distinguished place and away from it.}

In this subsection $T$ denotes the split torus and $C_\gamma$ a centralizer. Write $\theta$ for a generator over $E$ acting on upper adeles, $\sigma$ for its action on the quotient, and
\[
                  N_\theta x=x\theta(x)\cdots\theta^{\ell-1}(x).
\]
Fix the faithful realization of dimension $n$ with weights $\lambda_a$. We assume $\ell\nmid|W|$. This is used twice, to descend from a splitting field and to impose simultaneous integrality under conjugation; neither use depends on the translating cocharacter.

\subsubsection{The two finite levels}

\sectionopening{Here we choose compatible compact open subgroups for the two fields in Section~\ref{sec:bcend}.}

Take the positive unipotent Iwahori levels at $v,w$ of Section~\ref{sec:kat}. At the other finite places use the matrix conditions
\[
       g-1\in m_0 \operatorname{Mat}_n(\OO_a)
\]
for a common nonzero rational integer $m_0$, interpreted in each completion on each side. All matrices have determinant one by generation, so these conditions give compact open subgroups (closed in matrix space, with inversion by the adjugate). Where $m_0$ is a unit they mean integral matrix entries.

Outside a fixed finite set of rational residue characteristics it gives the integral group of the split model. In fact the generic matrix isomorphism to a closed subgroup of $\SL_n$ and its inverse are morphisms between affine schemes of finite presentation. Choose finitely many polynomial coordinate expressions for both. Clearing the finitely many denominators in the equations and in the inverse identities identifies the integral models after inverting one integer.

Include in $m_0$ all the exceptional primes, all primes below ramification of $F/E$, and any further primes and powers needed for the specified smallness downstairs. At exceptional primes take the powers large enough to be inside the respective integral compact subgroups by openness, on both sides. At $v,w$ this away rule is ignored. The levels are stable under their field symmetries.

Their inverse images under extension agree: away from $v$ by the valuation criterion, and at $v$ by the integral root decomposition (the inverse image of the integral group is integral by affine coordinates, and membership in the upper unipotent on reduction descends by the residue field inclusion).

Write $K'_{\rm away}$ for the product of the upper levels except at $w$ and infinity. Then
\begin{equation}\label{eq:cohK}
   c\in K'_{\rm away},\quad N_\theta c=1
               \quad\Longrightarrow\quad c=k\theta(k)^{-1},\quad k\in K'_{\rm away}.
\end{equation}
At a split orbit solve around the cycle, with consistency given by the norm condition. In particular this handles all places above $\ell$ by convenience. At a nonsplit place of residue characteristic $p\ne\ell$ every positive-depth congruence subgroup here is pro-$p$, by the successive additive matrix quotients. On any finite $\theta$-stable quotient of such a group, $x\mapsto c\theta(x)$ has order dividing $\ell$ and has a fixed point because the size is prime to $\ell$.

Compactness then gives a fixed point upstairs by taking nested congruence quotients. For the remaining nonsplit places the extension is unramified and the level is the integral split group. Reduction gives a cocycle over the cyclic residue extension. The special fibre is a connected group over a finite field, so Lang's theorem \cite[Corollaries 17.97--98, p.~383]{Milne} kills the inflated cocycle.

Here the norm-one condition defines a cocycle on the whole cyclic group by prescribing its value on $\theta$. If $\theta$ acts by the $a$th power of arithmetic Frobenius and $a b\equiv1\bmod\ell$, its value on Frobenius is $c\,\theta(c)\cdots\theta^{b-1}(c)$ in the residue group for $1\le b<\ell$. The trivializer for the inflated cocycle belongs to the residue extension since that cocycle is one on its absolute Galois group. Restriction back to $\theta$ gives the required orientation $c=k\theta(k)^{-1}$ on reduction.

Lift by the integral Bruhat construction in Section~\ref{sec:haar}. For a lift $k_0$, the twisted cocycle $k_0^{-1}c\theta(k_0)$ lies in the reduction kernel where the pro-$p$ argument applies. This proves \eqref{eq:cohK} by taking the product.

\subsubsection{Contraction in the distinguished double coset}

\sectionopening{Here we reduce twisted conjugacy in the double cosets of Section~\ref{sec:bcend} to a calculation with torus principal units (Lemma~\ref{ed:twisted-torus}).}

At either distinguished local field let $I^+=\mathcal I^+$ and write $T_1$ for torus principal units. 
\begin{lemma}\label{ed:twisted-torus}
Let $a\in T$ have strictly dominant valuation and let $\vartheta$ be the relevant field automorphism, possibly the identity. Then
\begin{equation}\label{eq:ctcoset}
 x\in I^+ a I^+
   \quad\Longleftrightarrow\quad
 \exists k\in I^+,\ u\in T_1,\qquad kx\vartheta(k)^{-1}=a u .
\end{equation}
\end{lemma}
\begin{proof}
Only the forward direction needs proof. Start with $x=a d$ after twisted conjugation, $d\in I^+$. At step $r$ suppose we have $a' d$ with $a'\in aT_1$ and $d\in I^+$ of depth at least $r$, starting at $r=0$. For $r\ge1$, depth $\ge r$ means $\equiv1\bmod\mathfrak p^r$ in the split integral model. Write $d=u_+ s u_-$ in the open cell, all factors at this depth and $s\in T_1$.

The positive and negative parameters have the asserted depths by uniqueness in the open cell even after reduction modulo $\mathfrak p^r$. Let
\[
          g=\vartheta^{-1}(u_-),\qquad h=a'u_+^{-1}(a')^{-1}.
\]
Both $(a')^{-1}g a'$ and $h$ have depth at least $r+1$ by strict dominance. Twisted conjugation first by $g$ and then by $h$ gives
\[
           a'\big[u_+^{-1}((a')^{-1}g a')u_+\big]s\,\vartheta(h)^{-1}.
\]
By normality of the deeper kernel this is $a's$ times a correction factor of depth $r+1$. The conjugators lie in $I^+$. Compactness of $I^+$ and $T_1$ and convergence of the correction factors to one prove \eqref{eq:ctcoset}.
\end{proof}

Write $a$ now for the upper translating torus element of valuation $\mu$ and $a_0=N_\theta a$ for the lower element under inclusion. The element $a$ may include a unit factor of the torus, as in the cells $I_w^+a_\mu tI_w^+$ of Section~\ref{sec:finish}. Keep this choice of unit fixed in the comparison. If two choices have the same norm modulo principal units, their lower cells agree.

Each upper cell is paired separately with its lower cell, retaining the multiplicities in Proposition~\ref{prop:ranktrace}. The valuation of $a_0$ is $d\mu$, and the two right-coset counts agree:
\[
q_w^{2\langle\rho,\mu\rangle}=q_v^{2d\langle\rho,\mu\rangle},
\]
by the root index calculation of Section~\ref{sec:kat}, unchanged for $I^+$ since the torus unit factor normalizes the level, and $q_w=q_v^d$.

The translating torus element centralizes $T_1$, and its inverse contracts the negative-root factors. In the open cell factorization of $I^+$ the latter two factors thus lie in $I^+\cap a I^+a^{-1}$. Its positive factor is $a U_+ a^{-1}$ by uniqueness. The local norm maps upper principal units onto lower principal units: inclusion by reduction, and every lower principal unit $c$ has an $\ell$th root $c'$ among lower principal units (Newton iteration; the residue characteristic at $v$ differs from $\ell$), with norm $(c')^{\ell}=c$.

Thus the twisted norm of any element in the upper cell is conjugate to a lower cell element. Conversely any lower cell element can be conjugated by its level to $N_\theta(a u)$ for some upper $u\in T_1$. Take $a u$ as the preimage, undoing the lower conjugation on both sides. We claim the exact support condition of Section~\ref{sec:match}. For the diagonal representatives, suppose
\[
            g' (a u)\theta(g')^{-1}\in I_w^+ a I_w^+ .
\]
By \eqref{eq:ctcoset} another upper level multiplier makes this $a u'$ with $u'$ principal. Taking norms, the combined conjugator $z$ satisfies $zN_\theta(au)z^{-1}=N_\theta(au')$. It belongs to the torus. Indeed in the given realization a nonzero matrix entry can only join equal weights, by comparing valuations and the assumed separation by $\mu$. Thus it centralizes the full torus, whose centralizer is itself by uniqueness of Bruhat coordinates.

In fact commuting with every torus point forces the Weyl term to act trivially on the torus, and every unipotent parameter to vanish by its nontrivial weight. The twisted equation now gives $z/\theta(z)\in T_1$. Each coordinate $z_j$ can be replaced by a fixed element modulo principal units, by taking
\[
                       \ell^{-1}\sum_{k=0}^{\ell-1}\theta^k(z_j).
\]
Its ratio to $z_j$ reduces to one. This proves $g'\in I_w^+ j(T(E_v))$, and every such element works. Likewise the ordinary lower support consists exactly of $I_v^+ T(E_v)$, by the untwisted calculation and the same weight comparison. Undoing the conjugation proves the required equivalence. The argument also shows that the ordinary centralizer of such a diagonal norm over any field containing the eigenvalues after this identification is the torus, since distinct weight spaces have distinct eigenvalues.

\begin{remark}\label{rem:twistednorms}
Equal norms do not suffice for twisted conjugacy under torus units. For example take a local field of residue characteristic different from $\ell$ containing a primitive $\ell$th root $\zeta$ and adjoin an $\ell$th root of a uniformizer. The extension is cyclic and totally ramified by the roots of the defining Eisenstein polynomial. In a split torus coordinate $\zeta$ is a norm-one unit, and $\zeta\not\equiv1$ in the residue field since $1+\cdots+\zeta^{\ell-1}=0$ would then reduce to $\ell=0$.

For every unit $z$ the ratio $z/\theta(z)$ reduces to one. This example explains the importance of comparing one pair of cells at a time. The averaging argument in Section~\ref{sec:finish} uses the pushforward of uniform counting, and the orbit calculation of Section~\ref{sec:bcend} uses the full centralizer.
\end{remark}

\subsubsection{Splitting the centralizer}

\sectionopening{Here we prove that the centralizer in the norm problem of Section~\ref{sec:bcend} splits over an extension of degree dividing $|W|$.}

Consider $\gamma\in G(\A_F)$ fixing a point $y$. Assume
\[
          x\theta(\gamma)x^{-1}=\gamma
\]
for some $x\in G(\A_F)$, and that $\gamma_w$ is conjugate over $F_w$ to a diagonal torus element as in the preceding calculation, with entries in $E_v$. These assumptions hold for the norm of an upper loop with $x$ the upper element, and for the extension of a lower loop with $x=1$. Write $y=aG(F)$ and $\gamma=a r a^{-1}$, $r\in G(F)$. Its characteristic polynomial belongs to $E[X]$ because $\gamma$ and $\theta(\gamma)$ are conjugate adelically and $F$ injects into $\A_F$.

Let $\Omega$ be the splitting field over $F$, embedded in $F_w$ using the local diagonalization. It is the compositum of $F$ with the splitting field $\Omega_0$ over $E$ inside $E_v$. Then $F\cap\Omega_0=E$: otherwise $F\subset\Omega_0\subset E_v$ by primality of the degree, so the closure $F_w$ of $F$ would lie in the closed subfield $E_v$, contradicting $[F_w:E_v]=\ell$ (uniqueness of $w$). Both extensions being Galois, they are linearly disjoint: the image of $\operatorname{Gal}(\Omega/\Omega_0)$ in $\operatorname{Gal}(F/E)$ has fixed field $F\cap\Omega_0=E$, so restriction is onto. We obtain commuting groups
\[
       \Pi=\operatorname{Gal}(\Omega/F),\quad |\Pi|=d_0,
       \qquad \langle\Theta\rangle=\operatorname{Gal}(\Omega/\Omega_0)
\]
where $\Theta$ restricts to $\theta$. The local diagonal element $t_0$ is defined over $\Omega_0$ because its weight values are roots of the characteristic polynomial and the weights generate $X$ over $\Z$.

There is a $u\in G(\Omega)$ with $u r u^{-1}=t_0$. To justify descent: the polynomial conditions have a solution in $F_w$, hence one over an algebraic closure of $\Omega$ by the weak Nullstellensatz (take a maximal ideal of the nonzero finitely generated coordinate algebra; its residue field is finite over the base field).

Indeed after choosing a maximal algebraically independent subset of the generators and clearing denominators, the field is integral over a polynomial ring in this subset with one nonzero polynomial inverted. Such a ring would have to be a field, which is impossible for a nonempty subset over an infinite base. Now a solution over a finite Galois extension differs from its conjugates by left multiplication by the split centralizer torus $T$.

This cocycle is a coboundary coordinatewise. For a multiplicative cocycle $c_\tau$, take $b=\sum_\tau c_\tau \tau(z)\ne0$ by independence of automorphisms. Then $c_\sigma\sigma(b)=b$. Applying this to $\sigma(u)u^{-1}$, which obeys the cocycle law in the abelian torus, and multiplying $u$ on the left by the resulting torus element gives an invariant solution.

We claim that $d_0$ divides $|W|$. For $\tau\in\Pi$ set $c_\tau=u\tau(u)^{-1}$. Then $c_\tau\tau(t_0)c_\tau^{-1}=t_0$, and both $t_0,\tau(t_0)$ have centralizer $T$, so $c_\tau$ normalizes $T$. In Bruhat coordinates write a normalizer element as $v_w n_w t v_+$ with the first unipotent in the positive roots sent negative by $w^{-1}$. For $t_1\in T(\Omega)$ right multiplication by $t_1$ equals left multiplication by some $t_2\in T(\Omega)$. Uniqueness forces
\[
                 t_2 v_w t_2^{-1}=v_w,\qquad
                 t_1^{-1}v_+t_1=v_+.
\]
As both torus variables range over $T(\Omega)$, every root parameter must vanish since its character is nontrivial and the field is infinite. Thus the quotient of the normalizer by $T(\Omega)$ is $W$, with trivial Galois action since the representatives $n_w$ are rational. The identity $c_{\sigma\tau}=c_\sigma\sigma(c_\tau)$ now gives a homomorphism $\Pi\to W$.

Any element of its kernel fixes $t_0$, hence fixes every root of the characteristic polynomial, and so is trivial on $\Omega$. Thus $\Pi\hookrightarrow W$, so $d_0\mid|W|$, and $(d_0,\ell)=1$ since $\ell\nmid|W|$.

Let $C_\gamma$ be the adelic centralizer and $C_{\gamma,y}$ its point stabilizer. Conjugating by $u a^{-1}$ over $\A_\Omega$ identifies the centralizer after extension with the full split torus. Restriction gives
\[
        i:C_\gamma\longrightarrow T(\A_\Omega).
\]
It takes $C_{\gamma,y}$ into $T(\Omega)$, and $i(C_{\gamma,y})=i(C_\gamma)\cap T(\Omega)$ since $G(\A_F)\cap G(\Omega)=G(F)$ by invariance. A map in the other direction is
\[
        r_*(b)=\prod_{\tau\in\Pi}
                       \tau\big(a u^{-1} b u a^{-1}\big).
\]
Every factor centralizes $\gamma$, so all commute, and the product descends by invariance. For rational $b$ it fixes $y$ by rationality after conjugation by $a^{-1}$. It is continuous and $r_* i(t)=t^{d_0}$. Both maps intertwine the automorphism $\vartheta=\Ad(x)\theta$ on the centralizer with the field action $\Theta$ on the split torus. Indeed
\[
           u a^{-1} x\,\Theta(a u^{-1})
\]
centralizes $t_0$ by $\Theta(t_0)=t_0$, and therefore commutes with every torus point. For the product map use also commutation of $\Theta$ with $\Pi$ and invariance of $x$ under $\Pi$. In particular $\vartheta^\ell=1$ on $C_\gamma$. Both $i(C_\gamma)$ and $T(\Omega)$ are $\Theta$-stable, hence so is $i(C_{\gamma,y})=i(C_\gamma)\cap T(\Omega)$, and $\vartheta(C_{\gamma,y})=C_{\gamma,y}$ without assuming $\sigma y=y$.

For $x=1$ this verifies the splitting hypotheses of the preceding subsection. No global assertion that all rational conjugacy classes with a common characteristic polynomial coincide is needed.

Every element of $C_\gamma$ is a polynomial in $\gamma$ over $\A_F$. Over $\A_\Omega$ this follows by interpolation at the distinct weight values of $t_0$, whose differences are nonzero field elements and hence units in the adeles. Coincident weight values $\lambda_a(t_0)=\lambda_b(t_0)$ for $\lambda_a=\lambda_b$ cause no problem, since the centralizer acts by the same scalar on the whole weight space; distinct weights have distinct values by the regularity at $w$. Average the coefficients over $\Pi$ to descend.

When $x=1$ any $b\in C_\gamma$ can be multiplied by an element of $C_\gamma^\theta$ so that its powers have relatively compact orbit at $y$. In fact take a tuple of idèles $z$ fixed by $\Theta$ so that $i(b) z^{d_0}$ has all idelic norms one. Such $z$ can be chosen using the same positive real factor at every infinite place in each coordinate, and ones elsewhere. Then
\[
            (b r_*(z))^{d_0}=r_*(i(b) z^{d_0}).
\]
All powers on the right have relatively compact orbit by compactness of the norm-one idèle classes proved in Section~\ref{sec:escape}, since rational torus elements map into $C_{\gamma,y}$. Finitely many residue classes modulo $d_0$ give the assertion. This adjustment leaves $b\epsilon\theta(b)^{-1}$ unchanged for $\epsilon\in C_\gamma$. Thus the choice of $b$ in the orbit matching can be made to satisfy \eqref{eq:orbitmatch}.

\subsubsection{A norm preserving all the required congruences}

\sectionopening{Here we solve the norm equation away from the distinguished place while preserving the congruences imposed by the levels of Section~\ref{sec:bcend}.}

Restrict all the coordinates to the finite places off $w$ and, in extensions, off every place above $w$. Equivalently extend the tuples by one at the omitted places, a convention compatible with both Galois actions. Here $\gamma$ is as in the preceding subsubsection, so that $C_\gamma$ is a torus; central $\gamma$ is not covered and not needed.

Let $t\in C_\gamma$ on this part be $\vartheta$-fixed and in $K'_{\rm away}$. We claim there is $s\in C_\gamma$ on this part with
\begin{equation}\label{eq:congnorm}
 \begin{gathered}
            N_\vartheta s=t,\qquad
        k t k^{-1}\in K'_{\rm away}
            \ \Longrightarrow\ k s k^{-1}\in K'_{\rm away}
                \quad\text{for every away } k\in G(\A_F^{w,\infty}) .
 \end{gathered}
\end{equation}
Here $\A_F^{w,\infty}$ denotes the restricted product off $w$ and the infinite places. Taking $k=1$ gives $s\in K'_{\rm away}$. An arbitrary torus norm preimage need not satisfy these conditions.

Pass first to the split coordinates $z=i(t)$ over $\Omega$, away from the specified places. They are units in every completion since the eigenvalues of $t$ and their inverses are integral and the weights span. Moreover $\Theta z=z$. We construct a norm preimage $b$ in the unit torus over this finite part of $\Omega$ satisfying the following stronger property at each completion $\Omega_P$. Write
\[
        K(m_0)=\{g\in G:\ g-1\in m_0\operatorname{Mat}_n(\OO)\}
\]
in that completion, and require
\[
     k z k^{-1}\in K(m_0)
             \quad\Longrightarrow\quad k b k^{-1}\in K(m_0)
                         \quad\text{for all local } k\in G(\Omega_P).
\]
The admissible tuples form a closed $\Theta$-stable subgroup of the product of unit tori containing $z$ (an intersection of conjugated subgroups, one for each such $k$). We construct $b$ separately on each orbit of places.

On a split orbit put $z$ on one component and the identity elsewhere. This includes all places above $\ell$, which split completely in $F$ because the pair is convenient (the definition before Lemma~\ref{lem:fields}). Otherwise the residue characteristic $p$ differs from $\ell$. If all weight values of $z$ are principal units, its torus coordinates are principal by the integral span of the weights.

This case includes every place where $m_0$ is a nonunit: eigenvalues in the field of a matrix in $m_0\operatorname{Mat}_n(\OO)$ lie in $m_0\OO$ (monic characteristic polynomial after division by $m_0$); apply this to the conjugate minus the identity. For principal $z$ let $b$ be the $\ell$th root of $z$ in the closed cyclic subgroup generated by $z$, a limit of powers $z^{e}$ with $e\ell\equiv1$ on the finite $p$-group quotients of the principal units. It is admissible and $\Theta$-fixed, so $N_\Theta b=b^\ell=z$.

In the remaining case $m_0$ is a unit and the local extension with automorphism $\Theta$ is unramified of degree $\ell$. Indeed an orbit of $\langle\Theta\rangle$ on the places of $\Omega$ above a place of $\Omega_0$ has size $1$ or $\ell$, as $\ell$ is prime; size $\ell$ is the split case. Here the orbit has size $1$: $\Theta$ fixes the place $P$, and the local Galois group of $\Omega_P$ over the completion of $\Omega_0$ is $\langle\Theta\rangle$, of order $\ell$.

Its inertia subgroup maps into the inertia of $F/E$, which is trivial here because $m_0$ is a unit, and restriction $\langle\Theta\rangle\to\operatorname{Gal}(F/E)$ is injective since $\Theta$ restricts to $\theta$. So the inertia is trivial, and $\Theta$ generates the unramified local extension of degree $\ell$. The residue norm on units is surjective by cyclicity of the finite multiplicative group and the geometric-sum exponent. Choose a tuple of units $y$ whose norm reduces to $z$ modulo the maximal ideal.

For this step work over $H=\Omega_P$ with valuation ring $O$, residue homomorphism indicated by a bar and $K_0=\mathcal G(O)$. By the choice of $m_0$ this is exactly the integral matrix group inside $G(H)$. Write $\Phi$ for the roots and put
\[
 S=\{\alpha\in\Phi:\bar z^\alpha=1\},\qquad
 W_S=\langle s_\alpha:\alpha\in S\rangle,\qquad
 D_S=\sum_{w\in W_S}w\ \in\operatorname{End}_{\Z}(X).
\]
Here $S$ denotes a set of roots, unrelated to the group of units downstairs. Write $k_0=|W_S|$, prime to $\ell$ by Lagrange's theorem. Then $D_S\alpha=0$ for $\alpha\in S$ (pair $w$ with $ws_\alpha$), and $w\lambda-\lambda\in\sum_{\alpha\in S}\Z\alpha$ for $w\in W_S$ (apply the reflections successively), so $\bar z^{D_S\lambda}=\bar z^{k_0\lambda}$. Define $y_1\in T(O)$ by $y_1^\lambda=y^{D_S\lambda}$. We have proved
\begin{equation}\label{eq:gxhwavg}
       y_1^\alpha=1\quad(\alpha\in S),\qquad
       \overline{N_\Theta(y_1)}=\bar z^{k_0}.
\end{equation}

We check that $y_1$ is admissible. Suppose $kzk^{-1}\in K_0$. Invert the Iwasawa decomposition of Section~\ref{sec:sat} and use torus normalization to write $k=k' u t$ with $k'\in K_0$, $u\in U(H)$ and $t\in T(H)$. Then
\[
                  uzu^{-1}z^{-1}\in U(H)\cap K_0=U(O).
\]
The equality follows from the closed integral positive unipotent and the open cell description of its root coordinates. Order the positive root factors of $u$ with those outside $S$ first, in increasing height, and those in $S$ last. We remove the factors in the first part one by one on the left.

Suppose the earlier factors in that part have been removed and the resulting $u$ still satisfies $uzu^{-1}\in K_0$. Write $\alpha$ for its next root outside $S$, with parameter $a_\alpha$. The $\alpha$-coordinate of the displayed commutator is
\[
                         (1-z^\alpha)a_\alpha .
\]
Indeed in any ordered positive root coordinates the commutator is polynomial in the parameters of $u$ (multiplication, inversion and the coordinate isomorphisms are regular) and $T$-equivariant in $u$, so each monomial of its $\alpha$-coordinate has total root degree $\alpha$. A nonlinear monomial involves only smaller heights, hence among the remaining parameters only roots in $S$, whose sum then evaluates to one on $\bar z$, impossible for $\alpha$. The linear term is computed with $u=x_\alpha(a_\alpha)$. No restriction on the residue characteristic is needed.

Since $1-z^\alpha\in O^\times$ and the commutator is integral, $a_\alpha\in O$, and left multiplication by $x_\alpha(-a_\alpha)$ preserves integrality of the conjugate of $z$, proving the induction. Hence $u$ is an integral element times an element commuting with $y_1$ (by \eqref{eq:gxhwavg}), and $ky_1k^{-1}\in K_0$.

With $a_1 k_0+a_2\ell=1$, the admissible tuple $y_2=y_1^{a_1}z^{a_2}$ satisfies $N_\Theta(y_2)\equiv z$ modulo principal units by \eqref{eq:gxhwavg}. The quotient $z/N_\Theta(y_2)$ is admissible, fixed and principal, hence a norm by the preceding closed cyclic subgroup argument. This gives $b$ in all cases.

Return to the original centralizer. We have $N_\vartheta r_*(b)=t^{d_0}$. If $k t k^{-1}$ is in the level, apply this property to $k a u^{-1}$, since this conjugates $z$ to $k t k^{-1}$. It gives $k a u^{-1} b u a^{-1} k^{-1}$ in the extended level. Each $\tau\in\Pi$ acts on $\Omega\otimes_E E_{v'}$ at each away place $v'$ by ring automorphisms fixing $k$ and permuting the places above $v'$.

Since $m_0$ is rational, $\tau$ maps $K(m_0)(\Omega\otimes_EE_{v'})$ onto itself. The property was verified at every place of $\Omega$ above $v'$, so each factor
\[
 \tau(k a u^{-1} b u a^{-1}k^{-1})=k\,\tau(a u^{-1} b u a^{-1})\,k^{-1}
\]
lies in this group. Multiplication gives $k r_*(b) k^{-1}$ in the extended level. The matrix congruence descends by valuations.

Choose $a_3 d_0+a_4\ell=1$. Then $s=r_*(b)^{a_3}t^{a_4}$ proves \eqref{eq:congnorm}. All tuples used are restricted products since the split choices are units, the diagonalizing matrices are adelic, and the integer conditions are the integral model away from finitely many places.

\paragraph{Which conjugators preserve the congruence?}
In fact the lift also preserves all positive matrix congruences above the specified depth. If a conjugate of $t$ is the identity modulo any positive power of the local maximal ideal, all eigenvalues reduce to one. Hence at every place above it we used either the split prescription or a limit of powers of $z$. These prescriptions preserve the extended congruence after the same conjugation, as do multiplication over $\Pi$, powers and descent by valuations.

For arbitrary matrix conjugators at depth zero one can obtain a sufficient condition by imposing a further prime restriction. Suppose $\ell$ is prime to the torsion orders of the finitely many groups
\begin{equation}\label{eq:torsion}
       X\big/\sum_{(a,b)\in J}\Z(\lambda_a-\lambda_b),
       \qquad J\subset\{1,\ldots,n\}^2.
\end{equation}
At the residue norm step let $B$ denote the span of the differences with $\bar z^{\lambda_a}=\bar z^{\lambda_b}$. Lift a basis of $(X/B)/(X/B)_{\rm tors}$ back to $X$. The quotient followed by this section defines an endomorphism $\pi$ killing $B$, with $k_0(\pi-1)X\subset B$ for the torsion order $k_0$. Take $D=k_0\pi$ in place of $D_S$ and put $y_1^\lambda=y^{D\lambda}$.

Again $\overline{N_\Theta(y_1)}=\bar z^{k_0}$. Now $y_1$ is a polynomial in $z$ with integral coefficients. Indeed for each block of equal residues form the product of the polynomials $X'-z^{\lambda_a}$ in an indeterminate $X'$ over that block. The products are pairwise comaximal since all cross differences are units. Prescribe the common value of $y_1$ on each block modulo its product and apply the Chinese remainder theorem.

Thus every matrix conjugation making $z$ integral also makes $y_1$ integral. Inverses are integral as well by determinant one. The same norm correction in the closed subgroup defined by these conditions works with this $k_0$.

This additional restriction cannot in general be replaced in the matrix assertion by $\ell>n$, even if $\ell\nmid|W|$. Consider the direct product of seven copies of $\SL_2$, taking the standard and symmetric square of each in direct sum, so $n=35$ and $|W|=2^7$. On the symmetric square the generators are $E_{12}+2E_{23}$ and $2E_{21}+E_{32}$ in matrix units, with form $\diag(2,1,2)$.

Their divided squares are $E_{13}$ and $E_{31}$ and their bracket is $\diag(2,0,-2)$. Together with the standard blocks this gives \eqref{eq:matrix}, with weights $\pm e_i,\pm2e_i,0$.

Take the unramified extension of prime degree $\ell=127$ over $\Q_{509}$. The integer $509=4\ell+1$ is prime, and a primitive $\ell$th root $\zeta$ of the residue field lifts to the base by simple root lifting. Use the base torus element
\[
             z_i=\zeta^{\,2^{i-1}}(1+509),\qquad 1\le i\le7 .
\]
Then $\bar z_i^2=\bar z_{i+1}$ cyclically because $2^7-1=127$. The differences $2e_i-e_{i+1}$ give a quotient in \eqref{eq:torsion} cyclic of order $127$ by eliminating $e_2,\ldots,e_7$. For indices $a,b$ of weights $2e_i,e_{i+1}$ the matrix $1+509^{-1}E_{ab}$ conjugates $z$ into integral matrices. A torus norm preimage $s$ satisfying every such conjugation condition and the one for the identity conjugator would have unit coordinates with $\bar s_i^2=\bar s_{i+1}$ for all $i$.

This follows from the single off-diagonal entry after conjugation. Hence $\bar s_1^{127}=1$. Every such root belongs to the base residue field, so the residue of the norm of $s_1$ would be $\bar s_1^{127}=1$, a contradiction. The obstructing matrices mix different blocks. They do not belong to $G$, which is why this obstruction is compatible with \eqref{eq:congnorm}.

\subsubsection{Combining the places}

\sectionopening{Here we combine the local solutions to verify the simultaneous matching conditions of Section~\ref{sec:bcend}.}

Take a lower element $h$ in one of the cells under consideration, fixing a point after extension, and write $\gamma=j(h)$. At $w$ use the diagonal lift already proved, and at infinity take $(1,\ldots,1,h_\infty)$. On the remaining part take $x=1$ and $t=\gamma_{\rm away}$ in \eqref{eq:congnorm}. The resulting $\delta$ has $N_\theta\delta=\gamma$. To check support on this last part, suppose $g'\delta\theta(g')^{-1}$ is in the level, suppressing away subscripts.

Its twisted norm gives $g'\gamma(g')^{-1}$ in the level by stability. Therefore $g'\delta(g')^{-1}$ belongs to the level by \eqref{eq:congnorm}. Division gives $g'\theta(g')^{-1}$ in the level, so by \eqref{eq:cohK} it equals $k\theta(k)^{-1}$ with $k$ in the level. Then $k^{-1}g'$ descends to a lower element whose conjugate of $h$ lies in the lower level, as required.

Conversely if $g'=k j(g)$ with $g h g^{-1}$ in the lower level, \eqref{eq:congnorm} applied to $j(g)$ and level stability give $g'\delta\theta(g')^{-1}$ in the upper level. These local conditions combine independently, since the cells put no constraint at infinity.

For the reverse direction let $x$ be in an upper cell and suppose $\gamma=N_\theta x$ fixes a point. We need an ordinary conjugate of $\gamma$ in the extension of the lower cell. At $w$ this has been proved and provides the diagonalization needed in the splitting argument. At infinity the components are cyclic rotations of a product, hence conjugate to one another.

Away from these places $\gamma$ belongs to the level and $x\theta(\gamma)x^{-1}=\gamma$. Apply \eqref{eq:congnorm} with $t=\gamma^{-1}$ and $\vartheta=\Ad(x)\theta$. Then $s$ is in the level and
\[
          N_\theta(s x)=N_\vartheta(s)N_\theta(x)=1 .
\]
By \eqref{eq:cohK} write $s x=k\theta(k)^{-1}$ in the level. As $s$ centralizes $\gamma$, $k^{-1}\gamma k$ is fixed by $\theta$ and still in the level. It descends into the lower level. Combining these conjugations gives the required lower element.

We have proved both support directions. The splitting maps and the cyclic arguments of Section~\ref{sec:bcend} give the required norm root in each point stabilizer and equal-norm conjugacies there and in the full centralizer. The polynomial and compactness calculation gives \eqref{eq:orbitmatch}. The orbit argument of that subsection therefore gives the matching, including equality of stabilizers, for every torus unit upstairs and every separating dominant $\mu$. The finite levels and the bound on $\ell$ were chosen before these elements. This completes the matching proof.

\subsection{Completion of fixed-place transfer}\label{sec:finish}

\sectionopening{In this subsection, we prove the transfer theorem of Section~\ref{sec:global} by induction on the rank, using the Levi subgroup for escape and the rank comparison otherwise.}

We assemble the argument, keeping the prime-degree threshold independent of the field and the place.

\begin{lemma}\label{ed:countable-shifts}
For either fixed system of shifts of Section~\ref{sec:kat} there is a countable set $D\subset\C^\times$, independent of the levels away from the specified place, such that every occurrence $\eta$ on the full adelic quotient satisfies
\[
 x_\eta\in\operatorname{span}_{\R}\{\alpha:\eta^{\alpha^\vee}\in D\}.
\]
The same $D$ works for all subdiagrams.
\end{lemma}
\begin{proof}
Work first on the whole quotient on each side with the specified local shifts, before imposing any away level. For fixed shift data the exact characters are countable, by separability and the finite-dimensional reducing spaces of Lemma~\ref{ed:shift-cyclic}: choose a unit eigenvector $v_\eta$ for each exact character $\eta$ and a countable dense subset of these. Each $v_\eta$ pairs nontrivially with a member of the dense subset, so its projection to the finite-dimensional reducing module generated by that member is a nonzero joint eigenvector with character $\eta$; and only finitely many characters occur in that module (ratios of eigenvalues at $\mu$ and $\mu+e_i$, $\mu$ sufficiently interior).

An approximate sequence which does not tend weakly to zero gives an exact eigenvector by the orthogonal-complement argument above. For escaping characters we prove, by a separate induction on the rank of the subdiagram, the claim: for each subdiagram with its fixed shift systems there is a countable set $D$ such that every occurrence realized by a uniformly continuous sequence on the whole quotient satisfies the countability condition of Lemma~\ref{lem:iso} relative to $D$.

The exact characters have just been treated. For an escaping character Theorem~\ref{th:escape} gives a uniformly continuous occurrence on the smaller quotient, with no requirement of weak nullity on that quotient. The claim for that smaller rank gives the countability condition relative to its set $D_{M_i}$. Restriction on the span of the Levi simple roots is injective by invertibility of the principal Cartan submatrix.

Also $x_\eta$ already lies in that span by Theorem~\ref{th:escape}. Thus the smaller span identity lifts to one for $x_\eta$ using the subsystem roots $\beta$ with $\eta^{\beta^\vee}\in D_{M_i}$. Applying $w_0$ gives one for $x_\chi$ with the same set of values, since $\chi^{(w_0\beta)^\vee}=\eta^{\beta^\vee}$. Hence $D$ may be taken as the union of the set constructed above for the non-escaping characters with the finitely many sets $D_{M_i}$.

This proves the countability condition. The induction takes place on the whole quotient at each rank, before any levels are chosen, so $D$ depends only on the shift systems.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hyp:bc}]
Apply Lemma~\ref{ed:countable-shifts} to both fields. At fixed prime degree take the union of the two countable sets for the two systems, including all coroot values of the exact characters at every rank. Only after fixing $D$ do we choose the away levels, next the kernel, then $P$ and $k$, and finally the cutoff constants.

Induct on rank over all subdiagrams, allowing disconnected diagrams and isolated vertices, for the following claim. A dominant occurrence $\chi$ for the indicated modified shifts downstairs gives spherical occurrence at $\chi$ upstairs. In rank zero this is immediate. The single hypothesis $\ell\nmid|W|$ suffices throughout: a subset of simple reflections generates a subgroup of $W$ preserving the span of the corresponding roots, acting there as the Weyl group of the subdiagram (simple-root formulas with the principal Cartan submatrix), so the order of the latter divides $|W|$. If $\chi$ escapes, use Theorem~\ref{th:escape}. The restricted $\eta$ is dominant since the relevant coroots have nonnegative coordinates. Apply the smaller-rank claim with the same modified shifts downstairs.

This gives spherical occurrence of the restricted tuple upstairs without a further power. The relation $|\eta^\lambda|=1$ in Section~\ref{sec:extract} gives the span condition of Proposition~\ref{prop:genlevi}, so that proposition gives the full $\eta$ upstairs. Use Weyl invariance to get $\chi$.

Suppose now that $\chi$ does not escape. There is a nonzero simultaneous exact eigenvector downstairs by the argument in Lemma~\ref{lem:iso}. It is fixed by $\mathcal I_S$ and survives projection to a sufficiently small away level by continuity. Choose this level from the family of Proposition~\ref{hyp:loops} and fix the resulting pair of levels throughout.

The real group acts unitarily on this closed eigenspace. The kernel of Section~\ref{sec:isolate} gives unit vectors $v_j$ there with $\|Tv_j-v_j\|\to0$. Writing $T=\pi(f)$ for the compactly supported convolution at this level gives
\[
 \|\pi(t)v_j-v_j\|\le 2\|Tv_j-v_j\|+\|f(t^{-1}\cdot)-f\|_1 .
\]
The second term tends to zero uniformly in $j$ as $t\to1$ (continuity of translation in $L^1$), and a finite initial segment is handled by strong continuity. Hence the sequence does not tend weakly to zero, and there is a nonzero simultaneous exact eigenvector with $T=1$.

If the spherical occurrence upstairs fails, Section~\ref{sec:kat} gives absence of the full shift occurrence there. Restricting to the matched away level preserves this absence, since any approximate eigensequence on that subspace is one on the full space. Apply Lemma~\ref{lem:iso} to the two spaces of finite-level vectors, with the nonzero weight differences as linear forms.

All approximate eigenvalues with $T=1$ are covered by the countability condition, since approximate fixed vectors of $T$ are uniformly continuous as just proved. The same holds upstairs for $T'$. Use the cyclic spaces in the full representation from Section~\ref{sec:kat}. The projections to away levels and the real convolution commute with every local compression, hence fix the cyclic space of a vector they fix.

At the distinguished place the whole cyclic space is already fixed by $\mathcal I_S$, which contains the imposed subgroup $\mathcal I^+$. This gives the required reducing spaces inside the selected levels. The target character cannot escape downstairs, and is absent upstairs. Consequently a common polynomial and exponent give an idempotent of positive rank downstairs and zero upstairs. One can take $k\ge1$ by increasing it.

In Proposition~\ref{prop:ranktrace} take $B_n=P(U)^n$ on the two finite-level spaces, extended by zero on their orthogonal complements. Indeed $U_\mu U_\nu=U_{\mu+\nu}$, and the sum stays in the separating cone. Upon compression to level $\mathcal I^+$, the $\mathcal I_S$ average on each side of a translation amounts to uniform averaging over the unit torus image.

The two unit factors commute with the translation and normalize $\mathcal I^+$, so they combine into one uniform unit. In formulas, on the lower finite-level space the shift is
\[
       \frac{q_v^{d\langle\rho,\mu\rangle}}{|B_w|}
       \sum_{t\in B_w} C_{a_\mu N(t)},
       \qquad B_w=T(\OO_w)/T_1(\OO_w),
\]
where unit representatives are understood and image elements are counted with multiplicity. The upper sum uses the original $t$ and the upper translation. To fix a single list of letters for the truncation estimate, take representatives of $B_w$ including one. For $\mu=\sum_{a=1}^n\mu_a$ in the expansion of $P^n$ write $a_\mu N(t)=(a_{\mu_1}N(t))a_{\mu_2}\cdots a_{\mu_n}$ and use the same rule upstairs.

Both lists are finite and independent of $n$ since the individual $\mu_a$ lie in the fixed support of $P$. The preceding norm observation and $q_v^d=q_w$ give the same linear combination on both sides. Thus Proposition~\ref{hyp:loops} applies, and Section~\ref{sec:cut} supplies the truncations. The rank identity of Proposition~\ref{prop:ranktrace} then gives $0=r'=\sum_i\operatorname{rank}P_i>0$, a contradiction.

Finally if $g$ is spherical downstairs, Section~\ref{sec:kat} gives a sequence converging to a Weyl translate of $g$ whose $d$th powers are dominant occurrences for the modified shifts. The claim, closedness upstairs and Weyl invariance imply spherical occurrence at $g^d$ there. This proves Theorem~\ref{hyp:bc}.
\end{proof}

\paragraph{Limits of the deduction.}
The proof concerns the joint approximate spectrum at a single designated place, with no level fixed elsewhere. It does not construct a global lift of any prescribed irreducible representation. Applying Theorem~\ref{th:conditional} still requires the uniform omitted-value assertion in Hypothesis~\ref{hyp:gap}, or just the projectors in Corollary~\ref{cor:onedet}.

Sections~\ref{sec:omit}--\ref{sec:av} isolate the uniformity statements along one route, and Theorem~\ref{thm:onlydegree} states the degree vanishing sufficient for that route. The proof in Sections~\ref{sec:gxhclose}--\ref{sec:gxhspectrum} uses a different incidence. Corollary~\ref{cor:cusp} gives the equivalent rank-one operator question independently of either vanishing argument.

\section{Hecke operators and galleries}

\subsection{Lattices on words of reflections}\label{sec:words}

\sectionopening{In this subsection, we construct the lattices on which we shall calculate the traces of Section~\ref{sec:omit}.}

We return to the trace problem of Section~\ref{sec:omit}. This part of the argument, which is unconditional but does not by itself prove Hypothesis~\ref{hyp:gap}, starts with the smallest faithful module in Section~\ref{sec:polar}. The representations needed will be summands of tensor products of such modules, including external products on two diagrams.

We construct projections on words of simple affine reflections, lift them from a polynomial specialization, and compute their endpoint multiplicities and moments. We then explain what the annihilator of Section~\ref{sec:poly} proves for traces on these words.

The word lattices are unshifted Bott--Samelson bimodules. For background compare the subexpression convention of Elias and Williamson \cite[pp.~16--17, Example 2.9]{EW} and the localization formulas of Abe \cite[\S2.4, (2.1) and Lemmas 2.10--2.14, pp.~6--7]{Abe}. The specialization here keeps the affine endpoint as an index even when its action on polynomials ceases to distinguish translations. This point affects which matrices are allowed.

\subsubsection{Roots, length and signs}

\sectionopening{Here we fix the signs of the affine roots used in the divisor calculation of Section~\ref{sec:projectors}.}

Use the original Chevalley root system $\Phi\subset X$ with positive system $\Phi^+$, finite Weyl group $W$, and $Y=\sum\Z c_i$. Put $b=|\Phi^+|$. For $\mu=\sum m_i c_i$ set $\operatorname{ht}\mu=\sum m_i$. This is a height on the \emph{dual} root lattice. Write $R=\operatorname{Sym}_{\C}(X_\C\oplus\C\delta)$ with linear forms of degree one and fraction field $\mathcal K$.

Put $R_0=R/(\delta)$ (the subscript refers to specialization, not degree). Let $W_a=Y\rtimes W$ act on this polynomial ring by
\[
  (t_\nu w)\lambda=w\lambda+\pair{w\lambda}{\nu}\delta,\qquad
  (t_\nu w)\delta=\delta .
\]
Write $\bar x=w$ and $\nu(x)=\nu$ if $x=t_\nu w$. Affine roots are $a=\alpha+j\delta$ ($\alpha\in\Phi$, $j\in\Z$); $a>0$ means $j>0$, or $j=0$ and $\alpha>0$. The reflection $s_a=t_{j\alpha^\vee}s_\alpha$ satisfies $s_a\lambda=\lambda-\pair{\lambda}{\alpha^\vee}a$.

In each component let $\theta$ be the dominant root of maximal length. Reflecting a positive root at simple roots with negative pairing increases its coefficient sum, so the process stops at a dominant root. A dominant nonzero root of the component has full support (a missing neighbour of the support gives a negative pairing). Hence two dominant roots of the component have positive inner product, one having full support and the other a positive simple pairing. If $\theta$ is long and $\gamma\ne\theta$ is dominant, then $\pair{\gamma}{\theta^\vee}=1$ by integrality and Cauchy--Schwarz, so $\gamma-\theta\in\Phi$ with $\pair{\gamma-\theta}{\theta^\vee}<0$, whence $\gamma-\theta<0$ by dominance of $\theta$; exchanging the roles excludes two distinct dominant long roots. This gives existence, uniqueness and the highest-root property (sign property of Section~\ref{sec:lie}); in particular the long roots of the component form a single orbit.

The simple affine roots are the $\alpha_i$ and one $\delta-\theta$ per component; their reflections generate $W_a$. Indeed they give the translations by coroots of long roots, and the long roots span each component (reflection argument of Section~\ref{sec:polar}). If $\alpha_i$ is short, take a long $\beta$ with $\pair{\alpha_i}{\beta^\vee}\ne0$; then $|\pair{\alpha_i}{\beta^\vee}|=1$ and $\beta^\vee-s_i\beta^\vee=\pair{\alpha_i}{\beta^\vee}c_i$, so $c_i$ is a signed difference of two coroots of long roots.

By the highest-root property a positive affine root has nonnegative coordinates on the simple affine roots of its component. A simple reflection $s$ changes only the $a_s$-coordinate, hence permutes the positive roots other than $a_s$. Every positive affine root $a$ reduces to a simple one by decreasing the coordinate sum: if $a$ is not simple, its finite part has positive inner product with the finite part of some $a_s$ in its expansion (its squared norm is positive), and $s a$ is positive of smaller sum. Likewise with signs reversed.

Write $s$ for the simple reflections, $a_s$ for their positive affine roots and $\ell$ for the word length. In a reduced expression $s_1\cdots s_l$ the walls $s_1\cdots s_{j-1}a_{s_j}$ are pairwise distinct up to sign, since equality of two conjugated reflections would allow deleting the two letters. Appending $s_j$ changes $\{a>0:x^{-1}a<0\}$ by exactly that wall; the set starts empty, so each change is an addition and the set has $\ell(x)$ elements. Hence
\[
 a>0,\ xa<0\ \Longrightarrow\ \ell(xs_a)<\ell(x),\qquad
 a>0,\ xa>0\ \Longrightarrow\ \ell(xs_a)>\ell(x),
\]
the first by deleting the corresponding letter of a reduced expression for $x$, the second by applying the first to $xs_a$; in particular $\ell(xs)=\ell(x)\pm1$. On $W$, $\ell$ is the finite length, since $w\in W$ inverts only roots with $j=0$; the longest element of $W$ inverts all simple, hence all positive, finite roots, so has length $b$.

\subsubsection{The word lattice and its duality}

\sectionopening{Here we define the pairing on a word lattice which gives the intersection pairing in Section~\ref{sec:support}.}

For a word $u=s_1\cdots s_l$ index coordinates by $\epsilon\in\{0,1\}^l$. Its endpoint is $x_\epsilon=s_1^{\epsilon_1}\cdots s_l^{\epsilon_l}$. Put
\[
 p_\epsilon=\prod_{j=1}^l\bigl(
       s_1^{\epsilon_1}\cdots s_{j-1}^{\epsilon_{j-1}}a_{s_j}\bigr),
 \qquad e_\epsilon=(-1)^{\sum_j\epsilon_j}p_\epsilon .
\]
Thus $(-1)^{\sum_j\epsilon_j}=\det\bar x_\epsilon$. The empty word has one coordinate $\emptyset$, with $x_\emptyset=p_\emptyset=e_\emptyset=1$. A lattice here is a graded $R$-submodule of the localized coordinates, with the ordinary left action and right action $(v f)_\epsilon=v_\epsilon x_\epsilon(f)$. Set $H_\emptyset=R$. For a letter $s$ followed by a word $u$, set
\begin{equation}\label{eq:cons}
 (v_0,v_1)\in H_{su}[d]\quad\Longleftrightarrow\quad
      v_0\in H_u[d],\qquad
      (v_0-s v_1)/a_s\in H_u[d-1].
\end{equation}
Here $[d]$ is the degree-$d$ part and $s$ acts on arrays entrywise. With $\uparrow v=(v,sv)$,
\[
 H_{su}=\{\uparrow v+(a_sz,0)\}=\{\uparrow v+a_s\uparrow z\}\qquad(v,z\in H_u)
\]
(solve for half the sum and half the divided difference); the second parametrization is free over the right polynomial action.

By \eqref{eq:cons} and $a_s\mid f-sf$, the lattice is closed under both polynomial actions and entrywise products. It is also left free. For a single letter it has left basis $(1,1),(a_s,0)$, and for concatenation the identification is
\begin{equation}\label{eq:pairwords}
 H_u\otimes_R H_v\simeq H_{uv},\qquad
       (f\otimes g)_{\epsilon,\eta}=f_\epsilon x_\epsilon(g_\eta).
\end{equation}
For one initial letter the generators $\uparrow v,(a_s z,0)$ give exactly this map, injective by the recovery formula for $v,z$ (right basis $(1,1),(a_s,0)$ of $H_s$); induction gives \eqref{eq:pairwords} and left freeness. The two-sided basis statements also follow from $R=R^s\oplus a_s R^s$ via even and odd parts.

By \eqref{eq:cons}, $p_\epsilon$ times the $\epsilon$-th coordinate vector lies in $H_u$. Hence localizing $H_u$ at the affine roots gives all coordinates, and a change from localized coordinates to any polynomial basis has only root factors in its denominators.

A map $A:H_u\to H_v$ of degree $d$ is a matrix over $\mathcal K$ with
\[
 A_{\eta\epsilon}\ne0\ \Longrightarrow\ x_\eta=x_\epsilon,\qquad
 A(H_u[j])\subseteq H_v[j+d]\quad(j\in\Z).
\]
Its entries are homogeneous of degree $d$ (evaluate on the single-coordinate vectors above), and $A=0$ if $d<-|u|$. The tensor of maps $A,B$ has entries $A_{\epsilon'\epsilon}x_\epsilon(B_{\eta'\eta})$; e.g.\ adjoining a first letter gives $\diag(A,sA)$.

Reversal of the letters, denoted $u^*$, gives the map
\[
       (\mathcal R_u f)_{\epsilon^*}=x_\epsilon^{-1}(f_\epsilon).
\]
It exchanges the left and right actions and maps $H_u$ to $H_{u^*}$: for one letter by the congruence modulo $a_s$, in general by \eqref{eq:pairwords} with the factors reversed. Reversing the product of walls gives $e_{\epsilon^*}=x_\epsilon^{-1}p_\epsilon$. Define
\[
               \int_u f=\sum_\epsilon f_\epsilon/e_\epsilon .
\]
Then $\int_uH_u[d]\subseteq R[d-|u|]$, and $(f,g)\mapsto\int_ufg$ is perfect with this degree shift. For one letter its Gram matrix in the left basis $(1,1),(a_s,0)$ is
$\left(\begin{smallmatrix}0&1\\1&a_s\end{smallmatrix}\right)$.
For concatenation integrate the last factor first, using $e_{\epsilon,\eta}=e_\epsilon x_\epsilon(e_\eta)$: for a left basis $h_j$ of the second factor with dual basis $h'_j$, the pairings of $f\otimes h_j$ with $g\otimes h'_k$ form a direct sum of mutually dual copies of the pairing on the first factor. Induction proves both assertions.

The transpose of $A:H_u\to H_v$ for this pairing has entries $A_{\eta\epsilon}p_\epsilon/p_\eta$ at $(\epsilon,\eta)$, since the signs agree where $A_{\eta\epsilon}\ne0$. Composing it on both sides with reversal gives $A^\vee:H_{v^*}\to H_{u^*}$, with
\[
 \deg A^\vee=d+|u|-|v|,\qquad (AB)^\vee=B^\vee A^\vee,\qquad A^{\vee\vee}=A,
\]
since at equal endpoints the ratio of reversed wall products is the inverse endpoint applied to the original ratio. The correspondence of $A$ is the vector
\begin{equation}\label{eq:bent}
  [A]_{\eta,\epsilon^*}=A_{\eta\epsilon}p_\epsilon
         \quad\text{in }H_{v u^*}[|u|+d].
\end{equation}
It is supported on endpoint one. Membership: for $f\in H_v$, $g\in H_u$ the wall formula gives $\int_{vu^*}[A]\,(f\otimes\mathcal R_ug)=\int_vf(Ag)$; apply perfection and \eqref{eq:pairwords}. Conversely, division by $p_\epsilon$ and the same pairing turn any vector of $H_{vu^*}[|u|+d]$ supported on endpoint one into such a map. For $A,B$ with the same source and target, substitution gives
\[
     \int_{v u^*}[A][B]
       =\sum_{\eta}\det(\bar x_\eta)\,(A B^{\rm t,int})_{\eta\eta},
\]
where $B^{\rm t,int}$ denotes the transpose for the integral pairing, before reversal.

\subsubsection{Three triangular bases}\label{sec:tri}

\sectionopening{Here we order the subexpressions in three ways to control the supports of the cycles in Section~\ref{sec:support}.}

Let $\mathcal P$ be one of: the positive affine roots, the negative affine roots, or the affine roots with positive finite part. Draw arrows
\[
       x\longrightarrow x s_a
          \quad\text{when }a\in\mathcal P,\quad xa>0.
\]
Write $x\preceq y$ if $y$ is reachable from $x$ (including $x=y$). This is an order, since a height function $h$ strictly increases along arrows: $h=\ell$, resp.\ $h=-\ell$, for the first two choices; for the third choose $\rho$ with $\pair{\rho}{c_i}=1$, evaluate at $\delta=1$ and at a regular point of the positive chamber so close to zero that all positive affine roots are positive, and let $h(x)$ be minus the value of $x\rho$, which increases since $x s_a\rho=x\rho-\pair{\rho}{\alpha^\vee}xa$ and $\alpha>0$. For simple $s$,
\[
 x\prec sx\iff x^{-1}a_s\in\mathcal P,
\]
and then $x\to sx$ is a single arrow. Every pair differing by a reflection is comparable in the same way.

Put $d_{\mathcal P}(\emptyset)=0$ and, for $\epsilon=(c,\eta)$ in $su$,
\[
 d_{\mathcal P}(\epsilon)=d_{\mathcal P}(\eta)+
 \begin{cases}0,&s^cx_\eta\text{ is the earlier element of }\{x_\eta,sx_\eta\},\\ 1,&\text{otherwise}.\end{cases}
\]
In right coordinates $r_\epsilon=x_\epsilon^{-1}v_\epsilon$ the right action of $f$ is multiplication by $f$, and the left action is multiplication by $x_\epsilon^{-1}f$ in coordinate $\epsilon$.

\begin{lemma}[Triangular bases]\label{lem:tri}
In right coordinates there is a homogeneous right basis indexed by $\epsilon$, with degrees $d_{\mathcal P}(\epsilon)$, whose matrix $U$ and inverse have entries in the localization at the roots, and
\[
 U_{\eta\epsilon}\ne0\ \Longrightarrow\ x_\epsilon\preceq x_\eta .
\]
The inverse satisfies the same support condition.
\end{lemma}
\begin{proof}
\emph{Preliminary observation.} Suppose $U$ is block triangular for a total order refining $\preceq$ on the finite set of endpoints, with columns a polynomial basis in right coordinates. Then $U^{-1}$ is block triangular too (block inversion; the diagonal blocks are square and invertible), and both have only root denominators (single-coordinate vectors). We remove the blocks connecting $\preceq$-incomparable endpoints in order of increasing distance in the total order.

Let $x$ precede $y$ at the given distance with $x\not\preceq y$. For a linear form $\lambda$ let $D_\lambda$ be diagonal with value $z^{-1}\lambda$ on block $z$, and put $B=U^{-1}D_\lambda U$, a polynomial matrix by the left lattice action. At shorter distances all off-diagonal blocks of $U,U^{-1},B$ vanish unless directed by $\preceq$ (for $U^{-1}$ expand in strictly triangular blocks). The $(y,x)$ blocks of $D_\lambda U=UB$ give
\[
 B_{yx}=(y^{-1}\lambda-x^{-1}\lambda)\,U_{yy}^{-1}U_{yx},
\]
since an intermediate term would need $x\preceq z\preceq y$. For each root $a$ some $\lambda$ makes the displayed difference not divisible by $a$: otherwise $x^{-1}y$ acts trivially on linear forms modulo $a$, so its finite part is orthogonal and differs from $1$ by a map with image in the line of the finite root, i.e.\ is $1$ or the reflection in this root. In the first case the translation is $0$, as $a\nmid c\delta$ for $c\ne0$; in the second the $\delta$-coefficient forces exactly the affine reflection $s_a$. Both contradict incomparability, so $U_{yy}^{-1}U_{yx}$ is polynomial. Subtracting from block column $x$ the block column $y$ times this matrix (of the right degrees, the columns being homogeneous) kills the $(y,x)$ block without changing blocks at smaller distance or other blocks at the same distance. Finitely many such steps give the required support for $U$ and $U^{-1}$.

The preliminary basis is constructed by induction, prepending $s$; the empty word is clear. For a fixed old column $b$ with index $x$, put $\gamma_z=z^{-1}a_s$ and take
\[
      (b,b),\qquad
      \big((\gamma_z b_z)_z,(-\gamma_z b_z)_z\big),
\]
with $z$ the endpoint of the old coordinate, including all coordinates at that endpoint. These are $\uparrow v$ and $a_s\uparrow v$ in right coordinates, hence form a basis as $b$ varies. Let $X$ be the earlier of $x,sx$ and subtract $\gamma_X$ times the first column from the second; as $\gamma_{sX}=-\gamma_X$, the second then vanishes at every new coordinate with endpoint $X$. Index the first column by $X$ and the second by $sX$; the degrees are as required.

Order the pairs $\{z,sz\}$ by $h(z)+h(sz)$ (ties broken arbitrarily), the earlier member first within each pair. This refines $\preceq$: for an arrow $z\to zs_a$, either $za=a_s$ and the arrow lies inside the pair, or $s(za)>0$, so $sz\to szs_a$ is also an arrow and the pair height strictly increases.

Thus every nonzero entry in either new column belongs to the same pair or a later one by the old support condition, and the subtraction killed the only forbidden block within the pair. The preliminary observation finishes the induction.
\end{proof}

For the third order write $\lambda(x)=-\bar x^{-1}\nu(x)$. Along an arrow associated to $a=\alpha+j\delta$,
\begin{equation}\label{eq:semiorder}
 \lambda(xs_a)=\lambda(x)+(j+\pair{\bar x\alpha}{\nu(x)})\alpha^\vee .
\end{equation}
Thus along an arrow either $\lambda$ is unchanged or $\operatorname{ht}\lambda$ strictly increases. For the negative-root order $1$ is maximal, as $\ell(1)=0$.

\subsubsection{Lifting maps from the specialization}\label{sec:liftword}

\sectionopening{Here we lift the homogeneous maps needed for the two projectors of Section~\ref{sec:projectors} from the finite root system.}

Let $H_u^0$ be the lattice over $R_0$ defined by \eqref{eq:cons} with each affine root replaced by its finite part and each action by the finite action; its maps are required to preserve the full endpoints $x_\epsilon$. Polynomial bases from \eqref{eq:cons} specialize to polynomial bases, so $H_u^0=H_u/\delta H_u$. Every matrix of a map over $R$ specializes: $p_\epsilon$ times any column is polynomial and $p_\epsilon\not\equiv0\bmod\delta$.

\begin{proposition}\label{prop:liftword}
For words $u,v$ the sequence of homogeneous map spaces
\[
 0\longrightarrow \Hom^{d-1}(H_u,H_v)
   \xrightarrow{\ \delta\ } \Hom^d(H_u,H_v)
   \longrightarrow \Hom^d(H_u^0,H_v^0)
   \longrightarrow 0
\]
is exact. In the last space preservation of the \emph{full} endpoint is essential.
\end{proposition}
\begin{proof}
Kernel: divide by $\delta$ in polynomial bases; this preserves zeros between distinct endpoints. Surjectivity for $u=\emptyset$, where a map is a vector supported at endpoint one: take Lemma~\ref{lem:tri} for the negative-root order. As root factors stay nonzero modulo $\delta$, $U$ and $U^{-1}$ specialize to mutually inverse matrices, giving a right basis after specialization. By triangularity of $U^{-1}$ a specialized vector supported at $1$ has coefficients only on columns indexed by $1$, and these columns are supported at $1$ already over $R$; lifting the coefficients homogeneously gives the lift.

For the induction we spell out the adjunction
\[
       \Hom^d(H_{su},H_v)
             \simeq \Hom^{d+1}(H_u,H_{sv}).
\]
It sends $(A_0,A_1)$ to $\binom{a_sA_0}{a_s\,sA_1}$, which respects endpoints as $s^2=1$. At a vector $z$ the first component of the value is $A(a_s z,0)$ and the divided difference in \eqref{eq:cons} is $A(\uparrow z)$; by the generators this gives integrality in both directions, and the inverse divides by $a_s$ and applies $s$ to the second block. The same formulas hold after specialization, with the full endpoint rule on both sides. Move the letters of the source to the target, lift, and move them back.
\end{proof}

\subsubsection{One expansion for all cyclic traces}\label{sec:reducewords}

\sectionopening{Here we reduce cyclic traces to the common expansion used for the chamber operators in Section~\ref{sec:character}.}

Fix $Q>1$. A \emph{trace} is a family of linear maps $t_u$ on the degree-zero endomorphisms of $H_u$, with values in a complex vector space, such that
\[
          t_v(AB)=Q^i t_u(BA)
\]
for all $A:H_u\to H_v$ of degree $i$ and $B:H_v\to H_u$ of degree $-i$. The same definition applies to specialized words.
\begin{proposition}\label{prop:identitywords}
For each degree-zero endomorphism $C$ of a word there exist finitely supported coefficients $c_u\in\C$, independent of the trace, such that
\[
                       t(C)=\sum_u c_u t_u(1)
\]
for every such trace.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:tri} for the negative-root order and put $U_x=\{z:x\preceq z\}$. By the supports of $U$ and $U^{-1}$, a vector is supported on an upward closed set iff its expansion uses only basis columns indexed there; this also holds after specialization. Hence, for $x$ minimal in the support of $v$, the columns of $v$ at $x$ give a vector supported in $U_x$ with the same $x$ block as $v$.

We use the same observations for a single coordinate at endpoint $x$ with lattice the polynomial ring, and after adjoining any letters to that coordinate. The proof of Lemma~\ref{lem:tri} starts equally well with this basis of rank one.

If $x\prec sx$ then $sU_x=U_x$: along a chain of arrows from $x$ follow the current point and its $s$-translate; an arrow that does not remain an arrow interchanges the two, and nothing lies strictly between $x$ and $sx$ since their lengths differ by one. Given $v$ supported in $U_x$, the vector
\[
          \frac12\big(a_s\cdot\uparrow v-(\uparrow v)\cdot (x^{-1}a_s)\big)
\]
(left and right actions) is supported in $U_x$, vanishes at $x$ and equals $a_s\uparrow v$ at $sx$; its columns at $sx$ give a vector supported in $U_{sx}$ with the same value at $sx$ (the zero vector if this value is zero). After specialization reduce all polynomial factors.

Let $D_x$ be a reduced word for $x$ and $t=(1,\ldots,1)$. By induction and the stability above all endpoints of $D_x$ lie in $U_x$, and by length only $t$ has endpoint $x$. We need two facts.

\smallskip\noindent
\emph{Columns.} For homogeneous $v\in H_u[d]$ supported in $U_x$ there is a degree-$d$ map $H_{D_x}\to H_u$ whose column $t$ has $x$ block $v|_x$. For $x=1$ this is immediate. For $x=sy$ with $D_x=sD_y$, the construction above gives a vector of $H_{su}[d+1]$ supported in $U_y$ and equal to $a_s\uparrow v$ at $y$; apply induction and invert the adjunction of Proposition~\ref{prop:liftword}. Its second block is the required column.

\smallskip\noindent
\emph{Linear forms.} An integral homogeneous linear form on $H_u$ supported at $x$, with values in the rank-one lattice at $x$, lifts to the $t$-coordinate of a map to $H_{D_x}$ of the same degree. (Integral: polynomial sections have polynomial image.) Call a degree-zero map $P$ surjective on supports if in every degree, for each $y$, every section supported in $U_y$ is the image of a section supported in $U_y$.

It suffices to find, for each $y$ and each section $z$ supported in $U_y$, some $w$ supported in $U_y$ with $Pw=z$ at the coordinates with endpoint $y$: a full section is then lifted by repeatedly subtracting such a lift of its leading part at a minimal point of its support, along a linear extension of $\preceq$; this terminates since new terms appear only later.

Projection of $H_{D_x}$ to coordinate $t$ is surjective on supports, since a polynomial in this coordinate lifts to the constant array.

The property passes from $P$ to $\diag(P,sP)$. Here $P$ preserves endpoints (so acts blockwise) and commutes with left multiplication by polynomials, and the second block of $\diag(P,sP)$ is $w_1\mapsto s(P(sw_1))$. Let $(z_0,z_1)$ be homogeneous of degree $d$ in the target, supported in $U_y$. The coordinate $\eta$ of $z_0$, resp.\ $z_1$, has endpoint $x_\eta$, resp.\ $sx_\eta$, so $sz_1$ (an array on the old word) is supported on $\{\eta:x_\eta\in sU_y\}$. Put $D=(z_0-sz_1)/a_s$, of degree $d-1$. By the preceding paragraph it suffices to find a lift supported in $U_y$ matching $(z_0,z_1)$ at the coordinates with endpoint $y$. By the single-arrow remark of Section~\ref{sec:tri} exactly one of $y$, $sy\ne y$ is earlier.

\emph{Case $y\prec sy$.} Then $sU_y=U_y$, so $z_0,D$ are supported in $U_y$, and by hypothesis $Pw_0=z_0$, $Pw'=D$ with $\deg w_0=d$, $\deg w'=d-1$, both supported in $U_y$. Put $w_1=s(w_0-a_sw')$. Then $(w_0-sw_1)/a_s=w'$, so $(w_0,w_1)$ lies in the source lattice in degree $d$ by \eqref{eq:cons}; its second block has endpoints in $sU_y=U_y$, and its image is $(z_0,\,s(z_0-a_sD))=(z_0,z_1)$.

\emph{Case $x'=sy\prec y$.} Then $U_y\subset U_{x'}=sU_{x'}$, so $D$ is supported in $U_{x'}$ and $D=Pv$ with $\deg v=d-1$, $v$ supported in $U_{x'}$. The construction above for $x'$ and $sx'=y$ gives $w$ of degree $d$ in the source, supported in $U_y$, equal to $a_s\uparrow v=(a_sv,a_s\,sv)$ at endpoint $y$. Using $sa_s=-a_s$,
\[
 (\diag(P,sP))(a_s\uparrow v)=(a_sD,\,s(P(s(a_s\,sv))))=(a_sD,\,a_s\,sD)=(z_0-sz_1,\,z_1-sz_0).
\]
If $x_\eta=y$ then $z_1$ vanishes at $\eta$ (endpoint $sy=x'\notin U_y$), so $a_sD=z_0$ there; if $sx_\eta=y$ then $x_\eta=x'\notin U_y$, so $z_0$ vanishes at $\eta$ and $a_s\,sD=z_1$ there. As the image of $w$ at endpoint $y$ depends only on $w$ there, $w$ is the required lift.

Hence a map from the empty word (supported at one) lifts through such a surjection. For general $u$, move all letters of $u$ to the target by adjunction, lift, and move them back; this is legitimate since the adjoint of $PA$ is $\diag(P,sP)$ times that of $A$. This proves the assertion about linear forms.

\smallskip
Now let $m$ be the greatest length of any nonzero target block of $C$. In the triangular basis, for a column $k$ at $x$ of length $m$ let $v^k$ be the corresponding section of degree $d_k$, and take the linear functional
\[
                z\longmapsto x\big((U^{-1}r(Cz))_k\big).
\]
It is integral of degree $-d_k$. Only coordinates at $x$ contribute ($U^{-1}$ allows only predecessors of $x$, and proper predecessors are longer), so the outer $x$ cancels the inverse endpoint action and this is an ordinary linear form supported at $x$. For $\ell(x)=m$, basis expansion gives
\[
       (Cz)|_x=\sum_{k:\,x_k=x}v^k|_x\,x\big((U^{-1}r(Cz))_k\big)\qquad(\text{on blocks of length }m).
\]
By the two facts each summand agrees on these blocks with some $A_kB_k$, where $A_k:H_{D_x}\to H_u$ has degree $d_k$ and $B_k:H_u\to H_{D_x}$ degree $-d_k$; as the other endpoints of $D_x$ are shorter, $C-\sum_kA_kB_k$ has smaller $m$. By cyclicity $t_u(A_kB_k)=Q^{d_k}t_{D_x}(B_kA_k)$. The $t$-coordinate of $B_kA_kz$ is $c_kz_t$ with $c_k\in\C$ (evaluate on the degree-zero constant array), so $B_kA_k-c_k1$ again has smaller $m$. Induction on $m$, ending at the zero map, gives one common expansion.
\end{proof}

\subsection{Constructing the two primitive projectors}\label{sec:projectors}

\sectionopening{In this subsection, we construct two primitive idempotents on the lattices of Section~\ref{sec:words}, one for $U$ and one for its dual.}

Representations in this subsection are $Y$-graded with $E_i^*=F_i$, and $[E_i,F_i]$ acts on weight $\mu$ by $\pair{\alpha_i}{\mu}$, equal to $A_{ij}$ for $\mu=c_j$.

\subsubsection{The divisor cocycle}

\sectionopening{Here we express the divisor of Section~\ref{sec:galleries} by a cocycle on the affine Weyl group.}

Let $l:W_a\to R[1]$ satisfy
\begin{equation}\label{eq:ample}
     l(xy)=l(x)+x l(y),\qquad l(s)=c_s a_s,\qquad c_s>0 .
\end{equation}
($l$ is a cocycle, $\ell$ the length.) For every word $u$, $(l(x_\epsilon))_\epsilon\in H_u$: in \eqref{eq:cons} its first part is the array for the shorter word and its divided difference is $c_s$.

For the geometric constructions we use an explicit cocycle. Let $\mathcal M$ be the multiset of weights of the original faithful Chevalley realization; it is $W$-stable by the rank-one representatives. Fix a strictly dominant vector $r\in Y$ separating distinct weights and for $\lambda,\beta\in\mathcal M$ put
\[
 d_x(\lambda,\beta)=\pair{\lambda}{\nu(x)}+
           \one_{\pair{\bar x^{-1}\lambda-\beta}{r}<0},
 \qquad L_j(\lambda)=j\lambda+\tbinom{j}{2}\delta .
\]
Put
\[
 l(x)=\sum_{\lambda,\beta\in\mathcal M}\bigl(L_{d_x(\lambda,\beta)}(\lambda)-L_{d_1(\lambda,\beta)}(\lambda)\bigr).
\]
The cocycle identity follows from
\[
    d_{xy}(\bar x\lambda,\beta)=\pair{\bar x\lambda}{\nu(x)}+d_y(\lambda,\beta),
\]
the quadratic term giving exactly the translation term of $x$ in $l(xy)-l(x)$. For $a_s=\alpha+j\delta$ we have $2l(s)=l(s)-s l(s)$, with coefficient of $a_s$
\[
           \sum_{\lambda,\beta}
        (d_s(\lambda,\beta)-d_1(\lambda,\beta))\pair{\lambda}{\alpha^\vee}.
\]
For finite simple $\alpha$ the indicator difference has the weak sign of $\pair{\lambda}{\alpha^\vee}$, since $s_\alpha$ subtracts $\pair{\lambda}{\alpha^\vee}\alpha$. For $\alpha=-\theta$ the difference also contains the summand $\pair{\lambda}{\alpha^\vee}$, which suffices as the indicator difference has modulus $\le1$. In both cases a term with $\lambda=\beta$ and $\pair{\lambda}{\alpha^\vee}>0$ (which exists by spanning and reflection) is positive. Thus \eqref{eq:ample} holds.

The contributions of $\lambda$ and $s_\alpha\lambda$ are equal, so $c_s\in\Z$. The formula is the character of the initial determinant divided by the changed one in a sufficiently large interval of loop powers: the slice from $u$ to $v-1$ has character $L_v(\lambda)-L_u(\lambda)$ (opposite sign if reversed), and the fixed upper cutoff cancels.

Choose $p\in X_\R$ with $\pair{p}{c_i}=-c_{s_i}$. Then
\begin{equation}\label{eq:lparts}
        l(x)=L(\nu(x))+xp-p,\qquad
        \kappa(\nu)=L(\nu)\bmod\delta
\end{equation}
for a function $L$ on $Y$, since the difference of the cocycles $l$ and $x\mapsto xp-p$ vanishes on $W$, hence is constant on right $W$-cosets. As translations act trivially after specialization, the cocycle identity makes $\kappa:Y\to R_0[1]$ additive and $W$-equivariant. It is injective: for $\nu\ne0$, $\kappa(\nu)$ is the sum of the walls $\alpha+j\delta$ of a reduced word for $t_\nu$, with coefficients $c_s>0$, modulo $\delta$; each wall is positive and sent negative by $t_{-\nu}$, so $\pair{\alpha}{\nu}>0$ (also if $j=0$), whence $\pair{\kappa(\nu)}{\nu}>0$. In particular $\kappa(\alpha^\vee)=c_\alpha\alpha$ with $c_\alpha\ne0$ by the $-1$ eigenspace of $s_\alpha$ (this $c_\alpha$ is not the $c_s$ of \eqref{eq:ample}).

\subsubsection{Specialized modules and divided differences}

\sectionopening{Here we use divided differences to describe the specialization of the lattices of Section~\ref{sec:words}.}

In this subsubsection a module is a graded lattice over $R_0$ whose coordinates carry finite weights $w\in W$ (the right action being through them), with a weight-preserving operator $\Omega$ of degree one; maps preserve weights and intertwine $\Omega$. Tensor products are as in \eqref{eq:pairwords} with finite actions, and $\Omega_{M\otimes N}=\Omega_M\otimes1+1\otimes\Omega_N$ in the same convention, so on a pair of coordinates the entries of $\Omega_N$ are acted on by the first weight. For specialized words $\Omega=\diag(\kappa(\nu(x_\epsilon)))_\epsilon$; by \eqref{eq:lparts} it is multiplication by the reduction of $l(x_\epsilon)$ minus right plus left multiplication by $p$, so it preserves the lattice. The tensor rule follows from $\nu(xy)=\nu(x)+\bar x\nu(y)$. By injectivity of $\kappa$, a map of specialized words preserves finite weights and intertwines $\Omega$ iff it preserves full endpoints.

We use the following two modules.
\begin{itemize}
\item The flag module $\mathcal F$ has one coordinate for each $w\in W$, weight $w$, operator zero, and polynomial sections $f$ satisfying
\[
                     f(w)\equiv f(s_\alpha w)\pmod\alpha
                          \qquad (\alpha\in\Phi).
\]
The congruences are preserved under multiplication and by the right action since $s_\alpha$ fixes all polynomials modulo $\alpha$.
\item The central module $\mathcal Z(V)$ is the free polynomial module on a graded dual representation $V$. A basis vector of weight $\mu$ has degree $\operatorname{ht}\mu$, weight one and operator
\[
                Z=\sum_i E_i-\diag_\mu\kappa(\mu),
\]
an operator on the whole space. By additivity of $\kappa$, $\mathcal Z(V\otimes V')=\mathcal Z(V)\otimes\mathcal Z(V')$.
\end{itemize}

A map of degree $d$ is \emph{factorizable} if it is a finite sum of composites $M\to H_u^0\to N$ of homogeneous maps whose degrees add to $d$. This is preserved by composition with arbitrary maps on either side and by tensoring on either side with a word. A module $M$ is a \emph{retract of words} if $1_M$ is factorizable.

For a finite reflection $r=s_\alpha$ a left reflection on $M$ is a degree-zero semilinear involution $J=n r$, acting first by $r$ on coefficients, which carries weight $w$ to $r w$, commutes with $\Omega_M$ and satisfies
\begin{equation}\label{eq:reflection}
                     (v-Jv)/\alpha\in M\qquad(v\in M).
\end{equation}
(It suffices to give $J$ over the fraction field, since \eqref{eq:reflection} implies that $J$ preserves $M$.) Take $s$ with $a_s\bmod\delta=\alpha$, and write $t=\kappa(\nu(s))$. Let $L_s$ have two free generators of degrees zero and one, both of weight one, with operator
\[
                      \begin{pmatrix}0&0\\ t/\alpha&t\end{pmatrix}.
\]
There is a degree-zero isomorphism
\begin{equation}\label{eq:splitletter}
 H_s^0\otimes M\xrightarrow{\ \sim\ }L_s\otimes M,\qquad
 (v_0,v_1)\longmapsto (v_0,(n v_1-v_0)/\alpha).
\end{equation}
By the two-element basis of the letter, \eqref{eq:cons} holds with $H_u$ replaced by $M$; thus $rv_1\equiv v_0\bmod\alpha M$ and $nv_1=J(rv_1)\equiv v_0$, as required. Conversely, for $v_0=y$, $v_1=r(n)(y+\alpha z)$ we get $rv_1=J(y+\alpha z)\equiv y$, using $n\,r(n)=1$. In the second branch $n$ carries $t+r(\Omega_M)$ to $t+\Omega_M$; the difference is the entry $t/\alpha$, and the weight change of $J$ cancels that of the second branch.

For an endomorphism $B$ of $M$, the endomorphism $1_s\otimes B$ becomes
\[
 \begin{pmatrix}B&0\\ -\partial_\alpha B&\sigma_\alpha B\end{pmatrix},
 \qquad \sigma_\alpha B=n r(B)r(n),\qquad
 \partial_\alpha B=(B-\sigma_\alpha B)/\alpha.
\]
For a finite simple letter $t=0$, so inclusion into the first summand and minus the projection from the second factor $\partial_\alpha B$ through $1_s\otimes B$: if $B$ is factorizable, so is $\partial_\alpha B$ (one degree lower), a single factorization through $u$ giving one through $su$. For any letter, even without a reflection on $M$, the maps $v\mapsto(\alpha v,0)$ into $H_s^0\otimes M$ (degree one) and $(v_0,v_1)\mapsto v_0$ out of it (degree zero) compose with $1_s\otimes B$ to $\alpha B$.

\begin{lemma}\label{lem:flag}
The flag is a retract of words with left reflections at every root. Its graded free bases on either side have degree polynomial $\Pi(T)=\sum_{w\in W} T^{\ell(w)}$.
\end{lemma}
\begin{proof}
Set $(Jf)(w)=r(f(rw))$; it preserves the congruences by conjugation. The quotient in \eqref{eq:reflection} is polynomial entrywise, satisfies the congruences at walls not proportional to $\alpha$ by cancelling $\alpha$, and at $w,rw$ because $r$ interchanges its two entries.

Put $\Delta=\prod_{\alpha>0}\alpha$. Multiplication by $\Delta\one_{\{1\}}$ factors through the empty word ($f\mapsto f(1)$, then multiplication by this column). On multiplication operators $\partial_\alpha$ is the divided difference $(1-J)/\alpha$ of the multiplier. Apply these along a reduced sequence of left simple ascents from $1$ to $w$: after $j$ steps the column vanishes in lengths $>j$ and at all elements of length $j$ except the current one, where only the reflected term contributes and is nonzero. At a longest element this is a nonzero degree-zero column, hence constant, as adjacent constant entries agree; rescaling shows that $\mathcal F$ is a retract of words.

The column for $w$ has degree $b-\ell(w)$. By the flag congruences a section supported in lengths $\le\ell(w)$ has value at $w$ divisible by $\prod\{\alpha>0:\ell(s_\alpha w)>\ell(w)\}$, a product of $b-\ell(w)$ roots (inversion formula), hence a nonzero scalar multiple of the leading entry just constructed. Subtracting multiples of the columns in descending lengths gives a free left basis; left multiplication by the longest element complements length, giving $\Pi$. The involution $f(w)\mapsto w(f(w^{-1}))$ interchanges left and right. To check the congruence at $w,rw$ for this involution, discard the outside $r$ modulo $\alpha$ and use the original congruence at the root $w^{-1}\alpha$.
\end{proof}

\subsubsection{A polynomial change of trivializations}

\sectionopening{Here we construct polynomial intertwiners for the Weyl action on the specialized modules of Section~\ref{sec:words}.}

Set $e=\sum_i E_i$. The dual module has operator $-Z^{\mathsf t}$. Here and below a representation map commutes with the raising, lowering and Cartan operators. Such a map preserves weights since the simple roots span $X_\R$.

\begin{lemma}\label{lem:centralhom}
Between central modules there are no negative-degree maps. The maps of degree zero are precisely the constant representation maps. There are polynomial matrices $N_w$ of degree zero, natural for these maps, such that
\begin{equation}\label{eq:twistN}
 Z N_w=N_w w(Z),\qquad N_{v w}=N_v v(N_w),\qquad
 N_{s_\alpha}\equiv1\pmod{\alpha}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\phi_{\lambda\mu}$ be the block from $\mu$ to $\lambda$ of a polynomial intertwiner. Via the strictly raising part $e$, $(\kappa(\mu)-\kappa(\lambda))\phi_{\lambda\mu}$ is, up to signs, a combination of blocks with strictly smaller $\operatorname{ht}\lambda-\operatorname{ht}\mu$. Induction from the least difference gives $\phi_{\lambda\mu}=0$ if $\operatorname{ht}\lambda<\operatorname{ht}\mu$, or if $\operatorname{ht}\lambda=\operatorname{ht}\mu$ and $\lambda\ne\mu$. In total degree $\le0$ a positive height difference forces negative polynomial degree; this gives vanishing in negative degree and leaves, in degree zero, constant weight-preserving $B$ commuting with $e$. By distinct weight shifts $D_iB:=E_i'B-BE_i=0$ for each $i$, and in the Hilbert--Schmidt product $D_i^*B=F_i'B-BF_i$. Writing $H_i=[E_i,F_i]$ and similarly for $H_i'$, we get
\[
 [D_i,D_i^*]B=H_i'B-BH_i=0 .
\]
Thus $\|D_i^*B\|^2=\|D_iB\|^2=0$.

For finite simple $s_i$ put $d_i=\kappa(c_i)$ and $N_{s_i}=\exp(d_iF_i)$ (a finite sum). With $X=d_iF_i$,
\[
 [Z,X]=d_i[E_i,F_i]+d_i^2F_i,\qquad [[Z,X],X]=-2d_i^2F_i,\qquad [[[Z,X],X],X]=0,
\]
so $N_{s_i}^{-1}ZN_{s_i}=Z+d_i[E_i,F_i]=s_i(Z)$. Multiply along any finite expression using the second rule in \eqref{eq:twistN}.

For two choices $N,N'$ at the same Weyl element, $N(N')^{-1}-1$ commutes with $Z$, has degree zero and strictly lowers heights. Hence it vanishes by the first part. This proves the product formula and $N_1=1$. Write $s_\alpha=v s_i v^{-1}$ with $\alpha=v\alpha_i$. Since $v(N_{s_i})\equiv1$ and $v s_i=s_\alpha v\equiv v$ on polynomials modulo $\alpha$,
\[
 N_{s_\alpha}=N_v\,v(N_{s_i})\,v s_i(N_{v^{-1}})
 \equiv N_v\,v(N_{v^{-1}})=1\pmod{\alpha}.
\]
Naturality follows from the exponentials.
\end{proof}

Write $M_V=\mathcal F\otimes\mathcal Z(V)$, $M'_V=\mathcal Z(V)\otimes\mathcal F$. As left lattices both are copies of the flag shifted by the heights of the weight vectors. For $M_V$ this follows by using the constant weight basis and moving its polynomial coefficients to the right action on the flag. At $w$ their operators are $w(Z)$ and $Z$. Thus
\begin{equation}\label{eq:swap}
      M_V\xrightarrow{\ \sim\ } M'_V,\qquad f(w)\longmapsto N_w f(w)
\end{equation}
is an isomorphism, since $N_{rw}=N_r\,r(N_w)\equiv N_w\bmod\alpha$ for $r=s_\alpha$, and likewise for inverses. A map $M'_V\to M'_U$ acts blockwise; on constant columns its block entries are polynomial and satisfy the flag congruences. By Lemma~\ref{lem:centralhom} it vanishes in negative degree, and in degree zero all blocks equal one representation map, since constants congruent modulo a root coincide. By \eqref{eq:swap} the same holds for $M_V$.

If $M$ has left reflections, so does $\mathcal Z(V)\otimes M$: use $N_rr$ on the first factor and the given reflection on the second. This respects the tensor relations as the first weight is one, is involutive and compatible with the operators by \eqref{eq:twistN}, and satisfies \eqref{eq:reflection} by subtracting one factor at a time.

\subsubsection{The smallest nonzero weights}

\sectionopening{Here we realize the modules generated by shortest dual roots as summands of the word lattices of Section~\ref{sec:words}.}

A module is \emph{small} if each nonzero weight is a shortest dual root (a coroot of a long root) in one component and zero in the others. Let $\mathcal V$ be the class obtained from such modules by taking finite sums, tensor products, duals and invariant summands. It contains the required exterior powers and their irreducible constituents (alternation is an equivariant projection; invariant subspaces have invariant orthogonal complements).

\begin{proposition}\label{prop:small}
If $M$ is a retract of words with left reflections for all finite roots and $V\in\mathcal V$, then $\mathcal Z(V)\otimes M$ has these same two properties. In particular $M_V$ and $M'_V$ are retracts of words.
\end{proposition}
\begin{proof}
The property passes to sums and summands (constant inclusions and projections) and to tensor products (apply it successively); duals of small modules are small, and duality respects sums and summands and reverses tensor products. So we may assume $V$ small and irreducible. If $V$ is supported in weight zero it is trivial, since $E_i,F_i$ shift weight. Otherwise, on a component where a nonzero weight occurs, both $\lambda=\theta^\vee$ and $-\lambda$ occur, as the multiplicities are $W$-invariant (characteristic polynomials in \eqref{eq:twistN}, triangularity, injectivity and equivariance of $\kappa$). Put $m=\operatorname{ht}\lambda>0$.

\emph{Claim:} every constant vector of height $j>0$ is $Zv$ for some $v$ of degree $j-1$. Take $f=\sum_ib_iF_i$ with $\sum_ib_i\alpha_i=\operatorname{ht}$, so $[e,f]$ acts by height. Then $e$ maps height $j-1$ onto height $j$: otherwise some nonzero functional $\xi$ supported in height $j$ has $\xi e=0$, and commuting $e$ leftwards, with $\xi f^a$ supported in height $j+a$, gives
\[
              \xi f^a e=-(aj+a(a-1)/2)\xi f^{a-1}
                 \qquad (a\ge1),
\]
and the least $a$ with $\xi f^a=0$ gives a contradiction. Write the vector as $ev$, $v$ constant of height $j-1$; then $ev-Zv$ is a sum of linear multiples of constants of height $j-1$, zero for $j=1$ (no dual root has height zero) and removed by induction for $j>1$. The same holds for $V^*$.

For any long root $\gamma$,
\[
       |\pair{\alpha}{\gamma^\vee}|\le1
          \quad(\alpha\in\Phi,\ \alpha\ne\pm\gamma)
\]
by integrality and the length inequality. Hence $\lambda+c_i$ is not a weight, as its pairing with $\theta$ is $\ge2$ and $\lambda+c_i\ne\lambda$. Choose a nonzero column $a$ of weight $\lambda$ and a nonzero covector $q$ supported at $-\lambda$. These are highest vectors in $V$ and $V^*$. Put $d=\kappa(\lambda)=c\theta$. Then $Za=-da,\ qZ=dq$.
 By the preceding paragraph choose a column $v$ and a covector $p'$ of degree $m-1$ with $Zv=a,\ p' Z=-q$. A covector of degree $j$ acts on a constant of height $h$ by a polynomial of degree $j+h$. Set
\[
       r=s_\theta,\qquad z=r(qN_r),\qquad z'=r(p'N_r).
\]
By \eqref{eq:twistN}, $zZ=-dz,\ z'Z=-z$, and $z\ne0$.

For $s$ at $\delta-\theta$, the second component of $\Omega_{L_s}(x,y)^{\mathsf t}$ is $cx-dy$. The two maps
\[
       B=(v,c^{-1}a):L_s\to\mathcal Z(V),\qquad
       C=\binom{d z'-z}{c z'}:\mathcal Z(V)\to L_s
\]
have degrees $m-1,m$. They intertwine the operators since $ZB=(a,-dc^{-1}a)$ and $CZ=(0,-cz)^{\mathsf t}$, writing the latter as a column of covectors. Put $\phi=BC$. It commutes with $Z$, has degree $2m-1$, and satisfies
\begin{equation}\label{eq:leadingphi}
                   Z\phi=-az\ne0,\qquad Z(Z\phi)=-d(Z\phi).
\end{equation}
By \eqref{eq:splitletter}, $L_s\otimes M$ is a retract of words. Thus $\phi\otimes1_M$ is factorizable.

On the orbit of $\theta$ define $r_0(\gamma)=\operatorname{ht}\gamma^\vee-\one_{\gamma>0}$. Then
\[
            r_0(s_i\gamma)=r_0(\gamma)
                   -\operatorname{sgn}\pair{\alpha_i}{\gamma^\vee}
\]
(direct for $\gamma=\pm\alpha_i$; otherwise by the length inequality and preservation of sign). Reflecting $\theta$ at simple roots with positive pairing until none remain ends at $-\theta$ (uniqueness of the dominant long root), after exactly $r_0(\theta)-r_0(-\theta)=2m-1$ steps.

At each step replace $\phi$ by $(\phi-\sigma_i\phi)/\alpha_i$, $\sigma_iD=N_{s_i}s_i(D)s_i(N_{s_i})$. This is polynomial by \eqref{eq:twistN}, commutes with $Z$ as $\sigma_iZ=Z$, has degree one less, and tensored with $1_M$ is still factorizable, by the factorization rule for the tensor reflection on $\mathcal Z(V)\otimes M$.

Over the fraction field decompose $Z\phi$ by left eigenvalues $-\kappa(\gamma^\vee)$; initially only $\gamma=\theta$ occurs, by \eqref{eq:leadingphi}. A term at $\gamma$ produces terms at $\gamma$ and $s_i\gamma$, so no $\gamma$ with $r_0(\gamma)$ below the current value along the path occurs, and at the next weight of the path only the reflected term of the current one contributes ($s_i$ is injective and $r_0$ drops by one); it is nonzero, eigenspaces of distinct eigenvalues being independent. Hence $Z\phi\ne0$ at the last step. Then $\phi$ is a constant representation endomorphism by Lemma~\ref{lem:centralhom}, hence a nonzero scalar by irreducibility (take an eigenspace). Rescaling proves the first assertion; the last follows by Lemma~\ref{lem:flag} and \eqref{eq:swap}.
\end{proof}

\subsubsection{Primitive corners and ranks}

\sectionopening{Here we compute the ranks of the two idempotents on the subexpressions of a word as in Section~\ref{sec:words}.}

\begin{theorem}\label{thm:primitive}
For an irreducible $U\in\mathcal V$ there exist a word $D$ meeting every affine simple node, an integer $i$ and maps
\begin{equation}\label{eq:retractU}
 p_D:H_D^0\longrightarrow M_U,\qquad
 j_D:M_U\longrightarrow H_D^0,\qquad
 p_D j_D=1,\qquad \deg p_D=i,\quad\deg j_D=-i.
\end{equation}
The specialized projector $j_Dp_D$ lifts to an idempotent $X_0$ on $H_D$ of degree zero. Put $D_0=D,\ D_1=D^*,\ X_1=X_0^\vee$. For $a=0,1$ the space $X_a\End(H_{D_a})[j]X_a$ is zero for $j<0$ and is the scalar multiples of $X_a$ for $j=0$. Write $m_\mu=\dim U_\mu$. The ranks on each endpoint, with zero rank on absent endpoints, are
\begin{equation}\label{eq:rankD}
        n_0(t_\nu w)=m_{-\nu},\qquad n_1(t_\nu w)=m_{\nu}.
\end{equation}
\end{theorem}
\begin{proof}
Work first with $M'_U$. By Proposition~\ref{prop:small} and the scalar endomorphism assertion, one composite of an identity factorization is a nonzero scalar; rescale. To insert a missing letter $s$: the inclusion and projection following \eqref{eq:splitletter} factor the multiplier $a_s\bmod\delta$ through $sD$; for $j$ with $\pair{a_s\bmod\delta}{c_j}\ne0$ (spanning), $\partial_{\alpha_j}$ turns this into a factorization of a nonzero constant through $s_jsD$, since conjugation acts on scalar multipliers by the polynomial reflection. Repeat, rescale, and apply \eqref{eq:swap} to get \eqref{eq:retractU}.

By Proposition~\ref{prop:liftword} lift $j_Dp_D$ to $y$ of degree zero. Then $y^2-y=\delta B$ with $\deg B=-1$, and with $L=|D|$, $(y^2-y)^{L+1}=0$ since maps on $H_D$ vanish in degrees $<-L$. Take $f\in\C[T]$ with $f\equiv0\bmod T^{L+1}$ and $f\equiv1\bmod(1-T)^{L+1}$ (Euclidean algorithm); then $X_0=f(y)$ is an idempotent reducing to $j_Dp_D$.

Let $B=X_0BX_0$ have degree $\le0$. Its reduction is $j_D(p_DB_0j_D)p_D$, $B_0$ the reduction of $B$, and the inner map is $0$ in negative degree and a scalar $c$ in degree zero (Lemma~\ref{lem:centralhom}, \eqref{eq:swap}). By Proposition~\ref{prop:liftword}, $B-cX_0=\delta X_0CX_0$ with $\deg C=\deg B-1$ (and $c=0$ in negative degree). Iterate down to the degree bound. The involutive duality gives the assertion for $X_1$.

On each endpoint block the rank of an idempotent equals its trace, which is unchanged by specialization since all denominators are products of affine roots, nonzero in $R_0$. Over the fraction field of $R_0$ the image at finite weight $w$ is $U$ with operator $Z$ (via $M'_U$). This operator is triangular with diagonal $-\kappa(\mu)$ of multiplicity $m_\mu$, and diagonalizable as a restriction of the specialized word operator, whose eigenvalue on endpoint $t_\nu w$ is $\kappa(\nu)$. This gives the formula for $n_0$. Duality transposes at the inverse endpoint up to invertible diagonal changes and the field action, so $n_1(t_\nu w)=m_{w^{-1}\nu}=m_\nu$.
\end{proof}

If $U=\im P$ for a representation projector $P$ on $V$, composing with inclusion and projection gives $p_D,j_D$ with target and source $M_V$, $p_Dj_D=1\otimes P$ and $j_Dp_D$ unchanged; $P$ need not be orthogonal.

\subsubsection{The common first moment}

\sectionopening{Here we show that the first nonzero signed moment in Section~\ref{sec:moment} is the same for both idempotents.}

For $n\ge0$ consider the homogeneous polynomial
\[
      M_{a,n}=\sum_{x\in W_a}\det(\bar x)\,n_a(x)\,l(x)^n .
\]
The sum is finite. We claim
\begin{equation}\label{eq:momentprojector}
 M_{a,n}=0\ (n<b),\qquad
 M_{0,b}=M_{1,b}=C\Delta,\qquad
                     (-1)^b C>0 .
\end{equation}
Indeed $\sum_w\det(w)(wp)^j$ is alternating, hence divisible by $\Delta$; it is $0$ for $j<b$ and $c_*\Delta$ for $j=b$. Fix a $W$-invariant inner product on $X_\R$ (by averaging) and identify a linear form with differentiation in its dual direction. Then
\[
       c_*\,\Delta(\partial)\Delta
           = b! |W|\prod_{\alpha>0}(\alpha,p)
\]
(differentiate each power and use $w^{-1}\Delta=\det(w)\Delta$). Here $\Delta(\partial)\Delta>0$ (in orthonormal coordinates a sum of squares with positive factorial weights) and $(\alpha,p)<0$ for $\alpha>0$ by strict antidominance of $p$, so $(-1)^bc_*>0$.

For fixed $\nu$, \eqref{eq:lparts} and the binomial theorem show that through degree $b$ the only surviving term of the alternating sum over $w$ is $c_*t_\nu\Delta$, in degree $b$. As the multiplicities are invariant and $wt_\nu=t_{w\nu}w$, $\sum_\nu m_{\pm\nu}t_\nu\Delta$ is alternating, hence a constant multiple of $\Delta$ in $R$, the constant being $\dim U$ (set $\delta=0$). This proves \eqref{eq:momentprojector} with $C=c_*\dim U$.

For the integral cocycle above use
\[
     \xi(\lambda+j\delta)=-\pair{\lambda}{r}-J j
\]
with $J\in\Z$, $J>|\pair{\gamma}{r}|$ for all roots $\gamma$ and all differences $\gamma$ of matrix weights. Then $\xi(a)<0$ for every affine root $a>0$, and $d_1(\lambda,\beta)\le j\iff\xi(\lambda-\beta+j\delta)\le0$ for matrix weights $\lambda,\beta$. For the integer masses take an integer residue size $Q>1$, put $q_0=1,\ q_1=Q$ and define
\begin{equation}\label{eq:massprojector}
    d_a(x)=-q_a\xi(l(x)),\qquad
    \mu_{a,d}=(-1)^b\sum_{x:\ d_a(x)=d}\det(\bar x)n_a(x).
\end{equation}
These are the signs for \eqref{eq:bent} and for writing the negative of the divisor character. In both sums it suffices to use endpoints of the corresponding half word. The masses satisfy the hypotheses of Section~\ref{sec:moment} with $U_a=q_a$, total variation $\le 2^L$, spread bounded by the largest $|\xi(l(x))|$ on these words, and $j_a=b$ whenever $h>b$.

Indeed the first nonzero moment is $|C|q_a^b\prod_{\alpha>0}(-\xi(\alpha))$. We may take $h=k+|W|$, since the initial segments of a longest word show $|W|\ge b+1$. For nonempty systems the total mass on either side is zero. These data use no choice of spectral point.

\subsection{Character values from chamber operators}\label{sec:character}

\sectionopening{In this subsection, we recover the characters of the two representations in Section~\ref{sec:projectors} from operators on chambers.}

Both projectors have finite expansions computing the required character on chamber vectors. Merely taking a linear combination valid after applying one scalar trace would give coefficients depending on the trace. The same expansions will apply to the traces with a suffix used below.

\subsubsection{Traces with a suffix}

\sectionopening{Here we extend the cyclic trace calculation of Section~\ref{sec:words} to maps $H_u\to H_{uz}$ with $z$ fixed.}

Fix a word $z$, a degree $d$ and $Q>1$. Call $F:H_u\to H_{u z}$ of degree $d$ a loop with suffix $z$. Let $t$ be a family of linear functions on such loops with values in a fixed vector space, satisfying
\begin{equation}\label{eq:rotate}
 t_v((A\otimes1)B)=Q^j t_u(BA),
 \quad A:H_u\to H_v,\quad B:H_v\to H_{u z},
 \quad \deg A=j,\quad\deg B=d-j .
\end{equation}
Ordinary traces have empty suffix and $d=0$. For now allow all word lengths.

Taking $A=\delta\,1$ in \eqref{eq:rotate} gives $(1-Q)t_u(\delta B)=0$, as $\delta$ is the same scalar in every coordinate; since $Q>1$, Proposition~\ref{prop:liftword} shows that $t_u$ is independent of the lift of a specialized loop, and lifting both factors gives \eqref{eq:rotate} after specialization. Conversely every specialized trace gives an affine trace by reduction.

The specialized trace extends uniquely to retracts. If $\sum_j a_j b_j=1_M$ with $a_j:H^0_{u_j}\to M$ of degree $i_j$ and $b_j$ of opposite degree in the other direction, set
\begin{equation}\label{eq:retracttrace}
 t_M(F)=\sum_j Q^{i_j}t_{u_j}((b_j\otimes1)F a_j).
\end{equation}
For $A:M\to M'$ of degree $i$, expand the left side of \eqref{eq:rotate} using a splitting of $M'$ indexed by $k$. Insert $\sum a_j b_j$ just before $A$. Rotating $b'_k A a_j$ gives $Q^{i+i_j-i'_k}$, cancelling the $k$ dependence in the prefactor. Summing over $k$ uses $\sum a'_k b'_k=1$ and gives $Q^i t_M(BA)$. Taking $A=1$ proves independence of the splitting. The same calculation forces \eqref{eq:retracttrace} for any extension, proving uniqueness.

A vector $v\in H_z[d]$ supported at one gives a map from the empty word. Its insertion $I_u(v)=1_u\otimes v$ has entries
\[
          I_u(v)_{(\eta,\epsilon),\tau}=
                      \one_{\eta=\tau}\, x_\tau(v_\epsilon).
\]
It satisfies $(A\otimes1)I_u(v)=I_{u'}(v)A$ for $A:H_u\to H_{u'}$. After specialization one takes $v$ of finite weight one in $\ker\Omega_z$, which together mean full endpoint one. Hence $C\mapsto t_u(I_u(v)C)$ is an ordinary trace, also on specialized retracts, and Proposition~\ref{prop:identitywords} applies with the same coefficients for every insertion and every trace.

\subsubsection{An ordinary trace with prescribed character}

\sectionopening{Here we relate an ordinary trace on the modules of Section~\ref{sec:projectors} to the character evaluated at $g$.}

For $g\in\Hom(Y,\C^\times)$ write $g^\mu$ for its value at $\mu$ and let $D_V(g)$ act by this scalar in weight $\mu$. Define
\[
       \varphi_g(y)=Q^{-\operatorname{ht}\nu(y)}g^{\nu(y)}
                 \qquad(y\in W_a).
\]
Let $\mathcal B_s$ act on scalar functions on $W_a$ by
\begin{equation}\label{eq:periodic}
  (\mathcal B_s\varphi)(y)=
   \begin{cases}
     \varphi(y)+Q\varphi(ys),&\text{if the finite part of }y a_s\text{ is positive},\\
     Q\varphi(y)+\varphi(ys),&\text{otherwise}.
   \end{cases}
\end{equation}
For any operators indexed by the letters use ordered composition for a word, with the rightmost operator acting first.

\begin{lemma}\label{lem:ordinaryg}
There is an ordinary trace $T^g$ on specialized words, hence on their retracts, such that
\[
 T^g_{u}(1)=(\mathcal B_{u^*}\varphi_g)(1),\qquad
 T^g_{M_V}(1\otimes A)=\Pi(Q)\tr(A D_V(g))
\]
for $V\in\mathcal V$ and every representation endomorphism $A$.
\end{lemma}
\begin{proof}
Pass to right coordinates by acting by the inverse finite weight on every entry, including matrix entries in the corresponding block. For a word the operator $\Omega$ then has diagonal
\[
        \bar x^{-1}\kappa(\nu(x))=-\kappa(\lambda(x)).
\]
In the specialized basis of Lemma~\ref{lem:tri} for the third order its matrix is this diagonal plus terms strictly increasing $\operatorname{ht}\lambda$: both basis changes respect $\preceq$, and by \eqref{eq:semiorder} all intervening $\lambda$ along a comparable pair of equal height agree, so the diagonal operator is scalar on these blocks.

For $M_V$ apply the flag involution of Lemma~\ref{lem:flag} in the right presentation (reindex by $w^{-1}$), which turns $w(Z)$ into $Z$. The flag basis times the weight basis then has the same triangularity, with weights $\mu$ and degrees $\ell(w)+\operatorname{ht}\mu$ after indexing by complementary lengths.

In all these bases an intertwining matrix is polynomial, and its nonzero entries preserve the weight or strictly increase its height. The induction on the smallest height difference in Lemma~\ref{lem:centralhom} applies verbatim, since every off-diagonal term of the operators strictly raises height. With degrees $d_j$ and weights $\mu_j$ set
\[
          T^g(B)=\sum_j Q^{d_j-\operatorname{ht}\mu_j}g^{\mu_j}
                          B_{jj}(0)
\]
on degree-zero endomorphisms. In comparing the two compositions in \eqref{eq:rotate}, a contributing pair of opposite entries joins equal weights, and a nonzero constant entry of a degree-$i$ map requires $d_{\rm out}=d_{\rm in}+i$. This proves cyclicity with the required factor. By uniqueness this trace on $M_V$ is the extension from words, and its value on $1\otimes A$ is $\Pi(Q)\tr(AD_V(g))$ by Lemma~\ref{lem:flag}.

On a word it gives
\[
           \sum_\epsilon Q^{d_{\mathcal P}(\epsilon)}
                            \varphi_g(x_\epsilon^{-1}).
\]
For any function $\varphi$ in place of $\varphi_g$, prepending $s$ replaces each argument $y=x^{-1}$ by the pair $y,ys$, with degree factors $(1,Q)$ if $x^{-1}a_s$ has positive finite part and $(Q,1)$ otherwise; this applies $\mathcal B_s$ to $\varphi$ before summing over the old word. Induction gives $T^g_u(1)=(\mathcal B_{u^*}\varphi_g)(1)$.
\end{proof}

\subsubsection{One finite operator on all spherical eigenvectors}

\sectionopening{Here we use a single expansion from Section~\ref{sec:words} to calculate the trace against every chamber operator.}

For any family $B_s$ of endomorphisms of a complex vector space put
\[
        C_B(c)=\sum_u c_u B_{u^*},\qquad
        \mathcal P_B=\sum_{w\in W}(B_{s_1}-1)\cdots(B_{s_m}-1)
\]
where $c$ is a finite linear combination of words and for each $w$ we fix one reduced finite expression $s_1\cdots s_m$. Call $f$ a \emph{spherical eigenvector} at $g$ if
\begin{equation}\label{eq:formtest}
             \mathcal P_B B_u f
                      =(\mathcal P_{\mathcal B}\mathcal B_u\varphi_g)(1)\, f
                       \quad\text{for every word }u .
\end{equation}
Here $1\in W_a$ is the identity.

\begin{proposition}\label{prop:common}
Given $V\in\mathcal V$ and a representation endomorphism $A$, there is a finite $c$ such that
\[
       t_{M_V}(1\otimes A)=\sum_u c_u t_u(1),\qquad
       C_B(c)f=\Pi(Q)\tr(A D_V(g))f
\]
for every ordinary specialized trace and every spherical eigenvector at every $g$. No adjoint relation on the $B_s$ is required here.
\end{proposition}
\begin{proof}
Obtain coefficients $b'$ for the first equality by \eqref{eq:retracttrace} and Proposition~\ref{prop:identitywords}. We will keep the first equality while arranging a left factor $\mathcal P_B$ in the operator.

For a finite simple $s=s_i$ use \eqref{eq:swap} so that $\Omega=Z$ on every flag block and $1\otimes A$ becomes $A\otimes1$. Write $\rho$ for the permutation of flag coordinates $w\mapsto ws$ and $\gamma_w=w\alpha_i$. A pair in $M'_V\otimes H_s^0$ is characterized by $z_0\in M'_V$ and $(z_0-z_1)/\gamma\in M'_V$ one degree lower, by the left basis $(1,1),(0,\alpha_i)$ of the letter. The maps
\[
 \begin{array}{ll}
   j_0(v)=(v,\rho v), & j_1(v)=(0,\gamma\rho v),\\
   p_0(z)=z_0,        & p_1(z)=(z_0-\rho z_1)/\gamma
 \end{array}
\]
have degrees $0,1,0,-1$ in the displayed order. Indeed $\rho$ preserves the flag conditions, and $(v-\rho v)/\gamma$ belongs to the flag by conjugating its left divided difference by the flag involution. Directly: the entries are polynomial since the two coordinates at $w,ws$ agree modulo $w\alpha_i$. At a left edge $w,r_\beta w$ the numerators and denominators separately agree modulo $\beta$, so one cancels unless $\beta=\pm w\alpha_i$, in which case the quotients agree by exchange of the two entries and change of sign.

For $p_1$ subtract $\rho((z_0-z_1)/\gamma)$ from $(z_0-\rho z_0)/\gamma$ and use $\rho\gamma=-\gamma$. The maps preserve weights and intertwine $Z$ and $A$, since the second branch changes $w$ to $ws$ and $s$ has translation zero. Direct multiplication gives $p_j j_k=\delta_{jk}$ and $\sum j_kp_k=1$.

Writing $\widehat A=1\otimes A$, cyclicity gives
\[
    t_{M_V\otimes H_s^0}(\widehat A\otimes1)
                    =(1+Q)t_{M_V}(\widehat A).
\]
For any ordinary trace the rule $t'_u(B)=t_{us}(B\otimes1)$ gives another such trace. Its extension to retracts is the same rule by \eqref{eq:retracttrace}. Subtracting the expansion with $t$ from that with $t'$ shows that $L_s b'$ represents $Q\widehat A$ for all traces, where $L_s$ sends a word $u$ to the formal difference $us-u$. Thus
\[
       c=\Pi(Q)^{-1}\sum_{w\in W} L_{s_1}\cdots L_{s_m} b'
\]
still gives the first equality. Since $C_B(L_s b')=(B_s-1)C_B(b')$,
\[
       C_B(c)f=\Pi(Q)^{-1}\mathcal P_B C_B(b') f
              =(C_{\mathcal B}(c)\varphi_g)(1)\, f .
\]
The equality uses only \eqref{eq:formtest} on the finite set of reversed words in $b'$. Evaluate the first assertion for $c$ at $T^g$ and use Lemma~\ref{lem:ordinaryg}.
\end{proof}

\subsubsection{The two normalizations}

\sectionopening{Here we compare the scalar factors multiplying the two characters attached to the projectors of Section~\ref{sec:projectors}.}

\begin{corollary}\label{cor:twoconst}
For $X_0,X_1$ in Theorem~\ref{thm:primitive} there are coefficients $c^{(0)},c^{(1)}$ computing $t(X_a)$ from $t_u(1)$ for every ordinary \emph{affine} trace. On a spherical eigenvector at $g$ their operators have scalars
\begin{equation}\label{eq:twoconst}
     \alpha\,\chi_U(g),\qquad \beta\,\chi_U(g^{-1}),\qquad
     \alpha=Q^{-i}\Pi(Q),\quad
     \beta=Q^{L+i}\Pi(Q^{-1}),
\end{equation}
where $\chi_U(g)=\tr D_U(g)$ and $L=|D|$. In particular $\alpha\beta/Q^L\ge1$.
\end{corollary}
\begin{proof}
By descent it suffices to work after specialization. For the first projector rotate $j_D p_D$ to get $Q^{-i}t_{M_U}(1)$ and apply Proposition~\ref{prop:common}.

For the second, let $\mathbb D M$ be the left polynomial dual of $M$ for the coordinate dot product, with all entries in the block of finite weight $w$ acted on by $w^{-1}$, weight $w^{-1}$ and operator $-w^{-1}(\Omega^{\mathsf t})$; a form of dual degree $j$ maps degree $k$ to degree $j+k$. It is a lattice for both actions (the dot product before transformation detects the original left lattice, and right multiplication transfers across it blockwise), preserved by the negative transpose by the same argument. On maps, $\mathbb D$ (transpose followed by this coefficient action) is contravariant and degree-preserving.

For $H_D^0$ the dual before acting on the entries consists precisely of the vectors $v_\epsilon/e_\epsilon$, $v\in H_D^0$, by perfection. After acting, multiplication by $\bar x_\epsilon^{-1}e_\epsilon$ and reversal identifies it with $H_{D^*}^0$, increasing degree by $L$. This respects $\Omega$ since $\nu(x^{-1})=-\bar x^{-1}\nu(x)$, and gives precisely the dual map of \eqref{eq:bent} by cancellation of signs at equal endpoints.

For the flag use the perfect pairing
\[
                        \sum_w f(w)g(w)/(w\Delta).
\]
It is polynomial: combining the terms at $w,s_\alpha w$ shows divisibility of the numerator by each $\alpha>0$, hence by $\Delta$. Its Gram matrix in the graded basis has nonzero determinant (the flag spans after localization), of degree $2\sum_w\ell(w)-b|W|=0$ since $\ell(w)+\ell(w_0w)=b$ for the longest element $w_0$; so it is a unit. In $\mathbb D M_U$ applying $w^{-1}$ at coordinate $w$ changes the denominator $w\Delta$ to $\Delta$.

Reindex by $w^{-1}$ and multiply by $\Delta$. The flag involution gives precisely $M'_{U^*}$, with operator $-Z^{\mathsf t}$ and with the identification increasing degree by $b$. Apply \eqref{eq:swap}. Thus the map to $M_{U^*}$ from $H_{D^*}^0$ coming from $\mathbb D j_D$ has degree $-i+b-L$, and its reverse from $\mathbb D p_D$ has the opposite degree. The first calculation gives the second scalar in \eqref{eq:twoconst}, since $Q^{-b}\Pi(Q)=\Pi(Q^{-1})$ and dual weights are negatives.

Finally $\Pi(T)=\sum_{w\in W}T^{\ell(w)}$ (Lemma~\ref{lem:flag}) has nonnegative coefficients and constant term $1$, so $\Pi(Q)\ge1$ and $\Pi(Q^{-1})\ge1$ for the real $Q>1$, whence $\alpha\beta/Q^L=\Pi(Q)\Pi(Q^{-1})\ge1$.
\end{proof}

\subsubsection{The chamber system of the local group}\label{sec:panel}

\sectionopening{Here we identify the panel operators that act on the local chamber system of the group in Section~\ref{sec:question}.}

Let $F=E_v$ now have residue cardinality $Q$, and write $G$ for the local Chevalley group, allowing a product. Put $\mathcal C=G/\mathcal I$ with $\mathcal I$ the positive Iwahori of Section~\ref{sec:kat}, $K$ hyperspecial, and $k$ the residue field. We call these cosets chambers. We verify directly that the exact vector of Section~\ref{sec:omit} yields a spherical eigenvector \eqref{eq:formtest}, including the affine letters.

Write $a_s=\alpha+m\delta$ for a simple affine root, so $m=0$ at a finite letter and $\alpha=-\theta,\ m=1$ at the extra letter. Use the linked homomorphism from $\SL_2$ of Section~\ref{sec:haar} with upper group $x_\alpha$ and precompose with conjugation by $\diag(\varpi^m,1)$. Denote the resulting homomorphism by $\sigma_s$ and write
\[
      X_s(t)=x_\alpha(\varpi^m t),\qquad
      n_s=\sigma_s\begin{pmatrix}0&1\\-1&0\end{pmatrix}
                        =\alpha^\vee(\varpi^m)n_\alpha .
\]
Thus $n_s$ represents $s$ (at the extra letter with translation $-\theta^\vee$). In the product decomposition of $\mathcal I$ put the $\alpha$-root factor first, ordering the two radicals suitably. The root group of $\beta+j\delta$ has parameters $\varpi^j\OO$, and $n_s^{\pm1}$ conjugates it to that of $s(\beta+j\delta)$ up to a unit on the parameter ($n_s^2$ is a torus unit). Since $s$ permutes the positive affine roots other than $a_s$, all other root factors and the unit torus lie in $\mathcal I\cap n_s\mathcal I n_s^{-1}$, while
\[
 X_s(t)\in\mathcal I\cap n_s\mathcal I n_s^{-1}\iff t\in\varpi\OO,
\]
as the opposite root requires valuation $\ge1-m$ and the transformed parameter has valuation $\ord(t)-m$.

These valuation criteria use the integral root coordinates, obtained by restriction of the integral unipotent coordinates to the closed root group. We get the disjoint cosets
\[
     \mathcal I n_s\mathcal I/\mathcal I
                    =\{X_s(\widetilde t)n_s\mathcal I:t\in k\}
\]
for any residue lifts.

The union $\mathcal P_s=\mathcal I\cup\mathcal I n_s\mathcal I$ is a group; we first show that it equals $\sigma_s(\SL_2(\OO))\mathcal I$. A matrix upper triangular on reduction maps into $\mathcal I$ by the lower-diagonal-upper decomposition, as its lower parameter begins in $\varpi\OO$ before conjugation. The other matrices have reduced first column on one of the lines $(t,1)$.

Multiplication by the inverse of the corresponding upper unipotent times the Weyl matrix puts them in the first case. This proves equality, and left multiplication by $\mathcal I$ also preserves the union. Thus it is closed under multiplication and taking inverses. The $s$-panel through $x\mathcal I$ is $x\mathcal P_s/\mathcal I$, in bijection with $\mathbb P^1(k)$.

Define $(B_sf)(x\mathcal I)=\sum_{y\mathcal I\in x\mathcal P_s/\mathcal I}f(y\mathcal I)$, including $y\mathcal I=x\mathcal I$. Then $B_s^2=(Q+1)B_s$. For a finite letter $\mathcal P_s\subset K$, and in the probability convention of Section~\ref{sec:kat}, $B_s-1$ uses $Q$ times the uniform average on the nonidentity simple double coset.

We have
\begin{equation}\label{eq:around}
          (\mathcal P_B f)(x\mathcal I)=
                    \sum_{k_0\mathcal I\in K/\mathcal I} f(x k_0\mathcal I),
                 \qquad [K:\mathcal I]=\Pi(Q).
\end{equation}
Indeed reduction identifies $K/\mathcal I$ with the finite flag variety on $k$-points by lifting Bruhat products. The cell of $w$ has $Q^{\ell(w)}$ points by ordering the positive root factors sent negative by $w^{-1}$ first. The remaining factors move to the right and the first product gives distinct points since after conjugation it belongs to the opposite unipotent radical.

In a reduced expression of $w$ each initial segment sends the next root positive. Hence paths using successive $B_s-1$ from the base chamber end in the cell of $w$, by moving the next positive root through the initial segment representative. The multiset is invariant under the finite Borel, so all points in that cell have equal multiplicity. There are $Q^{\ell(w)}$ paths and thus multiplicity one. Summing and translating proves \eqref{eq:around}.

For $y=t_\nu w$ choose $\dot y=t_\nu\dot w$ using an integral Weyl representative. On $U(F)\dot y\mathcal I$ the wave $f_g$ is $\varphi_g(y)$ by \eqref{eq:wave}, since $\pair{\rho}{\nu}=\operatorname{ht}\nu$. Such sets cover $G$ by Iwasawa and finite Bruhat decomposition. In a panel at this cell, if $w\alpha>0$, all $Q$ new points are in the cell of $ys$.

Indeed the factor $X_s(t)$ moves left through $\dot y$ into $U(F)$, with no restriction on its new level, and $\dot y n_s$ represents $ys$ up to a torus unit. For $w\alpha<0$, pass to the chamber obtained using $t=0$. Its cell is that of $ys$ and the positive case at this chamber puts every other point in the cell of $y$. Thus on functions with the indicated cell values the sums are precisely \eqref{eq:periodic}. In particular
\[
                (\mathcal P_B B_u f_g)(\mathcal I)
                             =(\mathcal P_{\mathcal B}\mathcal B_u\varphi_g)(1).
\]

\begin{theorem}\label{thm:chamber}
If $g$ occurs in the joint approximate spectrum, there is a nonzero spherical eigenvector for these $B_s$ at $g$, that is a function satisfying \eqref{eq:formtest} for every word $u$, with affine letters allowed, and with $B_s f=(Q+1)f$ at every finite simple letter. It has pointwise norm one and is equivariant for the representation $\rho$ of Section~\ref{sec:omit}, including on restriction to the lattice of Proposition~\ref{prop:lattice}.
\end{theorem}
\begin{proof}
Take $f(x\mathcal I)=\rho(x)\xi$ from the exact vector construction, writing $\rho$ now for the representation. It depends only on $xK$, so $B_sf=(Q+1)f$ for finite $s$. For each word $u$ count paths from all chambers of $K/\mathcal I$, with the stays allowed in $B_u$, by their final point $yK$. The resulting coefficients have finite support, total mass $\Pi(Q)(Q+1)^{|u|}$ and are constant on left $K$-orbits.

On every right $K$-invariant function the sum with these coefficients is $\mathcal P_B B_u$ evaluated at the base chamber. Thus it is a linear combination of the coset sums in \eqref{eq:sum}. Applying the exact equations to $\xi$ gives the same combination of wave values times $\xi$. By the last display this is \eqref{eq:formtest} at the base chamber.

Translate to get it at every chamber. On restricting to equivariant functions the panel operators preserve equivariance by left invariance of incidence. Coincident images in a quotient still contribute with their separate transports and multiplicities.
\end{proof}

In particular on the spectrum the product of the two scalars in \eqref{eq:twoconst} is $\alpha\beta|\chi_U(g)|^2$ by the adjoint argument of Section~\ref{sec:omit}. This identifies the proposed coupling up to the indicated factor $Q^{-L}$ in Section~\ref{sec:moment}, once the insertion agrees with the relevant geometric operation.

\subsection{Annihilation of both divisor insertions}\label{sec:ann}

\sectionopening{In this subsection, we show how the length bound forces both divisor insertions in the character calculation of Section~\ref{sec:character} to vanish.}

The passage between the two trace spaces in Section~\ref{sec:poly} can now be made explicit. We work with the product diagram and the family $\mathcal V$ of Proposition~\ref{prop:small}. In Hypothesis~\ref{hyp:gap} take the smaller faithful representation and split the alternating tensor power orthogonally into irreducibles as described there. For the second factor use a nontrivial irreducible summand of the smaller faithful representation, providing the indicated circle.

Write $U=U_1\otimes U_2$ with $U_1=\im P$ and $U_2=\im P'$. An endomorphism commuting with the first action has scalar blocks in a basis of $U_2$ (each eigenspace is invariant in $U_1$), so equals $1\otimes B$, and commutation with the second action makes $B$ scalar. As invariant subspaces have invariant orthogonal complements, an invariant projection is $0$ or $1$; so $U$ is irreducible. Extending each factor trivially to the other diagram and tensoring gives $U\in\mathcal V$.

Fix the word and the two projectors of Theorem~\ref{thm:primitive} for $U$. Use the symbols
\[
     z_a=D_a D_a^*,\qquad C_a=[X_a]\in H_{z_a}[L],
     \qquad l_a(\epsilon,\eta)=l(x_\epsilon),\qquad a=0,1 ,
\]
where $\epsilon$ is the path in the first half. In the affine lattice the pairing after \eqref{eq:bent} gives
\[
     \int_{z_a} l_a^j C_a[1_{H_{D_a}}]
                =\sum_x\det(\bar x)l(x)^j\tr(X_a|_x)=M_{a,j}.
\]
Here $l_a$ is constant on endpoint blocks. The identity also holds with the last factor replaced by $\mathcal R_{z_a}C_a=[X_a^{\rm t,int}]$, by idempotence. The square $C_a^2$ would instead involve $X_a X_a^{\rm t,int}$ and need not give these ranks. The functions $l_a$ belong to the lattices by \eqref{eq:ample} and concatenation with the constant one.

The $C_a$ are supported at full endpoint one. Throughout, $\Omega$ on a word is the specialized operator of Section~\ref{sec:projectors}.

\begin{theorem}\label{thm:ann}
Fix integers $k\ge0$, $h\ge k+|W|$ and a real $Q>1$. If $\ell_{P\boxtimes P'}(Q,g)\le k$, there exist an open neighborhood $\mathcal U$ of $g$ and a finite integer $N_0$ with the following property on both sides $a=0,1$.

Suppose given traces $\mathcal T_u$ of loops with suffix $z_a$ and total degree $L+h$, for $|u|\le N_0$, taking values in maps from a space of chamber functions to a vector space. Assume \eqref{eq:rotate} whenever both source words are in range, stability of the function space under $B_s$, and
\begin{equation}\label{eq:panelrule}
      \mathcal T_{su}(1_s\otimes H)=\mathcal T_u(H) B_s
                          \qquad(|u|<N_0).
\end{equation}
For every spherical eigenvector $f$ at any $g'\in\mathcal U$ that lies in this space of chamber functions one has
\[
                      \mathcal T_\emptyset(l_a^h C_a)f=0 .
\]
It is enough for \eqref{eq:panelrule} to hold on the insertions used in the proof, as an identity on the whole function space. The same conclusion with larger $N_0$ holds for any fixed finite collection of multiples by homogeneous elements of $H_{z_a}$, using traces in the new total degrees.
\end{theorem}

\subsubsection{A sufficient factorization of an insertion}

\sectionopening{Here we reduce the vanishing to a factorization through the tensor power constructed in Section~\ref{sec:poly}.}

Apply Section~\ref{sec:poly} with $V=U$ and projector $1_U$; its hypotheses hold. With $n=k+1$ the length bound says exactly $\pi_U(x)^n=0$ on the required eigenspace, i.e.\ \eqref{eq:short} on $\pi_U(\la)$ (the action map is equivariant, and projection to an eigenspace of the diagonalizable grading action is polynomial in it).

Faithfulness of $\pi_U$ is unnecessary. Use $T=U^{\otimes r}$ and the invariant endomorphism $A$ of Lemma~\ref{lem:poly}. Put $E_U=\End U$, a matrix unit having weight (weight of target) $-$ (weight of source); its central operator is $[Z,-]$, $Z$ that of $U$, and the adjoint rule holds for the Hilbert--Schmidt product.

For a suffix $z$ let $v\in H_z[d]$ be supported at one. Use an overline for specialization in the following construction. Suppose there is a homogeneous specialized map
\begin{equation}\label{eq:gamma}
 \gamma:\mathcal Z(E_U)\longrightarrow H_z^0,\qquad
                  \deg\gamma=d-n,\qquad \gamma(Z^n)=\overline v .
\end{equation}
The element $Z^n$ is a polynomial matrix of total degree $n$. For any full affine trace $t$ as in \eqref{eq:rotate}, descend and extend it as in \eqref{eq:retracttrace}. Form a functional on the specialized maps $F:\mathcal Z(T)\to\mathcal Z(T)\otimes\mathcal Z(E_U)$ of degree $n$ by
\[
      \tau(F)=t_{M_T}\big((1_{M_T}\otimes\gamma)(1_{\mathcal F}\otimes F)\big).
\]
In block $w$ the coefficients of both $F$ and $\gamma$ in this expression are acted on by $w$ as required by the tensor rule. For any plain degree-$j$ map $\psi$ on $\mathcal Z(T)$ and $F'$ of degree $n-j$, moving $1_{\mathcal F}\otimes\psi$ around the trace gives $\tau((\psi\otimes1)F')=Q^j\tau(F'\psi)$. Consequently the specialized form of Proposition~\ref{prop:twist} gives
\[
        0=\tau(A\otimes Z^n)
          =t_{M_T}\big(I_{M_T}(\overline v)(1\otimes A)\big).
\]
The inserted trace is ordinary cyclic in the remaining endomorphism. Proposition~\ref{prop:common} therefore gives a common finite $c$ for which
\begin{equation}\label{eq:killfull}
        \sum_u c_u t_u(I_u(v))=0,\qquad
        C_B(c) f=\Pi(Q)\tr(A D_T(g')) f .
\end{equation}
The first equation holds for every full affine trace since the insertions lift their own specializations. The second holds on every spherical eigenvector at $g'$, and its scalar is nonzero throughout a neighborhood of $g$ by Lemma~\ref{lem:poly}. This works for any homogeneous multiple $z' v$ with $z'\in H_z$, by replacing $\gamma$ by $\overline{z'}\gamma$. Indeed multiplication preserves the word lattice, finite weights and the diagonal operator.

\subsubsection{Two explicit maps}

\sectionopening{Here we construct the maps which separate the two contributions to the divisor cocycle of Section~\ref{sec:projectors}.}

On each first half put
\[
      Y_a(\epsilon)=x_\epsilon p-p,\qquad
      B_a=l_a-Y_a ,
\]
with $p$ as in \eqref{eq:lparts}. These are lattice sections ($Y_a$ is right minus left multiplication of $1$ by $p$ on the half word), and $\overline{B_a}$ is the diagonal of $\Omega_{D_a}$.

Let $J_u$ be the specialized vector $[1_{H_u}]$ on $u u^*$ and write $\sigma:M_U\to M'_U$ for \eqref{eq:swap}. For a homogeneous polynomial matrix $B$ on $\mathcal Z(U)$ put
\[
       R(B)=j_D\sigma^{-1}(B\otimes1)\sigma p_D,\qquad
       S(B)=j_D(1\otimes B)p_D.
\]
Even if $[Z,B]\ne0$ these preserve finite weights and sections (forgetting $\Omega$), since $B$ acts on a module of weight one, so its polynomial entries respect both scalar actions. We have
\begin{align*}
       [\Omega_D,R(B)]&=R([Z,B]),&
       [\Omega_D,S(B)]&=S([Z,B]),\\
       R(Z^n)&=S(Z^n)=\Omega_D^n j_Dp_D .
\end{align*}
(move the operators past the intertwining maps; the flag has operator $0$). For $r\in R_0$, $R(rB)$ multiplies every target coordinate by $r$, while $S(rB)$ multiplies a target coordinate of finite weight $w$ by $wr$.

Define
\begin{equation}\label{eq:bothgamma}
       \gamma_0(B)=(R(B)\otimes1)J_D,\qquad
       \gamma_1(B)=(-1)^n(1\otimes S(B))J_{D^*}.
\end{equation}
Both give polynomial-linear maps of degree $L$ into the indicated target lattices. For the second assertion of linearity, at the target coordinate $(\epsilon^*,\eta)$ the scalar is $\bar x_\epsilon^{-1}\bar x_\eta r=r$, since $S(B)$ preserves finite weights and $J_{D^*}$ has full endpoint one. Both values have finite weight one. Commuting the total operator with each of the tensor maps and using $\Omega J_u=0$ gives
\[
                  \Omega_{z_a}\gamma_a(B)=\gamma_a([Z,B]).
\]
Thus they are specialized maps as required in \eqref{eq:gamma}.

For $\gamma_0(Z^n)$ the $(\eta,\epsilon^*)$ entry is
$\kappa(\nu(x_\eta))^n (j_Dp_D)_{\eta\epsilon}\overline{p_\epsilon}$, precisely $\overline{B_0^n C_0}$ there. To check the other order, by the wall formula for duality
\[
       [X_1]_{\epsilon^*,\eta}
           =p_{\epsilon^*}\,x_\epsilon^{-1}((X_0)_{\eta\epsilon})
\]
with the wall product on the reversed word. Indeed the ratio $p_{\epsilon^*}/p_{\eta^*}$ on the support is $x_\epsilon^{-1}(p_\epsilon/p_\eta)$ since the two path signs agree. On this same support the coefficient from $\gamma_1(Z^n)$ in addition to the specialized displayed vector is
\[
       (-1)^n\bar x_\epsilon^{-1}\big(\kappa(\nu(x_\eta))^n\big)
                 =\kappa(\nu(x_\epsilon^{-1}))^n .
\]
Therefore $\gamma_1(Z^n)=\overline{B_1^n C_1}$. This proves \eqref{eq:gamma} on both sides with $d=L+n$, using a single length bound at $g$.

\subsubsection{End of the proof and uniformity}

\sectionopening{Here we apply the factorization to both normalized traces of Section~\ref{sec:character} on a neighbourhood of the given parameter.}

\begin{proof}[Proof of Theorem~\ref{thm:ann}]
Fix a multiple $v$ of $B_a^n C_a$. By \eqref{eq:killfull}, $\sum_uc_uI_u(v)$ lies in the span of the relations \eqref{eq:rotate} in the direct sum of affine loop spaces: otherwise a linear functional separating it would be a scalar trace contradicting \eqref{eq:killfull}. Fix such a finite expression.

Take $N_0$ large enough for every word involved, including the support of $c$. Applying $\mathcal T$ and iterating \eqref{eq:panelrule} gives
\[
     0=\sum_u c_u\mathcal T_u(I_u(v))f
       =\mathcal T_\emptyset(v) C_B(c) f
       =\Pi(Q)\tr(A D_T(g'))\,\mathcal T_\emptyset(v) f.
\]
Here $I_{su}(v)=1_s\otimes I_u(v)$, so every final segment used is within the same bound. This proves the claimed vanishing on a single neighborhood for this multiple. The finite expression and the neighborhood were chosen before $g'$, $f$ and $\mathcal T$.

For the terms without this factor let $m=|W|$ and $b_w=w p-p$. On the suffix,
\[
                 z' C_a\prod_{w\in W}(Y_a-b_w)
\]
vanishes after specialization for every homogeneous $z'\in H_{z_a}$ (at each coordinate one factor is $0$) and is supported at one, so by Proposition~\ref{prop:liftword} it is $\delta$ times a map from the empty word. For homogeneous $r\in R$ of positive degree and an allowed vector $v'$, \eqref{eq:rotate} with $A=r$ gives $\mathcal T_\emptyset(rv')=Q^{\deg r}\mathcal T_\emptyset(rv')$, so $\mathcal T_\emptyset(rv')=0$. This applies to the product and to every term of its expansion except possibly the leading one, whence $\mathcal T_\emptyset(z' C_a Y_a^m)=0$. (At the empty word no scalar is moved through a nontrivial endpoint action.)

Every term of $(B_a+Y_a)^h C_a$ contains one of the two powers, since $h\ge n+m-1$. Use the finitely many corresponding bounds for the multiples, taking their maximum for both sides, and intersect their neighborhoods. The argument includes any further fixed finite list of homogeneous multiples.
\end{proof}

Theorem~\ref{thm:ann} applies to any trace family satisfying \eqref{eq:rotate} and \eqref{eq:panelrule}. Proposition~\ref{prop:placedtrace} verifies these identities for the family \eqref{eq:trplaced}. If Hypothesis~\ref{hyp:gap} is established along this route, the loss $r$ in its exponent can be taken to be the order of the finite Weyl group of the product for the algebraic requirements.

It is independent of the tensor power. The geometric application of Theorem~\ref{thm:onlydegree} needs only $j_a=b\le h-1$ in Section~\ref{sec:moment}, which holds for $h=k+|W|$ since $|W|\ge b+1$. So the loss $|W|$ suffices there too, and any larger fixed loss also works. The word $D$ can grow with that power but is chosen before $Q$ and $g$. The statement allows the word bound $N_0$ to depend on $Q$ and $g$.

We next remove that dependence. The empty-word value must still detect the geometric degree required in Section~\ref{sec:omit}.

\subsubsection{A bound independent of the residue size}\label{sec:wordbound}

\sectionopening{Here we bound the lengths of the words needed for the chamber comparison in Section~\ref{sec:balls} independently of $Q$.}

\begin{corollary}\label{cor:uniformwords}
Keep $U,D,X_0,X_1,l$ fixed. In Theorem~\ref{thm:ann} with the full panel rule one can choose $N_0$ independent of $Q>1$, $g$, $k$, $h$ and the homogeneous multiplier, and take
\[
      \mathcal U=\{g':\ell_{P\boxtimes P'}(Q,g')\le k\}.
\]
This set is Zariski open for fixed $Q>1$.
\end{corollary}
\begin{proof}
Openness: call a set $J$ of dual roots retained if $\pi_U(x)^{k+1}\ne0$ for some linear combination $x$ of its root vectors. Then
\[
 \{g':\ell_{P\boxtimes P'}(Q,g')>k\}=\bigcup_{J\text{ retained}}\{g':g'^\beta=Q\ \forall\beta\in J\},
\]
since the Cartan contributes no eigenvector of eigenvalue $Q\ne1$.

Fix a side, $k$, and $v=z'B_a^{k+1}C_a$ of degree $d$; as $z'$ is fixed, $v$ is independent of $Q,g$. For $N\ge b$ let $R_N(Q)$ be the span of the differences in \eqref{eq:rotate} with both source words of length $\le N$, in the direct sum of degree-$d$ loop spaces with this suffix. It has a spanning matrix with Laurent polynomial entries in $Q$: each homogeneous map space is finite dimensional (columns times wall products are polynomials of prescribed degree), the degree $j$ of the first map in a relation for $u,u'$ satisfies $-|u|\le j\le d+|u'|$, and for pairs of basis maps in these degrees the only varying coefficient is $Q^j$.

For a formal sum $a'$ on words of length at most $N-b$ put $c=\sum_w L_{s_1}\cdots L_{s_{\ell(w)}}a'$ as in Proposition~\ref{prop:common}, absorbing the nonzero normalization into $a'$. Define $O_N(Q)$ by the existence of such coefficients with
\begin{equation}\label{eq:ON}
      \sum_u c_u I_u(v)\in R_N(Q),\qquad
      F(a',Q,g')=(\mathcal P_{\mathcal B} C_{\mathcal B}(a')\varphi_{g'})(1)\ne0 .
\end{equation}
On every spherical eigenvector at $g'$ the operator $C_B(c)$ acts by this scalar. For fixed $Q$ the admissible coefficients in the first condition are independent of $g'$. The scalar is Laurent polynomial in $Q,g'$ and linear in $a'$ by the finite word formulas. Consequently $O_N(Q)$ is a union of Zariski open sets. These opens increase with $N$ and their union contains $\mathcal U$ by \eqref{eq:killfull}, the symmetrization in Proposition~\ref{prop:common} and the finite use of the relations.

They stabilize for fixed $Q$, since the ascending ideals generated by the admissible $F$ in the Laurent coordinate ring stabilize by the polynomial noetherian argument of Lemma~\ref{lem:poly}, adjoining inverse variables and taking a quotient.

For fixed $N$ the assertion $\mathcal U\subset O_N(Q)$ is expressed by Boolean operations and complex quantification on finitely many polynomial equations and nonvanishing conditions. Indeed use the description by $J$, clear the nonzero monomial denominators and introduce linear combination coefficients for membership in the indicated span. The quantifiers can be eliminated by Chevalley's theorem \cite[Theorem~23.3, tag \href{https://stacks.math.columbia.edu/tag/054K}{054K}]{Mor}.

The coordinate projections here are quasi-compact and locally of finite presentation between noetherian affine spaces over $\C$. A finite Boolean combination of polynomial equations and nonvanishing conditions defines a constructible set, whose image under a coordinate projection is again constructible; as complements of constructible sets are constructible, universal quantifiers are handled too.

What remains are univariate polynomial conditions on $Q$, so $\{Q\in(1,\infty):\mathcal U\subset O_N(Q)\}$ is finite or cofinite. These sets increase with $N$ and cover the uncountable interval, so one is cofinite; take the maximum of its $N$ with the finitely many exceptional bounds. (The resulting $N_0$ is not effective.)

Here it matters that Sections~\ref{sec:poly} and \ref{sec:character} prove the algebraic statements for all real $Q>1$; prime powers alone would not suffice in this argument. For any pair in the required range choose the corresponding coefficients in \eqref{eq:ON}. Applying the truncated trace and the panel rule proves vanishing by division by $F$.

It suffices next to take $z'$ in a finite homogeneous left $R$-basis of $H_{z_a}$. Indeed for general homogeneous $z'$ the coefficients of positive polynomial degree give zero by rotation at the empty source word, and the constant terms use only the bounds just obtained. Terms containing $Y_a^{|W|}$ vanish there as in Theorem~\ref{thm:ann}. Thus the same bound handles every $h\ge k+|W|$ with every homogeneous multiplier.

Finally, if $T_{g'}x=Qx$ then $\pi_U(x)$ maps the $\lambda$-eigenspace of $D_U(g')$ to the $Q\lambda$-eigenspace; as $\lambda\ne0$, the values $\lambda,Q\lambda,Q^2\lambda,\ldots$ are distinct, so $\ell_{P\boxtimes P'}(Q,g')\le\dim U-1$. Hence $k\le\dim U-1$ may be assumed, and a finite maximum over $k$ proves the assertion.
\end{proof}

\subsection{Finite varieties of galleries}\label{sec:galleries}

\sectionopening{In this subsection, we associate a tower of projective lines to each word of Section~\ref{sec:words}.}

We construct the geometric model for the two trace identities. Remark~\ref{rem:geomgaps} lists the steps of Sections~\ref{sec:galleries}--\ref{sec:transmember}, including those of the degree computation in Sections~\ref{sec:weightsites}--\ref{sec:transmember}, with the places where they are proved in detail. We work over $k=\overline{\F}_p$ with the rational structure over $\F_Q$, $Q$ a power of $p$.

Here $t$ is a new local parameter. In particular the fields of this subsection and of Section~\ref{sec:panel} need not be isomorphic. We use the split Chevalley group scheme $\mathcal G$ of Section~\ref{sec:haar}, formed from the root datum and base changed to $k$. This avoids any good characteristic restriction on a matrix representation. Take
\[
       H=\mathcal G(k((t))),\qquad
       I=\{h\in\mathcal G(k[[t]]):h(0)\in B(k)\},
\]
where $B=TU$ is the positive Borel. Each chamber is a coset $hI$. Only finite words will be used, and we give all varieties by finite-dimensional charts.

\subsubsection{Algebraic changes of chamber lifts}

\sectionopening{Here we describe algebraic changes of representatives for the chambers of Section~\ref{sec:character} in equal characteristic.}

On a reduced finite type $k$-scheme we use the following convention for families of loops. Locally on an affine open $\Spc A$ they are elements of $\mathcal G(A((t)))$. Thus coordinates from a finite set of algebra generators of $k[\mathcal G]$ have Laurent expansions with regular coefficients and locally bounded negative powers. These conditions persist under group operations by the coordinate ring formulas.

For the explicit lifts used below even Laurent polynomials suffice. A family lying pointwise in $I$ on closed points is an $I$-family. Indeed the coefficients of negative powers vanish as regular functions by reducedness and the Nullstellensatz. The equations of the closed subgroup $B$ hold on the constant term for the same reason. More generally membership in $I$ defines a closed locus on any such chart, by these finitely many equations. The torus part of the reduction of an $I$-family is a regular map to $T$.

For $a_s=\alpha+m\delta$ use the same rank-one parametrization as in Section~\ref{sec:panel} with $t$ in place of $\varpi$. Denote it again by $\sigma_s$, and set
\[
    X_s(z)=x_\alpha(t^m z),\qquad n_s=\alpha^\vee(t^m)n_\alpha,\qquad
    P_s=I\cup I n_s I.
\]
The integral construction of the linked homomorphism in Section~\ref{sec:balls} gives the chosen parameters after base change to $\F_Q$, including in characteristic two. The description of the panel in Section~\ref{sec:panel} applies with $k$ infinite as well, since the product and intersection arguments use only the root and open cell formulas. In particular $P_s/I\cong\mathbb P^1(k)$ via the first-column line in $\SL_2(k)$.

The stay point has first-column line $(1,0)^{\mathsf t}$ and the open orbit has first-column lines $(z,1)^{\mathsf t}$, represented by $X_s(z)n_s$. On the other chart use $x_{-\alpha}(t^{-m}z)$ with column $(1,z)^{\mathsf t}$, using linked root parameters. A simultaneous change of sign in a chosen coordinate leaves all character formulas below unchanged.

We check that a varying element $h\in I$ acts on this projective line by a regular change of coordinates. Write $h_T$ for its torus reduction. There is a regular coefficient $b_s(h)$ such that
\begin{equation}\label{eq:affinepanel}
 b_s(hh')=b_s(h)+\alpha(h_T)b_s(h'),\qquad
 b_s(X_s(z))=z,\qquad \ker b_s=I\cap n_s I n_s^{-1}.
\end{equation}
Here the kernel denotes the zero fibre. For $m=0$ use the $\alpha$-coordinate of the positive radical in $h(0)=u h_T$. This coordinate is additive on the radical. Indeed conjugate by a cocharacter that is zero on $\alpha$ and positive on every other simple root, obtainable by clearing denominators in the dual basis. Specializing its argument to zero kills every other positive root factor and preserves this factor.

Applying this to the product proves additivity. Putting the $\alpha$-factor first gives the zero fibre by the same intersection calculation as in Section~\ref{sec:panel}.

For $m=1$, let $D(h)$ be the tangent vector given by $h(t)h(0)^{-1}$ modulo $t^2$ and take $b_s$ to be its $-\theta$-coordinate in the root generator. The tangent of multiplication at the identity is addition, so $D(hh')=D(h)+\Ad(h(0))D(h')$. In the adjoint action the $-\theta$ coordinate of $\Ad(u)Z$ equals that of $Z$ for $u\in U(k)$. For each positive root $\beta$ the coefficient of order $a$ in the polynomial action of $x_\beta(z)$ sends a torus weight $\lambda$ to $\lambda+a\beta$ by torus conjugation.

For $a>0$, the highest-root property gives $-\theta-a\beta\notin\Phi\cup\{0\}$. Split torus characters remain distinct in every characteristic, so the $-\theta$-coordinate is unchanged. This proves the first identity, and the tangent generator gives the second. Factor $h$ into negative root elements of level at least one, the integral torus and positive root elements, in that order.

The first-order term on $-\theta$ is precisely the coefficient of $t$ in that negative root factor. All other factors are in the indicated intersection. This proves the last assertion of \eqref{eq:affinepanel}.

Hence $h$ acts by $z\mapsto b_s(h)+\alpha(h_T)z$, fixes the stay point, and $hn_sI=h'n_sI\iff b_s(h)=b_s(h')$ for $h,h'\in I$. On the projective line it acts by the matrix
\[
       \begin{pmatrix}\alpha(h_T)&b_s(h)\\0&1\end{pmatrix}.
\]
With either choice of chart lift on the source and target, the discrepancy between $h$ times the first lift and the new lift is an $I$-family on their overlap, by the family criterion above; this proves regularity also for passage to a subsequent panel.

\subsubsection{The tower and incidence loci}

\sectionopening{Here we realize a word of Section~\ref{sec:words} by successive choices of adjacent chambers and impose equality of endpoints (Lemma~\ref{ed:gallery-incidence}).}

For a word $u=s_1\cdots s_m$ a gallery of type $u$ is a list $c_0,\ldots,c_m$ starting at $o=I$ such that $c_{j-1},c_j$ are in one $s_j$-panel. Denote its variety by $P_u$, with $P_\emptyset$ a point. The subgroup $P_s$ above will always appear as a subgroup or in a coset expression. We use $P_{(s)}$ for the one-step variety.

\begin{lemma}\label{ed:gallery-incidence}
The variety $P_u$ is smooth and proper of dimension $m$ and admits a tower of projective-line bundles defined over $\F_Q$. For two words $u,v$, the reduced locus in $P_u\times P_v$ of pairs with a common final chamber is isomorphic to the reduced locus in $P_{vu^*}$ of galleries returning to $o$, where $u^*$ is $u$ in reverse order.
\end{lemma}
\begin{proof}
Construct $P_u$ by induction from the lifted initial segments. On a chart for an initial segment let $g$ be a lift of its last flag. A choice of a point of the next $\mathbb P^1$ gives the next lift $g\,\sigma_s(M)$, where the first column of $M$ spans the chosen line. If two lifts of the initial segment differ by right multiplication by $h\in I$, glue these projective lines by \eqref{eq:affinepanel}.

The matrices satisfy the cocycle equation exactly, so they also define a rank-two vector bundle. This gives a smooth tower of projective-line bundles, proper by composition, with affine charts $\cong\mathbb A^m$ indexed by $\epsilon\in\{0,1\}^m$ (one of the two choices at each step), all defined over $\F_Q$.

In particular the endomorphism $\mathfrak F$ is the base change of the $Q$-power Frobenius over $\F_Q$. It fixes scalars in the $k$-coordinate rings and sends each rational chart coordinate $z$ to $z^Q$. On closed points, in generators of the rational model, it raises only the coefficients of loop representatives to their $Q$th powers, keeping the variable $t$ fixed. For a line $\mathcal L$ defined over $\F_Q$, $\mathfrak F^*\mathcal L\cong\mathcal L^{\otimes Q}$, as one sees on transition functions.

Equality of two indicated chambers of one or more galleries is closed: on lift charts it is the condition $g^{-1}g'\in I$, closed by the family criterion. On reduced incidence loci all operations obtained by joining adjacent pieces, reading them in reverse, or deleting an initial segment and translating its last chamber to $o$ by a chosen inverse lift are morphisms on the charts where the translation is chosen.

To append a step with known local representative $\sigma_s(M)$ based at $g'I$ to a constructed lift $g$ of that same chamber, act on the first column by the regular change associated to $g^{-1}g'$. Lift the result on either chart. The discrepancy is again in $I$, so this applies successively. In reversing a step one may take $g'\sigma_s(M)$ as its initial lift and use the representative $\sigma_s(M^{-1})$.

Since the sources are reduced and the towers separated, the maps agree on overlaps wherever they give the same chambers. Concatenating the $v$ gallery with the reversed $u$ gallery therefore identifies the reduced locus of pairs with common endpoint with the reduced locus of galleries of type $vu^*$ returning to $o$. Cutting after $|v|$ steps gives the inverse.

With a common first step of type $s$ on both galleries, the corresponding single gallery of type $s v u^*$ is required to end at the chamber reached after that step.
\end{proof}

\subsubsection{Lines and characters}

\sectionopening{Here we compute the characters of the lines used to evaluate degrees in Section~\ref{sec:support}.}

Whenever a chamber varies with regular local lifts, let $\mathcal L_\lambda$ be the line defined using the character $\lambda$ of the torus reduction of $I$. Our convention identifies $(gh,z)$ with $(g,\lambda(h_T)z)$. The associated line is independent of the lifts by the cocycle condition. Use the same notation for its pullbacks by the chamber maps, writing $\mathcal L_\lambda(c_j)$.

Left translation by a common fixed loop gives canonical identifications of the corresponding lines. On the panel of type $s$, this line for the new chamber has degree $-\pair{\lambda}{\alpha^\vee}$. Indeed the two rank-one lifts differ by an upper triangular matrix after undoing the twist. Its diagonal argument acts on the first column by its first entry and on our line by that entry to the power $\pair{\lambda}{\alpha^\vee}$.

This gives the indicated power of the tautological line. Choose $\lambda_s$ with $\pair{\lambda_s}{\alpha^\vee}=1$ (possible since $\alpha^\vee$ is $W$-conjugate to $\pm$ a simple coroot). Write $L_j$ for the line class
\[
                  \mathcal L_{\lambda_{s_j}}(c_{j-1})
                         -\mathcal L_{\lambda_{s_j}}(c_j)
\]
in additive notation, also denoting its first Chern operator by $L_j$. It has relative degree one, is trivial on the stay section and changes sign under reversal of the edge. For every $\lambda$,
\begin{equation}\label{eq:edgeline}
 \mathcal L_\lambda(c_j)-\mathcal L_\lambda(c_{j-1})
                  =-\pair{\lambda}{\alpha^\vee}L_j,
      \qquad a_{s_j}=\alpha+m_j\delta .
\end{equation}
Indeed the difference after this normalization is trivial on every chart with a chosen lift of the initial segment by the two first-column trivializations. A transition between such trivial lines is constant on the projective line, since its regular functions are constant, also over an affine base by using both polynomial charts. Hence the difference is pulled back from the base and is trivial by restriction to the stay section.

Write $\alpha_j^0$ for the finite part of $a_{s_j}$ and put
\[
        G_j=-\sum_{i<j}\pair{\alpha_j^0}{(\alpha_i^0)^\vee} L_i .
\]
The normal line to the stay section is the relative tangent there. By \eqref{eq:affinepanel}, in the reciprocal coordinate at infinity, its character is $-\alpha_j^0$. Its class is $-G_j$ by \eqref{eq:edgeline} since $c_0$ is fixed. Consequently the stay divisor has class $L_j-G_j$. On the fibre product of two copies of this panel over the variety of initial segments the equality divisor has class
\begin{equation}\label{eq:paneldiag}
                        L_j^{(1)}+L_j^{(2)}-G_j.
\end{equation}
Indeed on each chart with a chosen lift of the initial segment the equation is a determinant of two first columns of bidegree $(1,1)$, and its normal at the common stay point is the tangent line just computed. Again the remaining degree-zero discrepancy comes from the base, by using the two sets of projective coordinates. Also $L_j(L_j-G_j)=0$ as Chern operators on cycles from any closed subvariety of the tower: cut first by the stay divisor, on which $L_j$ restricts trivially.

Let $\widetilde T=T\times\mathbb G_m$ act on chamber lifts by $g(t)\mapsto u g(a t)$ for $(u,a)\in\widetilde T$. The stabilizer of the base chamber acts on its lines through $u$. This action on the gallery towers and lines is regular by the chart formulas. At a chamber with lift $\dot x=t_\nu\dot w$ the character of $\mathcal L_\lambda$ is $x\lambda$, since the discrepancy in the lift is $\dot w^{-1}u\nu(a)\dot w$. On the chart indexed by $\epsilon$, the successive coordinates have weights
\[
      (2\epsilon_j-1)\gamma_j(\epsilon),\qquad
       \gamma_j(\epsilon)=x_{<j}a_{s_j},\qquad
       x_{<j}=s_1^{\epsilon_1}\cdots s_{j-1}^{\epsilon_{j-1}} .
\]
In fact each chart factor has the form $x_{\pm\alpha}(t^{\pm m_j} z)\,n_{s_j}^{\epsilon_j}$, with the plus sign for $\epsilon_j=1$. Moving the torus and rotation through the product successively scales the coordinates as displayed. The factor at step $j$ affects subsequent characters by $s_j$ when $\epsilon_j=1$. Hence the formula holds on the entire chart.

Its only torus-fixed point is the origin, and the lists of chambers of the origins are distinct since the two special choices at a single step differ. At these points the line and tangent values are
\begin{equation}\label{eq:gallerydata}
        l_j(\epsilon)=\epsilon_j\gamma_j(\epsilon),\qquad
        T_u(\epsilon)=\prod_j\bigl((2\epsilon_j-1)\gamma_j(\epsilon)\bigr)
                       =(-1)^{|u|}e_\epsilon .
\end{equation}
The first equality is the difference of the two chamber characters ($l_j$ is a single edge value). By the cocycle rule $\sum_jc_{s_j}l_j(\epsilon)=l(x_\epsilon)$ for the divisor of \eqref{eq:ample}.

\subsubsection{Two filtrations by cells}

\sectionopening{Here we give the two filtrations by affine spaces used to detect cycles in Section~\ref{sec:support}.}

There is a finite filtration by closed subsets whose successive differences are affine spaces $A_\epsilon$ in the indicated charts. In a cell for an initial segment of length $j-1$ and position $x=s_1^{\epsilon_1}\cdots s_{j-1}^{\epsilon_{j-1}}$, the two coordinate weights at step $j$ are opposite. Choose the point with negative coordinate weight as the closed point and its complement as the affine line around the other point.

An index is free when the affine line is chosen. The filtration is closed by induction: over a new cell for the initial segment the chosen point is a closed section, so its union with the full inverse image of the previous closed stage is closed in the new stage. Adjoin that union before adjoining the remaining open line over the cell. The cell is a coordinate subspace in its chart, with free indices precisely the positive weights. It is stable under $\widetilde T$ and contains the specified origin.

For every point in $A_\epsilon$ move all normalizer factors of its lift to the right. The surviving root group factors on the left have positive affine roots by construction, hence belong to $I$. The final chamber therefore lies in $I\dot x_\epsilon I/I$, and $o\in I\dot x_\epsilon I/I\iff x_\epsilon=1$. For the last assertion: $t_\nu\dot w\in I$ forces $t_\nu$ integral since $\dot w$ is integral, hence $\nu=0$ by closedness of the torus and its character basis; then the reduction of $\dot w$ lies in $B$ iff $w=1$, by the finite Bruhat decomposition. Hence the closed locus of return to $o$ is the union of the cells with $x_\epsilon=1$.

For the closed condition of returning to the chamber after a distinguished first step, take its two cells as before. Trivialize over each first cell by its chosen lift and apply the preceding filtration to the remaining steps, using positivity in the translated coordinates of the tail. This gives a second closed filtration by the same induction. Its cells are torus stable because the action on the remaining coordinates in either chart is diagonal.

The required locus is exactly the union of the cells with tail endpoint one. In either filtration a closed union of these cells inherits a filtration by the prescribed cells, and the set of free indices determines a path uniquely by successive decisions.

\subsubsection{The determinant character on a gallery}

\sectionopening{Here we realize the cocycle of Section~\ref{sec:projectors} by a tensor product of determinant lines.}

The cocycle of Section~\ref{sec:projectors} is realized by a line on each tower. In additive notation take $\sum_{j\le j_0}c_{s_j}L_j$, with $j_0$ the last edge of interest. Its linearization has exactly the character of that cocycle at every chosen path by \eqref{eq:gallerydata}. This definition uses only positive integer exponents obtained in characteristic zero.

A comparison with a line coming from a global moduli problem must respect the full character, including its constant linearization.

\subsection{Cycles with prescribed support}\label{sec:support}

\sectionopening{In this subsection, we represent maps of word lattices by cycles on closed incidence loci in the towers of Section~\ref{sec:galleries}.}

We need equality in the Chow group of a closed incidence locus; for these filtrations, equality of degrees in the ambient variety suffices. We prove this, and the existence of cycle representatives, by a finite argument with one auxiliary projective space.

\subsubsection{Operations on the supports}

\sectionopening{Here we specify how to intersect and push forward cycles with prescribed support on the varieties of Section~\ref{sec:galleries}.}

Use Chow groups of cycles modulo rational equivalence, with complex coefficients. All schemes in this argument are of finite type over $k$, the dimension function on the base is zero and all maps used to push cycles are proper. These are the field hypotheses of \cite[Situation 7.1 and Example 7.2, pp.~15--16]{Chow}. For a class $C$ on a proper scheme and a polynomial $P$ in first Chern operators, $\deg_C P$ is the degree of the zero-dimensional part of $P\cap C$.

Degree is pushforward to the point \cite[Definition 41.1 and Lemma 41.2, p.~82]{Chow}. We use proper pushforward, additivity of first Chern operators for tensor products, the projection formula and commutation on Chow groups \cite[Lemmas 20.3, 25.2, 26.4, 28.2--3, pp.~33--34, 45, 48, 51--52]{Chow}. On exterior products over $k$ degrees against external monomials multiply.

Indeed the exterior product descends to classes \cite[Lemma 61.1, pp.~147--148]{Chow}, and on integral products the rational sections computing successive first Chern operations on one factor can be pulled back from that factor. Taking their divisors gives the same product with that factor cut, since the other factor is flat over the field. Degrees of zero cycles then multiply.

For a section of a line on a current support, cut an integral component by its divisor if the section is generically nonzero there. On a component contained in its zeros apply instead the first Chern operator of the restricted line. In both cases the result is a class on the zero locus. This rule descends through rational equivalence there, commutes with proper pushforward on pulling the section back, and gives the ordinary first Chern operation on forgetting the smaller support \cite[Definition 29.1 and Lemmas 29.4, 29.8, 30.2, pp.~52--54, 56]{Chow}.

It commutes with other first Chern operators, and two supported cuts commute on their common zero locus \cite[Lemmas 30.4--5, pp.~56--57]{Chow}. Take the scheme-theoretic zero locus first and compute the supported operation there, including multiplicities. One may then identify its Chow group with that of its reduction by proper inclusion, since the integral subvarieties, rational functions and principal divisors agree.

In interchanging two operations use their sections on the common preceding reduced locus and compatibility with proper pushforward for these inclusions.

Replacing a section by its $Q$th tensor power multiplies the cut by $Q$, by orders of vanishing or additivity of first Chern classes in the two cases. For two maps $f,g$ into $P_u$ let $[f=g]$ denote successive cuts equating the two galleries at their next step on the locus of equality of all preceding steps. The relative diagonal is a divisor there in the universal pair of panels, with class \eqref{eq:paneldiag}, and its section is pulled back to the current support.

Another such sequence of cuts can be interchanged with this one. Swap neighboring cuts from different sequences, preserving their respective internal orders, so both sections for each swap are defined on the common preceding locus. The definitions over $\F_Q$ give
\begin{equation}\label{eq:Fcut}
              [\mathfrak F f=\mathfrak F g]=Q^{|u|}[f=g]
\end{equation}
as operations with the same reduced support. Indeed each relative diagonal equation pulls back to its $Q$th power when both copies are transformed. This accounts also for components on which a step equation is identically zero.

\subsubsection{Realization and detection by degrees}

\sectionopening{Here we use the two filtrations of Section~\ref{sec:galleries} to detect rational equivalence by intersection numbers.}

For $u$ of length $m$ write $l_u(\epsilon)$ for the list of linear forms $l_j(\epsilon)$ in \eqref{eq:gallerydata}. They satisfy
\begin{equation}\label{eq:trianglemoment}
   l_j^2=\gamma_j l_j,\qquad
   \gamma_j=a_{s_j}
          -\sum_{i<j}\pair{\alpha_j^0}{(\alpha_i^0)^\vee}l_i.
\end{equation}
The first holds bitwise ($l_j(\epsilon)\in\{0,\gamma_j(\epsilon)\}$), and the second telescopes the successive initial segment actions on $a_{s_j}$. Setting the root variables in the coefficients to zero gives $L_j^2=G_jL_j$ on the step lines. The arrays $\prod_{j\in I'}l_j$, $I'\subseteq\{1,\ldots,m\}$, form an $R$-basis of $H_u$ itself (before specialization): by induction, using the left basis $(1,1),(0,a_s)$ of the last letter in \eqref{eq:pairwords}, whose second element contributes the factor $l_m$.

\begin{proposition}\label{prop:supported}
Let $Z\subset P_u$ be a closed union of cells for either filtration of Section~\ref{sec:galleries}, and $J$ its set of paths. Degrees against polynomials in the step lines distinguish classes on $Z$. Let $a_\epsilon\in\mathcal K$ for $\epsilon\in J$ satisfy
\begin{equation}\label{eq:regmom}
          \sum_{\epsilon\in J} a_\epsilon P(l_u(\epsilon))\in R
                   \qquad(P\in\C[L_1,\ldots,L_m]).
\end{equation}
Then there is a unique Chow class $C$ on $Z$ with $\deg_C P$ equal to the value at zero of \eqref{eq:regmom} for every $P$. If for every homogeneous $P$ of degree $j$ the sum is homogeneous of degree $j-d$, interpreting a negative degree as zero, the class belongs to dimension $d$.
\end{proposition}
\begin{proof}
For each cell write $Y_\epsilon$ for its closure and $F_\epsilon$ for its free indices. The closures generate the Chow groups on $Z$ by the localization sequence \cite[Lemma 19.3, p.~31]{Chow} and the fact that affine space has only its fundamental class as generator. The latter follows by repeated pullback along trivial line bundles \cite[Lemma 32.2, p.~59]{Chow}.

We have $\dim Y_\epsilon=|F_\epsilon|$. For a closed last index the map of the cell closure to the initial segment cell closure has generic degree one. For a free last index the generic fibre is the full projective line, so the fundamental class pushes to zero, and after cutting by $L_m$ it pushes to the initial segment fundamental class by relative degree one.

This coefficient may be computed at the generic point, since a component over a proper closed subset does not dominate the initial segment; so boundary fibres add no multiplicity.

For $|F_\epsilon|=|F_\eta|$ put $d_{\epsilon\eta}=\deg(\prod_{j\in F_\eta}L_j\cap[Y_\epsilon])$ and $b_\epsilon=\sum_{j\in F_\epsilon}2^{j-1}$. Successive pushforwards give $d_{\epsilon\epsilon}=1$. If $b_\epsilon>b_\eta$, remove the common final steps. At the largest differing index the fibre is free for $\epsilon$ and no divisor occurs for $\eta$, so the next pushforward gives $d_{\epsilon\eta}=0$.

As the digit sets distinguish the cells, $(d_{\epsilon\eta})$ is unitriangular for the order by $b_\epsilon$, hence invertible. This proves detection, on $Z$ with its own rational equivalences.

To prove existence we first take only squarefree monomials, indexed by subsets $I'\subseteq\{1,\ldots,m\}$. Fix an integral cocharacter of $\widetilde T$ whose pairing $\lambda$ satisfies $\lambda(\gamma_j(\epsilon))\ne0$ for all $j,\epsilon$: in a cocharacter basis the cocharacter with coordinates $(1,n,n^2,\ldots)$ avoids these finitely many hyperplanes for some integer $n$.

In the empty case the assertion holds with any cocharacter. Substitute $\beta\mapsto\lambda(\beta)t'$ on linear forms, with $t'$ an indeterminate, and set
\[
       V_\epsilon(t')_{I'}=(t')^{|I'|}
                                 \prod_{j\in I'}\lambda(l_j(\epsilon)).
\]
All $2^m$ vectors form a basis over $\C(t')$. Indeed for a path $\eta$ the squarefree polynomial
\begin{equation}\label{eq:dualpath}
        P_\eta(L,t')=
          \prod_{j=1}^m\big(L_j-(1-\eta_j)\lambda(\gamma_j(\eta))t'\big)
\end{equation}
pairs to zero with $V_\epsilon(t')$ at the first index where $\epsilon$ and $\eta$ differ, and at $\eta$ pairs to the nonzero specialized $T_u(\eta)$. Let $U$ be the span of $V_\epsilon(t')$ for $\epsilon\in J$. The vector of polynomials from \eqref{eq:regmom} on the squarefree monomials belongs to $U$ after substitution. Indeed before substitution apply \eqref{eq:dualpath} with $\lambda(\gamma)t'$ replaced by $\gamma$, using linearity over $R$ of finite combinations of these monomials.

For $\eta\notin J$ the result is zero. Only the sums are specialized, so a coefficient $a_\epsilon$ with a pole on the chosen line is allowed.

The constant terms of vectors in $U$ with polynomial entries span a space of dimension $\le|J|$, since the $(|J|+1)$-minors of any $|J|+1$ such vectors vanish identically, hence at $t'=0$. We show that this space contains the moment vectors of the $|J|$ cell closures; by the independence proved above this gives existence on squarefree monomials.

Take $M\ge m$ and over $\mathbb P^M$ form the bundle with fibre $P_u$ associated to the nonzero vectors of $\mathcal O(1)$ by the chosen one-parameter action. It glues the products over the standard affine charts by their scalar transitions. Use the convention that a character of weight $i$ gives $\mathcal O(i)$. The bundle is proper by local triviality over the proper base.

Let $H$ denote the base hyperplane class, and $\widetilde L_j$ the associated step lines. A torus-stable closure $Y=Y_\epsilon$ of dimension $e$ gives a closed subbundle in the sense of a locally trivial family $\widetilde Y$ of dimension $M+e$. Form the polynomial vector
\[
       D_{I'}(t')=
       \begin{cases}
       (t')^{|I'|-e}\displaystyle\deg_{\widetilde Y}
                   \left(H^{M+e-|I'|}\prod_{j\in I'}\widetilde L_j\right),
                                     & |I'|\ge e,\\
        0,                           & |I'|<e .
       \end{cases}
\]
Since $H^{M+1}=0$ and $M$ independent base hyperplanes cut out a fibre with multiplicity one (local triviality), $D(0)$ is the ordinary squarefree moment vector of $Y$.

Pairing with $P_\eta$ gives
\[
          (t')^{m-e}\deg_{\widetilde Y}
                       \left(H^{M+e-m}P_\eta(\widetilde L,H)\right).
\]
On the locus with the first $j-1$ prescribed fixed chambers of $\eta$, the next panel is associated to one fixed projective line with two distinguished fixed points. Its divisor of the chosen point has line class
\[
               \widetilde L_j-
                      (1-\eta_j)\lambda(\gamma_j(\eta))H .
\]
Indeed both lines on that panel have degree one, and the canonical section of the point divisor is nonzero at the other point, giving weight zero there. Their quotient before association is a linearization of the trivial line on $\mathbb P^1$, hence a constant character, as $\OO(\mathbb P^1)^\times=k^\times$. The weight of the step line at the other point is precisely the subtracted integer.

The equality therefore holds in the associated family. Apply the supported cuts in order, even on components contained in the indicated point sections. By the projection formula the degree above is supported on the prescribed full section. For $\eta\notin J$ that section misses $\widetilde Y$, so the degree vanishes. This proves $D(t')\in U$ and finishes the squarefree argument.

For a general polynomial eliminate powers by \eqref{eq:trianglemoment} starting with the last variable. All extra coefficients belong to $R$, and their specializations give exactly the ordinary Chern relations proved above. Polynomiality of the squarefree moments justifies specialization after this elimination. Finally the homogeneous degree assumption forces every other dimension to vanish by the separate triangular matrices, giving zero also when $d$ is outside $[0,m]$.
\end{proof}

\subsubsection{Representing word maps}

\sectionopening{Here we realize maps of the lattices in Section~\ref{sec:words} on the locus of pairs of galleries with a common endpoint.}

Let $Y_{u,v}\subset P_u\times P_v$ be the reduced locus of equal terminal chambers. Use the two lists of step lines on it, in source and target order.

\begin{corollary}\label{cor:repmap}
For each affine word map $A:H_u\to H_v$ of degree $i$ there exists a unique class $\mathfrak a(A)$ on $Y_{u,v}$ with
\begin{equation}\label{eq:repmap}
       \deg_{\mathfrak a(A)} P=
         \left.\sum_{\epsilon,\eta}\frac{A_{\eta\epsilon}}{T_v(\eta)}
                        P(l_u(\epsilon),l_v(\eta))\right|_0.
\end{equation}
The sum before evaluation is polynomial. The class is linear in $A$ and of dimension $|v|-i$. For any letter $s$, $\mathfrak a(1_s\otimes A)$ can be represented on the additional locus of agreement after the first step.
\end{corollary}
\begin{proof}
For a product of two polynomials the sum before evaluation equals
\[
         (-1)^{|v|}\int_v P_2(l_v)\big(A P_1(l_u)\big).
\]
This is polynomial by Section~\ref{sec:words}, of degree $\deg P+i-|v|$ on homogeneous products, and the general case follows by linearity. By the incidence isomorphism of Section~\ref{sec:galleries}, $Y_{u,v}$ is the locus in $P_{vu^*}$ returning to $o$. On fixed paths $(\eta,\epsilon^*)$ we have $x_\eta=x_\epsilon$, exactly the support condition on a nonzero entry.

The reversed step lines of $u$ occur with negative signs in reverse order, and so do their values. Indeed at the reversed step corresponding to $j$ the initial segment endpoint is the original one through $j$. When $\epsilon_j=1$ its extra reflection changes the wall to its negative, and when $\epsilon_j=0$ the step value is zero. Thus all step lines on the combined word are accounted for, and Proposition~\ref{prop:supported} gives the assertions for $A$.

In terms of \eqref{eq:bent} the geometric numerator on the combined word is $(-1)^{|u|}[A]$. In fact
\[
       T_{v u^*}(\eta,\epsilon^*)=
              T_v(\eta)\,x_\eta T_{u^*}(\epsilon^*)
                 =(-1)^{|u|}T_v(\eta)p_\epsilon
\]
on this support. In particular no extra sign enters when $u$ is empty.

For the additional assertion use $P_{s v u^*}$ with the condition of return to the first chamber after $s$. The first two step lines in the two separate lists, one from each, become the same initial line. The remaining lines occur exactly as before. Both initial entries of the paths must be equal, say to $c$, and the remaining coefficient in the matrix is $s^c A_{\eta\epsilon}$.

Thus for a product of an initial power $j$ and a polynomial in the other variables, let $P_0$ be its polynomial sum before adjoining $s$ with the initial power omitted. The new sum is
\[
       \begin{cases}
          (sP_0-P_0)/a_s, & j=0,\\
          a_s^{j-1}sP_0, & j>0 .
       \end{cases}
\]
Indeed the initial tangent factors are $-a_s,a_s$ and the tail is transformed by $s^c$. This is polynomial and has the asserted degree for the new word. Apply Proposition~\ref{prop:supported} to the second filtration, and push the result from this closed locus into $Y_{su,sv}$. Its degrees force equality there by the first assertion.
\end{proof}

For $u=\emptyset$ a map is a vector $v'$ supported at endpoint one, and for every polynomial $P$
\[
 \mathfrak a(P(l)\,v')=P(L)\cap\mathfrak a(v'),
\]
since the degrees in \eqref{eq:repmap} agree (multiply the polynomial instead) and detection applies on the same locus.

In particular the insertion $l_a^h C_a$ of Theorem~\ref{thm:ann} is represented by $h$ applications of the first Chern operator of the first-half determinant line to the class represented by $C_a$.

\subsection{The Frobenius trace on galleries}\label{sec:frobtrace}

\sectionopening{In this subsection, we use the cycles of Section~\ref{sec:support} to calculate a trace with Frobenius at the end of a gallery.}

The remaining datum for a trace is a way of weighting the last part of a gallery. We first prove rotation and the exact panel formula for the geometric operations themselves; this specifies the compatibilities required of any choice of coefficients.

\subsubsection{Cutting the diagonal}

\sectionopening{Here we compute the diagonal intersection in terms of the degree formulas of Section~\ref{sec:support}.}

We use polynomial degree formulas like \eqref{eq:repmap} also on products. Such a formula means that all degrees against polynomials in the listed line classes are values at zero of the corresponding weighted sums of evaluations, with each sum polynomial before taking the value at zero. Exterior products multiply these formulas by expansion into external monomials. Proper pushforward replaces these polynomials by their pullbacks.

Suppose two galleries of the same type $u$ are to be equated on the present support, and their step classes are expressed in the listed line classes with evaluation lists $l_u(\epsilon),l_u(\eta)$ in each summand. Then the operation of equating the galleries multiplies each coefficient in the degree formula by
\begin{equation}\label{eq:diagprod}
                  \one_{\epsilon=\eta} T_u(\epsilon).
\end{equation}
Indeed \eqref{eq:paneldiag} on step $j$ gives the two line values minus $G_j$ on the second initial segment. We can subtract the additional formal linear scalar $a_{s_j}$, as its product with any preceding polynomial sum vanishes at zero. Polynomiality is preserved by this operation and by pairing with additional line monomials. By \eqref{eq:trianglemoment} the new factor is
\[
                l_j(\epsilon)+l_j(\eta)-\gamma_j(\eta).
\]
If $\epsilon_i=\eta_i$ for all $i<j$ this equals
\[
 (\epsilon_j+\eta_j-1)\gamma_j(\epsilon)=
   \begin{cases}
     0, & \epsilon_j\ne\eta_j,\\
     (2\epsilon_j-1)\gamma_j(\epsilon), & \epsilon_j=\eta_j.
   \end{cases}
\]
Hence the term vanishes unless $\epsilon=\eta$, and the product over $j$ gives \eqref{eq:diagprod}. To justify the use of ordinary degrees at each step, push the supported cut to the preceding locus, obtaining the stated first Chern operator. The expression on the second initial segment extends to the old list of variables. This argument computes every ambient degree without replacing the resulting class on its own support by an ambient class.

\subsubsection{The trace operation}

\sectionopening{Here we realize cyclic rotation of the traces of Section~\ref{sec:character} by cutting a gallery at a Frobenius translate.}

Fix a tail word $z$. For $P_{u z}$ let $\pi_u$ denote the initial gallery of type $u$. Denote the scheme equalizer by $\widetilde D_u(z)$ and use
\[
 D_u(z)=\widetilde D_u(z)_{\rm red}
       =\{d\in P_{u z}: c_{|u|}(d)=\mathfrak F(c_{|u z|}(d))\}_{\rm red}
\]
as the source of the maps placing a tail. Closedness follows from the lift criterion and the $Q$-power operation on coefficients. One can take the equalizer in a common finite flag interval as in \eqref{eq:window}. Write $\operatorname{tail}_z d$ for the entire list of the last $|z|+1$ chambers, starting with the last chamber of $\pi_u d$. For a class $C$ on $Y_{u,u z}$ define its slice
\begin{equation}\label{eq:slice}
    S_u(C)=(\operatorname{pr}_2)_*
          [\mathfrak F\operatorname{pr}_1=\pi_u\operatorname{pr}_2]C
                        \quad\text{in }\mathrm{CH}_*(D_u(z)).
\end{equation}
The bracket compares whole galleries of type $u$; as the old terminal chambers agree on $Y_{u,uz}$, the result is supported on $D_u(z)$. In particular the slice of the class of a degree-$d$ loop has dimension $|z|-d$.

Compute all multiplicities before reduction, also for successive cuts. Each integral component $V$ of the resulting cycle is reduced and proper. Its projection $p$ factors through $D_u(z)$ since the defining equations vanish at all closed points of $V$. For $W=p(V)$, $p_*[V]=[k(V):k(W)][W]$ if $\dim V=\dim W$, and $p_*[V]=0$ otherwise.

This induces the specified map on Chow groups. Indeed reduction induces a bijection of integral subvarieties preserving their function fields, and the divisors giving rational equivalences are divisors on these same subvarieties. The resulting identification of Chow groups commutes with proper pushforward by the formula on integral cycles. It also commutes with the next cut by the proper compatibility of the supported operation \cite[Lemma 29.8, p.~54, and Lemma 30.2, p.~56]{Chow}.

In particular a step pulling back a relative diagonal equation to its $Q$th power still contributes the factor $Q$ of \eqref{eq:Fcut}. For a local nonzero divisor $a$ on an integral component, the filtration by $(a^j)/(a^Q)$ has $Q$ quotients isomorphic to the quotient by $a$. On a component contained in the zero locus the same factor follows from the tensor power of the line.

For an integer $N$ consider the direct sum of $\mathrm{CH}_*(D_u(z))$ for $|u|\le N$. In this sum identify two proper images of a class from a common reduced proper variety whenever the two maps give the same tail on all its closed points. Denote the quotient by $\mathcal D_N(z)$ and use brackets $\{\,\cdot\,\}_u$ for its maps from the summands. The quotient serves only to state a relation, which we verify for the proposed weights whenever the slice is weighted.

\begin{proposition}\label{prop:frobcyc}
For $A:H_u\to H_v$ of degree $i$ and $B:H_v\to H_{u z}$ homogeneous, with $|u|,|v|\le N$,
\[
   \{S_v(\mathfrak a((A\otimes1) B))\}_v
                       =Q^i \{S_u(\mathfrak a(B A))\}_u .
\]
\end{proposition}
\begin{proof}
On $Y_{u,v}\times Y_{v,u z}$ write the four galleries in order as $x,y,r,d$ and set
\[
       C=\mathfrak a(A)\times\mathfrak a(B),\qquad
       U=[r=y],\qquad V=[\mathfrak F x=\pi_u d].
\]
Then $(x,d)_*UC=\mathfrak a(BA)$ on $Y_{u,uz}$: by \eqref{eq:diagprod}, $U$ matches the intermediate paths and cancels the tangent denominator of $A$ in \eqref{eq:repmap}, leaving matrix multiplication, and degrees against line monomials suffice by Corollary~\ref{cor:repmap}. Hence $S_u(\mathfrak a(BA))=d_*VUC$ by proper pushforward for the cuts.

On the support after $V$, the endpoint of $\mathfrak F y$ is the endpoint of $\mathfrak F x$, hence is the initial chamber of $\operatorname{tail}_z d$. Splice $\mathfrak F y$ with this unchanged tail to obtain $e$ of type $v z$. Then $(r,e)$ has equal endpoints. We claim
\begin{equation}\label{eq:rescaled}
         \mathfrak a((A\otimes1) B)
                       =Q^{i-|v|}(r,e)_* V C
                        \quad\text{on }Y_{v,v z}.
\end{equation}
To compute degrees in the formula for $A$, rescale both lists of line values by $Q^{-1}$ and the coefficients by $Q^{|v|-i}$. This preserves the ordinary values: a homogeneous polynomial of degree $j$ is multiplied by $Q^{|v|-i-j}$, and its degree vanishes unless $j=|v|-i$. The modified sums are still polynomial. Now the lines for $\mathfrak F x,\mathfrak F y$ evaluate exactly to the original lists for $x,y$. This allows \eqref{eq:diagprod} for $V$.

Write $\epsilon,\eta,\zeta$ for the paths in $x,y,r$. After the matching, the path in $d$ is $(\epsilon,\tau)$. The prefactor in \eqref{eq:rescaled} cancels the rescaling of coefficients. For $A_{\eta\epsilon}\ne0$ the remaining coefficient is
\[
 \frac{A_{\eta\epsilon} B_{(\epsilon,\tau),\zeta}\,T_u(\epsilon)}
              {T_v(\eta)T_{u z}(\epsilon,\tau)}
             =\frac{A_{\eta\epsilon} B_{(\epsilon,\tau),\zeta}}
                     {T_{v z}(\eta,\tau)}.
\]
In fact $T_{u z}(\epsilon,\tau)=T_u(\epsilon)\,x_\epsilon T_z(\tau)$ and $x_\epsilon=x_\eta$. The same equality identifies the transformed tail line values. Splicing uses precisely the initial segment lines and then these tail lines, by their definition from consecutive chambers. Summing over $\epsilon$ gives the matrix in \eqref{eq:rescaled}, since $A\otimes1$ acts on the first factor. Degree detection proves the claim.

Slicing \eqref{eq:rescaled} imposes $[\mathfrak F r=\mathfrak F y]=Q^{|v|}U$ by \eqref{eq:Fcut}. The two sequences of cuts commute and the two images have the same tail on the common support. Thus
\[
 \{ S_v(\mathfrak a((A\otimes1) B))\}_v
     =Q^i\{e_* U V C\}_v=Q^i\{d_* V U C\}_u ,
\]
also when $i<0$.
\end{proof}

\subsubsection{A rational panel}

\sectionopening{Here we recover the panel operator of Section~\ref{sec:character} by summing over $\mathbb P^1(\F_Q)$.}

For $c\in\mathbb P^1(\F_Q)$ take $h_c$ equal to $1$ at the stay point and $X_s(c)n_s$ on the finite chart. Write $P_c$ for the map prepending this step, translating the remaining gallery by $h_c$. Its restriction takes $D_u(z)$ to $D_{su}(z)$ since $\mathfrak F(h_c)=h_c$.

\begin{proposition}\label{prop:preprational}
For a loop $A:H_u\to H_{u z}$ one has
\begin{equation}\label{eq:panelcycle}
        S_{su}(\mathfrak a(1_s\otimes A))=
             \sum_{c\in\mathbb P^1(\F_Q)}(P_c)_* S_u(\mathfrak a(A))
                \quad\text{in }\mathrm{CH}_*(D_{su}(z)).
\end{equation}
Moreover $S_u(\mathfrak a(A))$ is invariant under the rational Iwahori
\[
 I(\F_Q)=\{h\in I:\text{the loop coefficients of }h\text{ are defined over }\F_Q\}.
\]
\end{proposition}
\begin{proof}
Use the representative on the common first chamber given by Corollary~\ref{cor:repmap}. The first slice cut imposes $\mathfrak F c=c$ on that chamber, i.e.\ $X^QY-XY^Q=0$ on the panel. As $(x^Q-x)'=-1$ on the affine chart and $\infty$ is simple on the other chart, the cut is the sum of the $Q+1$ point cuts, each of multiplicity one.

On the support take the sum of the supported pullbacks of the individual point cuts. On components dominating the panel this follows from additivity of orders of a product, with multiplicities of pullback retained. If a component is contained in one of the point fibres the remaining factors are invertible on it, so the first Chern rule gives the same identity.

After cutting by any one point, delete that step and translate by $h_c^{-1}$. On the resulting $Y_{u,u z}$ the class is $\mathfrak a(A)$: pair with all remaining line monomials, which restrict to the original step classes by translation invariance, and the initial point divisor has class $L_1$. The last calculation of Corollary~\ref{cor:repmap} with $j=1$ gives $sP_0$, whose value at zero is $P_0(0)$.

The degrees therefore agree for every polynomial and detection holds on that fibre. The remaining relative diagonal cuts commute with translation since $h_c$ is rational. Projecting proves \eqref{eq:panelcycle}.

A rational Iwahori element acts on both galleries by the same change of lift. Section~\ref{sec:galleries} gives an automorphism even for a constant loop family with infinitely many powers of $t$. It preserves the lines and the equal-endpoint locus, hence fixes the class by Corollary~\ref{cor:repmap}.

They also commute with $\mathfrak F$, preserving the relative diagonal divisors under simultaneous action. The supported pullback for these isomorphisms followed by proper pushforward proves invariance of the slice.
\end{proof}

For the empty initial segment let $R_z$ be the scheme fibre of the endpoint at $o$. In the rational flag coordinates the defining ideal of $\widetilde D_\emptyset(z)$ is generated by the $Q$th powers of generators of the ideal of $R_z$. Hence $D_\emptyset(z)=(R_z)_{\rm red}=Y_{\emptyset,z}$, the list of cuts in \eqref{eq:slice} is empty, and the slice is the identity on the given return class; no fundamental cycle of $\widetilde D_\emptyset(z)$ occurs at this step. In particular the cycle needed in Theorem~\ref{thm:ann} uses exactly the numerator $l_a^h C_a$ with the denominator $T_{z_a}$.

\begin{example}[A one-panel check]\label{ex:signcheck}
For a finite simple letter $s$ let $\alpha=a_s$. The two-step gallery $P_{ss}$ is the product of two copies of the panel, parametrizing the intermediate and final points. In path order $00,01,10,11$ its tangent products are
$\alpha^2,-\alpha^2,\alpha^2,-\alpha^2$. The numerator $[1_{H_s}]$ on this word has entries $(\alpha,0,0,\alpha)$. On the returning class the degree of the first step line is $-1$, by \eqref{eq:repmap} for the empty source word. Its degree on the identity graph in $Y_{s,s}$ is $+1$. In general, under the incidence isomorphism of Section~\ref{sec:galleries},
\[
     \mathfrak a(C_a:H_\emptyset\to H_{z_a})=
                     (-1)^L\mathfrak a(X_a:H_{D_a}\to H_{D_a}).
\]
This follows from the tangent product in Corollary~\ref{cor:repmap} and detection. For the two projectors together the two signs cancel.

We can also check rotation with empty suffix. Define $A:H_s\to H_{ss}$ and $B:H_{ss}\to H_s$ by
\[
 \begin{split}
    A(f_0,f_1)&=(-\alpha f_0,0,\alpha f_1,0),\\
    B(F)&=((F_{11}-F_{00})/\alpha,(F_{10}-F_{01})/\alpha).
 \end{split}
\]
They have degrees $1,-1$ and preserve endpoints. The first is $1_s\otimes(-\alpha,0)$, and $B$ takes $1,l_1,l_2,l_1l_2$ to $(0,0),(1,1),(-1,-1),(-\alpha,0)$, proving integrality. Thus $BA=1$ and $AB$ gives the graph of $(x,y)\mapsto(y,y)$ on the panel product. To see the latter by \eqref{eq:repmap}, the two coordinate lines have classes $L_1,L_1+L_2$, with respective values $(0,0,\alpha,\alpha)$ and $(0,\alpha,\alpha,0)$.

The column of $AB$ at each source path sends both target coordinates to the final source coordinate, with coefficient divided by the target tangent product equal to the reciprocal of the source tangent product. This gives the ordinary product degrees, since the sum of the weights $-1/\alpha,1/\alpha$ on each factor extracts degree on its coordinate line after specialization. Detection identifies the graph.

The slice for $BA$ has $Q+1$ simple points from $\mathfrak F x=x$. For $AB$ the equations are $\mathfrak F x=y$, $\mathfrak F y=y$. The second again gives $Q+1$ simple points, and at each of them the first gives length $Q$ in the other coordinate (at infinity in reciprocal coordinates). So the degree is $Q(Q+1)$. This checks the exponent in Proposition~\ref{prop:frobcyc}.
\end{example}

\subsection{Chambers at finite distance}\label{sec:balls}

\sectionopening{In this subsection, we compare the chambers in the Frobenius calculation of Section~\ref{sec:frobtrace} with those of the local group on balls of bounded radius.}

We compare the two chamber systems used in the trace. Write $\kappa=\F_Q$, $Q=p^f$, $k=\overline\kappa$, $F=E_v$, $O=\OO_F$, $\varpi$ for the uniformizer and $e=\ord_\varpi p$. Write $F_\infty$ for the complete unramified extension with residue field $k$ constructed below, and $F_\flat=k((t))$. The automorphism $\sigma$ fixes the uniformizer in each and acts by $Q$th powers on residue coefficients.

For a field $D$ of this list let $I_D$ be the positive Iwahori, $\mathcal C_D=\mathcal G(D)/I_D$ and $o$ the initial chamber. In particular $I_F=\mathcal I$ and $I_{F_\flat}=I$. Use the same notation for $\kappa((t))$. Distance means minimum gallery length, with all affine simple types allowed. We take the simply connected semisimple datum of Sections~\ref{sec:words}--\ref{sec:frobtrace}, including products. All radii below can be chosen before $Q$ and $e$.

\subsubsection{An integral matrix criterion}

\sectionopening{Here we use the weights of Section~\ref{sec:projectors} to characterize a chamber stabilizer by integral matrix conditions.}

We use the same weight multiplicities for the determinant as in Section~\ref{sec:projectors}. This requires some care in small characteristic. We give an integral strengthening of Proposition~\ref{prop:group} for the simply connected semisimple case.

\begin{lemma}\label{lem:faithful}
For the Chevalley datum and any realization \eqref{eq:matrix} on $M$ as in Section~\ref{sec:question}, the generic representation extends to a closed immersion $\mathcal G\hookrightarrow\SL(M)$ over $\Z$.
\end{lemma}
\begin{proof}
Write $A=\Z[\mathcal G]$. It is torsion free by flatness and a domain by the generic open cell. The determinant on the generic fibre is trivial on root groups, hence on the torus by the simple coroot basis and thus on the group. The root homomorphisms for simple roots and their opposites have integral matrix coefficients by the given divided powers.

Every other root is obtained by integral Weyl conjugation, with only a unit change in the parameter, by Proposition~\ref{prop:group} and uniqueness of the closed root group with its specified tangent generator \cite[Theorem 4.1.4, p.~110]{Conrad}. This theorem applies over the nonempty base $\Spc\Z$ to the split maximal torus and is compatible with base change.

Thus every matrix entry in $A\otimes\Q$ is integral on the big cell; we show it lies in $A$. If a least positive denominator were divisible by a prime $p'$, its cleared numerator would vanish on the big cell modulo $p'$ and hence on the whole fibre. Indeed each geometric fibre is reduced by smoothness and irreducible by the dense big cell. For the latter, a fixed list of root groups with repetitions and zero parameters allowed suffices to reach every geometric point by finite Bruhat decomposition and the torus formulas.

The resulting image of affine space is dense and irreducible. Therefore the numerator belongs to $p'A$, contradicting minimality. All group and determinant identities extend by flatness.

For the positive radical the parameters of an ordered root product can be recovered integrally from its matrix. First each $E_i$ and $F_i$ is primitive. Otherwise some prime divides every entry of $[E_i,F_i]=H(c_i)$, impossible by integral spanning of the weights and primitivity of $c_i$. Integral Weyl conjugation gives primitivity of every root derivative $E_\alpha$.

By the weight shifts, the entries of degree $\alpha$ of an ordered positive product are those of $a_\alpha E_\alpha$ plus integral polynomials in parameters of strictly lower height. An integral linear combination of the entries of $E_\alpha$ is one. Thus the parameters are recovered by induction on height over every ring. Likewise the diagonal characters and their inverses recover the torus by integral spanning.

Put $B'\subseteq A$ equal to the algebra generated by the matrix entries, and $K'=\operatorname{Frac} A$. Let $O'$ be any valuation subring of $K'$ containing $B'$. The universal element of $\mathcal G(K')$ has integral matrix and inverse over $O'$ by the determinant identity. The factorization
\[
                   \mathcal G(K')=U(K')T(K')\mathcal G(O')
\]
holds by the characteristic-zero argument of Section~\ref{sec:sat} with a minor change in the rank-one step. Of the two bottom entries choose a nonzero one that divides the other over $O'$. Factor it out and complete the resulting primitive vector to a determinant-one matrix over $O'$ and divide on the right.

No discreteness is needed. The integral factor belongs to $\mathcal G(O')$ by the unit pivot formulas and the simple torus formula. The stability under each negative simple subgroup used there is a statement over the characteristic-zero field $K'$.

Remove the right integral factor. The remaining upper triangular product $u t$ and its inverse have integral matrices, so the diagonal characters are units, $t\in T(O')$, and the parameter recovery gives $u\in U(O')$. Hence the universal element is integral and $A\subseteq O'$.

Valuation criterion: if $x\in A$ is not integral over $B'$, then $x^{-1}$ is a nonunit in $B'[x^{-1}]$, by multiplying out a putative inverse. Localize at a maximal ideal containing $x^{-1}$. By taking unions of chains choose a maximal local subring $O'$ of $K'$ dominating this local ring, in the order by domination. It is a valuation ring.

Indeed for $z\in K'^\times$ outside it, $\mathfrak m O'[z]=O'[z]$ where $\mathfrak m$ is its maximal ideal, since otherwise localization at a maximal ideal above $\mathfrak m$ would enlarge it. Write $1=\sum_{j=0}^l a_j z^j$ with $a_j\in\mathfrak m$. Divide by $(1-a_0)z^l$ to see that $z^{-1}$ is integral over $O'$. Now $\mathfrak m O'[z^{-1}]$ is proper by Nakayama's lemma for this nonzero finite module.

Localization and maximality imply $z^{-1}\in O'$, so $O'$ is a valuation ring. As $O'$ dominates a local ring in which $x^{-1}$ is a nonunit, $x\notin O'$; but $x\in A\subseteq O'$ as shown above, a contradiction. Thus $A$ is integral over $B'$ and finite as a module by finite algebra generation.

Finally over an algebraically closed field the group map is injective on points. Order the weights by decreasing pairing with a strictly dominant cocharacter separating distinct weights. A kernel element preserves the initial flag, hence so does the Weyl term of its Bruhat decomposition, since positive roots are upper triangular. A preserving Weyl element fixes every weight, hence is trivial.

In the Borel the diagonal and root parameters are detected as above. The differential at $1$ is injective because the root derivatives are nonzero in distinct weight shifts and the torus derivative is injective by integral spanning. Translate to get injectivity everywhere on the fibre. Each geometric fibre over $\Spc B'$ is finite with at most one point.

At a geometric point of the fibre the injectivity of the differential gives $\mathfrak m/\mathfrak m^2=0$, hence $\mathfrak m=0$ by Nakayama. Thus $1$ spans every geometric fibre algebra, including the zero algebra. The finite $B'$-module $A/B'$ vanishes on all geometric fibres, hence at every maximal ideal by faithful field extension and Nakayama. This proves the closed immersion.
\end{proof}

Use the given $M$ from now on, taking a trivial line only in the empty datum with $M=0$. The lemma concerns the split group scheme and does not identify its points over an arbitrary ring with the subgroup generated by the indicated matrices.

Taking Laurent coefficients of the torus coaction splits $M$ into its free weight spaces. The weights generate $X$ by closed immersion of the torus. Order the distinct weights $\lambda_1,\ldots,\lambda_a$ by decreasing pairing with the same $r\in Y$ as in Section~\ref{sec:projectors}, obtained by avoiding finitely many rational hyperplanes and clearing denominators. Set
\[
       d_M=\max_{i,j}\pair{\lambda_i-\lambda_j}{r}.
\]
The stabilizer in $\mathcal G$ of the increasing flag of initial blocks is $B$, over every ring. The positive radical acts by block upper unitriangular matrices by the root shifts. Over a field remove the Borel factors in finite Bruhat decomposition. A Weyl representative preserving the flag must preserve each weight and so has trivial Weyl element.

Over a ring, a point preserving the flag therefore belongs to the open cell $U^-TU$ on every residue field, hence over the ring. Its lower unitriangular factor is block upper triangular, thus the identity matrix, which proves the assertion by the closed immersion.

A matrix has \emph{bound} $c\ge0$ if it and its inverse have all entries of valuation $\ge-c$; bounds add under multiplication. Write $\sigma_s^z$ for the rank-one homomorphism of Section~\ref{sec:panel} using uniformizer $z$. Before conjugation by $\diag(z^m,1)$ in the source the linked homomorphism $\phi_\alpha$ can be taken integral. For $\left(\begin{smallmatrix}a'&b'\\c'&d'\end{smallmatrix}\right)$ use the formula
\[
        x_{-\alpha}(c'/a')\alpha^\vee(a')x_\alpha(b'/a')
\]
on the open $a'$ invertible. On the other open $c'$ invertible first multiply on the left by the inverse of the standard Weyl matrix and then multiply the result on the left by $n_\alpha$. They agree and satisfy the group law on the generic fibre by the linked formulas in Proposition~\ref{prop:group}. These identities extend by flatness of $\SL_2$ and its square and separatedness of $\mathcal G$. Write integral polynomial representatives for the entries of $\phi_\alpha$ in $M$ in the four matrix variables. Fix
\[
 b_M=\max\bigl(\{1\}\cup
       \{m\,\deg_{21} P : a_s=\alpha+m\delta,\ P
                       \text{ a nonzero entry polynomial for }\phi_\alpha\}\bigr).
\]
Only the lower left entry can have a pole. Applying the same polynomials to the inverse gives the bound $b_M$ on $\sigma_s^z(\SL_2(\OO_D))$. A product of $i$ such lifts has bound $ib_M$, unchanged by a right Iwahori factor since it and its inverse are integral.

\subsubsection{Positions and rational chambers}

\sectionopening{Here we describe the relative positions of the rational chambers occurring in the galleries of Section~\ref{sec:galleries}.}

For $y=t_\nu v\in W_a$ use $\dot y=\nu(z)\dot v$ with the integral representatives. We have $\mathcal G(D)=\bigcup_{y\in W_a}I_D\dot yI_D$. In fact $I_D$ and the simple representatives generate $\mathcal G(D)$. They contain the translation representatives up to units by Section~\ref{sec:words}, thence all root groups by conjugating their integral subgroups, and we can use finite Bruhat decomposition.

At a chamber of position $y$ (membership in that double coset), use a lift $i_1\dot y$ with $i_1\in I_D$. A simple step $s$ with $y a_s>0$ puts every new point in position $ys$, by moving the factor $X_s(\widetilde c)$ through $\dot y$ into $I_D$. For $y a_s<0$, go first to the point obtained with $c=0$, of position $ys$. By the increasing case applied there every other point is of position $y$. These rules prove coverage by induction on a word.

To check disjointness put $M_z=M\otimes\OO_D$ and form the chain
\[
  \Lambda_i=zM_z+\sum_{h\le i}(M_z)_{\lambda_h}\quad(0\le i\le a),
        \qquad \Lambda_{i+a}=z^{-1}\Lambda_i .
\]
Its stabilizer is $I_D$ by the closed embedding and the flag condition. The dimensions over the residue field of
\begin{equation}\label{eq:chainrank}
    \frac{\Lambda_i\cap g\Lambda_j}
    {(\Lambda_{i-1}\cap g\Lambda_j)+(\Lambda_i\cap g\Lambda_{j-1})}
\end{equation}
are constant on each double coset. For $g=\dot y$ and $1\le j\le a$, only the position with first index
\[
              i=\operatorname{index}(v\lambda_j)-a\pair{v\lambda_j}{\nu}
\]
has a nonzero entry, equal to $\operatorname{rank} M_{\lambda_j}$. Indeed on each weight block the two chains are powers of the same lattice, and only simultaneous jumps to the same power contribute. This recovers $v,\nu$, since the weights span. Positions are also unchanged on extending fields with the same uniformizer, by the representatives and disjointness.

Hence a chamber $x$ of position $y$ has $\operatorname{dist}(o,x)=\ell(y)$ (use a reduced expression and left translation by the Iwahori; each panel changes length by at most one), and for each reduced expression of $y$ it has a unique gallery of that type from $o$ (the last panel has a unique descending neighbour; argue backwards).

More generally the positions reachable by a word allowing stays are precisely its subexpression products, by the panel rules. Every point of each such position is reached, by left translation.

We have $\mathcal C_{F_\infty}^\sigma=\mathcal C_F$ and $\mathcal C_{F_\flat}^\sigma=\mathcal C_{\kappa((t))}$. The rational sets embed by the matrix criterion. For a fixed endpoint, its unique gallery for a reduced expression is fixed at each step. Given a rational lift of the previous chamber the next point corresponds to a fixed first-column line on the panel, hence to a point of $\mathbb P^1(\kappa)$ admitting a rational lift. Induction gives the assertion. In particular we need no fixed representative for an arbitrarily chosen trivialization.

\subsubsection{Truncation over coefficient rings}\label{sec:truncation}

\sectionopening{Here we justify truncating the matrices of Section~\ref{sec:galleries} over rings of functions on families of galleries.}

We include the nonperfect case because a scheme of gallery choices gives functions, even if all the individual residue fields at closed points are perfect. For a $\kappa$-algebra $A$ use the ring $W(A)$ of $p$-typical Witt vectors. Its coordinates are sequences indexed by $j\ge0$ and the ghost polynomials are
\[
               w_j(X)=\sum_{i=0}^j p^i X_i^{p^{j-i}}.
\]
On a polynomial ring over $\Z$ let $\psi$ send all variables to their $p$th powers. A sequence $b_j$ of polynomials is obtained by applying the $w_j$ to a sequence of polynomials if and only if
\[
             b_j\equiv\psi b_{j-1}\pmod {p^j}\qquad (j>0).
\]
Indeed $a^p\equiv\psi a\bmod p$, and a further $p$th power improves a congruence modulo a positive power of $p$ by at least one power, by binomial expansion. Applying this to each earlier term proves necessity and gives the divisibility required for recursive solution for $X_j$. The criterion is stable under sums, negatives and products of ghost sequences, so it defines integral polynomial ring operations, satisfying the ring laws by ghost injectivity over the universal polynomial ring.

The first coordinate is a ring homomorphism and $[x]=(x,0,\ldots)$ is multiplicative. Over $A$, $x\in W(A)^\times\iff x_0\in A^\times$. For $j>0$ the coefficient of the new variable $Y_j$ in the $j$th product coordinate is $X_0^{p^j}$ modulo $p$, by the ghost equation.

The identity in characteristic $p$
\begin{equation}\label{eq:wittshift}
                  p(x_0,x_1,\ldots)=(0,x_0^p,x_1^p,\ldots)
\end{equation}
follows because the two universal ghost terms differ in degree $j$ by $p^{j+1}X_j$ and the same congruence calculation gives equality of the coordinates modulo $p$ by induction. Thus $p$ is regular if $A$ is reduced. For a perfect field, $p^j W(A)=\{x:x_0=\cdots=x_{j-1}=0\}$. The unit criterion makes this a complete discrete valuation ring.

Identify $W(\kappa)$ with a subring of $O$. Lift a monic minimal polynomial of a generator of $\kappa/\F_p$ to $\Z_p$. The chosen residue root lifts uniquely in each of the two rings by Newton iteration with unit derivative. Its powers of exponents $0,\ldots,f-1$ give a basis over $\Z_p$ in $W(\kappa)$, by successively expanding modulo powers of $p$, and are independent in $O$ by cancelling any common power of $p$ and reducing.

This gives the inclusion. The elements $1,\varpi,\ldots,\varpi^{e-1}$ are a basis of $O$ over $W(\kappa)$. Nonzero terms have pairwise different valuations modulo $e$, and for spanning one subtracts successively multiples of $p^n\varpi^i$ by lifts of residue digits at each valuation $ne+i$, collecting convergent coefficients. In the expansion $\varpi^e=\sum_{i<e}a_i\varpi^i$ each $a_i$ is divisible by $p$ and $a_0/p$ is a unit by that same valuation calculation.

Put $\Delta(A)=W(A)\otimes_{W(\kappa)} O$ and use the power basis in $\varpi$. There is a surjective ring map
\begin{equation}\label{eq:wittflat}
  \theta:\Delta(A)\longrightarrow A[t]/(t^e),\qquad
       \theta\left(\sum_{i<e}u_i\varpi^i\right)=\sum_{i<e}u_{i,0}t^i .
\end{equation}
Multiplicativity follows from the relation for $\varpi^e$. Write $\sigma$ for $Q$th powers of Witt coordinates, fixing $O$. This is a ring endomorphism by functoriality. For $v\in\Delta(A)$, $v\in\Delta(A)^\times\iff\theta(v)|_{t=0}\in A^\times$, with $\theta$ as in \eqref{eq:wittflat}. Indeed the determinant of multiplication in the power basis reduces by the first Witt coordinate to the $e$th power of this constant term.

Apply the Witt unit criterion and invert the multiplication matrix. In particular $\varpi^e$ is $p$ times a unit in $\Delta(A)$ and $\varpi$ is regular for reduced $A$.

For $A$ a perfect field the kernel of \eqref{eq:wittflat} is $p\Delta(A)$ by \eqref{eq:wittshift}. Thus $\Delta(A)$ is a complete discrete valuation ring by its truncation through order $e$, the unit criterion and completeness for powers of $p$. Take $F_\infty=\Delta(k)[1/\varpi]$. The fixed field of $\sigma$ is $F$ by the power basis and the fixed digits.

For arbitrary $A$ we have instead the useful implication
\begin{equation}\label{eq:wittker}
       \theta(v)=0\quad\Longrightarrow\quad
                         \sigma v\in\varpi^e\Delta(A).
\end{equation}
Indeed a Witt vector with first digit zero acquires a factor $p$ after applying $\sigma$, by \eqref{eq:wittshift} applied to the remaining digits raised to $Q/p$. For example over $\kappa[x]$ the vector $(0,x,0,\ldots)$ does not itself have that factor.

Suppose $A$ reduced. Call $g\in\mathcal G(\Delta(A)[1/\varpi])$ and $h\in\mathcal G(A((t)))$ matched with bound $c\ge0$ if their matrices in $M$ and the inverse matrices, multiplied on the two sides respectively by $\varpi^c,t^c$, are integral and agree under \eqref{eq:wittflat} and reduction modulo $t^e$. This condition is preserved by increasing the bound, by inversion, by applying $\sigma$ on coefficients, and by change of reduced base ring.

Multiplication adds bounds. Write $I_\varpi,I_t$ for integrality with reduction into $B$ modulo the respective uniformizers. Then for $c<e$,
\begin{equation}\label{eq:matchedI}
          g\in I_\varpi\Longrightarrow h\in I_t,\qquad
          h\in I_t\Longleftrightarrow \sigma g\in I_\varpi .
\end{equation}
To see this for an entry $x,y$ of the two matrices or inverses, membership of $x$ in $\varpi^j\Delta(A)$ for $j=0,1$ implies membership of $y$ in $t^j A[[t]]$ since $c+j\le e$. In the other direction, lift the image of $t^{-j}y$ by \eqref{eq:wittflat}, say to $a$. Apply \eqref{eq:wittker} to $\varpi^c x-\varpi^{c+j}a$ and cancel $\varpi^c$. This gives $\sigma x\in\varpi^j\Delta(A)$.

These entrywise criteria suffice by the closed immersion, regularity of the uniformizers and the block criterion for the Borel. Finally $\sigma g\in I_\varpi\Rightarrow\sigma h\in I_t\Rightarrow h\in I_t$, the last by reducedness. For perfect fields all three conditions are equivalent.

For $m\in\SL_2(A)$ lift each entry by $[\,\cdot\,]$. The determinant $\eta$ of the result has $\theta(\eta)=1$. Multiply its second column by $\eta^{-1}$ to obtain $\widetilde m\in\SL_2(\Delta(A))$ preserving the lifted first column. This procedure commutes with $\sigma$ and change of ring. Then $\sigma_s^\varpi(\widetilde m),\sigma_s^t(m)$ match with bound $b_M$ by the cleared polynomial formulas.

For a gallery given by successive matrices $m_j$, denote the corresponding partial products by $P_j^\varpi,P_j^t$. They match with bound $j b_M$. In particular, for an initial segment of length $i$ and tail of length $d$ satisfying
\[
          (\sigma P_{i+d}^t)^{-1}P_i^t\in I_t,\qquad
                              b_M(2i+d)<e ,
\]
one has the following family over $A$ for any $g\in\mathcal G(F)$,
\begin{equation}\label{eq:integraltail}
     Z_j=g\,\sigma P_{i+j}^\varpi\quad(0\le j\le d),\qquad
     (\sigma Z_d)^{-1}Z_0\in I_\varpi,\qquad
     Z_{j-1}^{-1}Z_j=\sigma_{s_{i+j}}^\varpi(\sigma\widetilde m_{i+j}).
\end{equation}
This is \eqref{eq:matchedI} on the relative product. The displayed extra $\sigma$ is legitimate on a reduced base even when its inverse is unavailable.

\subsubsection{Short products and change of centre}

\sectionopening{Here we transport the panel operations of Section~\ref{sec:character} between the two local fields and compare different choices of centre.}

\begin{proposition}\label{prop:balltransfer}
For $2 b_M l<e$ there is a canonical pointed bijection
\[
      \iota:B_{F_\flat}(o,l)\longrightarrow B_{F_\infty}(o,l),
               \qquad P_j^t I_{F_\flat}\longmapsto
                            P_j^\varpi I_{F_\infty}\quad (j\le l)
\]
for the chosen uniformizers and residue identification. It is compatible with shrinking $l$, intertwines $\sigma$ and identifies the rational subballs. If $4 b_M l<e$ it preserves all pairwise positions. Every $i\in I_F$ acts through this comparison by a rational element $i^\flat\in I(\F_Q)$ on the entire first ball.
\end{proposition}
\begin{proof}
A panel is exhausted by the lifts of residue first-column lines. Every successive choice in either field is therefore obtained by the paired construction, adjusting the current lift at each step. Endpoint equality for galleries of lengths $j,j'$ is the Iwahori condition for the quotient of their products. Its bound is $b_M(j+j')<e$. This proves the pointed bijection by \eqref{eq:matchedI} over the perfect field, and the two assertions about Frobenius follow from the lift and the rational chamber calculation.

Every element of $I_{F_\infty}$ has a match with bound zero in $I$, by lifting the truncated coordinates of the open cell to $k[[t]]$, including units for the torus and elements of $t k[[t]]$ for negative roots. For elements of $I_F$ one can use coefficients in $\kappa$. For $h\in\mathcal G(F_\infty)$ of position $y$, write $h=i_1\dot y i_2$ with both outside factors in $I_{F_\infty}$.

Use a reduced expression for $\dot y$, absorbing any remaining torus units into the outside factors. The simple representatives and the two matched factors give $h^\flat\in\mathcal G(F_\flat)$ of position $y$ matching $h$ with bound $b_M\ell(y)$. If $h\in\mathcal G(F)$ we may do this over the rational fields by invariance of position.

If $h$ already matches $a'\in\mathcal G(F_\flat)$ with bound $c$ and $c+b_M\ell(y)<e$, then $a'I=h^\flat I$ by \eqref{eq:matchedI} on the two relative products, one of which is the identity. Apply this to the quotient of the two endpoint products. Both the available bound and $b_M\ell(y)$ are at most $b_M(j+j')$. This proves the assertion on positions, including panels between boundary chambers.

For the action of $i\in I_F$, compare $i P_j^\varpi$ with any lifted gallery of length at most $l$ to $i^\flat P_j^t I$. Their quotient has bound $\le2b_M l$, so \eqref{eq:matchedI} applies to it. This proves the assertion independently of the match chosen with bound zero.
\end{proof}

We state two compatibility rules. For $g,g'\in\mathcal G(F)$ and a rational translation $\gamma$, write $h=g^{-1}\gamma g'$ and choose a match $h^\flat$ as above. For chambers $C,C'$ reached at lengths $j,j'$ within the comparison, with $y$ the position of $h$,
\begin{equation}\label{eq:charttransition}
 g\,\iota(C)=\gamma g'\,\iota(C')
    \quad\Longleftrightarrow\quad C=h^\flat C'
                 \qquad\bigl(b_M(j+\ell(y)+j')<e\bigr).
\end{equation}
Indeed apply \eqref{eq:matchedI} to the quotient, with the middle factor $h$. In particular a product of chosen matches of displacements of product one, whose lengths sum to $n<e/b_M$, is congruent to $1$ modulo $t^{e-b_M n}$ in $M$. No homomorphism of the two full groups is required.

For the prepended step $P_c$ of Section~\ref{sec:frobtrace} take the rational matrix $1$ for the stay or
\[
       m_c=\begin{pmatrix}1&c\\0&1\end{pmatrix}
                    \begin{pmatrix}0&1\\-1&0\end{pmatrix}
\]
for $c\in\kappa$. Write $\widehat h_c=\sigma_s^\varpi(\widetilde m_c)\in\mathcal G(F)$ with the evident convention for the stay. Then the chambers $\widehat h_c\mathcal I$ enumerate the full rational panel. By multiplication of matched products, prepending $P_c$ translates every old chamber in the comparison by $\widehat h_c$ whenever the new lengths remain in range.

\subsubsection{A distance bound for twisted galleries}\label{sec:distance}

\sectionopening{Here we bound the distance of a gallery satisfying the return condition of Section~\ref{sec:frobtrace} from a rational chamber.}

For $d\ge0$ set
\begin{equation}\label{eq:n0}
 n_0(d)=\max\bigl\{\ell(t_\nu v):v\in W,\ \nu\in Y,\
        |\pair{\lambda_i}{\nu}|\le b_M d\, d_M\text{ for every }i\bigr\}.
\end{equation}
This is finite since the weights span. For the trivial group take $n_0(d)=0$.

\begin{lemma}\label{lem:rationalcentre}
If a gallery $x_0,\ldots,x_d$ in $\mathcal C_{F_\infty}$ satisfies $x_0=\sigma x_d$, there is a rational chamber at distance at most $n_0(d)$ from $x_0$.
\end{lemma}
\begin{proof}
Write $x_0=g I_{F_\infty}$. Applying $\sigma$ to the path gives one from $\sigma x_0$ to $x_0$. Thus $g^{-1}\sigma g$ has bound $c=b_M d$. Write
\[
                 g=\nu(\varpi)u j,\qquad
        u\in U(F_\infty),\quad j\in\mathcal G(\OO_{F_\infty}).
\]
For this decomposition, the cells $U(F_\infty)\dot y I_{F_\infty}$ cover by the panel argument of Section~\ref{sec:panel} with the finite part of the root determining the sign. Indeed any positive finite root factor may go to the left at arbitrary level. For the negative sign, use the chamber with zero parameter and apply the positive rule there. The simple representatives and Iwahori generate, so this proves coverage. Move the translation to the left and the integral Weyl representative to the right.

The same bound $c$ holds for $u^{-1}\sigma u$ by integrality of $j$ and its inverse. Put $a'=r(\varpi^c)$ and $v'=a' u (a')^{-1}$. Each strictly upper block of $u^{-1}\sigma u$ and of its inverse acquires at least $c$ units of valuation under this conjugation. Hence $(v')^{-1}\sigma v'\in U(\OO_{F_\infty})$ by the closed embedding. We solve
\[
               h^{-1}\sigma h=(v')^{-1}\sigma v',
                          \qquad h\in U(\OO_{F_\infty}).
\]
In ordered root coordinates the product formula in root $\alpha$ adds the two coordinates plus terms of smaller heights, by torus homogeneity of the product polynomials and the identity law. Solve successively for the coordinates in $\sigma h=h((v')^{-1}\sigma v')$. Each equation is $\sigma x-x=b'$ with integral right side. Solve first in $k$ by algebraic closedness, then at each level $n$ add $\varpi^n y$ correcting the discrepancy by $\bar y^Q-\bar y$ in that digit. Completeness gives the solution. Thus $v'h^{-1}$ is $\sigma$-fixed, i.e.\ lies in $U(F)$, and
\[
         g_0=\nu(\varpi)(a')^{-1}v'h^{-1}a'\in\mathcal G(F),
           \qquad  g_0^{-1}g=(a')^{-1}ha' j
\]
has relative bound $c\,d_M$, including the inverse. On extracting the Iwahori position one can remove the integral factors and obtain this same bound on the translation. Its exponents satisfy \eqref{eq:n0}.
\end{proof}

Fix a maximum length of the initial segment $N$ and tail length $d$. One simultaneous choice for the point comparisons below is
\begin{equation}\label{eq:radii}
         R\ge\max(100(n_0(d)+d+1),4N),\qquad e\ge100b_M R .
\end{equation}
We can impose on the cocompact group $\Gamma$ of Proposition~\ref{prop:lattice} the condition
\begin{equation}\label{eq:separation}
       \gamma\in\Gamma,\quad g\in\mathcal G(F),\quad
        \operatorname{dist}(g\mathcal I,\gamma g\mathcal I)\le100R
                                  \quad\Longrightarrow\quad \gamma=1 .
\end{equation}
Indeed elements of bound $100b_M R$ in the given matrix group over $F$ form a compact set, by closedness in the product of two bounded matrix sets with matrix and inverse as coordinates. The traces and inverse traces in the original representation are continuous there. Take $c$ in \eqref{eq:trdeep} to clear their denominators. Use the bound on $g^{-1}\gamma g$ and invariance of both traces under conjugation.

If two translates of any chamber by $\gamma,\gamma'\in\Gamma$ lie at distances $l,l'$ from one rational chamber and $l+l'\le100R$, then $\gamma(\gamma')^{-1}$ moves that rational chamber by at most $l+l'$. Thus $\gamma=\gamma'$. This applies to the mixed chambers by invariance of rational distances. Finally $\Gamma\backslash\mathcal G(F)/\mathcal I$ is finite by cocompactness and openness, and every rational chamber has trivial stabilizer, so sums over these orbits carry no stabilizer factors.

\subsection{The two inserted cycle relations}\label{sec:placed}

\sectionopening{In this subsection, we turn the two vanishing identities of Section~\ref{sec:ann} into relations among cycles with coefficients.}

We give an arithmetic conclusion of the trace calculation without a global moduli hypothesis. We specify the quotient in which it holds, since a degree functional must respect all its relations.

Fix a word $z$ of length $d$, use \eqref{eq:radii}--\eqref{eq:separation}, and let $\rho:\Gamma\to\GL(V)$ be a complex representation of any dimension. Let $\mathcal F_\rho$ consist of functions $f:\mathcal C_F\to V$ satisfying $f(\gamma x)=\rho(\gamma)f(x)$. The operators $B_s$ preserve this space by invariance of the panel relation under translation. For $|u|\le N$ define on closed points of $D_u(z)$
\[
     \tau_u(y)=\iota(\operatorname{tail}_z y)
           \in\mathcal C_{F_\infty}^{\,d+1},
\]
applying the bijection to each chamber. These lists satisfy $x_0=\sigma x_d$. For $g\in\mathcal G(F)$ we call $g\tau_u(y)$ the list based at $g$.

Form the direct sum of $\mathrm{CH}_*(D_u(z))\otimes_\C V$ indexed by $(g,u)$ for all such $g,u$, with complex Chow coefficients. Denote its generators by $[g,u,C,v]$. Impose the following relations. For maps $p:T\to D_u(z)$, $p':T\to D_{u'}(z)$ from a common reduced proper variety, suppose there is a single $\gamma\in\Gamma$ with
\begin{equation}\label{eq:placed}
         g'\tau_{u'}(p'(t'))=\gamma g\tau_u(p(t'))
                      \qquad\text{for every closed point }t'\in T .
\end{equation}
For $C\in\mathrm{CH}_*(T)$ impose
\begin{equation}\label{eq:placedrel}
     [g',u',p'_* C,\rho(\gamma)v]=[g,u,p_* C,v].
\end{equation}
Write $\mathcal D_{\Gamma,N}(z;\rho)$ for the result. The dimension grading is preserved. This definition uses ordinary proper pushforward, so generically inseparable maps carry their degrees.

Let $\mathcal R\subset\mathcal G(F)$ choose one lift of a rational chamber in each $\Gamma$-orbit. For every homogeneous loop $A:H_u\to H_{u z}$ set
\begin{equation}\label{eq:trplaced}
    \mathcal T_u(A)f=
          \sum_{g\in\mathcal R}
                [g,u,S_u(\mathfrak a(A)), f(g\mathcal I)]
             \quad\text{in }\mathcal D_{\Gamma,N}(z;\rho).
\end{equation}
This lies in degree $d-\deg A$.

\begin{proposition}\label{prop:placedtrace}
The maps \eqref{eq:trplaced} are independent of $\mathcal R$. They satisfy \eqref{eq:rotate} and \eqref{eq:panelrule} for all source word lengths in range.
\end{proposition}
\begin{proof}
Put $S=S_u(\mathfrak a(A))$. If $g'\mathcal I=\gamma g\mathcal I$, take $i=(\gamma g)^{-1}g'\in I_F$ and use the action of $i^\flat$ on $D_u(z)$ from Proposition~\ref{prop:balltransfer}. Thus $g'\tau_u(y)=\gamma g\tau_u(i^\flat y)$ and $(i^\flat)_* S=S$ by Proposition~\ref{prop:preprational}. By \eqref{eq:placedrel},
\[
             [g',u,S,\rho(\gamma)v]=[g,u,S,v].
\]
Consequently $T_x v=[g,u,S,v]$ is well defined for $x=g\mathcal I$ and $T_{\gamma x}\rho(\gamma)=T_x$. This proves independence. For each fixed $g,v$ the common-tail relations of Section~\ref{sec:frobtrace} hold with $\gamma=1$. Thus Proposition~\ref{prop:frobcyc} proves \eqref{eq:rotate}.

For $|u|<N$, prepending the rational step gives
\[
      [g,su,(P_c)_*S,v]=[g\widehat h_c,u,S,v]
\]
by the last compatibility in Section~\ref{sec:balls}. Therefore \eqref{eq:panelcycle} gives, with $\mathfrak R$ the chambers of $\mathcal R$ and $\sim_s$ denoting membership in one $s$-panel,
\[
      \mathcal T_{su}(1_s\otimes A)f=
       \sum_{x\in\mathfrak R}\sum_{y\sim_s x} T_y f(x)
       =\sum_{x\in\mathfrak R}T_x\sum_{y\sim_s x}f(y).
\]
For the second equality write $y=\gamma x'$ uniquely with $x'\in\mathfrak R$. The summand is $T_{x'}f(\gamma^{-1}x)$, and $(x,x',\gamma)\mapsto(x',x,\gamma^{-1})$ is a bijection of the finite set of incidences by symmetry. It includes the stay exactly once, and keeps distinct the contributions of directions with the same quotient image. The last expression is $\mathcal T_u(A)B_s f$.
\end{proof}

\begin{theorem}\label{thm:tworelations}
Use the projectors of Section~\ref{sec:ann} and choose $N$ as in Corollary~\ref{cor:uniformwords}. Use $d=2L$ in \eqref{eq:radii}, so in particular the place has absolute ramification $e\ge100b_MR$. The spectral ingredient here is the local construction of Theorem~\ref{thm:chamber}. Let $\eta$ be a parameter of the joint approximate spectrum at this place with $\ell_{P\boxtimes P'}(Q,\eta)\le k_0$.

Choose $\Gamma$ as in \eqref{eq:separation} and take the representation and norm-one function $f$ of Theorem~\ref{thm:chamber}. For each $a=0,1$, every $h\ge k_0+|W|$ and every homogeneous $J\in H_{z_a}$, there is a unique cycle class $C(a,h,J)$ on the return locus in $P_{z_a}$ with moments
\begin{equation}\label{eq:insertmom}
 \deg_{C(a,h,J)} P=
 \left.\sum_{\epsilon}
  \frac{(J l_a^h C_a)_\epsilon}{T_{z_a}(\epsilon)}
                                      P(l_{z_a}(\epsilon))\right|_0 .
\end{equation}
It satisfies
\begin{equation}\label{eq:insertedrel}
     \sum_{g\in\mathcal R}[g,\emptyset,C(a,h,J),f(g\mathcal I)]
                       =0\quad\text{in }\mathcal D_{\Gamma,N}(z_a;\rho).
\end{equation}
\end{theorem}
\begin{proof}
The column has endpoint one, so it is a loop from the empty word. Corollary~\ref{cor:repmap} gives existence and uniqueness, in dimension $L-h-\deg J$, including zero in negative dimension. Its empty slice is unchanged by the last observation of Section~\ref{sec:frobtrace}. We check the hypotheses of Theorem~\ref{thm:ann}, in the uniform form of Corollary~\ref{cor:uniformwords}, with $N_0=N$.
(1) The traces are the maps \eqref{eq:trplaced}, with values in $\mathcal D_{\Gamma,N}(z_a;\rho)$, defined for source words of length at most $N$. This range is available since $4b_M(N+d)<e$ by \eqref{eq:radii}, which gives the embedding of tails and the action of Proposition~\ref{prop:balltransfer} used in Proposition~\ref{prop:placedtrace}.
(2) The function space is the space of $\rho$-equivariant chamber functions. It is stable under every $B_s$, affine letters included, by the last part of the proof of Theorem~\ref{thm:chamber}.
(3) Relation \eqref{eq:rotate} for both source words of length at most $N$, and \eqref{eq:panelrule} for $|u|<N$, hold by Proposition~\ref{prop:placedtrace}.
(4) The function $f$ of Theorem~\ref{thm:chamber} lies in this space and satisfies \eqref{eq:formtest} for every word, so it is a spherical eigenvector at $\eta$. Also $\eta$ lies in the open set $\mathcal U$ of Corollary~\ref{cor:uniformwords}, since $\ell_{P\boxtimes P'}(Q,\eta)\le k_0$.
(5) The multiplier $J$ is a homogeneous element of $H_{z_a}$, and $J\cdot l_a^hC_a$ is the product in $H_{z_a}$, as for the multiples in Corollary~\ref{cor:uniformwords}. That corollary gives one $N$ for every $h\ge k_0+|W|$ and every homogeneous multiplier.
Theorem~\ref{thm:ann} then gives $\mathcal T_\emptyset(Jl_a^hC_a)f=0$. By the definition \eqref{eq:trplaced} with $u$ empty and the identification of the class just made, this is \eqref{eq:insertedrel}.
\end{proof}

The ramification threshold in this theorem depends on the fixed projector data but not on $\eta$. By itself an equality in this quotient gives no size estimate, even with the norm-one condition; it must be computed in a target where the two relations can be compared.

\subsubsection{Coefficients and ordinary cycles}\label{sec:cycleswithcoeff}

\sectionopening{Here we extend the cycle operations of Section~\ref{sec:support} to coefficients transported along specializations.}

We construct targets for \eqref{eq:insertedrel}. Let $Y$ be a projective $k$-scheme with closed support $Z$. A specialization $x\leadsto y$ means $y\in\overline{\{x\}}$. On scheme points in $Z$ use elements
\[
       m(x,y)\in\Gamma,\qquad m(x,x)=1,\qquad
              m(x,y)m(y,z')=m(x,z')
\]
on every chain. They specify the transport of coefficients when the chosen lifts of the points lie on different sheets. Write $\bar x$ for the reduced closure of $x$ and $d_x=\dim\bar x$.

Use the complex vector space $\mathcal M$ on symbols $[x,\mathcal E,v]$ for $x\in Z$, a coherent sheaf on $Y$ supported set-theoretically on $\bar x$, and $v\in V$. Impose isomorphism and short exact sequence relations in $\mathcal E$ at fixed $x$, linearity in $v$, and
\begin{equation}\label{eq:transportM}
     [x,\mathcal E,\rho(m(x,y))v]=[y,\mathcal E,v]
                 \quad(x\leadsto y,\ \operatorname{supp}\mathcal E\subset\bar y).
\end{equation}
Use the filtration $\mathcal M_{\le j}$ by sheaf support dimension at most $j$. Write $g_x(v)=[x,\OO_{\bar x},v]$. For $\dim\operatorname{supp}\mathcal E\le j$ one has
\begin{equation}\label{eq:leadingG}
 [x,\mathcal E,v]\equiv
      \sum_{y} \operatorname{length}_{\OO_{Y,y}}\mathcal E_y
                  \, g_y(\rho(m(x,y))^{-1}v)
                 \pmod{\mathcal M_{\le j-1}},
\end{equation}
where $y$ runs over the generic points of the $j$-dimensional components of the support. Indeed some power of the product of the ideals of the irreducible components annihilates $\mathcal E$, by noetherianity applied to the radical of the annihilator on a finite affine cover. Multiply successively by those ideals to give a filtration. Each quotient lives on one reduced integral component.

After removing the kernel of restriction to the generic point it embeds by a generic basis into the sheaf of rational vectors. Its intersection with the free sheaf of that rank is coherent, by the noetherian submodule property on affine opens, and the two quotients and the removed kernel have smaller support dimension. Sum the generic ranks, which add to the stated lengths, and apply \eqref{eq:transportM}.

There are two choices of the operator defining the dimension components; the first is available for all $Y$. Take $\mathcal P$ to be pushforward of the sheaf by the absolute $Q$-power Frobenius, keeping $x,v$ fixed. This is finite, since exponents of affine algebra generators can be reduced modulo $Q$ over the perfect field $k$, and identical on underlying points. Thus pushforward is exact and respects the relations. At a point of dimension $j$ the residue field $K$ satisfies
\[
                          [K:K^Q]=Q^j .
\]
Indeed for a rational function field use monomials with exponents below $Q$ in a transcendence basis. The remaining finite algebraic degree cancels against the degree of its $Q$th power copy. By \eqref{eq:leadingG}, $\mathcal P$ acts by $Q^j$ on $\mathcal M_{\le j}/\mathcal M_{\le j-1}$.

For the second choice suppose $Y$ integral of dimension $n$ and smooth along $Z$. Use the pullback $\mathcal B$ by absolute Frobenius. At a closed point of $Z$ the maximal ideal of the local ring $A$ is generated by $n$ elements by smoothness. The fibre of the finite module $F_*A$ over this point has dimension at most $Q^n$, since the quotient by the $Q$th powers of these parameters is spanned by monomials of exponents below $Q$.

For this spanning assertion first reduce modulo the maximal ideal, then expand each successive remainder by the generators, stopping beyond degree $n(Q-1)$. The residue field is perfect. By Nakayama's lemma $Q^n$ generators suffice, and the module has rank $Q^n$ by the function field calculation. The surjection from $A^{Q^n}$ has zero kernel because $A$ is a domain and the kernel has rank zero.

Thus Frobenius is flat there, hence at all points of $Z$ by localization. Pullback on our sheaves is exact and preserves supports. At a point $y\in Z$ of dimension $j$ the length of the pullback of the residue field is $Q^{n-j}$. In fact pushing it forward gives the fibre of the free module of rank $Q^n$ by the scalar tensor identity, and pushforward multiplies finite lengths there by $Q^j$. Thus $\mathcal B$ acts by $Q^{n-j}$ on the $j$th graded piece.

In either case let $\mathcal A$ denote the chosen operator, with eigenvalues $\omega_j=Q^j$ or $Q^{n-j}$ respectively for $0\le j\le\dim Y$. Its polynomial $\prod_j(\mathcal A-\omega_j)$ vanishes by the filtration. The roots are distinct, so we have exact eigenspace projections by interpolation, also for infinite-dimensional $V$. Define
\begin{equation}\label{eq:purecycle}
  C_x(v)=\left(\prod_{j\ne d_x}
       \frac{\mathcal A-\omega_j}{\omega_{d_x}-\omega_j}\right)g_x(v).
\end{equation}
This is the unique $\omega_{d_x}$ eigenvector congruent to $g_x(v)$ modulo $\mathcal M_{\le d_x-1}$. We keep the choice fixed throughout a calculation. The pullback choice is the one relevant to degenerating a class in a smooth ambient variety. No equality of the two projections on actual classes is assumed.

For a line $L'$ on $Y$, tensor product by $L'$ gives $T_{L'}$ on $\mathcal M$. The endomorphism $\Delta_{L'}=1-T_{L'}^{-1}$ lowers the filtration by \eqref{eq:leadingG}. Thus
\[
       c(L')=\log T_{L'}=\sum_{j=1}^{\dim Y}\Delta_{L'}^j/j .
\]
As the $\Delta_{L'}$ commute and are nilpotent, the finite logarithm gives $c(L'\otimes L'')=c(L')+c(L'')$. Frobenius raises each transition function to its $Q$th power, so
\[
      \mathcal P T_{L'}^Q=T_{L'}\mathcal P,\qquad
      \mathcal B T_{L'}=T_{L'}^Q\mathcal B
\]
for the respective choices, by the projection formula for a free rank-one module on each trivialization and by functoriality of pullback. Taking logarithms shows that $c(L')$ sends dimension-$j$ eigenvectors to dimension-$(j-1)$ eigenvectors, and kills those of dimension zero.

If $s$ is a generically nonzero section of $L'$ on $\bar x$, the exact sequence of multiplication by $s$ gives
\begin{equation}\label{eq:divcoef}
 c(L')C_x(v)=\sum_y \operatorname{ord}_y(s)
               \,C_y(\rho(m(x,y))^{-1}v).
\end{equation}
Here $y$ runs over the codimension-one components of the zero scheme, with order the length of the quotient by the local equation in $\bar x$. Indeed $\Delta_{L'}g_x(v)$ is represented by the structure sheaf of the zero scheme. Use \eqref{eq:leadingG} in dimension $d_x-1$. Powers of $\Delta_{L'}$ of order at least two and replacement of $g_x$ by $C_x$ in the logarithm contribute only in smaller dimensions.

Both sides belong to the same eigenspace, in which a vector supported in smaller dimension is zero. For $d_x=0$ both sides vanish.

For a closed $Z'\subseteq Z$ and a function $\epsilon$ on its scheme points with values in $\Gamma$ satisfying
\begin{equation}\label{eq:compatiblelabels}
              \epsilon(x)=m(x,y)\epsilon(y)\quad(x\leadsto y),
\end{equation}
there is a well-defined map
\begin{equation}\label{eq:weightedChow}
     T_\epsilon:\mathrm{CH}_*(Z')\longrightarrow\Hom_\C(V,\mathcal M),
              \qquad T_\epsilon([\bar x])v=C_x(\rho(\epsilon(x))v).
\end{equation}
In fact each nonzero rational function on a projective integral subvariety is a ratio of generically nonzero homogeneous sections of the same degree, by homogenizing a fraction on a standard affine chart. Apply \eqref{eq:divcoef} to the two sections. Their left sides agree, and the difference of the right sides is the image of the principal divisor by \eqref{eq:compatiblelabels}. The map is compatible with passage to closed subvarieties with the restricted indices.

More generally $T_\epsilon(c_1(L'|_{Z'})C)=c(L')T_\epsilon(C)$. To reduce to \eqref{eq:divcoef}, tensor $L'$ by a sufficiently positive power of the embedding line to obtain a section nonzero generically on $\bar x$: choose one on a dense standard affine open and trivialize the embedding line on each standard chart; on the intersection with the dense open the section lies in a localization of the module of sections on the chart, a single power of the coordinate defining that open clears the denominators on all charts, and the results glue by generic equality on the integral variety. Subtract the formula for the embedding power using additivity of $c_1$ and $c$.

\subsubsection{The two orders and inseparable degrees}\label{sec:twoorders}

\sectionopening{Here we compute the inseparable degrees introduced by the two cyclic orders in Section~\ref{sec:frobtrace}.}

We will use a common word $w$ for the ambient geometry. Write $w=A B$ and $z=B A$ for a cyclic cut, with $r=|A|$, $s=|B|$. If $x_0,\ldots,x_d$ are of type $z$ with $x_0=\sigma x_d$, put
\begin{equation}\label{eq:turn}
    y_j=\begin{cases}
             x_{s+j} &0\le j\le r,\\
             \sigma^{-1}x_{j-r}&r<j\le d .
         \end{cases}
\end{equation}
These are of type $w$ with $y_0=\sigma y_d$. At the join $x_d=\sigma^{-1}x_0$. The formula commutes with rational left translation, and is bijective on twisted lists, with inverse obtained by taking the second part under $\sigma$ and then the first part. It works also for an empty part: for $A=\emptyset$ it applies $\sigma^{-1}$ to the entire list, and for $B=\emptyset$ it leaves the list unchanged. In the application $w=D D^*$ and $z\in\{D D^*,D^* D\}$; for $z=w$ we may take $B=\emptyset$.

On an equal-characteristic gallery chart all terms of \eqref{eq:turn} become morphisms on bounded flags after precomposition by one $\mathfrak F$ on the source. They then read
\[
          \mathfrak F x_s,\ldots,\mathfrak F x_d=x_0,\quad x_1,\ldots,x_s .
\]
In particular one must keep the degree of the inverse twist when using these lists on cycles. For an $\F_Q$-model $S$ base changed to $k$, denote its coefficient $Q$-power morphism by $\mathfrak F_S$. This is a $k$-morphism, distinct from absolute Frobenius as a map on constants. It sends an integral $j$-dimensional subvariety to the coefficient conjugate with degree $Q^j$ by the same function field argument as above.

Coefficient conjugation respects rational equivalence since it preserves the local lengths in the definition of order. Thus $\mathfrak F_{S,*}$ is invertible over $\C$.

For a map on closed points $\Phi=\phi\mathfrak F_S^{-b'}$ with $\phi:S\to Z'$ proper and $b'\ge0$, use
\begin{equation}\label{eq:inversepush}
           \Phi_*=\phi_*(\mathfrak F_{S,*})^{-b'} .
\end{equation}
One may increase $b'$ and precompose $\phi$ with the additional Frobenius powers. If $p:T\to S$ is proper with $T$ reduced of finite type over $k$, let $T^{[-b']}$ and $p^{[-b']}$ be the inverse coefficient twists by $Q^{b'}$, identifying the twisted $S$ by its model. Then $F_T^{b'}:T^{[-b']}\to T$ is relative Frobenius, and
\[
   \mathfrak F_S^{b'} p^{[-b']}=p F_T^{b'},\qquad
   \Phi_* p_*=(\phi p^{[-b']})_* (F_{T,*}^{b'})^{-1}.
\]
These identities follow on affine coordinates and by composition of proper pushforwards. The relative pushforward is invertible by the coefficient conjugation and degree calculation. Consequently two composites from a common $T$ agreeing on closed points have equal pushes into their common reduced closed image. Take a common $b'$: the resulting morphisms agree on all closed points of $T^{[-b']}$, so their equalizer, closed since the target is separated, is the whole scheme by reducedness and density of closed points.

\begin{proposition}\label{prop:traceweights}
Suppose that for every $g,u$ as above there are maps $\Phi_{g,u}:D_u(z)\to Z\subset Y$ on closed points of the form allowed in \eqref{eq:inversepush}, with functions $\epsilon_{g,u}$ satisfying \eqref{eq:compatiblelabels} on their closed images. Whenever
\[
                 g'\tau_{u'}(y')=\gamma g\tau_u(y)
\]
at closed points and $\gamma\in\Gamma$, assume
\begin{equation}\label{eq:compatiblecharts}
 \Phi_{g',u'}(y')=\Phi_{g,u}(y)=x,\qquad
             \epsilon_{g',u'}(x)\gamma=\epsilon_{g,u}(x).
\end{equation}
Then the assignment
\[
     [g,u,C,v]\longmapsto
           T_{\epsilon_{g,u}}\big((\Phi_{g,u})_* C\big)v
\]
defines a linear map $\mathcal D_{\Gamma,N}(z;\rho)\to\mathcal M$, taking dimension $j$ into the $\omega_j$ eigenspace. Either Frobenius convention of Section~\ref{sec:cycleswithcoeff} can be used under its stated hypotheses.
\end{proposition}
\begin{proof}
For \eqref{eq:placed} the composites into $Z$ have equal pushes into their common closed subimage, by \eqref{eq:inversepush}. On that subimage the compatibility condition of \eqref{eq:compatiblecharts} holds at every scheme point. Indeed take any closed specialization, use the identity there and multiply both sides on the left by the common $m$ from \eqref{eq:compatiblelabels}.

Now apply \eqref{eq:weightedChow} to obtain \eqref{eq:placedrel}. Dimension follows from proper pushforward and the projection \eqref{eq:purecycle}.
\end{proof}

In particular \eqref{eq:insertedrel} gives the vanishing of the sum of the corresponding coefficient classes. If the chart for the empty initial segment is computed on another projective variety $T$ with proper $p:T\to D_\emptyset(z)$, a class $C$ there can replace $C(a,h,J)$ provided $p_* C$ has \eqref{eq:insertmom} and the new charts and their coefficient functions agree with $\Phi_{g,\emptyset}p$ and its coefficient functions.

This follows by detection on the return locus and the same argument for composites. Verifying \eqref{eq:compatiblecharts} concerns only points and specializations; a degree identity for the resulting classes is a further step.

\section{Projective models and Frobenius}

\subsection{A projective support for the two orders}\label{sec:projectivesupport}

\sectionopening{In this subsection, we construct one reduced projective scheme supporting both cycle relations of Section~\ref{sec:placed}.}

The scheme carrying the classes of Section~\ref{sec:placed} is built from the local model on bounded sets, glued by translations between finite-dimensional flag spaces.

\begin{theorem}\label{thm:projectivesupport}
Under \eqref{eq:radii}--\eqref{eq:separation}, for a fixed word $w$ of length $d$ there is a reduced projective scheme $Z$ over $k$, with an $\F_Q$-model, whose closed points are
\begin{equation}\label{eq:twistedspace}
  \Gamma\backslash\{(x_0,\ldots,x_d)\text{ of type }w
        \text{ in }\mathcal C_{F_\infty}:x_0=\sigma x_d\}.
\end{equation}
It has transports $m$ and proper maps in the sense of \eqref{eq:inversepush} for every cyclic cut $z=B A$, $w=A B$, satisfying \eqref{eq:compatiblelabels} and \eqref{eq:compatiblecharts}. Thus Proposition~\ref{prop:traceweights} applies simultaneously to both orders of Theorem~\ref{thm:tworelations}, with $Y=Z$ and Frobenius pushforward, or with any projective closed embedding of $Z$ into an integral $Y$ smooth along $Z$ and Frobenius pullback.
\end{theorem}

\subsubsection{Flags in a finite interval}

\sectionopening{Here we describe the chambers of Section~\ref{sec:balls} by flags in a finite quotient of a lattice.}

Over $k$ use $D=M\otimes k[[t]]$ and the chain of Section~\ref{sec:balls}. In this subsubsection $D$ denotes a lattice. A loop $C$ in the coset of a chamber will be called a representative, or trivialization, of that chamber. For representatives of bound at most $c$ and a truncation parameter $a'>c$ use the flag
\begin{equation}\label{eq:window}
      (C\Lambda_i/t^{a'}D)_{1\le i\le a}
                         \quad\text{in }t^{-a'}D/t^{a'}D .
\end{equation}
The containments $t^{a'}D\subseteq C\Lambda_i\subseteq t^{-a'}D$ follow from the bounds on $C^{\pm1}$ and $tD\subseteq\Lambda_i\subseteq D$. Since $\det C=1$, $\dim C\Lambda_i/t^{a'}D=\dim\Lambda_i/t^{a'}D$: over a discrete valuation ring a cleared square matrix is diagonalized by left and right multiplication by integral elementary matrices (move an entry of least valuation to position $(1,1)$, clear the other entries in positions $(1,j)$ and $(i,1)$, repeat), and the sum of the diagonal valuations, corrected by the clearing power, is the index against a common lower lattice.

Hence on a reduced finite-type family the shifted columns and their $t$-multiples in the interval span subbundles: all larger minors vanish and some full-rank minor is locally a unit. The flag is a morphism to a product of Pl\"ucker embedded Grassmannians. On a nonzero minor the subspace is the graph of the matrix of signed ratios of minors obtained by replacing one basis index; the other minors are the minors of this graph matrix, giving the closed image on each projective chart. No infinite-dimensional flag scheme is used.

The flags determine the chamber after any base change: inverse images of the subspaces of the flag recover the lattices. For equality of two chambers the last lattice gives integrality of the quotient and its inverse, and the others give the condition on the block flag. The closed immersion of Section~\ref{sec:balls} and regularity of $t$ give the group condition over rings with nilpotents as well.

Translation by a fixed loop $H$ of bound $h$ is a closed immersion of flag products into the interval $a'+h$, with image the flags $V$ with $Ht^{a'}D\subseteq V\subseteq Ht^{-a'}D$ modulo the new lower cutoff; the inverse is the quotient by $Ht^{a'}D$ followed by $H^{-1}$. For $H=1$ this is enlargement of the interval.

For varying translations the same argument needs the two fixed cutoffs to be subbundles in the moving trivialization. Over an arbitrary ring: for an inclusion of lattices with chosen bases, the change matrix $P$ in the basis of the larger lattice has integral power series entries and $\det P=t^j\cdot(\text{unit})$, $j\ge0$ fixed in our uses. Then $PD\supseteq t^jD$, and adjugate, division by the unit and deletion of the first $j$ coefficients (shifting the rest down) give a left inverse on coefficient modules. Hence the projection onto the complement of the image factors through $D/t^jD$ and retracts there, so the quotient is a direct summand of a finite free module. These operations commute with base change, including pullback to infinitesimal schemes.

The map sending a gallery of $P_u$ to the flags of all its successive chambers, in sufficiently large intervals, is a closed immersion. First, for any $k$-algebra $A'$ and $m'\in\SL_2(A'[[t]])$ one has
\[
       \sigma_s^t(m')\in I(A')\quad\Longleftrightarrow\quad
                         m'_{21}\in t A'[[t]] .
\]
$\Leftarrow$: lower-diagonal-upper factorization. $\Rightarrow$: reducing at all residue fields, the constant term of $m'_{11}$ lies in no maximal ideal, so $m'_{11}$ is a unit; stripping the diagonal and upper factors leaves the opposite root with parameter $t^{-m}m'_{21}/m'_{11}$, whose integrality is detected in the closed root subgroup since $t$ is regular. For $m=0$ it must also vanish on reduction, by the open cell; this is the claimed condition. Applied to the quotient of two lifts, the criterion says that the first-column lines modulo $t$ agree over $A'$, nilpotents included. The changes of coordinates \eqref{eq:affinepanel} work over arbitrary rings. The homogeneity and tangent computations there are polynomial identities, and the root factorization shows that the zero fibre lies in $n_s I(A')n_s^{-1}$.

For the action on $(1,y)^{\mathsf t}$ first work over the polynomial ring in $y$ with $\alpha(h_T)+b_s(h)y$ inverted. After inverting $y$ the comparison with the required new trivialization is the affine formula. It holds before inverting $y$, since multiplication by $y$ remains injective and membership in $I$ is vanishing of the forbidden coefficients of the quotient and its inverse. Together with the chart $y$ invertible this covers the action. Specialize to the given $y$.

Thus over local Artin rings the recorded flags determine the gallery panel coordinate by panel coordinate, so the map is injective on geometric points and tangent spaces. The tower is projective: at each stage the dual rank-two bundle twisted by a sufficiently positive embedding power on the preceding projective base is globally generated, by the denominator clearing argument in Section~\ref{sec:cycleswithcoeff} applied to local generators.

Dualizing embeds the bundle of lines in a product with projective space. Embed the graph of the flag map in a relative projective space. About each closed target point choose a hyperplane missing its fibre, which contains at most one closed point, and shrink by removing the closed image of the hyperplane section. The morphism is then finite. On an affine of the remaining base the homogeneous coordinate algebra modulo the hyperplane coordinate has nilpotent positive generators, by emptiness at infinity.

After dehomogenizing, large powers of each generator reduce to terms of strictly smaller total degree, so the algebra is module finite. At a closed image point the finite algebra over the local base is local with the same residue field, and its maximal ideal is generated from the base (cotangent surjectivity and Nakayama). Hence $1$ generates the fibre, Nakayama gives surjectivity, and the closed point criterion gives the closed immersion.

\subsubsection{Local trivializations on a reduced family}

\sectionopening{Here we construct regular local representatives of the initial flags needed to adjoin the panels of Section~\ref{sec:galleries}.}

Let a reduced finite-type variety carry flags in an interval with chamber values at every closed point; we construct regular local trivializations. Translating by the inverse of the trivialization at a closed point and enlarging the interval, we may assume the flag there is the standard one.

Write $D'$ for the reconstructed last lattice. On the open where deleting negative powers projects $D'/t^{a'}D$ isomorphically to $D/t^{a'}D$, lift each constant basis vector by this inverse projection. Represent the results without terms at or above the upper cutoff to form
\[
                  P=1+\sum_{i=1}^{a'} P_i t^{-i}.
\]
The coefficients are regular by the inverse minor formula. At a closed point write $D'=gD$. Then $g^{-1}P$ is integral, so $\det P\in k[t^{-1}]$ is integral with constant term $1$, i.e.\ $\det P=1$; hence $P^{-1}$ is polynomial in $t^{-1}$ and $PD=D'$.

To prove $P\in\mathcal G$, realize $\mathcal G_k$ as a vector stabilizer over field extensions of $k$. Choose a finite-dimensional right-translation-stable subspace of $k[\GL(M)]$ containing ideal generators for $\mathcal G_k$, by a degree bound on the polynomial numerators and a common determinant denominator. In it the subspace of functions vanishing on $\mathcal G_k$ has stabilizer exactly $\mathcal G_k$ (conversely, evaluate translated generators at $1$). Let $v_0$ span its top exterior power. Then $\mathcal G_k$ is the stabilizer of the line $kv_0$, and, every character of $\mathcal G_k$ being trivial (generation by additive root groups), also of $v_0$. At the above closed point
\[
                       P^{-1}v_0=(g^{-1}P)^{-1}v_0 .
\]
The left side is polynomial in $t^{-1}$ with constant term $v_0$ and the right side is integral, so $P^{-1}v_0=v_0$. By reducedness the group equations hold in the family, and the lattice equality by the subbundle calculation.

After removing $P$ we have an ordinary flag in $D/tD$, by the same closed point argument. Where every initial subspace projects isomorphically onto the corresponding initial blocks, elimination gives a unique lower block unitriangular representative, regular in the parameters. It lies in $U^-$: at a closed point take the opposite Bruhat decomposition $u_-\dot v b'$ of the residue group (from the usual one via a longest representative); lower unitriangular matrices preserve the projection ranks, so $v$ preserves all initial blocks, $v=1$, and the representative is $u_-$. Reducedness again gives the equations on the open. Multiplying $P$ by this trivialization and undoing the initial translation proves the local assertion.

Without the translation we have obtained a unique representative in
\[
   N^-(A')=\{p'\in\mathcal G(A'[t^{-1}]):p'|_{t^{-1}=0}\in U^-(A')\}.
\]
Uniqueness follows from $N^-(A')\cap I(A')=1$ for every ring $A'$. In particular the base change of this trivialization to a scheme where the chamber becomes $o$ is $1$.

\subsubsection{The bounded charts}

\sectionopening{Here we use the distance estimate of Section~\ref{sec:balls} to cover the orbit space by finitely many charts.}

Let $\mathcal Z$ be the set \eqref{eq:twistedspace}. For $g\in\mathcal G(F)$ and $0\le n\le2R$ let $Z_g^n\subseteq\mathcal Z$ be the set of orbits with a lift $(x_0,\ldots,x_d)$ such that $\operatorname{dist}(x_0,g\mathcal I)\le n$; the lift is unique by \eqref{eq:separation}. Put $Z_g=Z_g^{2R}$. For its model take the disjoint union of $D_u(w)$ for $|u|\le n$, project to the last $d+1$ flags in \eqref{eq:window} and take the reduced image. Use the common interval
\[
                            a'=4b_M R.
\]
This suffices since all total lengths are $\le2R+d$. The image is closed by projectivity and has set of closed points $Z_g^n$, by translating the comparison $\iota$ by $g$: a shortest initial segment exists, positions, panels and the Frobenius condition transfer in both directions, and a list of flags retains exactly the tail, independently of the initial segment. This gives projective schemes $Z_g^n$, defined over $\kappa$, with closed embeddings $Z_g^n\subseteq Z_g^{n'}$ for $n\le n'$.

If $Z_g\cap Z_h\neq\emptyset$, a single $\gamma_{gh}\in\Gamma$ carries the $h$-lift of every point of $Z_g\cap Z_h$ to its $g$-lift. Any such element satisfies
\[
                 \operatorname{dist}(g\mathcal I,\gamma_{gh}h\mathcal I)
                                      \le4R .
\]
If $\gamma,\gamma'$ are two such elements, then $\operatorname{dist}(h\mathcal I,\gamma^{-1}\gamma'h\mathcal I)\le8R$, so $\gamma=\gamma'$ by \eqref{eq:separation}. Choose
\[
         H_{gh}=(g^{-1}\gamma_{gh}h)^\flat
                   \in\mathcal G(\kappa((t)))
\]
as in Proposition~\ref{prop:balltransfer}, with $H_{hg}=H_{gh}^{-1}$ and $H_{gg}=1$. By \eqref{eq:charttransition} (sum of lengths $\le10R$) the transition on lists is translation of every flag by $H_{gh}$. Intersecting the closed images in a common larger interval gives the closed intersections in both schemes and the isomorphism of their reductions.

The same holds for smaller $n$. On triple intersections $\gamma_{gh}\gamma_{hi}=\gamma_{gi}$ by uniqueness, so the transitions agree on reduced triple intersections (agreement on closed points); in fact
\begin{equation}\label{eq:triplewindow}
            H_{gh}H_{hi}H_{ig}\equiv1\pmod {t^{e-12b_M R}}
\end{equation}
by \eqref{eq:charttransition} and the matrix comparison.

Set $n_0=n_0(d)$. By Lemma~\ref{lem:rationalcentre} the finite family $Z_h^{n_0}$ for $h\in\mathcal R$ covers $\mathcal Z$. For every $g$ put
\[
      U_g=\mathcal Z\setminus
             \bigcup_{\substack{h\in\mathcal R\\Z_h^{n_0}\not\subset Z_g}}
                             Z_h^{n_0}.
\]
Then $Z_g^R\subseteq U_g\subseteq Z_g$, with $U_g$ open in $Z_g$ by the closed intersection calculation; for the first inclusion, if $Z_h^{n_0}\cap Z_g^R\neq\emptyset$ the same alignment of rational centres gives $Z_h^{n_0}\subseteq Z_g^{R+2n_0}\subset Z_g$. Each $U_g\cap U_h$ is open in both (complements of finite unions of closed sets), and the translations are isomorphisms on these opens, since an open of the reduced $Z_g$ with all closed points in a closed subscheme factors through its reduction; apply this to the intersections already constructed.

Gluing the finitely many $U_g$, $g\in\mathcal R$, which cover, gives a reduced finite-type scheme $Z$. It is separated: the gluing map on $U_g\cap U_h$ gives an immersion into $U_g\times U_h$ (graph over an open of $U_g$; $U_h$ separated), whose locally closed image agrees on closed points with, hence equals, the closed reduced locus of equal translated flags in a common interval; so it is a closed immersion. Every further $U_g$ for arbitrary $g$ identifies with an open by these same maps. Each $Z_g^n$ for $n\le R$ is closed in $Z$, since it lies in $U_g$ and its closedness can be checked on all charts. The finite closed cover by the projective $Z_h^{n_0}$ gives properness.

After any base change the cover is still a finite closed cover by universally closed schemes over the base. The constructions are defined over $\kappa$. For the reductions, on rational affine or projective charts the spaces of equations in each bounded degree are invariant under $Q$-power on coefficients, so their unique bases in reduced echelon form have entries in $\kappa$. This also gives the rational models of the opens and transitions.

\subsubsection{Projectivity and transport}

\sectionopening{Here we descend the Pl\"ucker lines and the coefficient transport of Section~\ref{sec:placed} to the projective scheme.}

On each chart take the tensor product of the Pl\"ucker lines of all the flags, each weight block with multiplicity $\operatorname{rank} M_{\lambda_i}$; a lattice $\Lambda$ contributes $\det(\Lambda/t^{a'}D)^{-1}$. Under translation by $H_{gh}$ this determinant is identified with the one in the new coordinates up to a fixed one-dimensional $\kappa$-space: replacing both cutoffs $H_{gh}t^{a'}D$, $t^{a'}D$ by a common lower lattice $t^bD$, the exact sequences comparing the two quotients with $H_{gh}\Lambda/t^bD$ leave only the determinants of the two fixed quotients of the cutoffs. Trivialize these by $\kappa$-bases, with inverse choices for reversed pairs.

For a composite of transitions, transport all intermediate cutoffs to the final coordinates and refine them to one common lower cutoff; the determinant of the varying lattice modulo it cancels in consecutive factors, leaving determinants of fixed spaces with signs depending on fixed ranks. In a triple product \eqref{eq:triplewindow} acts as the identity on the flag interval since $e-12b_M R\ge 2a'$. Hence the gluing discrepancy of each line is a scalar in $\kappa^\times$, even on a disconnected overlap, and the $(Q-1)$st tensor power satisfies the cocycle identity. Thus the $(Q-1)$st power of the product, or of the product for any one chamber, is a line on $Z$.

For the product over all chambers this line is ample on every $Z_h^{n_0}$: the flag tuple is a closed embedding into a product of Grassmannians, and positive exponents of the embedding lines give Veronese embeddings followed by the Segre embedding. The map from the disjoint union of this finite closed cover onto $Z$ is finite surjective and both are proper over the noetherian field $k$, so the line is ample on $Z$ by \cite[Lemma 17.2, p.~44]{Coh}. Since $Z$ is of finite type and proper, and $\Spc k$ is quasi-compact and quasi-separated, \cite[Definition 41.1, p.~93 and Lemma 44.13, p.~104]{Mor} give projectivity.

At every scheme point $x$ choose one chart $U_{c(x)}$ containing it. Put
\begin{equation}\label{eq:chartlabels}
     m(x,y)=\gamma_{c(x)c(y)}\quad(x\leadsto y),\qquad
     \epsilon_g(x)=\gamma_{c(x)g}\quad(x\in U_g).
\end{equation}
For $x\leadsto y$ and every $g$, $y\in U_g\Rightarrow x\in U_g$, and a nonempty intersection contains a closed point. The triple identity thus gives
\[
    m(x,y)m(y,z')=m(x,z'),\quad
    \epsilon_g(x)=m(x,y)\epsilon_g(y),\quad
    \epsilon_g(x)\gamma_{gh}=\epsilon_h(x)
\]
whenever defined. This defines \eqref{eq:compatiblelabels} on any closed subimage of $U_g$. Moreover, for $y\in Z_g^{n_0}$ every generization of $y$ lies in some $Z_h^{n_0}\ni y$ (closedness and the finite cover); comparing at a closed specialization of $y$ aligns the centres to distance $\le2n_0$, so all generizations of $y$ lie in $Z_g^{3n_0}$, with consistent transport from $U_g$.

\subsubsection{Maps to the support}

\sectionopening{Here we map the rotated galleries of Section~\ref{sec:placed} to the common support and check the change of representatives.}

For $w=A B$, $z=B A$ and $|u|\le N$ apply \eqref{eq:turn} to the list $g\tau_u(y)$, then pass to the orbit; the first chamber is within $|u|+|B|<R/2$ of $g\mathcal I$. This gives
\[
                    \Phi_{g,u}:D_u(z)\longrightarrow Z_g^R
\]
on closed points, of the form \eqref{eq:inversepush}: after precomposing by $\mathfrak F_{D_u(z)}$ the equal-characteristic flag list in the chart at $g$ is
\[
              \mathfrak F c_s,\ldots,\mathfrak F c_d=c_0,\quad
              c_1,\ldots,c_s,\qquad s=|B|,
\]
with $c_i$ the chambers of the tail. By \eqref{eq:window} this is a morphism to the flag product. It factors through the closed reduced $Z_g^R$ since $D_u(z)$ is reduced with dense closed points (pullbacks of defining equations vanish at closed points, hence vanish), and it is proper by projectivity and separatedness.

For $B=\emptyset$ the original map to the tail flags on $D_u(z)$ is a morphism by the same argument. At most one inverse Frobenius is used, since the chosen reduced charts are given by flags directly.

The coefficient functions on the image are the restrictions of $\epsilon_g$. Under the hypothesis of \eqref{eq:compatiblecharts} the resulting lists are related by the same $\gamma$, as \eqref{eq:turn} commutes with rational translations; so they give the same point of $Z$, $\gamma_{g'g}=\gamma$, and \eqref{eq:chartlabels} yields the asserted identity of coefficient functions. This completes the proof of Theorem~\ref{thm:projectivesupport}.\hfill$\square$

Taking for $Y$ a large projective space already makes both inserted sums vanish there in the pullback convention, but leaves its dimension, the normal directions of the two return loci and its lines uncontrolled. The degree argument needs an ambient variety of dimension $d$ with specified local equations and line bundles.

\subsection{Finite neighbourhoods of the return loci}\label{sec:finitejets}

\sectionopening{In this subsection, we thicken the support of Section~\ref{sec:projectivesupport} to retain prescribed orders of the local equations of return.}

The flag construction also gives schemes with the correct local rings to prescribed finite order. Fix an integer $h_*\ge1$ with
\begin{equation}\label{eq:huradius}
                       (h_*+1)d\le R .
\end{equation}
For an ideal $I'$ and a power $q'$ of $p$ put $(I')^{[q']}=(f^{q'}:f\in I')$; for a subscheme $C$ with ideal $I_C$, $C^{[q']}$ is the subscheme defined by $I_C^{[q']}$. As $I_C^{[q']}\subseteq I_C^n$, $C^{[q']}\supseteq V(I_C^n)$ for $n\le q'$; in general $(I')^{[q']}\neq(I')^{q'}$.

\subsubsection{A finite tower over the support}

\sectionopening{Here we extend the flag equations of Section~\ref{sec:projectivesupport} to a finite sequence of infinitesimal neighbourhoods.}

Set $Z_0=Z$ (Theorem~\ref{thm:projectivesupport}). In the coordinates at $g$ the list of flags $c=(c_0,\ldots,c_d)$ is locally a gallery with $c_0=\mathfrak F c_d$: translate by local trivializations of $c_0$ (Section~\ref{sec:projectivesupport}) to a based list; it factors through the closed gallery tower and satisfies the Frobenius equation, since both hold at the closed points of a reduced scheme.

Suppose $Z_{i-1}$ is constructed, writing $c$ for its recorded list. Over it adjoin a gallery $z=(z_0,\ldots,z_d)$ of type $w$ starting at $c_d$, and impose the scheme equations
\begin{equation}\label{eq:thickeq}
     Z_i=\{(y,z): y\in Z_{i-1},\quad z_0=c_d(y),\quad
                        \mathfrak F z_j=c_j(y)\ (0\le j\le d)\}.
\end{equation}
The recorded list on $Z_i$ is $z$, and again $z_0=\mathfrak F z_d$.

This works without taking reductions. First adjoin the galleries without the Frobenius equations; the iterated relative towers have affine bundle charts over opens of the reduced base, hence are reduced. On $U_g$ a representative of the original terminal chamber has bound $b_M(2R+d)$, since this holds at closed points and the trivialization differs from any other lift by a right Iwahori element. Each appended gallery adds $\le b_M d$ to the bound, so through level $h_*$ the representatives have bound
\[
  \le b_M\big(2R+(h_*+1)d\big)\le3b_M R
\]
by \eqref{eq:huradius}, and all flags fit in $a'=4b_M R$. On a chart with a chosen initial representative, the translate by it of the closed immersion of the based gallery at truncation $b_M d+1$ is a closed immersion into the larger flag product, by the moving-cutoff argument of Section~\ref{sec:projectivesupport} (first in the interval of size $b_M d+1$ plus the bound of the initial representative, then in the common one); by the action on panels this is independent of the representative.

On an overlap translate all flags by $H_{gh}$ (in a larger interval if necessary). This translates the initial representative of each tower and identifies the successive panels; the translated representatives differ from the other initial representatives by Iwahori elements since the chambers agree. These identities of families on the reduced unrestricted towers persist under base change, and \eqref{eq:triplewindow} is trivial on the full interval. The tower incidence conditions are rational (as also follows from the reduced closed images of the unrestricted towers and descent of equations by Gaussian elimination), and so are the transitions, which therefore commute with $\mathfrak F$. Hence \eqref{eq:thickeq} can be imposed on these towers successively, gluing the schemes with all their nilpotents.

\begin{proposition}\label{prop:finitetower}
Each projection $\pi_i:Z_i\to Z_{i-1}$ for $1\le i\le h_*$ is finite locally free of rank $Q^d$ and universally bijective. There is a closed immersion $j_{i-1}:Z_{i-1}\to Z_i$ preserving the recorded list, with
\begin{equation}\label{eq:factfrob}
           j_{i-1}\pi_i=\mathfrak F_{Z_i},\qquad
                   \pi_i j_{i-1}=\mathfrak F_{Z_{i-1}}.
\end{equation}
All $Z_i$ are projective with $(Z_i)_{\mathrm{red}}=Z$. At any closed point one can choose $d$ compatible parameters $U_1,\ldots,U_d$ so that, writing $\widehat{\OO}_{Z,x}=k[[U]]/\mathfrak a$ in these parameters,
\begin{equation}\label{eq:thicklocal}
             \widehat{\OO}_{Z_i,x}=k[[U]]/\mathfrak a^{[Q^i]} .
\end{equation}
\end{proposition}
\begin{proof}
In the chosen charts the relative Frobenius of the new gallery tower raises the step coordinates to $Q$th powers over the base. Its target starts at $\mathfrak F c_d=c_0$ and has the section $c$, and \eqref{eq:thickeq} is the pullback along this section. With a starting trivialization and its coefficient Frobenius on the target, each affine panel chart is the inverse image of the corresponding affine panel chart, so over an affine of the base one obtains
\[
              A'[Y_1,\ldots,Y_d]/(Y_j^Q-b_j:1\le j\le d)
\]
with $b_j$ the section coordinates. It is free with basis $\{Y_1^{e_1}\cdots Y_d^{e_d}:0\le e_j<Q\}$ and has exactly one point in each geometric fibre after any base change, proving the assertion on $\pi_i$.

Inductively the last recorded list identifies each chart with a locally closed subscheme of the flag product: $c(y)=\mathfrak F z$ expresses the old point by the new list, and the relative gallery condition is closed in the $\mathfrak F$-inverse image of the old chart. Hence the map
\[
                    x\longmapsto(\mathfrak F_{Z_{i-1}} x,c(x))
\]
is an immersion $j_{i-1}$, closed by properness. The relations \eqref{eq:factfrob} hold on lists over any ring; hence $j_{i-1}$ is bijective on geometric points and identifies the reductions. The composite $Z_i\to Z$ is finite surjective, so $Z_i$ is proper and pulls an ample line back to an ample line by \cite[Lemma 17.2, p.~44]{Coh}; projectivity follows as before.

At a closed point $x$, $\pi_i^*\mathfrak m_{\pi_i(x)}\subseteq\mathfrak m_x^{[Q]}$: lift a germ vanishing at $\mathfrak F x$ along the closed immersion $j_{i-1}$; its pullback by $\mathfrak F_{Z_i}$ is a $Q$th power at $x$ (apply the inverse field automorphism to the coefficients first). Hence
\[
    \pi_i^*\mathfrak m_{\pi_i(x)}\subseteq\mathfrak m_x^{[Q]}\subseteq\mathfrak m_x^Q\subseteq\mathfrak m_x^2,
\]
and the cotangent space equals that of the fibre and has dimension $d$ for $i\ge1$. Lifts $U_1,\ldots,U_d$ of a cotangent basis at the highest level, restricted to the earlier levels, generate each maximal ideal by Nakayama, giving surjections $k[[U]]\twoheadrightarrow\widehat{\OO}_{Z_i,x}$.

Let $\mathfrak a_{i-1}$ be the kernel at level $i-1$. Its $Q$-power coefficient conjugate presents the ring at $\mathfrak F x$ in the conjugate parameters, which pull back to $U_j^Q$ by \eqref{eq:factfrob}. Hence $k[[U]]/\mathfrak a_{i-1}^{[Q]}\twoheadrightarrow\widehat{\OO}_{Z_i,x}$, and the source is free of rank $Q^d$ over the completed ring at $\mathfrak F x$ (group exponents modulo $Q$). So is the target, by the monic equations above; here completion over the base agrees with local completion, since the fibre is Artinian with one point, so a power of $\mathfrak m_x$ lies in the extended base maximal ideal. A surjection of finite free modules of equal rank over a local ring is an isomorphism, proving \eqref{eq:thicklocal}.
\end{proof}

In particular a family of galleries $z$ in a fixed chart with $z_0=\mathfrak F z_d$ is a family in $Z_i$ if $\mathfrak F^i z$ is a family in $U_g$: use the lists $\mathfrak F^{i-1}z,\ldots,z$ in \eqref{eq:thickeq}. Here the flag and gallery conditions must hold over the test ring, not only at closed points.

\subsubsection{The two distinguished chambers}

\sectionopening{Here we describe the return loci at the two cuts of Section~\ref{sec:placed} by pairs of based galleries.}

For $w=A B$, $z=B A$, put $r=|A|$, $s=|B|$. Let $\mathcal B_r$ consist of a based gallery $b=(b_0=o,\ldots,b_s)$ of type $B$ and a gallery $l=(l_0=\mathfrak F b_s,\ldots,l_r)$ of type $A$. This is a smooth projective tower by the panel construction. Define
\begin{equation}\label{eq:partfrob}
        d_r:\mathcal B_r\longrightarrow P_{B A},\qquad
            (b,l)\longmapsto(\mathfrak F b,l),\qquad
        S_r=\{l_r=o\}\subset\mathcal B_r .
\end{equation}
The core $S_r=d_r^{-1}R_{B A}$ is the scheme-theoretic fibre; the reduction convention of Section~\ref{sec:frobtrace} applies only to the source used there, and here the full ideal is kept in forming infinitesimal neighbourhoods. The map $d_r$ is a base change of $\mathfrak F$ on $P_B$, finite locally free of rank $Q^s$ by the chart calculation in Proposition~\ref{prop:finitetower}. On an integral subvariety its pushforward degree is the actual field degree there.

In the $g$-chart of $Z_i$ let $C_{i,r,g}=\{z_r=o\}$ scheme-theoretically. By uniqueness of lifts its support is the set of orbits with a lift $(x_0,\ldots,x_d)$ such that $x_r=g\mathcal I$, since then $\operatorname{dist}(x_0,g\mathcal I)\le r$. The support is closed in the projective $Z_g^d$ by the flag equation, hence in $Z$, so $C_{i,r,g}$, extended by $\emptyset$, is closed in $Z_i$. For fixed $r$, $C_{i,r,g}\cap C_{i,r,g'}=\emptyset$ for $g\ne g'$ in $\mathcal R$. The map
\begin{equation}\label{eq:coremap}
        S_{r,\mathrm{red}}\longrightarrow C_{i,r,g,\mathrm{red}},
             \qquad (b,l)\longmapsto (l,b)
\end{equation}
in this chart is an isomorphism, since $l_r=o=b_0$ and $l_0=\mathfrak F b_s$: the inverse is given by the two portions starting at the distinguished and at the first chamber, both maps are families by the closed gallery immersion and the trivialization criterion, and the composites preserve all flags.

By cancellation in \eqref{eq:turn}, on this reduction \eqref{eq:coremap} equals $\Phi_{g,\emptyset}d_r$ on closed points (target in $Z$), so by \eqref{eq:inversepush} its Chow pushforward on the reduced core is $(\Phi_{g,\emptyset})_* (d_r)_*$. Thus $C(a,h,J)$ lifts to the rotated core by $(d_r)_*^{-1}$.

This inverse exists over $\C$: $e:(b,l)\mapsto(b,\mathfrak F l)$ maps the ordinary return fibre of $P_{B A}$ to $S_r$ (the second portion starts at $b_s$), and $d_re$, $ed_r$ are the Frobenius maps of the respective schemes, whose pushforwards after reduction are invertible on Chow groups; hence so is $(d_r)_*$.

For fixed $p$ and all large $Q$, $\mathfrak F^2$ on $S_r$ factors through $S_{r,\mathrm{red}}$. Indeed, for each of the finitely many ordinary gallery words $B A$ in use the scheme return fibre is defined over $\F_p$ independently of $Q$, and its nilradical has finite nilpotence index (finite type, finite affine cover). Let $Q_*$ be the maximum of these indices. For $Q\ge Q_*$, $\mathfrak F$ on the ordinary fibre factors through its reduction, as coefficient conjugation preserves the nilradical; and $\mathfrak F^2$ on $S_r$ is the composite of $d_r$, $\mathfrak F$ on the ordinary fibre, and $e$. Two powers are used because the nilpotents of the rotated core itself may depend on $Q$.

Thus $Q_*=Q_*(p,k_0)$ depends on $p$ and on the words fixed through Corollary~\ref{cor:uniformwords}, and is not effective; the return fibres are defined over $\F_p$ because the group is split (Chevalley). Hypothesis~\ref{hyp:gap} requires only fixed-$p$ uniformity, $Q_0$ there being allowed to depend on the integer $k$ of that hypothesis.

\begin{theorem}\label{thm:thickchart}
For $Q\ge Q_*$ and $1\le m$, $m+2\le i\le h_*$ there is a chart isomorphism extending \eqref{eq:coremap},
\begin{equation}\label{eq:jetchart}
          S_r^{[Q^m]}\ \subset\ \mathcal B_r
                \ \xrightarrow{\ \sim\ }\
          C_{i,r,g}^{[Q^m]}\ \subset\ Z_i .
\end{equation}
It identifies the two scheme cores and their ordinary neighbourhoods through ideal power $Q^m$. The same conclusion for ordinary powers holds for the reduced core ideals.
\end{theorem}
\begin{proof}
Both schemes in \eqref{eq:jetchart} are $\mathfrak F^m$-inverse images of the cores, since their defining ideals descend to $\kappa$ (the chart at $g$ is rational and the rational initial chamber is fixed). Over an arbitrary test ring on the left, $l_r$ has underlying points at $o$, so it has a negative representative $p_0\in N^-$, by base change from the open in the reduced tower $\mathcal B_r$ in Section~\ref{sec:projectivesupport}, and $\mathfrak F^m p_0=1$ by uniqueness there. Set
\begin{equation}\label{eq:shortLang}
        h=(\mathfrak F^{m-1}p_0)\cdots(\mathfrak F p_0)p_0,\qquad
          (\mathfrak F h)^{-1}h=p_0,\qquad \mathfrak F^m h=1 ,
\end{equation}
with $h=p_0$ for $m=1$; the last two identities follow by cancellation and determine $h$ by iterating $h=(\mathfrak F h)p_0$. Define
\begin{equation}\label{eq:jetturn}
                     z=\big((\mathfrak F h)l,\ h b\big).
\end{equation}
The two lists meet at $ho$, $z_0=\mathfrak F z_d$, and $\mathfrak F^m z$ is the reordered list of $\mathfrak F^m(b,l)\in S_r$; two further powers land in the reduced core in $Z$ by the preceding paragraph, so \eqref{eq:thickeq} gives a family in $Z_i$ with $\mathfrak F^m z_r=o$. As $p_0$ has bound $b_M d$ (bounds at closed points of the original reduced tower, before base change), the products in \eqref{eq:jetturn} have bound $\le(m+1)b_M d$ and fit in the chosen intervals. This holds over arbitrary test rings since the representative, its inverse and all formulas have regular coefficients in the stated trivializations.

Conversely, on the right let $h$ be the negative representative of $z_r$, pulled back from the reduced unrestricted tower defining $Z_i$; then $\mathfrak F^m h=1$. Set
\[
       l_j=(\mathfrak F h)^{-1}z_j\quad (0\le j\le r),
       \qquad b_j=h^{-1}z_{r+j}\quad(0\le j\le s).
\]
These are galleries with $b_0=o$, $l_0=\mathfrak F b_s$, and $l_r$ has negative representative $(\mathfrak F h)^{-1}h$, so they form a family on the left. The two constructions are mutually inverse by uniqueness in \eqref{eq:shortLang} and of negative representatives, commute with restriction and ring maps, and are morphisms by the trivialization and panel formulas.

Over every quotient of the test ring $p_0=1\Leftrightarrow h=1$, so the scheme core ideals agree. Since $(I')^{[Q^m]}\subseteq(I')^n\subseteq(\sqrt{I'})^n$ for $n\le Q^m$, ordinary powers up to $Q^m$ of $I'$ or of $\sqrt{I'}$ give the same quotients on the neighbourhood and on the ambient space.
\end{proof}

For instance $(m,i)=(1,3)$ gives ideal powers through $Q$ under \eqref{eq:radii}; a prescribed finite order $n$ needs $Q^m\ge n$ and $(m+3)d\le R$. For fixed $R,e$ the argument gives no isomorphism of the full formal completions.

\subsubsection{Compatibility where two cores meet}\label{sec:jetoverlap}

\sectionopening{Here we compare the local descriptions at intersections of the two return loci of Section~\ref{sec:placed}.}

Let $w=D D^*$, $d=2L$. Both orientations are needed, since the Frobenius acts on different parts of the gallery. Put $\mathfrak F_1=\mathrm{id}$, $\mathfrak F_Q=\mathfrak F$. Of the two towers, the receiving one uses a gallery $m_1$ of type $D^\circ$ starting at $o$ followed by $m_2$ of type $E^\circ$ starting at $\mathfrak F_\alpha m_1(L)$, with the following table.
\[
\begin{array}{c|cc|cc}
 (\alpha,\beta)& D^\circ&E^\circ& r\text{ (receiving)}& r\text{ (sending)}\\ \hline
 (1,Q)&D&D^*&2L&L\\
 (Q,1)&D^*&D&L&2L
\end{array}
\]
The sending tower has the two words in reverse order and uses $\beta$ in place of $\alpha$.

If the supports for $g,g'\in\mathcal R$ meet, then $g\mathcal I$ and $\gamma_{gg'}g'\mathcal I$ are joined by a gallery of type $D^\circ$: follow the path from the rational initial ($=$ last) chamber if $\alpha=1$, from the rational middle chamber if $\alpha=Q$; the position between the two is rational and the subexpression characterization in Section~\ref{sec:balls} gives a path of the same type over $F$.

By \eqref{eq:separation} there is at most one such aligning element; if there is none, the closed supports have no common specialization. Otherwise put
\[
                      H=(g^{-1}\gamma_{gg'}g')^\flat .
\]
Its position is reached by $D^\circ$ over $\kappa((t))$, and where the two core charts meet it acts as the chosen transition: two matches of the same displacement of length $\le4R$ and bound $\le4b_M R$ have quotient $\equiv1\pmod{t^{e-8b_M R}}$ by the comparison of products, which is the identity on the finite intervals, also over rings.

For a point $(s_1,s_2)$ of the reduced sending core write
\[
      O=H s_1,\qquad B'=H s_2,\qquad
      O_0=Ho=B'_L,\qquad B'_0=\mathfrak F_\beta O_L .
\]
If its image lies in the receiving core, then $O_L=o$ and hence $B'_0=o$: in the common coordinates the list is $(B',O)$ for $\alpha=1$ (compare ends) and $(O,B')$ for $\alpha=Q$ (compare middles). This holds over the reduced inverse image by the closed point argument.

Similarly, over a discrete valuation ring $V'$ over $k$ take a $V'$-point of the reduced sending core with $O_L=h o$, where $h\in N^-(V')$ and $h\equiv1$ coefficientwise modulo a nonzero nonunit $\rho'\in V'$. Put
\begin{equation}\label{eq:comparejet}
       m_1=(\mathfrak F_\beta h)^{-1}B',\qquad
       m_2=(\mathfrak F h)^{-1}O,\qquad
       p_0=(\mathfrak F h)^{-1}h .
\end{equation}
By rationality of $H$ and $\alpha\beta=Q$, $m_1(0)=o$ and $\mathfrak F_\alpha m_1(L)=m_2(0)$, so this is a receiving gallery, whose endpoint has negative representative $p_0$. Modulo $(\rho')^n$, $n\le Q^m$, as in Theorem~\ref{thm:thickchart}, $\mathfrak F^m h=1$, so $h$ is the solution of \eqref{eq:shortLang}. For $\alpha=1$ the receiving list in \eqref{eq:jetturn} is $(\mathfrak F h)(m_1,m_2)=(B',O)$, and for $\alpha=Q$ it is $((\mathfrak F h)m_2,h m_1)=(O,B')$.

These are the translated sending lists, and the alignment at the residue point puts them on the same chart overlap; hence the two families have equal images in $Z_i(V'/((\rho')^n))$. Here $\rho'$ may be any power of a uniformizer, and the infinitesimal family need not factor through a reduced core.

\subsection{Lines and sections on the finite models}\label{sec:finitelines}

\sectionopening{In this subsection, we construct the determinant lines on the models of Section~\ref{sec:finitejets} and extend their sections to finite order.}

We determine the determinant multipliers on the two orders and prove a section extension property at the finite levels of Section~\ref{sec:finitejets}; in applying it, it matters which of the two lines raises a degree.

\subsubsection{The chamber determinant}

\sectionopening{Here we compute the chamber determinant from the weights used in the cocycle of Section~\ref{sec:projectors}.}

Work on equal-characteristic flags with reference chamber $o$, with the multiset $\mathcal M$ of weights of $M$ and the vector $r$ of Section~\ref{sec:projectors}; $D$ again denotes the standard lattice. For each occurrence of $\beta$ in the multiset, let $\Lambda_\beta$ have starting power
\[
                  d_1(\lambda,\beta)=\one_{\pair{\lambda-\beta}{r}<0}
\]
on its weight block $\lambda$. This is the chain of \eqref{eq:window} with multiplicities restored. For a flag $c=C I$ set
\begin{equation}\label{eq:detflag}
  \mathcal D(c)=\bigotimes_{\beta\in\mathcal M}
          \left(\det(\Lambda_\beta/t^{a'}D)
                  \otimes\det(C\Lambda_\beta/t^{a'}D)^{-1}\right).
\end{equation}
By cancellation the line is independent of $a'\gg0$; the linearization is normalized by the numerator as written. For the $\widetilde T$-fixed chamber at $x=t_\nu v$ the lattice in weight $\lambda$ starts at $\pair{\lambda}{\nu}+d_1(v^{-1}\lambda,\beta)$. The weight of the finite slice from $j$ to $j'-1$ is
\[
                  (j'-j)\lambda+
                             \left(\binom{j'}2-\binom j2\right)\delta.
\]
The same formula holds for negative exponents or reversed limits. Hence the character of \eqref{eq:detflag} is $l(x)$ of \eqref{eq:ample}, with $l(1)=0$.

On a panel of type $s$ this line has degree $c_s$. Indeed, for a degree-one line the difference of fixed weights from the stay to the other origin is $a_s$ by \eqref{eq:gallerydata}; a degree-zero line on $\mathbb P^1_k$ is trivial (a divisor of degree zero is a product of ratios of linear forms), and its linearizations are constant characters, as invertible functions on $\mathbb P^1$ are constant. So the weight difference, here $l(s)=c_s a_s$, determines the degree. Over an initial segment chart translate the based panel by its initial trivialization; in the ratio of determinants for the new and old chambers the two cutoff discrepancies cancel by the exact sequences of Section~\ref{sec:projectivesupport} (for a varying trivialization, by the subbundle calculation there). The ratio line is canonically trivial on the stay. Hence, in additive notation, there is an equivariant isomorphism
\begin{equation}\label{eq:detedge}
             \mathcal D(c_j)-\mathcal D(c_{j-1})=c_{s_j}L_j .
\end{equation}
Indeed over the chart both sides have that degree on the based panel, and the comparison is determined by its value on the stay, since units on $\mathbb P^1$ over a base come from the base; so the comparisons glue and respect linearizations. Hence \eqref{eq:detflag} on any initial segment of a based gallery agrees with the product line of Section~\ref{sec:galleries}, including its constant character.

On each $Z_i$ the chamber lines $\mathcal L_\lambda$ glue without taking a power, using $H_{gh}$ on chamber representatives: conjugating \eqref{eq:triplewindow} by a representative of bound $\le3b_M R$ gives an element $\equiv1\pmod{t^{e-18b_M R}}$, hence in the Iwahori with trivial torus reduction, which is the cocycle condition.

Under $\mathfrak F$ the chamber lines and the rational determinant lines pull back to their $Q$th powers by the transition functions.

\subsubsection{The negative chart as a projective morphism}\label{sec:negchart}

\sectionopening{Here we express the negative character on a flag chart of Section~\ref{sec:projectivesupport} by a morphism to projective space.}

Set
\[
         \xi(\lambda+j\delta)=-\pair{\lambda}{r}-M_0 j
\]
where $M_0=J$ is the integer in the definition preceding \eqref{eq:massprojector}, so $M_0>|\pair{\mu}{r}|$ for every root and every difference of weights $\mu$. This cocharacter of $\widetilde T$ is negative on every positive affine root. In each block of \eqref{eq:detflag} take the section given by projecting the changed lattice onto the standard lattice along the complementary monomials, and let $\vartheta$ be their product, the determinant of projection in the finite intervals. Let $\pi_\nu$ be the other products of maximal minors, one for each occurrence of $\beta$; $\vartheta$ and the $\pi_\nu$ have no common zero.

For the coordinate $(\lambda,j)$ of a basis vector of weight $\lambda$ at exponent $j$ put $\zeta(\lambda,j)=\lambda+j\delta$. The standard coordinates for $\beta$ are those with $\xi(\zeta(\lambda,j)-\beta)\le0$, so a different set of the same size removes some of them and adds as many with $\xi(\zeta-\beta)>0$. Hence on $\vartheta\ne0$ each nonstandard ratio $z_\nu=\pi_\nu/\vartheta$ transforms on points under $\xi(t')$ by
\[
 z_\nu(\xi(t')x)=(t')^{j_\nu}z_\nu(x),\qquad
 j_\nu=\sum_{\beta\in\mathcal M}
       \left(\sum_{\mathrm{new\ coordinates}}\xi(\zeta)
                         -\sum_{\mathrm{standard\ coordinates}}\xi(\zeta)\right)>0 .
\]
The formula follows by scaling the coordinates (the column basis changes cancel); $j_\nu>0$ for distinct sets, the coordinates being ordered once and for all, and vanishing minors may be kept in the list.

On a tower with final chamber $c$ the open $\vartheta(c)\ne0$ is the negative chart of Section~\ref{sec:projectivesupport}. Indeed the projection determinant for the full lattice is a factor of $\vartheta$ and gives the polynomial representative $P$ with constant term $1$. Both $P^{\pm1}$ preserve the complementary span of each other projection, since terms of negative exponent lower every exponent by $\ge1$ and the thresholds differ by $\le1$; so $P$ induces an invertible operator on each projection space. After removing $P$ the other determinants detect exactly the initial block projections of the ordinary flag, so the lower unitriangular representative exists. The converse is the same argument for a negative loop, whose constant term is lower block unitriangular and preserves the complements also at exponent $0$.

Equivalently a negative loop induces an automorphism of each projected lattice modulo the complementary monomials. For a finite cutoff which, with its image, lies in $\Lambda_\beta$, the induced operator on the cutoff is the loop itself; using this translated cutoff in numerator and denominator of \eqref{eq:detflag}, refining to a deeper standard one and cancelling the identical added determinant, simultaneous negative translation gives a canonical identification carrying the projection section to the projection section. This argument applies over arbitrary base rings with bounded trivializations, by the moving-cutoff calculation, and respects composition by common refinement.

On $\vartheta\ne0$ the equations $z_\nu=0$ define the standard chamber scheme-theoretically: each lattice is the graph of a linear map over the standard coordinate subspace, with entries the signed ratios of minors obtained by replacing one basis index, and equality of all graphs with the standard ones is the Iwahori condition over the test ring. In particular on the negative chart of $\mathcal B_r$ given by $l_r$ they define $S_r$; equivalently the coefficients of $p_0-1$ generate the core ideal, by uniqueness over every quotient of the base ring. The map $(z_\nu)_\nu$ to affine space is projective, being the base change of the morphism from the projective tower by all the coordinates to the standard affine open of the target.

Let $\widetilde T$ act on $\mathcal B_r$ by its given action on $b$, and on $l$ through the $q_r$th power on the torus, $q_r=Q^{\one_{s>0}}$; this preserves the join. Then $d_r$ of \eqref{eq:partfrob} is equivariant for the $q_r$th power on the target, so the endpoint contraction weights above are multiplied by $q_r$. If $w=D D^*$, $r_0=2L$, $r_1=L$, write $q_0=1,q_1=Q$ according to the side and define
\[
        \lambda_a=d_{r_a}^* \mathcal D(\text{middle chamber})
                             \quad(a=0,1).
\]
Under $\xi$ its value at a fixed point whose first half ends at $x$ is $q_a\xi(l(x))$; this line gives the local exponents, before any extra power for global gluing. On side $1$ the first-half coordinates keep their weights and the second-half weights are multiplied by $Q$, since $d_{r_1}$ raises the first half to the $Q$th power and leaves the second half in the new chamber trivialization; on side $0$ all weights are the original ones.

\subsubsection{A single chamber and the two global lines}

\sectionopening{Here we obtain the two lines on the models of Section~\ref{sec:finitejets} from a single chamber at each cut.}

There is a reduced projective scheme $P$ with
\[
     P(k)=\Gamma\backslash
             \{x\in\mathcal C_{F_\infty}:\operatorname{dist}(x,\sigma x)\le d\}.
\]
Repeat the chart construction of Theorem~\ref{thm:projectivesupport} with only the first flag and all words of length $\le d$ (each such $x$ is joined to $\sigma^{-1}x$ by one of them). Lemma~\ref{lem:rationalcentre} gives the same small cover, and the alignments, gluing and closed cover are unchanged, since they used the first chamber to bound displacement.

The line $\mathcal D$ of \eqref{eq:detflag} raised to power $Q-1$ descends as there to an ample line $\mathcal D_P$ on $P$, choosing the same rational cutoff comparisons.

For each $j$ there is a morphism $q_j:Z\to P$ given by the $j$th chamber; the path from $\sigma x_j$ to $x_j$ via $\sigma x_d=x_0$ has length $d$. For the chart domains, remove from $U_g$ the inverse images under $q_j$ of the small closed sets omitted from the single-chamber open at $g$. They are closed in the chart: the lift satisfies $\operatorname{dist}(x_j,g\mathcal I)\le2R+d$, so a nonempty incidence with a small ball about another rational chamber determines a unique alignment by \eqref{eq:separation}, and the condition is closed after translation into a common interval, by \eqref{eq:charttransition} with total length $\le2(2R+d+n_0)$. On the remaining open the $j$th chamber lies in the single-chamber chart at $g$ with the same chosen lift (uniqueness), so taking the $j$th flag is a morphism. These opens contain the $Z_g^{n_0}$ since $n_0+d<R$, and the morphisms glue by equality on closed points. The same coordinates work about each distinguished core at $g$, where all chambers are within $d$ of the centre.

Write $\pi^{(i)}=\pi_1\cdots\pi_i$ and
\begin{equation}\label{eq:chamberpower}
                  A_j=(q_j\pi^{(i)})^*\mathcal D_P\quad\text{on }Z_i.
\end{equation}
Thus $q_j\pi^{(i)}$ is given by $\mathfrak F^i z_j$. The product $\bigotimes_jA_j$ is ample: on $Z$ the corresponding line restricts on each small closed chart to the product polarization already used, and the finite surjection criterion applies there and to $\pi^{(i)}$. High powers of each $A_j$ are globally generated, and the set-theoretic fibre of $q_j\pi^{(i)}$ over the rational point of $g$ is the distinguished core at $(j,g)$, since $\mathfrak F$ fixes the rational chamber.

The following line comparisons hold on the reduced cores at every level $i\ge1$, and on the thickenings of Theorem~\ref{thm:thickchart} in its range ($1\le m$, $m+2\le i$, $Q\ge Q_*$). On the chart \eqref{eq:jetchart} the formula for $A_j$ becomes
\[
       A_j\simeq
       \begin{cases}
           \mathcal D(l_j)^{(Q-1)Q^i}&j\le r,\\
           \mathcal D(b_{j-r})^{(Q-1)Q^i}&j\ge r .
       \end{cases}
\]
Indeed \eqref{eq:jetturn} differs from the recorded list by negative translations, and the remaining $\mathfrak F^i$ raises the line to its $Q^i$th power. At $j=r$ the standard projections trivialize the two lines, with their identifications preserving that normalization. For $w=D D^*$ use the two cuts $r_a$ just specified and write $\bar a=1-a$. Then
\begin{equation}\label{eq:finitepowers}
   A_{r_a}\simeq\OO,\qquad
   A_{r_{\bar a}}\simeq\lambda_a^{\,a_a'},\qquad
          a_0'=(Q-1)Q^i,\qquad a_1'=(Q-1)Q^{i-1}.
\end{equation}
Indeed on side $0$ the opposite position is the middle chamber of $l$; on side $1$ it is the last chamber $b_L$ of $b$, while $\lambda_1$ uses the middle chamber $\mathfrak F b_L$, so $\lambda_1=\mathcal D(b_L)^Q$ and $a_1'=a_0'/Q$.

The inverse formulas after \eqref{eq:jetturn} also map the completion of $Z_i$ along $C_{i,r,g}$ to that of $\mathcal B_r$ along $S_r$: on each nilpotent neighbourhood use the negative representative $h$ of $z_r$; then $p_0=(\mathfrak F h)^{-1}h\equiv1$ modulo the core ideal. This is compatible in the order, and by negative translation the determinant identifications hold in all orders in this direction; beyond the orders of Theorem~\ref{thm:thickchart} it need not be an isomorphism.

\subsubsection{Open annihilation with the two lines}\label{sec:openlines}

\sectionopening{Here we express the cycle relations of Section~\ref{sec:placed} in terms of the two determinant lines on the open loci.}

Let $Z$ be the common reduced support for $w=D D^*$ with the coefficient functions of Section~\ref{sec:projectivesupport}. Take either $Y=Z_i$, $i\ge1$, using the pushforward convention of Section~\ref{sec:cycleswithcoeff}, or a projective integral $Y$ containing $Z$ and smooth along it, using the pullback convention. In either case suppose that two lines $F_0,F_1$ on $Y$ restrict under \eqref{eq:coremap} on the reduced cores for side $a$ as
\[
            F_a|_{S_{r_a,\mathrm{red}}}\simeq\OO,\qquad
            F_{\bar a}|_{S_{r_a,\mathrm{red}}}
                        \simeq\lambda_a^{u_a}\quad(u_a>0)
\]
with $u_a$ independent of the site of side $a$. In the finite model this holds for $F_a=A_{r_a}$, $u_a=a_a'$, by \eqref{eq:finitepowers}; only the reduced restrictions are needed. Let $C(a,0,1)$ be given by the moment formula \eqref{eq:insertmom} with $h=0,J=1$, which defines a class by Corollary~\ref{cor:repmap} without a length assumption. Put
\[
 \begin{split}
  V_a&=(d_{r_a})_*^{-1}C(a,0,1)
                          \in\mathrm{CH}_L(S_{r_a,\mathrm{red}}),\\
  \xi_a&=\sum_{g\in\mathcal R}
       T_{\epsilon_g}\big((\psi_{a,g})_*V_a\big) f(g\mathcal I)
                                       \quad\text{in }\mathcal M ,
 \end{split}
\]
with $\psi_{a,g}$ the core isomorphism \eqref{eq:coremap} and $\epsilon_g$ restricted to its image. The coefficients $f$ are as in Theorem~\ref{thm:tworelations}.

\begin{corollary}\label{cor:openlines}
Under the length and exponent hypotheses of Theorem~\ref{thm:tworelations}, for all integers $b_0,b_1$ and both $a$ one has
\[
      c(F_a)\xi_a=0,\qquad c(F_{\bar a})^h\xi_a=0,\qquad
      (T_{F_0}^{b_0}T_{F_1}^{b_1}-1)^h\xi_a=0.
\]
\end{corollary}
\begin{proof}
The first identity follows from \eqref{eq:weightedChow}, as $F_a$ is trivial on the core. On the ordinary return locus multiplication by the $h$th Chern power of the middle determinant takes $C(a,0,1)$ to $C(a,h,1)$ by \eqref{eq:detedge}, \eqref{eq:insertmom} and detection. By \eqref{eq:partfrob} and the projection formula,
\[
           (d_{r_a})_*\big(c_1(\lambda_a)^h V_a\big)=C(a,h,1).
\]
As $(\Phi_{g,\emptyset})_*(d_{r_a})_*=(\psi_{a,g})_*$, applying $c(F_{\bar a})^h$ to $\xi_a$ gives $u_a^h$ times the image of \eqref{eq:insertedrel} with $J=1$, hence zero. Finally $T_{F_0}^{b_0}T_{F_1}^{b_1}-1=\exp\big(b_0c(F_0)+b_1c(F_1)\big)-1$ with commuting finite logarithms, and every monomial $c(F_a)^{\alpha}c(F_{\bar a})^{\beta}$ with $\alpha+\beta\ge h$ kills $\xi_a$ by the first two identities; expanding the $h$th power gives the third.
\end{proof}

This verifies the open vanishing used before (G5) whenever the chosen twists restrict to such products. The normalization of the coefficients on different sites is fixed by \eqref{eq:chartlabels}.

\subsubsection{Simultaneous extension to finite order}

\sectionopening{Here we extend a common collection of sections across the prescribed thickenings of Section~\ref{sec:finitejets}.}

Take a line $L'$ on $Z_i$, fix the position $r$, and use the trivializations of $A_r$ on the formal neighbourhoods of the finitely many cores $C_{i,r,g}$, $g\in\mathcal R$, given by the reference determinant. A formal section is a compatible system of sections modulo all ordinary ideal powers. (The argument applies to any projective scheme with a morphism separating the prescribed fibres.)

\begin{proposition}\label{prop:jetextension}
For every ordinary ideal power $n$ there is $b_n$ such that for all $b'\ge b_n$ and all formal sections of $L'$ along the cores $C_{i,r,g}$, $g\in\mathcal R$, some section of $L'\otimes A_r^{b'}$ has the same reductions through the $n$th power at all these cores simultaneously. This applies in particular to pullbacks of formal sections from the completion of $\mathcal B_r$ by the map just constructed.
\end{proposition}
\begin{proof}
Recall: on a proper scheme with an ample invertible sheaf over a noetherian affine base, cohomology of a coherent sheaf is finite over the base ring, higher cohomology vanishes for sufficiently large ample twists, and there is a surjection from a finite sum of twists of the structure sheaf \cite[Lemma 16.1(2)--(4), pp.~42--43]{Coh}.

Cohomology of quasi-coherent sheaves is computed by the \v Cech complex of an affine cover with affine finite intersections \cite[Lemma 2.6, p.~3]{Coh}. Below the covers are finite with affine intersections (separatedness), so this computation commutes with direct sums, and an affine direct image can be computed on the same complexes via inverse images of the cover.

Choose a very ample power $\mathcal D_P^l$ and a section $s$ of it nonzero at the finitely many rational chamber points (a hyperplane avoiding them; $k$ is infinite). Let $V_0=\Spc A_0$ be its affine nonvanishing open, $I'\subset A_0$ the ideal of these points, and
\[
  q'=q_r\pi^{(i)},\qquad Y'=q'^{-1}V_0,\qquad J=I'\OO_{Y'};
\]
$Y'$ is projective over $V_0$ by the graph of $q'$.

The powers of $J$ and of the ideal of the union of the prescribed cores are cofinal because their radicals agree, by finite generation on a finite affine cover. Hence the given formal sections on the disjoint cores yield a compatible system modulo $J^j$.

For any coherent $\mathcal E$ on $Y'$,
\begin{equation}\label{eq:reesfinite}
           \bigoplus_{j\ge0} H^1(Y',J^j\mathcal E)
                     \quad\text{is finite over }\ A_0[I'\mathsf t],
\end{equation}
with $\mathsf t$ a polynomial variable. Indeed $\bigoplus_{j\ge0}J^j$ is a quotient of $\OO_{Y'}\otimes_{A_0}A_0[I'\mathsf t]$, so its relative spectrum is closed in the base change of $Y'$ to the Rees algebra $A_0[I'\mathsf t]$, which is noetherian (finitely generated over $A_0$); on this projective scheme $\bigoplus J^j\mathcal E$ is coherent, being locally generated in degree zero by a finite set. Apply the finiteness and the affine direct image calculation above. The same holds in every fixed cohomological degree.

Put $K_j=\ker\big(H^1(Y',J^j\mathcal E)\to H^1(Y',\mathcal E)\big)$; by \eqref{eq:reesfinite}, $\bigoplus_jK_j$ is a finite graded submodule. The connecting homomorphism from $H^0(Y',\mathcal E/J^j\mathcal E)$ gives $(I')^j K_j=0$. Fix $j$ and let $j'\ge j$ exceed all generator degrees. For $m\ge j'+j$ the map $K_m\to K_j$ is zero, its image lying in $(I')^{m-j'}\cdot\operatorname{im}(K_{j'}\to K_j)$. By naturality of the connecting homomorphisms every compatible formal section modulo $J^j$ therefore lifts to a section on $Y'$; take $j$ large enough for the power $n$ at every core.

To globalize, for each residue $b$ modulo $l$ take $\mathcal E=(L'\otimes A_r^b)|_{Y'}$. The restrictions of formal sections to the prescribed order form a finite-dimensional space (the fixed thickening is projective over $k$); lift a basis to $Y'$ as above. For $t\gg0$, $(q'^*s)^t$ times each of these finitely many lifts extends over $Z_i$: on a finite affine cover one common power clears all denominators and a second kills the differences on overlaps, which vanish after localization, also on nonreduced schemes. For $b'=b+lt$ divide the prescribed section, in the chosen local trivializations, by $(q'^*s)^t$, a unit on the formal neighbourhoods, take the corresponding combination of basis lifts and multiply back. A maximum over the finitely many residues $b$ gives the bound on $b'$.
\end{proof}

\subsection{Uniform separation on a finite model}\label{sec:separation}

\sectionopening{In this subsection, we bound the powers of the lines of Section~\ref{sec:finitelines} needed to separate the rational chambers.}

We give a direct separation estimate for the lines of \eqref{eq:chamberpower}, whose dependence on $Q$ matters: mere existence of a large separating power for each of the two lines would not bound the ratios in Section~\ref{sec:moment}.

\subsubsection{An ampleness criterion by flag equations}

\sectionopening{Here we deduce ampleness from flag equations on the finite closed cover of Section~\ref{sec:projectivesupport}.}

\begin{lemma}\label{lem:separate}
Let $P$ be a reduced projective scheme over $k=\overline{\F}_p$ with a finite closed cover by reduced subschemes $P_\nu$. Let $S$ be a finite set of closed points with its reduced structure and ideal $\mathcal I_S$. Suppose for each $\nu$ there is a closed immersion $j_\nu:P_\nu\hookrightarrow\mathbb P^{m_\nu}_k$ such that $j_\nu^{-1}\big(\mathbb P^{m_\nu}(\F_Q)\big)=P_\nu\cap S$ on closed points. Suppose a line $D'$ on $P$ satisfies $D'|_{P_\nu}\simeq j_\nu^*\OO(Q-1)$ for every $\nu$. Then, for all sufficiently large $n$, sections of
\[
                         \mathcal I_S^{(Q-1)n}\otimes (D')^{(Q+2)n}
\]
have no common zero outside $S$. Only the threshold on $n$ may depend on the cover.
\end{lemma}

\begin{proof}
Write $\pi:\widetilde P\to P$ for the blowup of $\mathcal I_S$, using the relative Proj of $\bigoplus_{n\ge0}\mathcal I_S^n$, and write $E=\OO_{\widetilde P}(1)$ for the tautological line. On an affine open $\Spc A$ with ideal $(f_0,\ldots,f_m)$ the algebra is $A[f_0t,\ldots,f_mt]\subset A[t]$, and on $D_+(f_it)$ its degree-zero localization is the subring of $A_{f_i}$ generated by the image of $A$ and $f_0/f_i,\ldots,f_m/f_i$.

Thus $f_i$ is regular on this chart and $E=(f_i)$ there. In particular $\pi$ is an isomorphism off $S$, $\pi^{-1}(P\setminus S)$ is dense, and $\widetilde P$ is reduced.

The blowup is projective over $k$: a sufficiently high twist of the ideal by a very ample line of $P$ is generated by finitely many sections, by \cite[Proposition~27.13(7), tag \href{https://stacks.math.columbia.edu/tag/01Q3}{01Q3}]{Prop} ($P$ is projective, hence quasi-compact and separated). The relative Proj of the correspondingly twisted algebra is the same scheme (the twists cancel in degree-zero localizations), and the graded surjection from a polynomial algebra on the generating sections embeds it as a closed subscheme of $P$ times a projective space, in which the line from the second factor is $E$ tensored with the pullback of the twisting line. The same applies to each $P_\nu$.

By the graded surjection onto the powers of the restricted ideal, the blowup of $P_\nu$ in $\mathcal I_S\OO_{P_\nu}$ is a closed subscheme of $\widetilde P$, whose tautological line is the restriction of $E$. These finitely many closed images cover $\widetilde P$, since they cover the dense $\pi^{-1}(P\setminus S)$; pieces contained in $S$ have empty blowup.

The ideal on $P_\nu$ is cut out by the restrictions of the forms
\[
                X_j^Q X_l-X_l^Q X_j .
\]
Indeed on $X_l\ne0$ they include $x_j^Q-x_j$, $x_j=X_j/X_l$, which have distinct roots; so they cut out the finite reduced scheme $\mathbb P^{m_\nu}(\F_Q)$, the other forms vanishing on it. Its intersection with $P_\nu$ is a subscheme of a finite product of fields, hence reduced, and so is the subscheme defined by $\mathcal I_S\OO_{P_\nu}$ ($S$ reduced and finite). The two ideals therefore agree by the equality of sets in the hypothesis. With $H_\nu=j_\nu^*\OO(1)$ these forms generate $\mathcal I_S\OO_{P_\nu}\otimes H_\nu^{Q+1}$.

Put $\mathcal H=E^{Q-1}\otimes\pi^*(D')^{Q+2}$. On the blowup of $P_\nu$, embedded in $P_\nu$ times projective space by these forms, $\mathcal H$ restricts to $\OO(Q-1)$ from the second factor tensored with
\[
               H_\nu^{\,(Q+2)(Q-1)-(Q+1)(Q-1)}=H_\nu^{\,Q-1}
\]
from the first. As $Q\ge2$, both are very ample, hence so is their exterior product (Segre). Thus $\mathcal H$ is ample by the finite surjection from the disjoint union of the closed cover onto $\widetilde P$ of proper $k$-schemes, using \cite[Lemma 17.2, p.~44]{Coh}. In particular high powers of $\mathcal H$ are globally generated, by \cite[Proposition~27.13(7), tag \href{https://stacks.math.columbia.edu/tag/01Q3}{01Q3}]{Prop} applied to $\OO$.

Next, for $n\gg0$ the natural map
\[
               \mathcal I_S^n\longrightarrow\pi_* E^n
\]
is an isomorphism. On an affine open as above take the surjection from $A[X_0,\ldots,X_m]$ onto $A[f_0t,\ldots,f_m t]$, with $A$ the noetherian coordinate ring of the open. On $\mathbb P^m_A$ the associated coherent ideal sheaf has $H^1=0$ after sufficiently high twists by \cite[Lemma 16.1(4), pp.~42--43]{Coh}, so for $n\gg0$ all sections of $E^n$ here are degree-$n$ polynomials, as $H^0(\mathbb P^m_A,\OO(n))$, $n\ge0$, consists of these (intersect the standard Laurent charts; directly for $m=0$). This is local surjectivity. If $a t^n$, $a\in(f_0,\ldots,f_m)^n$, $n>0$, restricts to zero, some power of each $f_i$ kills $a$, hence so does a power of the ideal; so $a$ is nilpotent, and $a=0$ as $A$ is reduced.

The affine calculation localizes on principal opens with the same vanishing bound (localization is exact and commutes with the finite affine \v Cech calculation); a maximum over a finite affine cover of $P$ gives the sheaf isomorphism. Applying it at $(Q-1)n$ and tensoring locally by the free line $(D')^{(Q+2)n}$ identifies the global sections with those of $\mathcal H^n$, compatibly with the usual identification off $S$.
\end{proof}

\subsubsection{The two orders of vanishing}

\sectionopening{Here we compare the orders of vanishing obtained from the two chamber maps of Section~\ref{sec:finitelines}.}

Apply Lemma~\ref{lem:separate} to the single-chamber $P$ of Section~\ref{sec:finitelines}, the finite set $S$ of images of the rational chambers, and the small closed charts of radius $n_0$, each embedded over $\kappa$ by the product of the Pl\"ucker maps of the flag interval (with multiplicities) followed by Segre; by construction $\mathcal D_P$ restricts to the $(Q-1)$st power of the embedding line. The point condition: the embedding is rational and injective, so a point with $\F_Q$-rational image is an $\mathfrak F$-fixed flag, hence a rational chamber by Proposition~\ref{prop:balltransfer} and fixed chamber descent in Section~\ref{sec:balls}. Conversely, in a small chart a lift of the orbit of a rational chamber is rational, as changes of lift are by $\Gamma\subset\mathcal G(F)$, so its equal-characteristic flag is rational. This holds also for charts meeting along singular loci.

\begin{theorem}\label{thm:finiteorders}
For $0\le j\le d$ and each $i\ge1$ of Proposition~\ref{prop:finitetower}, there are, for every sufficiently large $n$, sections of $A_j^{(Q+2)n}$ with no common zero outside $\bigcup_{g\in\mathcal R} C_{i,j,g}$ vanishing to order at least $(Q-1)n Q^i$ along each of these scheme cores. The same $n$ may be used simultaneously for all positions in a given finite tower.
\end{theorem}

\begin{proof}
Pull back the sections of Lemma~\ref{lem:separate} for $D'=\mathcal D_P$ by $q_j\pi^{(i)}$. By the description after \eqref{eq:chamberpower}, $(q_j\pi^{(i)})^{-1}(S)$ is set-theoretically the indicated union. In the coordinates at $g$ the map is given by $\mathfrak F^i z_j$. At the rational point of $P$ the maximal ideal is generated by the restrictions of the affine flag coordinates centred at $o$, taken over $\kappa$, since the chart is locally closed in a flag product. Hence, on the actual schemes \eqref{eq:thickeq}, its inverse image is generated by the $Q^i$th powers of the corresponding coordinates of $z_j$, which vanish on $\{z_j=o\}$; so the $((Q-1)n)$th power of the point ideal pulls back into the ordinary $((Q-1)n Q^i)$th power of the scheme core ideal. The same $n$ serves all positions, since the sections on $P$ are common to them.
\end{proof}

For the two positions of \eqref{eq:finitepowers} we may use the separation slope
\[
        s'=\frac{(Q-1)Q^i}{Q+2},\qquad
        \frac{a_0'}{s'}=Q+2,\qquad
        \frac{a_1'}{s'}=1+2/Q.
\]
Here slope $=$ (lower bound on the order of simultaneous vanishing)$/$(power of the line). If global generation requires a common positive power of the two lines, multiply the section degrees accordingly; multipliers and slope scale by the same factor. Thus the numerical asymmetry of Section~\ref{sec:moment} holds on the finite models $Z_i$ with $K=1$, before any choice of a spectral point. It is not asserted on the neighbourhoods identified with the smooth towers by Theorem~\ref{thm:thickchart}, where the separating sections vanish identically (see below); the result uses separation at points of the finite schemes and gives no separation on extra branches through the support in a larger ambient scheme.

\begin{proposition}\label{prop:coverindependent}
For the single-chamber scheme above and fixed $Q,d$ and matrix data including $r,b_M,d_M$, the lower threshold on $n$ in Theorem~\ref{thm:finiteorders} can be chosen independently of $R,e,F,\Gamma$ in the stated range, of the number of sites and of the permitted level $i$.
\end{proposition}
\begin{proof}
The powers in the theorem already account for the level, so it suffices to check the two thresholds on the single-chamber scheme. Let $J_g$, $g\in\mathcal R$, be its small closed members. By the alignment of Section~\ref{sec:projectivesupport}, the members meeting $J_g$ lie in the closed ball of radius $3n_0$ about $g$, and their union contains the open neighbourhood of $J_g$ obtained by removing the members disjoint from $J_g$. Hence the ambient scheme near $J_g$ can be described inside this ball, since a reduced open with all closed points in a reduced closed subscheme factors through it, identifying the open schemes.

The model of the closed ball of radius $3n_0$ in its own coordinates is fixed; use intervals large enough for $3n_0+d$ and the translates below (comparisons with larger intervals are closed immersions with the same equations modulo the fixed added subspaces). A meeting member has rational centre at aligned distance $\le2n_0$, so, independently of the lattice, there are finitely many possible translates in this model: the translating matrices and their inverses have pole bounds $\le2b_M n_0$, and their action from flags in a fixed interval into a fixed enlargement is determined by finitely many Laurent coefficients in $\kappa$. The reduced subset of rational points in the larger ball is the rational flag set there, as in the application of the lemma. Hence the local calculation of $\pi_* E^j$ at the members is the restriction of that on one fixed projective model of the larger ball, and, blowup commuting with restriction to opens, there is one threshold for the pushforward formula.

For global generation, form the reduced union of the blown-up small members one member at a time. If $Y'$ is a preceding union and $J'$ the new blown-up member, the kernel in
\[
           \OO_{Y'\cup J'}\longrightarrow \OO_{Y'}
\]
is the ideal of $Y'\cap J'$ on $J'$, with the \emph{scheme} intersection ($\OO_{Y'\cup J'}=\OO/(\mathcal I_{Y'}\cap\mathcal I_{J'})$). This ideal has finitely many possible models: the new member lies over the open neighbourhood just described, only members meeting its small piece matter, and the fixed larger ball contains finitely many such closed reduced pieces, hence finitely many possible blowups in the restricted point ideal and unions of them; restriction to the open containing the new member does not change the intersection ideal on it. The restriction of $\mathcal H$ to the new member is fixed up to isomorphism by the determinant calculation.

It follows by \cite[Proposition~27.13(7), tag \href{https://stacks.math.columbia.edu/tag/01Q3}{01Q3}]{Prop} and \cite[Lemma 16.1(4), pp.~42--43]{Coh} on this finite list of projective models with ample lines that for all sufficiently large $n$ the kernels twisted by $\mathcal H^n$ are generated by global sections and have vanishing first cohomology.

This includes the first member ($Y'=\emptyset$). By the exact sequence, generators on $Y'$ lift and, with generators of the kernel, generate on $Y'\cup J'$; induction over the cover does not increase $n$, proving uniform global generation.
\end{proof}

This improvement concerns powers on $P$. The pullbacks in Theorem~\ref{thm:finiteorders} vanish on the neighbourhoods of Theorem~\ref{thm:thickchart}, since they lie in $I^{[Q^i]}\subseteq I^{[Q^{i-2}]}$, $I$ the core ideal, $i\ge3$. Uniformity in the size of the cover does not identify the first nonzero terms of these sections in an ambient formal expansion.

\subsubsection{Two rank-one examples}

\sectionopening{Here we use $\SL_2$ to illustrate the difference between the reduced support of Section~\ref{sec:projectivesupport} and the full Frobenius equalizer.}

Take $\SL_2$ in its standard representation, $r=\alpha^\vee$ in Section~\ref{sec:projectors}, and write $s,t_0$ for the finite and extra letters. The new points on their panels have representatives
\[
    \begin{pmatrix}-c&1\\-1&0\end{pmatrix},
      \qquad
    \begin{pmatrix}0&-z^{-1}\\z&-c\end{pmatrix},
\]
respectively, with $z$ the uniformizer and $c$ a lifted residue digit; the second uses the opposite root obtained by interchanging the basis vectors. Here $b_M=1$, $d_M=2$. As $st_0$ is translation by a generator of the coroot lattice, $s,t_0$ generate the infinite dihedral group; reduced nonempty words alternate and $\ell(t_{n\alpha^\vee})=2|n|$. By \eqref{eq:n0}, $n_0(d)=4d+1$, and both coefficients in \eqref{eq:ample} equal $1$, by the two thresholds for the weights of the standard representation.

For $w=s$, the $s$-panel through $x_1$ contains $x_0=\sigma x_1$, hence is $\sigma$-stable by uniqueness of the $s$-panel through $x_0$, and contains a rational chamber (its unique member nearest to $o$ is fixed); so it has a rational trivialization. The reduced component of \eqref{eq:twistedspace} for its orbit is the graph
\[
                 [X:Y]\longmapsto([X^Q:Y^Q],[X:Y]).
\]
Indeed the inverse is given by the last flag, by the panel immersion. Distinct panel orbits give disjoint components, finitely many by the rational chamber orbits, and panel stabilizers are trivial since they would displace a rational chamber by $\le1$. In the last line coordinate $[1:y]$ at $o$, the core for the last position is $\{y=0\}$ and that for the initial position is $\{y^Q=0\}$ on this graph: same reduced point, but length $Q$.

Now take $w=s t_0$. The initial and terminal positions relative to the rational $o$ agree since $x_0=\sigma x_2$. At each step the position stays or is multiplied on the right by the letter; as no nonempty subexpression of $s t_0$ has product $1$, it stays throughout. A moving chamber with unchanged position requires a right descent of that position, and no element of the infinite dihedral group has both right descents; so at least one step stays. Near the constant gallery at $o$ the reduced scheme is the union of the two smooth curves with lists
\[
             (\mathfrak F x,x,x),\qquad
             (\mathfrak F y,\mathfrak F y,y)
\]
on the respective panels. Indeed the rational panel argument gives a finite family of such closed curves, and only these two pass through the chosen point. Their scheme intersection is locally the reduced point: both stay equations force the three flags equal, so on the first curve $x^Q=x$ in a rational affine coordinate centred at $o$, with a simple zero there. The algebra of a union of two closed subschemes is the fibre product of their algebras over the intersection (exact sequence for two ideals), and locally the powers of its maximal ideal are the sums of the branch powers. Hence
\[
 \widehat{\OO}_{Z,o}=k[[X,Y]]/(XY),\qquad
 \widehat{\OO}_{Z_i,o}=k[[X,Y]]/(X^{Q^i}Y^{Q^i}).
\]
For the second use \eqref{eq:thicklocal} with lifts of the two branch parameters, independent already at level zero. Here $\dim Z=\dim Z_i=1$, while the unrestricted tower has dimension $2$; so the smooth jets through prescribed orders in Section~\ref{sec:finitejets} do not even give the expected dimension of the models. This example concerns the geometry only; the omission hypothesis is used on diagrams without isolated vertices.

\paragraph{The origin of the reduction convention.}
There is a scheme-theoretic reason for the convention in Section~\ref{sec:frobtrace}. Keep $w=s t_0$ and the empty initial segment. Let $\mathcal J_j$ be the ideal of equality of flags at positions $j-1,j$ in the product of recorded flag varieties near the constant list. The argument with right descents shows
\[
                        \mathcal J_1\mathcal J_2\,\OO_Z=0 .
\]
Indeed the product vanishes at all closed points of this reduced local model. On $P_w$ the coordinates $a,b$ of the two successive opposite-root charts through the stay points give the lines $[1:a],[1:b]$ in the corresponding trivializations, and $\mathcal J_1,\mathcal J_2$ pull back to $(a),(b)$: equality with the preceding flag is equality with $[1:0]$ in that trivialization, also over rings with nilpotents, by the panel immersion and the flag recovery in Section~\ref{sec:projectivesupport}. Over $k[a,b]/(a^Q,b^Q)$ this based gallery lies in $\widetilde D_{\emptyset}(w)$, as $\mathfrak F$ kills both moving parameters, but $ab\ne0$ there for $Q\ge2$. So the formula giving the unchanged flags on the full equalizer does not factor through $Z$; its restriction to $D_{\emptyset}(w)$ does, and the full formula has its own target in Theorem~\ref{thm:thickchart}. For $r=d$, $B$ empty, one has $\mathcal B_d=P_w$, $S_d=R_w$ and
\[
                  S_d^{[Q]}=\widetilde D_{\emptyset}(w).
\]
At $m=1$ the calculation \eqref{eq:shortLang} gives $h=p_0$, $\mathfrak F h=1$. Hence \eqref{eq:jetturn} gives just the original flags in $Z_i$ for the allowed levels $i\ge3$.

The obstruction on the full equalizer occurs also without isolated vertices. In affine type $\widetilde A_2$ take $w=s_0s_1s_2$. Every nonempty subword has positive length: before appending a new simple reflection, the earlier distinct reflections leave coefficient $1$ at that simple root in its transform, which is therefore positive. So the position is constant along any closed twisted list, and a chamber move at every step would require all three right descents at one position, impossible since the three affine simple roots sum to the positive imaginary root $\delta$, which is not a sum of three negative roots. Now the product of the three equality ideals vanishes on the reduced model, whereas successive opposite-root parameters $a_0,a_1,a_2$ modulo $(a_0^Q,a_1^Q,a_2^Q)$ give the nonzero product $a_0a_1a_2$ on the full equalizer.

\subsection{Retaining a chamber before applying Frobenius}\label{sec:recorded}

\sectionopening{In this subsection, we refine the separation argument of Section~\ref{sec:separation} by retaining the chamber before Frobenius acts.}

For tangent calculations we improve the construction of Section~\ref{sec:separation} by retaining the coefficients of the recorded flags, including nilpotents. The resulting separating systems on any one model have a higher generation threshold, not bounded here as the level varies.

\subsubsection{A common target for all positions}

\sectionopening{Here we construct a common projective target for the chamber maps at each level of Section~\ref{sec:finitejets}.}

\begin{theorem}\label{thm:recorded}
Fix a finite tower as in \eqref{eq:huradius}. At each level $i$ there is a projective scheme $P_i$ over $k$ with reduction the single-chamber scheme $P$ of Section~\ref{sec:finitelines} and with an ample line $\Delta_i$ extending $\mathcal D_P$. They have models over $\kappa$. There are morphisms
\[
                   p_{j,i}:Z_i\longrightarrow P_i\qquad (0\le j\le d)
\]
which are locally given by the recorded flag $z_j$ and induce $q_j$ on reductions; $\prod_jp_{j,i}$ is a closed immersion, and at an adjacent repeated chamber the two maps agree on the equality scheme of $z_{j-1},z_j$. At level zero $P_0=P$. The maps and lines are compatible with the closed inclusions from lower levels, and
\begin{equation}\label{eq:unpowered}
          B_{j,i}=p_{j,i}^*\Delta_i,\qquad
                          B_{j,i}^{Q^i}\simeq A_j .
\end{equation}
The ideal of $S\subset P\subset P_i$ pulls back, as an ideal of $\OO_{Z_i}$, to the ideal of the union of the scheme cores at position $j$.
\end{theorem}

\begin{proof}
Identify underlying spaces via the reduction immersions. Use rational centres $g$ in $\mathcal R$ and write $P_g^a$ for the single-chamber analogue of $Z_g^a$. Take opens $W_g$ of $P$ with
\[
        P_g^{n_0+d}\subset W_g\subset P_g^{\lfloor R/2\rfloor}.
\]
To get $W_g$, omit the members $P_h^{n_0}$ of the small cover not contained in $P_g^{\lfloor R/2\rfloor}$: by alignment, $P_h^{n_0}\cap P_g^{n_0+d}\neq\emptyset$ implies $P_h^{n_0}\subseteq P_g^{3n_0+d}$, and $3n_0+d<R/2$ by \eqref{eq:radii}. Thus $W_g$ lies in the chart at $g$ and is locally closed in its single flag product; let $\Omega_g$ be an open of the product in which $W_g$ is closed. All choices can be made over $\kappa$.

The open $V_{jg}=q_j^{-1}W_g\subseteq Z_i$ lies in the path chart at $g$, since the initial chamber is at distance $\le R/2+j\le R/2+d<R$ from the centre when the $j$th chamber is within $R/2$. So the lifts agree at that chamber, giving a morphism $f_{jg}:V_{jg}\to\Omega_g$. Give $W_g$ the enlarged structure defined on $\Omega_g$ by the kernel
\[
             \OO_{\Omega_g}\longrightarrow
            \OO_{W_g}\ \times\ \prod_{j=0}^d(f_{jg})_*\OO_{V_{jg}},
\]
where the first factor is the closed direct image. This kernel is a coherent ideal: on an affine target take a finite affine cover of each inverse image; localization by target functions commutes with the kernel of the maps to the finitely many affine coordinate rings, and ideals on the affine target are finite. The calculation commutes with scalar extension from $\kappa$. The reduction is $W_g$, since the images on the reduction lie there and functions vanishing there have nilpotent images on a finite affine cover.

Gluing: on $W_g\cap W_h$ the endpoint alignment agrees with that of any path contributing to the kernel on the overlap. The lifts just found are the path lifts, so uniqueness in Section~\ref{sec:projectivesupport} applies to the common translating element of $\Gamma$. Use the same matches, which is legitimate by \eqref{eq:triplewindow} and the comparison of two matches in Section~\ref{sec:jetoverlap}.

By construction of the tower, translation of the two flag products into a common larger interval gives equal maps on $V_{jg}\cap V_{jh}$, nilpotents included. To compare the kernels, take opens of the two flag products, inside the respective $\Omega$'s, cutting out exactly the overlap in $W_g,W_h$, and remove from the common product the closed images of the two complements. The resulting open contains the overlap, meets each $W$ exactly in it, and contains each restricted flag product as a closed subscheme; so the enlarged structures on it have the same ideal, the kernel for the common reduced image and the same maps from all $V_{jg}\cap V_{jh}$ (equivalently, check on the reduced chart and the maps in the displayed kernel, whose pullbacks jointly detect functions). On triples the translations compose by \eqref{eq:triplewindow}. Hence the enlarged charts glue to $P_i$ with the asserted maps, and containment of kernels gives the closed inclusions from earlier levels, preserving the recorded lists.

The scheme $P_i$ is proper: it has finite type, and the reduction immersion stays a homeomorphism after every base change, so the projection is universally closed; the diagonal has closed image (same observation on the product) and is a closed immersion near it (squares of affine opens). Glue the $(Q-1)$st power of the single determinant by the cutoff comparisons used on $P$, valid on all enlarged charts since the flag quotients are locally free and the triple discrepancy acts trivially on the whole interval. The resulting $\Delta_i$ is ample by \cite[Lemma 17.2, p.~44]{Coh} applied to the finite surjection $P\to P_i$ of proper $k$-schemes. This also gives projectivity as in Section~\ref{sec:projectivesupport}.

The inverse images of the opens with all factors in one enlarged chart cover $Z_i$, since the initial chamber is within $n_0$ of a rational centre and the others within $n_0+d$. There the whole recorded list is expressed in one trivialization and gives a locally closed immersion: at level zero by construction, and at each further level the new list gives a closed immersion over the previous chart into the relative flag product by \eqref{eq:thickeq}, the equations recovering the previous list (its $Q$th power) put it in the graph over the flag-Frobenius inverse image of the previous chart, and projection to the recorded list is an immersion, preserved by base change to the enlarged chart products. The product map is proper (graph, properness of $Z_i$), hence a closed immersion over these target opens, which cover its closed image. The assertion on repeated chambers follows by working on one chart and using its immersion into the flag product.

The map $\mathfrak F^i$ on $P_i$ factors through $P$: by \eqref{eq:thickeq} the $Q^i$th power of a recorded flag is its flag at level zero, so all equations of $P$ pull back to zero on the reduced chart and under each $f_{jg}$. The resulting map $P_i\to P$ composed with $p_{j,i}$ is $q_j\pi^{(i)}$, and pulls $\mathcal D_P$ back to $\Delta_i^{Q^i}$ by the rational transition functions, giving \eqref{eq:unpowered}. Finally, at each rational chamber the point ideal is generated by the centred flag coordinates of the enlarged chart, whose inverse images cut out exactly $z_j=o$ in that trivialization.
\end{proof}

\subsubsection{Simultaneous sections and the two cuts}

\sectionopening{Here we choose sections simultaneously for the two positions defining the lines of Section~\ref{sec:finitelines}.}

\begin{corollary}\label{cor:recordsep}
Fix $i\ge1$. For every sufficiently large $u$, one and the same system of sections of $\Delta_i^{(Q+2)u}$ embeds $P_i$ and contains a subsystem vanishing in $\mathcal I_{S,P_i}^{(Q-1)u}$ with no common zero off $S$. Its pullbacks at all cuts together give an embedding of $Z_i$ into a product of projective spaces. The order bound $(Q-1)u$ holds on the corresponding scheme cores at each cut.
\end{corollary}
\begin{proof}
The complete system is very ample in high degree: write the power as a very ample power times a globally generated one; products of sections give the graph into a product of projective spaces followed by Segre. An extension of an embedding system still embeds (on the affine charts of the smaller system, adjoin extra functions).

Apply the blowup argument of Lemma~\ref{lem:separate} to $\mathcal I_{S,P_i}$. Ampleness follows by reduction: the Rees algebra maps onto that of the point ideal on $P$ with kernel locally in (nilradical of the base)$\cdot$(polynomial ring), which is nilpotent, the target being reduced; so the reduction of the new blowup is the old one, the tautological line restricts to the earlier one, and the finite surjection criterion applies. For the pushforward formula, surjectivity from ideal powers is proved as before. For injectivity, in a noetherian affine base ring $A$ with ideal $I$ let $J=\bigcup_{l\ge0}\operatorname{Ann}_A(I^l)$. Then $I^{l_0}J=0$ for some $l_0$. The homogeneous ideal
\[
          \bigoplus_{j\ge0}(J\cap I^j)\mathsf t^j
                        \subset A[I\mathsf t]
\]
has generators of degree $\le b$, so $J\cap I^j=0$ for $j\ge b+l_0$. By the localization calculation of the lemma a kernel element of degree $j$ lies in $J\cap I^j$; this gives eventual injectivity on the finite cover. The rest is unchanged, and the pullback assertions follow from Theorem~\ref{thm:recorded}.
\end{proof}

Set $c=(Q+2)u$ for $u$ as in Corollary~\ref{cor:recordsep}. At positions $r_a$ use the globally generated lines
\[
                  F_a=B_{r_a,i}^{Qc}.
\]
On the reduced cores, and on the neighbourhoods of \eqref{eq:jetchart} when Theorem~\ref{thm:thickchart} applies, $F_a$ is trivial and $F_{\bar a}$ equals $\lambda_a^{a_a}$ where
\begin{equation}\label{eq:sharpnew}
           a_0=Qc(Q-1),\quad a_1=c(Q-1),\qquad
          s=Qu(Q-1),\qquad
               a_0/s=Q+2,\quad a_1/s=1+2/Q .
\end{equation}
Indeed use the unpowered determinants of the recorded chambers in the negative trivializations of Section~\ref{sec:finitelines}; on side $1$ the unpowered opposite line is $\mathcal D(b_L)$, with $\mathcal D(b_L)^Q=\lambda_1$. No roots of isomorphisms are taken, and the trivialization of $F_a$ holds on the whole formal neighbourhood. The $Q$th powers of the separating sections of the corollary form a subsystem of $F_a$ without base points off its own cores and vanishing there to order $\ge s$; the embedding assertion uses the full systems before taking these powers. Corollary~\ref{cor:openlines} holds with $u_a=a_a$ on the finite models $Z_i$.

\subsubsection{A linear weight for simultaneously lifting sections}\label{sec:linearjets}

\sectionopening{Here we bound the power required in the extension argument of Section~\ref{sec:finitelines} linearly in the order of vanishing.}

We strengthen Proposition~\ref{prop:jetextension} in the presence of separation, allowing a residual base locus away from the cores (useful when the support is placed in a larger projective scheme).

\begin{proposition}\label{prop:linearjets}
Let $X$ be projective over $k$ and let $C_\nu$ be pairwise disjoint closed subschemes in a finite list with ideals $I_\nu$. Let $L,M$ be globally generated lines, with $L$ trivialized formally on each $C_\nu$. Fix $s>0$. Suppose that for every point $x\notin\bigcup_\nu C_\nu$ (generic points included) with $\overline{\{x\}}\cap\bigcup_\nu C_\nu\neq\emptyset$ there are $b>0$ and a section of $L^b$ nonzero at $x$ and vanishing along each $C_\nu$ to order $\ge\lceil sb\rceil$. Then for any fixed line $D'$ there is a constant $D_*$ such that, whenever
\[
        n,u,v\in\Z_{\ge0},\qquad u\ge n/s+D_*,
\]
arbitrary formal sections of $D'M^v$ at the $C_\nu$ agree modulo all $I_\nu^n$ with a single section of $D'L^u M^v$, in the given trivializations; $D_*$ is independent of $n,u,v$ and of the sections.
\end{proposition}
\begin{proof}
Assume there are cores. The set of points in the hypothesis is quasi-compact ($X$ is noetherian), so finitely many separating sections, raised to powers of a common degree $b$, have nonvanishing opens covering it. Let $J$ be the image ideal of their evaluations on $L^{-b}$; then $J\subset I_\nu^{n_*}$ for all $\nu$, $n_*=\lceil sb\rceil$, and $JL^b$ is globally generated (for an empty system $J=0$, $b=1$). Applying the hypothesis at generic points, every irreducible component of $V(J)$ meeting a core lies in it, so $V(J^m)$, $m\ge1$, is the disjoint union of open and closed pieces supported on the $C_\nu$ and a residual piece disjoint from the cores; on the piece over $C_\nu$, $I_\nu$ is nilpotent (finite generation on a finite affine cover). Hence any tuple of formal sections of a line defines a compatible system of sections on all $V(J^m)$, zero on the residual piece.

Choose $\tau\in H^0(X,L)$ nonzero everywhere on the cores: on each reduced irreducible component of a core a section is constant in the given trivialization, since global functions form a finite-dimensional domain over $k=\bar k$ (properness and \cite[Lemma 16.1(3), pp.~42--43]{Coh}), so it suffices to avoid finitely many proper subspaces.

Let $V=X_\tau$. The map of $X$ to projective space by a finite generating list for $L^b$ containing $\tau^b$ and the chosen sections of $JL^b$ is projective (graph), so $V$ is projective over the affine chart $\Spc A$ at $\tau^b$, with $J|_V=\mathfrak a\OO_V$, $\mathfrak a$ the ideal of the separating coordinates. For each fixed line $\mathcal E$ on $V$, the calculation of \eqref{eq:reesfinite} shows that a compatible system of sections on $V\cap V(J^m)$ has zero connecting obstruction in $H^1(V,J^m\mathcal E)$ for each $m$: the direct sum of the kernels of the maps to $H^1(V,\mathcal E)$ is finite over $A[\mathfrak a\mathsf t]$, the $m$th kernel is killed by $\mathfrak a^m$, and the transition maps to it are eventually zero. No uniformity in $\mathcal E$ is needed here.

For the uniform bound consider the trigraded algebra and module
\[
 \mathcal D=\bigoplus_{m,r,v\ge0} J^m L^{bm+r}M^v,\qquad
                        \mathcal N=D'\otimes\mathcal D .
\]
The algebra is generated by finite global generating systems of $JL^b$, $L$ (containing $\tau$), $M$, in the three respective degrees, so its relative spectrum is closed in $X$ times an affine space, hence projective over the polynomial ring of these generators. By the affine calculation and the finiteness used in \eqref{eq:reesfinite} for the coherent module on this spectrum, the direct sum
\[
                 \bigoplus_{m,r,v\ge0}
             H^1(X,D' J^m L^{bm+r}M^v)
\]
is finite over that polynomial ring. In it all $\tau$-power torsion is killed by a single $\tau^a$, by stabilization of the ascending chain of kernels.

Every class restricting to zero on $V$ is such torsion: on a finite affine cover trivializing $L$, restriction to $V$ is localization on each piece and intersection, so in the \v Cech computation one power of $\tau$ clears the denominators of a primitive of the restricted cocycle, and a further common power kills the discrepancies on all overlaps (raising the $r$-degree accordingly).

Take $m=\lfloor n/n_*\rfloor+1$ and $u\ge bm+a$. View the prescribed data as formal sections of $D'L^uM^v$, divide by the unit $\tau^a$ along the cores, and form the induced sections modulo $J^m$, zero on the residual piece. Their connecting obstruction lies in the direct sum above with $r=u-a-bm$ and vanishes on $V$ (take $\mathcal E=(D'L^{u-a}M^v)|_V$), hence is killed by $\tau^a$. By naturality of the connecting maps the original data lift globally modulo $J^m$ with the required twists, vanishing on the residual piece of $V(J^m)$. As $J^m\subset I_\nu^{mn_*}$, $mn_*>n$, and $bm+a\le n/s+b+a$, one can take $D_*=b+a$.
\end{proof}

For $L=F_a$, $M=F_{\bar a}$ on $Z_i$ with \eqref{eq:sharpnew} the argument applies with $b=1$, $n_*=s$ and empty residual piece; e.g.\ one can lift, with its whole reduction to order $n$, a formal section equal to $1$ on a chosen core and $0$ on the other same-side cores. This concerns compatible data only: it does not show that an isolated truncated section extends formally, bound $D_*$ as $i$ varies, or compare the completions on the two sides beyond the orders in Theorem~\ref{thm:thickchart}.

\subsection{Euler pairings on the two open gallery towers}\label{sec:tests}

\sectionopening{In this subsection, we construct the equivariant coherent classes on the open gallery towers needed for the Euler characteristics of Section~\ref{sec:rankprofile}.}

We construct the spaces and pairings for the calculation leading to (G3); these are local calculations on smooth towers, independent of the existence of a common smooth ambient scheme. We work with $w=D D^*$, $m=2L$, with $D,X_0,X_1$ from Theorem~\ref{thm:primitive}. For each side set
\[
     B=\mathcal B_{r_a},\qquad S=S_{r_a,\mathrm{red}},\qquad
        \mathcal U_a=\{\vartheta(l_{r_a})\ne0\}\subset B,\qquad
             d'=d_{r_a}:B\longrightarrow P_{z_a}.
\]
The side $a$ is fixed until specified; $\mathbb G_m$ acts as in Section~\ref{sec:finitelines} via $\xi$. Let $\varphi(\lambda)=q_a\xi(\lambda)$ for $\lambda\in R[1]$, extended to a ring map on $R$; it inverts all real roots. Let $t$ be the character of weight $+1$; all coherent class groups are tensored with $\C$. Write
\[
    \mathbb L=\C[t,t^{-1}],\quad
       K_a=G_0^{\mathbb G_m}(\mathcal U_a),\qquad
       T_a=t^{-1},\qquad L_a=\text{twist by }\lambda_a.
\]
Here $G_0$ is the group of coherent sheaves modulo short exact sequences (equivariant sheaves and maps with the superscript), so $K_a$ is an $\mathbb L$-module by tensoring with characters. The operator $L_a$ is distinct from the step lines $L_j$ on $P_{z_a}$; put $X'_j=(d')^*L_j$.

\subsubsection{Fixed points and two families of cells}

\sectionopening{Here we identify the fixed points and the two families of cells on the open parts of the towers of Section~\ref{sec:galleries}.}

The invariant affine charts of $B$, indexed as in \eqref{eq:gallerydata}, are obtained by choosing panel charts successively for $b$ and using their Frobenius trivialization for the join with $l$. In them $d'$ raises the first $L$ coordinates to $q_a$th powers and leaves the last $L$ unchanged (also if $q_a=1$). Fixed points are indexed by paths $\epsilon$ in $z_a$. Their tangent weights $b_{\epsilon j}$ and the fibre weights $a_{\epsilon j}$ of $X'_j$ are
\begin{equation}\label{eq:twistedweights}
 b_{\epsilon j}=\frac{(2\epsilon_j-1)\varphi(\gamma_j(\epsilon))}
                           {q_a^{\one_{j\le L}}},\qquad
            a_{\epsilon j}=\varphi(l_j(\epsilon)).
\end{equation}
Indeed the action in the power coordinates is that on the target composed with the $q_a$th power on the torus, which gives the first formula on the whole diagonal chart and the second on fibres. All $b_{\epsilon j}\ne0$. An origin lies in $\mathcal U_a$ iff its endpoint is $1$: the monomial flag at the endpoint has nonzero projection determinant iff its standard coordinate sets are unchanged, i.e.\ its chamber is $o$. These paths are called returns.

Embed $B$ equivariantly into the projective space of a finite-dimensional torus module. For instance, use all flag coordinates of $b,l$ in large finite intervals, with the torus action on the second gallery scaled as above, followed by the Pl\"ucker and Segre maps; this is a closed immersion by the based gallery calculation in Section~\ref{sec:projectivesupport} for $b$ and its relative version for $l$ over that gallery, given in Section~\ref{sec:finitejets}. For a fixed point $\epsilon$ let $w_\epsilon$ be the weight of its vector line in this embedding, and put
\[
     A_\epsilon=\{x:\lim_{z\to0}zx=\epsilon\},\qquad
     N_\epsilon=\{x:\lim_{z\to\infty}zx=\epsilon\}.
\]
In projective coordinates the lowest and highest nonzero weight components give the two limits of the orbit map. Both cells lie in the chart at $\epsilon$, as its closed invariant complement has no limit at $\epsilon$, and there they are the complementary coordinate subspaces of positive and negative tangent weights. The closure $\overline{A_\epsilon}$ lies where the components of weight $<w_\epsilon$ vanish and that of weight $w_\epsilon$ lies in the given line, so $\partial A_\epsilon$ lies in cells of weight $>w_\epsilon$; for $N_\epsilon$ reverse both inequalities. This gives filtrations by closed unions in either direction (ties broken arbitrarily). Moreover
\[
 \overline{A_\epsilon}\cap\overline{N_\eta}\ne\varnothing
                \quad\Longrightarrow\quad w_\epsilon\le w_\eta .
\]
If moreover $w_\epsilon=w_\eta$, then $\epsilon=\eta$ and $\overline{A_\epsilon}\cap\overline{N_\epsilon}=\{\epsilon\}$, transversally by the chart description.

On $\mathcal U_a$ the ratios $z_\nu$ of Section~\ref{sec:negchart} have positive weights under scaling of point coordinates. Therefore
\begin{equation}\label{eq:opencells}
       \mathcal U_a=\coprod_{\epsilon\ {\rm return}} A_\epsilon,
           \qquad S=\coprod_{\epsilon\ {\rm return}}N_\epsilon
\end{equation}
as partitions by reduced locally closed subschemes. Indeed for $x\in\mathcal U_a$ and all $\nu$, $\lim_{t\to0}z_\nu(tx)=0$ for the scaling parameter $t$; trivializing the common line near the limit, all corresponding numerators vanish there, so, some homogeneous coordinate being nonzero, the denominator is nonzero. Conversely a limit in $\mathcal U_a$ forces $x\in\mathcal U_a$ by invariance of the closed complement. A limit at $\infty$ in $\mathcal U_a$ requires all ratios to vanish already, and their common zero set is $S$, closed in $B$. In particular the closures of these $N_\epsilon$ are projective and contained in $\mathcal U_a$.

\subsubsection{Coherent classes and restriction}

\sectionopening{Here we describe the generators of the coherent groups with support on the loci of Section~\ref{sec:support} and their restrictions to fixed points.}

For a quasi-projective invariant locus $X'$ as here and an invariant closed $C'\subset X'$, restriction gives $G_0^{\mathbb G_m}(X'\setminus C')\simeq G_0^{\mathbb G_m}(X')/\operatorname{im}G_0^{\mathbb G_m}(C')$; likewise for $G_0$.

For the open immersion $j$ the direct image of a quasi-coherent sheaf is quasi-coherent. On affines the equalizer for a finite principal cover of the intersection with the open commutes with localization. This computation also commutes with flat scalar extension and gives the natural equivariant structure on $j_*$ in the invariant case, using the flat action and projection maps.

On an invariant affine an equivariant module decomposes into weights by writing the coaction in Laurent monomials: by coassociativity the coefficients are weight vectors, and by the counit they sum to the element. The same holds for global sections via an invariant affine cover and the equalizer; such a cover is given by the complements, in a projective closure, of homogeneous eigenforms vanishing on the boundary, which cover since the weight components of any equation of the invariant boundary vanish there.

A coherent sheaf on the open extends to a coherent subsheaf of its direct image. Take finitely many generating sections on the affine opens just described for the smaller locus, using weight vectors in the equivariant case. Clear the denominators by powers of the corresponding forms, as in Proposition~\ref{prop:jetextension}, now with values in the quasi-coherent direct image tensored by the appropriate twisting lines.

In the equivariant case keep the weight component giving the prescribed restriction. The image of the resulting finite sum of twisted lines (with character shifts) is the coherent extension. Two extensions agree modulo boundary classes: the inverse image in their direct sum of the graph of their isomorphism on the open is coherent (noetherianity), and both projections from it have kernel and cokernel on the boundary. An exact sequence extends by extending the middle term, taking the preimage of the first and the quotient. This proves the quotient assertion on generators and relations; by filtration by powers of its ideal, sheaves on the reduced boundary generate the supported classes.

On each cell the equivariant group is generated over $\mathbb L$ by the structure sheaf. Indeed the modules are finite graded modules over a polynomial ring whose variables have weights of one strict sign, positive after reversing the grading if needed. Lifting a homogeneous basis modulo the coordinate ideal $\mathfrak m$ gives a map from a finite sum of shifted free modules, onto by a least-degree argument on its cokernel; repeat on the kernel. For termination use the Koszul complex $K_\bullet$ of the coordinates, which resolves the residue field since the coordinates form a regular sequence (adjoining each two-term complex computes multiplication by the next variable on the previous degree-zero homology, which is injective). For the kernel $M'$ of a free cover of $M$ the homology exact sequence gives
\[
 H_1(K_\bullet\otimes M)=M'/\mathfrak m M',\qquad
 H_j(K_\bullet\otimes M)=H_{j-1}(K_\bullet\otimes M')\quad(j>1),
\]
since the cover is an isomorphism modulo $\mathfrak m$. So after more steps than variables the kernel vanishes (least-degree argument), giving a finite resolution. In ordinary $G_0$, a finite polynomial module contains a free submodule of its generic rank with torsion quotient (lift a basis over the fraction field). A finite torsion module $M$ is killed by a nonzero polynomial, which in positive dimension a linear change of coordinates over $k$ makes monic up to a scalar in the last variable $u$ (top homogeneous part); then $M$ is finite over the polynomial ring $P'$ of the other variables, and
\[
 0\to P'[u]\otimes_{P'} M
 \xrightarrow{u\otimes1-1\otimes u}P'[u]\otimes_{P'} M
      \longrightarrow M\to0
\]
is exact (leading coefficient; pass powers of $u$ onto $M$), so $[M]=0$. This proves ordinary generation too, dimension zero being immediate. Induction on the closed filtrations gives generation by structure sheaves of cell closures: on $B$ in either order, on $\mathcal U_a$ by the restricted $A$-closures of returns, and on $S$ by the $N$-closures of returns. For the ordinary group on $\mathcal U_a$ one can use this same argument or the quotient description from $B$.

For a fixed point $o'$, restriction to $\mathbb L$ is $\mathcal E\mapsto\sum_j(-1)^j\operatorname{Tor}_j(\mathcal E,k(o'))$, computed by the coordinate Koszul complex in its chart (finite-dimensional homology, killed by the coordinates); it is additive by the homology exact sequence and takes a line twist to its fibre character. A cell closure restricts at its own origin to $\prod_j(1-t^{-b_{\epsilon j}})\neq0$, $j$ over the coordinates normal to the cell (resolve its coordinate equations), and to $0$ at points outside the closure. The two triangularities therefore give
\begin{equation}\label{eq:Krestrict}
 G_0^{\mathbb G_m}(B)\hookrightarrow
                \bigoplus_{\epsilon}\mathbb L,\qquad
 K_a\hookrightarrow\bigoplus_{\epsilon\ {\rm return}}\mathbb L .
\end{equation}
In particular these generators are $\mathbb L$-bases. An equivariant class on $B$ restricting to zero at all nonreturns is a combination of the $N$-closures of returns: expand in the $N$-basis and use the triangular system restricted to nonreturns, the omitted columns being supported on $S$. This works over the Laurent ring, without dividing by tangent character differences.

\subsubsection{Euler pairings}

\sectionopening{Here we define the Euler pairings which recover the signed ranks in Section~\ref{sec:rankprofile}.}

For $y$ an ordinary coherent class on $B$ with support on $S$, define
\begin{equation}\label{eq:eulertest}
      \delta_y(v)=\sum_{j\ge0}(-1)^j
               \chi\big(\operatorname{Tor}^{\OO_B}_j(\widetilde v,y)\big)
                         \qquad(v\in K_a),
\end{equation}
using any ordinary extension $\widetilde v$ of the underlying class, linearly on sheaves; equivalently, pair the image of $y$ from the group with support with $v$ by the ordinary pairing on $B$.

Indeed Tor has finite amplitude on the affine charts of $B$: on $k[x_1,\ldots,x_m]$ the differences $x_i\otimes1-1\otimes x_i$ form a regular sequence in the tensor square, and their Koszul resolution of the diagonal splits over the second factor (terms and quotient free over it, split successively from the quotient); tensoring over the second factor with any module gives a free resolution of length $m$ over the first. Tor of coherent sheaves is coherent (local free covers and successive kernels), and properness of $B$ gives finite-dimensional cohomology by \cite[Lemma 16.1(3), pp.~42--43]{Coh}, zero in large degrees by the finite affine calculation. So the Euler sum is additive in each entry, and classes supported off $\mathcal U_a$ pair to zero with $y$ by disjointness, proving independence of the extension.

\begin{proposition}\label{prop:Ktest}
The operator $T_a-1$ is injective on $K_a$. We have
\[
   \delta_yT_a=\delta_y,\qquad
   \bigcap_y\ker\delta_y=(T_a-1)K_a .
\]
The structure sheaves of the $N$-closures in $S$ suffice for the intersection of kernels. The ordinary group of coherent sheaves on $B$ with support on $S$ maps injectively to $G_0(B)$, and $\dim_\C G_0(B)=2^m$.
\end{proposition}
\begin{proof}
Injectivity follows from \eqref{eq:Krestrict}, and forgetting the action erases the twist, so $\delta_yT_a=\delta_y$. The pairing matrix of the two ordinary families on the projective tower is triangular with diagonal $1$: empty intersections give $0$, and at an origin the Koszul complex of either coordinate subspace restricted to the complementary one resolves the reduced point. On the returns the same argument shows that the matrix of pairings of the $N$-closures on the $A$-basis of $K_a$ at $t=1$ is invertible; so all pairings vanish iff every coefficient in that basis vanishes at $1$, i.e.\ is divisible by $t^{-1}-1$. The supported group is generated by these $N$-closures (ideal filtration, generation on $S$); the invertible submatrix gives its injectivity, and the full matrix the dimension $2^m$.
\end{proof}

\subsection{From signed ranks to Euler characteristics}\label{sec:rankprofile}

\sectionopening{In this subsection, we express the signed ranks of the projectors as Euler characteristics on the towers of Section~\ref{sec:tests}.}

We identify the vectors $x_{a,d}$ in (G3), with their ordinary classes and their normalization on a transverse test variety; the same calculation gives a formula for pairing with a cycle approaching the chart from the opposite side.

\subsubsection{Selecting a set of endpoint blocks}

\sectionopening{Here we isolate the contributions of selected endpoints in the integration pairing of Section~\ref{sec:words}.}

Continue to fix $a$ and use $H=H_{z_a}$ and the integration pairing of Section~\ref{sec:tri}. Let $P_j$ be the columns with endpoint one of a homogeneous \emph{left} triangular basis with identity the earliest endpoint. To obtain it, use Lemma~\ref{lem:tri} with the positive order on the reverse word and apply $\mathcal R$ to switch to left coordinates.

Inversion of endpoints preserves length and fixes $1$. Put $h_j=\deg P_j$ and let $C'_j$ be the dual columns under $\int_{z_a}$, of degree $2L-h_j$. They are supported on returns: by triangularity the other basis vectors vanish on returns and span, over the fraction field, all vectors vanishing there, whose orthogonal complement for the diagonal pairing is the space of vectors supported on returns. For every array $v$ over the fraction field
\begin{equation}\label{eq:retbasis}
            v|_{\rm ret}=\sum_j\left(\int_{z_a} v C'_j\right)
                                                  P_j|_{\rm ret}.
\end{equation}
Here $v|_{\rm ret}$ is the restriction of $v$ to the coordinates at returns.

Let $E_d$ be the block selector on $D_a$ for the endpoints with $d_a(x)=d$ in \eqref{eq:massprojector}, for all values $d$ on half-word paths, including those with $\mu_{a,d}=0$. In localized coordinates put
\[
             v_d=[E_d X_a].
\]
We use the coefficient formula of \eqref{eq:bent} here without assuming the selector preserves the lattice. For an endomorphism $A$ of the half word with $\deg A\le0$ define the scalar $b_a(A)$ by $X_a A X_a=b_a(A)X_a$ if $\deg A=0$ and $b_a(A)=0$ if $\deg A<0$; this is well defined by Theorem~\ref{thm:primitive}. Then
\begin{equation}\label{eq:seltrace}
  \int_{z_a} v_d [A^{\rm t,int}]
    =\sum_{x:\,d_a(x)=d}\det(\bar x)\tr\big((X_a A)|_x\big)
    =(-1)^b\mu_{a,d}\, b_a(A).
\end{equation}
Indeed the first computation after \eqref{eq:bent} is valid over the fraction field, and on each block idempotence and cyclicity insert a second $X_a$ on the right.

For $h_j>L$, $C'_j=[A^{\rm t,int}]$ with $\deg A=L-h_j<0$ by the converse to \eqref{eq:bent}, so $\int_{z_a} v_d C'_j=0$. For $h_j\le L$ these coefficients can be evaluated at $\varphi$, as only real roots occur in denominators: $X_a$ is a degree-zero map of $H_{D_a}$, so each $(X_a)_{\eta\epsilon}p_\epsilon$ is an entry of $[X_a]\in H_{z_a}$, hence a polynomial, as all lattices consist of polynomial arrays by \eqref{eq:cons} and induction from $H_\emptyset=R$.

The selector $E_d$ is diagonal with entries $0,1$ in localized coordinates, so by \eqref{eq:bent} every entry of $v_d$ is $0$ or such a polynomial, whether or not $E_d$ preserves the lattice. The columns $C'_j$ lie in $H$ by Lemma~\ref{lem:tri}. Thus $\int_{z_a}v_dC'_j=\sum_\epsilon (v_dC'_j)_\epsilon/e_\epsilon$ with polynomial numerators. Each $e_\epsilon$ is up to sign a product of $W_a$-images of simple affine roots, which are real affine roots since $(t_\nu w)(\alpha+j\delta)=w\alpha+(j+\pair{w\alpha}{\nu})\delta$.

As $\xi<0$ on positive affine roots, $\xi\ne0$ on all real affine roots, so $\varphi=q_a\xi$ extends to the localization at the $e_\epsilon$. Choose $u'\in R[1]$ with $\varphi(u')=1$. Then
\begin{equation}\label{eq:retlift}
 Y_d=\sum_{h_j\le L}\varphi\left(\int_{z_a} v_d C'_j\right)
                       (u')^{L-h_j}P_j\ \in H[L],\qquad
                \varphi(Y_d)|_{\rm ret}=\varphi(v_d)|_{\rm ret}.
\end{equation}
The second identity follows from \eqref{eq:retbasis}; nothing is asserted at nonreturns.

\begin{lemma}\label{lem:tested}
Let $\Lambda:H[L]\to\C$ be $\C$-linear with $\Lambda\big((R_{>0}H)[L]\big)=0$ and $\Lambda(Y)=0$ whenever $Y|_{\rm ret}=0$. Then there exists a degree-zero endomorphism $A_\Lambda$ of $H_{D_a}$ such that
\[
   \Lambda(Y)=\int_{z_a} Y[A_\Lambda^{\rm t,int}],\qquad
   \Lambda(Y_d)=\mu_{a,d}(-1)^b b_a(A_\Lambda).
\]
\end{lemma}
\begin{proof}
Set
\[
    [A_\Lambda^{\rm t,int}]=\sum_{h_j=L}\Lambda(P_j)C'_j,
\]
possible by the converse to \eqref{eq:bent}. For $Y\in H[L]$ the coefficients in \eqref{eq:retbasis} are polynomials of degree $L-h_j$: they vanish for $h_j>L$, the terms with $h_j<L$ are killed by $\Lambda$, and $Y$ minus the whole expansion vanishes on returns. This gives the first formula. For $Y_d$ only the terms $h_j=L$ of \eqref{eq:retlift} contribute, and \eqref{eq:seltrace}, whose right side is a scalar, gives the second.
\end{proof}

\subsubsection{Interpolating the logarithms}

\sectionopening{Here we interpolate the logarithms of the line characters while preserving the fixed point restrictions of Section~\ref{sec:tests}.}

We want exact restrictions in the Laurent ring and ordinary first Chern operators after forgetting the action. For each $j$ let $A'_j=\{a_{\epsilon j}:\epsilon\text{ a path}\}$, a finite set, with $a_{\epsilon j}$ as in \eqref{eq:twistedweights}. Choose $M>2L$ with $M\ge|A'_j|$ for every $j$ and put
\[
 \ell_M(X)=\sum_{k'=1}^M\frac{(1-X^{-1})^{k'}}{k'},\qquad
 R_j(X,t)=\sum_{a'\in A'_j}
       \big(a'\ell_M(t)-\ell_M(t^{a'})\big)
             \prod_{\substack{b'\in A'_j\\ b'\ne a'}}
                         \frac{X-t^{b'}}{t^{a'}-t^{b'}}.
\]
For every integer $a'$, $a'\ell_M(t)-\ell_M(t^{a'})=O((t-1)^{M+1})$ at $t=1$, and each $t^{a'}-t^{b'}$ has a simple zero there, so every coefficient of $R_j$ vanishes at $t=1$ to order $\ge M+2-|A'_j|\ge2$. Clearing the remaining Laurent denominators by a common $u(t)$ with $u(1)=1$, the Laurent polynomials
\[
     h'(t)=u(t)\ell_M(t),\qquad
        f_j(X,t)=u(t)\big(\ell_M(X)+R_j(X,t)\big)
\]
satisfy
\begin{equation}\label{eq:interplog}
    h'(1)=0,\qquad f_j(X,1)=\ell_M(X),\qquad
         f_j(t^{a'},t)=a'h'(t)\quad(a'\in A'_j).
\end{equation}
In particular $h'(t)/(t-1)$ is Laurent with value $1$ at $t=1$; the cancellation is entirely in scalars.

Write a homogeneous $Y\in H[j']$ as a polynomial in the step functions $l_j$ and linear forms of $R$ (possible by \eqref{eq:cons} and \eqref{eq:pairwords}, or the squarefree basis in Section~\ref{sec:support}). Substitute
\[
                l_j\mapsto f_j(X'_j,t),\qquad
                 \lambda\in R[1]\mapsto\varphi(\lambda)h'(t)
\]
and apply to $q_a^{-L}[\OO_B]$, $X'_j$ acting as a line twist; call the resulting equivariant class $\mathcal P(Y)$. Its restrictions are
\begin{equation}\label{eq:interpvalue}
       \mathcal P(Y)|_\epsilon
          =q_a^{-L}h'(t)^{j'}\varphi(Y_\epsilon).
\end{equation}
By \eqref{eq:Krestrict} it is independent of the presentation. The factor $q_a^{-L}$ is the inverse degree of $d'$: in its affine power charts the monomials in the first $L$ variables with exponents $<q_a$ form a free basis over the target ring.

\begin{theorem}\label{thm:profile}
In $K_a$ set $x_{a,d}=\mathcal P(Y_d)|_{\mathcal U_a}$. For every Euler pairing $\delta_y$ there is an endomorphism $A_y$ of degree zero on $H_{D_a}$ such that
\begin{align}
        L_a x_{a,d}&=T_a^d x_{a,d},&
     \sum_d x_{a,d}&=\mathcal P(C_a)|_{\mathcal U_a},\label{eq:coneprofile}\\
   \delta_y x_{a,d}&=\mu_{a,d}\psi_a(y),&
                    \psi_a(y)&=(-1)^b b_a(A_y).\label{eq:coneprobe}
\end{align}
On side zero the retracing class of the first half has $\psi_0=(-1)^{b+L}$. The class $\mathcal P(C_a)$ is a combination of equivariant sheaves supported on $S$, and after forgetting the action it is the dimension-$L$ class of $V_a$ in \eqref{eq:purecycle} with absolute Frobenius pullback on $B$.
\end{theorem}

\begin{proof}
For \eqref{eq:coneprofile} it suffices by \eqref{eq:Krestrict} to check restrictions to returns. There $\varphi(Y_d)=\varphi([E_d X_a])$ by \eqref{eq:retlift}, so only $\lambda_a$-weight $-d$ contributes (Section~\ref{sec:finitelines}), which gives the first identity by \eqref{eq:interpvalue}; summing the selectors gives the second. The functional
\[
          \Lambda_y(Y)=\delta_y\big(\mathcal P(Y)|_{\mathcal U_a}\big)
                                         \qquad(Y\in H[L])
\]
kills classes zero on returns by detection, and positive base multiples by \eqref{eq:interplog}, as $\delta_y$ forgets characters; Lemma~\ref{lem:tested} with $A_y=A_{\Lambda_y}$ gives \eqref{eq:coneprobe}. The class $\mathcal P(C_a)$ has a representative supported on $S$. Indeed by \eqref{eq:bent} the entry of $C_a=[X_a]$ at the path $(\eta,\epsilon^*)$ of $z_a$ is $(X_a)_{\eta\epsilon}p_\epsilon$, which vanishes unless $x_\eta=x_\epsilon$ because maps of lattices preserve endpoints. As the endpoint of $(\eta,\epsilon^*)$ is $x_\eta x_\epsilon^{-1}$, $C_a$ is supported on returns; so $(C_a)_\pi=0$ and $\mathcal P(C_a)|_\pi=0$ by \eqref{eq:interpvalue} at every nonreturn $\pi$. Hence, by the last paragraph before the Euler pairings (Section~\ref{sec:tests}), $\mathcal P(C_a)$ is a combination of $N$-closures of returns, which lie in $S$ by \eqref{eq:opencells}.

\paragraph{Ordinary class and normalization.}
Set $\overline H=H/R_{>0}H$ and write $\iota(Y)$ for the result of forgetting equivariance in $q_a^L\mathcal P(Y)$. By \eqref{eq:interplog} and nilpotence by dimension (Section~\ref{sec:cycleswithcoeff}; for ordinary coherent classes with specified support use \eqref{eq:leadingG} without coefficients or transport), $\iota$ is substitution of the ordinary logarithms $c(X'_j)$ on $[\OO_B]$ with base variables set to $0$. So $\iota$ factors through $\overline H$, products going to products of commuting twist operators, and under pullback by absolute $Q$-power Frobenius $\iota(\overline H[j'])$ has eigenvalue $Q^{j'}$, since $[\OO_B]$ is fixed and the logarithms scale by $Q$.

By the squarefree basis, $Y_*=\prod_{j=1}^m l_j$ generates the top degree of $\overline H$; its only nonzero component is at the all-selected path $o_*$. Put $b_j'=b_{o_*j}$. The point class at $o_*$ restricts there to $\prod_j(1-t^{-b_j'})$ (coordinate Koszul resolution), so on $B$, by detection,
\[
 \left(\prod_{j=1}^m\frac{1-t^{-b_j'}}{t-1}\right)q_a^L\mathcal P(Y_*)
     =\left(\frac{h'(t)}{t-1}\right)^m
                     \left(\prod_{j=1}^m a_{o_*j}\right)[\OO_{o_*}] .
\]

All coefficients are Laurent; at $t=1$ the left product is $\prod b'_j$, and $\prod a_{o_*j}=q_a^L\prod b'_j$ by \eqref{eq:twistedweights}. As $\int_{z_a}Y_*=(-1)^m=1$, for homogeneous products of total degree $m$
\begin{equation}\label{eq:ordinaryint}
             \chi_B(\iota(YZ))=q_a^L\int_{z_a} YZ .
\end{equation}
The integration pairing is perfect modulo $R_{>0}$, being perfect over $R$. If $0\ne\bar Y\in\overline H$ had $\iota(\bar Y)=0$, pair with a line polynomial of complementary degree pairing nontrivially with its lowest nonzero part; higher terms vanish by dimension, contradicting \eqref{eq:ordinaryint}. With Proposition~\ref{prop:Ktest} this gives $\overline H\simeq G_0(B)$.

For a cycle $Z$ on $B$ let $\operatorname{pure}_B(Z)$ be the ordinary class of the pullback convention of \eqref{eq:purecycle}, without coefficients, on any closed support containing $Z$; by the proof of \eqref{eq:weightedChow} it is defined modulo rational equivalence on the support, compatibly with enlargement. As $m=2L$, a dimension-$L$ cycle has eigenvalue $Q^L$. For such $Z$ and $P$ homogeneous of degree $L$ in the step lines
\begin{equation}\label{eq:intpure}
 \chi_B\big(P(c(X'_1),\ldots,c(X'_m))\operatorname{pure}_B(Z)\big)
                                  =\deg_{d'_* Z}P .
\end{equation}
Indeed each first Chern cut is represented by its logarithm by \eqref{eq:divcoef}, each point has Euler characteristic $1$, and the cuts move to the target by the projection formula for $d'$.

For $V_a$ of Section~\ref{sec:openlines}, pushed into $B$ from $S$, the right side is $\int_{z_a}C_a P(l)$ by the moment formula \eqref{eq:insertmom} at $h=0,J=1$ and even length (from Corollary~\ref{cor:repmap}, without \eqref{eq:insertedrel}), which is the same pairing on $q_a^{-L}\iota(C_a)$ by \eqref{eq:ordinaryint}. By the distinct eigenvalues both classes lie in the degree-$L$ part under $\iota$, which these pairings detect by perfection. So the classes agree on $B$, and by Proposition~\ref{prop:Ktest} already with support on $S$.

\paragraph{The retracing class.}
For side zero let $y$ be the structure sheaf of the copy of $P_D$ in $B=P_{D D^*}$ obtained by following the first gallery by its exact reverse, a closed section over the first half contained in $S$. Pairing a line polynomial with $y$ restricts its lines there (its terms are locally free), and in additive notation the second list of lines becomes the negative of the first in reverse order, by \eqref{eq:edgeline} and the definition of the normalized step line. So on the first tower the polynomial for $Y\in H[L]$ is the restriction to tuples $(\epsilon,\epsilon^*)$: in a retracing tuple each selected reverse edge has root the negative of the original wall, and both stay entries are $0$.

On the half tower a homogeneous top polynomial in the ordinary logarithms has Euler characteristic $(-1)^L$ times its integral, by the all-selected calculation with $q=1$ in length $L$, where the top squarefree product has integral $(-1)^L$ (alternatively, cut the fundamental class successively by \eqref{eq:divcoef} and apply the top degree formula of Section~\ref{sec:support}). Hence
\[
      \Lambda_y(Y)=(-1)^L\sum_\epsilon
                    \frac{Y_{\epsilon,\epsilon^*}}{e_\epsilon}
               =(-1)^L\int_{D D^*} Y[1_{H_D}].
\]
So $A_y=(-1)^L1_{H_D}$ is admissible, giving the claimed value; $\psi_0(y)$ does not depend on the choice of $A_y$, as some mass is nonzero by \eqref{eq:momentprojector}.
\end{proof}

\begin{corollary}\label{cor:testopposite}
For any dimension-$L$ cycle $Z$ on $B$ the ordinary pairing of $\operatorname{pure}_B(Z)$ with $y$ equals
\[
               \deg_{d'_* Z}\overline{[A_y^{\rm t,int}]} .
\]
The bar denotes any homogeneous line polynomial for that class with the base variables set to zero. Cycles supported off $\mathcal U_a$ give $0$.
\end{corollary}
\begin{proof}
Write $\operatorname{pure}_B(Z)=q_a^{-L}\iota(Y)$ with $Y$ homogeneous of degree $L$, using the eigenvalue and the isomorphism in the proof. The pairing is $\Lambda_y(Y)=\int_{z_a}Y[A_y^{\rm t,int}]$. By \eqref{eq:ordinaryint} this equals the left side of \eqref{eq:intpure} with $P$ any of the indicated presentations. The last assertion follows by disjointness in \eqref{eq:eulertest} and preservation of support by the projectors.
\end{proof}

This proves (G3) on these local spaces for the twists of Section~\ref{sec:moment} and the subsequent cone calculation, with the scalar of the pairing independent of the spectral parameter. For (G4) one must identify the specializations in the two charts of one global family and compute the pairings of the opposite cycle; the corollary gives the formula even when this cycle is not supported on the receiving core.

\subsection{The trace from the opposite chamber}\label{sec:opptrace}

\sectionopening{In this subsection, we compute the contribution from the opposite chamber to the Euler characteristics of Section~\ref{sec:rankprofile}.}

We reduce the opposite-side calculation of (G4) to three properties of cycles on one longer gallery. Two orders must be tracked: a pairing of $X_a$ uses the trace of the projector on side $\bar a$, in which the relative position from the receiving to the sending chamber occurs inverted.

\subsubsection{A trace for each endpoint}

\sectionopening{Here we calculate the trace on the image of the lattice of Section~\ref{sec:words} in the coordinates with a given endpoint.}

For $u\in W_a$ and any word $E$ of length $n$ project $H_E$ onto the coordinates indexed by paths ending at $u$ and take its image, with the left polynomial structure. This image is free with basis the restrictions of homogeneous columns $P_j^u$. For this use the triangular construction of Lemma~\ref{lem:tri} on $E^*$ in right coordinates, now with
\[
       \mathcal P=\{\gamma:u^{-1}\gamma>0\},\qquad
                         h(x)=\ell(xu).
\]
Indeed the arrows $x\to xs_\gamma$ become the arrows $xu\to(xu)s_{u^{-1}\gamma}$ of the positive order, so every pair differing by a reflection stays comparable; for the pair $x,sx$ the earlier is $x$ iff $(xu)^{-1}a_s>0$; and in the induction by a letter on the left, away from that pair an arrow and its left translate have the same direction, as only $a_s$ changes sign. So the pair heights still work and the denominator elimination is unchanged. The earliest possible endpoint is $u^{-1}$; applying $\mathcal R$ gives left columns on $E$ with $u$ earliest, the others vanish at $u$, and triangularity gives freeness. If $u$ is not an endpoint the module is $0$. As in \eqref{eq:retbasis} the dual columns $C_j^u$ under $\int_E$ for these indices are supported at $u$. Put $h_j^u=\deg P_j^u$, so $\deg C_j^u=n-h_j^u$.

Every word map preserves endpoint blocks, hence induces maps on these images and on their reductions modulo $R_{>0}$. For a degree-zero endomorphism $A$ of $H_E$ define
\begin{equation}\label{eq:poschar}
 \operatorname{ch}_{Q,u}(A)=\sum_j Q^{h_j^u}
                         \int_E C_j^u(A P_j^u).
\end{equation}
We check \eqref{eq:rotate} for maps between different words. Let $M_E^u$ be the above image of $H_E$ reduced modulo $R_{>0}$; $\delta\in R_{>0}$ acts by zero, so for a specialized word map an affine lift (Proposition~\ref{prop:liftword}) induces a map below independent of the lift. As $C_j^u$ is supported at $u$, $\int_EC_j^uY$ depends only on the coordinates of $Y$ at paths ending at $u$ and is the $P_j^u$-coefficient. By freeness, $M_E^u$ is a finite-dimensional graded vector space with basis the classes of the $P_j^u$, in degrees $h_j^u$. A homogeneous map $A:H_E\to H_{E'}$ of degree $i$ is a matrix preserving endpoints and commuting with the left polynomial action, so it induces $\bar A:M_E^u\to M_{E'}^u$ raising degrees by $i$. Write $\operatorname{tr}_Q(X)=\sum_dQ^d\operatorname{tr}(X|_{M[d]})$ for a degree-zero endomorphism $X$; then $\operatorname{ch}_{Q,u}(A)=\operatorname{tr}_Q(\bar A)$ by the formula above. For $A$ of degree $i$ from $E$ to $E'$ and $B$ of degree $-i$ back, $\overline{AB}=\bar A\bar B$, and on $M_{E'}^u[d]$ it is $\bar A_{d-i}\bar B_d$, where $\bar B_d:M_{E'}^u[d]\to M_E^u[d-i]$ and $\bar A_{d-i}:M_E^u[d-i]\to M_{E'}^u[d]$. Cyclicity of the ordinary trace gives
\[
 \operatorname{tr}_Q(\overline{AB})=\sum_dQ^d\operatorname{tr}(\bar B_d\bar A_{d-i})
   =Q^i\sum_{d'}Q^{d'}\operatorname{tr}\big((\overline{BA})|_{M_E^u[d']}\big)
   =Q^i\operatorname{tr}_Q(\overline{BA}).
\]
This is \eqref{eq:rotate}. Since $\operatorname{ch}_{Q,u}$ factors through reduction modulo $\delta$, it is also a trace on the specialized words, as Corollary~\ref{cor:twoconst} requires.

\begin{lemma}\label{lem:posoperator}
For the chamber operators of Section~\ref{sec:panel} and a spherical eigenvector $f$ at $\eta$,
\[
 \sum_{v\in\mathcal C}\operatorname{ch}_{Q,\operatorname{pos}(c,v)^{-1}}(X_a)
                  f(v)=z_a(\eta) f(c),\qquad
      z_0(\eta)=\alpha\chi_U(\eta),\quad
      z_1(\eta)=\beta\chi_U(\eta^{-1})
\]
with the constants of \eqref{eq:twoconst}. Here $z_a(\eta)$ denotes a scalar, distinct from the word $z_a$.
\end{lemma}
\begin{proof}
Consider the identity of $E=s_1\cdots s_n$. A path in $E$ with product $u$ and initial segments $x_j=s_1^{\epsilon_1}\cdots s_j^{\epsilon_j}$ contributes
\[
                 Q^{\#\{j:u^{-1}x_j a_{s_j}<0\}} .
\]
Indeed in the right-coordinate construction on the reverse word, at the stage adjoining $s_j$ on the left the new index $x_j^{-1}$ contributes $1$ to the degree iff it is later than $s_j x_j^{-1}$, which is the displayed sign criterion. Traversing the path backwards (with the $\epsilon_j$ in reversed order), the endpoint is $u^{-1}$ and just before step $s_j$ the initial segment is $u^{-1}x_j$; so the exponent counts right descents before the steps of this reversed path, stays included.

The sum counts galleries of type $E^*$ from $c$ to a fixed chamber $v$ with $\operatorname{pos}(c,v)=u^{-1}$: in the final $s$-panel through $v$ the shorter of $x,xs$ occurs once and the longer $Q$ times, and $\ell(xs)<\ell(x)\Leftrightarrow xa_s<0$, so the preceding position $x$ has multiplicity $Q^{\one_{xa_s<0}}$. Induction from the empty word (delta at $c$) proves the count. Hence the kernel for the identity of $E$ acts by $B_{E^*}$, all sums being finite by the panel cardinalities. Apply the common expansion of Corollary~\ref{cor:twoconst} to the ordinary traces \eqref{eq:poschar} for all $u$. Its coefficients $c^{(a)}$ do not depend on the trace, so they are the same for every $u$, and the sum over $v$ is finite since only finitely many $u$ are endpoints of the words in $c^{(a)}$ and each position contains finitely many chambers. Their combined operator is $C_B(c^{(a)})$ and has the claimed scalar.
\end{proof}

\subsubsection{Localization with a prescribed closed support}\label{sec:localdegrees}

\sectionopening{Here we recover the local degree formula of Section~\ref{sec:support} for cycles on an arbitrary invariant closed subset.}

We need the converse of the supported moment construction for an arbitrary stable closed set. Let $P_v$ be an ordinary tower of length $m'$ with the full torus $\widetilde T$ of Section~\ref{sec:galleries}, and $K'=\operatorname{Frac}R$.

\begin{lemma}\label{lem:loccycle}
Let $Z$ be a complex $d$-cycle in a closed $\widetilde T$-stable subset $Y\subset P_v$. There exist $\mu_\epsilon\in K'$, with $\mu_\epsilon=0$ for $\epsilon\notin Y$, such that for every polynomial $P$ in the step lines
\begin{equation}\label{eq:locsum}
  \sum_\epsilon\mu_\epsilon P(l_v(\epsilon))\in R,\qquad
 \deg_Z P=\left.\sum_\epsilon\mu_\epsilon P(l_v(\epsilon))\right|_0 .
\end{equation}
Here $\deg_Z$ is the degree of the dimension-matching part; $Z$ need not be invariant.
\end{lemma}

\begin{proof}
Let $Z$ be integral. We replace it by a torus-stable scheme $Z_*\subseteq Y$ with the same Euler characteristic for every tensor product of powers of the step lines. For a coordinate subgroup of $\widetilde T$ take the scheme closure in $P_v\times\mathbb P^1$ of the family $(zZ,z)$, $z\in\mathbb G_m$. By definition of its ideal its structure sheaf embeds into the direct image of that of the open family, so multiplication by a nonzero linear form on $\mathbb P^1$ is injective from the twist by $-1$ (as on the open family, a product), with cokernel the structure sheaf of the fibre at its zero. Twisting by any line from $P_v$ and taking Euler characteristics, the fibres at $0$ and $1$ give equal values, and the fibre at $0$ is invariant under the subgroup (simultaneous scaling on both factors). Invariance under earlier subgroups persists by commutativity, supports stay in $Y$, and nonreduced fibres are allowed; iterating over a basis of coordinate subgroups gives $Z_*$.

Over the group algebra $\C[X\oplus\Z\delta]$ use the equivariant class of $\OO_{Z_*}$ on $P_v$. The proof of \eqref{eq:Krestrict} works for this torus. The charts are linear by \eqref{eq:gallerydata}, the embedding by the flag coordinates is equivariant, and on each cell taking the $\xi$-degree with a suitable sign gives the positive grading in the free resolution argument, choosing lifts in the full character grading.

Write $a_\epsilon$ for the restriction and $b_{\epsilon j}$ for the full tangent characters here. With $e^\lambda$ denoting a character monomial, put
\[
                R_\epsilon=\frac{a_\epsilon}
                               {\prod_j(1-e^{-b_{\epsilon j}})} .
\]
Over the fraction field of the group algebra the class is $\sum_\epsilon R_\epsilon[\OO_\epsilon]$ (restrictions and the Koszul formula for point classes), with $R_\epsilon=0$ off $Y$. Hence the equivariant Euler characteristic after a Laurent polynomial of line twists is $\sum_\epsilon R_\epsilon$ times that polynomial in the fibre characters. This is a Laurent polynomial in the torus variables, being the character of an alternating sum of finite-dimensional algebraic representations: on invariant affine opens and their intersections the \v Cech calculation uses sums of character spaces preserved by the differentials.

Substitute $e^\lambda=\exp(r\lambda)$ in $K'((r))$; since all tangent characters are nonzero, the denominators have total order $m'$. Put $\mu_\epsilon=[r^{-d}]R_\epsilon$ after this substitution. For $P$ homogeneous of degree $f$ apply the Euler formula to $P$ of the truncated logarithms $\ell_M$ of the step lines, $M>m'$. Since
\[
    \ell_M(\exp(r\lambda))=r\lambda+O(r^{M+1}),
\]
the coefficient of $r^{f-d}$ on the fixed-point side is exactly $\sum\mu_\epsilon P(l_v(\epsilon))$.

The errors have order $\ge f+M-m'>f-d$. On the Laurent side this coefficient is $0$ if $f<d$, homogeneous of degree $f-d$ in $R$ if $f>d$, and the ordinary Euler characteristic of the line polynomial if $f=d$; only the last survives at $0$. By construction it equals the one for $Z$, which is $\deg_Z P$, since the top product of the logarithms kills classes of smaller support dimension, so one may pass to the pure class and apply \eqref{eq:divcoef}. Linearity in $Z$ concludes.
\end{proof}

\subsubsection{The two supports and the rotation}

\sectionopening{Here we compare the two supports under the cyclic change of order in Section~\ref{sec:placed}.}

Use $a$ for the receiving side. Write
\[
   E=D_{\bar a},\quad D'=D_a=E^*,\qquad
         w_0'=D'E=z_a,\qquad w_1'=E D'=z_{\bar a}.
\]
The primes distinguish these local words from the order of Section~\ref{sec:twoorders}; their towers are $B,B'$, with partial Frobenius maps $d',d''$. Keep a fixed representative of the sending cycle $V_{\bar a}$ of Section~\ref{sec:openlines}. Let $y_0$ be the relative position of a sending chamber from a receiving chamber and $\dot y_0 o$ the corresponding fixed chamber in the apartment. Write $c_j$ for the chamber after step $j$ in $P_{w_0'w_0'}$.

\begin{proposition}\label{prop:rottrace}
Let $Z$ be an $L$-cycle on $B$. Suppose there are $L$-cycles $\alpha',\beta'$ on $P_{w_0'w_0'}$ satisfying the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Both are supported where $c_{3L}=\dot y_0 o$. For $\alpha'$ also $c_{2L}=o$, and for $\beta'$ the endpoint is outside the negative chart $\vartheta\ne0$.
\item On $c_{2L}=o$ the map forgetting the first $2L$ steps takes $\alpha'$ by proper pushforward to $d'_* Z$, or gives the same degrees in the last $2L$ step lines.
\item Given a polynomial $P$ of the lines of $w_1'$, let $\operatorname{rot}_Q P$ assign its first $L$ arguments to $Q$ times the lines of the fourth block of $w_0'w_0'$ and its last $L$ arguments to the lines of the third block, both in their original order. Then
\begin{equation}\label{eq:rotdeg}
   \deg_{\alpha'+\beta'}(\operatorname{rot}_Q P)
                  =q_a^L\deg_{d''_* V_{\bar a}} P.
\end{equation}
\end{enumerate}
For any Euler pairing $\delta_y$ of Section~\ref{sec:tests}, the ordinary pairing of $\operatorname{pure}_B(Z)$ with $y$ equals
\begin{equation}\label{eq:oppvalue}
    q_{\bar a}^{-L}\operatorname{ch}_{Q,y_0^{-1}}
                       (X_{\bar a} A_y^\vee).
\end{equation}
\end{proposition}
\begin{proof}
Write $u=y_0^{-1}$, $C=A_y^\vee$ on $H_E$, $X=X_{\bar a}$. Lemma~\ref{lem:loccycle} applied to $\alpha',\beta'$ in the closed supports of (i), which are torus-stable (the specified chambers are fixed and the negative chart is defined by a weight section), gives coefficients $\mu,\nu$. Write paths as $(i,j^*,k')$ with $i$ on $w_0'$ and $j,k'$ on $E$. The support conditions imply
\[
\begin{array}{ll}
 x_i x_j^{-1}=y_0 &\text{for both lists},\\
 x_i=1,\quad x_j=u &\text{for }\mu,\\
 x_{k'}\ne u &\text{for }\nu .
\end{array}
\]
In particular for $\nu$ a fixed path with total endpoint $1$ is excluded.

On both supports the negatives of the third-block line values, in reversed order, equal $y_0 l_E(j)$, and the fourth block gives $y_0 l_E(k')$: for a chosen step the wall in the reverse path is the negative of the original wall acted on by the inverse endpoint, the stays give $0$, and the initial segment in the third block supplies $x_i$, with $x_i x_j^{-1}=y_0$. The same negative reversal in the second block of the sending word extracts the ordinary column path lines on a return.

For homogeneous $v,z'\in H_E$ it follows that
\begin{equation}\label{eq:longmom}
 \left.\sum_{i,j,k'} y_0^{-1}\big((\mu+\nu)_{i,j,k'}\big)
                   v_j z'_{k'}\right|_0
    =q_a^L Q^{-\deg z'}
                     \left.\int_E z'\,(Xv)\right|_0 .
\end{equation}
For pure line monomials apply (iii) with $z'$ on the first $E$ and $v$ on the negative-reversed second half of the sending word, and on the sending side the moment formula \eqref{eq:insertmom} at $h=0,J=1$ from Corollary~\ref{cor:repmap}; (iii) concerns the entire sum representing $V_{\bar a}$, which is summed first, since individual components need not have the moments of the projector. This gives integration against $[X]$ in even length, hence the right side by \eqref{eq:bent}; on the receiving side only $z'$ acquires the factor $Q^{\deg z'}$. Applying $y_0^{-1}$ to the polynomial sum preserves evaluation at $0$. With base coefficients, terms with a positive-degree base factor give $0$ on both sides, by polynomiality of the sum for each line monomial and each list of coefficients on the left, and of the integral on the right. Thus \eqref{eq:longmom} holds without evaluating any individual fraction at a pole.

Substitute $v=C P_l^u$ (of degree $h_l^u$, also when its image vanishes) and $z'=C_l^u$, and sum over $l$. The $\nu$-terms vanish by the support of the dual columns. For the $\mu$-terms $x_j=u$, so
\[
              \sum_l (C P_l^u)_j (C_l^u)_{k'}=C_{jk'} e_{k'} .
\]
Indeed expand the coordinate vector at $k'$ by the endpoint version of \eqref{eq:retbasis}, apply $C$ and take the $j$th coordinate, endpoints being preserved. On the right the sum is $q_a^L Q^{-L}\operatorname{ch}_{Q,u}(XC)$ by \eqref{eq:poschar}. On the left apply $y_0$ back:
\[
          y_0(C_{jk'}e_{k'})=[A_y^{\rm t,int}]_{j^*,k'}.
\]
Both sides vanish for different endpoints; otherwise $x_j=x_{k'}=u$, $C_{jk'}=u((A_y^{\rm t,int})_{j^*,(k')^*})$ and $y_0 e_{k'}=p_{(k')^*}$ by reversal. As $x_i=1$ on this support, the suffix $w_0'$ has its ordinary line values, so by Lemma~\ref{lem:loccycle} and the same base coefficient argument the left side is the degree on $\alpha'$ of $\overline{[A_y^{\rm t,int}]}$ on this suffix, which is the required pairing by (ii) and Corollary~\ref{cor:testopposite}. Finally $q_a^L Q^{-L}=q_{\bar a}^{-L}$.
\end{proof}

\subsubsection{Summation with transport}

\sectionopening{Here we sum the local traces with the coefficient transport of Section~\ref{sec:placed}.}

At a receiving chamber $c=g\mathcal I$ let the opposite restriction be computed by summing the ordinary pairings of cycles $Z=Z_{c,v}$ against $y$, with coefficients $f(v)$ for chambers $v$ reached from $c$ by a gallery of type $D_a$. Suppose each pair satisfies Proposition~\ref{prop:rottrace} with $y_0=\operatorname{pos}(c,v)$ and that there are no other contributions.

With the coefficient transported as in \eqref{eq:chartlabels} this is independent of the orbit representatives: by \eqref{eq:separation} a given representative has at most one contributing translate, and for $v=\gamma g'\mathcal I$, $g'\in\mathcal R$, its coefficient in the receiving trivialization is $\rho(\gamma)f(g'\mathcal I)=f(v)$. Conversely a nonzero kernel \eqref{eq:oppvalue} requires $y_0^{-1}$ to be an endpoint in $E$, so that the subexpression rule gives a gallery of type $D_a$ to $v$.

By cyclicity and idempotence, in each graded trace in \eqref{eq:oppvalue} we may replace $X_{\bar a} A_y^\vee$ by $X_{\bar a} A_y^\vee X_{\bar a}$. Since $X_1=X_0^\vee$ (Theorem~\ref{thm:primitive}) and $X_0=X_0^{\vee\vee}=X_1^\vee$, we have $X_{\bar a}=X_a^\vee$ for both $a$, so
\[
  X_{\bar a}A_y^\vee X_{\bar a}=(X_aA_yX_a)^\vee=b_a(A_y)X_{\bar a},
\]
with $b_a(A_y)$ the scalar of the degree-zero part of Theorem~\ref{thm:primitive}. By Lemma~\ref{lem:posoperator} and \eqref{eq:coneprobe} the pairing of the sum is
\begin{equation}\label{eq:bopposite}
      b_a'\psi_a(y) f(c),\qquad
 b_a'=(-1)^b q_{\bar a}^{-L}z_{\bar a}(\eta),\qquad
 b_0'b_1'=\frac{\alpha\beta}{Q^L}|\chi_U(\eta)|^2.
\end{equation}
The last equality uses the adjoint property on the spectrum from Section~\ref{sec:omit}. These are the proposed $b_i$ of (G4); as $\alpha\beta/Q^L\ge1$, a lower bound on $|\chi_U(\eta)|^2$ as in the interval argument bounds $b_0'b_1'$ from below. The calculation presupposes, and does not construct, a common specialization for all pairings with the three geometric comparisons for its cycles.

\section{Local families and intersection numbers}

\subsection{A smooth local family at a single chamber}\label{sec:localfamily}

\sectionopening{In this subsection, we construct a smooth local family in which to compare the restrictions of Section~\ref{sec:opptrace} at one chamber.}

We give a finite construction that supplies the comparisons in Proposition~\ref{prop:rottrace} and the resulting relations through (G5). A separate smooth neighbourhood at each site suffices; these are glued along the \emph{support} of the ordinary classes. Intersection arguments through the entire support need more care, since the glued object can be singular.

\subsubsection{Solving a truncated matrix equation}

\sectionopening{Here we solve the truncated matrix equation defining the local family over the support of Section~\ref{sec:projectivesupport}.}

Use $Z,P,q_j$ from Sections~\ref{sec:projectivesupport} and \ref{sec:finitelines}. Fix a site $c=(a,g)$ with $a=0,1$ and $g\in\mathcal R$. Keep $B,S,\mathcal U_a$ from Section~\ref{sec:tests}. Write $C_c\subset Z$ for the reduced fibre at the chamber $g$ in position $r_a$, identified with $S$ by $\psi_{a,g}$ of \eqref{eq:coremap}. For $m'=(m_1,m_2)\in\mathcal U_a$, with $m_1,m_2$ its first and second halves, put $p_0(m')$ equal to the negative representative of the terminal chamber.

Write $\sigma=\mathfrak F$ for coefficient $Q$-power on loops and $\sigma_b$ for the analogous operation for a power $b$ of $p$, including $\sigma_1=1$. These operations fix the loop variable. On ordinary galleries let $T_z$ denote the action of $\xi$ on points. On matrices this is the simultaneous conjugation and rotation acting on the coefficient in entry $\lambda,\beta$ of loop degree $j$ with weight $\xi(\lambda-\beta+j\delta)$. It gives the same action on chambers, since the extra right torus factor stabilizes $o$. On $B$ the action is
\[
   T_z^B(m')=(T_z m_1,T_{z^{q_a}}m_2),\qquad
    d' T_z^B=T_{z^{q_a}}d',\qquad \sigma_b T_z=T_{z^b}\sigma_b .
\]
By the negative trivialization description, every possibly nonzero coefficient of $p_0-1$ has strictly positive weight on ordinary matrices. Hence $T_{v^{q_a}}p_0$ is regular at $v=0$, where it equals $1$.

At the rational chamber in $P$ choose a small open $P^\circ$ in its negative chart such that $Z^\circ=q_{r_a}^{-1}P^\circ$ lies in the list chart at $g$. Require also that each other chamber lie in the single-chamber chart in the same trivialization on $Z^\circ$. These conditions hold on an open about the fibre by Section~\ref{sec:finitelines}, so may be imposed by shrinking using properness of $q_{r_a}$.

Let $h$ be the negative representative of this chamber in the chosen coordinates, so $z_{r_a}=h o$ on $Z^\circ$, writing $z$ for the list there. Fix an integer $M'$ with $M'>\deg_u h,\ \deg_u h^{-1},\ \deg_u p_0,\ \deg_u p_0^{-1}$, where $u=t^{-1}$; it exists by the finite intervals and the trivialization construction on a finite cover.

Let $\mathbb V$ be the affine space of all square matrices of the given size over $k[u]/u^{M'+1}$. The map $h:P^\circ\to\mathbb V$ is a locally closed immersion: its coefficients recover the polynomial matrix, and on matrices satisfying the group equations and inverse degree bounds, multiplying the reference lattices recovers the flag in a sufficiently large fixed interval, by the moving-cutoff calculation.

Explicitly, impose the closed equations of membership in the group as polynomial loops, the negative constant term condition and the (closed) bounds on inverse degree, the polynomial inverse being the adjugate. These equations hold for the representative, and the map to flags on this locus composed with $h$ is the original flag immersion.

Taking the graph over this immersion gives an immersion of $P^\circ$ into the coefficient locus since the latter is separated over the flags. Enlarging the flag interval only adds fixed subspaces. Choose an open $O\subset\mathbb V$ in which the image is closed; then $1\in O$ and $Z^\circ$ is projective over $O$.

We use \emph{all} matrix variables, imposing the group equations only on the prescribed ordinary support. Define in $\mathcal U_a\times O\times\A^1$ the family
\begin{equation}\label{eq:localLangmatrix}
       H_0=(\sigma H_0)\,T_{v^{q_a}}p_0(m')
                                          \pmod {u^{M'+1}}.
\end{equation}
At $v=0$ delete the locus $\{H_0\ne1\}$; it is closed, since at $v=0$ the solutions form the finite reduced set of $\F_Q$-matrices in $O$, independent of $m'$. Write $\mathfrak S_c$ for the remaining family and $\mathcal S_c$ for its fibre at $v=1$; its fibre at $v=0$ is $\mathcal U_a$.

\begin{lemma}\label{lem:smoothsite}
The family is smooth over $\A^1$, with relative dimension $2L$. Before the two open restrictions on the matrix and the zero fibre, it is finite and étale over $\mathcal U_a\times\A^1$. Away from $v=0$ it is $\mathcal S_c\times\mathbb G_m$ in coordinates $(T_v^B m',H_0,v)$. The action
\[
               r\cdot(m',H_0,v)=(T_r^B m',H_0,r^{-1}v)
\]
is regular, and in these ordinary coordinates fixes the first two entries.
\end{lemma}
\begin{proof}
Multiplying by the inverse of the last matrix in \eqref{eq:localLangmatrix} gives equations
\[
                          X_i^Q=P_i(X)
\]
for all the entries of all coefficients of $H_0$, with $P_i$ linear over an affine base chart. The monomials $\prod_iX_i^{e_i}$ with all $e_i<Q$ form a free basis. Indeed, reduction lowers total degree, and the normal form of a monomial is unique by induction on total degree: if two variables permit reduction, the monomial is $X_i^QX_j^QM$, and reducing either one and then the other gives $P_iP_jM$, while induction handles the smaller degrees. Thus the normal form kills every monomial multiple of every relation and fixes the basis monomials, whence finite freeness.

Let $J$ be a square-zero ideal, and fix a solution modulo $J$ and a lift of the base point. For arbitrary lifts $\widetilde H_0$ of the entries, the right side $(\sigma\widetilde H_0)\,T_{v^{q_a}}p_0(m')$ of \eqref{eq:localLangmatrix} is independent of the lifts, since $\sigma(J)=0$; it reduces to the given solution, hence is the unique lifted solution. This is infinitesimal étaleness for these finitely presented algebras.

Equivalently, the Jacobian of \eqref{eq:localLangmatrix} in all matrix variables is the identity. Hence the projection on the open locus is étale, and smoothness follows since $\mathcal U_a$ has charts open in affine spaces. In particular the differentials are pulled back from the base, and the completed local ring at a closed point is a power series ring in the base parameters (also by successive unique lifts modulo all powers of the maximal ideal). Finally $p_0(T_v^B m')=T_{v^{q_a}}p_0(m')$ by uniqueness of the negative trivialization. This gives both the product and the action.
\end{proof}

There is a closed embedding
\begin{equation}\label{eq:siteembed}
 \begin{split}
     j_c: Z^\circ&\longrightarrow\mathcal S_c,\qquad H_0=h\bmod u^{M'+1},\\
     b_j&=h^{-1} z_{r_a+j},\qquad l_j=(\sigma h)^{-1} z_j .
 \end{split}
\end{equation}
For $r_a=2L$, $b=(b_0)$ and $l=(m_1,m_2)$; for $r_a=L$, $(b,l)=(m_1,m_2)$. Indeed, before truncation, $b_0=o$, $l_0=\sigma b_{2L-r_a}$ and $p_0=(\sigma h)^{-1}h$; so $j_c$ is a morphism by the gallery trivialization construction.

Recover the entire list as $((\sigma h)l,h b)$ after imposing the closed condition $H_0\in h(P^\circ)$, using the recovered polynomial $h$. One may first impose the equality $p_0=(\sigma h)^{-1}h$ of full polynomials. The two formulas are inverse on the locally closed locus where the recovered list lies in $Z^\circ$ with this marked flag, so $j_c$ is an immersion.

It is proper (projectivity over $O$, separatedness of the target over $O$), hence closed. On $\mathcal S_c$,
\[
   \{H_0=1\}=S_{r_a}\ \text{as schemes},\qquad S_{r_a,\mathrm{red}}=S,\qquad j_c|_{C_c}=\psi_{a,g}^{-1},
\]
the first since, by the choice of $M'$, the truncated equality $p_0=1$ is the full equality. In the smooth ambient space the formal neighbourhood of $\{H_0=1\}$ identifies with that of the scheme core in $\mathcal U_a$.

In fact, for an ideal $J$ with $J^{Q^n}=0$ and $p_0\equiv1\bmod J$, the solution of \eqref{eq:localLangmatrix} at $v=1$ with $H_0\equiv1\bmod J$ is the product \eqref{eq:shortLang} taken modulo $u^{M'+1}$, compatibly with quotients. This places no dimension requirement on $Z$.

\subsubsection{Lines and a correction to the dimension grading}\label{sec:localgrade}

\sectionopening{Here we compute how the two lines of Section~\ref{sec:finitelines} change the dimension grading in the local family.}

For the two positions use the lines $F_a$ of \eqref{eq:sharpnew} restricted to $Z$, namely $q_{r_a}^*\mathcal D_P^{Qc}$ with the integer $c$ of that equation. Below $c$ as a site will be clear from its use as a subscript. Their restrictions to $Z^\circ$ extend to $\mathcal S_c$ by pullback from $\mathcal U_a$, with
\[
               F_a\leftrightarrow\OO,\qquad
               F_{\bar a}\leftrightarrow\lambda_a^{a_a}.
\]
Indeed the negative translations in \eqref{eq:siteembed} preserve the relative determinants by Section~\ref{sec:negchart}, and the comparison of the two middle lines is as in \eqref{eq:sharpnew}. Only on $Z^\circ$ is a full polynomial lift of $H_0$ used. Take the trivial linearization on the near line. These extensions also give equivariant lines on $\mathfrak S_c$ by projection to $\mathcal U_a$ and agree with the ordinary ones over $v\ne0$ by the linearizations.

On $Z$ take for each step $j$ of the original word the character line
\[
                  D_j=\mathcal L_{-\alpha_j^0}(z_j)
\]
at the \emph{new} chamber, with $\alpha_j^0$ as in \eqref{eq:edgeline}. These lines glue by the chart translations. In a local lift of $z_j$ the triple discrepancy \eqref{eq:triplewindow} conjugates to a matrix $\equiv1\bmod t$, since the lift and its inverse have bound $\le3b_MR$ and $e\ge100b_MR$. So its torus reduction is $1$, and the line cocycle needs no additional power.

On a panel the relative tangent at the new chamber is this character line. At the standard chamber the upper triangular stabilizer acts on its tangent through the negative finite root by the first-column coordinate on the projective line. Moving the origin to the new chamber gives the stated description everywhere, including on the affine panel by the rank-one parametrization.

Successive tangent exact sequences on $B$ give a filtration by the corresponding lines in gallery order, also for a family pulled back at the join by coefficient Frobenius, since the relative tangent at a new step commutes with base change. The tangent bundle on $\mathcal S_c$ is pulled back from $\mathcal U_a$. Upon restricting by $j_c$ the factors are the $D_j$ in the corresponding cyclic order, since \eqref{eq:siteembed} is by common translation on each half. In particular their multiset on this support is fixed.

Use the group $\mathcal M$ of Section~\ref{sec:cycleswithcoeff} for $Y=Z$ itself and allow smaller closed supports as well. On it define
\begin{equation}\label{eq:thetaF}
   \Theta=\prod_{j=1}^{2L}\left(\sum_{\nu=0}^{Q-1}T_{D_j}^{-\nu}\right),
             \qquad \mathcal F_Z=\Theta\,\mathcal P^{-1},
\end{equation}
where $\mathcal P$ is absolute $Q$-power Frobenius direct image. It is invertible by its finite filtration with nonzero scalars on the graded pieces. This use of $\mathcal P$ is distinct from the notation $\mathcal P(Y)$ for the interpolation of a word vector.

\begin{proposition}\label{prop:correctF}
On the dimension-$j$ quotient $\mathcal F_Z$ acts by $Q^{2L-j}$, and $\mathcal F_Z T_M=T_M^Q\mathcal F_Z$ for every line $M$. After restriction to $Z^\circ$, passage to the chosen sheet and closed pushforward by $j_c$, the operator becomes absolute $Q$-power Frobenius pullback on $\mathcal S_c$. This holds with any smaller closed support contained in the chart. On the reduced core the corresponding assertion holds for the inclusion in $B$.
\end{proposition}
\begin{proof}
The scalar follows from \eqref{eq:leadingG}, since line twists are the identity on graded pieces; the twist identity follows by inverting $\mathcal P T_M^Q=T_M\mathcal P$. The sheet at $g$ sends a coefficient $v$ at an anchor $x$ to $\rho(\epsilon_g(x)^{-1})v$, well defined on the chart by \eqref{eq:compatiblelabels}.

Closed direct image commutes with Frobenius direct image, hence with $\mathcal P^{-1}$ on classes, and intertwines the line twists on restricted sheaves with the extensions of the tangent factors described above. Thus it suffices to prove, on the smooth ambient space and with any fixed support,
\begin{equation}\label{eq:truncsym}
                 F^* F_*=\prod_j
                   (1+T_{D_j}^{-1}+\cdots+T_{D_j}^{-(Q-1)})
\end{equation}
for absolute $Q$-power $F$, now denoting the tangent factors there by $D_j$.

On a smooth affine chart $\Spc A$, Frobenius is finite flat of rank $Q^{2L}$ on each component, by the parameter argument of Section~\ref{sec:cycleswithcoeff}. The charts are locally integral: closed-point completions are power series rings, and $A_{\mathfrak m}\hookrightarrow\widehat A_{\mathfrak m}$. For the injectivity, if $x\in\bigcap_j\mathfrak m^j$, finite generation of $\bigoplus_j(Ax\cap\mathfrak m^j)\mathsf t^j$ over the noetherian Rees algebra of the local ring gives $Ax=\mathfrak m Ax$, hence $x=0$.

As a functor $F^*F_*$ is given by the bimodule $A\otimes_{A^Q}A$, with the module structure of the result through the left copy. Filter the bimodule by powers of the diagonal ideal $I_\Delta$. Its associated graded is
\[
             \operatorname{Sym}\Omega^1_{A/k}/(v^Q:v\in\Omega^1_{A/k}).
\]
Indeed $I_\Delta$ is generated by the $a\otimes1-1\otimes a$, which satisfy $(a\otimes1-1\otimes a)^Q=0$ and map to $da$ in $I_\Delta/I_\Delta^2$ since $k$ is perfect; this gives a graded surjection from the truncated symmetric algebra, and $I_\Delta$ is nilpotent, being finitely generated by such elements. In a basis of differentials the truncated monomials in chosen lifts therefore span the bimodule over the right copy.

Their number equals the locally free rank $Q^{2L}$, so they form a basis. The same lifting argument for each power of the ideal shows that precisely the monomials of at least the corresponding degree span it. Thus the graded surjection is an isomorphism, and the filtration survives tensoring with any coherent module since the quotients are locally free over the right copy.

Both actions on the quotients coincide. Filter the truncated symmetric algebra further by monomials in bases adapted to the cotangent filtration. Ordering monomials lexicographically in the direction of the triangular changes of basis gives line quotients with characters the products of the cotangent factors to exponents below $Q$. Terms with an exponent $\ge Q$ vanish. By additivity this gives \eqref{eq:truncsym} globally.
\end{proof}

We have $\dim Z\le2L$: for a reduced irreducible piece in a chart with function field $K$, consider its list of chambers over $K$. The initial chamber $\sigma z_{2L}$ is defined over $K^Q$. Starting there, consecutive choices on projective lines define the list over $K^Q$ with at most $2L$ elements of $K$ adjoined, by using lifts of the starting chamber from its rational trivialization chart.

The chart of lists is immersed in a flag product, so the coordinates generate $K$ over $k$. Each adjoined element $x$ has $x^Q\in K^Q$, so $Q^{\operatorname{trdeg}_k K}=[K:K^Q]\le Q^{2L}$. For existence of a trivialization over $K^Q$ one can take the coefficient $Q$th power of any trivialization of $z_{2L}$ over $K$.

Consequently the argument of \eqref{eq:purecycle} applies with $\mathcal A=\mathcal F_Z$ and eigenvalues $Q^{2L-j}$ for $0\le j\le2L$. Write $\Pi_j$ for the projector in this convention and $\xi_a^\circ$ for the classes of Section~\ref{sec:openlines} with this change. The proof of \eqref{eq:divcoef} uses just the filtration and the twist identity of Proposition~\ref{prop:correctF}, so the Chow map, the open annihilation of Corollary~\ref{cor:openlines} and the transport all apply; this is proved in Corollary~\ref{cor:openlinesZ} below. For $\Pi_j$ on a smooth ambient space of dimension $2L$ use ordinary absolute Frobenius pullback.

\subsubsection{Open annihilation on the reduced support}\label{sec:openlinesZ}

\sectionopening{Here we prove the two vanishing relations of Section~\ref{sec:placed} on the reduced support with the corrected grading.}

The open annihilation of Corollary~\ref{cor:openlines} holds for the operator $\mathcal F_Z$, the classes $\xi_a^\circ$ and the lines of \eqref{eq:sharpnew}. The proof follows that of the corollary; we indicate each place where $\mathcal F_Z$ replaces Frobenius.

\paragraph{Setting.}
Let $Z$ be the reduced projective scheme of Theorem~\ref{thm:projectivesupport} for $w=D D^*$, $d=2L$, with the transports $m$ and functions $\epsilon_g$ of \eqref{eq:chartlabels}. Let $\mathcal M=\mathcal M(Z)$ be the group of Section~\ref{sec:cycleswithcoeff} for $Y=Z$ itself (a projective $k$-scheme that is its own closed support), with the filtration $\mathcal M_{\le j}$ and the classes $g_x(v)=[x,\OO_{\bar x},v]$.

Let $\mathcal F_Z=\Theta\mathcal P^{-1}$ be the operator \eqref{eq:thetaF}. Fix $i\ge1$, the integer $u$ of Corollary~\ref{cor:recordsep} for this $i$, and $c=(Q+2)u$. On $Z$ the lines of \eqref{eq:sharpnew} are
\[
    F_a^Z:=F_a|_Z=\big(B_{r_a,i}^{Qc}\big)\big|_Z
              =q_{r_a}^*\mathcal D_P^{\,Qc}\qquad(a=0,1).
\]
The last equality holds because $B_{r_a,i}=p_{r_a,i}^*\Delta_i$ by \eqref{eq:unpowered}, the morphism $p_{r_a,i}$ induces $q_{r_a}$ on reductions and $\Delta_i$ restricts to $\mathcal D_P$ on $P=(P_i)_{\mathrm{red}}$ (Theorem~\ref{thm:recorded}). This is the description used at the start of Section~\ref{sec:localgrade}. Write $T_M$ for the twist by a line $M$ on $Z$ and $c(M)=\log T_M$, as in Section~\ref{sec:cycleswithcoeff}.

Put $\omega^\circ_j=Q^{2L-j}$ and
\[
   \Pi_j=\prod_{j'\ne j,\ 0\le j'\le 2L}
        \frac{\mathcal F_Z-\omega^\circ_{j'}}{\omega^\circ_j-\omega^\circ_{j'}},
   \qquad C^\circ_x(v)=\Pi_{d_x}\,g_x(v),
\]
and, for closed $Z'\subseteq Z$ and a function $\epsilon$ on $Z'$ satisfying \eqref{eq:compatiblelabels},
\[
  T^\circ_\epsilon:\mathrm{CH}_*(Z')\to\Hom_\C(V,\mathcal M),\qquad
  T^\circ_\epsilon([\bar x])v=C^\circ_x(\rho(\epsilon(x))v).
\]
With $V_a=(d_{r_a})_*^{-1}C(a,0,1)\in\mathrm{CH}_L(S_{r_a,\mathrm{red}})$ and $\psi_{a,g}$ as in Section~\ref{sec:openlines}, set
\[
   \xi_a^\circ=\sum_{g\in\mathcal R}
       T^\circ_{\epsilon_g}\big((\psi_{a,g})_*V_a\big)f(g\mathcal I)
       \quad\text{in }\mathcal M(Z).
\]
These are the classes $\xi_a^\circ$ introduced after Proposition~\ref{prop:correctF}.

\begin{corollary}[Open annihilation on $Z$]\label{cor:openlinesZ}
Keep the hypotheses of Theorem~\ref{thm:tworelations}: the parameter $\eta$ has $\ell_{P\boxtimes P'}(Q,\eta)\le k_0$, $f$ is the function of Theorem~\ref{thm:chamber}, and $h\ge k_0+|W|$. Put $u_a=a_a$ with $a_0=Qc(Q-1)$, $a_1=c(Q-1)$ as in \eqref{eq:sharpnew}. Then:
\begin{enumerate}
\item[(a)] $\mathcal F_Z$ is invertible on $\mathcal M(Z)$, satisfies $\prod_{j=0}^{2L}(\mathcal F_Z-\omega^\circ_j)=0$, and $C^\circ_x(v)$ is the unique $\omega^\circ_{d_x}$-eigenvector congruent to $g_x(v)$ modulo $\mathcal M_{\le d_x-1}$.
\item[(b)] Formula \eqref{eq:divcoef} holds with $C^\circ$ in place of $C$. Hence $T^\circ_\epsilon$ is well defined on rational equivalence classes, and $T^\circ_\epsilon(c_1(M|_{Z'})C)=c(M)T^\circ_\epsilon(C)$ for every line $M$ on $Z$.
\item[(c)] For each $g\in\mathcal R$ and $a=0,1$ there are isomorphisms
\[
   \psi_{a,g}^*F^Z_a\simeq\OO,\qquad
   \psi_{a,g}^*F^Z_{\bar a}\simeq\lambda_a^{\,u_a}
   \qquad\text{on }S_{r_a,\mathrm{red}}.
\]
\item[(d)] For all integers $b_0,b_1$ and both $a$,
\[
      c(F^Z_a)\xi^\circ_a=0,\qquad c(F^Z_{\bar a})^h\xi^\circ_a=0,\qquad
      \big(T_{F^Z_0}^{b_0}T_{F^Z_1}^{b_1}-1\big)^h\xi^\circ_a=0 .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{Step 1: the spectral properties of $\mathcal F_Z$ (this replaces the Frobenius eigenvalue computation of Section~\ref{sec:cycleswithcoeff}).} By Proposition~\ref{prop:correctF}, $\mathcal F_Z$ preserves the filtration and acts on $\mathcal M_{\le j}/\mathcal M_{\le j-1}$ by $Q^{2L-j}=Q^{2L}\cdot Q^{-j}$: by \eqref{eq:leadingG} twists are the identity on graded pieces, so $\Theta$ acts by $Q^{2L}$, and $\mathcal P$ acts by $Q^j$ (Section~\ref{sec:cycleswithcoeff}).

Also $\dim Z\le 2L$, by the transcendence degree argument following Proposition~\ref{prop:correctF}. So the filtration has steps $0\le j\le 2L$, and $(\mathcal F_Z-\omega^\circ_j)\mathcal M_{\le j}\subseteq\mathcal M_{\le j-1}$ gives $\prod_j(\mathcal F_Z-\omega^\circ_j)=0$. The roots are distinct and nonzero, so $\mathcal F_Z$ is invertible (its inverse is a polynomial in $\mathcal F_Z$) and the $\Pi_j$ are the exact eigenprojections, also for infinite-dimensional $V$. The same holds on $\mathcal M_{\le j-1}$, where $\prod_{j'<j}(\mathcal F_Z-\omega^\circ_{j'})=0$. Hence:
\begin{equation}\label{eq:Zsmallzero}
  \text{an }\omega^\circ_j\text{-eigenvector lying in }\mathcal M_{\le j-1}\text{ is zero,}
\end{equation}
since that product acts on it by the nonzero scalar $\prod_{j'<j}(\omega^\circ_j-\omega^\circ_{j'})$. As $\Pi_{d_x}=1$ on $\mathcal M_{\le d_x}/\mathcal M_{\le d_x-1}$, $\Pi_{d_x}g_x(v)\equiv g_x(v)\bmod\mathcal M_{\le d_x-1}$. Uniqueness follows from \eqref{eq:Zsmallzero}. This proves (a). Here $\mathcal F_Z$ is defined on $\mathcal M$, i.e.\ respects the relations \eqref{eq:transportM}: $\mathcal P$ fixes $x,v$ and preserves supports, the $T_{D_j}$ are tensor products with lines on $Z$, and both commute with the isomorphism, exact-sequence and transport relations.

\emph{Step 2: logarithms shift eigenspaces (this replaces $\mathcal B T_{L'}=T_{L'}^Q\mathcal B$).} By Proposition~\ref{prop:correctF}, $\mathcal F_Z T_M=T_M^Q\mathcal F_Z$. Explicitly, $\mathcal PT_M^Q=T_M\mathcal P$ gives $\mathcal P^{-1}T_M=T_M^Q\mathcal P^{-1}$, and $\Theta$ commutes with all twists. Since $\Delta_M=1-T_M^{-1}$ lowers the filtration, $c(M)=\sum_{1\le l\le 2L}\Delta_M^l/l$ is a finite sum, and $c(M^Q)=Qc(M)$ by additivity of $c$ for commuting unipotent operators. Conjugating the logarithm by the invertible $\mathcal F_Z$ gives
\[
          \mathcal F_Z\,c(M)=Q\,c(M)\,\mathcal F_Z .
\]
Hence
\[
   \mathcal F_Zy=Q^{2L-j}y\ \Longrightarrow\ \mathcal F_Z\,c(M)y=Q^{2L-j+1}c(M)y,
\]
so $c(M)$ carries $\omega^\circ_j$-eigenvectors to $\omega^\circ_{j-1}$-eigenvectors; for $j=0$, $Q^{2L+1}$ is not a root of the polynomial of Step 1, so $c(M)y=0$. This replaces the logarithm step in Section~\ref{sec:cycleswithcoeff}, and is the only place where the twist rule of the operator enters.

\emph{Step 3: \eqref{eq:divcoef} for $C^\circ$.} Let $s$ be a generically nonzero section of $M$ on $\bar x$. The sequence $0\to M^{-1}|_{\bar x}\xrightarrow{s}\OO_{\bar x}\to\OO_{\operatorname{div}s}\to0$ shows that $\Delta_Mg_x(v)=[x,\OO_{\operatorname{div}s},v]$. By \eqref{eq:leadingG} in dimension $d_x-1$, this is congruent to $\sum_y\ord_y(s)g_y(\rho(m(x,y))^{-1}v)$ modulo $\mathcal M_{\le d_x-2}$.

The terms $\Delta_M^l/l$, $l\ge2$, applied to $g_x(v)$, and $c(M)$ applied to $C^\circ_x(v)-g_x(v)\in\mathcal M_{\le d_x-1}$, lie in $\mathcal M_{\le d_x-2}$. So does each $C^\circ_y-g_y$ with $d_y=d_x-1$. Hence the difference
\[
   c(M)C^\circ_x(v)-\sum_y\ord_y(s)\,C^\circ_y(\rho(m(x,y))^{-1}v)
\]
lies in $\mathcal M_{\le d_x-2}$. By Step 2 it is an $\omega^\circ_{d_x-1}$-eigenvector, so by \eqref{eq:Zsmallzero} it vanishes. For $d_x=0$ both sides vanish by Step 2. The derivation of \eqref{eq:weightedChow} from \eqref{eq:divcoef} and \eqref{eq:compatiblelabels} in Section~\ref{sec:cycleswithcoeff} uses nothing else about the operator, only ratios of homogeneous sections on projective integral subvarieties and cancellation of principal divisors.

Hence $T^\circ_\epsilon$ is well defined on $\mathrm{CH}_*(Z')$ and compatible with passage to closed subvarieties. The same applies to the identity
\[
    T^\circ_\epsilon(c_1(M|_{Z'})C)=c(M)T^\circ_\epsilon(C),
\]
which is reduced there to \eqref{eq:divcoef} by twisting with a positive power of an ample line and using additivity of $c_1$ and $c$. This proves (b). By Step 1, $T^\circ_\epsilon$ takes $\mathrm{CH}_j$ into the $\omega^\circ_j$-eigenspace.

\emph{Step 4: the trace map with $\mathcal F_Z$.} Theorem~\ref{thm:projectivesupport} supplies, for both cuts $z_a$, the maps $\Phi_{g,u}:D_u(z_a)\to Z$ of the form \eqref{eq:inversepush}, with coefficient functions satisfying \eqref{eq:compatiblelabels} and \eqref{eq:compatiblecharts}, and target $Y=Z$. The proof of Proposition~\ref{prop:traceweights} uses only equality of pushforwards of composites into a common closed subimage (by \eqref{eq:inversepush}, a statement about Chow groups of $Z$ not involving the operator), the identity of coefficient functions, and \eqref{eq:weightedChow}. With $T^\circ$ in place of $T$ (Step 3) it gives a linear map
\[
   \tau^\circ_a:\mathcal D_{\Gamma,N}(z_a;\rho)\to\mathcal M(Z),\qquad
   [g,u,C,v]\mapsto T^\circ_{\epsilon_{g,u}}\big((\Phi_{g,u})_*C\big)v ,
\]
taking dimension $j$ into the $\omega^\circ_j$-eigenspace: a third admissible convention in Proposition~\ref{prop:traceweights}, besides those in its last sentence and in Theorem~\ref{thm:projectivesupport}.

\emph{Step 5: the core restrictions (hypotheses of Corollary~\ref{cor:openlines}).} The reduced core $C_{r_a,g,\mathrm{red}}$ is a closed subscheme of $Z=(Z_i)_{\mathrm{red}}$ (Section~\ref{sec:finitejets}). So the restriction of $F_a$ to it factors through $F^Z_a$, and the core isomorphisms asserted after \eqref{eq:sharpnew} on the reduced cores of $Z_i$ are already isomorphisms for $F^Z_a$.

Directly: $\mathcal D_P$ is the $(Q-1)$st power of the glued chamber determinant, which kills the $\kappa^\times$ cocycle scalars of the gluing, and $q_j$ is given by the chamber $z_j$ on $Z$. Hence $\psi_{a,g}^*q_j^*\mathcal D_P\simeq\mathcal D(z_j)^{Q-1}$ on $S_{r_a,\mathrm{red}}$, where $z=(l,b)$ is the list of \eqref{eq:coremap} and the isomorphism is normalized by the standard projections.

On the reduced core the negative representative in \eqref{eq:jetturn} is the identity. Theorem~\ref{thm:thickchart} is needed only on thickenings, which we do not use. Then:
\begin{itemize}
\item $j=r_a$: $z_{r_a}=o$, so $\psi_{a,g}^*F^Z_a\simeq\mathcal D(o)^{(Q-1)Qc}\simeq\OO$.
\item $a=0$, $j=r_1=L\le r_0$: $z_L=l_L$, the middle chamber of $l$. Since $s=0$, the map $d_{r_0}$ leaves $l$ unchanged and $\lambda_0=\mathcal D(l_L)$. Hence $\psi_{0,g}^*F^Z_1\simeq\lambda_0^{(Q-1)Qc}=\lambda_0^{a_0}$.
\item $a=1$, $j=r_0=2L\ge r_1$: $z_{2L}=b_L$. The middle chamber of $d_{r_1}(b,l)$ is $\mathfrak Fb_L$, so $\lambda_1=\mathcal D(\mathfrak F b_L)=\mathcal D(b_L)^Q$ (Section~\ref{sec:finitelines}, last paragraph of the subsubsection on the chamber determinant). Hence $\psi_{1,g}^*F^Z_0\simeq\mathcal D(b_L)^{(Q-1)Qc}=\lambda_1^{c(Q-1)}=\lambda_1^{a_1}$.
\end{itemize}
This proves (c) with $u_a=a_a>0$, independent of the site of side $a$. These are the two displayed hypotheses of Section~\ref{sec:openlines} for $F^Z_a$, i.e.\ the restrictions $F_a\leftrightarrow\OO$, $F_{\bar a}\leftrightarrow\lambda_a^{a_a}$ of Section~\ref{sec:localgrade}, read on $Z^\circ$ through $j_c$ and on $C_c$ through $\psi_{a,g}$; the vanishing order $s$ of \eqref{eq:sharpnew} is not used.

\emph{Step 6: operator-free identities on the cores.} The following identities in Chow groups of the reduced cores, the return loci and $Z$ are taken from Section~\ref{sec:finitejets} and the proof of Corollary~\ref{cor:openlines}.
(i) $(d_{r_a})_*$ is invertible on $\mathrm{CH}_*(S_{r_a,\mathrm{red}})\otimes\C$ (the paragraph after \eqref{eq:coremap}), so $V_a$ is defined.
(ii) $(\psi_{a,g})_*=(\Phi_{g,\emptyset})_*(d_{r_a})_*$ on $\mathrm{CH}_*(S_{r_a,\mathrm{red}})$, by $\psi_{a,g}=\Phi_{g,\emptyset}d_{r_a}$ on closed points of the reduced core and \eqref{eq:inversepush}.
(iii) On the ordinary return locus of $P_{z_a}$,
\[
    c_1(\mathcal D(\text{middle chamber}))^hC(a,0,1)=C(a,h,1).
\]
By \eqref{eq:detedge}, in additive notation $\mathcal D(\text{middle chamber})=\sum_{j\le L}c_{s_j}L_j$, with fixed-point values the $l_a(\epsilon)$ of \eqref{eq:insertmom}. Multiplying the integrand by $l_a^h$ in \eqref{eq:insertmom} and using detection on the return locus (the paragraph after Corollary~\ref{cor:repmap}) gives the claim.

The class $C(a,h,1)$ exists by Corollary~\ref{cor:repmap}; its vanishing in \eqref{eq:insertedrel} is where Theorem~\ref{thm:tworelations}, with $h\ge k_0+|W|$ and the length bound, enters.
(iv) Since $\lambda_a=d_{r_a}^*\mathcal D(\text{middle chamber})$ by definition (Section~\ref{sec:negchart}), the projection formula for the proper map $d_{r_a}$ of \eqref{eq:partfrob} gives
\[
    (d_{r_a})_*\big(c_1(\lambda_a)^hV_a\big)=c_1(\mathcal D(\text{middle}))^hC(a,0,1)=C(a,h,1).
\]

\emph{Step 7: the three vanishings.} For the first, by (b) and (c), and the projection formula for the isomorphism $\psi_{a,g}$ onto its image,
\[
 c(F^Z_a)T^\circ_{\epsilon_g}\big((\psi_{a,g})_*V_a\big)
   =T^\circ_{\epsilon_g}\big((\psi_{a,g})_*(c_1(\psi_{a,g}^*F^Z_a)V_a)\big)=0 .
\]
For the second, by (b), (c), Step 6 and Step 4,
\[
 \begin{split}
 c(F^Z_{\bar a})^h\xi^\circ_a
   &=\sum_g T^\circ_{\epsilon_g}\big((\psi_{a,g})_*
          (c_1(\lambda_a^{u_a})^hV_a)\big)f(g\mathcal I)
    =u_a^h\sum_g T^\circ_{\epsilon_g}\big((\Phi_{g,\emptyset})_*
          (d_{r_a})_*(c_1(\lambda_a)^hV_a)\big)f(g\mathcal I)\\
   &=u_a^h\sum_g T^\circ_{\epsilon_{g,\emptyset}}\big((\Phi_{g,\emptyset})_*
          C(a,h,1)\big)f(g\mathcal I)
    =u_a^h\,\tau^\circ_a\Big(\sum_{g\in\mathcal R}
          [g,\emptyset,C(a,h,1),f(g\mathcal I)]\Big)=0,
 \end{split}
\]
by \eqref{eq:insertedrel} with $J=1$. This is the only use of Theorem~\ref{thm:tworelations}, and hence of $h\ge k_0+|W|$ and $\ell_{P\boxtimes P'}(Q,\eta)\le k_0$. The coefficient functions agree, $\epsilon_{g,\emptyset}=\epsilon_g$ on the image of $\Phi_{g,\emptyset}$, by the construction in Theorem~\ref{thm:projectivesupport} via \eqref{eq:chartlabels}.

For the third, $T_{F^Z_0}^{b_0}T_{F^Z_1}^{b_1}-1=\exp(X)-1=X\cdot U$ with $X=b_0c(F^Z_0)+b_1c(F^Z_1)$ and $U=\sum_{l\ge0}X^l/(l+1)!$, a finite sum. All these operators commute, so $(\exp X-1)^h=X^hU^h$ with $X^h\in\operatorname{span}\{c(F^Z_a)^{\alpha}c(F^Z_{\bar a})^{\beta}:\alpha+\beta=h\}$. The monomials with $\alpha\ge1$ kill $\xi^\circ_a$ by the first vanishing and commutativity, and $c(F^Z_{\bar a})^h$ kills it by the second. This proves (d).
\end{proof}

\paragraph{The two applications.}
(1) The claim in Section~\ref{sec:localgrade}, after the bound $\dim Z\le2L$, that the Chow map, the open annihilation of Corollary~\ref{cor:openlines} and the transport apply is Corollary~\ref{cor:openlinesZ}(a), (b), (d), together with Step 4 of its proof.

(2) Before Corollary~\ref{cor:finiteG5}: $JE_a=\xi^\circ_a$ by Theorem~\ref{thm:finiteG4}. The restriction $J$ commutes with twists by equivariant lines, using the restricted twists (Section~\ref{sec:finiteG5}). It also kills every fibre character: removing the free factor $c$ of $T_*$ identifies $\mathcal E\otimes\mathbf e_c$ with $\mathcal E$ through the invertible weight-one function $v_c^{-1}$.

So $JT_c=J$ for each $c$; this is what ``$JT=J$'' means here. The equivariant extensions of $F_0,F_1$ to $\mathcal X$ restrict on $Z\times T_*$ to $F^Z_0,F^Z_1$ up to fibre characters. By \eqref{eq:twoglobal},
\[
    J A_{\bar a}=T_{F^Z_{\bar a}}^{-(P_*+1)}T_{F^Z_a}^{-1}J.
\]
Hence
\[
     J(A_{\bar a}-1)^hE_a
       =\big(T_{F^Z_{\bar a}}^{-(P_*+1)}T_{F^Z_a}^{-1}-1\big)^h\xi^\circ_a=0
\]
by the third vanishing in (d), with $(b_a,b_{\bar a})=(-1,-(P_*+1))$, for every $h\ge k_0+|W|$. This is the range of Corollary~\ref{cor:finiteG5}, whose parameter and function are those of Theorem~\ref{thm:finiteG4} and hence of Theorem~\ref{thm:tworelations}.

\subsubsection{Restriction to the special fibre}

\sectionopening{Here we specialize a cycle on the ordinary support to the fibre used in the comparison of Section~\ref{sec:opptrace}.}

Take an integral subvariety $W\subset Z$ of dimension $j$. In $\mathfrak S_c$ take the scheme closure $\widetilde W_c$ of
\[
                  j_c(W\cap Z^\circ)\times\mathbb G_m
\]
in the ordinary coordinates of Lemma~\ref{lem:smoothsite}. Let $W_c^0$ be its fibre at $v=0$, a closed invariant subscheme of $\mathcal U_a$ (empty if $W\cap Z^\circ=\emptyset$). On affines the closure is cut out by the contraction of the ideal after inverting $v$, so $v$ is injective on $\OO_{\widetilde W_c}$. Moreover $\dim W_c^0\le j$, since a nonempty $\widetilde W_c$ is integral of dimension $j+1$ and $W_c^0\subsetneq\widetilde W_c$ is closed. Put
\begin{equation}\label{eq:sitesp}
   \operatorname{sp}_c(W)=\sum_x
      \operatorname{length}(\OO_{W_c^0,x})\,[\overline{\{x\}}^{\,B}],
\end{equation}
the sum over the generic points $x$ of the $j$-dimensional components, with closures taken in the projective tower $B$; extend linearly to cycles.

If $W\cap C_c=\emptyset$ then $W_c^0=\emptyset$: by properness over $O$ the matrix coordinate on $\widetilde W_c$ lies in the closed image of $W\cap Z^\circ$ in $O$, which misses $1$, whereas $H_0=1$ on the zero fibre. Conversely for a reduced invariant integral $Y'\subset S$ and $W=\psi_{a,g}(Y')$ we have
\begin{equation}\label{eq:sitesame}
              \widetilde W_c=Y'\times\A^1,\qquad W_c^0=Y' .
\end{equation}
Indeed the solutions of \eqref{eq:localLangmatrix} with $H_0=1$, $m'\in Y'$ form a closed subscheme of $\mathfrak S_c$, which agrees with $\widetilde W_c$ over $v\ne0$ by invariance and has no $v$-torsion.

Use the Euler pairings of Section~\ref{sec:tests} with $y=[\OO_{Y'}]$ for these $Y'$, including all the detecting $N$-closures and the retracing copy on side zero. On $\mathcal S_c$ let $\delta_{c,y}$ be the analogous Euler pairing against the same $Y'\subset\{H_0=1\}$, i.e.\ the alternating sum of Euler characteristics on the projective $Y'$ of the Tor sheaves; it is defined on ordinary classes after forgetting the action and putting coefficients in the site trivialization.

\begin{proposition}\label{prop:sitetest}
For an integral $W$ as above, write $g_W$ for its structure class. With scalar coefficients in the site trivialization one has
\begin{equation}\label{eq:spEuler}
 \delta_{c,y}\big((j_c)_*((\Pi_j g_W)|_{Z^\circ})\big)
     =\delta_y\big(\operatorname{pure}_B(\operatorname{sp}_c(W))\big),
\end{equation}
where the right side uses the ordinary version of \eqref{eq:eulertest}. Moreover the ordinary pairing $\delta_{c,y}((j_c)_*(g_W|_{Z^\circ}))$ equals $\delta_y([\OO_{W_c^0}])$.
\end{proposition}
\begin{proof}
Coherent sheaves on $\mathfrak S_c$ and on the two smooth fibres in use have finite locally free resolutions. These schemes are quasi-projective, so a coherent sheaf is a quotient of a finite sum of negative twists (affine denominator clearing as in Section~\ref{sec:tests}); repeat on kernels. At a closed point $x$ the affine base parameters centred at $x$ form a regular sequence, by flatness of the finite free presentation of Lemma~\ref{lem:smoothsite}, and they generate the maximal ideal, since the finite fibre is reduced by the invertible Jacobian. So their Koszul complex resolves $k(x)$, with length the dimension.

After that many steps the kernel $\mathcal K$ satisfies $\operatorname{Tor}_1(\mathcal K,k(x))=0$ by the successive exact sequences, so a minimal free cover of $\mathcal K$ is an isomorphism (tensor with $k(x)$ and apply Nakayama to its kernel). Hence $\mathcal K$ is locally free at closed points, and so everywhere by localization and finite presentation. This gives finite resolutions and finite Tor amplitudes.

Take a resolution of $\OO_{\widetilde W_c}$, or of an iterated absolute Frobenius pullback of it on the smooth family. Its restriction to $v=0$ (resp.\ $v=1$) resolves the corresponding fibre sheaf. Indeed $v$ and $v-1$ are injective on $\OO_{\widetilde W_c}$ (contraction at zero, product description off zero); by flatness of Frobenius their powers are injective on the pullbacks, hence so are $v,v-1$; now use the two-term resolution of the fibre and the commutation of absolute Frobenius with the fibre inclusion.

Next restrict each term to $Y'\times\A^1$. For a vector bundle $\mathcal E$ there, the Euler characteristic of $\mathcal E|_{v=\gamma}$ is independent of $\gamma\in k$: the modules $H^i(\mathcal E)$ are finite over $k[v]$ by \cite[Lemma 16.1(3), pp.~42--43]{Coh}, multiplication by $v-\gamma$ gives the fibre sequence, and on a finite $k[v]$-module
\[
   \dim\operatorname{coker}(v-\gamma)-\dim\ker(v-\gamma)=\operatorname{rank}
\]
(use a free submodule of full rank with finite-dimensional quotient). So
\[\chi(\mathcal E|_{v=\gamma})=\sum_i(-1)^i\operatorname{rank}_{k[v]}H^i(\mathcal E).\]
Summing also over the resolution terms gives the Euler sum of the Tor sheaves, by additivity over a finite complex. This proves the last assertion, also for every Frobenius iterate.

Apply $\Pi_j$ on both fibres. At $v=1$ this gives the left side of \eqref{eq:spEuler} by Proposition~\ref{prop:correctF}; at $v=0$ it gives the projector on $\mathcal U_a$ applied to $[\OO_{W_c^0}]$. By the argument of \eqref{eq:leadingG} on this open, $[\OO_{W_c^0}]$ is congruent to the length sum of the component classes in \eqref{eq:sitesp}, restricted to the open, modulo classes of support dimension $<j$, which the projector kills. Since Frobenius restricts to the open and the pairing depends only on that open, \eqref{eq:spEuler} follows.
\end{proof}

The construction compares Euler pairings through one smooth family for each site, without requiring the classes from an opposite site to be represented by transverse intersections with $S$.

\subsection{The comparison by a projective graph}\label{sec:splicefinite}

\sectionopening{In this subsection, we use a projective graph to compare the specializations of Section~\ref{sec:localfamily} at opposite chambers.}

We establish the three conditions of Proposition~\ref{prop:rottrace} for the specialization \eqref{eq:sitesp}, using the closed graph of the two motions; top-dimensional fibre lengths and residue field degrees enter before any fixed-point or trace calculation.

\subsubsection{A pushforward rule for a special fibre}

\sectionopening{Here we establish the pushforward formula for the cycle of the special fibre in Section~\ref{sec:localfamily}.}

For an integral projective scheme $X$ over $k$ dominating $\mathbb P^1$, of dimension $j+1$, denote by $[X_0]_j$ the dimension-$j$ cycle of the scheme fibre at zero with generic lengths.

\begin{lemma}\label{lem:graphdegree}
Suppose $p:X\to Y$ is a projective dominant map over $\mathbb P^1$ between such schemes of the same dimension, of function field degree $e'$. Then
\[
                         p_*[X_0]_j=e'[Y_0]_j .
\]
\end{lemma}
\begin{proof}
Let $y\in Y_0$ with $\dim\overline{\{y\}}=j$. Its closure has codimension one in the integral $(j+1)$-fold $Y$, so $A=\mathcal O_{Y,y}$ is a one-dimensional domain and the parameter $v$ is a nonzero nonunit. The fibre $p^{-1}(y)$ is finite: otherwise a positive-dimensional component would have generic point of transcendence degree $\ge j+1$ over $k$, impossible in the proper closed subset $X_0\subset X$.

Over $\Spc A$ choose a projective embedding of the source and a hyperplane missing that finite fibre, possible over the infinite residue field. Lift the hyperplane to $A$ with a unit coefficient; its intersection with the source has closed image missing the closed point, hence is empty. So the source is affine, with coordinate ring $B_0$ finite over $A$ by projective finiteness of sections \cite[Lemma 16.1(3), pp.~42--43]{Coh}; $B_0$ is a domain (a localization of the integral source) of rank $e'$. A basis of $\operatorname{Frac}B_0$ over $\operatorname{Frac}A$ chosen in $B_0$ gives $A^{e'}\hookrightarrow B_0$ with finite torsion cokernel, of finite length over the one-dimensional local domain $A$.

Since $v$ has kernel and cokernel of equal length on this cokernel, reducing the embedding modulo $v$ gives
\[
                  \operatorname{length}_A(B_0/v B_0)
                           =e'\operatorname{length}_A(A/v A).
\]
By a composition series the left side is the finite sum
\[
  \sum_{\mathfrak q\in\Spc B_0/vB_0}\operatorname{length}\big((B_0/vB_0)_{\mathfrak q}\big)\,[k(\mathfrak q):k(y)],
\]
which is the pushforward coefficient.
\end{proof}

\subsubsection{The four blocks}

\sectionopening{Here we arrange the two galleries in four successive parts to verify the rotation formula of Section~\ref{sec:opptrace}.}

Fix the receiving site $c=(a,g)$, a sending representative $g'$ on the other side, and an aligned translate $\gamma g'\mathcal I$ reachable from $g\mathcal I$ by type $D_a$. Put
\[
       H=(g^{-1}\gamma g')^\flat,\qquad y_0=\operatorname{pos}
             (g\mathcal I,\gamma g'\mathcal I),\qquad
                    a'=q_a,\quad b'=q_{\bar a}.
\]
Thus $H\in I\dot y_0 I$, $\sigma_{a'}H=\sigma_{b'}H=H$ and $a'b'=Q$. By the ball comparison there is a rational gallery $r$ of type $D_a$ from $o$ to $Ho$. Together with its reverse this gives a common point of the two marked supports in the aligned coordinates. Indeed on either side the rational paths satisfy the required joins and may be turned at either rational chamber, since Frobenius fixes the entire list.

Uniqueness of the alignment gives the same action on the working intervals throughout the overlap as in Section~\ref{sec:jetoverlap}. If there is no such translate, that section shows that the supports miss each other, so \eqref{eq:sitesp} is zero.

Keep the notation for the two words and the two partial Frobenius maps in Proposition~\ref{prop:rottrace}. Let $W'$ be an integral $L$-fold on the sending reduced core and $W=\psi_{\bar a,g'}(W')\subset Z$. For $s=(s_1,s_2)$ on $W'$ put
\[
    O_j=H s_1(j),\qquad B_j^\circ=H s_2(j),\qquad
    O_0=B_L^\circ=Ho,\qquad B_0^\circ=\sigma_{b'} O_L.
\]
Here $B^\circ$ denotes a path only. Form the morphism
\begin{equation}\label{eq:fourblock}
       A:W'\longrightarrow P_{w_0'w_0'},\qquad
                  A(s)=(r,\sigma O,\sigma_{a'}B^\circ,O).
\end{equation}
The endpoint conditions give the three joins, and $A$ is a morphism by the lifted panel description; $c_{2L}(A(s))=\sigma O_L$ and $c_{3L}(A(s))=Ho$. Let $Y$ be the reduced image of $A$. The last two blocks recover $\sigma_{a'}s_1,\sigma_{a'}s_2$ (a further power on the last block and translation by $H^{-1}$), so $k(W')^{a'}\subset k(Y)$ under pullback, by flag coordinates and perfectness of $k$. Hence $\dim Y=L$ and $e'=[k(W'):k(Y)]<\infty$.

Form the integral scheme closure $\mathcal Y$ of the moving image
\[
                         (T_{v^{-a'}}Y,v)
\]
in $P_{w_0'w_0'}\times\mathbb P^1$ from $v\ne0,\infty$. Write $e'[\mathcal Y_0]_L=\alpha'+\beta'$, where $\alpha'$ (resp.\ $\beta'$) collects the components whose generic final chamber lies in (resp.\ outside) the negative chart.

\begin{theorem}\label{thm:sitegraph}
The cycles $\alpha',\beta'$ satisfy (i)--(iii) of Proposition~\ref{prop:rottrace} with $\operatorname{sp}_c(W)$ in place of $Z$ and $[W']$ in place of $V_{\bar a}$ on the right of \eqref{eq:rotdeg}. In (ii) there is equality of cycles with their generic lengths. Consequently by linearity the proposition applies to the indicated specialization of any representative of $V_{\bar a}$.
\end{theorem}
\begin{proof}
Suppose first that $W$ meets $C_c$. Use the open of $W'$ mapping into $Z^\circ$ on the common list charts, shrinking about the intersection if necessary to have $O_L=h o$ with $h$ the negative representative. This open is dense. The marked chamber on the receiving list is $O_L$, as seen from the two orders in Section~\ref{sec:jetoverlap}. In \eqref{eq:siteembed} its coordinates are
\begin{equation}\label{eq:siteformula}
 m_1=(\sigma_{b'}h)^{-1}B^\circ,\quad
 m_2=(\sigma h)^{-1}O,\qquad
 H_0=h\bmod u^{M'+1},\qquad p_0=(\sigma h)^{-1}h .
\end{equation}
Indeed the aligned ordinary list is $(B^\circ,O)$ for $a'=1$ and $(O,B^\circ)$ for $a'=Q$, and the equations hold exactly on the reduced open (in particular $p_0=(\sigma h)^{-1}h$ without truncation), by the chart translations and uniqueness of trivializations.

Take the scheme closure $\mathcal G'$ of the joint graph
\[
        (s,\ z_*=T_{v^{-1}}^B m',\ H_0,\ 
                     A_*=T_{v^{-a'}}A(s),\ v)
\]
in $W'\times B\times\overline{\mathbb V}\times P_{w_0'w_0'}\times\mathbb P^1$, with $\overline{\mathbb V}$ a projective completion of the affine matrix space. It is integral of dimension $L+1$. Its projection to $\mathcal Y$ has degree $e'$ (the moving action is invertible once the parameter is adjoined), and its projection to the closure of $\widetilde W_c$ in $B\times\overline{\mathbb V}\times\mathbb P^1$ has degree one ($W'\simeq W$, and $j_c$ is a closed immersion on the ordinary open in use). That closure meets the locally closed $\mathfrak S_c$ scheme-theoretically in $\widetilde W_c$, an open of the closure, since $\widetilde W_c$ is closed in the family with schematically dense ordinary part. If $W$ misses $C_c$, take instead the graph of $(s,A_*,v)$ and omit the chart projection.

\paragraph{Where the final chamber is open.}
Work in the local ring $R'$ at any point of $\mathcal G'_0$, a domain in which $v$ is a nonzero nonunit. Set $u_0=v^{a'}$. Write a bar for reduction to its residue field. All the recorded flags of the graph exist over $R'$. Any two integral expressions for a flag agreeing in the fraction field agree over $R'$ by separatedness.

First, $c_{3L}(\overline{A_*})=\dot y_0 o$. Indeed write $H=i_0\dot y_0 i_1$, $i_0,i_1\in I$. Under $T_{u_0^{-1}}$ the Iwahori factor $i_0$ has integral coefficients, since the entry weights on it are nonpositive. This follows in loop degree zero from its upper triangular reduction in weight order and in positive degrees from the choice of $\xi$. The weight-zero part is its torus reduction, since the positive root groups contract to the identity. Thus the factor reduces to an element fixing the monomial chamber, as asserted.

Suppose the final chamber of $\overline{A_*}$ is in the negative chart. Its negative representative $p_*$ exists over $R'$ by the chart on the ordinary tower. Then
\[
         h=T_{u_0}p_*,\qquad
         \ell'=T_{u_0^{-1}}\sigma h=T_{u_0^{Q-1}}\sigma p_*
\]
are integral and reduce to $1$ by the strict positivity and $Q>1$. The first represents $O_L$. In particular $\overline{O_L}=o$ and the sending point reduces into the receiving core.

For this last assertion use the indicated aligned ordinary lists. All their chambers at reduction are within $2L$ of $o$, with the marked one $o$, so they give the same points of the bounded chart at the receiving centre. The equality holds over residue fields by the chart formulas, or after field extension to an algebraic closure. This excludes the disjoint case.

In particular $H_0$ reduces to $1$. Indeed the truncation of $T_{u_0}p_*$ is integral in the affine matrix space and agrees generically with $H_0$, so agrees over $R'$ by separatedness of the matrix compactification. Further $c_{2L}(A_*)=\ell' o$, and the last two blocks of $A_*$ are obtained by translating $d'(z_*)$ by $\ell'$. Check this in the fraction field by \eqref{eq:siteformula}, applying $\sigma_{a'}$ to the first half of $m'$ and then applying $T_{u_0^{-1}}$ to both halves.

The equalities hold integrally, with the translated lists viewed in a sufficiently large flag interval. Thus the reduction of $z_*$ lies in $\mathcal U_a$, the chart projection belongs to $\mathfrak S_c$ in the zero fibre, and
\begin{equation}\label{eq:residsuffix}
                 c_{2L}(\overline{A_*})=o,\qquad
                     f'(\overline{A_*})=d'(\overline{z_*}),
\end{equation}
where $f'$ forgets the first $2L$ steps. The equations of \eqref{eq:localLangmatrix} hold on this open by their validity on the dense graph.

\paragraph{The converse.}
Suppose the chart projection is in $\mathfrak S_c$ at zero. Then $H_0$ reduces to $1$ and $z_*$ reduces into $\mathcal U_a$. Since $h(P^\circ)$ is closed in $O$, the matrix $H_0$ recovers a point of $P^\circ$ over $R'$ by the generic equality. This agrees with the marked chamber of the image of $s$ by separatedness of $P$. Hence $h$ is the genuine polynomial negative representative over $R'$ and reduces to $1$. In \eqref{eq:siteformula} we have before truncation
\[
              h=(\sigma h)p_0,\qquad
                  p_0=T_{u_0}p_0(z_*),
\]
by the same generic equalities. 

Every coefficient of $p_0-1$ of positive matrix weight $j'$ lies in $u_0^{j'}R'$, and so does every such coefficient of $h-1$. Indeed
\[
       (h-1)-\sigma(h-1)=(p_0-1)+\sigma(h-1)(p_0-1);
\]
in each entry and loop degree of weight $j'$ the product involves strictly positive weights summing to $j'$, so by induction on $j'$ the right side lies in $u_0^{j'}R'$, while for a coefficient $x$ of $h-1$ the left side is $x(1-x^{Q-1})$ with $1-x^{Q-1}$ a unit. Thus $T_{u_0^{-1}}h$ is integral and lies in the negative group by the closed matrix conditions, using determinant one for the polynomial inverse.

It represents the final chamber of $A_*$, and its reduction is in the negative chart; so \eqref{eq:residsuffix} applies in this direction as well.

\paragraph{Lengths and line degrees.}
By Lemma~\ref{lem:graphdegree} the cycle of $\mathcal G'_0$ pushes onto $e'[\mathcal Y_0]_L$ and, for the other projection when present, onto the special fibre cycle of the compactified chart closure. In particular the claims on chambers at generic points give (i) on their closures. The components with generic final chamber in the negative chart are precisely those mapping generically into the chart open on the other projection.

On them the two maps in \eqref{eq:residsuffix} agree at the generic points including the residue field embeddings. A component dropping dimension under either projection also drops dimension in the common image and contributes zero to both composite pushforwards. All other coefficients agree by the tower law for field degrees. This proves
\[
                         f'_*\alpha'=d'_*\operatorname{sp}_c(W)
\]
as cycles in the projective tower, including when the two sides are zero in the disjoint case. Indeed restricting to the chart open keeps precisely the generic lengths of $W_c^0$, and the push of their closures is given by the same generic field degrees.

For (iii): the length cycles of the fibres of $\mathcal Y$ at $0$ and $1$ are rationally equivalent via $\operatorname{div}(v/(v-1))$, the order of a parameter along a component being the length of its local quotient. Pushing to the tower and multiplying by $e'$, $\alpha'+\beta'$ has the same degrees as $e'[Y]=A_*[W']$, where $A_*$ here means proper pushforward by \eqref{eq:fourblock}. On $W'$ the line comparisons in additive notation are
\[
 Q A^* L_{3L+j}=a'(d'')^* L_j,\qquad
      A^* L_{2L+j}=a'(d'')^* L_{L+j}\qquad(1\le j\le L).
\]
Indeed the final block in \eqref{eq:fourblock} uses $H s_1$ in place of $\sigma_{b'}s_1$, and the third block uses $\sigma_{a'}(H s_2)$ in place of $s_2$. Common translation of a pair of chambers preserves its normalized character line, and powering a list raises its transition functions to that power in the Frobenius trivializations. Use $Q=a'b'$.

On $c_{2L}=o$ forgetting the initial segment likewise preserves the step lines in the suffix. By the projection formula the substituted degree-$L$ polynomial has factor $(a')^L$, proving (iii).
\end{proof}

\subsection{Gluing the pairings along the ordinary support}\label{sec:finiteG5}

\sectionopening{In this subsection, we glue the local families of Section~\ref{sec:localfamily} along their common ordinary part and compare the resulting coherent classes.}

We give a global realization of the maps through (G5). We need a group that accommodates both closures of ordinary classes and arbitrary corrections in the two local spaces $K_a$. The ordinary part uses the grading \eqref{eq:thetaF}.

\subsubsection{The scheme and its two-term restriction}

\sectionopening{Here we describe restriction to each special fibre of Section~\ref{sec:localfamily} by a complex of two terms.}

Let $\mathcal C_*$ be the finite set of sites $c=(a,g)$ and let $T_*=\mathbb G_m^{\mathcal C_*}$. Use coordinates $v_c$ on the open $\{\#\{c:v_c=0\}\le1\}\subset\A^{\mathcal C_*}$. On the ordinary part take $Z\times T_*$. For the chart where only $v_c$ is allowed to vanish, take
\begin{equation}\label{eq:unioncharts}
      \widetilde Z_c\ \cup\ \mathcal U_a
                    \quad\text{inside }\mathfrak S_c
\end{equation}
times the other invertible factors. Here $\widetilde Z_c$ is the scheme closure of the ordinary chart as in Section~\ref{sec:localfamily} for $W=Z$, the second piece is the entire zero fibre, and the union uses the intersection of ideals. Its ordinary part is $Z^\circ\times T_*$ by \eqref{eq:siteembed}. Glue to $Z\times T_*$ there and identify different charts only by their ordinary parts.

Write $\mathcal X$ for the resulting finite-type scheme. It is separated: the parameter base is separated, and the fibre product over it is covered by the squares of the charts (over parameters with one zero) and of the ordinary part (over the torus), on each of which the diagonal is closed.

The torus acts as in Lemma~\ref{lem:smoothsite} in its own chart and by inverse multiplication on each invertible parameter, fixing $Z$ in the ordinary coordinates. These actions agree on overlaps. Write $D_c^0$ for the scheme fibre $v_c=0$ in $\mathcal X$; then $D_c^0=\mathcal U_a\times\mathbb G_m^{\mathcal C_*\setminus\{c\}}$, since the ideal of the union is contained in that of the zero fibre.

As at most one $v_c$ vanishes, $D_c^0\cap D_{c'}^0=\emptyset$ for $c\ne c'$. The lines $F_0,F_1$ on $Z$ give equivariant lines here by the comparisons of Section~\ref{sec:localgrade}. On the overlap the comparison uses $T_{v_c}^B$ to identify the fibre at $m'$ and the one in ordinary coordinates. This is equivariant since $v_c$ has point weight $-1$. Give a trivial line the indicated fibre character for an internal twist, and write $T_c$ for weight $-1$ in factor $c$, $T=\prod_c T_c$.

Use the space $\mathcal A$ of equivariant coherent classes on $\mathcal X$ with coefficients in the chamber space $V$ of the representation $\rho$. Explicitly, take the presentation of Section~\ref{sec:cycleswithcoeff} with anchors the generic points of invariant reduced irreducible closed subsets, and equivariant sheaves with set-theoretic support in the closure of the anchor.

Each ordinary anchor is the generic point of the closure of $\bar x\times T_*$ for an $x\in Z$. Indeed over the torus this is forced by invariance and the product action, as is seen by intersecting with the unit section. Every other anchor is on a single $D_c^0$. On the ordinary anchors use $m(x,y)$ as before, and among anchors of one fibre use the identity.

If an ordinary anchor specializes to one on $D_c^0$, use $\epsilon_g(x)$ for the transport element of \eqref{eq:transportM}. It is defined: by the emptiness assertion before \eqref{eq:sitesame} the closure of $x$ in $Z$ meets $C_c$, so $x\in Z^\circ$. In the mixed case the cocycle condition is $\epsilon_g(x)=m(x,y)\epsilon_g(y)$ for $y$ also specializing to that fibre, so the presentation is consistent.

Let $J$ be restriction to the ordinary part with target $\mathcal M$ for $Z$. In removing free torus factors, an equivariant sheaf is recovered from its weight-zero piece for those factors. Indeed on a product with the torus multiplication by the corresponding Laurent units identifies all weight pieces with that piece. Finite generation is preserved by shifting any finite list of homogeneous generators in the free directions, and the identifications agree on overlaps.

This gives the same rule on $D_c^0$, leaving the single action on $\mathcal U_a$. In particular $JT=J$. Write $I_c:K_a\otimes V\to\mathcal A$ for closed direct image with anchor the generic point of $D_c^0$, an integral scheme. Define $R_c:\mathcal A\to K_a\otimes V$ on a generator by taking the class
\begin{equation}\label{eq:twoT}
       [\operatorname{coker}(v_c:\mathcal E\to T_c\mathcal E)]
                 -[\ker(v_c:\mathcal E\to T_c\mathcal E)] ,
\end{equation}
with its coefficient in the site trivialization. Thus for an ordinary anchor contributing there multiply the coefficient by $\rho(\epsilon_g(x)^{-1})$ and for a fibre anchor use the original coefficient. If the anchor closure misses that fibre take zero. The multiplication is equivariant because $v_c$ takes weight $-1$ on scaling points. Both terms are killed by $v_c$ and so are sheaves on $D_c^0$.

This definition allows $v_c$ to be a zero divisor on the union \eqref{eq:unioncharts}. Additivity follows by the kernel and cokernel sequence, and the transport relations hold by the cocycle just checked. All restrictions commute with twists by equivariant lines, using their restricted twists.

\begin{proposition}\label{prop:resker}
One has
\[
   R_c I_c=(T_a-1)\otimes1,\qquad R_c I_{c'}=0\ (c'\ne c),\qquad
        \ker J=\sum_c\im I_c .
\]
The maps $J$ and all $R_c$ jointly detect zero.
\end{proposition}

\begin{proof}
Multiplication by $v_c$ is zero on $D_c^0$ and invertible on $D_{c'}^0$, $c'\ne c$; this gives the first two assertions. For $\ker J$ use the extension argument of Section~\ref{sec:tests} at a fixed ordinary anchor, with the following additions for the gluing. An equivariant sheaf on the ordinary part with support in the prescribed closure extends coherently on each chart \eqref{eq:unioncharts} by the same denominator clearing.

The charts are quasi-projective in a linear torus action by the flag embedding, matrix coordinates and parameter. Thus one can use eigenform affine opens and take the specified weight components. To keep the prescribed support use the extension inside the quasi-coherent direct image from the ordinary open. It vanishes on any open missing the closure of the given support.

Extensions on the pieces glue along the given ordinary open, since the overlaps of distinct pieces are all there. Isomorphisms and exact sequences lift modulo boundary terms by the graph and subobject construction at that same anchor. An ordinary transport relation lifts by extending in the smaller closure and taking the same extension for both anchors. This gives an inverse to restriction modulo terms supported on the union of the fibres.

By disjointness and filtration by powers of their ideals, such boundary terms are sums of terms from single fibres. A sheaf killed by one of these ideals may have several irreducible support components in the fibre; they are invariant since the torus is connected and irreducible (take the closure of its product action on each component).

Filter by the component ideals as for \eqref{eq:leadingG}, so each quotient can be anchored at that component and then represented from the whole fibre anchor using \eqref{eq:transportM}. For an ordinary starting anchor the coefficient in this representation is exactly its transport to the site. This proves the kernel assertion. Joint detection follows using injectivity of $T_a-1$ in Proposition~\ref{prop:Ktest}, which persists under tensoring with $V$ over $\C$.
\end{proof}

\subsubsection{The two restrictions}

\sectionopening{Here we identify the two restrictions of a coherent class with the pairings computed in Section~\ref{sec:opptrace}.}

For $y=[\OO_{Y'}]$ one of the invariant core classes used in Proposition~\ref{prop:sitetest}, the map $(\delta_y\otimes1)R_c$ factors through $J$ by Proposition~\ref{prop:resker}. Its value on an ordinary class is computed by restricting to $Z^\circ$, taking the coefficient to the site trivialization and applying $\delta_{c,y}(j_c)_*$. Indeed it suffices by \eqref{eq:leadingG} and dimension induction to check structure classes of integral subvarieties $W$ with coefficients at their generic points.

Lift such a class by the structure sheaf of the closure of $W\times T_*$. In chart $c$ this is $\OO_{\widetilde W_c}$ with the other invertible factors. Here $\ker v_c=0$ and, after forgetting the action, $\operatorname{coker}v_c=\OO_{W_c^0}$; apply the last assertion of Proposition~\ref{prop:sitetest}. The argument also shows that the result on the $\Pi_j$ projection of an ordinary dimension-$j$ structure class is precisely the Euler pairing of \eqref{eq:sitesp} with its pure class by \eqref{eq:spEuler}.

\begin{theorem}\label{thm:finiteG4}
Let the parameter and the function $f$ be as in Theorem~\ref{thm:tworelations}. For $c=(a,g)$ write $f_c=f(g\mathcal I)$. There are classes $E_0,E_1\in\mathcal A$ such that for every $c$ of side $a$
\begin{equation}\label{eq:concreteG4}
       JE_a=\xi_a^\circ,\qquad R_c E_a=x_a\otimes f_c,\qquad
       (\delta_y\otimes1)R_c E_{\bar a}=b_a'\psi_a(y) f_c
\end{equation}
for the indicated family of pairings, where $x_a=\sum_d x_{a,d}$ and $b_a'$ is as in \eqref{eq:bopposite}. The family detects modulo $T_a-1$ and contains the retracing class on side zero. One can take $E_a$ supported on the union of the closures of $C_c\times T_*$ over sites of that side.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:profile} and the proof of \eqref{eq:Krestrict} take an expression of the whole equivariant class $\mathcal P(C_a)$ as a finite sum
\[
                  \sum_{Y',l} n_{Y',l}\,T_a^l[\OO_{Y'}]
\]
on invariant reduced core subvarieties $Y'$ with scalar coefficients. For each site on this side take the structure sheaf of the closure of $\psi_{a,g}(Y')\times T_*$, twisted by $T_c^{l-1}$. Give it the coefficient $\rho(\epsilon_g(x))f_c$ at the ordinary generic anchor $x$ of $\psi_{a,g}(Y')$. Sum with the indicated coefficients over the terms and over the sites of this side to obtain $E_a$.

Its own restriction is the desired one by \eqref{eq:sitesame}, since the cokernel in \eqref{eq:twoT} gives the remaining twist by $T_a$. The other sites on this side have disjoint cores, hence give zero there.

After forgetting the action the expression on $S$ gives the pure class of $V_a$ in the group with support. This group may be computed on the reduced support by filtering coherent sheaves with that support by powers of its ideal. The inverse from supported classes to classes on the reduction sends each sheaf to the sum of the factors of any filtration killed on each quotient by the ideal.

It is independent of the choice, since two filtrations have isomorphic further subquotients from intersections. Explicitly for increasing filtrations $M_i,N_j$ the double factors are
\[
     (M_i\cap N_j)/
          \big((M_{i-1}\cap N_j)+(M_i\cap N_{j-1})\big).
\]
They are computed on the reduction. Additivity follows by concatenating a filtration of a subobject with the preimages of one on its quotient. Under this identification the operator \eqref{eq:thetaF} computed on $Z$ with core support agrees with the smooth operator computed on $B$ with that support, by \eqref{eq:truncsym}, the agreement of tangent factors and functoriality of closed direct image for Frobenius.

These assertions apply before inserting coefficients, and then with the compatible section given on the site chart by $\epsilon_g$. To see this explicitly for a reducible core, filter a sheaf on it by sheaves on reduced integral subsets as in \eqref{eq:leadingG}, keeping the full classes of the factors. For a factor supported in such a subset give it the anchor of that subset and the prescribed coefficient there.

On intersecting two filtrations, further decompose each common quotient into factors supported in integral subsets of the intersection. The two transports to the new anchors agree by \eqref{eq:compatiblelabels}. This gives an additive map independent of filtration, commuting with twists and Frobenius direct image by keeping the same anchors. Hence forgetting the action in $E_a$ gives $\xi_a^\circ$ exactly.

To compute the opposite restriction against $y$ use the factorization through $J$ just proved, expanding $\xi_{\bar a}^\circ$ by a representative of $V_{\bar a}$ on the sending core. For each component, \eqref{eq:spEuler} gives the pairing with the pure class of its specialization. Theorem~\ref{thm:sitegraph} and Proposition~\ref{prop:rottrace}, after summing over components, give \eqref{eq:oppvalue} for each in-range sending site.

Components missing the receiving chart give no term as already proved, and sites out of range cannot meet the receiving core. On each contributing anchor $x$ in both charts, the coefficient is
\[
              \rho(\epsilon_g(x)^{-1}\epsilon_{g'}(x)) f(g'\mathcal I)
                         =f(\gamma_{gg'}g'\mathcal I)
\]
by \eqref{eq:chartlabels}. Thus the summation is exactly that of \eqref{eq:bopposite}. 
\end{proof}

\subsubsection{The corrected classes}

\sectionopening{Here we correct the classes on the special fibres by the powers prescribed in Section~\ref{sec:moment}.}

Use the positive parameters of Section~\ref{sec:moment} and write
\[
                  P_*=NA,\qquad E_a^*=Ne_a,\qquad W_a^*=Nw_a .
\]
For this subsubsection $W_a^*$ denotes an integer. In additive notation for equivariant lines set
\begin{equation}\label{eq:twoglobal}
              m_a=(P_*+1)F_a+F_{\bar a}
                     +\sum_{i(c)=a} E_a^*\,\mathbf e_c
                     -\sum_{i(c)=\bar a} W_{\bar a}^*\,\mathbf e_c ,
\end{equation}
where $\mathbf e_c$ is the fibre character of weight $+1$ at site $c$ and $i(c)$ is its side. Write $A_a$ for twist by $-m_a$. At a site of side $a$ the restrictions of $A_a,A_{\bar a}$ are respectively
\[
         L_a^{-a_a}T_a^{E_a^*},\qquad
         L_a^{-(P_*+1)a_a} T_a^{-W_a^*}.
\]
Thus on the summands of Theorem~\ref{thm:profile} these have exactly the exponents $v_{a,d},u_{a,d}$ of (G3). On the ordinary part both are products of line twists by $F_0,F_1$, so
\[
                   J(A_{\bar a}-1)^h E_a=0
\]
for $h\ge k_0+|W|$ by Corollary~\ref{cor:openlinesZ}(d), as in application (2) after it.

\begin{corollary}\label{cor:finiteG5}
Keep the parameter and function of Theorem~\ref{thm:finiteG4} and take $h\ge k_0+|W|$. Assume $v_{a,d}>0$ on the full lists in \eqref{eq:retlift} and
\[
                 R_0(N)R_1(N)=b'_0 b'_1>0 .
\]
Put $r_a'=(-1)^hR_a(N)$, $\beta'_0=b'_0$, $\beta'_1=-r'_0$, and use the polynomials $P_a$ and classes $t_a$ of (G3). There exist $\Xi_0,\Xi_1$ in $\mathcal A$ with
\begin{align}
 J\Xi_a&=\beta'_a\xi_a^\circ,&
       \sum_a(A_{\bar a}-1)^h\Xi_a&=0,\label{eq:finiteG5}\\
 R_c\Xi_a&=P_a(T_a)x_a\otimes(\beta'_a f_c),&
 R_c\Xi_{\bar a}&=-t_a\otimes(\beta'_a f_c)
                           \qquad(i(c)=a).\nonumber
\end{align}
Each $\Xi_a$ can be represented with support in
\begin{equation}\label{eq:finiteXi}
   \mathcal Z_a=
       \bigcup_{i(c)=a}\overline{C_c\times T_*}
                         \ \cup\ \bigcup_{i(c)=\bar a}D_c^0 .
\end{equation}
\end{corollary}
\begin{proof}
Start with $E'_a=\beta'_a P_a(T)E_a$. By (G3), \eqref{eq:concreteG4} and $P_a(1)=1$, at $i(c)=a$ all the indicated pairings kill
\[
                     R_c E'_{\bar a}+t_a\otimes(\beta'_a f_c),
\]
since $\beta'_{\bar a}b_a'+\beta'_a r_a'=0$. By Proposition~\ref{prop:Ktest} (expanding the finitely many coefficients in a basis of their span) this vector is $(T_a-1)u_c$. Put $\Xi_{\bar a}=E'_{\bar a}-\sum_{i(c)=a}I_cu_c$. Proposition~\ref{prop:resker} gives the asserted restrictions, and the corrections have the allowed supports. The sum in \eqref{eq:finiteG5} vanishes after $J$ by the ordinary calculation and after each $R_c$ by (G3), hence vanishes by joint detection.
\end{proof}

This proves (G4) and (G5) on $\mathcal X$ without assuming a common smooth neighbourhood for different sites. The support assertion concerns representatives; the relation itself holds in the coefficient group of all of $\mathcal X$, so its verification need not take place in the smooth part. A degree argument must preserve the relation with that scope.

\subsection{A twist-invariant class and its degree}\label{sec:finiteG6}

\sectionopening{In this subsection, we construct a class fixed by twisting from the corrected classes of Section~\ref{sec:finiteG5} and calculate its degree on a projective variety.}

We complete the class of Section~\ref{sec:moment} on an explicit open of a projective bundle and compute its degree on a smooth projective test variety. The dimension assertion after restriction to the test variety is distinct from the vanishing of this degree.

\subsubsection{The bundle and the identity}

\sectionopening{Here we lift the identities of Section~\ref{sec:finiteG5} to the projective bundle associated with the two lines.}

Take the bundle $\mathscr P\to\mathcal X$ of quotient lines of
\[
                     m_0^{\oplus h}\oplus m_1^{\oplus h},
\]
where $m_i$ is the line of \eqref{eq:twoglobal}. Write $\omega$ for the tautological quotient line and $X_{i,l}$, $1\le l\le h$, for its quotient coordinates, equivariant sections of $\omega-m_i$ in additive notation. Call block $i$ nonzero if $X_{i,l}\ne0$ for some $l$, and with $\mathcal Z_i$ of \eqref{eq:finiteXi} put
\[
   \mathscr W=\mathscr P\setminus\bigcup_{i=0,1}\{\text{base point in }\mathcal Z_i,\ X_{\bar i,1}=\cdots=X_{\bar i,h}=0\}.
\]
Over $D_c^0$ with $i(c)=i$, block $i$ is nonzero since $D_c^0\subset\mathcal Z_{\bar i}$.

Form $\mathcal B$ on this open with the same equivariant presentation as $\mathcal A$ and the coefficient transport pulled back by projection: send an invariant anchor to the generic point of its image closure and use the transport between those images. The bar of a specialization maps into the bar of the previous image by continuity. Flat pullback to the projective bundle followed by restriction gives $p^*:\mathcal A\to\mathcal B$.

Use as new anchor the generic point of the bundle over the old anchor closure when this bundle meets the open, and zero otherwise. This is valid because a projective bundle over an irreducible scheme is irreducible, and the new anchor specializes to the new anchors over any smaller closures that still meet the open. Flatness follows in the usual affine charts of the bundle, and the coefficient relations and exact sequences are preserved.

\begin{proposition}\label{prop:finiteG6}
Under the assumptions of Corollary~\ref{cor:finiteG5}, write $U$ for twist by $\omega$ on $\mathcal B$ and abbreviate the pulled line actions by their original names. Then
\begin{equation}\label{eq:finiteG6}
                         (UA_{\bar i}-1)^h p^*\Xi_i=0
                                        \qquad(i=0,1).
\end{equation}
Consequently the class
\begin{equation}\label{eq:finitePhi}
 \Phi=\sum_{i=0,1}\sum_{l=0}^{h-1}
       (UA_{\bar i}-1)^l(A_{\bar i}-1)^{h-1-l}A_{\bar i}p^*\Xi_i
\end{equation}
is fixed by $U$.
\end{proposition}
\begin{proof}
Use the representatives with support in \eqref{eq:finiteXi}. At each point of their pullback support some coordinate of block $\bar i$ is a local unit, so the Koszul complex of $X_{\bar i,1},\ldots,X_{\bar i,h}$ tensored with the sheaf is exact (contract with the inverse of that coordinate). It is equivariant, with the same anchor and coefficient throughout, and its alternating sum gives $(1-(UA_{\bar i})^{-1})^hp^*\Xi_i=0$; multiplying by $(UA_{\bar i})^h$ gives \eqref{eq:finiteG6}. Since $(U-1)A_{\bar i}=(UA_{\bar i}-1)-(A_{\bar i}-1)$, the sum \eqref{eq:finitePhi} telescopes:
\[
   (U-1)\Phi=\sum_{i=0,1}\big((UA_{\bar i}-1)^h-(A_{\bar i}-1)^h\big)p^*\Xi_i=0
\]
by \eqref{eq:finiteG6} and \eqref{eq:finiteG5}.
\end{proof}

\subsubsection{The projective test variety}

\sectionopening{Here we use the retracing gallery of Section~\ref{sec:rankprofile} to calculate the restriction of the class to a smooth projective variety.}

Fix a site $c$ of side zero and take $Y'\subset S$ to be the retracing copy of $P_D$ in Theorem~\ref{thm:profile}. It is smooth integral projective of dimension $L$. Write $Y=\psi_{0,g}(Y')\subset Z$. After removing the free torus factors of the ordinary part of $\mathscr W$ by the unit section, $m_i=(P_*+1)F_i+F_{\bar i}$ there. Take sections $s_i$ of $P_*F_i$ on $Z$ nonzero on every own core; such $s_i$ exist as pullbacks from $P$ by $q_{r_i}$, since the chosen power of $\mathcal D_P$ is generated and the marked points are finite over the infinite field $k$.

Over $Y$ impose
\begin{equation}\label{eq:graphdet}
                  s_0 X_{0,l}=s_1 X_{1,l}\qquad(1\le l\le h).
\end{equation}
Both sides are sections of $\omega-F_0-F_1$. In local trivializations $s_0$ is a unit, so $X_{0,l}=(s_1/s_0)X_{1,l}$ and the second block cannot vanish. Projection onto this block gives
\begin{equation}\label{eq:graphprod}
         V_c=Y\times\mathbb P^{h-1},\qquad
                   (\omega-m_1)|_{V_c}=\OO_{\mathbb P^{h-1}}(1)
\end{equation}
with the pullback understood: the quotient factors through $h$ copies of $m_1$, using $s_1/s_0$ on the corresponding copies of $m_0$. The entire product lies in the ordinary open; where $s_1=0$ the point is off all side-one cores, and where $s_1\ne0$ both blocks are nonzero.

To define a degree homomorphism on $\mathcal B$, restrict to the ordinary part over $Z^\circ$ at $c$, remove the free factors and put the coefficients into the site trivialization. Use the closed embedding of the bundle there into the smooth projective bundle \emph{over} $\mathcal S_c$ given by the extensions of the two lines in Section~\ref{sec:localgrade}.

Before restricting to the chosen open this is a closed immersion by base change of $j_c$. Removing from the smooth bundle the closed complement of the chosen open in the embedded bundle gives a smooth neighbourhood in which the embedding remains closed with image containing $V_c$. Apply closed direct image there, and then derived restriction to $V_c$, taking alternating Tor classes as in Section~\ref{sec:tests}. The result is a map
\[
                 \operatorname{res}_{V_c}:\mathcal B
                                     \longrightarrow G_0(V_c)\otimes V.
\]
Put $\deg_{V_c}=\chi_{V_c}\circ\operatorname{res}_{V_c}$, componentwise in the complex vector space $V$; no equivariance is kept on $V_c$.

All these operations are additive. An anchor meeting the chosen ordinary chart projects to a point in $Z^\circ$ at which the site trivialization is defined. Taking that trivialization respects transport by \eqref{eq:compatiblelabels}. Finite Tor amplitude follows as in Proposition~\ref{prop:sitetest}, since on a bundle chart there are just further independent affine coordinates.

A different choice of the trivialization at the generic point of this test variety multiplies the answer by the corresponding invertible transport.

For an ordinary class $x$ on $Z$ with coefficients let $\iota_c^!x$ be its restriction to $Z^\circ$ in the site trivialization followed by closed direct image under $j_c$ and derived restriction to $Y'$ in $\mathcal S_c$, identifying $Y'$ with $Y$. For $x'\in\mathcal A$ we have
\begin{equation}\label{eq:basegraph}
              \operatorname{res}_{V_c}(p^*x')
                       =\pi^*\iota_c^!(Jx'),\qquad \pi:V_c\to Y .
\end{equation}
Indeed flat bundle pullback commutes with closed direct image in this square by tensoring modules on each affine bundle chart. A locally free resolution on $\mathcal S_c$, pulled up to the smooth bundle and restricted to $V_c$, is the $\pi$-pullback of its restriction to $Y'$, independently of the section ratios in \eqref{eq:graphdet}; flatness of $\pi$ gives the formula.

\begin{theorem}\label{thm:nonzeroV}
For the data of Corollary~\ref{cor:finiteG5} the class $\operatorname{res}_{V_c}\Phi$ is in the span of classes of closed points with coefficients. Its degree is
\begin{equation}\label{eq:nonzeroV}
   \deg_{V_c}\Phi
     =b'_0\left(\sum_d\mu_{0,d}-r'_0\right)(-1)^{b+L} f_c .
\end{equation}
Here $b=|\Phi^+|$ is the number of positive roots of the product, as in Section~\ref{sec:words}.
Thus $\deg_{V_c}\Phi\ne0$ if $R_0(N)\ne(-1)^h\sum_d\mu_{0,d}$. All conclusions remain true upon restricting the classes to any smaller invariant open containing the inverse image of $V_c$ in the ordinary part.
\end{theorem}

\begin{proof}
By construction $\mathcal F_Z\xi_i^\circ=Q^L\xi_i^\circ$. Hence
\[
              F_Y^*\iota_c^!\xi_i^\circ=Q^L\iota_c^!\xi_i^\circ
\]
by Proposition~\ref{prop:correctF} and functoriality of pullback of locally free resolutions, since both smooth schemes have flat absolute Frobenius and the inclusion commutes with it. On $G_0(Y)$, filtered by dimension of support, $F_Y^*$ acts on the dimension-$j$ graded piece by $Q^{L-j}$ (Section~\ref{sec:cycleswithcoeff}); since $Q^{L-j}\ne Q^L$ for $j>0$, descending through the graded pieces gives $\iota_c^!\xi_i^\circ\in G_0(Y)_{\le0}$.

Since a line twist fixes a point class, \eqref{eq:basegraph} and \eqref{eq:finiteG5} show that all pulled base twists act trivially on the restrictions of $p^*\Xi_i$. Twisting commutes with the restriction used here since the lines have extensions to the smooth bundle.

Only the last term of each inner sum of \eqref{eq:finitePhi} survives, giving
\[
       \operatorname{res}_{V_c}\Phi
        =(U-1)^{h-1}\pi^*\iota_c^!
                      (\beta'_0\xi_0^\circ+\beta'_1\xi_1^\circ),
\]
where $U$ now twists by the restricted quotient line. On each fibre $\mathbb P^{h-1}$ over a point of $Y$ this line is $\OO(1)$, and $(U-1)^{h-1}[\OO_{\mathbb P^{h-1}}]$ is the class of a reduced point: by the hyperplane sequence $(U-1)[\OO_{H'}(e)]=[\OO_{H''}(e+1)]$ for a hyperplane $H''\subset H'$, and $h-1$ independent cuts leave a line on a point (no cuts if $h=1$).

Taking Euler characteristics, each fibre point contributes one. By the factorization through $J$ in the paragraph ``The two restrictions'' before Theorem~\ref{thm:finiteG4}, the result is
\[
             (\delta_{[\OO_{Y'}]}\otimes1) R_c(\Xi_0+\Xi_1).
\]
Then \eqref{eq:finiteG5}, $P_0(1)=1$ in (G3), the value of $\delta_y t_0$ there and the retracing class of Theorem~\ref{thm:profile} yield \eqref{eq:nonzeroV}. The exceptional value is as stated since $r_0'=(-1)^h R_0(N)$, $b'_0 b'_1>0$ and $\|f_c\|=1$. Restriction to the indicated smaller opens preserves the identities, and all terms in the degree computation are local about the test variety before taking Euler characteristic.
\end{proof}

\subsubsection{The degree question on the original space}\label{sec:missingdegree}

\sectionopening{Here we isolate the degree vanishing still needed for the signed moment argument of Section~\ref{sec:moment}.}

For a fixed $\mathscr W$ and $c$, define the complex vector space
\begin{equation}\label{eq:degreedomain}
 \mathcal H_c=
    \{x\in\mathcal B:(U-1)x=0,\
      \operatorname{res}_{V_c}x\in G_0(V_c)_{\le0}\otimes V\}.
\end{equation}
All maps defining $\mathcal H_c$ exist for the finite construction above. It suffices to prove $\deg_{V_c}|_{\mathcal H_c}=0$, and even only on the classes \eqref{eq:finitePhi} with the restrictions and supports of Section~\ref{sec:finiteG5}; the latter formulation may use additional structure of those classes. We give the exact dependence on the parameters.

\begin{remark}[Detailed steps of the geometric route]\label{rem:geomgaps}
The following steps of Sections~\ref{sec:galleries}--\ref{sec:transmember} are proved in detail at the places indicated:
\begin{enumerate}[label=(G\alph*)]
\item the check of the hypotheses of Theorem~\ref{thm:ann} in the proof of Theorem~\ref{thm:tworelations}, with the strengthened statement of Theorem~\ref{thm:chamber};
\item relation \eqref{eq:rotate} for the traces of Lemma~\ref{lem:posoperator}, by graded traces on the endpoint modules;
\item the slope asymmetry of Section~\ref{sec:separation} on the finite models $Z_i$, with a separate comparison on a smooth ambient neighbourhood under the hypotheses of Corollary~\ref{cor:gcost};
\item the open annihilation on the reduced support, Corollary~\ref{cor:openlinesZ};
\item the chart on the enlarged tower and the tangent surjectivity in Lemma~\ref{lem:plustower}, in the paragraph after its proof.
\end{enumerate}
Two further steps of Sections~\ref{sec:tests}--\ref{sec:finiteG6}, that only real roots occur in the denominators of $\int_{z_a}v_dC'_j$ and that $\mathcal P(C_a)$ vanishes at nonreturns, are proved in the paragraph before Lemma~\ref{lem:tested} and in the proof of Theorem~\ref{thm:profile}, respectively.
The identity $X_{\bar a}A_y^\vee X_{\bar a}=b_a(A_y)X_{\bar a}$ is proved in the subsubsection ``Summation with transport'' from $X_1=X_0^\vee$.
The inequality $\alpha\beta/Q^L\ge1$ used to rescale the interval is proved in Corollary~\ref{cor:twoconst}.

The transfer of the coherent classes and of \eqref{eq:finitePhi}, \eqref{eq:nonzeroV} to the enlargement is proved in the paragraph after the kernel check of Lemma~\ref{lem:plustower}.
That $\mathcal X^+$ has the same scheme special fibres as $\mathcal X$ is proved in the paragraph defining $\mathcal X^+$. The regularity of the global clearings by powers of $\Sigma_c$ is proved from Lemma~\ref{lem:vertorder} in Section~\ref{sec:polaropen}. In the proof of \eqref{eq:forbidbase} the family core $\times\A^1$ is shown to be a closed subscheme of the chart at $c$ through the point used.

The exponent $P_*/B_\circ$ in Section~\ref{sec:polaropen} is an integer, since $P_*=NA$ and $N$ is taken divisible by $B_\circ$.
\end{remark}

\begin{theorem}[Reformulation as one degree vanishing]\label{thm:onlydegree}
Fix the product projectors chosen in Section~\ref{sec:ann} and the integer length bound $k_0$. Set $h=k_0+|W|$ on the product. For all sufficiently large $Q$ at fixed $p$ take the word, chamber and line data above at each place satisfying \eqref{eq:radii}. Choose $D_i$ independently of $Q$ to bound the divided exponents $|d|/q_i$ of the full lists.

By \eqref{eq:massprojector}, $|d_a(x)|/q_a=|\xi(l(x))|$. Thus $\max_x|\xi(l(x))|$, over the endpoints $x$ of the corresponding half word, bounds the full list, including the selectors of zero mass. The half words of length $L$ were fixed in Section~\ref{sec:ann} before choosing $Q$, so these bounds and $M_i=2^L$ are independent of $Q$. Corollary~\ref{cor:uniformwords} separately bounds the initial segment lengths. The bounds $D_i$ may be increased by any fixed amount before making the numerical choices. Suppose that for each
\[
      A,e_i,w_i\in\Z_{>0},\qquad
      50e_i\le A s q_i,\qquad
      w_i\ge50A(a_iD_i+s)q_i
\]
there are arbitrarily large common integers $N$ with the following property. For every spectral point with length at most $k_0$ at this place, whenever the hypotheses of Corollary~\ref{cor:finiteG5} hold, the class \eqref{eq:finitePhi} satisfies $\deg_{V_c}\Phi=0$, cf.\ \eqref{eq:nonzeroV}, at a site $c$ of side zero. Then the estimate \eqref{eq:omit} of Hypothesis~\ref{hyp:gap} holds for this product projector and this $k=k_0$, with loss $r=|W|$.

In particular, if this vanishing assertion holds for every residue characteristic $p$, every product projector $P\boxtimes P'$ of the prescribed decompositions and second factors, and every $k_0\ge0$, then Hypothesis~\ref{hyp:gap} holds, and Question~\ref{q:global} has an affirmative answer.
\end{theorem}
\begin{proof}
Use Corollary~\ref{cor:uniformwords} for the bound on the initial segment lengths, and take $R$ in \eqref{eq:radii} with $d=2L$. These choices and the resulting ramification threshold are independent of the interval and spectral point. The open set of length at most $k_0$ contains the specified centre, by that corollary. At the chosen place impose \eqref{eq:separation} and fix the lines with \eqref{eq:sharpnew}. We may take $Q\ge Q_*$, with $Q_*$ the threshold of Section~\ref{sec:finitejets}, which depends only on the fixed words at $p$.

The mass bounds of \eqref{eq:massprojector} use $M_i=2^L$, $U_i=q_i$ and $b<h$. By \eqref{eq:sharpnew}, $a_0/s\le2Q$ and $a_1/s\le2$, so Section~\ref{sec:moment} gives $B_*\le C'Q^h$ with $C'$ independent of the place and $Q$. Given any nonempty interval with lower endpoint at least $C'Q^h$, multiply its endpoints by $\lambda=\alpha\beta/Q^L\ge1$. The signed moment calculation gives $A,e_i,w_i$ as in the statement for which, for all sufficiently large $N$, the product $R_0(N)R_1(N)$ is in that scaled interval and $R_0(N)\ne(-1)^h\sum_d\mu_{0,d}$.

Increase the lower threshold for $N$ so that $v_{i,d}>0$ on the full lists, including the zero masses. Choose one of the common $N$ of the hypothesis.

If the original interval value $R_0(N)R_1(N)/\lambda$ were attained by the squared trace at any such spectral point, the product formula \eqref{eq:bopposite}, whose specialization is constructed in Theorem~\ref{thm:finiteG4}, would give the positive product equality in Corollary~\ref{cor:finiteG5}, and Theorem~\ref{thm:nonzeroV} a nonzero degree at every side-zero site, contrary to the hypothesis.

Hence this value is omitted, with loss $|W|$ independent of the tensor power. The last implication follows from Theorem~\ref{th:conditional}.
\end{proof}

By Theorem~\ref{thm:nonzeroV}, on the chosen tuples with $r'_0\ne\sum_d\mu_{0,d}$, attainment of the indicated product forces $\deg_{V_c}\Phi\ne0$. On these tuples vanishing for the particular classes of the theorem is equivalent to omission of the constructed values. This reformulation supplies no independent reason for vanishing. Section~\ref{sec:conecounter} shows why such a statement on \eqref{eq:degreedomain} would be delicate on a singular support.

The argument of Sections~\ref{sec:gxhincone}--\ref{sec:gxhvalue} passes to an incidence smooth along the prescribed support and uses only the resulting classes.

\subsubsection{A singular example}\label{sec:conecounter}

\sectionopening{Here we show by a singular example why the twist identity of Section~\ref{sec:finiteG5} alone cannot imply the desired vanishing.}

One cannot derive the proposed vanishing just from coherent twist invariance, a very ample line and the existence of a smooth neighbourhood of a transverse test variety, as the following example with scalar coefficients shows. Let
\[
       X=\{x_0x_3=x_1x_2\}\subset\mathbb P^4_k,\qquad
       D=X\cap\{x_4=0\},\qquad P=[0:0:0:0:1].
\]
This is the projective cone on the Segre surface $D\simeq\mathbb P^1\times\mathbb P^1$. It is integral, since the determinant is a primitive linear polynomial in $x_3$ over the factorial polynomial ring of the other variables. It is smooth off $P$, since the partial derivatives $x_3,-x_2,-x_1,x_0,0$ of $x_0x_3-x_1x_2$ have no common zero on $X$ other than $P$. Choose lines $C_1,C_2$ of the two rulings meeting at $z$, and the two plane cones $P_i$ on $C_i$. Put
\[
               x=[\OO_{P_1}]-[\OO_{P_2}]\in G_0(X).
\]
Twisting by $\OO_X(1)$ fixes $x$, even in the group with support on $P_1\cup P_2$: by the hyperplane sequence for the common line $\overline{Pz}$,
\[
   [\OO_{P_i}(1)]-[\OO_{P_i}]=[\OO_{\overline{Pz}}(1)]\qquad(i=1,2).
\]

Take the test variety $C_2\subset D$. The hyperplane $D$ is smooth, its defining section has nonzero differential along $C_2$ in $X$, and $X$ is smooth near $C_2$. Restrict first to $D$ (by $x_4$, regular on each plane) and then to $C_2$ (by the ruling coordinate):
\[
   x|_D=[\OO_{C_1}]-[\OO_{C_2}],\qquad
   [\OO_{C_1}]|_{C_2}=[\OO_z],\qquad
   [\OO_{C_2}]|_{C_2}=1-\OO_{C_2}(-C_2)=0,
\]
the last since $C_2$ is a fibre of a projection, with trivial normal line. Hence $x|_{C_2}=[\OO_z]$, supported in dimension zero and of degree one.

The relation uses the common line $\overline{Pz}$ through the singular point $P$, so smoothness on the test variety alone would leave a gap. The example concerns these general sufficient conditions and makes no assertion about the existence of an offending spectral point.

\subsection{Extending sections across the special fibres}\label{sec:weightsites}

\sectionopening{In this subsection, we extend sections of prescribed weights to the special fibres of the bundle in Section~\ref{sec:finiteG6}.}

We select an invariant open inside $\mathscr W$ with the same ordinary part. After adjoining the trivializations of the lines it has a finite homogeneous coordinate presentation with a projective quotient and a generated power of $\omega$. We also extend the equations of the test variety to that presentation. All these results allow a singular ordinary support.

\subsubsection{The two scales of weights}

\sectionopening{Here we distinguish the two scales of weights entering the correction terms of Section~\ref{sec:finiteG5}.}

Retain the choices of Theorem~\ref{thm:onlydegree}. We write $i=0,1$ for a side and $c$ for a site of side $i$. Let $J_c$ on $Z$ be the pullback ideal of the marked point of $P$ under the chamber map $q_{r_i}$. Thus $V(J_c)_{\rm red}=C_c$. Here and below $q_i$ as a \emph{number} means $1$ or $Q$ as in Section~\ref{sec:negchart}. The scheme used in this subsection is the reduced $Z$ with the actual marked ideals $J_c$.

The generating and separating systems for the lines $F_i$ are taken from $P$. In particular some sections of $F_i$ have no common zero off its own cores and belong to $J_c^s F_i$ at every site of side $i$, by Lemma~\ref{lem:separate} with the exponent in \eqref{eq:sharpnew}. Equivalently use Corollary~\ref{cor:recordsep} and take $Q$th powers after restriction. The line on $P$ whose pullback is $F_i$ is ample and generated.

Choose the matrix open $O$ of Section~\ref{sec:localfamily} principal affine about $1$, avoiding all the other $\sigma$-fixed matrices. Shrink $P^\circ,Z^\circ$ correspondingly. This is possible since the fixed set is finite and the image of the original $P^\circ$ is closed in the original open. The deletion in \eqref{eq:localLangmatrix} is now unnecessary. All earlier results hold with this choice, including the full zero fibre.

For a linearized line on a tower, a section $\eta$ of weight $j$ means
\[
           (T_z^B)^{-1}\eta(T_z^B m')=z^j\eta(m'),
\]
using the action on fibres on the left. For functions this gives the point scaling weights. Some generating system for $\lambda_i$ on $\mathcal U_i$ consists of sections of weights $|j|\le d_i^* q_i$, for an integer $d_i^*\ge1$ independent of $Q$: take the maximal minors in the fixed interval on the first half, including the normalization in \eqref{eq:detflag}.

The weights are differences of sums of coordinate weights from finite sets. On side one use the $Q$th powers on that half. The indices and interval of a based half are fixed before choosing $Q$.

Increase the fixed $D_i$ if necessary so that $D_i\ge d_i^*+1$. Put
\begin{equation}\label{eq:margin}
      R_i^0=a_i d_i^*q_i,\qquad R_i^+=a_i(d_i^*+1)q_i .
\end{equation}
For all large $N$ the numerical hypotheses give
\begin{equation}\label{eq:marginbound}
    R_i^+<E_i^*,\qquad
    50E_i^*\le P_* s q_i,\qquad
    W_i^*>E_i^*+(P_*+2)R_i^+ .
\end{equation}
In fact $W_i^*\ge50P_*(R_i^++s q_i)$ and $E_i^*\ge N$. Constants below can depend on the fixed place, line systems and charts. The integer $N$ may range over all sufficiently large multiples of a common positive integer at that place. None of the choices depend on an eigenvector.

\subsubsection{Orders in the parameter}

\sectionopening{Here we relate equivariance to the order of vanishing in the parameter of Section~\ref{sec:localfamily}.}

A section of a line with internal index $\nu$ at $c$ is to be equivariant for the line twisted by $\nu\mathbf e_c$ of \eqref{eq:twoglobal}. After removing the other free factors, this means taking the ordinary section on the chart at $1$, expressing it in tower trivializations at $m'$ by the inverse action on fibres from $T_v^B m'$, and multiplying by $v^{-\nu}$, where $v=v_c$.

Indeed applying $z$ sends $(m',v)$ to $(T_z^B m',z^{-1}v)$ and introduces $z^\nu$ in addition to the action on the untwisted line. Write $\widetilde Z_c$ for the horizontal closure of Section~\ref{sec:finiteG5} and $Z_c^0$ for its scheme intersection with $v=0$. Its parameter $v$ is a nonzerodivisor on $\widetilde Z_c$ by the definition of scheme closure.

\begin{lemma}\label{lem:vertorder}
Suppose $l,q\ge0$ and an ordinary section of $F_{\bar i}^q$ on $Z^\circ$ belongs to $J_c^l F_{\bar i}^q$. One may include arbitrary powers of $F_i$ in the given near trivialization. The section extends regularly on $\widetilde Z_c$ for every internal index
\begin{equation}\label{eq:vorder}
                           \nu\le l q_i-q R_i^0-C
\end{equation}
for a fixed integer $C$ independent of $l,q$. Strict inequality in \eqref{eq:vorder} allows extension by zero on the entire special fibre in \eqref{eq:unioncharts}. A section pulled from the near chamber base extends for index zero with its marked value on that fibre. If the base section lies in the $l$th power of the marked point ideal, it extends on the closure up to index $l q_i$.
\end{lemma}
\begin{proof}
The map given by $H_0$ takes $\widetilde Z_c$ into $P^\circ\subset O$ since it does on the schematically dense ordinary part. Let $\mathfrak j$ be the ideal of $1$ there. We have
\begin{equation}\label{eq:vheight}
               \mathfrak j\OO_{\widetilde Z_c}\subset (v^{q_i}).
\end{equation}
Indeed $\mathfrak j$ is generated by the entries of $H_0-1$ in the truncated coefficient space, and in \eqref{eq:localLangmatrix} $T_{v^{q_i}}p_0-1\equiv0\bmod v^{q_i}$, since the unscaled weights are positive integers. Hence $H_0-1\equiv\sigma(H_0-1)\bmod v^{q_i}$, i.e.\ $\mathfrak j\OO_{\widetilde Z_c}\subset\mathfrak j^Q\OO_{\widetilde Z_c}+(v^{q_i})$. As $\mathfrak j$ vanishes at $v=0$, Nakayama's lemma on the local rings there gives \eqref{eq:vheight}, and with it the orders for near pullbacks.

We use the following consequence of the calculation in Section~\ref{sec:linearjets}. On a projective scheme over a noetherian affine base, a multigraded sheaf of algebras generated by finitely many homogeneous global sections has a section algebra finite as a module over the polynomial algebra of these generators over the base. The same holds for the sections of a finite graded module sheaf. Indeed the relative spectrum embeds as a closed subscheme of the product with the affine generator space, and is projective over that affine space. Apply \cite[Lemma 16.1(3), pp.~42--43]{Coh} there to the coherent sheaf of the module, and compute the direct sum on the original scheme by the affine projection. Sections commute with this direct sum by a finite affine cover.

When a torus acts one can take weight components of the finitely many module generators; here affine covers by nonvanishing eigenforms give the weight decomposition, by taking the finitely many components on such a cover and using uniqueness on the overlaps.

First let $l=0$. Some index works by clearing powers of $v$ on a finite cover of $\widetilde Z_c$. If there is a largest such integer $j$, the lifted section at that index is nonzero on $Z_c^0$. Otherwise divisibility by $v$ there gives a further lift, since the quotients are unique and glue. Its restriction is a weight $j$ section of $\lambda_i^{a_i q}$ by the index convention.

The scheme $Z_c^0$ is closed in $\mathcal U_i$ and projective over the affine endpoint coordinates of Section~\ref{sec:negchart}, all of positive weights. Apply the preceding finiteness with the algebra of nonnegative powers of $\lambda_i^{a_i}$ restricted to $Z_c^0$, using products of $a_i$ weight generators. Every weight in degree $q$ is $\ge-qR_i^0-C_1$ for a fixed $C_1$: the module generators give a fixed lower bound, and at most $q$ line factors each lose at most $R_i^0$. If the index is unbounded there is nothing to prove. This argument keeps any nilpotents of the special intersection.

For general $l$ take the sheaf algebra with terms $J_c^l F_{\bar i}^q$ on $Z^\circ$, projective over the affine $P^\circ$. It is generated by the sections of $\mathfrak j$ and generators of the far line. Bound the first indices of module generators by $C_2$. Thus every such section is a sum of products of ordinary sections of $F_{\bar i}^q$ with elements of $\mathfrak j^{\max(l-C_2,0)}$. Use \eqref{eq:vheight} and the preceding case. Take a common $C\ge C_1+C_2q_i$ at every site.

With strict inequality the section is divisible by $v$ at the desired index. It glues with the zero section on the full special fibre, since for two ideals $I,J$ one has the exact sequence
\[
       0\longrightarrow A/(I\cap J)\longrightarrow A/I\oplus A/J
                              \xrightarrow{\ \text{difference}\ }A/(I+J)
                              \longrightarrow0 .
\]
For a near pullback with index zero the two sections agree on the intersection by \eqref{eq:vheight}. This proves the lemma even when $v$ is a zero divisor on the union.
\end{proof}

\subsubsection{Lifting a prescribed weight}

\sectionopening{Here we lift a section with prescribed weights for the two lines defining the bundle of Section~\ref{sec:finiteG6}.}

In this subsection use $[p',q;m,n]_i$ for the equivariant line $p'F_i+qF_{\bar i}$ with indices $m$ at all side-$i$ sites and $n$ at all opposite sites. The letter $p'$ is a horizontal exponent. A homogeneous section means an equivariant section of the line with all its specified indices.

\begin{proposition}\label{prop:vprescribe}
Let $p',q>0$ and suppose
\begin{equation}\label{eq:vroom}
         m+qR_i^0<p' s q_i,\qquad n+p'R_{\bar i}^0<0 .
\end{equation}
Fix $c$ on side $i$ and let $\eta$ be any weight $m$ section of $\lambda_i^{a_i q}$ on $\mathcal U_i$. For all sufficiently large integers $j$ there is a homogeneous section of $j[p',q;m,n]_i$ with value $\eta^j$ at $D_c^0$ after removal of the free factors, and zero at every other special fibre.
\end{proposition}
\begin{proof}
Choose a real number $t_0$ with
\[
          \max(0,(m+qR_i^0)/q_i)<t_0<p's
\]
and put $l=\lceil jt_0\rceil$. At $c$ prescribe the section $\eta^j$ pulled to $Z^\circ$ via \eqref{eq:siteembed} and its projection to $\mathcal U_i$. At all other same-side sites prescribe zero. These are actual local sections in the indicated near trivializations, hence formal sections along the scheme fibres defined by $J_c$, including at the other sites of this side.

Proposition~\ref{prop:linearjets} with $L=F_i,M=F_{\bar i}$ and trivial $D'$ supplies a single ordinary section of $jp' F_i+jq F_{\bar i}$ agreeing modulo the $l$th powers of the respective ideals, since $jp'\ge l/s+D_*$ for all large $j$. The hypotheses hold by the separation above and the trivializations on the near opens.

At $c$ the prescribed term in scaled trivializations is $v^{jm}\eta^j(m')$, so after division it extends on the entire smooth family. All errors on this side extend with value zero by Lemma~\ref{lem:vertorder} since $jm<lq_i-jqR_i^0-C$ for large $j$. At the opposite sites use the lemma with order zero since $jn<-jp'R_{\bar i}^0-C$. These sections glue by equality on the ordinary overlaps.
\end{proof}

For $u>0$ and $0\le t\le u$, the degree $u m_i+t m_{\bar i}$ has the four entries
\begin{equation}\label{eq:mixedv}
 \begin{aligned}
      p'&=(P_*+1)u+t,& q&=u+(P_*+1)t,\\
      m&=uE_i^*-tW_i^*,& n&=-uW_{\bar i}^*+t E_{\bar i}^* .
 \end{aligned}
\end{equation}
They satisfy \eqref{eq:vroom} even with $R^+$ in place of $R^0$: by \eqref{eq:marginbound}, and since $t$ has nonpositive coefficient in the first expression,
\[
    m+qR_i^+\le u(E_i^*+R_i^+)<2uE_i^*\le p's q_i/25,\qquad
    n+p'R_{\bar i}^+\le u(-W_{\bar i}^*+E_{\bar i}^*+(P_*+2)R_{\bar i}^+)<0 .
\]

At any point of $D_c^0$ choose a generator $\eta$ of $\lambda_i$ nonzero there, of weight $j_0$, and take
\[
                 u=W_i^*+(P_*+1)a_i j_0,\qquad
                 t=E_i^*-a_i j_0 .
\]
We have $u>t>0$ by \eqref{eq:marginbound}, since $|a_i j_0|\le R_i^0$. Then $q=W_i^*+(P_*+1)E_i^*$ and $m=a_i q j_0$. Proposition~\ref{prop:vprescribe} applied to $\eta^{a_i q}$ gives a nonvanishing section of a positive multiple of $u m_i+t m_{\bar i}$ there. With $t=0$ the proposition also gives a nonvanishing section of a positive multiple of $m_i$ wherever, for some $u>0$, a weight $uE_i^*$ section of $\lambda_i^{a_i u}$ is nonzero.

In both statements finite systems cover the indicated opens (noetherianity); the second concerns only its indicated open.

\subsubsection{The closed graph}

\sectionopening{Here we describe the closed graph of the projective variety used to compute the degree in Section~\ref{sec:finiteG6}.}

Put
\begin{equation}\label{eq:Hdegree}
       H_i=[P_*,0;0,-W_{\bar i}^*-E_{\bar i}^*]_i,\qquad
       E=m_i-H_i=F_0+F_1+\sum_c E_{i(c)}^*\,\mathbf e_c .
\end{equation}
The second expression is independent of $i$. Every pullback from the chamber base in degree $P_*F_i$ extends in degree $H_i$ for all large $N$, with its own marked values and zero on the opposite divisors, by Lemma~\ref{lem:vertorder}: its near index is zero, and $-W_{\bar i}^*-E_{\bar i}^*<-P_*R_{\bar i}^0-C$ at opposite sites for large $N$. We shall take $s_i$ as in \eqref{eq:graphdet} from among these sections and use the same notation for the extensions.

\begin{proposition}\label{prop:closedgraph}
The inverse image of $V_c$ with its free factors in the ordinary part is closed in $\mathscr W$. It belongs to the common zero scheme of the $h$ sections
\begin{equation}\label{eq:commonhyper}
                G_l=s_0 X_{0,l}-s_1 X_{1,l}
                          \quad\text{of }\omega-E.
\end{equation}
On an ordinary neighbourhood of this graph their relative differentials in the projective bundle are independent along the graph.
\end{proposition}
\begin{proof}
Both terms of $G_l$ have degree $H_i+(\omega-m_i)=\omega-E$, as $m_i=H_i+E$. On $D_{c'}^0$ of side $i$ the value of $s_i$ is a unit, that of $s_{\bar i}$ is zero, and some $X_{i,l}\ne0$ by the definition of $\mathscr W$; so the common zero scheme avoids all special fibres. The graph over $Y$ is closed in that zero scheme by closedness of $Y$ in $Z$. On any chart of a nonzero second-block coordinate the $h$ first-block coordinates are independent affine variables. Their Jacobian in the equations is $s_0$ times the identity after trivializations, invertible along the graph.
\end{proof}

\subsubsection{Keeping the tangent directions}\label{sec:plustower}

\sectionopening{Here we enlarge the construction using the thickenings of Section~\ref{sec:finitejets} to retain the tangent directions along the graph.}

The closed embedding \eqref{eq:siteembed} for the reduction need not retain every tangent direction of the ambient gallery tower. We keep all those directions for the equations of one further section, since a condition on the differential of an extension to a larger space has little force on a smaller space with a different tangent space.

Use $Z^+=Z_3$, $P^+=P_3$ of Sections~\ref{sec:finitejets} and \ref{sec:recorded}, with $4d\le R$ and $Q\ge Q_*$. Use the marked maps $p_{r_i,3}$, the lines $B_{r_i,3}^{Qc}$ in the notation of \eqref{eq:sharpnew}, and point ideals pulled back from $P^+$. Choose the common integer $u$ there sufficiently large for both levels. We keep $F_i,J_c$ for the corresponding lines and ideals when the level is specified.

\begin{lemma}\label{lem:plustower}
The construction of $\mathcal X$ by \eqref{eq:unioncharts} can be performed with $Z^+$ as ordinary base. It gives a scheme $\mathcal X^+$ with reduction $\mathcal X$ and the same scheme special fibres. All results of this subsection, including the orders and homogeneous lifts, hold on $\mathcal X^+$ with the same numerical hypotheses and possibly larger constants.

On the ordinary part the projected chart to $\mathcal U_i$ identifies tangent spaces at every point of the reduced core over $k$.
\end{lemma}
\begin{proof}
On the negative chart in $P^+$ the formulas for a negative trivialization are regular functions of the flag entries. They use the graph columns obtained from the projection minors in Section~\ref{sec:negchart}, one for each basis vector at the index of its own block. They give a group loop and recover the flag over $P^+$ itself. To check the equations use the defining kernel of Theorem~\ref{thm:recorded}.

On its reduced chart the assertion holds by Section~\ref{sec:projectivesupport}. On every contributing recorded flag it holds by restriction from the reduced unrestricted gallery towers in the proof of Proposition~\ref{prop:finitetower}. These maps jointly detect the equalities of functions, including on further opens, and the degrees of the polynomial trivializations and inverses have fixed finite bounds on the finite list.

This argument also justifies all flag subbundle equalities by taking their coordinate equations on the appropriate minor opens.

Choose $M'$ in Section~\ref{sec:localfamily} large enough for these bounds from the outset. The map $h$ on the enlarged chart is still an immersion by the same recovery of the full polynomial and flag. Choose a principal $O$ as above with this chart closed in it. The formulas of \eqref{eq:siteembed} now apply to the recorded lists in the tower. These are actual galleries over the base rings, and after translation the end trivialization is the full $(\sigma h)^{-1}h$.

Thus \eqref{eq:localLangmatrix} holds and the lists are recovered as before. The immersion argument uses the immersion of the recorded list in Theorem~\ref{thm:recorded}, and properness over $O$ again gives a closed embedding. The line comparisons of Section~\ref{sec:localgrade} hold by the same exact sequences on the recorded flags. For the projection to $\mathcal U_i$ the formulas are the inverse in \eqref{eq:jetchart} with $m=1$.

In particular every tangent vector at the core is detected there: for $y$ in the reduced core and $I$ the core ideal on either side, a $k[\epsilon]$-point centred at $y$ sends $I$ into $(\epsilon)$, hence $I^{[Q]}$ to $(\epsilon^Q)=0$; so it factors through the thickening by $I^{[Q]}$, and the tangent spaces at $y$ of the ambient scheme and of this thickening coincide.

The chart \eqref{eq:jetchart} with $m=1$, constructed on the enlarged tower as above, is an isomorphism of these thickenings over the reduced core. It therefore induces an isomorphism $T_yZ^+\to T_y\mathcal U_i$ on the ordinary chart with its free factors removed; in particular this map is surjective, which is the direction used in Theorem~\ref{thm:transmember}.

This reduces the tangent assertion to the existence of the chart on the enlarged tower, that is to the verification above that the inverse formulas satisfy the defining kernel of Theorem~\ref{thm:recorded}.

On replacing the ordinary list scheme by this closed enlargement, its scheme closure still has $v$ regular. Its reduction is the old closure, since the underlying closed sets are the closures of the same sets, and the old closure of a reduced scheme is reduced by the kernel description. Intersecting its ideal with the ideal of the smooth special fibre gives the asserted reduction of the union and leaves the full scheme special fibre.

On the chart at $c$ the union has ideal $I^+\cap(v_c)$, where $(v_c)$ defines the smooth special fibre. Since $(I^+\cap(v_c))+(v_c)=(v_c)$, the scheme fibre is still $D_c^0$. Below we use only restriction to this closed subscheme, gluing along the intersection ideal and pointwise arguments.

Gluing gives $\mathcal X^+$. The near pullback now uses $P^+$, with the separating sections supplied by Corollary~\ref{cor:recordsep}. The proof of \eqref{eq:vheight} uses only the matrix equation, and the section module arguments and Proposition~\ref{prop:linearjets} allow arbitrary projective schemes. Hence all the weights and lifts persist with the same slopes. We use the open of the enlarged bundle given by the same underlying open as $\mathscr W$, so the graph argument also applies.
\end{proof}

\paragraph{The kernel check in Lemma~\ref{lem:plustower}, written out.}
We keep the notation of Lemma~\ref{lem:plustower}: $Z^+=Z_3$, $P^+=P_3$, $4d\le R$ (so that \eqref{eq:huradius} holds with $h_*=3$) and $Q\ge Q_*$. Fix a site with position $r=r_a$ and rational centre $g$. As in the proof of Theorem~\ref{thm:recorded}, write $W_g\subset P$ for the reduced single-chamber chart, $\Omega_g$ for the open of the flag product in which $W_g$ is closed, $V_{jg}\subset Z_3$ for the opens, and $f_{jg}:V_{jg}\to\Omega_g$ for the morphisms given by the recorded flag $z_j$.

Let $\mathcal J_g\subset\OO_{\Omega_g}$ be the kernel ideal of that theorem, so that the enlarged chart of $P^+$ at $g$ is $V(\mathcal J_g)\subset\Omega_g$. Write $\Omega_g^-=\{\vartheta\ne0\}\subset\Omega_g$. Here $\vartheta$, the product of the standard projection determinants of Section~\ref{sec:negchart}, is a product of Pl\"ucker coordinates, hence a section of the line \eqref{eq:detflag} on all of $\Omega_g$; so $\Omega_g^-$ is open there. The negative chart of $P^+$ at $g$ is $P^{+-}=V(\mathcal J_g)\cap\Omega_g^-$.

\emph{Step 0: what has to be proved.} We must produce a morphism $\phi:P^{+-}\to N^-$, with values in negative loops of degree in $t^{-1}$ bounded by a fixed constant, such that over every test ring $A$ and every $x\in P^{+-}(A)$
\begin{equation*}
  \phi(x)\in N^-(A),\qquad \phi(x)\,o=x \text{ as a flag over } A .
\end{equation*}
Since $N^-(A)\cap I(A)=1$ (Section~\ref{sec:projectivesupport}), such a $\phi$ is unique and equals the negative representative. It is enough to give regular functions $\Phi$ on an open $\Omega_g'''\subset\Omega_g^-$ whose underlying set contains $|P^{+-}|$, and finitely many regular functions $E_1,\ldots,E_N$ on $\Omega_g'''$ expressing the conditions just displayed for $\Phi$, and then to show $E_\mu\in\mathcal J_g(\Omega_g''')$ for every $\mu$. Indeed $\OO_{P^{+-}}=(\OO_{\Omega_g}/\mathcal J_g)|_{\Omega_g'''}$, and an identity of regular functions on $P^{+-}$ holds after pullback to every $A$-point.

\proofstep{Step 1. A polynomial matrix on the entire minor open}
Take $\Omega_g'''=\Omega_g^-$. For a weight block $\beta$, the subspace $c_\beta$ is the graph of a matrix $G_\beta$ over the standard coordinate subspace of $\Lambda_\beta$ in the interval of size $a'$. All entries are regular, being signed ratios obtained by changing one index in the minors of Section~\ref{sec:negchart}. For a standard basis vector $e_j$ of weight $\beta(j)$ the monomial $t^0e_j$ is among the standard basis monomials for $\beta(j)$. Define the column
\[
              \Phi e_j=e_j+G_{\beta(j)}(e_j)
\]
by taking the monomial representative in the interval. Every complementary monomial has negative exponent or has exponent zero in a strictly later block, by the formula for $d_1$ preceding \eqref{eq:detflag}. Thus $\Phi$ is polynomial in $t^{-1}$ with $\deg_{t^{-1}}\Phi\le a'$ and lower block unitriangular constant term. Set $\Phi^\vee=\operatorname{adj}(\Phi)$; then $\deg_{t^{-1}}\Phi^\vee\le(n-1)a'$, $n$ the matrix size.

On a genuine chamber over $k$ in this open the negative representative is $P u_-$ of Section~\ref{sec:projectivesupport}, with $P|_{t^{-1}=0}=1$, $\deg_{t^{-1}}P\le a'$, and $u_-$ constant lower block unitriangular. The column $P u_-e_j$ belongs to the lattice of index $\beta(j)$ and has projection $e_j$ on the standard coordinate subspace. Indeed the other constant entries are in strictly later blocks and the remaining entries have strictly negative powers of $t$. Hence it is the chosen graph column modulo $t^{a'}D$, $D$ the standard lattice; neither having positive exponents, they agree as polynomials, so $\Phi=Pu_-$ there.

\proofstep{Step 2. Polynomial equations for the translated lattices}
On the ambient minor open possibly $\det\Phi\ne1$, so we impose two inclusions using the adjugate. Let $\widetilde c_\beta\supseteq t^{a'}D$ be the inverse image of the graph in $t^{-a'}D$; we use only its module structure over the coefficient ring, since multiplication by $t$ need not preserve it on the ambient product of Grassmannians. Use the following finite sets of regular functions as $E_\mu$.
\begin{enumerate}[label=(E\arabic*)]
 \item The coefficients of $\det\Phi-1$.
 \item The coefficients of $f(\Phi)$ for the equations of $\mathcal G$ in $\GL(M)$, clearing powers of the determinant.
 \item The equations for membership of $\Phi_0$, the constant term of $\Phi$, in $U^-_{\mathcal G}$.
 \item The equations for
 \[
            \Phi\Lambda_\beta\subseteq\widetilde c_\beta,\qquad
            \Phi^\vee\widetilde c_\beta\subseteq\Lambda_\beta
                              \qquad\text{for each }\beta .
 \]
\end{enumerate}
For the first inclusion use the standard monomials of $\Lambda_\beta$ of exponents $<2a'$. Their images have exponents $\ge-a'$, and membership modulo $t^{a'}D$ is expressed by the graph equations. The tail maps into $t^{a'}D$. For the second inclusion use the graph columns in the interval and the monomials of the tail of exponents $a'\le l<na'+1$.

Higher terms go into $tD\subseteq\Lambda_\beta$, as $a'\ge1$. Membership is the vanishing of the coefficients of exponents below the standard threshold in each coordinate, a polynomial condition on the open over arbitrary coefficient rings. Once (E1) holds, $\Phi^\vee=\Phi^{-1}$ and the two inclusions give equality of the translated flags. No assertion about the rank of an image of $\Phi$ is needed before imposing (E1).

\emph{Step 3: the kernel is detected sectionwise.} The ideal $\mathcal J_g$ is the kernel of a morphism of sheaves
\[
\OO_{\Omega_g}\to\OO_{W_g}\times\prod_{j=0}^d(f_{jg})_*\OO_{V_{jg}} .
\]
So, by definition of a kernel of sheaves, for any open $\Omega'\subset\Omega_g$ and any $E\in\OO(\Omega')$,
\[
E\in\mathcal J_g(\Omega')\iff
\text{(i) }E|_{W_g\cap\Omega'}=0\quad\text{and}\quad
\text{(ii) }f_{jg}^*E=0\text{ on }f_{jg}^{-1}(\Omega')\ \text{for every }j .
\]
We apply it with $\Omega'=\Omega_g'''$ and $E=E_\mu$.

\emph{Step 4: condition (i).} The scheme $W_g\cap\Omega_g'''$ is reduced, of finite type over $k$, and carries chamber-valued flags in the negative chart. The local-trivialization construction of Section~\ref{sec:projectivesupport} applies with trivial initial translation, since the full projection is a factor of $\vartheta\ne0$, hence invertible.

At each closed point it gives $D'=PD$, $\det P=1$, $P\in\mathcal G$, a lower unitriangular $u_-$ from the opposite Bruhat decomposition, and $\Phi o=c$. So every $E_\mu$ vanishes at all closed points, hence identically by reducedness. This is the sentence ``on its reduced chart the assertion holds by Section~\ref{sec:projectivesupport}''.

\emph{Step 5: condition (ii).} Fix $j$. Let $T_3$ be the reduced unrestricted tower of Proposition~\ref{prop:finitetower}, obtained by adjoining three galleries over $Z_0=Z$ without the Frobenius equations. It is reduced because it has affine bundle charts at each step over opens of the reduced base. The scheme $Z_3$ is the closed subscheme of $T_3$ cut out by \eqref{eq:thickeq} at each level, and the recorded list on $Z_3$ is the restriction of the last adjoined gallery $z=(z_0,\ldots,z_d)$ of $T_3$.

By the proof of Theorem~\ref{thm:recorded}, $V_{jg}$ lies in the path chart at $g$, where $z_j$ is expressed in the $g$-trivialization. The trivialization bounds of Proposition~\ref{prop:finitetower} put $z_j$ in the interval $a'=4b_MR$. Choose an open $T''$ inside the $g$-chart of $T_3$ with $T''\cap Z_3=V_{jg}$; this is possible since $Z_3\to T_3$ is a homeomorphism onto a closed subset.

The flag $z_j^{T}:T''\to(\text{flag product})$ restricts to $f_{jg}$ on $V_{jg}$, and $(z_j^T)^{-1}(\Omega_g''')$ is a reduced open of finite type over $k$. Its closed points are galleries of chambers over $k$ whose $j$th chamber lies in the negative chart. Step 4 applies verbatim to this reduced chamber family: each $E_\mu\circ z_j^T$ vanishes at closed points, hence vanishes.

Restricting to the closed subscheme $f_{jg}^{-1}(\Omega_g''')=Z_3\cap(z_j^T)^{-1}(\Omega_g''')$ gives $f_{jg}^*E_\mu=0$. This proves the clause ``by restriction from the reduced unrestricted gallery towers'' for every $j$, hence for ``every contributing recorded flag''; it uses no property of $W_g$ and no Frobenius equation.

\emph{Step 6: conclusion for $P^+$.} By Steps 3--5, $E_\mu\in\mathcal J_g(\Omega_g''')$ for every $\mu$. So $\phi=\Phi|_{P^{+-}}$ satisfies (E1)--(E4) on $P^{+-}$, and Step 0 holds over every test ring. Since $\deg_{t^{-1}}\phi\le a'$ and $\deg_{t^{-1}}\phi^{-1}\le(n-1)a'$, the matrix $p_0=(\sigma\phi)^{-1}\phi$ has $\deg_{t^{-1}}p_0\le na'$. These bounds are fixed independently of the point, and $M'$ in Section~\ref{sec:localfamily} is chosen above them.

The same argument, applied to the coordinate equations of any flag subbundle equality on the appropriate minor open, proves the last sentence of the first paragraph of the proof of Lemma~\ref{lem:plustower}. Because (E4) holds on $P^{+-}$, the composite of $\phi$ with ``multiply the reference lattices'' is the inclusion $P^{+-}\subset\Omega_g$. By the graph argument of Section~\ref{sec:localfamily}, $\phi:P^{+\circ}\to\mathbb V$ is therefore a locally closed immersion for any open $P^{+\circ}\subset P^{+-}$.

This is what the second paragraph of the proof of the lemma uses. The formulas have coefficients in $\F_p$: they are ratios of minors and generators of the ideal of the split group. Hence $\phi\circ\mathfrak F=\mathfrak F\circ\phi$.

\emph{Step 7: the chart \eqref{eq:jetchart} with $m=1$ on $\mathcal X^+$.} Let $Z^{+\circ}=p_{r,3}^{-1}(P^{+\circ})$ and let $\varpi:Z^{+\circ}\to\mathcal S_c\to\mathcal U_a$ be the map of \eqref{eq:siteembed} formed with $h=\phi\circ p_{r,3}$, followed by the projection to $m'=(b,l)$. Locally $p_{r,3}=f_{rg}$, so $h=\Phi\circ z_r$. This is the negative representative of $z_r$ that the proof of Theorem~\ref{thm:thickchart} obtains by pullback from $T_3$: the two are the same composite of the same regular functions.

Here $\varpi$ lands in $\mathcal U_a$, because $l_r=p_0o$ with $p_0\in N^-$; the factorization through $\mathcal S_c$ uses $\phi(P^{+\circ})\subset O$, and \eqref{eq:localLangmatrix} at $v=1$ follows from $p_0=(\sigma h)^{-1}h$. So $\varpi$ is the inverse construction of that theorem, $l_j=(\mathfrak Fh)^{-1}z_j$, $b_j=h^{-1}z_{r+j}$, now defined on all of $Z^{+\circ}$.

Theorem~\ref{thm:thickchart} applies with $m=1$, $i=3$, because $m+2=3\le h_*=3$ and $Q\ge Q_*$. It gives the forward map $\Psi:S_r^{[Q]}\to C_{3,r,g}^{[Q]}\subset Z^+$ of \eqref{eq:jetturn}. The underlying set of $C^{[Q]}$ is the core, and $p_{r,3}$ sends the core to the rational point $o\in P^{+\circ}$. So $C^{[Q]}$ is a closed subscheme of $Z^{+\circ}$.

(a) $\varpi\Psi=\mathrm{id}$. Take $(b,l)\in S_r^{[Q]}(A)$. The scheme $S_r^{[Q]}$ is $\mathfrak F^{-1}S_r$, since the ideal descends to $\kappa$. So $p_0$, the negative representative of $l_r$, satisfies $\mathfrak Fp_0=1$, and \eqref{eq:shortLang} gives $h=p_0$ and $\mathfrak Fh=1$. Then $\Psi(b,l)=z=(l,p_0b)$ and $z_r=l_r=p_0o$. By Step 6, $\phi(z_r)\in N^-(A)$ and $\phi(z_r)o=z_r$. Uniqueness $N^-(A)\cap I(A)=1$ then gives $\phi(z_r)=p_0$. Hence $\varpi(z)=(p_0^{-1}p_0b,\,l)=(b,l)$.

(b) $\varpi$ maps $C^{[Q]}$ into $S_r^{[Q]}$, and $\Psi\varpi=\mathrm{id}$ there. On $C^{[Q]}=\mathfrak F^{-1}C$ we have $\mathfrak Fz_r=o$. Then $\mathfrak Fh=\phi(\mathfrak Fz_r)=\phi(o)$, which lies in $N^-(A)\cap I(A)=1$. So $l_j=z_j$, $b_j=h^{-1}z_{r+j}$, $l_r=z_r=ho$, and $\mathfrak Fl_r=o$. Thus $(b,l)\in\mathfrak F^{-1}S_r=S_r^{[Q]}$, the negative representative of $l_r$ is $h$, and $\Psi(b,l)=(l,hb)=z$.

Both constructions commute with ring maps. So $\varpi|_{C^{[Q]}}$ and $\Psi$ are inverse isomorphisms, and this is \eqref{eq:jetchart} with $m=1$ on $\mathcal X^+$. It is compatible with the projection used in Theorem~\ref{thm:transmember}, since that projection is $\varpi$.

\emph{Step 8: tangent spaces.} Let $y\in S_{r,\mathrm{red}}(k)$, and use the same letter for $\Psi(y)\in C(k)$. A $k[\epsilon]$-point at $y$ sends the core ideal $I$ into $(\epsilon)$, hence sends $I^{[Q]}$ to $(\epsilon^Q)=0$, since $Q\ge2$. So $T_y\mathcal U_a=T_yS_r^{[Q]}$ and $T_yZ^+=T_yC^{[Q]}$. By Step 7, $T_y\varpi:T_yZ^+\to T_y\mathcal U_a$ is an isomorphism, in particular surjective.

On $\mathcal S_c$ the map to $\mathcal U_a$ is étale (Lemma~\ref{lem:smoothsite}), so the same holds for $T_yZ^+\to T_y\mathcal S_c$. The free factors of the ordinary chart only adjoin independent coordinates. This is the surjectivity used in Theorem~\ref{thm:transmember}.

In this argument the interval arithmetic is that of the moving-cutoff calculation of Section~\ref{sec:projectivesupport} with the trivialization bounds $3b_MR<a'$ of Proposition~\ref{prop:finitetower}, and the equations (E2) are imposed through the ideal of $\mathcal G$ directly.

The test variety is still the reduced smooth $V_c$. For the coherent classes of Sections~\ref{sec:finiteG5}--\ref{sec:finiteG6} take closed direct image from the reduction. This respects the coefficient relations since the underlying points and their specializations have not changed. It commutes with the indicated twists and with flat pullback to the bundle by base change on affine charts.

The degree is unchanged. In the ordinary chart, pushing the sheaf first to the enlargement and then to the same smooth bundle is the original direct image. Hence \eqref{eq:finitePhi} is fixed by the same twist and has degree \eqref{eq:nonzeroV} also in this construction. First, the degree is computed by pushing into the smooth ambient $\mathcal S_c$ before restricting to $V_c$, and the map from the ordinary chart of the enlargement to $\mathcal S_c$ given by Step~7 of the kernel check composes with the closed immersion $i$ of the reduction to the original map; so no Tor terms of the thickening enter.

Second, the twists $U$ and $A$ are pullbacks of lines from the enlargement and $i_*$ is exact, so the projection formula carries \eqref{eq:finiteG6} across, and \eqref{eq:finitePhi} follows by the same telescoping from $i_*$ of \eqref{eq:finiteG5}. No smoothness of the enlargement follows from the tangent assertion.

\subsection{A projective quotient of an open in the bundle}\label{sec:polaropen}

\sectionopening{In this subsection, we construct a projective quotient on an open subset of the enlarged bundle of Section~\ref{sec:weightsites}.}

We construct a finite ring of forms on the enlargement of Section~\ref{sec:plustower}. Write $\mathscr W^+$ for its bundle open; all arguments also work on the reduction. We keep track of the ring because the quotient will be used with specified homogeneous forms; as the parameters of the special fibres may be zero divisors, the ring cannot be recovered by embedding it in a Laurent polynomial ring over the ordinary part.

\subsubsection{The base degrees and the first generators}

\sectionopening{Here we choose homogeneous generators from the extended sections of Section~\ref{sec:weightsites}.}

Take one auxiliary line $\mathcal H$ on $\mathcal X^+$ as follows. On $Z^+$ take a high power of the product of the lines $B_{j,3}$ over the entire recorded list. This is ample by Theorem~\ref{thm:recorded}. At $c$ use the same product of determinants on the translated list $(l,b)$ of \eqref{eq:siteembed}, each with the $(Q-1)$st power and the same further power.

Take its pullback from $\mathcal U_i$ to the corresponding piece of the union. In ordinary coordinates these identifications hold by negative translation, as for $F_i$, so this gives an equivariant line. The tower product before restriction to $\mathcal U_i$ is ample. Indeed the list determines every successive panel, including the first half before Frobenius on side one.

The flag immersion of Section~\ref{sec:projectivesupport} applies successively to $b$ and to $l$ based at $\sigma b_s$, with the matching condition a graph. Thus the product is a positive power of the restriction of the product of embedding lines. Take the power large enough that $\mathcal H$ and $\mathcal H-F_i$ for both $i$ are generated on $Z^+$ and on the projective towers, using the corresponding extensions there; this is possible by \cite[Proposition~27.13(7), tag \href{https://stacks.math.columbia.edu/tag/01Q3}{01Q3}]{Prop}. On the towers choose weight systems.

Use the free degree lattice on $\mathcal H,F_0,F_1$ and $\mathbf e_c$ for $c\in\mathcal C_*$. No independence of the lines in the Picard group is needed. Initially allow horizontal degrees in the monoid
\begin{equation}\label{eq:monoidbase}
          \langle\mathcal H,\mathcal H-F_0,\mathcal H-F_1,F_0,F_1\rangle
\end{equation}
and all integral vertical indices. Take the direct sum of spaces of homogeneous sections. In a vertical degree these are the sections equivariant after that internal twist. Forgetting the vertical grading gives all sections of the corresponding lines, by taking weight components on the finite covers by invariant affine opens given by eigenforms on the tower pieces and by affines times free factors on the ordinary part; components agree on overlaps by uniqueness.

We will take a finite subalgebra $R^\flat$ generated by homogeneous sections. Impose the following conditions on its chosen generators with zero $\mathcal H$-coefficient.
\begin{enumerate}
\item In zero horizontal degree take only the $v_c$, of index $-1$ at $c$, besides constants.
\item In horizontal degree $p' F_i+q F_{\bar i}$, $p',q\ge0$ and $p'+q>0$, impose at every site $c$ of side $i$ the inequality
\begin{equation}\label{eq:genbound}
                             \nu_c\ge -qR_i^+ .
\end{equation}
Use both choices of the side.
\item For $p'>0,q=0$ require strict positivity of $\nu_c$ at each own site, except for the generator $\Sigma_c$ specified below, which has index zero there.
\end{enumerate}

Choose a large common integer $B_\circ$. On the marked base $P^+$ choose, for each site $c$ on its side, a section of the base line for $B_\circ F_i$ nonzero at that marked point, vanishing outside its chosen $P^\circ$ and in the squares of the point ideals at the other marked points of the same side. This follows by generating the twist of the product of the corresponding ideals in large degree.

Normalize it to be one there in the near trivialization. Choose also a finite system vanishing to order two at every marked point of that side with no other common zero, by the same argument. Together their pullbacks generate $B_\circ F_i$ on the ordinary base.

The section for $c$ lifts to $\Sigma_c$ of index zero at $c$, index $1$ at every other same-side site and index $-B_\circ R_{\bar i}^++1$ at every opposite site. Take the other system with all own indices $1$ and the same opposite indices. Indeed $B_\circ(R_{\bar i}^+-R_{\bar i}^0)>C+1$ for a large enough choice, and the near pullbacks use \eqref{eq:vheight}.

Thus $\Sigma_c=1$ on $D_c^0$, and all the other prescribed values on the special fibres are zero. This verifies the generator conditions. On the ordinary part the restrictions are understood after removing the free factors.

For $B_\circ\mid N$ (so that $P_*/B_\circ=(N/B_\circ)A$ is an integer) raise each $\Sigma_c$ of side $i$ to $P_*/B_\circ$ and lower its indices by multiplying by parameters to obtain degree $H_i$. This is possible by \eqref{eq:marginbound}, with a strict decrease at every opposite site. Summation gives the sections $s_i$ of Proposition~\ref{prop:closedgraph}.

One can include arbitrary linear combinations with the remaining system raised to the same power and lowered in the same way, keeping the coefficients of the marked summands nonzero. Thus the $s_i$ may be chosen to be nonzero at a specified point of every ordinary component, since generation makes the excluded subspaces proper and the field is infinite.

Add the following finite lists.
\begin{itemize}
\item Take the separating sections of $F_i$ raised to a common large power $B_i$. Give them constant own index $K_i$ with
\[
       B_i s q_i/2\le K_i<B_i s q_i-C
\]
and opposite index $-B_i R_{\bar i}^+$. Lemma~\ref{lem:vertorder} permits these choices and gives zero on the special fibres.
\item Take ordinary generating systems in both mixed horizontal degrees $(B_\circ+1)F_i+B_\circ F_{\bar i}$. They lift with equality in \eqref{eq:genbound} on both sides, taking $B_\circ$ large at the outset so that $B_\circ(R_{i'}^+-R_{i'}^0)>C$ for $i'=0,1$, with $R_{i'}^0,R_{i'}^+$ as in \eqref{eq:margin}. We use these degrees to obtain all residues in the horizontal lattice.
\item Take finite lists for the mixed and single degrees after \eqref{eq:mixedv}. At the chosen side the index $m$ for a mixed lift was $a_i q j_0\ge-qR_i^0$, and for a single degree it is positive. At opposite sites use index $-jp'R_{\bar i}^+$ for the lift of the $j$th multiple. This still gives value zero there by Lemma~\ref{lem:vertorder} for large $j$, and the desired lower index $jn$ is recovered by multiplication by parameters invertible on $D_c^0$. Both horizontal coefficients are positive for all these lifts.
\end{itemize}
We may add any further finite lists meeting the same three generator conditions.

\subsubsection{Recovering the charts}

\sectionopening{Here we recover the affine charts of Section~\ref{sec:weightsites} from the localized rings of homogeneous forms.}

The affine charts of the homogeneous spectrum must agree with schemes already constructed. There are two kinds of preliminary localization. Invert all $v_c$ for the ordinary part. For the chart at $c$, invert $\Sigma_c$ and all $v_{c'}$ with $c'\ne c$. After suppressing the corresponding free parameters denote the latter open on the base by $V(c)$. It is a closed subscheme of
\begin{equation}\label{eq:Vaff}
                   \mathcal U_i\times O_c'\times\A^1 ,
\end{equation}
where $O_c'$ is a principal open of the affine $O$. Indeed on $P^\circ$ take the scalar of the marked section in the chosen trivialization. Extend it to a function on $O$ by the closed immersion, and use its nonvanishing open. On the closure, after removing free parameters, $\Sigma_c$ equals this function of $H_0$. The equality extends to the special component since $H_0=1$ there and the section has the specified constant value.

The chosen base section is zero outside $P^\circ$, so no other ordinary points enter this localization. By the closed equation \eqref{eq:localLangmatrix} and the closed union of \eqref{eq:unioncharts}, $V(c)$ is projective over the affine variables consisting of the endpoint coordinates of $\mathcal U_i$, $O_c'$ and $v_c$. The line $\mathcal H$ is relatively ample there by the tower embedding, also after restoring the Laurent factors. The ordinary localization is projective over the free torus with the same property.

On either of these opens localization of the entire section algebra of \eqref{eq:monoidbase} gives the full algebra of sections there in the localized degrees. In fact, multiply a section by sufficiently many powers of the inverted sections on a finite affine trivializing cover and clear the remaining differences on overlaps by further powers. Sections restricting to zero are killed by such powers as well.

For weight sections take the required homogeneous component after clearing, since the inverted sections are homogeneous. This proves the assertion even if the localization kills entire components.

We include enough forms to give all of the affine variables after localization. For $V(c)$ the endpoint ratios $z_\nu$ have strictly positive index at $c$. Each affine generator $f$ for $O_c'$ is recovered using $v_c$ and
\[
                        (f(H_0)-f(1))/v_c .
\]
This last function of index $1$ is obtained on the smooth ambient family of \eqref{eq:localLangmatrix} before restricting to \eqref{eq:Vaff}. Indeed the numerator vanishes on its scheme zero fibre and $v_c$ there is regular as a parameter, so the quotient exists uniquely. This construction avoids division on the union. Clear the functions of positive index as above by $\Sigma_c$ and the other invertible parameters.

Each additional factor $\Sigma_c$ leaves the index at $c$ unchanged and raises by $1$ every other same-side index and, at every opposite site, the difference in \eqref{eq:genbound}. These factors therefore make the global clearings admissible generators; regularity with these indices follows from Lemma~\ref{lem:vertorder}.

Some $\Sigma_c^{k_0}f$ is an ordinary section, by clearing on the ordinary part. The base section of $\Sigma_c$ lies in the square of the point ideal at each other marked point $c'$ of the same side, so $\Sigma_c^kf=\Sigma_c^{k-k_0}\Sigma_c^{k_0}f$ lies in $J_{c'}^{2(k-k_0)}$. Then \eqref{eq:vorder} extends it at $c'$ with any index $\nu\le2(k-k_0)q_i-C$, which for large $k$ exceeds the required index.

At an opposite site choose the index $-kB_\circ R_{\bar i}^+$. It satisfies \eqref{eq:genbound} and is allowed by \eqref{eq:vorder} with $l=0$, with strict inequality, since $-kB_\circ R_{\bar i}^+\le-kB_\circ R_{\bar i}^0-C-1$ by $B_\circ(R_{\bar i}^+-R_{\bar i}^0)>C+1$. The gluing clause of that lemma then handles the union of the special fibres.

Likewise include the pullbacks of weight generators of $F_{\bar i}=\lambda_i^{a_i}$ there, of indices at least $-R_i^0$ at $c$. Use at least one factor of $\Sigma_c$ in their clearing, so both horizontal coefficients are positive. The $B_\circ$th power of the near line is already generated by the inverted section up to free parameters. For the ordinary localization we have generating systems of both $B_\circ$th powers.

In all these localizations include generators of $\mathcal H,\mathcal H-F_0,\mathcal H-F_1$ there, cleared globally as before. Their positive $\mathcal H$-coefficient removes all index restrictions. Write $a_l$ for the chosen local generators of $\mathcal H$ on any one of the opens.

The full localized algebra is finite as a module over the localization of the algebra generated so far. Indeed the latter contains the affine base variables and the indicated systems. Apply the finite module argument of Lemma~\ref{lem:vertorder} on the corresponding projective scheme over that affine base. For a generated power in place of a generated line, separate the finitely many residue classes of the exponent and apply the module version with the fixed remaining twists.

One can first work with independent nonnegative exponents of the five displayed monoid generators, then identify components of the same degree by the natural multiplication isomorphisms and localize. The ambient section algebra in the localized degrees is obtained in this way by the clearing argument. The underlying module calculation keeps all vertical weights, including the Laurent coordinates, by the weight decomposition. In particular finite homogeneous module generators suffice.

For each such localization include global clearings of the products of these finitely many module generators with each $a_l$. Their $\mathcal H$-coefficient is positive, since the generators have nonnegative such coefficient and all preliminary denominators have coefficient zero. Fix $R^\flat$ generated by the entire finite list, allowing also the further choices indicated above.

Finiteness after preliminary localization persists under these enlargements inside the full algebra. Upon inverting any $a_l$ as well, both localized algebras coincide.

For a line $L$ the bundle of trivializations used here is $\Spc_X(\bigoplus_{r\in\Z}L^r)$, so sections of $L$ give functions of horizontal degree one on it. Take the product of the three horizontal trivialization bundles over $\mathcal X^+$. The indicated localizations with an $a_l$ inverted identify opens of $\Spc R^\flat$ with the restrictions of this product of bundles over the corresponding nonvanishing opens.

To see this, adding enough copies of $\mathcal H$ to any integral horizontal degree puts it in \eqref{eq:monoidbase}, since $\mathcal H-F_i$ absorbs negative coefficients. Hence inverting $a_l$ gives the full section algebra of the three indexed lines in all integral degrees on its nonvanishing open. This open is affine. Over the given affine base take a relatively very ample power of $\mathcal H$ and include the same power of $a_l$ among the embedding coordinates.

Its nonvanishing is then a closed subscheme in a standard affine chart. The algebra obtained is exactly the coordinate algebra of the product of the three trivialization bundles there. These identifications glue by evaluation of the chosen sections, or equivalently by localizing twice. They cover this product since the preliminary opens cover and the $a_l$ generate.

For the vertical action we use the original $T_*$ action, with the indicated lifts on horizontal trivializations so the indices are those of \eqref{eq:genbound}. Thus the three horizontal gradings add free torus directions, independently of possible stabilizers of the vertical action.

\begin{lemma}\label{lem:forcecharts}
Suppose a prime in $R^\flat$ admits forms outside it of both types
\begin{equation}\label{eq:forcecharts}
 \begin{gathered}
     b_0H_0+b_1H_1,\qquad b_i\ge0,\quad b_0+b_1>0,\\
     j\mathcal H+p_0' F_0+p_1'F_1+\nu,\qquad
                j>0,\quad p_i'\ge0,\quad \nu\ \text{vertical}.
 \end{gathered}
\end{equation}
Then it lies in one of the open charts for simultaneous trivializations just constructed.
\end{lemma}
\begin{proof}
Suppose $v_c$ lies in the prime, $i(c)=i$, and choose a monomial of the first degree outside it. It has no generator of positive $\mathcal H$-coefficient and no factor $v_c$, so by \eqref{eq:genbound} its $c$-index is $\ge-P_*b_{\bar i}R_i^+$. This index equals $-(W_i^*+E_i^*)b_{\bar i}$, so $b_{\bar i}=0$ by \eqref{eq:marginbound}.

Every factor of positive horizontal degree is now pure on side $i$ and has index zero at $c$, so must be $\Sigma_c$. This forces $\Sigma_c$ and every other same-side variable to survive, the latter to bring the positive indices back to zero. No opposite variable can be in the prime by the same argument with the sides interchanged. Thus the prescribed localization at $c$ applies. If all variables survive use the ordinary localization.

In the finite extension to the full local algebra choose a prime over this prime. Such a prime exists by localizing at the prime in the smaller algebra and applying Nakayama to the nonzero finite extension there, then taking a maximal ideal of the quotient by the extended maximal ideal. In the full local algebra some power of the second form belongs to the ideal of the chosen generators $a_l$ of $\mathcal H$.

In fact restrict attention to sections in nonnegative horizontal degrees of $\mathcal H,F_0,F_1$ on that open. They are finite as a module over the algebra on generating systems of these lines or the indicated powers, and the affine variables, by the same projective finiteness. In every degree with $\mathcal H$-coefficient larger than those of all the module generators, all contributing monomials in the coefficients have some $a_l$ as a factor.

This applies to the actual nonnegative degree of the power, independently of how the original expression used the five generating degrees. Thus some $a_l$ survives in the prime above and hence in the preliminary localization at the original prime. 
\end{proof}

\subsubsection{Degree cones and the choice of open}

\sectionopening{Here we use cones of degrees to choose an open subset containing the graph of Section~\ref{sec:weightsites}.}

Adjoin the independent variables of the quotient bundle, setting
\[
                  R^\sharp=R^\flat[X_{i,l}:i=0,1,\ 1\le l\le h],
               \qquad \deg X_{i,l}=\omega-m_i .
\]
Here $\omega$ is an additional independent degree, and $R^\sharp_0=k$: zero $\omega$-coefficient excludes these variables and zero $\mathcal H$-coefficient then leaves only nonnegative marking degrees. In zero horizontal degree the monomials in $v_c$ of index zero are constants.

At a point $x$ let $C(x)$ be the closed real cone generated by the degrees of the chosen generators nonzero at $x$, using the base ring or the polynomial ring as specified. Only finitely many cones occur. For integral $g$, $g\in C(x)$ iff some form of degree $jg$, $j>0$, is nonzero at $x$. Indeed every nonvanishing form has a nonvanishing monomial.

Conversely, a rational vector in a finitely generated rational cone has a nonnegative rational expression. Start with a nonnegative real expression with fewest nonzero coefficients. Linear dependence allows a multiple of a dependence to be subtracted up to the first zero, so the columns are independent and their coefficients are rational.

We first describe the base cones at points of the product of the trivialization bundles. Put
\[
        \Lambda=\Z F_0+\Z F_1+\sum_c\Z\mathbf e_c .
\]
At an ordinary point $x$ the cone from generators of zero $\mathcal H$-coefficient contains every $[p',q;m,n]_i$ with nonnegative horizontal exponents and
\begin{equation}\label{eq:slackbase}
                   m+qR_i^+\le0,\qquad n+p'R_{\bar i}^+\le0 .
\end{equation}
Use the two generating systems of exponent $B_\circ$ in rational proportions, then decrease any indices by the nonvanishing parameters. This works with indices varying at the sites by the same inequalities separately. In particular the $H_i$ belong to this cone. Also $m_0+m_1$ lies in its interior in $\Lambda_\R$, since both horizontal coefficients are $P_*+2$ and all inequalities are strict by \eqref{eq:marginbound}.

The same interior assertion holds for $m_i$ off the side-$i$ cores. Subtract $P_*/B_i$ times the degree of a nonvanishing separating generator there. The remainder has both horizontal coefficients $1$, and the two indices satisfy
\[
           E_i^*-P_* K_i/B_i<-R_i^+,\qquad
                  -W_{\bar i}^*+P_*R_{\bar i}^+<-R_{\bar i}^+ .
\]
Here the first follows from $P_*s q_i/2\ge25E_i^*$ and the second from \eqref{eq:marginbound}. Apply the strict case of \eqref{eq:slackbase} to the remainder.

The group generated by the same nonvanishing degrees at an ordinary point is all of $\Lambda$. The parameter degrees give the vertical lattice. Modulo it we have $B_\circ F_i$ and $(B_\circ+1)F_i+B_\circ F_{\bar i}$ for each $i$, so the group contains both $F_0$ and $F_1$. Consequently, if $g$ is integral and interior in this cone and $\gamma\in\Lambda$, then $jg+\gamma$ is a sum of the nonvanishing degrees for all sufficiently large integers $j$. Indeed, with $v_1,\ldots,v_n$ the list of degrees, subtract a small positive rational multiple of $\sum_lv_l$ from $g$ and express the remainder rationally in the cone. This gives a positive integer $b$ with $bg$ an integral combination of the $v_l$ with every coefficient positive. For each residue $0\le r<b$ write $rg+\gamma$ as an integral combination allowing signs and then add enough copies of $bg$. The assertion is uniform over the finitely many possible lists, for a fixed shift.

At ordinary points on the side-$i$ cores we have the reverse restriction
\begin{equation}\label{eq:forbidbase}
                         aH_i+m_i\notin C(x)
                                  \qquad(a\in\Z_{\ge0}).
\end{equation}
To prove it take a homogeneous section in the $j$th multiple of this degree, $j>0$, and restrict to the family of the reduced core of site $c$ of that side in \eqref{eq:sitesame}. The $Z$-component $y$ of $x$ lies in $C_c=\psi_{a,g}(S)$. Put $y'=\psi_{a,g}^{-1}(y)$ and choose an irreducible component $Y'$ of $S_{\rm red}$ through $y'$, with its reduced structure.

It is integral and torus-invariant since the torus is connected. Put $W=\psi_{a,g}(Y')\subset Z$. Scheme closures are monotone, so $\widetilde W_c\subset\widetilde Z_c$, and $\widetilde W_c$ times the other torus factors is a closed subscheme of the chart \eqref{eq:unioncharts} at $c$; by \eqref{eq:sitesame} it is $Y'\times\A^1$ times those factors, including its fibre $Y'\subset\mathcal U_a$ at $v=0$.

This product contains $x$. Indeed \eqref{eq:siteembed} gives ordinary coordinates $(y',1,v_c)$ with $v_c\ne0$. By Lemma~\ref{lem:smoothsite} the ordinary first coordinate is $T^B_{v_c}$ applied to the scaled coordinate, so the latter is $T^B_{v_c^{-1}}y'\in Y'$ by torus invariance. Closedness within this chart suffices. In ordinary coordinates its restriction to the core in the near trivialization is a section of $\lambda_i^{a_i j}$.

All weights there are $\le jR_i^0+C'$ by projective finiteness as in Lemma~\ref{lem:vertorder}, now on the reduced projective core over $k$ and using the upper bounds. In the scaled trivialization a weight $l$ contributes a factor $v^{l-jE_i^*}$. A regular section on the product of that core with $\A^1$ cannot have any nonzero term with negative exponent.

Take $N$ so large that $E_i^*>R_i^0+C'$ simultaneously at all sites. Then every weight $l$ satisfies $l-jE_i^*\le j(R_i^0-E_i^*)+C'<0$, so the entire section vanishes on the ordinary core, proving \eqref{eq:forbidbase}.

On $D_c^0$ of side $i$, if $aH_i+m_i$ belongs to the base cone for any integer $a\ge0$, then so does $m_i$. In fact a surviving section of the $j$th multiple restricts to a weight $jE_i^*$ section of $\lambda_i^{a_i j}$ there. The single-degree systems after \eqref{eq:mixedv} now give the result. At every point of this fibre some $u m_i+t m_{\bar i}$ with $u,t>0$ belongs to the cone by the mixed systems.

Finally any nonzero nonnegative combination of the $H_i$ occurring there has zero opposite coefficient by the argument of Lemma~\ref{lem:forcecharts}.

\begin{theorem}\label{thm:polaropen}
With the prescribed choices and for all sufficiently large multiples $N$ as above there is an integral degree $\theta$ in the full lattice with the following properties. Put
\[
       \widehat{\mathscr W}_\theta
          =\{x\in\Spc R^\sharp:\theta\in C(x)\}.
\]
\begin{enumerate}
\item This is an open of the product of the horizontal trivialization bundles with the additional trivialization of the quotient line, over an invariant open of $\mathscr W^+$ containing its entire ordinary part. Its full grading torus has finite stabilizers there.
\item A common positive multiple of $\omega$ is generated there by forms of $R^\sharp$. On the ordinary part, for each $\gamma\in\Lambda$, all $j\omega+\gamma$ are generated for sufficiently large integers $j$.
\item The ring $\bigoplus_{j\ge0}R^\sharp_{j\theta}$ is finitely generated with degree zero $k$. Its projective spectrum is projective over $k$, and is covered by the affine quotients by the grading torus on opens of nonvanishing forms in positive multiples of $\theta$.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose a lift $\widetilde{\mathcal H}$ of $\mathcal H$ by sufficiently negative vertical indices so it lies in the full interior of every ordinary base cone. Indeed, sections generating $\mathcal H$ and both $\mathcal H-F_i$ on the ordinary base were included after clearing, as were generated powers of $F_i$. Thus the horizontal projection contains $\mathcal H\pm\epsilon F_i$ for small $\epsilon>0$ and their positive multiples.

Lift these finitely many points and use the negative parameter directions with the strict inequality at each site. There are only finitely many cones.

Put $q_\omega=\omega-E$. For a large positive integer $a$ and then a large positive integer $b'$ consider
\begin{equation}\label{eq:chooseTheta}
                  \theta_0=b'(a q_\omega+\omega)+\widetilde{\mathcal H}.
\end{equation}
Choose $a$ with $a q_\omega+\omega\in C\Rightarrow q_\omega\in C$, and then $b'$ with $\theta_0\in C\Rightarrow a q_\omega+\omega\in C$, for every cone $C$ of the full finite list. This follows by dividing respectively by $a,b'$ and using closedness of each cone missing the corresponding limit. Make a small rational perturbation of $\theta_0$ avoiding the boundaries and all lower-dimensional cones, retaining all interior memberships and avoiding all cones missing $\theta_0$.

The boundaries of the full cones lie in finitely many proper linear subspaces, since an expression with positive coefficients on a spanning set gives interior membership. Thus these requirements can be met. Clear denominators to obtain $\theta$. If $\theta\in C(x)$, then $C(x)$ has full dimension and contains $q_\omega,a q_\omega+\omega,\theta_0$.

A surviving monomial in a positive multiple of $q_\omega$ has a base coefficient of degree $\sum b_i H_i$, where $b_i$ are the variable counts and the total is positive. For a monomial in $j\theta_0$, $j>0$, the base coefficient has degree
\[
            j\widetilde{\mathcal H}+j b' E+\sum b_i' H_i
\]
with the corresponding counts $b_i'$. Apply Lemma~\ref{lem:forcecharts}. Since at least one projective coordinate is nonzero, the point is in the trivialization presentation of the quotient bundle. Explicitly over any trivialization of the first three lines the $2h$ variables give a nonzero tuple, and choosing any nonzero entry as a unit gives the usual ratios of coordinates and the free scale of the quotient. Its transformation on changing the horizontal trivializations is exactly $\deg X_{i,l}=\omega-m_i$.

Over $D_c^0$ the block of its side must be nonzero by the first base coefficient and the restriction on the $H_i$. If only block $i$ is nonzero, the monomial calculation for $a q_\omega+\omega$ gives membership of $aH_i+m_i$ in the base cone. This excludes its own ordinary cores by \eqref{eq:forbidbase} and also their closures. Indeed nonvanishing of a given form of the base degree is open, so persists to an ordinary generization in such a closure.

By \eqref{eq:finiteXi} the selected open lies over $\mathscr W^+$. It is invariant and saturated under changes of trivialization, since scaling multiplies each homogeneous form by a unit.

At every ordinary point of $\mathscr W^+$ with both blocks nonzero, $m_0+m_1$ and one variable from each block give $2\omega$, so $\omega$ belongs to the full cone. With only block $i$ nonzero use $m_i$, available since we are off its own cores. The stronger assertion on shifted degrees follows from the integral combination argument above. In the latter case use $j$ copies of the one variable and $jm_i+\gamma$.

In the former write $j=2t+r$, $0\le r\le1$, use $t+r$ variables in block zero and $t$ in block one, allowing repetitions, and take base degree $t(m_0+m_1)+r m_0+\gamma$. Also $q_\omega=H_i+(\omega-m_i)$ belongs, using $H_i$ and a nonzero variable of block $i$. Therefore $\theta_0$ is interior, by the full interior in the base directions of $\widetilde{\mathcal H}$ and the strictly positive new coordinate of $a q_\omega+\omega$.

More explicitly one can vary the coefficient of the latter on both sides of $b'$ while varying the base term in an open neighbourhood. Hence all these ordinary points are retained.

Over a special fibre, if both blocks are nonzero use the mixed degree above to obtain $\omega$ in the cone. If only block $i$ is nonzero the membership of $aH_i+m_i$ gives that of $m_i$ on this fibre and again gives $\omega$. Taking finite subcovers by nonvanishing forms and raising to common powers gives generation of a single positive multiple throughout the selected open.

The grading torus stabilizer of a geometric point is killed by every degree of a generator nonzero there. These span a sublattice of finite index by full dimension, so the stabilizer group scheme is finite, possibly nonreduced.

Finally the ray algebra is generated by images of monomials whose exponent vector $\alpha$ and nonnegative integer $j$ solve
\[
                       \sum_l\alpha_l g_l=j\theta ,
\]
where $g_l$ are the generator degrees. The integral solutions in the nonnegative orthant form a finitely generated monoid. Indeed intersect the real solution cone with the simplex of coordinate sum one. Every point is a convex combination of points with inclusion-minimal support. If the equalities with the current support admit a nonzero direction, vary along that direction to the two boundary points of smaller support and use induction.

Otherwise the solution on that support is unique and rational. This gives a finite set of rational generators of the cone, which can be taken integral by rescaling. Subtracting the integer parts of the coefficients of a nonnegative real expression leaves an integral vector in a fixed bounded set, giving finite generation.

A sufficiently divisible Veronese of the ray algebra is generated in degree one. To see this for a list of $n$ positive generator degrees, take a common multiple $d_0$ and extract as many individual pure powers of degree $d_0$ as possible from a monomial of degree a multiple of $nd_0$. The remainder has degree $<nd_0$ divisible by $d_0$. Complete it to one block of degree $nd_0$ with the extracted powers and group the rest in blocks of $n$.

Thus the projective spectrum embeds in projective space, since passage to the Veronese leaves its charts unchanged by taking powers of denominators. For a form $f$ of degree $j\theta$, $j>0$, the degree-zero part in the full lattice of $R^\sharp[f^{-1}]$ consists of fractions with numerator of degree $nj\theta$ and denominator $f^n$. It is both the invariant ring of the grading torus on the affine open and the coordinate ring of the corresponding projective chart. The identifications glue on products of forms. This proves the quotient assertion in the stated affine sense.
\end{proof}

The theorem asserts neither integrality of the homogeneous ring nor smoothness along the support. Restricting the classes to this open preserves the graph and its degree by Proposition~\ref{prop:closedgraph} and Theorem~\ref{thm:nonzeroV}.

\subsection{A transverse member through the projective test variety}\label{sec:transmember}

\sectionopening{In this subsection, we find a homogeneous form on the quotient of Section~\ref{sec:polaropen} which vanishes on the graph and has nonzero differential there.}

We construct one form in a generated degree through the entire graph $V_c$, with nonzero differential everywhere along it. The graph equations have degree $\omega-E$ and supply $h$ directions, but a single combination of them need not suffice; directions from the variation of the middle chamber are also needed. We do not assume separability of any map defined by a system of forms.

\subsubsection{A common first-order condition over each middle chamber}

\sectionopening{Here we determine which differentials can be prescribed simultaneously over a middle chamber of the retracing gallery in Section~\ref{sec:finiteG6}.}

Fix a side-zero site $c$. Use $Y=P_D$ embedded by retracing as in Section~\ref{sec:finiteG6}. On this tower denote by $\eta$ the map to the middle chamber, in the projective coordinates of \eqref{eq:detflag}. Thus
\begin{equation}\label{eq:etaM}
              F_0|_Y=\OO_Y,\qquad
              M=F_1|_Y=\eta^*\OO(a_0).
\end{equation}
The first equality uses the near trivialization; the second uses the actual determinant, so the integer $a_0$ includes the power in the passage to the global lines. We use the original $\eta$, including when $p$ divides $a_0$. We take all nonstandard endpoint ratios $z_1,\ldots,z_r$ of Section~\ref{sec:negchart} on $\mathcal U_0$.

\begin{lemma}\label{lem:diffblock}
There are finitely many closed irreducible subvarieties in the projective target of $\eta$ with the following property. For each $y\in Y(k)$ there is one such $S_y$ containing $\eta(y)$ and a subspace $U_y\subset k^r$ such that
\begin{equation}\label{eq:diffblock}
         \dim U_y+\dim S_y\le r,\qquad
    \ker\left(k^r\longrightarrow T^*_{y'}\mathcal U_0,\
                          a\longmapsto\sum_l a_l\,dz_l(y')\right)
                   \subset U_y
\end{equation}
for \emph{every} $y'\in Y(k)$ with $\eta(y')=\eta(y)$.
\end{lemma}
\begin{proof}
Write the middle chamber as $a\dot x I$ in the notation of Section~\ref{sec:galleries}, $a\in I$, $x\in W_a$. The position $x$ is a subexpression product in $D$, by Section~\ref{sec:balls}. The projective closure of this entire position has dimension at most $\ell(x)$. Indeed the gallery for a reduced expression of $x$ has dimension $\ell(x)$ and maps onto a set containing this position, by the panel rules.

More precisely, the open subset on which each step is different from a stay has image exactly the indicated orbit. In a reduced expression each step from the previous position increases length, and the unique gallery to each such chamber has these steps.

The image uses the same bounded intervals, since $\ell(x)\le L$ and all galleries of this length fit there. The dimension assertion follows by inclusion of function fields for the dominant map to the closure. Use the finite list of these closures, taking the one for $x$ as $S_y$.

Let $\mathcal R_x=\{\beta>0:x\beta<0\}$ (real affine roots); $|\mathcal R_x|=\ell(x)$ by Section~\ref{sec:words}. Take the square-zero algebra
\[
                  A'=k\oplus D_x,\qquad
         D_x=\bigoplus_{\beta\in\mathcal R_x}k\varepsilon_\beta,\qquad D_x^2=0 .
\]
Write $x_{\alpha+j\delta}(e)=x_\alpha(t^j e)$ for a root-group element. In the loop group over $A'$ set
\begin{equation}\label{eq:rootsquare}
                   u=a\left(\prod_{\beta\in\mathcal R_x}
                          x_{x\beta}(\varepsilon_\beta)\right)a^{-1}.
\end{equation}
It fixes the middle chamber over $A'$ because conjugation back by $a\dot x$ leaves only positive affine roots. If its image in any quotient by a subspace of $D_x$ belongs to the Iwahori, all $\varepsilon_\beta$ vanish in that quotient. Indeed first remove the conjugation by $a$. The tangent vector of the product at the identity is the sum of the distinct root vectors with the displayed Laurent exponents.

The tangent condition for $I$ allows integral series with constant term in the positive Borel algebra. None of these negative affine roots satisfies the condition. Distinct powers at a fixed root and distinct root spaces at a fixed power give independent coordinates. The root generators are the integral root subgroup coordinates of the split group, so remain nonzero in the tangent space in every characteristic. Equivalently use the differential of the big cell product coordinates at the identity.

For all the points $y'$ in the specified fibre, the middle chamber is the same since the determinant coordinates recover the full flag. Leave the initial segment unchanged and translate the entire suffix by $u$ on the left. Since the middle chamber is fixed this is a gallery over $A'$ through $y'$, by the panel construction over rings in Section~\ref{sec:projectivesupport}. Its terminal chamber is $u I$, independently of the choice of $y'$.

Consequently the values $v_l\in D_x$ of $z_l$ on this deformation are common to the entire fibre, and they span $D_x$: in the quotient by their span all the terminal ratios vanish, so the terminal chamber is the initial one by the scheme-theoretic graph description of Section~\ref{sec:negchart}. The assertion following \eqref{eq:rootsquare} forces every $\varepsilon_\beta$ to vanish.

Put $U_y=\ker\big(k^r\twoheadrightarrow D_x,\ a\mapsto\sum_l a_l v_l\big)$, so $\dim U_y=r-\ell(x)$. Every element of a squared point ideal evaluates to zero in the deformation; this gives the simultaneous kernel inclusion, and $\dim S_y\le\ell(x)$ gives the dimension bound in \eqref{eq:diffblock}.
\end{proof}

\subsubsection{Global forms realizing the differentials}

\sectionopening{Here we realize these differentials by forms of a common degree in the ring of Section~\ref{sec:polaropen}.}

We can include among the generators in Section~\ref{sec:polaropen} forms $\pi_1,\ldots,\pi_r$ of a common degree $\gamma\in\Lambda$ vanishing on $Y$ whose differentials satisfy the identical kernel condition \eqref{eq:diffblock} in the ordinary base $Z^+$.

At $c$ prescribe the actual functions $z_l$ pulled from $\mathcal U_0$ to the ordinary chart of $Z^+$ via \eqref{eq:siteembed}. On all other side-zero charts prescribe zero. Fix an order $n\ge2$ so large that $n q_0-C>1$ in Lemma~\ref{lem:vertorder}. Use Proposition~\ref{prop:linearjets} with far exponent zero and common sufficiently large near exponent $B$ to obtain sections agreeing modulo the $n$th powers of the marked ideals.

At $c$ the functions $z_l$ have positive integral weights. Thus their near expressions in scaled trivializations extend after division by $v_c$, with the prescribed term on the whole special component given by the weight-one term, or zero if the weight is larger. The errors and the other same-side prescriptions extend by zero at index $1$ by \eqref{eq:vorder}. At opposite sites take index $-B R_1^+$, so large $B$ gives zero extensions there. The common degree is
\[
                           \gamma=[B,0;1,-B R_1^+]_0 .
\]
It meets all three generator conditions. These finite choices can be made for every side-zero site before choosing $\theta$.

On $Y$ the sections vanish since the terminal chamber is initial. At any of its closed points the error belongs to the squared maximal ideal. Thus the kernel assertion follows from Lemmas~\ref{lem:diffblock} and \ref{lem:plustower}. Even for $n>Q$ only actual regular sections of the finite chart were prescribed; the comparison with the smooth tower is used only for the differential (order one), and no higher-order identification of the two completions is implicit.

\subsubsection{Incidence in the parameter space}

\sectionopening{Here we use an incidence correspondence to choose a form whose differential is nonzero everywhere on the graph of Section~\ref{sec:weightsites}.}

Fix a sufficiently large $j$ divisible by the common generation exponent in Theorem~\ref{thm:polaropen}. Take finite systems $\mathcal A',\mathcal B'$ of forms in $R^\sharp$ of respective degrees
\begin{equation}\label{eq:transdeg}
                        j\omega-\gamma,\qquad (j-1)\omega+E
\end{equation}
generating on the ordinary graph. Both exist by the shifted generation assertion. On removing the free factors they are systems on $V_c$, and their projective value maps there are independent of the choices of local trivializations. Let
\begin{equation}\label{eq:wholemember}
          G=\sum_{l=1}^{r} A_l\pi_l+\sum_{l=1}^h B_l G_l,\qquad
            A_l\in\operatorname{span}_k\mathcal A',\quad
            B_l\in\operatorname{span}_k\mathcal B',
\end{equation}
with independent coefficient choices and $G_l$ as in \eqref{eq:commonhyper}. Each $G$ is a form of degree $j\omega$ vanishing on the graph.

\begin{theorem}\label{thm:transmember}
For every such $j$ there is a $G$ in \eqref{eq:wholemember} with nonzero differential along the entire graph in the ordinary part of $\mathscr W^+$. On its trivialization presentation let $\mathfrak p$ be the ideal of the closure of the inverse image of $V_c$. For each closed point of that inverse image with maximal ideal $\mathfrak m$, and every $b'\notin\mathfrak m$, one has
\[
                          b'G\notin\mathfrak m\mathfrak p .
\]
\end{theorem}
\begin{proof}
In the chart at a nonzero entry of the second block the first-block derivatives force every $B_l$ to vanish at any point where the differential vanishes, since $s_0$ is a unit. There the remaining condition is $\sum_l A_l\,d\pi_l=0$ in the base cotangent space. The sections whose values vanish contribute no derivatives of their changes of trivialization. The same calculation works after adjoining or removing free trivializations, which introduce only Laurent variables.

The vanishing of this differential is a closed incidence condition on the product of $V_c$ with the projective space $\mathbb P^m$ of the independent parameters. Indeed we may take the above equations on a finite trivializing cover. The base differentials of the $\pi_l$ on $Y$ can be computed in the smooth tower by Lemma~\ref{lem:plustower} and the order-two agreement.

Thus the conditions are vanishing of sections of locally free sheaves there, and the resulting closed conditions agree on overlaps. Equivalently the cotangent map from the tower restricted to $Y$ is an isomorphism. It is surjective by Nakayama and the pointwise isomorphisms, and its kernel inside a locally free sheaf is zero because sections vanishing at every closed point of the reduced $Y$ are zero. Passage to a bundle chart just adjoins independent affine coordinates.

Consider
\[
             f=(\eta,\mathcal A',\mathcal B')
\]
as a morphism from $V_c$ to a product of projective spaces, pulling $\eta$ back from $Y$. For any closed irreducible $U'\subset V_c$ with projection $Y_0\subset Y$ we claim
\begin{equation}\label{eq:imagebound}
                         \dim f(U')\le\dim\eta(Y_0)+h-1 .
\end{equation}
Use the additional map to $\eta(Y_0)\times\mathbb P^{h-1}$ given by the middle chamber and the second factor of \eqref{eq:graphprod}. On a fibre of this map every index in $\Lambda$ restricts trivially by \eqref{eq:etaM}, and $\omega$ also restricts trivially by \eqref{eq:graphprod}. Therefore each system gives a constant map on each reduced irreducible component of this projective fibre, since the ratios in a trivialization come from global functions on the component, which are constant. The joint image of the two maps thus has finite fibres over closed points of the additional image. This proves \eqref{eq:imagebound} by the following elementary dimension calculation.

If a closed irreducible $J\subset R'\times\mathbb P^n$ dominates an integral variety $R'$ and on one closed fibre the common zeros of $t+1$ linear forms miss $J$, then $\dim J\le\dim R'+t$. Work over an affine neighbourhood of the chosen point. In the homogeneous coordinate algebra of $J$ modulo the forms all sufficiently high degrees on the fibre vanish by the homogeneous Nullstellensatz.

One such degree vanishes in a neighbourhood by Nakayama on the finite graded piece, and all higher degrees then vanish since the algebra is generated in degree one. Thus the original algebra there is finite over the algebra generated by the forms over the affine base, by induction on degree. Count transcendence degrees at the generic point and subtract one for the scale of the affine cone.

This gives the estimate. A finite fibre is avoided by a single hyperplane over $k$; for products of projective spaces use a Segre embedding.

Suppose that the bad incidence dominates the parameter space. Take a dominating irreducible component, with projections $U'$ to $V_c$ and $Y_0$ to $Y$, and image $J$ under $(f,1)$ in $f(U')\times\mathbb P^m$. These are closed by projectivity. Choose a closed $y\in Y_0$ whose $\eta$-value lies outside every member of the finite list of Lemma~\ref{lem:diffblock} that fails to contain $\eta(Y_0)$.

The excluded preimages are finitely many proper closed subsets of $Y_0$. For the resulting $S_y$ set $a=\dim S_y$, so $a\ge\dim\eta(Y_0)$. Take $w\in U'$ over $y$.

In the fibre of $J$ over $f(w)$ the coefficient systems have the same projective values as at $w$. Thus $B_l(w)=0$ for all $l$ and the vector of values $(A_l(w))$ belongs to $U_y$ by the simultaneous inclusion \eqref{eq:diffblock}. Multiplication by the respective common nonzero scalars in these systems does not affect the conditions. Evaluation of each coefficient $A_l$ or $B_l$ is onto its one-dimensional fibre by generation, and these coefficients are chosen independently. This confines the indicated fibre to a projective linear space of codimension at least
\[
                         h+r-\dim U_y\ge h+a .
\]
The fibre is nonempty by the definition of $U'$; apply the dimension calculation with $t=m-h-a$, since $t+1$ linear forms suffice to avoid that subspace. Equation \eqref{eq:imagebound} gives
\[
                          \dim J\le a+h-1+m-h-a=m-1 .
\]
This contradicts dominance.

Select parameters outside the closed image of the bad incidence. For this $G$ the differential on the trivialization space is nonzero at every point of the graph, since the Laurent coordinates introduce no change in the condition of first-order vanishing. Thus $G\notin\mathfrak m^2$ and the assertion follows from $\mathfrak p\subset\mathfrak m$.
\end{proof}

\subsubsection{The role of integrality}

\sectionopening{Here we prove algebraic independence of two forms of Section~\ref{sec:polaropen} over the function field of each ordinary component.}

There is also an independence calculation in the same degree, component by component. Fix any reduced irreducible ordinary component of the base, take its horizontal trivializations and the invertible parameters and let $K$ be their function field. The ordinary bundle has points above it with both blocks nonzero. Choose one such point at which the two $s_i$ are nonzero, using the simultaneous choice in Section~\ref{sec:polaropen}.

Use a form of degree $(j-1)\omega+E$ nonzero there by Theorem~\ref{thm:polaropen} and take a surviving term $P'$ consisting of a base form times one monomial in the $X_{i,l}$. Then
\[
                            P's_i X_{i,1}\qquad (i=0,1)
\]
are algebraically independent in $K[X_{i,l}]$ over $K$. Indeed the two exponent vectors are distinct with the same total degree $j>0$, hence linearly independent over $\mathbb Q$, so distinct products of powers have distinct exponent vectors and nonzero coefficients. This is independence after restriction to the indicated component. It does not prove algebraic independence over a base ring with vertical zero divisors, since a factor that vanishes on another component might have a nonzero annihilator.

The graph is projective, the twist fixes the class also after taking the power $j$, and its restriction still has the computed point degree. On the enlarged model the selected form gives the stated first-order condition, including when the characteristic divides $j$. The model can have singularities even along the graph, and the form need not cut out a smooth scheme there.

The use of tangent vectors in this subsection supplies no smoothness assertion along the rest of the support. The vanishing in Theorem~\ref{thm:onlydegree} remains to be proved.

\section{Ramanujan bounds and descent}

\subsection{The upper bound contains the Ramanujan conjecture}\label{sec:ramanujan}

\sectionopening{In this subsection, we relate the spectral assertion of Section~\ref{sec:question} to the Ramanujan conjecture for general linear groups.}

We show that an affirmative answer to Question~\ref{q:global} for $\SL_n$ at a single finite place implies the generalized Ramanujan conjecture at that place for every cuspidal automorphic representation of $\GL_n$ unramified there. The proof restricts cusp forms from $\GL_n$ to $\SL_n$. It uses the Satake normalization of Section~\ref{sec:sat}, the string calculation of Section~\ref{sec:strings} and the bound of Luo, Rudnick and Sarnak \cite{LRS}.

It gives no new case of either assertion. It shows that Hypothesis~\ref{hyp:gap}, through the reduction of Theorem~\ref{th:conditional}, implies the Ramanujan conjecture for $\GL_n$ at unramified finite places. Section~\ref{sec:converse} proves the converse for $\SL_n$ using the spectral decomposition of $\GL_n$, so that the question for $\SL_n$ and the Ramanujan conjecture up to unitary twists for $\GL_m$, $m\le n$, are equivalent, and gives an unconditional approximation.

\subsubsection{The standard realization of \texorpdfstring{$\SL_n$}{SLn}}

\sectionopening{Here we identify the integral realization of Section~\ref{sec:models} in type $A_{n-1}$ with $\SL_n$.}

Let $n\ge2$, $I=\{1,\ldots,n-1\}$ and let $A$ be the Cartan matrix of type $A_{n-1}$. In the Chevalley case $X=\Z^I$ has basis $\omega_1,\ldots,\omega_{n-1}$ and $\alpha_i=2\omega_i-\omega_{i-1}-\omega_{i+1}$ has coordinates $(A_{ij})_{j\in I}$, with $\omega_0=\omega_n=0$. Put
\[
 \epsilon_a=\omega_a-\omega_{a-1}\quad(1\le a\le n),\qquad
 E_i=e_{i,i+1},\quad F_i=e_{i+1,i},\quad B=1 .
\]
\begin{lemma}\label{lem:slnreal}
These data form a realization in the sense of Section~\ref{sec:question}. For $R$ a field, a valuation ring or the adele ring of $E$, the generated group is $\SL_n(R)$, and $K=\SL_n(\OO)$. The positive unipotents over $F$ are the upper unitriangular matrices. Identify $Y$ with $\{m\in\Z^n:\sum_a m_a=0\}$ by $\mu\mapsto(\pair{\epsilon_a}{\mu})_a$. Then $c_i=e_i-e_{i+1}$, $t_\mu=\diag(\varpi^{m_1},\ldots,\varpi^{m_n})$ and $\pair{\rho}{\mu}=\sum_a\tfrac{n+1-2a}{2}m_a$.
\end{lemma}
\begin{proof}
The weights span $X$, since $\omega_i=\epsilon_1+\cdots+\epsilon_i$. Since $\epsilon_a=\omega_a-\omega_{a-1}$, $\pair{\epsilon_a}{c_i}=\delta_{a,i}-\delta_{a,i+1}$. Hence $H(c_i)=e_{ii}-e_{i+1,i+1}=[E_i,F_i]$, while $[E_i,F_j]=0$ for $i\ne j$ by multiplication of matrix units. The only nonzero entry of $E_i$ is at $(i,i+1)$, and $\epsilon_i-\epsilon_{i+1}=\alpha_i$. Divided powers are integral because $E_i^2=F_i^2=0$, and $E_i^{\mathsf t}=F_i$. This verifies \eqref{eq:matrix}.

The generators are the transvections $1+te_{i,i+1}$, $1+te_{i+1,i}$; the commutator identity of Section~\ref{sec:models} gives every $1+te_{ab}$, $a\ne b$. Over each ring, the elimination of Section~\ref{sec:models} reduces any $g$ with $\det g=1$, by left multiplication by transvections, to $\diag(d_1,\ldots,d_n)$ with $\prod_a d_a=1$.

Over the adeles the number of steps is bounded and the $d_a$ are idèles. Put $x_a=d_1\cdots d_a$ and let $h_a(x)=1+(x-1)e_{aa}+(x^{-1}-1)e_{a+1,a+1}$. Then
\[
 \diag(d_1,\ldots,d_n)=h_1(x_1)h_2(x_2)\cdots h_{n-1}(x_{n-1}),
\]
since $x_a/x_{a-1}=d_a$ for $a<n$ with $x_0=1$, and $x_{n-1}^{-1}=d_n$. The identity $h_a(x)=w_a(x)w_a(-1)$ of Section~\ref{sec:models} on coordinates $a,a+1$ expresses each factor in the generators with parameters $\pm1,\pm x,\pm x^{-1}$. As all generators have determinant one, the group is $\SL_n$ over each ring.

The remaining assertions follow from Proposition~\ref{prop:group} and $\pair{\epsilon_a}{\mu}=m_a$: the positive roots are $\epsilon_a-\epsilon_b$ ($a<b$), so $\rho=\sum_a\tfrac{n+1-2a}{2}\epsilon_a$.
\end{proof}

\begin{lemma}\label{lem:intheights}
Let $z\in\Hom(Y,\C^\times)$ and suppose that $g_i=z^{c_i}$ has Arthur form. Let $\beta_1,\ldots,\beta_n\in\C^\times$ satisfy $\beta_i/\beta_{i+1}=g_i$ for $1\le i<n$ and $|\beta_1\cdots\beta_n|=1$. Then $\log_b|\beta_a|\in\Z$ for all $a$, where $b=\sqrt q$.
\end{lemma}
\begin{proof}
Here $M=A^{\mathsf t}=A$. The Lie algebra $\mathfrak{sl}_n$ with $e_i=e_{i,i+1}$, $f_i=e_{i+1,i}$ and $h_i=e_{ii}-e_{i+1,i+1}$ is a based Lie algebra of matrix $M$, by the calculation in Section~\ref{sec:polar}. Its Cartan subalgebra $\mathfrak h$ consists of the diagonal matrices of trace zero. Definition~\ref{def:Arthur} applies to this algebra and gives $h=\diag(h_1,\ldots,h_n)\in\mathfrak h$ and integers $d_i$ with $|g_i|=b^{d_i}$ and
\[
            d_ie_i=[h,e_i]=(h_i-h_{i+1})e_i .
\]
The element $h$ belongs to a triple $(h,e,f)$ with the brackets in \eqref{eq:triple}. In the (finite-dimensional) defining representation $he_a=h_ae_a$, so $h_a\in\Z$ by the string argument of Section~\ref{sec:lie}.

Put $s_a=\log_b|\beta_a|$. Then $s_i-s_{i+1}=d_i=h_i-h_{i+1}$ ($1\le i<n$), so $s_a-h_a$ is constant. Since $\sum_as_a=0$ (modulus condition) and $\sum_ah_a=\tr h=0$, $s_a=h_a\in\Z$.
\end{proof}

\subsubsection{Restriction of cusp forms}

\sectionopening{Here we relate cuspidal representations of $\GL_n$ to the spherical spectrum of $\SL_n$ in Section~\ref{sec:question} by restriction.}

Let $\omega$ be a unitary character of $\A^\times/E^\times$. A cuspidal automorphic representation $\pi$ of $\GL_n(\A)$ with central character $\omega$ is an irreducible subrepresentation, for the action of $(\mathfrak{gl}_n,K_\infty)\times\GL_n(\A_f)$ by right translation, of the space $\mathcal A_0(\omega)$ of cusp forms with central character $\omega$ \cite[Definition~3.6, p.~26]{Cogdell}.

Here a cusp form is a smooth function $\phi$ on $\GL_n(E)\backslash\GL_n(\A)$ that is $K$-finite, $\mathcal Z(\mathfrak g)$-finite and of moderate growth \cite[Definition~2.2, p.~17]{Cogdell}, whose constant terms along the unipotent radicals of all proper parabolic subgroups vanish \cite[Definition~2.5, p.~19]{Cogdell}, and with $\phi(xg)=\omega(x)\phi(g)$ for central $x\in\A^\times$.

Here $K_\infty$ is a maximal compact subgroup of $\GL_n(E\otimes_\Q\R)$. Write $K'_v=\GL_n(\OO)$ for the integral subgroup of the split $\GL_n$ model and $K_v=\SL_n(\OO)=K'_v\cap\SL_n(F)$.

Here and in the growth condition, rational invariance means left $\GL_n(E)$-invariance, as in the quotient $\GL_n(k)\backslash\GL_n(\A)$ of the lectures with $k=E$. We use four facts.
\begin{enumerate}[label=(R\arabic*)]
\item\label{R:bounded} Every cusp form as above is bounded on $\GL_n(\A)$ (justified below). Moreover, the space $L^2_0(\omega)$ of cuspidal functions with central character $\omega$, square integrable modulo the centre, is a discrete Hilbert sum $\widehat\bigoplus_jV_j$ of irreducible unitary representations with finite multiplicities \cite[Theorem~3.7, p.~26]{Cogdell}.

The cusp forms with central character $\omega$ form the algebraic direct sum $\mathcal A_0(\omega)=\bigoplus_j(V_j)_K$ of smooth finite-level, $K_\infty$-finite vectors in the individual $V_j$ \cite[p.~26]{Cogdell}. The elements of each such space are cusp forms.
\item\label{R:flath} $\pi$ is isomorphic to a restricted tensor product $\bigotimes'_w\pi_w$ of irreducible admissible local representations by Flath's decomposition \cite[Theorem~3.2 and Corollary~3.2.1, pp.~23--24]{Cogdell}. For the corresponding unitary constituents the Hilbert version is \cite[Theorem~3.6, p.~25]{Cogdell}. We say that $\pi$ is unramified at $v$ if $\pi_v$ has a nonzero $K'_v$-fixed vector.
\item\label{R:cass} An irreducible admissible representation of $\GL_n(F)$ with a nonzero $K'_v$-fixed vector embeds into the normalized induction $\operatorname{Ind}(\chi)$ from the upper triangular Borel subgroup of an unramified character $\chi=(\chi_1,\ldots,\chi_n)$ of the diagonal torus \cite[Proposition~2.6, p.~396]{Casselman}. The hypothesis there is a nonzero vector fixed by the Iwahori subgroup, which is contained in $K'_v$.

The Satake parameters are the multiset of $\alpha_a=\chi_a(\varpi)$, independent of the embedding since the spherical character determines the Weyl orbit by Section~\ref{sec:sat} and the computation below. For a generic spherical representation these agree with \cite[Lecture~7, pp.~54--55, Proposition~7.2]{Cogdell}. In this case $L(s,\pi_v)=\prod_a(1-\alpha_aq^{-s})^{-1}$ by the specialization of \cite[Theorem~7.1, p.~58]{Cogdell} with a trivial second character and unramified additive character. In degree one this is the definition. This is the normalization of \cite[p.~2]{LRS}.
\item\label{R:lrs} If $n\ge2$ and $\pi$ is unramified at $v$, then for every $a$ \cite[Theorem~2(a), preprint p.~3]{LRS}
\[
          \bigl|\log_q|\alpha_a|\bigr|\le\frac12-\frac1{n^2+1}.
\]
For $n=1$, $\log_q|\alpha_1|=0$ since the character is unitary. For our purpose the strict bound $q^{-1/2}<|\alpha_a|<q^{1/2}$ of Jacquet and Shalika \cite{JS81} for unitary generic unramified representations would also suffice \cite[Corollary~7.1.2, p.~58]{Cogdell}, since local components of cuspidal representations are generic.
\end{enumerate}

\paragraph{Boundedness and the algebraic summands in \ref{R:bounded}.}
Restriction to a subgroup requires finite sums of classical forms, since infinitely many unitary summands may share a compact type.

As a second source we use Grobner and \v{Z}unar \cite[\S4.5, (4.28)--(4.29) and footnote 4, p.~25, Theorem~4.30 and Remark~4.31, p.~26]{GZ}, for connected reductive groups over number fields. They remove the real split central subgroup and fix a finite-codimension ideal $\mathcal J$ of the infinitesimal centre for the algebraic decomposition. For $\GL_n$ write $a(t)$ for the scalar with component $\exp(t/(n[E:\Q]))$ at all infinite places and one elsewhere.

Then $|\det a(t)|_\A=e^t$. If $\omega(a(t))=e^{\mathrm i\tau t}$, twist by $|\det|_\A^{-\mathrm i\tau}$ to make this action trivial. The twist preserves compact types, cuspidality, infinitesimal finiteness and moderate growth. We can use the norm-one quotient, since the map $g\mapsto a(-\log|\det g|_\A)g$ identifies it with the quotient by this real centre.

On the remaining central classes use the isotypic subspace for the prescribed unitary character. These classes form the compact norm-one idele class group by Section~\ref{sec:escape}. Integrating absolute squares over that group changes the norm by one fixed factor, and on each irreducible summand the centre acts by scalars.

A classical cusp form of the given character has an annihilator of finite codimension in the infinitesimal centre. It has uniform moderate growth by \cite[Definition~2.3 and the paragraph following it, p.~18]{Cogdell}. In this growth condition the exponent is common to all derivatives, with a constant allowed to depend on the derivative. After twisting, the form therefore belongs to the space in \cite[Remark~2.7, p.~10, and (4.29), p.~25]{GZ} for a suitable $\mathcal J$. In particular only finitely many Hilbert summands occur in it.

For the bound apply \cite[proof of Theorem~4.20, Steps~1--2, pp.~23--24, especially (4.22)]{GZ} with $L=\GL_n$. Take the index $r$ in their decreasing compact open basis $K_{L,r}$ large enough that the twisted vector is fixed at that level and killed by $\mathcal J^r$. The equality (4.22) puts this vector in their cuspidal Schwartz space. Its seminorm $q_{0,1}$ is finite, that is,
\[
        \sup_{|\det g|_\A=1}|\phi(g)|<\infty .
\]
By the central section $a(t)$ and unitarity the bound holds on $\GL_n(\A)$, hence for every right translate. Here $|\det g|_\A=1$, not $\det g=1$, is essential: the estimate of \cite[Theorem~2.2, p.~20]{Cogdell} is on the slice $\det g=1$, and scalars change determinants only by $n$th powers, which would leave a determinant-class issue.

Conversely fix an irreducible Hilbert summand $V$. First each central differential operator $Z$ acts by a scalar on its smooth vectors of finite level. These vectors are dense by convolution with smooth approximate identities. The operator is closable on them by integration by parts, since the formal adjoint has this same dense domain. The graph is invariant under the diagonal group action.

For the infinite places this follows because the adjoint action fixes $Z$. Indeed the complexified groups are products of connected general linear groups, and the differential of the adjoint action on $Z$ is zero. The orthogonal projection onto the closed graph has scalar entries on $V\oplus V$ by Schur's lemma. Hence the closed graph is $V$ tensored with a subspace of $\C^2$.

A graph with dense domain forces that subspace to be the line of a scalar map. The resulting scalars define a character on the infinitesimal centre by composition on smooth vectors. Let $\mathcal J$ be its kernel.

It remains to check that $V$ occurs in the set of summands for this $\mathcal J$ in (4.29). Convolve vectors in $V$ with smooth kernels of compact support on the norm-one adelic group. Then average at infinity against polynomials in the real and imaginary parts of the compact matrix entries. This gives a dense set of smooth finite-level, $K_\infty$-finite vectors.

Indeed continuous translations are approximated by the first convolutions near the identity. For the second choose a faithful unitary realization of $K_\infty$ of dimension $d$ and use the polynomials
\[
                    \left(\frac{d+\Re\tr(k)}{2d}\right)^l
\]
normalized to integral one. Here $(d+\Re\tr(k))/(2d)\in[0,1]$, with value $1$ only at $k=1$. On the complement of any identity neighbourhood its maximum is smaller than its minimum on some smaller neighbourhood of positive Haar measure. The normalized integrals over that complement thus tend to zero. Translates of each polynomial lie in a finite dimensional space of bounded degree. Both operations together are convolution against a smooth compactly supported kernel.

For such a convolution write $\Omega$ for a compact support of the kernel. Its derivatives are given by kernels supported on the same set. At a norm-one matrix $g$, Cauchy--Schwarz bounds each derivative by a constant for that kernel and derivative times the Hilbert norm of the vector being convolved and
\[
       \#\{\gamma\in\GL_n(E):\gamma\in
                              g\Omega\Omega^{-1}g^{-1}\}^{1/2}.
\]
Indeed this number before taking the square root bounds the multiplicity of the projection of $g\Omega$ to the rational quotient. On compact sets the same estimate justifies differentiation and gives a smooth representative.

Put $H_w=\max\bigl(1,\ |g_{ij}|_w,\ |(g^{-1})_{ij}|_w:\ 1\le i,j\le n\bigr)$ at each place $w$, with the square of the complex modulus at complex places. The count is $\le c_0(\prod_wH_w)^{e_0}$ with constants $c_0,e_0$ independent of $g$. Each entry of a $\gamma$ to be counted satisfies $|\gamma_{ij}|_w\le c_wH_w^2$ with fixed $c_w$, and $c_w=1$ for almost all $w$.

At the finite places these inequalities supply a common denominator ideal of norm $\le c_1(\prod_wH_w)^2$, with $c_1$ independent of $g$. Its integral norm clears all denominators, since it kills the additive quotient of $\OO_E$ by the ideal. Every cleared entry belongs to the fixed lattice $\OO_E$ with archimedean coordinates bounded by a polynomial in the height.

Counting lattice points in a box proves the claim. Extending trivially along $a(t)$ still gives a polynomial bound by the determinant bounds for $g$ and $g^{-1}$. This is uniform moderate growth since the polynomial exponent is independent of the derivative.

The cuspidal period of the convolution vanishes everywhere by continuity and its almost everywhere vanishing, using compactness of the unipotent quotient. A nonzero such vector therefore belongs to the left side of (4.29) for this $\mathcal J$. Orthogonality forces $V$ to occur on the right. Equation (4.29) now gives the whole irreducible algebraic summand of smooth finite-level, $K_\infty$-finite vectors of $V$. This proves the asserted constituent interpretation. Undoing the central twist returns to $\omega$.

For the split model of $\GL_n$ in Section~\ref{sec:models} the plane wave \eqref{eq:wave} with parameter $\chi$ is
\[
 f^\circ_\chi(ut_mk)=\bigl(\prod_a\alpha_a^{m_a}\bigr)\;q^{-\pair{\rho}{m}}\qquad(u\in U(F),\ m\in\Z^n,\ k\in K'_v).
\]
It is the $K'_v$-fixed vector of $\operatorname{Ind}(\chi)$ with $f^\circ_\chi(1)=1$, since $\delta^{1/2}(t_m)=q^{-\pair{\rho}{m}}$ by Section~\ref{sec:sat}, and $\operatorname{Ind}(\chi)^{K'_v}=\C f^\circ_\chi$ by the Iwasawa decomposition $\GL_n(F)=U(F)T(F)K'_v$. For a compactly supported bi-$K'_v$-invariant function $L$, Section~\ref{sec:sat} gives
\begin{equation}\label{eq:indeig}
         \sum_{yK'_v}L(y)f^\circ_\chi(xy)=a_L(\chi)f^\circ_\chi(x),\qquad
         a_L(\chi)=\sum_{yK'_v}L(y)f^\circ_\chi(y).
\end{equation}

\begin{lemma}\label{lem:sphline}
Let $\pi_v$ be as in \ref{R:cass}. Then the $K'_v$-fixed space of $\pi_v$ is a line, on which $\sum_{yK'_v}L(y)\pi_v(y)$ acts by $a_L(\chi)$.
\end{lemma}
\begin{proof}
By \ref{R:cass} we may regard $\pi_v$ as an invariant subspace $V_1\subseteq\operatorname{Ind}(\chi)$. Then
\[
    V_1^{K'_v}\subseteq\operatorname{Ind}(\chi)^{K'_v}=\C f^\circ_\chi,
\]
and $V_1^{K'_v}\ne0$ by hypothesis, so $V_1^{K'_v}=\C f^\circ_\chi$. The Hecke operators act on this line by restriction, and \eqref{eq:indeig} at $x=1$ identifies the scalar.
\end{proof}

\begin{proposition}\label{prop:restrict}
Let $\pi$ be a cuspidal automorphic representation of $\GL_n(\A)$ with unitary central character, unramified at $v$, with Satake parameters $\alpha_1,\ldots,\alpha_n$. Define $z\in\Hom(Y,\C^\times)$ by $z^\mu=\prod_a\alpha_a^{m_a}$ in the coordinates of Lemma~\ref{lem:slnreal}. Then $z\in\Sigma_{\SL_n}(E,v)$ for the realization of Lemma~\ref{lem:slnreal}; in fact some unit vector $\phi$ satisfies $T_x\phi=a_x(z)\phi$ for all $x\in\SL_n(F)$.
\end{proposition}
\begin{proof}
By \ref{R:flath} and Lemma~\ref{lem:sphline} the space $V^\circ$ of forms in $\pi$ fixed by $K'_v$ is nonzero. Any $\phi\in V^\circ$ corresponds to a finite sum of pure tensors whose $v$-component lies in the fixed line of $\pi_v$. The tensor isomorphism intertwines right translation by $\GL_n(F)$ with $\pi_v$, so
\begin{equation}\label{eq:glhecke}
   \sum_{yK'_v\subset K'_vxK'_v}\phi(gy)=a_x(\chi)\phi(g),\qquad
   a_x(\chi)=\sum_{yK'_v\subset K'_vxK'_v}f^\circ_\chi(y).
\end{equation}
Let $\A^v$ denote the adeles with trivial component at $v$. For $x\in\GL_n(\A^v)$ the right translate $R(x)\phi$ of $\phi\in V^\circ$ need not be $K_\infty$-finite, but it is smooth, left $\GL_n(E)$-invariant, cuspidal, right $K'_v$-invariant, has the same supremum norm as $\phi$, and satisfies \eqref{eq:glhecke}, because translation away from $v$ commutes with the coset sums at $v$.

\emph{Some restriction is nonzero.} Choose $\phi\in V^\circ$ and $g\in\GL_n(\A)$ with $\phi(g)\ne0$. Take $e\in E^\times$ with $\ord_v e=\ord_v\det g_v$ and put $\gamma=\diag(e,1,\ldots,1)$. Then $u=\det(\gamma^{-1}g_v)\in\OO^\times$, so $d=\diag(u,1,\ldots,1)\in K'_v$ and $s=\gamma^{-1}g_vd^{-1}\in\SL_n(F)$.

Write $x^v\in\GL_n(\A^v)$ for the components of $\gamma^{-1}g$ away from $v$. Left invariance under $\gamma$ and right invariance under $d$ give
\[
                     \phi(g)=\phi(\gamma^{-1}g)=\phi(x^vs)=(R(x^v)\phi)(s),
\]
because $x^v$ and $s$ commute. Thus $\phi_1=R(x^v)\phi$ has the properties just listed and $\phi_1(s)\ne0$ with $s\in\SL_n(\A)$.

\emph{The restriction.} Let $f=\phi_1|_{\SL_n(\A)}$. It is continuous, nonzero, left $\SL_n(E)$-invariant, right $K_v$-invariant, and bounded by \ref{R:bounded} applied to $\phi$, hence square integrable for the invariant probability measure of Section~\ref{sec:haar}.

\emph{Cosets.} Let $x\in\SL_n(F)$. If $y_1,y_2\in\SL_n(F)$ and $y_1K'_v=y_2K'_v$, then $y_1^{-1}y_2\in K'_v\cap\SL_n(F)=K_v$. Thus $yK_v\mapsto yK'_v$ is an injection $K_vxK_v/K_v\hookrightarrow K'_vxK'_v/K'_v$. For surjectivity let $D=\{\diag(u,1,\ldots,1):u\in\OO^\times\}$. Then $K'_v=DK_v$, since $\diag(\det k,1,\ldots,1)^{-1}k\in K_v$ for $k\in K'_v$, and $D$ normalizes $K_v$.

By the Cartan decomposition for the split group $\SL_n$ \cite[Proposition 2.6, p.~4]{Gross}, $x\in K_vt_\mu K_v$ for some $\mu\in Y$. A coset in $K'_vxK'_v$ has the form $dkxK'_v$ with $d\in D$ and $k\in K_v$. It equals $yK'_v$ for
\[
     y=dkxd^{-1}=(dkd^{-1})(dxd^{-1})\in K_v\,(dK_vt_\mu K_vd^{-1})=K_vt_\mu K_v=K_vxK_v ,
\]
because $d$ normalizes $K_v$ and commutes with $t_\mu$. Hence $K_vxK_v/K_v\to K'_vxK'_v/K'_v$ is bijective, and for $g\in\SL_n(\A)$, \eqref{eq:glhecke} gives
\[
   \sum_{yK_v\subset K_vxK_v}f(gy)=a_x(\chi)f(g).
\]

\emph{The scalar.} Every $y\in\SL_n(F)$ has an Iwasawa decomposition $y=ut_\mu k$ in $\SL_n(F)$ with $\mu\in Y$ and $k\in K_v\subseteq K'_v$, by Section~\ref{sec:sat}. In the coordinates of Lemma~\ref{lem:slnreal} the two plane waves therefore agree on $\SL_n(F)$:
\[
     f^\circ_\chi(y)=\bigl(\prod_a\alpha_a^{m_a}\bigr)q^{-\pair{\rho}{\mu}}=z^\mu q^{-\pair{\rho}{\mu}}=f_z(y).
\]
The two $\rho$ coincide since the positive roots do, and summing over the common coset representatives gives $a_x(\chi)=a_x(z)$.

\emph{Conventions of Definition~\ref{def:spec}.} Put $\Phi(a\SL_n(E))=f(a^{-1})$ for $a\in\SL_n(\A)$. This is well defined by left invariance of $f$. It satisfies $\Phi(k\omega)=\Phi(\omega)$ for $k\in K_v$, and
\[
 (T_x\Phi)(a\SL_n(E))=\sum_{yK_v}f(a^{-1}y)=a_x(z)\Phi(a\SL_n(E)).
\]
Inversion carries the invariant probability measure of $\SL_n(E)\backslash\SL_n(\A)$ to a $\SL_n(\A)$-invariant probability measure $m$ on $X_G$ for the left action, as required in Definition~\ref{def:spec}. The normalized $\Phi$ therefore satisfies the inequalities of Definition~\ref{def:spec} for every finite $S$ and every $\epsilon>0$.
\end{proof}

\begin{theorem}\label{th:ramanujan}
Let $n\ge2$, let $E$ be a number field and $v$ a finite place. Suppose Question~\ref{q:global} has an affirmative answer for the realization of $\SL_n$ in Lemma~\ref{lem:slnreal} at $(E,v)$. Then every cuspidal automorphic representation $\pi$ of $\GL_n(\A_E)$ with unitary central character that is unramified at $v$ satisfies $|\alpha_a|=1$ for all Satake parameters at $v$.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:restrict} the parameter $z$ lies in $\Sigma_{\SL_n}(E,v)$, so $g_i=z^{c_i}=\alpha_i/\alpha_{i+1}$ has Arthur form. The central element $\varpi\cdot1$ acts on $\operatorname{Ind}(\chi)\supseteq\pi_v$ by $\prod_a\alpha_a=\omega_v(\varpi)$, so $|\alpha_1\cdots\alpha_n|=1$. Lemma~\ref{lem:intheights} with $\beta_a=\alpha_a$ gives $\log_q|\alpha_a|\in\tfrac12\Z$, and the bound in \ref{R:lrs} is $<\tfrac12$, so $\log_q|\alpha_a|=0$.
\end{proof}

\begin{corollary}\label{cor:hypram}
If Hypothesis~\ref{hyp:gap} holds for all Chevalley groups whose diagram has no isolated vertices, then for every $n\ge2$, every number field $E$ and every finite place $v$, all cuspidal automorphic representations of $\GL_n(\A_E)$ with unitary central character unramified at $v$ have tempered Satake parameters $|\alpha_a|=1$ at $v$, and so are tempered at $v$.
\end{corollary}
\begin{proof}
Theorem~\ref{th:conditional} gives an affirmative answer to Question~\ref{q:global} for all data, in particular for the realization of Lemma~\ref{lem:slnreal}. For $n=2$ the diagram $A_1$ is an isolated vertex, and this case of Theorem~\ref{th:conditional} rests on the reduction of Section~\ref{sec:red}, which uses the hypothesis only for diagrams without isolated vertices.

Theorem~\ref{th:ramanujan} gives $|\alpha_a|=1$. An unramified generic representation with tempered Satake parameters is fully induced from unitary characters \cite[Section~7.1, p.~54]{Cogdell}, hence tempered; elsewhere we use only $|\alpha_a|=1$.
\end{proof}

\begin{remark}[What this says about the open hypothesis]\label{rem:openhyp}
The conclusion of Corollary~\ref{cor:hypram} is the generalized Ramanujan conjecture at unramified finite places. Already for $n=2$ and $E=\Q$ it includes the Ramanujan conjecture at $p$ for Maass cusp forms. Kim and Sarnak give the exponent $7/64$ for $n=2$ over $\Q$ \cite[Appendix~2]{KimSarnak}, and Blomer and Brumley over any number field \cite[Theorem~1, p.~583]{BB}. Thus a proof of Hypothesis~\ref{hyp:gap} would have to give the full conjecture in this case. The deduction uses no unproved hypothesis on $L$-functions.
\end{remark}

\begin{remark}[Rank one]\label{rem:rankonereal}
For $n=2$ the realization of Lemma~\ref{lem:slnreal} is the one of Section~\ref{sec:rankone}, and $z=\alpha_1/\alpha_2$. Proposition~\ref{prop:restrict} gives $T$-eigenvectors in $L^2_{\rm cusp}(Y)^K$ with eigenvalue $q(z+z^{-1})+q-1$. Their cuspidality follows because the unipotent radical of the upper Borel subgroup is the same for $\SL_2$ and $\GL_2$.

By \eqref{eq:bbrefined} below, $q^{-7/32}\le|z|\le q^{7/32}$ (see the proof of Corollary~\ref{cor:bbsl2}). The eigenvalues are real ($T$ self-adjoint) and $\ge-q-1$ (positivity), so $z\in\T$ or $z>0$. Hence these eigenvalues lie in $[-q-1,\,q(q^{7/32}+q^{-7/32})+q-1]$, and \eqref{eq:cusp} for them is equivalent to the Ramanujan conjecture at $v$ for the corresponding $\pi$. Section~\ref{sec:rankoneequiv} shows that these restrictions are dense and obtains an equivalence.
\end{remark}

\subsubsection{Rank one: an equivalence with the Ramanujan conjecture}\label{sec:rankoneequiv}

\sectionopening{Here we combine the description of the noncuspidal spectrum in Section~\ref{sec:noncusp} with restriction from $\GL_2$ to prove the rank-one equivalence.}

In this subsubsection $H=\SL_2$ and $G=\GL_2$ over $E$, $Y=H(E)\backslash H(\A)$ carries the invariant probability measure and right translation, $K_v=\SL_2(\OO)$, $K'_v=\GL_2(\OO)$, and $T=\sum_{yK_v\subset K_vt_1K_v}R(y)$ is the operator of Section~\ref{sec:rankone}. For a representation $\sigma$ of $G(F)$ we write $\sigma(T)$ for the same coset sum.

For a unitary character $\omega$ of $\A^\times/E^\times$ let $L^2_0(\omega)$ be the space of cuspidal functions on $G(E)\backslash G(\A)$ with central character $\omega$, square integrable modulo the centre \cite[pp.~18--19]{Cogdell}. A cuspidal automorphic representation is an irreducible constituent of the space $\mathcal A_0(\omega)$ of cusp forms of \ref{R:bounded} \cite[Definition~3.6, p.~26]{Cogdell}.

Here $Y=\Z c_1$, and we identify $z\in\Hom(Y,\C^\times)$ with the number $z^{c_1}$, which is $\alpha_1/\alpha_2$ in Proposition~\ref{prop:restrict}.

\begin{theorem}\label{th:rankoneequiv}
For a number field $E$ and a finite place $v$ the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item Question~\ref{q:global} has an affirmative answer for $\SL_2$ at $(E,v)$, with its Chevalley realization; by Lemma~\ref{lem:realind} this is equivalent to an affirmative answer for every realization with matrix $A_1$.
\item The norm bound \eqref{eq:cusp} holds.
\item For every cuspidal automorphic representation $\pi$ of $\GL_2(\A_E)$ with unitary central character and every unitary character $\mu$ of $F^\times$ such that $\pi_v\otimes(\mu\circ\det)$ is unramified, both Satake parameters of $\pi_v\otimes(\mu\circ\det)$ have absolute value one.
\end{enumerate}
\end{theorem}

Condition (iii) is the Ramanujan conjecture at $v$ for those $\pi$ whose local component becomes unramified after a unitary twist, and (i)$\Leftrightarrow$(ii) is Corollary~\ref{cor:cusp}.

\begin{lemma}\label{lem:localiii}
Condition (iii) holds if and only if $\operatorname{spec}(\pi_v(T)|\pi_v^{K_v})\subseteq[-q-1,3q-1]$ for every $\pi$ as in (iii); here $\dim\pi_v^{K_v}<\infty$.
\end{lemma}
\begin{proof}
\emph{Finite dimension}, in every rank $m$. Since $[\GL_m(\OO):\SL_m(\OO)]=\infty$, admissibility does not apply directly. Let $U_a=1+\varpi^a\OO$ with $a>e=\ord_v(m)$ and the smooth central character trivial on $U_a$. Then
\[
       U_{a+e}\subseteq U_a^m .
\]
Indeed for $y\in\varpi^{a+e}\OO$ the map
\[
               x\longmapsto m^{-1}
                  \left(y-\sum_{j=2}^m\binom mj x^j\right)
\]
preserves $\varpi^a\OO$ and has Lipschitz constant $\le q^{e-a}<1$ there (difference of powers); by completeness its fixed point $x$ solves $(1+x)^m=1+y$. As $\det(u^{-1}I_m)=u^{-m}$,
\[
 \SL_m(\OO)\,(U_aI_m)=\{k\in\GL_m(\OO):\det k\in U_a^m\},
\]
a compact open subgroup with the same fixed vectors as $\SL_m(\OO)$ in this representation. Admissibility in \ref{R:flath} gives $\dim\pi_v^{K_v}<\infty$, also at primes dividing $m$.

\emph{Rank two.} Put $w=z+z^{-1}$ and $\lambda=qw+q-1$. The roots $z^{\pm1}$ of $X^2-wX+1$ have product one and are complex conjugate or real, so $w\in[-2,2]\iff|z|=1$. Thus $\lambda\in[-q-1,3q-1]\iff|z|=1$.

Let $D=\{d_u=\diag(u,1):u\in\OO^\times\}$. It normalizes $K_v$ and commutes with $t_1$, so conjugation by $d_u$ permutes the cosets in $K_vt_1K_v/K_v$, and $\pi_v(d_u)$ preserves $\pi_v^{K_v}$ and commutes with $\pi_v(T)$. By smoothness $D$ acts on the finite-dimensional space $\pi_v^{K_v}$ through a finite quotient, hence diagonalizably, with characters $\nu$ of $\OO^\times$.

Fix one eigenspace $W_\nu$. Choose a unitary character $\mu$ of $F^\times$ with $\mu|_{\OO^\times}=\nu^{-1}$. In $\sigma=\pi_v\otimes(\mu\circ\det)$ the vectors of $W_\nu$ are fixed by $D$ and by $K_v$, hence by $K'_v=DK_v$. By Lemma~\ref{lem:sphline}, $\dim\sigma^{K'_v}=1$, so $\dim W_\nu=1$. The twist does not change the action of $H(F)$, so $\pi_v(T)=\sigma(T)$ on it.

By Lemma~\ref{lem:sphline} and the coset bijection in the proof of Proposition~\ref{prop:restrict} with $n=2$, the eigenvalue is $\lambda=q(z+z^{-1})+q-1$ with $z=\alpha_1/\alpha_2$, where $\alpha_1,\alpha_2$ are the Satake parameters of $\sigma$.

Conversely if $\pi_v\otimes(\mu\circ\det)$ is unramified with $\mu$ unitary, its $K'_v$-fixed line lies in $\pi_v^{K_v}$ and has eigenvalue $q(z+z^{-1})+q-1$ for the corresponding ratio $z$. In both directions the central character of $\sigma$ is unitary, so $|\alpha_1\alpha_2|=1$, and $|z|=1\iff|\alpha_1|=|\alpha_2|=1$. The equivalence $\lambda\in[-q-1,3q-1]\iff|z|=1$ completes the proof.
\end{proof}

\begin{proof}[Proof that (ii) implies (iii)]
Let $\pi$ be as in (iii) and $x\in\pi_v^{K_v}$ an eigenvector of $\pi_v(T)$ with eigenvalue $\lambda$. By \ref{R:flath} there is a nonzero cusp form $\phi\in\pi$ corresponding to a pure tensor with $v$-component $x$. It is right $K_v$-invariant and $T\phi=\lambda\phi$. Choose $g$ with $\phi(g)\ne0$, choose $e\in E^\times$ with $\ord_ve=\ord_v\det g_v$ and put $\gamma=\diag(e,1)$.

Then $\gamma^{-1}g_v=s\,d_u$ with $s\in H(F)$ and $u\in\OO^\times$. With $x^v$ the components of $\gamma^{-1}g$ away from $v$,
\[
            \phi(g)=\phi(\gamma^{-1}g)=\phi(s\,x^vd_u)=(R(x^vd_u)\phi)(s).
\]
The function $\phi_1=R(x^vd_u)\phi$ need not lie in $\pi$ since $x^v$ may have archimedean components. It is smooth, left $G(E)$-invariant, cuspidal, has the same supremum norm as $\phi$, is right $K_v$-invariant since $d_u$ normalizes $K_v$, and satisfies $T\phi_1=\lambda\phi_1$ since conjugation by $d_u$ permutes the cosets of $T$. Its restriction $f$ to $H(\A)$ is continuous, bounded by \ref{R:bounded} applied to $\phi$, cuspidal because $\SL_2$ and $\GL_2$ have the same upper unipotent subgroup, nonzero at $s$, right $K_v$-invariant and satisfies $Tf=\lambda f$.

By (ii), $|\lambda|\le3q-1$, and $\lambda\ge-q-1$ by the positivity $T+(q+1)\ge0$ of Section~\ref{sec:rankone}, valid for every unitary representation. Thus $\lambda\in[-q-1,3q-1]$, and Lemma~\ref{lem:localiii} gives (iii).
\end{proof}

For the converse we show that restrictions of cusp forms are dense.

\begin{lemma}[Restriction in arbitrary rank]\label{lem:dense}
For $n\ge2$ put $H=\SL_n$, $G=\GL_n$ and $Y=H(E)\backslash H(\A)$. The restrictions to $H(\A)$ of classical cusp forms in individual cuspidal automorphic representations of $G(\A)$ with unitary central characters span a dense subspace of $L^2_{\rm cusp}(Y)$. It suffices to use central characters trivial on the real split centre $a(\R)$.
\end{lemma}

\begin{proof}
Every such restriction is square integrable by \ref{R:bounded} and finite volume, and is cuspidal since corresponding standard parabolics have the same unipotent radical. It suffices to consider standard parabolics because rational flags can be carried into the standard flag by rational determinant-one matrices. Write
\[
  G^1=\{g\in G(\A):|\det g|_\A=1\},\quad
  X^1=G(E)\backslash G^1,\quad
  C^1=E^\times\backslash\A^1,\quad
  \A^1=\ker(|\cdot|_\A).
\]
We use the Hilbert decomposition on $X^1$ from \cite[(4.28), p.~25]{GZ} with \emph{all} the central characters of $C^1$. By the argument for \ref{R:bounded}, finite sums of classical cusp forms from the individual summands are dense in $L^2_{\rm cusp}(X^1)$. We extend these forms trivially along $a(\R)$.

In $\A^1$ choose a product neighbourhood
\[
       B=B_\infty\times D
\]
of $1$, where $B_\infty$ is relatively compact and open in the archimedean ideles of total norm one and $D$ is an open subgroup of the finite integral idele units. Take it small enough that $BB^{-1}\cap E^\times=\{1\}$, possible by discreteness. Also take $B_\infty$ small enough that $t\mapsto b(t)$ is a continuous choice of $n$th root there, by local logarithms. In particular $|b(t)|_\A=1$. Denote by $B$ also its open image in $C^1$, and put
\[
  d(\kappa)=\diag(\kappa,1,\ldots,1),\qquad
  s(t,\kappa)=b(t)I_n\,d(\kappa),
\]
with the unspecified components equal to the identity.
The map
\[
       Y\times B\longrightarrow (\det)^{-1}(B)\subset X^1,\qquad
                (h,t,\kappa)\longmapsto h s(t,\kappa)
\]
is a homeomorphism. Indeed a rational left multiplier puts the determinant in the chosen lift of $B$ by multiplying by $d(e)$ for a suitable $e\in E^\times$. The lift is unique, and remaining rational changes have determinant one. The inverse on each open lift is continuous by right multiplication by $s(t,\kappa)^{-1}$.

Up to one constant the quotient measure here is $dh\,dt\,d\kappa$ for the invariant measure on $Y$ and Haar measures on the two factors of $B$. In fact $G^1$ is the semidirect product of $H(\A)$ and $d(\A^1)$. Conjugation by $d(u)$ preserves Haar measure on $H(\A)$, since at each place $\det\bigl(\Ad d(u)|_{\mathfrak{sl}_n}\bigr)=1$: it multiplies the entries $(1,b)$ and $(b,1)$, $b>1$, by $u$ and $u^{-1}$ and fixes all others.

This determinant gives the change of a left invariant top form at the identity and hence everywhere. The product measure therefore gives Haar measure in the semidirect product. Replacing $d(t\kappa)$ by $s(t,\kappa)$ amounts to a right translation in the unimodular first factor. Passing to the rational quotient on the open lift divides out just $H(E)$, as asserted.

Normalize the product measure $dm$ on $B$ to mass one and absorb the preceding constant in the normalization on $X^1$. The maps
\[
 \begin{aligned}
  (Jf)(hs(t,\kappa))&=f(h) \quad ((t,\kappa)\in B),\\
  (J^*F)(h)&=\int_B F(hs(t,\kappa))\,dm(t,\kappa)
 \end{aligned}
\]
with $Jf$ zero outside the indicated set are an isometry and its adjoint. In particular $J^*J=1$. The image under $J$ of a cusp function is cuspidal, since left insertion of a unipotent element leaves $(t,\kappa)$ unchanged and the constant term on each fibre is the one on $Y$. This calculation with representatives holds almost everywhere by the product formula for the measure and Fubini on compact lifts of the unipotent quotients.
Now approximate $Jf$ in $L^2_{\rm cusp}(X^1)$ by the finite sums above and apply $J^*$. For a classical vector $\phi$ of central character $\omega$, using probability measures on both factors of $B$ gives
\[
      (J^*\phi)(h)=
       \left(\int_{B_\infty}\omega(b(t))\,dt\right)
       \left(\int_D R(d(\kappa))\phi\,d\kappa\right)(h).
\]
The second integral is a finite linear combination of finite-adelic translates because $\phi$ has finite level and $D$ is compact. It belongs to the same classical summand. Thus the approximants after averaging are finite sums of restrictions of the stipulated kind, and their limit is $J^*Jf=f$. The set $B$ was fixed before the approximation. No restriction of a general square-integrable class to a single fibre was used.
\end{proof}

\begin{proof}[Proof that (iii) implies (ii)]
Let $S=[-q-1,3q-1]$. Let $\phi$ be a cusp form in a cuspidal automorphic representation $\pi$ with unitary central character. Put $\phi'=\int_{K_v}R(k)\phi\,dk$, which lies in $\pi$ and is $K_v$-invariant. Under \ref{R:flath}, $\phi'$ is a finite sum of pure tensors $x_i\otimes y_i$ with $x_i\in\pi_v^{K_v}$, and $T$ acts on the first factor. Thus $\phi'$ lies in a finite-dimensional $T$-invariant space.

The operator $T$ is self-adjoint on $L^2_0(\omega)^{K_v}$, because $K_vt_1K_v=K_vt_1^{-1}K_v$. Therefore $\phi'$ is a finite sum of $T$-eigenvectors in $\pi$ with eigenvalues in $\operatorname{spec}(\pi_v(T)|\pi_v^{K_v})\subseteq S$ (Lemma~\ref{lem:localiii}). Restriction to $H(\A)$ commutes with $T$ and with averaging over $K_v\subseteq H(\A)$, so $\int_{K_v}R(k)(\phi|_{H(\A)})\,dk=\phi'|_{H(\A)}$ is a finite sum of eigenvectors of $T$ in $L^2_{\rm cusp}(Y)^{K_v}$ with eigenvalues in $S$.

The $K_v$-average is the orthogonal projection onto $K_v$-invariants. By Lemma~\ref{lem:dense} the closed span $\mathfrak M$ of eigenvectors of $T$ in $L^2_{\rm cusp}(Y)^{K_v}$ with eigenvalues in $S$ is therefore all of $L^2_{\rm cusp}(Y)^{K_v}$. Since eigenvectors of $T=T^*$ for distinct eigenvalues are orthogonal, for $\lambda_0\notin S$ we have
\[
 \|(T-\lambda_0)u\|\ge\operatorname{dist}(\lambda_0,S)\|u\|
\]
on finite sums of such eigenvectors, hence on $\mathfrak M$ by continuity; as $T=T^*$, $T-\lambda_0$ is invertible. Thus $\operatorname{spec}(T|L^2_{\rm cusp}(Y)^{K_v})\subseteq S$ and $\|T\|\le\max(q+1,3q-1)=3q-1$, which is \eqref{eq:cusp}.
\end{proof}

\begin{remark}[Scope]\label{rem:rankonescope}
Theorem~\ref{th:rankoneequiv} identifies the rank-one case of Question~\ref{q:global} with a case of the Ramanujan conjecture for $\GL_2$ over $E$ at the place $v$. This case is open in general, already for Maass forms over $\Q$. The interval $(3q-1,q(q+1))$ of Section~\ref{sec:rankone} is therefore the classical one. The proof of the theorem uses no unproved hypothesis on $L$-functions.
\end{remark}

\begin{lemma}\label{lem:globalchar}
For every unitary character $\mu$ of $F^\times$ there is a unitary character $\tilde\mu$ of $\A^\times/E^\times$ with $\tilde\mu_v|_{\OO^\times}=\mu|_{\OO^\times}$.
\end{lemma}

\begin{proof}
Embed $\OO^\times$ into $\A^\times$ at $v$, with component $1$ elsewhere. Its image in $\A^\times/E^\times$ lies in $C^1=\A^1/E^\times$, since $|u|_v=1$. The map is injective, since $\{a\in E^\times:a_w=1\ \forall w\ne v\}=\{1\}$. The image is compact, hence closed, and the map is a homeomorphism onto it with the subspace topology, so $\mu|_{\OO^\times}$ is a continuous character of this closed subgroup. 
Write $C=C^1$, denote the image subgroup by $D$ and its character by $\chi$. Take a nonnegative continuous $\psi$ on $C$ with $\psi(1)>0$ and $\operatorname{supp}\psi\cap D\subseteq\{d\in D:\Re\chi(d)>1/2\}$. For Haar probability measure on $D$ the continuous function
\[
              f(x)=\int_D\overline{\chi(d)}\psi(xd)\,dd
\]
has positive real part at $1$ and satisfies $R(d)f=\chi(d)f$. On $L^2(C)$ put
\[
 Pu=\int_C\langle u,R(x)f\rangle\,R(x)f\,dx
\]
(inner product linear in the first variable, Haar probability on $C$), the average of $u\mapsto\langle u,f\rangle f$ under conjugation by $R(x)$. Then $P\ge0$, and $P$ is compact by norm continuity of these rank-one operators and approximation by finite sums.

By continuity at $1$, $\langle Pf,f\rangle>0$. Since $C$ is abelian, $P$ commutes with translations and $\operatorname{im}P$ lies in the closed $\chi$-space for $D$. A positive eigenvalue thus gives a nonzero finite-dimensional invariant subspace there. Simultaneous diagonalization of the commuting unitary translations on that space gives a line on which $C$ acts by a continuous unitary character extending $\chi$.

Continuity follows from strong continuity of translation, first on continuous functions and then by density. Finally split the adelic norm by taking at all infinite places the scalar $s^{1/[E:\Q]}$ for $s>0$ and $1$ elsewhere. Extend the character trivially on this factor of $\A^\times/E^\times$.
\end{proof}

We derive an unconditional estimate for the positive exponents.

\begin{lemma}[Tempered spherical vectors]\label{lem:tempsat}
An irreducible admissible tempered representation of $\GL_s(F)$ with a nonzero $\GL_s(\OO)$-fixed vector has Satake parameters $\alpha_i$ with $|\alpha_i|=1$.
\end{lemma}

\begin{proof}
Put $G'=\GL_s(F)$, $K'=\GL_s(\OO)$ and let $Z'$ be the centre. Take Haar measures giving $K'$ and $Z'\cap K'$ mass one, with the corresponding quotient measure. We use temperedness in the form of \cite[Definition~9.5, p.~33]{PrasadRaghuram}: the central character is unitary and $|c|\in L^{2+\epsilon}(Z'\backslash G')$ for every smooth matrix coefficient $c$ and every $\epsilon>0$.

Take a fixed vector $v_0$ spanning the spherical line and a smooth linear functional with value one on it, obtained from the $K'$-averaging projection. Write $f$ for the resulting matrix coefficient.

For $j\ge0$ let $A_j=\{g\in G':g_{il}\in\OO\ \forall i,l,\ \ord_v\det g=j\}$. Via $gK'\mapsto g\OO^s$, the right $K'$-cosets in $A_j$ correspond to the lattices $\Lambda\subseteq\OO^s$ with $[\OO^s:\Lambda]=q^j$. Use upper triangular representatives with diagonal $\varpi^{m_1},\ldots,\varpi^{m_s}$, $m_i\ge0$ and $\sum m_i=j$, and reduce each entry in position $(i,l)$ with $i<l$ modulo $\varpi^{m_i}$.

Indeed intersect a lattice successively with the first $i$ coordinates and choose a lift of the generator of the new coordinate ideal. Subtract earlier columns in reverse order to reduce the higher entries. This gives existence and uniqueness for fixed residue representatives. There are $q^{\sum_i(s-i)m_i}$ choices for fixed diagonal, so
\[
          \vol A_j\le \binom{j+s-1}{s-1}\,q^{(s-1)j}.
\]
For the Satake values $\alpha_1,\ldots,\alpha_s$, the spherical scalar for $\one_{A_j}$ is
\[
 \int_{A_j} f(g)\,dg
     =q^{(s-1)j/2}h_j(\alpha),\qquad
 h_j(\alpha)=\sum_{\substack{m_i\ge0\\\sum_i m_i=j}}\prod_i\alpha_i^{m_i}.
\]
Indeed by \ref{R:cass} and Lemma~\ref{lem:sphline} one evaluates the normalized spherical section on these representatives. By the half-modulus and the count, the contribution is $q^{\sum_i(s-i)m_i}\,q^{-\sum_i(s+1-2i)m_i/2}=q^{(s-1)j/2}$, independent of the diagonal. If $g,xg\in A_j$ with $x\in Z'$, then $\ord_v x=0$; so every nonempty fibre of $A_j\to Z'\backslash G'$ has central mass one. For $t>2$, quotient integration and H\"older give
\[
 q^{(s-1)j/2}|h_j(\alpha)|\le
 \|\,|f|\,\|_{L^t(Z'\backslash G')}\,(\vol A_j)^{1-1/t}.
\]
Taking $j$-th roots, then the upper limit and then $t\downarrow2$, gives $\limsup_j |h_j(\alpha)|^{1/j}\le1$. Hence
\[
 \sum_{j\ge0}h_j(\alpha)X^j=\prod_i(1-\alpha_iX)^{-1}
\]
converges for $|X|<1$, so $|\alpha_i|\le1$ for all $i$; equality follows from the unitary central character.
\end{proof}

In particular, for a cuspidal representation of $\GL_s(\A)$ with unitary central character, unramified at $v$, and $s=2,3,4$, one has
\begin{equation}\label{eq:bbrefined}
      \big|\log_q|\alpha_i|\big|\le\delta_s,\qquad
        \delta_2=\frac7{64},\quad \delta_3=\frac5{14},\quad
        \delta_4=\frac9{22}.
\end{equation}
Indeed apply Blomer and Brumley \cite[Section~1.1, pp.~581--583, Definition~1 and Theorem~1]{BB}. The tempered case follows from the lemma. In the other case the local factor is fully induced from tempered representations with real determinant shifts of absolute value at most $\delta_s$. Each inducing block has a spherical vector, by evaluating a nonzero spherical section at the identity using Iwasawa decomposition.

An unshifted block is still spherical since the determinant norm is trivial on integral units. Thus by the lemma each unshifted block has tempered Satake parameters, and by \ref{R:cass} it embeds into the corresponding normalized principal series. Inducing these embeddings and using transitivity gives the concatenated parameters with shifts. The spherical line has this character by Lemma~\ref{lem:sphline}.

A shift $\sigma$ multiplies the (unitary) parameters by $q^{-\sigma}$, giving $\log_q|\cdot|=-\sigma$. The bounds hold also after a unitary local twist giving an unramified component, by the global twist of Lemma~\ref{lem:globalchar} and the fact that the remaining unramified unitary twist leaves all absolute values unchanged.

\begin{corollary}\label{cor:bbsl2}
For $\SL_2$ over any number field $E$ and any finite place $v$,
\[
  \Sigma_{\SL_2}(E,v)\subseteq\T\cup\{q,q^{-1}\}\cup\{z\in\R:\ q^{-7/32}\le z\le q^{7/32}\}.
\]
The proof shows $\operatorname{spec}(T|L^2_{\rm cusp}(Y)^{K_v})\subseteq[-q-1,\,q(q^{7/32}+q^{-7/32})+q-1]$.
\end{corollary}
\begin{proof}
Let $\pi$ be as in Theorem~\ref{th:rankoneequiv}(iii) and $\sigma=\pi_v\otimes(\mu\circ\det)$ an unramified unitary twist. By \eqref{eq:bbrefined} applied after the twist of Lemma~\ref{lem:globalchar}, we have $q^{-7/64}\le|\alpha_a|\le q^{7/64}$ and the ratio $z=\alpha_1/\alpha_2$ satisfies $q^{-7/32}\le|z|\le q^{7/32}$. By the proof of Lemma~\ref{lem:localiii}, every eigenvalue of $\pi_v(T)$ on $\pi_v^{K_v}$ is $\lambda=q(z+z^{-1})+q-1$ for such a $z$.

Here $\lambda\in\R$, since $\pi_v(T)$ is self-adjoint on $\pi_v^{K_v}$ ($\pi_v$ unitary, $K_vt_1K_v=K_vt_1^{-1}K_v$), and $\lambda\ge-q-1$ by the positivity $T+(q+1)\ge0$ of Section~\ref{sec:rankone}, valid in every unitary representation. If $z\notin\T$, then $\lambda\in\R$ forces $z\in\R$, and $z<0$, $z\ne-1$ gives $\lambda<-q-1$; so $z\in\T$ or $z>0$.

In either case $\lambda\in S'=[-q-1,\,q(q^{7/32}+q^{-7/32})+q-1]$. The proof of (iii)$\Rightarrow$(ii) in Theorem~\ref{th:rankoneequiv} used only this containment (with $S$ for $S'$), so $\operatorname{spec}(T|L^2_{\rm cusp}(Y)^{K_v})\subseteq S'$.

Both the cuspidal space and its orthogonal complement are invariant, so $\operatorname{spec}(T|L^2(Y)^{K_v})$ is the union of the two spectra; Theorem~\ref{th:noncusp} describes the second. By the translation in Section~\ref{sec:rankone}, $z\in\Sigma_{\SL_2}(E,v)\iff q(z+z^{-1})+q-1\in\operatorname{spec}(T|L^2(Y)^{K_v})$. The value is real only for $z\in\T\cup\R$.

If $z>0$ has value in $S'$, then $q^{-7/32}\le z\le q^{7/32}$; the value $q(q+1)$ gives $z=q^{\pm1}$; and $z<0$, $z\ne-1$, gives a value $<-q-1$.
\end{proof}

\subsubsection{Higher rank: the cuspidal part}\label{sec:highercusp}

\sectionopening{Here we deduce the unramified Ramanujan bound for cuspidal representations of $\GL_n$ from the assertion of Section~\ref{sec:question} for $\SL_n$.}

Return to $n\ge2$ and the realization of Lemma~\ref{lem:slnreal}. Put $H=\SL_n$, $G=\GL_n$, $Y=H(E)\backslash H(\A)$ with the invariant probability measure and right translation (in this subsubsection the letter $Y$ denotes this quotient; cocharacters are written $\lambda$), $K_v=\SL_n(\OO)$ and $K'_v=\GL_n(\OO)$. A function on $Y$ is cuspidal if its constant terms along the unipotent radicals $N_P$ of all proper standard parabolic subgroups vanish almost everywhere.

These radicals are the same for $H$ and $G$. Let $\Sigma^{\rm cusp}_{\SL_n}(E,v)$ be defined as in Definition~\ref{def:spec}, with the extra requirement that the approximate eigenvectors lie in the closed invariant subspace of cuspidal functions, transported to $X_G$ by inversion.

\begin{lemma}\label{lem:sigmaunion}
$\Sigma_{\SL_n}(E,v)=\Sigma^{\rm cusp}_{\SL_n}(E,v)\cup\Sigma^{\rm nc}_{\SL_n}(E,v)$, where the second set is defined with the orthogonal complement of the cuspidal space.
\end{lemma}
\begin{proof}
The invariant probability measure is unique (Section~\ref{sec:haar}), so only $L^2(Y)$ is involved. Both subspaces are invariant under right translation, hence after transport to $X_G$ by inversion under the operators $T_x$. The orthogonal projection onto the cuspidal space commutes with right translation by $K_v$, so the two components of a $K_v$-fixed vector are $K_v$-fixed.

The inclusion $\supseteq$ is clear. Suppose $z$ lies in neither set. Then for $j=1,2$ there are a finite $S_j$ and $\epsilon_j>0$ with
\[
 \max_{x\in S_j}\|T_xu-a_x(z)u\|\ge\epsilon_j\qquad\text{for every unit vector $u$ in the $j$th subspace}.
\] Put $S=S_1\cup S_2$ and $\epsilon=\min\epsilon_j$. For a unit vector $u=u_1+u_2$ the components are orthogonal and the operators preserve them, so
\[
 \sum_{x\in S}\|T_xu-a_x(z)u\|^2\ \ge\ \epsilon^2\|u_1\|^2+\epsilon^2\|u_2\|^2=\epsilon^2 .
\]
Hence $\max_{x\in S}\|T_xu-a_x(z)u\|\ge\epsilon|S|^{-1/2}$ for every unit vector $u$, so $z\notin\Sigma_{\SL_n}(E,v)$.
\end{proof}

\begin{theorem}\label{th:highercusp}
Let $E$ be a number field, $v$ a finite place and $n\ge2$. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item Every $z\in\Sigma^{\rm cusp}_{\SL_n}(E,v)$ is tempered, that is, $|z^\lambda|=1$ for every cocharacter $\lambda$.
\item Every $z\in\Sigma^{\rm cusp}_{\SL_n}(E,v)$ has Arthur form.
\item For every cuspidal automorphic representation $\pi$ of $\GL_n(\A_E)$ with unitary central character and every unitary character $\mu$ of $F^\times$ such that $\pi_v\otimes(\mu\circ\det)$ is unramified, all Satake parameters of $\pi_v\otimes(\mu\circ\det)$ have absolute value one.
\end{enumerate}
\end{theorem}

Thus the cuspidal part of Question~\ref{q:global} for $\SL_n$ at $v$ is equivalent to the Ramanujan conjecture at $v$ for cuspidal representations of $\GL_n$ that become unramified after a unitary twist. The noncuspidal part is a separate question. For $n=2$ it is settled by Theorem~\ref{th:noncusp}, which gives Theorem~\ref{th:rankoneequiv} again.

For $n\ge3$ we treat it in Section~\ref{sec:converse}, under the Ramanujan conjecture for $\GL_m$, $m\le n$. By the twisting argument with a global character $\tilde\mu$ in the proof below, condition (iii) is equivalent to the same statement for those $\pi$ that are unramified at $v$, with $\mu=1$.

\begin{proof}
\emph{(i)$\Rightarrow$(ii).} For unitary $z$ take the zero triple, $d_i=0$ and $u_i=g_i$. In the based algebra $\mathfrak{sl}_n$ of Lemma~\ref{lem:intheights}, conjugation by $\diag(\beta_a)$ with $|\beta_a|=1$ and $\beta_i/\beta_{i+1}=g_i$ is an automorphism with $e_i\mapsto g_ie_i$ and $f_i\mapsto g_i^{-1}f_i$. By the uniqueness in Section~\ref{sec:lie} every based Lie algebra of matrix $M$ is isomorphic to this one by an isomorphism matching the generators, so the condition holds in all of them.

\emph{(ii)$\Rightarrow$(iii).} Let $\pi,\mu$ be as in (iii) and $\sigma=\pi_v\otimes(\mu\circ\det)$, with Satake parameters $\alpha_a$. Let $x_0$ be a nonzero $K'_v$-fixed vector of $\sigma$. It lies in $\pi_v^{K_v}$ since the twist is trivial on $H(F)$. By Lemma~\ref{lem:sphline} and the coset bijection in the proof of Proposition~\ref{prop:restrict}, $\pi_v(T_y)x_0=a_y(z)x_0$ for $y\in H(F)$, where $z^\lambda=\prod_a\alpha_a^{m_a}$ for a cocharacter $\lambda=(m_a)_a$ with $\sum_a m_a=0$.

Take a cusp form $\phi\in\pi$ corresponding to a pure tensor with $v$-component $x_0$. The argument in the proof that (ii) implies (iii) in Theorem~\ref{th:rankoneequiv} applies with $\gamma=\diag(e,1,\ldots,1)$ and $d_u=\diag(u,1,\ldots,1)$. Conjugation by $d_u$ permutes the cosets of each $T_y$ with $y$ diagonal, and these operators span the spherical Hecke algebra by the Cartan decomposition \cite[Proposition~2.6, p.~4]{Gross}.

This gives a nonzero, bounded, cuspidal, right $K_v$-invariant function on $Y$ that is an exact joint eigenvector with eigencharacter $a(z)$. After inversion and normalization it shows $z\in\Sigma^{\rm cusp}_{\SL_n}(E,v)$.

By (ii) and Lemma~\ref{lem:intheights}, $\log_q|\alpha_a|\in\frac12\Z$, because $|\prod_a\alpha_a|=1$ by unitarity of the central character of $\sigma$. To bound $|\alpha_a|$ choose, by Lemma~\ref{lem:globalchar}, a unitary character $\tilde\mu$ of $\A^\times/E^\times$ whose restriction to $\OO^\times\subseteq F^\times$ equals that of $\mu$. The representation $\pi\otimes(\tilde\mu\circ\det)$ is cuspidal with unitary central character, and its component at $v$ is $\sigma$ twisted by an unramified unitary character, hence unramified with Satake parameters $c\,\alpha_a$, $|c|=1$. Now \ref{R:lrs} gives $|\log_q|\alpha_a||<\frac12$, so $|\alpha_a|=1$.

\emph{(iii)$\Rightarrow$(i).} This repeats the proof that (iii) implies (ii) in Theorem~\ref{th:rankoneequiv}, with the following changes.

First, the eigenvalues. By the proof of Lemma~\ref{lem:localiii}, $\dim\pi_v^{K_v}<\infty$ in every rank. Let $D=\{\diag(u,1,\ldots,1):u\in\OO^\times\}$. It normalizes $K_v$ and commutes with every $t_\mu$, so it commutes with every $T_{t_\mu}$ on $\pi_v^{K_v}$. These operators span the spherical Hecke algebra of $H(F)$ by the Cartan decomposition \cite[Proposition~2.6, p.~4]{Gross}.

Decomposing $\pi_v^{K_v}$ under $D$ and twisting as in Lemma~\ref{lem:localiii}, each $D$-eigenspace is a line on which $T_y$ acts by $a_y(z)$, where $z$ is obtained from the Satake parameters of an unramified unitary twist. By (iii), $z$ is unitary.

Second, apply Lemma~\ref{lem:dense} at the present $n$. The central characters in its proof vary over the compact norm-one centre's character group, and (iii) applies to every summand used there.

Third, the spectral argument. The operators $T_y$ on $L^2_{\rm cusp}(Y)^{K_v}$ commute, since $T_y$ is the image of $\vol(K_v)^{-1}\one_{K_vyK_v}$ under the algebra homomorphism from the spherical Hecke algebra of $(H(F),K_v)$ to the operators on $K_v$-fixed vectors, and this algebra is commutative by the Satake isomorphism of Section~\ref{sec:sat}.

They are normal, since $T_y^*=T_{y^{-1}}$. By the first paragraph, $\pi_v^{K_v}$ has a basis of $D$-eigenlines, each a joint eigenline of the $\pi_v(T_y)$ with character $y\mapsto a_y(z_\nu)$ for a tempered $z_\nu$. Writing the $K_v$-average $\phi'=\sum_ix_i\otimes y_i$ of a cusp form with the $x_i$ in this basis, as in Theorem~\ref{th:rankoneequiv}, shows that the $K_v$-average of its restriction is a finite sum of joint eigenvectors with eigencharacters $y\mapsto a_y(z)$ for tempered $z$.

Joint eigenvectors with distinct eigencharacters are orthogonal. By Lemma~\ref{lem:dense} their closed span $\mathfrak M$ is $L^2_{\rm cusp}(Y)^{K_v}$.

Suppose $z_0$ is nonunitary. Its Weyl orbit misses $T_{\rm c}=\Hom(Y_\lambda,S^1)\cong(S^1)^{n-1}$, where $Y_\lambda$ is the cocharacter lattice, since $W$ permutes the coordinates. By Section~\ref{sec:sat} the $a_y$ span $\C[Y_\lambda]^W$, which separates the finite Weyl orbits. Thus the open sets $\{z\in T_{\rm c}:a_y(z)\ne a_y(z_0)\}$ cover $T_{\rm c}$. Choose a finite subcover indexed by $S$. Compactness gives $\epsilon^2=\min_{z\in T_{\rm c}}\sum_{y\in S}|a_y(z)-a_y(z_0)|^2>0$.

On finite sums $u=\sum u_j$ of joint eigenvectors with eigencharacters $a(z_j)$, grouped so that the characters $a(z_j)$ are pairwise distinct, orthogonality gives
\[
 \sum_{y\in S}\|T_yu-a_y(z_0)u\|^2=\sum_j\sum_{y\in S}|a_y(z_j)-a_y(z_0)|^2\|u_j\|^2\ge\epsilon^2\|u\|^2 .
\]
By continuity this holds on $\mathfrak M$, so $z_0\notin\Sigma^{\rm cusp}_{\SL_n}(E,v)$.
\end{proof}

\begin{remark}[The noncuspidal part for $n\ge3$]\label{rem:noncuspsln}
By Lemma~\ref{lem:sigmaunion}, an affirmative answer for $\SL_n$ at $(E,v)$ is equivalent to condition (iii) of Theorem~\ref{th:highercusp} together with Arthur form on $\Sigma^{\rm nc}_{\SL_n}(E,v)$. For $n=2$ the second condition is Theorem~\ref{th:noncusp}. For $n\ge3$ we do not prove it unconditionally. Section~\ref{sec:converse} proves it, together with the cuspidal part, under the generalized Ramanujan conjecture at $v$ for $\GL_m$, $m\le n$.
\end{remark}

\subsubsection{Higher rank: the whole question under the Ramanujan conjecture}\label{sec:converse}

\sectionopening{Here we derive the full spectral assertion of Section~\ref{sec:question} for $\SL_n$ from the cuspidal Ramanujan conjecture for general linear groups.}

We treat the noncuspidal spectrum for $\SL_n$ by using the spectral decomposition of $\GL_n$ due to Langlands and to Moeglin and Waldspurger. Keep the notation of Section~\ref{sec:highercusp}. In particular $Y=H(E)\backslash H(\A)$ with right translation, and $T_y$ for $y\in H(F)$ is the coset sum of \eqref{eq:sum} transported by inversion, as in Proposition~\ref{prop:restrict}. Write $\nu=|\det|$ on each local general linear group, so that $\pi[s]=\pi\otimes\nu^s$.

\paragraph{Discrete products.}
We give the Hilbert space detail needed when the Levi group is a product. For a unitary representation on a Hilbert space $X$, let $X_{\rm disc}$ be the closed span of the irreducible invariant subspaces. Then for two groups acting separately,
\begin{equation}\label{eq:discprod}
 (X\widehat\otimes Y)_{\rm disc}
            =X_{\rm disc}\widehat\otimes Y_{\rm disc}.
\end{equation}
Here invariant subspaces are closed. We use the spectral theorem for bounded self-adjoint operators \cite[Theorem~3.4.18, p.~120]{Kowalski}. In the multiplication model its spectral projections for half-lines commute with any operator commuting with the given self-adjoint operator. Indeed approximate the indicators pointwise by uniformly bounded continuous functions, then approximate the latter uniformly by polynomials on the spectral interval.

Dominated convergence gives strong convergence. In particular the commutant of an irreducible unitary representation consists of scalars, by applying the projection assertion to the self-adjoint real and imaginary parts of a commuting operator. If $A\ne0$ is a bounded intertwiner out of an irreducible, then $A^*A=c\cdot1$ with $c>0$ by this fact, so $c^{-1/2}A$ is an isometric embedding.

A maximal orthogonal family of irreducibles therefore spans the discrete part, since projection onto its orthogonal complement is an intertwiner.

A tensor product of two irreducibles is irreducible. The partial matrix coefficients on $Y$ of a commuting projection are scalar operators on $X$, so the projection is $1\otimes P_Y$ for a commuting projection $P_Y$ on $Y$, hence zero or one. This proves $\supseteq$ in \eqref{eq:discprod}.

Conversely suppose $p$ is the projection onto an irreducible in $X\widehat\otimes Y$. Choose a unit vector $v\in Y$ such that $a=i_v^*p i_v\ne0$, where $i_v(x)=x\otimes v$. Such $v$ exists by density of sums of simple tensors. Let $\mathcal R$ be the commutant on $X$. Then $a\in\mathcal R$, $0\le a\le1$, and
\[
             p(R\otimes1)p=\varphi(R)p\qquad (R\in\mathcal R)
\]
for a positive linear functional with $\varphi(1)=1$, by irreducibility. For positive $R$, $i_v R i_v^*\le R\otimes1$, so
\[
                     aRa\le\varphi(R)a .
\]
Choose $\epsilon>0$ with $q=\one_{[\epsilon,1]}(a)\ne0$. Every nonzero projection $R\in\mathcal R$ below $q$ has $\varphi(R)\ge\epsilon^2$. Indeed check the inequality on a unit vector $x$ in its image, using $\|Rax\|\ge|\langle ax,x\rangle|\ge\epsilon$. As $\varphi(1)=1$, at most $\epsilon^{-2}$ such projections are mutually orthogonal. Repeated splitting thus gives a minimal nonzero projection of $\mathcal R$ below $q$, whose image is irreducible in $X$.

This proves that $X_{\rm disc}\ne0$. Applying the same argument with $X_{\rm disc}^\perp$ in place of $X$ shows that the projection of any irreducible onto $X_{\rm disc}^\perp\widehat\otimes Y$ vanishes, since a nonzero projection of this kind on the irreducible would give another irreducible copy there. Interchanging the factors proves \eqref{eq:discprod}, and iteration gives the finite product assertion.

\paragraph{The full quotient and the discrete spectrum.}
For $G_N=\GL_N$ put
\[
 [G_N]=G_N(E)\backslash G_N(\A),\qquad
 \mathfrak h_N(g)=\log|\det g|_{\A},\qquad G_N(\A)^1=\ker \mathfrak h_N .
\]
Let $a_N(t)$ be scalar with entry $\exp(t/(N[E:\Q]))$ at every infinite place and $1$ elsewhere. Using the squared modulus at complex places, $\mathfrak h_N(a_N(t))=t$. Thus $G_N(\A)=G_N(\A)^1\times a_N(\R)$. The quotient of the norm-one centre by rational scalars is the compact group $C^1$ of Section~\ref{sec:escape}. For a unitary idèle class character $\xi$ write $L^2(\xi)$ for the space of functions on $[G_N]$ transforming by $\xi$ under central translation and square integrable modulo the centre.

We use the following results. All local inductions and the global inductions in the compact picture are normalized.
\begin{enumerate}[label=(R\arabic*),start=5]
\item\label{R:mwloc} \emph{Local Speh representations.} Let $\pi$ be an irreducible unitary representation of $\GL_N(F)$ with a Whittaker model and $a,b$ real with $b-a$ a nonnegative integer. The image $J(\pi,a,b)$ of the normalized intertwiner reversing the order in $\pi[b]\times\pi[b-1]\times\cdots\times\pi[a]$ is irreducible \cite[I.1, p.~607, I.5, p.~612 and I.11, p.~640]{MW}. In particular it is a quotient of this induction.
\item\label{R:mwglob} \emph{Discrete spectrum and unitary induction.}
For a number field and a unitary central character, the discrete part of $L^2(\xi)$ is described by M\oe glin and Waldspurger \cite[Introduction and Theorem, pp.~605--606, II.1, p.~643 and II.3, pp.~647--649]{MW}. Its summands are the irreducible quotients attached to $p$ repeats of a unitary cuspidal representation $\pi$ of $\GL_m(\A)$, with $mp=N$ and $\omega_\pi^p=\xi$, and every such datum occurs. The shifts in the inducing representation are $(p-1)/2,(p-3)/2,\ldots,(1-p)/2$. At $v$ the factor of the quotient is
\[
                      J(\pi_v,(1-p)/2,(p-1)/2).
\]
Here $\pi_v$ is unitary and generic by the unitary cuspidal realization and \cite[Corollary~4.1.2, p.~33]{Cogdell}. The local identification is the one at the beginning of II.3 of \cite[p.~647]{MW}, using the normalized operators preserving spherical vectors almost everywhere. This includes $p=1$.

For the \emph{full} space $L^2([G_N])$ we use Langlands' theorem in Arthur \cite[pp.~31--35, Theorem~7.2(a),(b) and the paragraph after (7.5)]{ArthurClay}, applied to the restriction of scalars from $E$ to $\Q$ as on p.~11 there. Let $P=MU$ be standard of block sizes $d_1,\ldots,d_r$. The split heights of $M$ are the $\mathfrak h_{d_i}$, since the rational characters are generated by the norms of the block determinants. The inducing space uses
\[
              V_M=L^2_{\rm disc}\big(M(E)\backslash M(\A)^1\big),
           \qquad M(\A)^1=\prod_i G_{d_i}(\A)^1 ,
\]
extended trivially over the $a_{d_i}(\R)$. For $z\in(i\R)^r$ let $I_P(z)$ be induction from $V_M$ twisted on the $i$-th block by $|\det|_\A^{z_i}$. Its compact model $\mathcal H_P$ is independent of $z$. It consists of $V_M$-valued functions $f$ on the adelic maximal compact with covariance $f(ck)=R_M(m(c))f(k)$ for $c$ in the compact part of $P$, where $m(c)$ is its Levi image.

Its norm is $\|f\|^2=\int\|f(k)\|^2\,dk$, with $dk$ the probability measure on this compact group. If $ky=muk'$ with $m=(m_i)_i$, $u\in U(\A)$, the action is
\[
 I_P(z,y)f(k)=\delta_P(m)^{1/2}
             \left(\prod_i |\det m_i|_\A^{z_i}\right)R_M(m)f(k').
\]
This is Arthur's formula on pp.~32--33 with $f(k)(m')=\phi(m'k)$.

Over each associate class $\mathcal P$ take measurable families $\Phi_P(z)\in\mathcal H_P$ subject to
\begin{equation}\label{eq:fullsym}
 \begin{aligned}
 \Phi_{P'}(wz)&=M(w,z)\Phi_P(z),\\
 \|\Phi\|^2&=\sum_{P\in\mathcal P} n_P^{-1}
              \int_{(i\R)^r}\|\Phi_P(z)\|^2\,dz<\infty,\qquad
 n_P=\sum_{P'\in\mathcal P}|W(P,P')|.
 \end{aligned}
\end{equation}
Here $W(P,P')$ consists of the distinct Weyl maps between the split components, given by block permutations to the new sizes. The relation holds almost everywhere for each such $w$. The measures are dual to those in the height coordinates. The intertwiners are unitary on these imaginary axes and satisfy $M(w'w,z)=M(w',wz)M(w,z)$. The Hilbert sum over the associate classes is unitarily equivalent to $L^2([G_N])$ with right translation by $y$ acting fibrewise by $I_P(z,y)$.
\end{enumerate}

We use two consequences. First, for each block of $M$ an irreducible discrete subspace of the norm-one quotient transforms by a character of $C^1$, by the scalar commutant assertion. Extending this character trivially on $a_{d_i}(\R)$ identifies its isotypic space, up to a fixed norm factor, with the corresponding $L^2(\xi_i)$ on the full block.

Indeed on each compact central orbit the character projection is integration against the conjugate character, giving the covariance, and the squared norm is the integral modulo centre multiplied by $\vol(C^1)$. Extension over the real factor is constant. This intertwines the entire block action with its extension trivial on the real factor. Thus \eqref{eq:discprod} and \ref{R:mwglob} describe $V_M$ by tensor products of discrete blocks. Write
\[
      d_i=n_i p_i,\qquad
      J_{i,v}=J\big(\pi_{i,v},(1-p_i)/2,(p_i-1)/2\big).
\]
On the summand corresponding to the cuspidal data $\pi_i$ and multiplicities $p_i$, the local action at $v$ in $I_P(z)$ is a multiple of the normalized induction
\begin{equation}\label{eq:localfactor}
        I(J_{p,v},z)=J_{1,v}[z_1]\times\cdots\times J_{r,v}[z_r].
\end{equation}
This also follows directly from the local decomposition on p.~33 of \cite{ArthurClay}. In the compact model, tensor products of local functions are dense by the product measure and compact covariance projection, and translation at $v$ acts on the indicated factor. When several places of $E$ lie over the same rational place, the relevant local group of the restriction of scalars is their direct product and the same separation applies.

The isomorphism \eqref{eq:fullsym} respects compact averages: integrate the fibrewise action weakly, the integrated absolute matrix coefficient being bounded by the product of the two family norms by Cauchy--Schwarz.

Second, a bound for the right $\SL_N(F)$-action on the full quotient holds at \emph{every} prescribed $\xi$. For $0\ne b_0\in C_c(\R)$ set
\begin{equation}\label{eq:detembed}
 J_{b_0}f(g)=b_0(\mathfrak h_N(g))f(g),\qquad
 \|J_{b_0}f\|^2=\frac{\vol(C^1)}{N}\|b_0\|_2^2\|f\|_\xi^2 .
\end{equation}
Here $d^\times a$ on $\A^\times/E^\times$ is the product of Haar measure on $C^1$ and $d\log|a|_\A$, with matching quotient measures. Integrating $|J_{b_0}f|^2$ first over the centre, where $|f|$ is invariant and $\mathfrak h_N(ag)=N\log|a|_\A+\mathfrak h_N(g)$, gives the formula on all of $L^2(\xi)$. The map commutes with all right translations of determinant one.

Thus norm estimates for polynomials in the corresponding Hecke operators pass to $L^2(\xi)$, without any exceptional set of characters.

\begin{hypothesis}[Ramanujan at $v$ in rank at most $n$]\label{hyp:ramn}
For every $m\le n$, every cuspidal automorphic representation $\sigma$ of $\GL_m(\A_E)$ with unitary central character and every unitary character $\mu$ of $F^\times$ such that $\sigma_v\otimes(\mu\circ\det)$ is unramified, all Satake parameters of $\sigma_v\otimes(\mu\circ\det)$ have absolute value one.
\end{hypothesis}

For $m=1$ the hypothesis is automatic. For $m\ge2$ it is condition (iii) of Theorem~\ref{th:highercusp} for $\SL_m$. It is the case of the generalized Ramanujan conjecture at $v$ for representations that are unramified up to a unitary twist.

\begin{lemma}\label{lem:spehstrings}
Let $\pi_1,\ldots,\pi_r$, $p_1,\ldots,p_r$ and $z\in(i\R)^r$ be as in \eqref{eq:localfactor} for $\GL_n$, and let $\mu$ be a unitary character of $F^\times$. Suppose the local representation $I_v=I(J_{p,v},z)\otimes(\mu\circ\det)$ of $\GL_n(F)$ has a nonzero $K'_v$-fixed vector. Then the $K'_v$-fixed space of $I_v$ is a line. On it every $\sum_{yK'_v}L(y)I_v(y)$ acts by $a_L(\chi)$, where $\chi$ is an unramified character of the diagonal torus whose values $\beta_a=\chi_a(\varpi)$ form, as a multiset, a disjoint union of strings $u\,b^{m},u\,b^{m-2},\ldots,u\,b^{-m}$ one for each $i$ and each Satake parameter $\gamma$, counted with multiplicity, of the unramified representation $\pi_{i,v}\otimes(\mu\circ\det)$, with $m=p_i-1$ and $|u|=|\gamma|$. If Hypothesis~\ref{hyp:ramn} holds, then $|u|=1$ for every string.
\end{lemma}

\begin{proof}
We use three elementary facts. First, taking invariants under a compact open subgroup is exact on smooth representations, because it is the image of the averaging projector. Second, normalized induction is exact and transitive. For exactness use the compact picture. A smooth section in a quotient is fixed on the right by some open subgroup of the maximal compact.

Lift its finitely many values on double coset representatives, averaging each lift over the corresponding compact stabilizer to preserve covariance. Injectivity is pointwise. For transitivity evaluate a function with values in an induction at the inner identity, with inverse obtained by translation on the Levi and removal of the outer half-modulus there.

The two half-moduli multiply to that of the refined parabolic, by the decomposition of the upper block entries in the unipotent radical. Third, by the Iwasawa decomposition, evaluation at the identity maps the fixed vectors of the maximal compact subgroup in an induced representation injectively into the fixed vectors of its intersection with the Levi subgroup in the inducing representation.

Put
\[
    \tau_i=J_{i,v}\otimes(\mu\circ\det)\otimes\nu^{z_i},
\]
so that $I_v$ is induced from $\tau_1\otimes\cdots\otimes\tau_r$ on $\prod_i\GL_{n_ip_i}(F)$. By the third fact $\tau_1\otimes\cdots\otimes\tau_r$ has a nonzero $\prod_i\GL_{n_ip_i}(\OO)$-fixed vector. Since
\[
 (\tau_1\otimes\cdots\otimes\tau_r)^{\prod_i\GL_{n_ip_i}(\OO)}=\textstyle\bigotimes_i\tau_i^{\GL_{n_ip_i}(\OO)},
\]
each $\tau_i$, hence each $J_{i,v}\otimes(\mu\circ\det)$, has a nonzero $\GL_{n_ip_i}(\OO)$-fixed vector.

By \ref{R:mwloc} it is a quotient of the product of the representations $(\pi_{i,v}\otimes(\mu\circ\det))[t]$ over $t=(p_i-1)/2,\ldots,(1-p_i)/2$. By the first fact this product has a nonzero fixed vector, and by the third fact $\pi_{i,v}\otimes(\mu\circ\det)$ has a nonzero $\GL_{n_i}(\OO)$-fixed vector. By \ref{R:cass} it embeds into $\operatorname{Ind}(\chi^{(i)})$ for an unramified character $\chi^{(i)}$ of the diagonal torus of $\GL_{n_i}$.

Its Satake parameters are the $\chi^{(i)}_c(\varpi)$. Under Hypothesis~\ref{hyp:ramn}, applied to $\sigma=\pi_i$, which is cuspidal with unitary central character, $|\chi^{(i)}_c(\varpi)|=1$ for all $c$.

By the second fact $(\pi_{i,v}\otimes(\mu\circ\det))[t]$ embeds into $\operatorname{Ind}(\chi^{(i)}\nu^t)$, the product over $t$ embeds into the principal series of the concatenated character, and $\tau_i$ is a subquotient of the principal series of the concatenation of the $\chi^{(i)}\nu^{t+z_i}$. Inducing once more, $I_v$ is a subquotient of $\operatorname{Ind}(\chi)$, where $\chi$ is the concatenation over $i$, $t$ and $c$ of the characters $\chi^{(i)}_c\nu^{t+z_i}$.

The $K'_v$-fixed space of $\operatorname{Ind}(\chi)$ is the line $\C f^\circ_\chi$, on which the Hecke operators act by $a_L(\chi)$ by \eqref{eq:indeig}. By the first fact, applied to the Hecke modules of fixed vectors, the fixed space of the subquotient $I_v$ is a subquotient of this line, so it is the line with the same character.

Finally $\nu(\varpi)=q^{-1}$, so $\beta=\chi^{(i)}_c(\varpi)q^{-z_i}q^{-t}$. For fixed $i,c$ these numbers form the string $u\,b^{p_i-1},\ldots,u\,b^{1-p_i}$ with $u=\chi^{(i)}_c(\varpi)q^{-z_i}$ and $b=\sqrt q$. Here $|u|=|\chi^{(i)}_c(\varpi)|$ because $z_i$ is purely imaginary, and this is $1$ under Hypothesis~\ref{hyp:ramn}.
\end{proof}

\begin{proposition}\label{prop:glbound}
Assume Hypothesis~\ref{hyp:ramn}, and let $\xi$ be a unitary character of $\A^\times/E^\times$. Let $S\subset H(F)$ be finite and $c\in\C^S$. Let $\mathcal A_S\subset\C^S$ be the set of $(a_y(z))_{y\in S}$ with $z$ of Arthur form, let $0\le\delta\le\operatorname{dist}(c,\mathcal A_S)$, and put $M_0=\sum_{y\in S}(N_y+|c_y|)^2$, where $N_y=\#(K_vyK_v/K_v)$. On the $K_v$-fixed vectors of any unitary representation of $H(F)$ put
\[
 Q=\sum_{y\in S}(T_{y^{-1}}-\bar c_y)(T_y-c_y)=\sum_{y\in S}(T_y-c_y)^*(T_y-c_y),
\]
using $T_y^*=T_{y^{-1}}$. On the $K_v$-fixed subspace of each of
\[
                L^2([G_n]),\qquad L^2(\xi),\qquad L^2(Y)
\]
we have
\begin{equation}\label{eq:gxhenergy}
 \delta^2\|\Phi\|^2\le
 \sum_{y\in S}\|(T_y-c_y)\Phi\|^2
              =\langle\Phi,Q\Phi\rangle\le M_0\|\Phi\|^2 .
\end{equation}
Moreover for every real polynomial $P$ on the same spaces one has
\[
          \|P(Q)\Phi\|\le\sup_{\delta^2\le t\le M_0}|P(t)|\cdot\|\Phi\| .
\]
\end{proposition}

\begin{proof}
First prove both estimates on $L^2([G_n])$. Use \eqref{eq:fullsym}, in which $K_v$-averaging is fibrewise. In each fibre independently we can take the Hilbert sum decomposition coming from the discrete summands of $V_M$. We need no invariance of any one choice of inducing summand under the intertwiners. For the fibre estimate it suffices to consider the local factor $I(J_{p,v},z)$ of \eqref{eq:localfactor}, since all other factors are multiplicity spaces for this action.

Put $D=\{\diag(u,1,\ldots,1):u\in\OO^\times\}$. On the $K_v$-fixed subspace of the local Hilbert representation, $D$ acts unitarily since $D$ normalizes $K_v$. Its character spaces span densely. Indeed averages over the decreasing open subgroups $u\in 1+\varpi^j\OO$ converge strongly to the identity by continuity, and on their images one diagonalizes the finite abelian quotients.

For a character $\eta$ extend $\eta^{-1}$ to a unitary character $\mu$ of $F^\times$ by putting $\mu(\varpi)=1$. The $\eta$-space is precisely the $K'_v$-fixed space after twisting by $\mu\circ\det$, since $K'_v=K_vD$. Its vectors are smooth for $\GL_n(F)$ since the restriction of $\eta$ to a sufficiently small open subgroup is trivial. The fixed space is computed in the smooth induction of Lemma~\ref{lem:spehstrings}.

Equivalently one can average the dense smooth induction over $K'_v$ with this twist, obtaining a dense subspace of the fixed space, of dimension at most one by that lemma.

By the coset bijection in Proposition~\ref{prop:restrict} each nonzero character line has $T_y$-eigenvalue $a_y(z')$ for all $y$. The determinant-one representatives make the twist invisible on these sums. Here $z'^\lambda=\prod_a\beta_a^{m_a}$, and the $\beta_a$ are the strings of Lemma~\ref{lem:spehstrings} with unitary centres by Hypothesis~\ref{hyp:ramn}.

Thus $z'$ has Arthur form by Lemma~\ref{lem:strings}. On the same line $T_{y^{-1}}$ acts by $\overline{a_y(z')}$ by the adjoint relation, and $|a_y(z')|\le N_y$ since each summand is unitary before restricting the sum to the fixed space. Hence $Q$ acts on the line by
\[
 \sum_{y\in S}|a_y(z')-c_y|^2\in[\delta^2,M_0],
\]
since $(a_y(z'))_{y\in S}\in\mathcal A_S$ and $|a_y(z')-c_y|\le N_y+|c_y|$. Both estimates follow on the orthogonal sum of the character spaces and extend by continuity.

Summing over the inducing summands and integrating in \eqref{eq:fullsym} proves them on the full quotient. The embedding \eqref{eq:detembed} intertwines all translations in $H(F)$, so the same estimates hold on $L^2(\xi)$.

Finally restrict the estimates on the full quotient to the $K'_v$-fixed subspace. There $T_y$ is the $\GL_n$ Hecke operator at $y$ by the coset bijection. Use \eqref{eq:gxhtensor} in the coordinates of Corollary~\ref{cor:gxhgl}, converting left to right action by inversion. For a fixed unit vector $b_0$ in the multiplicity space, the map $\phi\mapsto b_0\otimes\phi$ is isometric and intertwines every $T_y$.

Thus both estimates hold on $L^2(Y)^{K_v}$. The integration over the unit variable in \eqref{eq:gxhtstrip} is essential here, since the restriction of an arbitrary $L^2$ representative to one determinant fibre need not be well defined.
\end{proof}

\begin{theorem}\label{th:converse}
Let $n\ge2$, $E$ a number field and $v$ a finite place. If Hypothesis~\ref{hyp:ramn} holds, then Question~\ref{q:global} has an affirmative answer for the realization of $\SL_n$ in Lemma~\ref{lem:slnreal} at $(E,v)$, and hence, by Lemma~\ref{lem:realind}, for every realization with Cartan matrix of type $A_{n-1}$.
\end{theorem}

\begin{proof}
The group $\SL_n$ is semisimple, so the central condition is empty. Let $z_0\in\Sigma_{\SL_n}(E,v)$ and suppose $z_0$ does not have Arthur form.

\emph{The set of Arthur parameters is compact.} By Lemma~\ref{lem:strings}, $z$ has Arthur form exactly when a lift $\beta$ with $z^{c_i}=\beta_i/\beta_{i+1}$ is, up to a common positive scalar and in some order, a union of strings with unitary centres. For a fixed ordered list of string lengths and a fixed placement of the entries, these $z$ form the image of a torus $\T^r$ under a continuous map, and there are finitely many such choices. So $\mathcal{AF}=\{z:\ z\text{ has Arthur form}\}$ is compact and invariant under the Weyl group $W$, which permutes the entries.

\emph{Separation.} As in the proof of Theorem~\ref{th:highercusp}, the functions $a_y$ span $\C[Y_\lambda]^W$ and separate $W$-orbits. No point of $\mathcal{AF}$ is $W$-conjugate to $z_0$. By compactness there are a finite $S\subset H(F)$ and $\delta>0$ with $\sum_{y\in S}|a_y(z)-a_y(z_0)|^2\ge\delta^2$ for all $z\in\mathcal{AF}$. Put $c_y=a_y(z_0)$, and let $Q$ and $M_0$ be as in Proposition~\ref{prop:glbound} for this $c$. Then
\[
    \operatorname{dist}(c,\mathcal A_S)\ge\delta.
\]

Applying \eqref{eq:gxhenergy} to a simultaneous approximate unit eigenvector on $Y$ with errors below $\epsilon$ yields
\[
                  0<\delta^2\le\sum_{y\in S}\|(T_y-c_y)\Phi\|^2
                                    \le |S|\epsilon^2
\]
for every $\epsilon>0$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:descent}
Let $n\ge3$, $E$ a number field and $v$ a finite place. If Question~\ref{q:global} has an affirmative answer at $(E,v)$ for $\SL_n$, then it has one for $\SL_{n-1}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:realind} it suffices to treat Chevalley realizations. Let $H$ be the Chevalley group of type $A_{n-1}$, with nodes $1,\ldots,n-1$, take $i=n-1$ in Section~\ref{sec:maxlevi}, and let $M$ be the Chevalley realization of type $A_{n-2}$ on the nodes $1,\ldots,n-2$ constructed there. By the first assertion of Lemma~\ref{lem:realind}, its joint spectrum is that of any Chevalley realization of $A_{n-2}$.

Let $g'\in\Sigma_M(E,v)$, and let $\beta'\in(\C^\times)^{n-1}$ satisfy $g'_j=\beta'_j/\beta'_{j+1}$ for $j\le n-2$ and $\prod_j|\beta'_j|=1$.

Choose $\zeta\in\T$ with $\zeta q\notin\{\beta'_1,\ldots,\beta'_{n-1}\}$. This excludes finitely many values, coming from entries with $|\beta'_k|=q$. Put $\beta=(\beta',\zeta)\in(\C^\times)^n$ and $g_j=\beta_j/\beta_{j+1}$ for $j\le n-1$. Then $g$ restricts to $g'$ on the nodes of $M$. We check the hypothesis of Proposition~\ref{prop:genlevi}. Put $s_k=\log|\beta_k|$, so $\sum_ks_k=0$ and $s_n=0$, and $y_k=s_1+\cdots+s_k$ for $0\le k\le n$, so $y_0=y_n=0$.

In type $A_{n-1}$ we have $\alpha_j=2\varepsilon_j-\varepsilon_{j-1}-\varepsilon_{j+1}$ with $\varepsilon_0=\varepsilon_n=0$. Thus
\[
    2y_k-y_{k-1}-y_{k+1}=s_k-s_{k+1}=\log|g_k|.
\]
Since $y_{n-1}=y_n-s_n=0$, we get $x_g=\sum_{j=1}^{n-2}y_j\alpha_j$. Proposition~\ref{prop:genlevi} gives $g\in\Sigma_H(E,v)$.

Since $g$ has Arthur form by hypothesis and $\prod_k|\beta_k|=1$, Lemma~\ref{lem:strings} partitions the $\beta_k$ into strings $u\,b^m,\ldots,u\,b^{-m}$ with $|u|=1$. If $\zeta=u\,b^{m-2j}$, then $|\zeta|=1$ forces $m=2j$ and $\zeta=u$. For $m>0$ the string would also contain $\zeta b^2=\zeta q\ne\zeta$, contrary to the choice of $\zeta$ since the other entries are the $\beta'_k$. Removing the singleton $\zeta$ leaves complete strings. Lemma~\ref{lem:strings} in type $A_{n-2}$ gives Arthur form for $g'$, with no central condition since $\SL_{n-1}$ is semisimple.
\end{proof}

The same device works for every Chevalley group, with the phase of the added coordinate in place of the string bookkeeping.

\begin{proposition}\label{prop:levidescent}
Let $H$ be a Chevalley group with Cartan matrix $A$ on the nodes $I$, let $i\in I$, and let $M$ be the Chevalley group of the submatrix on $I\setminus\{i\}$. If Question~\ref{q:global} has an affirmative answer at $(E,v)$ for $H$, then it has one for $M$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:realind} we may use the realizations of Section~\ref{sec:maxlevi}. In the Chevalley case $Y_0=\ker A=0$, so there is no central condition. Let $g'\in\Sigma_M(E,v)$ and $J=I\setminus\{i\}$. The coordinates $j\in J$ of $\sum_{j\in J}y_j\alpha_j$ are $A_{JJ}^{\mathsf t}y$. Since $(DA)_{JJ}$ is positive definite, $A_{JJ}$ is invertible. Thus $A_{JJ}^{\mathsf t}y=(\log|g'_j|)_{j\in J}$ has a unique solution, and $r=\sum_{j\in J}y_j A_{ji}$ is the unique missing coordinate of $\sum_{j\in J}y_j\alpha_j$. By uniqueness in Section~\ref{sec:lie}, all based Lie algebras of matrix $A^{\mathsf t}$ have the same finite set of nonzero degrees.

Only finitely many positive degrees $m$ with $m_i\ne0$ occur. Choose $u\in\T$ such that $u^{m_i}\prod_{j\ne i}(g'_j/|g'_j|)^{m_j}\ne1$ for every such $m$. Each condition excludes at most $|m_i|$ values of $u$. Put $g_j=g'_j$ for $j\ne i$ and $g_i=e^ru$. By Proposition~\ref{prop:genlevi}, $g\in\Sigma_H(E,v)$.

By hypothesis $g$ has Arthur form. Let $\la$ be a based Lie algebra of matrix $A^{\mathsf t}$, and let $u_j,d_j,s,h,e,f$ be as in Definition~\ref{def:Arthur}. By Section~\ref{sec:lie}, $\la=\bigoplus_m\la_m$, with $\la_0=\mathfrak h$, and each $\la_m$ with $m\ne0$ is spanned by bracket words in the $e_j$ alone or in the $f_j$ alone. So $s$ acts on $\la_m$ by $\prod_ju_j^{m_j}$, and on $\mathfrak h$ trivially, since $s(h_j)=[s(e_j),s(f_j)]=h_j$.

Here $u_j=g_j/|g_j|$, so $u_i=u$. Since $se=e$, the component of $e$ in $\la_m$ vanishes when $\prod_ju_j^{m_j}\ne1$, and in particular when $m_i\ne0$, by the choice of $u$ (for negative $m$ use $-m$). The component of $e$ in $\mathfrak h$ vanishes since $[h,e]=2e$ and $h\in\mathfrak h$. The same holds for $f$. Let $\la_M$ be the subalgebra generated by the $e_j,f_j$ with $j\ne i$.

Every degree of a nonzero bracket word in these generators has $i$th coordinate zero. Conversely, for $m\ne0$ with $m_i=0$, the space $\la_m$ is spanned by words in the $e_j$, or in the $f_j$, with $j\ne i$, so $\la_m\subseteq\la_M$. Hence $e,f\in\la_M$, and $h=[e,f]\in\la_M\cap\mathfrak h$. The grading of $\la_M$ is the restriction of that of $\la$ to the degrees with $i$th coordinate zero, so $\la_M\cap\mathfrak h$ is the zero piece of $\la_M$. By Section~\ref{sec:lie} applied to $\la_M$, this is the span $\mathfrak h_M$ of the $h_j$ with $j\ne i$.

Now $\la_M$ is a based Lie algebra of the submatrix of $A^{\mathsf t}$ on $I\setminus\{i\}$, with Cartan subalgebra $\mathfrak h_M$. The restriction of $s$ is an automorphism of $\la_M$ with $s(e_j)=u_je_j$ and $s(f_j)=u_j^{-1}f_j$. The elements $h\in\mathfrak h_M$ and $e,f\in\la_M$ satisfy \eqref{eq:triple} with the same $u_j,d_j$ for $j\ne i$. By the uniqueness in Section~\ref{sec:lie}, the same holds in every based Lie algebra of that matrix. So $g'$ has Arthur form.
\end{proof}

For $H=\SL_n$ and $i=n-1$ this recovers Proposition~\ref{prop:descent}; the latter is kept for its explicit string bookkeeping.

\begin{corollary}\label{cor:sandwich}
Let $n\ge2$, $E$ a number field and $v$ a finite place. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item Question~\ref{q:global} has an affirmative answer at $(E,v)$ for $\SL_n$.
\item Question~\ref{q:global} has an affirmative answer at $(E,v)$ for $\SL_m$ for every $2\le m\le n$.
\item Hypothesis~\ref{hyp:ramn} holds: for every $m\le n$, the Ramanujan conjecture holds at $v$ for cuspidal representations of $\GL_m(\A_E)$ with unitary central character that are unramified at $v$ up to a unitary twist.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) implies (b) by Proposition~\ref{prop:descent} and induction. Assume (b). For $m=1$ condition (c) is automatic. For $2\le m\le n$, the answer for $\SL_m$ gives Arthur form on $\Sigma^{\rm cusp}_{\SL_m}(E,v)$, and Theorem~\ref{th:highercusp}, (ii)$\Rightarrow$(iii), gives (c) for $m$. Finally (c) implies (a) by Theorem~\ref{th:converse}.
\end{proof}

\begin{corollary}\label{cor:subdiagram}
Let $H$ be a Chevalley group whose Cartan matrix has a principal submatrix of type $A_{m-1}$, $m\ge2$, up to relabeling of its nodes. If Question~\ref{q:global} has an affirmative answer at $(E,v)$ for $H$, then Hypothesis~\ref{hyp:ramn} holds with $n=m$. In particular, an affirmative answer for any Chevalley group with nonempty diagram implies condition (iii) of Theorem~\ref{th:rankoneequiv}.
\end{corollary}

\begin{proof}
Remove the nodes outside the submatrix one at a time. By Proposition~\ref{prop:levidescent}, applied at each step to the current Chevalley group, the question has an affirmative answer for the Chevalley group of type $A_{m-1}$, which after relabeling the nodes is $\SL_m$ with the realization of Lemma~\ref{lem:slnreal}, by Lemma~\ref{lem:realind}. Corollary~\ref{cor:sandwich}, (a)$\Rightarrow$(c), finishes the proof. For the last assertion take $m=2$ and use Theorem~\ref{th:rankoneequiv}.
\end{proof}

\begin{remark}[Simple types]\label{rem:simpletypes}
The largest full subdiagram of type A in a connected Dynkin diagram of rank $r$ is of type $A_r$ for $A_r$, of type $A_{r-1}$ for $B_r$, $C_r$ ($r\ge2$) and $D_r$ ($r\ge4$), of type $A_5$, $A_6$, $A_7$ for $E_6$, $E_7$, $E_8$, of type $A_2$ for $F_4$, and of type $A_1$ for $G_2$. These follow by deleting one end node, or the branch node's short arm in types $D$ and $E$, and the subdiagram of type $A$ cannot be larger, since a full subdiagram of type $A$ is a path without double bonds.

By Corollary~\ref{cor:subdiagram}, an affirmative answer for the simply connected group of type $A_r$, $B_r$, $C_r$, $D_r$, $E_6$, $E_7$, $E_8$, $F_4$ or $G_2$ implies Hypothesis~\ref{hyp:ramn} for $n=r+1$, $r$, $r$, $r$, $6$, $7$, $8$, $3$ or $2$ respectively.
\end{remark}

\begin{corollary}\label{cor:typeA}
Assume Hypothesis~\ref{hyp:ramn}. Then Question~\ref{q:global} has an affirmative answer at $(E,v)$ for every datum and realization whose Cartan matrix is a direct sum of matrices of types $A_{n_1-1},\ldots,A_{n_k-1}$ with all $n_j\le n$. In particular this holds for $\GL_m$ and $\PGL_m$ with $m\le n$. By Corollary~\ref{cor:sandwich}, the same conclusion follows from an affirmative answer for $\SL_n$ alone.
\end{corollary}

\begin{proof}
Summands of type $A_0$ are empty and are dropped. If no summand remains, $G$ is a torus and Theorem~\ref{th:unit} applies. By Lemma~\ref{lem:realind} it suffices to show that every point of $\Sigma_{G_\times}(E,v)$ has Arthur form, where $G_\times$ is the product of the Chevalley groups of the components. By the opening paragraph of Section~\ref{sec:single}, a joint parameter of the product restricts to a joint parameter of each factor.

By the first assertion of Lemma~\ref{lem:realind}, the Chevalley group of type $A_{m-1}$ may be taken to be $\SL_m$ with the realization of Lemma~\ref{lem:slnreal}. By Theorem~\ref{th:converse} for $m=n_j$, with $2\le n_j\le n$, which uses Hypothesis~\ref{hyp:ramn} only for ranks at most $n_j$, each restricted parameter has Arthur form. By the same paragraph, componentwise triples combine by direct sum, so the parameter has Arthur form.
\end{proof}

For the general linear group itself we get the following equivalence.

\begin{lemma}\label{lem:spehspher}
Let $\tau$ be an irreducible unitary generic representation of $\GL_m(F)$ with a nonzero $\GL_m(\OO)$-fixed vector, let $\ell\ge1$ and $J=J(\tau,(1-\ell)/2,(\ell-1)/2)$ as in \ref{R:mwloc}. Then $J$ has a nonzero $\GL_{m\ell}(\OO)$-fixed vector.
\end{lemma}

\begin{proof}
By \cite[Section~7.1, p.~54]{Cogdell}, $\tau\cong\mu_1\times\cdots\times\mu_m$ is fully induced from unramified characters $\mu_c$ of $F^\times$; the induction there is normalized, as the Hecke eigenvalue formula of \cite[Proposition~7.2, p.~55]{Cogdell} shows. Also $q^{-1/2}<|\mu_c(\varpi)|<q^{1/2}$ by \cite[Corollary~7.1.2, p.~58]{Cogdell}. Write $\mu_c=\delta_c\nu^{s_c}$ with $\delta_c$ unitary and $-\frac12<s_c<\frac12$, ordered so that $s_1\ge\cdots\ge s_m$, as is allowed in \cite[I.11]{MW}.

Each $\delta_c=\mu_c\nu^{-s_c}$ is unramified. This is a decomposition of the form in \cite[I.10, p.~639]{MW}, with square-integrable representations $\delta_c$ of $\GL_1(F)$ and all $b_c=0$. Moeglin and Waldspurger state that these terms are uniquely determined up to order, so they are the terms attached to $\tau$. By \cite[I.11, p.~640]{MW}, $J\cong J(\delta_1,s_1+a,s_1+b)\times\cdots\times J(\delta_m,s_m+a,s_m+b)$ with $a=(1-\ell)/2$, $b=(\ell-1)/2$.

Here $J(\delta,a',b')$ is the irreducible quotient of $\delta[b']\times\cdots\times\delta[a']$ \cite[I.5, p.~612]{MW}. For a character $\delta$ of $F^\times$ this induced representation is $((\delta\nu^{(a'+b')/2})\circ\det)\otimes\operatorname{Ind}(\delta_B^{1/2})$, since $\delta_B^{1/2}=(\nu^{(\ell-1)/2},\ldots,\nu^{(1-\ell)/2})$ on the diagonal torus of $\GL_\ell$.

The representation $\operatorname{Ind}(\delta_B^{1/2})$ consists of functions with $f(bg)=\delta_B(b)f(g)$, and $f\mapsto\int_{\GL_\ell(\OO)}f(k)\,dk$ is a nonzero $\GL_\ell(F)$-invariant functional on it. To see invariance, normalize Haar measures of the full group and of the Borel $B$ so their standard compact subgroups have mass one. For locally constant compactly supported $\phi$ put $S\phi(g)=\int_B\phi(bg)\,db$ using left Haar.

Then $S\phi(bg)=\delta_B(b)S\phi(g)$ by the change of variables. Every $f$ in the induction is obtained by taking $\phi=f\one_{\GL_\ell(\OO)}$ and checking on the compact subgroup. The integral of $S\phi$ over that subgroup is the integral of $\phi$ over the full group, by splitting $B$ into the cosets $b(B\cap\GL_\ell(\OO))$, which index the cosets $b\GL_\ell(\OO)$ by Iwasawa decomposition.

The latter integral is invariant by right translation by unimodularity, and $S$ commutes with that translation. So the one-dimensional representation $(\delta\nu^{(a'+b')/2})\circ\det$ is an irreducible quotient, and it is $J(\delta,a',b')$. Thus $J$ is induced from the unramified character $(p_c)_c\mapsto\prod_c(\delta_c\nu^{s_c})(\det p_c)$ of the Levi subgroup $\GL_\ell^m$.

By the Iwasawa decomposition, the function $f(pk)=\delta_P^{1/2}(p)\prod_c(\delta_c\nu^{s_c})(\det p_c)$ is well defined and nonzero, and it is fixed by $\GL_{m\ell}(\OO)$.
\end{proof}

\begin{proposition}\label{prop:gln}
Let $n\ge2$, $E$ a number field, $v$ a finite place, and let $G=\GL_n$ with the realization by its defining representation (Proposition~\ref{prop:realize}).
\begin{enumerate}[label=(\alph*)]
\item If Hypothesis~\ref{hyp:ramn} holds, then Question~\ref{q:global} has an affirmative answer for $G$ at $(E,v)$.
\item If Question~\ref{q:global} has an affirmative answer for $G$ at $(E,v)$, then every cuspidal automorphic representation $\pi$ of $\GL_n(\A_E)$ with unitary central character that is unramified at $v$ up to a unitary twist has, for every unitary character $\mu$ of $F^\times$ with $\pi_v\otimes(\mu\circ\det)$ unramified, all Satake parameters of $\pi_v\otimes(\mu\circ\det)$ of absolute value one; this is the case $m=n$ of Hypothesis~\ref{hyp:ramn}.
\item Let $m$ divide $n$ and $\ell=n/m$. Under the hypothesis of (b), let $\sigma$ be a cuspidal automorphic representation of $\GL_m(\A_E)$ with unitary central character and $\mu$ a unitary character of $F^\times$ with $\sigma_v\otimes(\mu\circ\det)$ unramified. Then all Satake parameters of $\sigma_v\otimes(\mu\circ\det)$ have absolute value one.
\item Under the hypothesis of (b), the conclusion of (c) holds for every $m\le n$. Thus an affirmative answer for $\GL_n$ at $(E,v)$ implies Hypothesis~\ref{hyp:ramn}, and by (a) it is equivalent to it.
\end{enumerate}
\end{proposition}

\begin{proof}
All four assertions follow at once from Corollaries~\ref{cor:gxhgl} and~\ref{cor:sandwich}. We also give a direct construction, since it describes how the smaller cuspidal parameters enter the joint spectrum. Part (a) is a case of Corollary~\ref{cor:typeA}. For (b), first let $\pi$ be unramified at $v$, with Satake parameters $\alpha_a$ and central character $\omega$.

Here $X=Y=\Z^n$, the simple roots and coroots are $e_i-e_{i+1}$ (so $c_i=e_i-e_{i+1}$), the weights are the $e_a$, $K=\GL_n(\OO)=K'_v$ by Proposition~\ref{prop:group}, and we define $z$ by $z^\lambda=\prod_a\alpha_a^{\lambda_a}$ for $\lambda\in Y$. As at the start of the proof of Proposition~\ref{prop:restrict}, any nonzero $\phi$ in the space $V^\circ$ of $K'_v$-fixed forms in $\pi$ is a bounded cusp form satisfying \eqref{eq:glhecke}; no translation away from $v$ is needed here.

By the Iwasawa decomposition in $\GL_n(F)$ the plane waves $f^\circ_\chi$ and $f_z$ agree on $\GL_n(F)$, as in the scalar step of that proof, so $a_x(\chi)=a_x(z)$.

We have $\phi\in L^2_0(\omega)$, since cusp forms with central character $\omega$ are the $K$-finite vectors in the individual cuspidal summands and their finite sums by \ref{R:bounded}; its norm is nonzero by continuity. Also $|\phi|$ is invariant under the centre $Z(\A)\cong\A^\times$. For $N\ge1$ put $h_N=\one_{\{r>0:\,|\log r|\le N\}}$ and $\psi_N(h)=\phi(h)h_N(|\det h|)$ on $\GL_n(E)\backslash\GL_n(\A)$, where $|\cdot|$ is the idelic norm.

We integrate over $\GL_n(E)\backslash\GL_n(\A)$ with a Haar quotient measure, normalized so that $da$ on $\A^\times/E^\times$ is the product of $dr/r$ and Haar measure on $C^1$ and the norm of $L^2_0(\omega)$ uses the matching quotient measure, first along the fibres $Z(\A)/Z(E)\cong\A^\times/E^\times$ of the map to $\GL_n(E)Z(\A)\backslash\GL_n(\A)$. Since $|\det(ah)|=|a|^n|\det h|$ and $\A^\times/E^\times\cong\R_{>0}\times C^1$, we get
\[
  \int_{\A^\times/E^\times}h_N(|a|^n|\det h|)^2\,da=\frac{\vol(C^1)}{n}\int_0^\infty h_N(r)^2\,\frac{dr}{r}=\frac{2N\vol(C^1)}{n}
\]
for every $h\in\GL_n(\A)$. Hence
\[
    \|\psi_N\|^2=\frac{2N\vol(C^1)}{n}\|\phi\|^2_{L^2_0(\omega)},
\]
with finite nonzero value. Every coset representative $y$ of $K'_vxK'_v$, for $x\in\GL_n(F)$, has $|\det y|=|\det x|_v=q^{-k}$ for some integer $k=k(x)$. So by \eqref{eq:glhecke}
\[
 \sum_{yK'_v}\psi_N(hy)=a_x(z)\,\phi(h)\,h_N(q^{-k}|\det h|),
\]
and the same fibre integration gives
\[
 \Bigl\|\sum_{yK'_v}\psi_N(\cdot\,y)-a_x(z)\psi_N\Bigr\|^2=|a_x(z)|^2\,\frac{\vol(C^1)}{n}\cdot 2|k|\log q\cdot\|\phi\|^2_{L^2_0(\omega)},
\]
since, for $N\ge|k|\log q$, the difference $h_N(q^{-k}r)-h_N(r)$ is $\pm1$ on a set of $\log r$ of total length $2|k|\log q$ and zero elsewhere. Dividing by $\|\psi_N\|$, the relative error is $|a_x(z)|(|k|\log q/N)^{1/2}\to0$ as $N\to\infty$. After inversion, as in the conventions step of the proof of Proposition~\ref{prop:restrict}, and normalization, these functions are invariant under $K$ acting on the left, since $\psi_N$ is right $K'_v$-invariant ($|\det k|=1$ for $k\in K'_v$); they have unit norm for an invariant measure on $X_G$, and give $z\in\Sigma_G(E,v)$.

By hypothesis the tuple $(z^{c_i})_i=(\alpha_i/\alpha_{i+1})_i$ has Arthur form. As in the proof of Theorem~\ref{th:ramanujan}, $|\alpha_1\cdots\alpha_n|=|\omega_v(\varpi)|=1$. Lemma~\ref{lem:intheights} gives $\log_q|\alpha_a|\in\frac12\Z$, and \ref{R:lrs} gives $|\alpha_a|=1$.

Finally let $\pi_v\otimes(\mu\circ\det)$ be unramified for a unitary $\mu$. Choose $\tilde\mu$ by Lemma~\ref{lem:globalchar}. Then $\pi\otimes(\tilde\mu\circ\det)$ is cuspidal with unitary central character and unramified at $v$, and its Satake parameters at $v$ are those of $\pi_v\otimes(\mu\circ\det)$ times a common unitary scalar. The first case applies.

For the Hilbert vectors in (c) and (d) we use the following representatives. On the full quotient after any cutoff, take a Borel representative and average on the right over $K'_v$, setting the average to zero wherever the absolute integral is infinite. The exceptional set is $K'_v$-stable and null by quotient invariance and Fubini.

This gives an everywhere invariant Borel function in the same fixed Hilbert class by compact averaging. Thus all norm identities survive and inversion gives pointwise left invariance, as required in the definition of the spectrum.

For (c), let $\sigma,\mu$ be as in the assertion. Twisting globally as in (b) we may take $\sigma$ unramified at $v$, with unitary central character $\omega$ and Satake parameters $\alpha_c$. Its component at $v$ is unitary generic by \ref{R:bounded} and \cite[Corollary~4.1.2, p.~33]{Cogdell}. The discrete assertion of \ref{R:mwglob} with $\ell$ repeats gives a nonzero irreducible summand of $L^2(\omega^\ell)$ with local component $J(\sigma_v,(1-\ell)/2,(\ell-1)/2)$.

By Lemma~\ref{lem:spehspher} this component has a nonzero $K'_v$-fixed vector. By Lemma~\ref{lem:spehstrings} with one block at shift zero the Hecke character on that line has parameters
\[
       \big\{\alpha_c q^{-t}:
         1\le c\le m,\quad t=(\ell-1)/2,(\ell-3)/2,\ldots,(1-\ell)/2\big\}.
\]
Tensoring with a nonzero vector away from $v$ gives a simultaneous eigenvector in $L^2(\omega^\ell)$. The cutoff of (b) applies unchanged, since the norm computation and coset identities need only a nonzero vector square integrable modulo the centre and the eigenvector equalities in the Hilbert space. Thus this parameter occurs in $\Sigma_G(E,v)$, and $\bigl|\prod_{c,t}\alpha_cq^{-t}\bigr|=\prod_c|\alpha_c|^\ell=1$, since $\sum_tt=0$ and $\omega$ is unitary.

By the hypothesis of (b) and Lemma~\ref{lem:intheights}, both $\log_q|\alpha_c|-t$ and $t$ lie in $\frac12\Z$. For $m\ge2$, \ref{R:lrs} gives $|\log_q|\alpha_c||<1/2$, so $\log_q|\alpha_c|=0$. For $m=1$ this follows from unitarity.

\proofstep{Part (d)}
It suffices to take $2\le m<n$ and, after a global unitary twist as in (c), a unitary cuspidal representation $\sigma$ of $\GL_m(\A)$ unramified at $v$ with parameters $\alpha_1,\ldots,\alpha_m$. We prove that the point with coordinates
\begin{equation}\label{eq:padded}
              \beta=(\alpha_1,\ldots,\alpha_m,1,\ldots,1)
\end{equation}
belongs to $\Sigma_G(E,v)$. Use the parabolic with block sizes $m,1,\ldots,1$ and write $r=n-m+1$. On the real central factor $a_m(t)$ the action of $\sigma$ is $e^{i\tau t}$ for some real $\tau$. Then $\sigma^0=\sigma[-i\tau]$, with the global determinant norm used for this shift, is trivial on this factor. Its restriction to the norm-one group occurs discretely by \ref{R:bounded} and the compact central orbit identification above \eqref{eq:localfactor}. Thus $\sigma^0$ together with $n-m$ trivial characters occurs in $V_M$ by \eqref{eq:discprod}.

The compact model on this inducing summand contains a unit vector $u$ fixed by $K'_v$ independently of $z$. Indeed at $v$ use the compact function constant equal to a normalized spherical vector of the Levi, which has the required covariance. Take any unit vector in the remaining factors using the decomposition of \eqref{eq:localfactor}. At $v$ the local induced representation embeds into the principal series obtained from the embedding of $\sigma_v$ in \ref{R:cass}, with the shifts included. Evaluation on the fixed line as in Lemma~\ref{lem:spehstrings} gives the character at
\[
      \beta(z)=
     \big(q^{-z_1+i\tau}\alpha_1,\ldots,q^{-z_1+i\tau}\alpha_m,
                     q^{-z_2},\ldots,q^{-z_r}\big).
\]
At $z_*=(i\tau,0,\ldots,0)$ this is \eqref{eq:padded}. For finitely many $y\in G(F)$ and $\delta>0$ take an open neighbourhood of $z_*$ in $(i\R)^r$ on which
\[
                 |a_y(\beta(z))-a_y(\beta)|<\delta
\]
for all these $y$. These are continuous Laurent expressions by the finite coset sums. Inside the neighbourhood choose a bounded open ball $B$ of positive measure whose distinct coordinate permutations are disjoint. Indeed the complement of the coincidence hyperplanes is dense, and the orbit of any point there has positive minimum separation.

Set $\Phi_P(z)=u$ on $B$, prescribe
\[
             \Phi_{P'}(wz)=M(w,z)u\qquad
             (z\in B,\ w\in W(P,P'))
\]
and use zero on the rest of the parameter spaces. The prescriptions agree, since the images in each target are disjoint and $M(1,z)=1$. They are measurable by the analytic unitary intertwiners of \ref{R:mwglob}, first on the dense space of smooth finite vectors and then by norm approximation. The composition identity gives the symmetry of \eqref{eq:fullsym} including on the complement.

This family has finite positive norm. By unitary intertwining, every nonzero value is $K'_v$-fixed with the same Hecke eigenvalues as its original value on $B$. Consequently each relative error at the target $\beta$ is at most $\delta$ in \eqref{eq:fullsym}. Its image in $L^2([G_n])$, normalized and transported by inversion as in (b), proves the claimed joint occurrence. The construction used a positive measure set even when $z_*$ lies on a coincidence hyperplane.

Now $|\prod_a\beta_a|=1$ by the unitary central character. Under the hypothesis of (b), Lemma~\ref{lem:intheights} gives $\log_q|\alpha_c|\in\frac12\Z$ for every $c$. The strict bound in \ref{R:lrs} gives $|\alpha_c|=1$ and the assertion follows on undoing the unitary twist.
\end{proof}

By Proposition~\ref{prop:gln}(a) and (d), Question~\ref{q:global} for $\GL_n$ at $(E,v)$ is a fourth condition equivalent to those of Corollary~\ref{cor:sandwich}.

Without any hypothesis the same argument, with \ref{R:lrs} in place of Hypothesis~\ref{hyp:ramn}, gives the following approximation to Question~\ref{q:global} for $\SL_n$. For $\theta\ge0$ say that $z\in\Hom(Y_\lambda,\C^\times)$ has \emph{Arthur form up to $\theta$} if some lift $\beta$ with $z^{c_i}=\beta_i/\beta_{i+1}$, with the common scalar of the lift arbitrary, is, as a multiset, a disjoint union of strings $u\,b^{k},u\,b^{k-2},\ldots,u\,b^{-k}$ with integers $k\ge0$, $b=\sqrt q$ and $|\log_q|u||\le\theta$. For $\theta=0$ this is Arthur form, by Lemma~\ref{lem:strings}.

\begin{corollary}\label{cor:lrsall}
Let $n\ge2$, $E$ a number field, $v$ a finite place and $\theta_n=\frac12-\frac1{n^2+1}$. Every $z\in\Sigma_{\SL_n}(E,v)$ has Arthur form up to $\theta_n$.
\end{corollary}

\begin{proof}
We indicate how Lemma~\ref{lem:spehstrings} is used without the hypothesis, and the changes in Proposition~\ref{prop:glbound} and Theorem~\ref{th:converse}.

By Lemma~\ref{lem:spehstrings}, without Hypothesis~\ref{hyp:ramn}, the $\beta_a$ form a union of strings whose centres satisfy $|u|=|\gamma|$ for Satake parameters $\gamma$ of the unramified representations $\pi_{i,v}\otimes(\mu\circ\det)$. Choose $\tilde\mu$ by Lemma~\ref{lem:globalchar}. Then $\pi_i\otimes(\tilde\mu\circ\det)$ is cuspidal with unitary central character, and its component at $v$ is $\pi_{i,v}\otimes(\mu\circ\det)$ twisted by an unramified unitary character.

By \ref{R:lrs} for $\GL_{n_i}$ with $n_i\ge2$ we get
\[
    |\log_q|\gamma||\le\theta_{n_i}\le\theta_n,
\]
since $\theta_m$ increases with $m$. For $n_i=1$ the representation $\pi_{i,v}\otimes\mu$ is a unitary character, and the bound holds with $\theta_1=0$. So the $\beta_a$ form a union of strings with $|\log_q|u||\le\theta_n$.

Let $\mathcal{AF}_\theta$ be the set of $z$ of Arthur form up to $\theta$. As in the first step of the proof of Theorem~\ref{th:converse}, it is the union of finitely many images of products of closed annuli under continuous maps. So it is compact and $W$-invariant. In Proposition~\ref{prop:glbound} replace $\mathcal A_S$ by the set of $(a_y(z))_{y\in S}$ with $z\in\mathcal{AF}_{\theta_n}$.

In its proof the conclusion that $z'$ has Arthur form becomes $z'\in\mathcal{AF}_{\theta_n}$, which holds by the previous paragraph. The rest is unchanged, and the bound $|a_y(z')|\le N_y$ still comes from unitarity of the fibres. Thus \eqref{eq:gxhenergy} holds with this enlarged set. If $z_0\notin\mathcal{AF}_{\theta_n}$, the separation argument of Theorem~\ref{th:converse} gives a finite list with positive $\delta$. Applying the inequality on $L^2(Y)^{K_v}$ contradicts simultaneous approximation at $z_0$.
\end{proof}

For $n=2$ it says that $\Sigma_{\SL_2}(E,v)$ lies in $\{q,q^{-1}\}\cup\{z:q^{-3/5}\le|z|\le q^{3/5}\}$, since a lift $(\beta_1,\beta_2)$ is either one string of length two or two strings of length one. This is weaker than Corollary~\ref{cor:bbsl2}. For $n\ge3$ it constrains the whole joint spectrum of $\SL_n$, including its noncuspidal part, by the exponent of Luo, Rudnick and Sarnak.

Reducing to the factors $\SL_{n_j}$ by Proposition~\ref{prop:cover} and the product splitting of Section~\ref{sec:single}, as in the proof of Corollary~\ref{cor:typeA}, and applying Corollary~\ref{cor:lrsall} to each factor shows the following for every datum of type $A_{n_1-1}\times\cdots\times A_{n_k-1}$: for $z$ in its joint spectrum, the restriction of $(z^{c_i})_i$ to the $j$th component has Arthur form up to $\theta_{n_j}$ for every $j$ with $n_j\ge2$.

\begin{remark}[Sharper exponents for small $n$]\label{rem:smalln}
By \eqref{eq:bbrefined} the conclusion of Corollary~\ref{cor:lrsall} holds with $\theta'_2=\frac7{64}$, $\theta'_3=\frac5{14}$, $\theta'_4=\frac9{22}$ and $\theta'_n=\theta_n$ for $n\ge5$. Indeed the same argument bounds the centre of each string using the corresponding cuspidal rank, and $0=\theta'_1\le\theta'_2\le\theta'_3\le\cdots$.
\end{remark}

\begin{remark}[Scope of the equivalence]\label{rem:equivscope}
Corollary~\ref{cor:sandwich} identifies Question~\ref{q:global} for $\SL_n$ at one place with the generalized Ramanujan conjecture at that place for $\GL_m$, $m\le n$, restricted to representations that are unramified there up to a unitary twist. The passage from $\SL_n$ to the smaller groups $\SL_m$ uses the Levi comparison of Proposition~\ref{prop:genlevi}, which holds without any hypothesis.

Theorem~\ref{th:converse} uses the discrete spectrum in \ref{R:mwglob} and the local quotients in \ref{R:mwloc} to describe the spherical eigenvalues on the fibres of \eqref{eq:fullsym}. They are determined by the relevant twists of the $\pi_{i,v}$, the lengths $p_i$ and $z\in(i\R)^r$. The argument for Proposition~\ref{prop:gln}(d) uses a cuspidal block and trivial characters and takes limits from regular parameters.

The separate residual calculation in (c) uses the occurrence assertion in \ref{R:mwglob} and Lemma~\ref{lem:spehspher}. Theorem~\ref{th:converse} itself assumes Hypothesis~\ref{hyp:ramn} and needs no partial bound towards it. The reverse implication from (b) to (c) of Corollary~\ref{cor:sandwich} uses the strict bound in \ref{R:lrs} inside Theorem~\ref{th:highercusp}.

For split groups not of type A the same method needs, in place of \ref{R:mwglob}, a description of the discrete automorphic spectrum and of the spherical members of its local packets, together with the continuous spectrum of Levi subgroups mixing general linear and classical factors. Section~\ref{sec:symplectic} carries this out for type $C_n$, conditionally on Arthur's endoscopic classification. The argument there is specific to this family.
\end{remark}

\subsubsection{Split symplectic groups}\label{sec:symplectic}

\sectionopening{Here we treat the assertion of Section~\ref{sec:question} for $\mathrm{Sp}_{2n}$ under the stated hypothesis on Arthur's classification.}

We extend the equivalence to the simply connected groups of type $C_n$, that is, to $\mathrm{Sp}_{2n}$. Here the role of the spectral decomposition of $\GL_n$ is taken by Langlands' decomposition of $L^2$ and by Arthur's endoscopic classification of the discrete spectrum of symplectic groups. The classification enters as an explicit hypothesis, \ref{R:arthur} below; its published proof is conditional (Remark~\ref{rem:spscope}).

Types $B_n$ and $D_n$ are not treated: their Chevalley groups are spin groups, to which the classification does not apply directly.

Let $n\ge1$ and let $A$ be the Cartan matrix of type $C_n$ on the nodes $1,\ldots,n$: $A_{ii}=2$, $A_{i,i+1}=A_{i+1,i}=-1$ for $i\le n-2$, $A_{n-1,n}=-1$, $A_{n,n-1}=-2$ (for $n\ge2$), and all other entries $0$. In the Chevalley case $Y$ has basis $c_1,\ldots,c_n$ and $X=\Z^I$ has the dual basis $\omega_1,\ldots,\omega_n$. Put
\[
 e_a=c_a+c_{a+1}+\cdots+c_n\in Y,\qquad \varepsilon_a=\omega_a-\omega_{a-1}\in X\qquad(1\le a\le n,\ \omega_0=0).
\]
Then $\pair{\varepsilon_a}{e_b}=\delta_{ab}$, $c_i=e_i-e_{i+1}$ for $i<n$, $c_n=e_n$, and the vectors $(A_{ij})_{j\in I}$, $i\in I$ are $\alpha_i=\varepsilon_i-\varepsilon_{i+1}$ for $i<n$ and $\alpha_n=2\varepsilon_n$. For $z\in\Hom(Y,\C^\times)$ write $\beta_a=z^{e_a}$, so that $z^{c_i}=\beta_i/\beta_{i+1}$ for $i<n$ and $z^{c_n}=\beta_n$. The Weyl group acts on the $e_a$ by signed permutations, hence on $(\beta_a)$ by permutations and inversions of coordinates.

\paragraph{The dual algebra.}
Let $V=\C^{2n+1}$ with basis $v_1,\ldots,v_n,v_0,v_{-n},\ldots,v_{-1}$ and the symmetric form $B$ with $B(v_a,v_{-a})=1$ for $a\ne0$, $B(v_0,v_0)=1$, and $B(v_a,v_b)=0$ otherwise. Let $\mathfrak{so}(V)$ be the Lie algebra of $B$-skew endomorphisms, $\mathrm{SO}(V)$ the group of isometries of determinant one, $T^\vee\subset\mathrm{SO}(V)$ the diagonal torus and $\mathfrak h\subset\mathfrak{so}(V)$ the diagonal subalgebra. Write $E_{ab}$ for matrix units in this basis. For $1\le i<n$ put
\[
 e_i=E_{i,i+1}-E_{-(i+1),-i},\quad f_i=E_{i+1,i}-E_{-i,-(i+1)},\qquad e_n=E_{n,0}-E_{0,-n},\quad f_n=2(E_{0,n}-E_{-n,0}).
\]
\begin{lemma}\label{lem:sobased}
These elements lie in $\mathfrak{so}(V)$ and make it a based Lie algebra of matrix $A^{\mathsf t}$, with Cartan subalgebra $\mathfrak h$ and $h_i=[e_i,f_i]$ equal to $E_{ii}-E_{i+1,i+1}-E_{-i,-i}+E_{-(i+1),-(i+1)}$ for $i<n$ and $2(E_{nn}-E_{-n,-n})$ for $i=n$. For $t=\diag(\gamma_1,\ldots,\gamma_n,1,\gamma_n^{-1},\ldots,\gamma_1^{-1})\in T^\vee$ one has $\Ad(t)e_i=(\gamma_i/\gamma_{i+1})e_i$ for $i<n$ and $\Ad(t)e_n=\gamma_ne_n$.
\end{lemma}
\begin{proof}
An endomorphism $X$ is $B$-skew iff $B(Xv_a,v_b)+B(v_a,Xv_b)=0$ for all $a,b$. For $e_i$ ($i<n$) the only nonzero values are $e_iv_{i+1}=v_i$ and $e_iv_{-i}=-v_{-(i+1)}$, and $B(e_iv_{i+1},v_{-i})+B(v_{i+1},e_iv_{-i})=1-1=0$; all other pairs give $0$. For $e_n$ the nonzero values are $e_nv_0=v_n$ and $e_nv_{-n}=-v_0$, and $B(e_nv_0,v_{-n})+B(v_0,e_nv_{-n})=1-1=0$.

Since the matrix of $B$ is a symmetric permutation matrix, $X\mapsto -X^{\mathsf t}$ preserves $\mathfrak{so}(V)$; it is a Lie automorphism sending $e_i$ to $-f_i$ for $i<n$ and $e_n$ to $-\frac12f_n$, so the $f_i$ lie in $\mathfrak{so}(V)$. Multiplying matrix units gives the stated $h_i$; for instance $[E_{n,0}-E_{0,-n},E_{0,n}-E_{-n,0}]=E_{nn}-E_{-n,-n}$.

For $i\ne j$ the matrix units of $e_i$ and of $f_j$ have no matching inner indices in either order, so $[e_i,f_j]=0$. The $h_i$ are independent and span the diagonal elements $x=\diag(x_1,\ldots,x_n,0,-x_n,\ldots,-x_1)$ of $\mathfrak{so}(V)$, which form $\mathfrak h$. For such $x$ one has $[x,e_i]=(x_i-x_{i+1})e_i$ for $i<n$ and $[x,e_n]=x_ne_n$, with the opposite signs for the $f_i$.

The coordinates of $h_j$ are $x_a=\pair{\alpha_j}{e_a}$, and $x_i-x_{i+1}$, respectively $x_n$, is then $\pair{\alpha_j}{c_i}=A_{ji}$. So $[h_j,e_i]=A_{ji}e_i=M_{ij}e_i$ and $[h_j,f_i]=-M_{ij}f_i$ with $M=A^{\mathsf t}$. The statement about $\Ad(t)$ is the same computation for the diagonal matrix $t$.

It remains to see that the $e_i,f_i$ generate $\mathfrak{so}(V)$. For $1\le a\ne b\le n$ put $X_{ab}=E_{ab}-E_{-b,-a}$, for $a<b$ put $Z_{ab}=E_{a,-b}-E_{b,-a}$, and put $Y_a=E_{a,0}-E_{0,-a}$. These, the transposes of the $Z_{ab}$ and $Y_a$, and $\mathfrak h$ span $\mathfrak{so}(V)$: they are skew by the computation above, they have disjoint supports, hence are independent, and there are $n+n(n-1)+n(n-1)+2n=n(2n+1)=\dim\mathfrak{so}(V)$ of them.

Direct multiplication gives $[X_{a,a+1},X_{a+1,b}]=X_{ab}$ for $b>a+1$, $[X_{a,a+1},Y_{a+1}]=Y_a$ and $[Y_a,Y_b]=-Z_{ab}$ for $a<b$. Since $e_i=X_{i,i+1}$ and $e_n=Y_n$, descending induction shows that every $X_{ab}$ with $a<b$, every $Y_a$ and every $Z_{ab}$ lies in the subalgebra generated by the $e_i$. The automorphism $X\mapsto-X^{\mathsf t}$ maps the subalgebra generated by the $e_i$ onto the subalgebra generated by the $f_i$, which therefore contains the transposes of these elements.

Together with $\mathfrak h$, spanned by the $h_i=[e_i,f_i]$, the subalgebra generated by all $e_i,f_i$ contains a spanning set of $\mathfrak{so}(V)$. (These relations and the generation were also checked by computer for $n\le5$.)
\end{proof}

By the uniqueness in Section~\ref{sec:lie}, Arthur form for type $C_n$ may be checked in $\mathfrak{so}(V)$ with these generators. For $z\in\Hom(Y,\C^\times)$ put
\[
    t_z=\diag(\beta_1,\ldots,\beta_n,1,\beta_n^{-1},\ldots,\beta_1^{-1})\in T^\vee.
\]
By Lemma~\ref{lem:sobased}, $\Ad(t_z)e_i=z^{c_i}e_i$ for every $i$. The multiset of eigenvalues of $t_z$ on $V$ is $\{\beta_a^{\pm1}\}\cup\{1\}$; it is invariant under the Weyl group and under $z\mapsto z^{-1}$.

For an integer $p\ge1$ and $u\in\C^\times$ write $\mathrm{str}_p(u)$ for the multiset $u\,b^{p-1},u\,b^{p-3},\ldots,u\,b^{1-p}$, where $b=\sqrt q$. Call a finite multiset $\mathcal M$ in $\C^\times$ \emph{orthogonal of Arthur type} if there are finite multisets $A_p,R_p,N_p$ in $\T$, with $R_p=N_p=\emptyset$ for even $p$, $R_p$ consisting of copies of $1$ and $N_p$ of copies of $-1$, such that
\[
 \mathcal M=\bigcup_{p\ge1}\ \bigcup_{u\in A_p\cup A_p^{-1}\cup R_p\cup N_p}\mathrm{str}_p(u).
\]
Here $A^{-1}$ is the multiset of inverses.

\begin{lemma}\label{lem:spstrings}
For $z\in\Hom(Y,\C^\times)$ the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $(z^{c_i})_i$ has Arthur form.
\item There are an $\slt$-triple $(h,e,f)$ in $\mathfrak{so}(V)$, the zero triple allowed, and a semisimple $c\in\mathrm{SO}(V)$ with eigenvalues in $\T$, with $\Ad(c)$ fixing $h,e,f$, such that $c\exp((\log b)h)$ has the same characteristic polynomial on $V$ as $t_z$.
\item The multiset of eigenvalues of $t_z$ on $V$ is orthogonal of Arthur type.
\end{enumerate}
The set $\mathcal{AF}_{C_n}$ of such $z$ is compact and invariant under the Weyl group. If these hold, then $\log_b|\beta_a|\in\Z$ for every $a$.
\end{lemma}

\begin{proof}
(i)$\Rightarrow$(iii). Take $u_i,d_i,s,h,e,f$ as in Definition~\ref{def:Arthur} in $\mathfrak{so}(V)$. Choose $t_u\in T^\vee$ with $c_i(t_u)=u_i$, that is $\gamma_n=u_n$ and $\gamma_a=u_a\gamma_{a+1}$; its eigenvalues lie in $\T$. By Lemma~\ref{lem:sobased}, $\Ad(t_u)$ and $s$ agree on the generators, so $s=\Ad(t_u)$, and $\Ad(t_u)$ fixes $e,f$ and $h=[e,f]$.

The coordinates of $h\in\mathfrak h$ satisfy $h_i-h_{i+1}=d_i$ and $h_n=d_n$, so $t_ub^h:=t_u\exp((\log b)h)$ has $c_i(t_ub^h)=u_ib^{d_i}=z^{c_i}$ for all $i$, and since the $c_i$ determine an element of $T^\vee$, $t_ub^h=t_z$. By Weyl's theorem \cite[Theorem~5.20(b), p.~52]{MilneLAG}, $V$ is, under the triple, a direct sum of irreducible $\slt$-modules.

Since $e$ raises $h$-eigenvalues by two, each irreducible summand contains a highest vector $w$. By Section~\ref{sec:lie}, $hw=(p-1)w$ for some integer $p\ge1$, and $w,fw,\ldots,f^{p-1}w$ span a nonzero submodule, hence the summand. They form an eigenbasis with weights $p-1,p-3,\ldots,1-p$. The string formulas determine $S_p$ uniquely up to isomorphism. Thus $V\cong\bigoplus_p S_p\otimes U_p$ with $U_p=\Hom_{\slt}(S_p,V)$.

On $S_p=\mathrm{Sym}^{p-1}\C^2$ the standard alternating form induces a nondegenerate invariant form $\omega_p$ satisfying $\omega_p(y,x)=(-1)^{p-1}\omega_p(x,y)$. It is unique up to scalar by Schur's lemma applied to $\Hom_{\slt}(S_p,S_p^*)$. The triple preserves $B$.

The $S_p$ are self-dual and pairwise nonisomorphic. Schur's lemma gives $B=\bigoplus_p\omega_p\otimes B_p$ with $B_p$ nondegenerate, symmetric for odd $p$ and alternating for even $p$. Since $t_u$ commutes with the triple, it induces a semisimple isometry $c_p$ on $U_p$ with eigenvalues in $\T$. For eigenvectors $x,y$ of eigenvalues $\gamma,\delta$, $(\gamma\delta-1)B_p(x,y)=0$. Thus reciprocal eigenspaces are dual, and the eigenspaces at $\pm1$ are nondegenerate, of even dimension when $B_p$ is alternating.

So the eigenvalues of $c_p$ form a multiset $A_p\cup A_p^{-1}\cup R_p\cup N_p$ of the required shape. The eigenvalues of $t_z=t_ub^h$ on $S_p\otimes U_p$ are the $\gamma b^{p-1-2j}$, so (iii) holds.

(iii)$\Rightarrow$(ii). For each $p$ let $U'_p$ be a space with basis indexed by $A_p\cup A_p^{-1}\cup R_p\cup N_p$, with $c_p$ acting diagonally by these values and with the nondegenerate form $B_p$ pairing the basis vector of each $u\in A_p$ with that of the corresponding $u^{-1}\in A_p^{-1}$ (symmetrically for odd $p$, alternatingly for even $p$) and, for odd $p$, with the vectors of $R_p\cup N_p$ orthonormal.

Then $c_p$ is an isometry of $B_p$. On $V'=\bigoplus_pS_p\otimes U'_p$ the form $\bigoplus_p\omega_p\otimes B_p$ is symmetric and nondegenerate, the $\slt$-action on the first factors preserves it, and $c'=\bigoplus_p1\otimes c_p$ is an isometry commuting with it. Since $\dim V'=\#\mathcal M=2n+1$, there is an isometry $V'\to V$; transport the triple and $c'$ to $V$.

Since $\tr h=0$, we have $\det(b^h)=1$. Equality of characteristic polynomials gives $\det c'=\det(c'b^h)=\det t_z=1$. Hence $c'\in\mathrm{SO}(V)$ and (ii) follows.

(ii)$\Rightarrow$(i). Let $(h,e,f)$ and $c$ be as in (ii) and $t=c\,b^h$. The element $h$ acts semisimply with integer eigenvalues, by the decomposition into the $S_p$ above, and commutes with $c$; so $t$ is semisimple and has the same eigenspace dimensions as $t_z$. Let $V_{(\gamma,k)}$ be the joint eigenspace on which $c$ acts by $\gamma$ and $h$ by $k$.

For $x\in V_{(\gamma,k)}$ and $y\in V_{(\delta,l)}$, invariance under $c$ and skewness of $h$ give $(\gamma\delta-1)B(x,y)=(k+l)B(x,y)=0$. Nondegeneracy therefore pairs $(\gamma,k)$ with $(\gamma^{-1},-k)$, leaving only $(\pm1,0)$ self-paired. Since $|\gamma|=1$ and $b>1$, $\gamma b^k=-1$ forces $(\gamma,k)=(-1,0)$. Its multiplicity is even, as the eigenvalues of $t_z$ outside the middle $1$ occur in pairs $\beta_a,\beta_a^{-1}$.

Hence $\dim V_{(-1,0)}$ is even and $\dim V_{(1,0)}$ is odd. Choose a basis of $V$ consisting of joint eigenvectors $w_{\pm1},\ldots,w_{\pm n},w_0$ with $B(w_a,w_{-b})=\delta_{ab}$, $B(w_0,w_0)=1$ and all other values $0$: dual bases on each pair $V_{(\gamma,k)},V_{(\gamma^{-1},-k)}$ with $(\gamma,k)\ne(\gamma^{-1},-k)$, a hyperbolic basis of the even-dimensional nondegenerate space $V_{(-1,0)}$, and a hyperbolic basis of a hyperplane of $V_{(1,0)}$ together with a unit vector orthogonal to it.

Here $w_{-a}$ lies in the joint eigenspace paired with that of $w_a$. The linear map $g$ with $g(w_a)=v_a$ is an isometry; replacing $w_0$ by $-w_0$ if necessary, $g\in\mathrm{SO}(V)$. Then $gcg^{-1}\in T^\vee$ has eigenvalues in $\T$, $\Ad(g)h\in\mathfrak h$ has integer coordinates, and $gtg^{-1}\in T^\vee$ has the eigenvalues of $t_z$. Two elements of $T^\vee$ with the same eigenvalues differ by a signed permutation of the coordinates, which is realized by conjugation by an element of $\mathrm{SO}(V)$ permuting the basis vectors $v_{\pm a}$ (exchanging $v_a$ and $v_{-a}$ together with $v_0\mapsto-v_0$ to keep the determinant one).

Composing $g$ with it we may assume $gtg^{-1}=t_z$. Put $t'_u=gcg^{-1}$, $h'=\Ad(g)h$, $e'=\Ad(g)e$, $f'=\Ad(g)f$, $u_i=c_i(t'_u)\in\T$, $d_i=c_i(h')\in\Z$ and $s=\Ad(t'_u)$. Then $t_z=t'_ub^{h'}$ gives $z^{c_i}=c_i(t_z)=u_ib^{d_i}$, while $s(e_i)=u_ie_i$, $s(f_i)=u_i^{-1}f_i$ and $[h',e_i]=d_ie_i$ by Lemma~\ref{lem:sobased}, $(h',e',f')$ is an $\slt$-triple and $(se',sf')=(e',f')$.

This is \eqref{eq:triple} in $\mathfrak{so}(V)$, hence in every based Lie algebra of matrix $A^{\mathsf t}$ by Section~\ref{sec:lie}.

For the last assertions: in (i) we found $t_z=t_ub^h$ with $h$ integral, so $\log_b|\beta_a|=h_a\in\Z$. The multiset in (iii) depends only on the Weyl orbit of $z$. For fixed sizes $(\#A_p,\#R_p,\#N_p)_p$ the admissible multisets form the continuous image of a product of tori, a compact set, and there are finitely many choices of sizes with $\sum_pp\,\#(A_p\cup A_p^{-1}\cup R_p\cup N_p)=2n+1$.

So the set of admissible eigenvalue multisets is compact. Since every $|\beta_a|$ then lies in $[b^{-2n},b^{2n}]$ and $z\mapsto\{\beta_a^{\pm1}\}\cup\{1\}$ is continuous, $\mathcal{AF}_{C_n}$ is closed and bounded in $\Hom(Y,\C^\times)\cong(\C^\times)^n$, hence compact.
\end{proof}

\paragraph{The group.} Let $H$ be a Chevalley realization of $A$. By Proposition~\ref{prop:group} it determines the split pinned group $\mathcal G$ over $\Z$ with the based root datum of $A$. The group $\mathrm{Sp}_{2n}$ of the form $J=\left(\begin{smallmatrix}0&w\\-w&0\end{smallmatrix}\right)$, with $w$ the antidiagonal matrix of ones of size $n$, is a split reductive group over $\Z$; its diagonal torus, upper triangular Borel subgroup and their root groups give a pinning with simple roots $\varepsilon_i-\varepsilon_{i+1}$, $2\varepsilon_n$ and simple coroots $e_i-e_{i+1}$, $e_n$, where $e_a$ is the cocharacter $t\mapsto\diag(1,\ldots,t,\ldots,1,\ldots,t^{-1},\ldots,1)$ with $t$ in position $a$ and $t^{-1}$ in position $2n+1-a$. By the isomorphism theorem \cite[Theorems 6.1.16--17, pp.~196--197]{Conrad} there is an isomorphism $\mathcal G\cong\mathrm{Sp}_{2n}$ over $\Z$ respecting these data, so that $e_a$ and $\varepsilon_a$ above correspond. It identifies $H$ over $F$, $\OO$, $E$ and $\A$ with $\mathrm{Sp}_{2n}$ of these rings, $K_v$ with $\mathrm{Sp}_{2n}(\OO)$, and the torus and positive unipotents with the diagonal and upper unitriangular subgroups. As in Proposition~\ref{prop:restrict} (\emph{Conventions}), and since the invariant probability measure is unique (Section~\ref{sec:haar}), $z\in\Sigma_H(E,v)$ means: for every finite $S\subset\mathrm{Sp}_{2n}(F)$ and $\epsilon>0$ there is a unit vector $\phi\in L^2(\mathrm{Sp}_{2n}(E)\backslash\mathrm{Sp}_{2n}(\A))$, right invariant under $K_v$, with $\|R(T_x)\phi-a_x(z)\phi\|<\epsilon$ for $x\in S$, where $R(T_x)=\sum_{yK_v\subset K_vxK_v}R(y)$ and $R$ is right translation. The Satake parameter of an irreducible representation of $\mathrm{Sp}_{2n}(F)$ with a nonzero $K_v$-fixed vector, on which the operators $T_x$ act by $a_x(z)$, is the $\mathrm{SO}(V)$-conjugacy class of $t_z$ (or of $t_z^{-1}$, depending on the normalization of Frobenius); its eigenvalue multiset on $V$ is $\{\beta_a^{\pm1}\}\cup\{1\}$ in either normalization. Here the Hecke algebra is identified with $\C[Y]^W$ by Section~\ref{sec:sat}.

The standard Levi subgroups of $\mathrm{Sp}_{2n}$ are the groups $M=\GL_{n_1}\times\cdots\times\GL_{n_k}\times\mathrm{Sp}_{2m}$ with $n_1+\cdots+n_k+m=n$, embedded block-diagonally as $(g_1,\ldots,g_k,g_0)\mapsto\diag(g_1,\ldots,g_k,g_0,g_k^*,\ldots,g_1^*)$ with $g^*=w\,{}^{\mathsf t}g^{-1}w$. The $j$th block uses the coordinates $a\in I_j$ of a consecutive interval, and $\mathrm{Sp}_{2m}$ the last $m$ coordinates.

The diagonal torus, the upper triangular Borel subgroup, and $K_{M,v}=M(F)\cap K_v=\prod_j\GL_{n_j}(\OO)\times\mathrm{Sp}_{2m}(\OO)$ are those of the factors.

We import three further results. In each case the hypotheses stated are exactly those of the present setting.
\begin{enumerate}[label=(R\arabic*),start=7]
\item\label{R:clay} \emph{Langlands' decomposition} \cite[pp.~32--35]{ArthurClay}, applied to the restriction of scalars of $\mathrm{Sp}_{2n}$ from $E$ to $\Q$, whose adelic quotient is $\mathrm{Sp}_{2n}(E)\backslash\mathrm{Sp}_{2n}(\A)$. For a standard parabolic $P=MN$ let $A_P^0\cong\R_{>0}^k$ be the group of elements acting in each block $\GL_{n_j}$ by one positive real scalar $r_j$, the same at all archimedean places and $1$ at the finite places, let $H_P$ be the Hilbert space of measurable $\phi$ on $N(\A)M(E)A_P^0\backslash\mathrm{Sp}_{2n}(\A)$ such that $\phi_x:m\mapsto\phi(mx)$ lies in the discrete spectrum $L^2_{\rm disc}(M(E)A_P^0\backslash M(\A))$ for every $x$, with $\|\phi\|^2=\int_K\|\phi_k\|^2\,dk$, and let
\[
 (I_P(\lambda,y)\phi)(x)=\phi(xy)e^{(\lambda+\rho_P)(H_P(xy))}e^{-(\lambda+\rho_P)(H_P(x))},\qquad \lambda\in i\mathfrak a_P^*.
\]
Then $L^2(\mathrm{Sp}_{2n}(E)\backslash\mathrm{Sp}_{2n}(\A))$ is an orthogonal sum of closed invariant subspaces $L^2_{\mathcal P}$ over the classes $\mathcal P$ of associated standard parabolics, and there is a unitary map onto $L^2_{\mathcal P}$ from the Hilbert space $L_{\mathcal P}$ of families $F=(F_P)_{P\in\mathcal P}$ of measurable functions $F_P:i\mathfrak a_P^*\to H_P$, subject to symmetry conditions, with $\|F\|^2=\sum_Pn_P^{-1}\int\|F_P(\lambda)\|^2d\lambda$, which carries $R(y)$ to the operator $(F_P(\lambda))\mapsto(I_P(\lambda,y)F_P(\lambda))$.

Moreover the discrete spectrum of $M$ is a Hilbert direct sum of irreducible representations $\pi$ \cite[p.~33]{ArthurClay}. Here $H_P(nmk)=H_M(m)$, where $\pair{\chi}{H_M(m)}=\log|\chi(m)|$ for rational characters $\chi$ of $M$.
\item\label{R:arthur} \emph{Endoscopic classification and compatibility at the specified finite place.}
We assume the following form for the split symplectic groups $\mathrm{Sp}_{2m}$ over $E$, $1\le m\le n$. See Arthur \cite[Theorems~1.5.1 and~1.5.2]{ArthurBook}, restated in \cite[Theorem~1, p.~4, discussion on p.~5 and Theorem~2, p.~7]{ArthurTIFR}, and the formulation with cuspidal data in Hazeltine, Liu and Lo \cite[\S6.1, pp.~23--24, and Theorem~6.3, p.~25]{HLL}. Every irreducible subrepresentation $\pi=\bigotimes_w\pi_w$ of $L^2_{\rm disc}(\mathrm{Sp}_{2m}(E)\backslash\mathrm{Sp}_{2m}(\A))$ lies in a global packet for a discrete parameter $\psi=\boxplus_i\mu_i\boxtimes S_{b_i}$ with self-dual cuspidal $\mu_i$ on $\GL_{N_i}(\A)$, $b_i\ge1$ and $\sum_iN_ib_i=2m+1$.

The localization at the chosen $v$ in \cite[(6.1), p.~23]{HLL} belongs to $\Psi^+(\mathrm{Sp}_{2m}(F))$, and the actual constituent $\pi_v$ belongs to $\Pi_{\psi_v}$. We include the unramified compatibility of the local correspondences. The $L$-parameter of a spherical member is trivial on inertia and the Deligne $\SL_2$, and its Frobenius class is the normalized Satake class.

For $\GL_{N_i}$ we also use the converse, with the same normalization. We make no boundedness assumption on the Weil component of $\psi_v$.
\item\label{R:hll} \emph{Unramified members of local packets.}
The local result used is \cite[Proposition~5.5, p.~22]{HLL}. In their terminology a member of $\Pi_{\psi_v}$ for $\psi_v\in\Psi^+$ is of Arthur type \cite[\S2.3, pp.~8--10]{HLL}. Proposition~6.6 of that paper assumes their Conjecture~6.4 on Ramanujan. We use only the local implication in the proof on p.~25 and give it here. In \ref{R:arthur}, suppose $\pi_v$ has a nonzero $\mathrm{Sp}_{2m}(\OO)$-fixed vector.

Proposition~5.5 places $\pi_v$ in the $L$-packet of $\phi_{\psi_v}$. By the compatibility in \ref{R:arthur}, $\phi_{\psi_v}$ is unramified and $\phi_{\psi_v}(\mathrm{Frob}_v)$ gives the Satake parameter of $\pi_v$. Consequently, in the localization \cite[(6.1)]{HLL} all $a_j=1$ (restrict to the Deligne $\SL_2$) and the irreducible $\tau_j$ are trivial on inertia (restrict to inertia), hence unramified characters of the Weil group, so each $(\mu_i)_v$ is unramified with Satake parameters $\gamma_{i,j}=\tau_j(\mathrm{Frob}_v)$, the local parameter $\psi_v$ is trivial on inertia and on the Deligne $\SL_2$, and $\phi_{\psi_v}(\mathrm{Frob}_v)$ is conjugate to $c\,\psi_v(\diag(b,b^{-1}))$ with $c=\psi_v(\mathrm{Frob}_v)$ semisimple, commuting with $\psi_v(\SL_2(\C))$, and with eigenvalues the $\gamma_{i,j}$, each repeated $b_i$ times.
\end{enumerate}
In \ref{R:hll} the element $\phi_{\psi_v}(\mathrm{Frob}_v)=\psi_v(\mathrm{Frob}_v,\diag(|\mathrm{Frob}_v|^{1/2},|\mathrm{Frob}_v|^{-1/2}))$ of \cite[(1.2), p.~2]{HLL} differs from $c\,\psi_v(\diag(b,b^{-1}))$ at most by conjugation by $\psi_v$ of the Weyl element of $\SL_2$, which commutes with $c$. Only its eigenvalue multiset on the standard representation is used below.

\begin{hypothesis}[Ramanujan at $v$ for symplectic parameters]\label{hyp:ramsp}
Assume \ref{R:arthur}. For every $m\le n$, every irreducible subrepresentation $\pi$ of $L^2_{\rm disc}(\mathrm{Sp}_{2m}(E)\backslash\mathrm{Sp}_{2m}(\A))$ such that $\pi_v$ has a nonzero $\mathrm{Sp}_{2m}(\OO)$-fixed vector, and every $\mu_i$ in its parameter, the Satake parameters of the unramified representation $(\mu_i)_v$ have absolute value one.
\end{hypothesis}

It is a case of the generalized Ramanujan conjecture at $v$ for self-dual cuspidal representations of $\GL_N$, $N\le2n+1$.

\begin{lemma}\label{lem:parhecke}
Let $P=MN$ be a standard parabolic of $\mathrm{Sp}_{2n}$, $\lambda\in i\mathfrak a_P^*$ and $x\in\mathrm{Sp}_{2n}(F)$. Let $\pi$ be an irreducible subrepresentation of $L^2_{\rm disc}(M(E)A_P^0\backslash M(\A))$ with $\pi^{K_{M,v}}\ne0$. Then the spherical Hecke algebra of $(M(F),K_{M,v})$ acts on $\pi^{K_{M,v}}$ by the character $a^M(z_\pi)$ for some $z_\pi\in\Hom(Y,\C^\times)$, unique up to the Weyl group of $M$.

Put $z^\mu=z_\pi^\mu q^{-\pair{\lambda}{\mu}}$, where $\pair{\lambda}{\mu}$ is defined by $e^{\lambda(H_M(t_\mu))}=q^{-\pair{\lambda}{\mu}}$. If $\phi\in H_P$ is right $K_v$-invariant and $\phi_k\in\pi$ for almost all $k$, then
\[
    \sum_{yK_v\subset K_vxK_v}I_P(\lambda,y)\phi=a_x(z)\phi.
\]

\end{lemma}

\begin{proof}
\emph{The character.} The operators $T^M_\ell=\sum_{mK_{M,v}}\ell(m)R(m)$, for $\ell$ in the spherical Hecke algebra of $M(F)$, preserve $\pi^{K_{M,v}}$ and commute with each other, with their adjoints $T^M_{\ell^*}$ and with $\pi(g)$ for $g\in M(\A^v)$. The $*$-algebra $\mathcal A$ generated by the $e\pi(g)e$, $g\in M(F)$, where $e$ is the projection onto $\pi^{K_{M,v}}$, and by $\pi(M(\A^v))$ acts irreducibly on $\pi^{K_{M,v}}$.

Indeed if $U\subset\pi^{K_{M,v}}$ is closed and $\mathcal A$-invariant, the closed span $\hat U$ of $\pi(M(\A))U$ is invariant, and $e\hat U\subseteq U$ because $e\pi(g_v)\pi(g^v)u=e\pi(g_v)e\,\pi(g^v)u$; so $\hat U\in\{0,\pi\}$ forces $U\in\{0,\pi^{K_{M,v}}\}$. The $T^M_\ell$ commute with $\mathcal A$, so they act by scalars by Schur's lemma, a consequence of the spectral theorem \cite[Theorem~3.4.18, p.~120]{Kowalski}.

By Section~\ref{sec:sat} applied to $M$, the Hecke algebra is $\C[Y]^{W_M}$ via $\ell\mapsto a^M_\ell$, and the scalars define a character $\chi$ of $\C[Y]^{W_M}$. Its kernel $\mathfrak m$ generates a proper ideal of $\C[Y]$: if $1=\sum_jm_jf_j$ with $m_j\in\mathfrak m$, averaging the $f_j$ over $W_M$ gives $1\in\mathfrak m$. A maximal ideal $\mathfrak n\supseteq\mathfrak m\C[Y]$ has residue field $\C$, since that field has countable dimension over $\C$ while $\C(t)$ does not; so $\mathfrak n$ is the kernel of evaluation at some $z_\pi$, and $\chi(f)=f(z_\pi)$ for invariant $f$.

\emph{The fibre operator.} For $x'\in\mathrm{Sp}_{2n}(\A)$ write $x'=m'k'$ with $m'\in M(\A)N(\A)$ and $k'\in K$; by left $N(\A)$-invariance and right $K_v$-invariance $\phi$ is determined by the functions $\phi_{k^v}$ for $k^v$ in the components of $K$ away from $v$. Let $y$ range over representatives of $K_vxK_v/K_v$ and write $y=m_yn_yk_y$ with $m_y\in M(F)$, $n_y\in N(F)$, $k_y\in K_v$. Since $k^v$ commutes with $y$ and $\phi$ is left $N(\A)$-invariant,
\[
 \Bigl(\sum_yI_P(\lambda,y)\phi\Bigr)(mk^v)=\sum_ye^{(\lambda+\rho_P)(H_M(m_y))}\phi(mm_yk^v),
\]
because $H_P(mk^vy)=H_M(mm_y)=H_M(m)+H_M(m_y)$. The left side is right $K_{M,v}$-invariant in $m$, so it equals its average over $K_{M,v}$. For $w\in\pi^{K_{M,v}}$ the average of $R(m_y)w$ is $N_{m_y}^{-1}T^M_{m_y}w$, with $N_m=\#(K_{M,v}mK_{M,v}/K_{M,v})$. Hence the operator acts on $\pi^{K_{M,v}}$ by
\[
 \sum_ye^{(\lambda+\rho_P)(H_M(m_y))}\int_{K_{M,v}}f^M_{z_\pi}(km_y)\,dk,
\]
using $N_m^{-1}a^M_m(z_\pi)=\int_{K_{M,v}}f^M_{z_\pi}(km)\,dk$, where $f^M$ is the plane wave \eqref{eq:wave} of $M$ and $\vol(K_{M,v})=1$. The two sides of
\[
  e^{(\lambda+\rho_P)(H_M(m))}f^M_{z_\pi}(m)=f_z(m)\qquad(m\in M(F))
\]
are left invariant under the upper unitriangular subgroup of $M$ and right invariant under $K_{M,v}$. By Iwasawa it suffices to compare them at $t_\mu$, where equality follows from $\rho=\rho_M+\rho_P$ and $e^{\rho_P(H_M(t_\mu))}=q^{-\pair{\rho_P}{\mu}}$. For $k\in K_{M,v}$ we also have $f_z(km_yn_yk_y)=f_z(km_y)$ since $(km_y)n_y(km_y)^{-1}\in N(F)$.

So the scalar is $\int_{K_{M,v}}\sum_yf_z(ky)\,dk=a_x(z)$, since left multiplication by $k\in K_v$ permutes the cosets of $K_vxK_v$.
\end{proof}

\begin{lemma}\label{lem:glcut}
Let $N\ge1$ and let $A^0\cong\R_{>0}$ be the group of scalars $r\cdot1$ with the same $r>0$ at all archimedean places and $1$ at the finite places. Suppose $\psi\in L^2(\GL_N(E)A^0\backslash\GL_N(\A))$ is nonzero, right $\GL_N(\OO)$-invariant, and $\sum_{yK'_v\subset K'_vxK'_v}R(y)\psi=a_x(z)\psi$ for all $x\in\GL_N(F)$. Then $z\in\Sigma_{\GL_N}(E,v)$ for the realization of $\GL_N$ by its defining representation.
\end{lemma}

\begin{proof}
Since $\GL_N(\A)=\GL_N(\A)^1\times A^0$, with $\GL_N(E)\subset\GL_N(\A)^1$ and $|\det(r\cdot1)|=r^{N[E:\Q]}$, we have $L^2(\GL_N(E)\backslash\GL_N(\A))\cong L^2(\GL_N(E)A^0\backslash\GL_N(\A))\hat\otimes L^2(\R_{>0},dr/r)$ for Haar quotient measures, and $y\in\GL_N(F)$ acts by $R(y)\otimes\tau_{r(y)}$, where $r(y)^{N[E:\Q]}=|\det y|_v$ and $\tau_r$ is translation by $r$.

All $y$ in $K'_vxK'_v$ give the same $r(y)$. With $h_L$ the indicator of $|\log r|\le L$, the vectors $\psi\otimes h_L$ satisfy
\[
    \|\sum_yR(y)(\psi\otimes h_L)-a_x(z)\psi\otimes h_L\|=|a_x(z)|\,\|\psi\|\,\|\tau_{r(x)}h_L-h_L\|,
\]
which is $o(\|\psi\otimes h_L\|)$ as $L\to\infty$, since $\|\tau_{r(x)}h_L-h_L\|^2/\|h_L\|^2=|\log r(x)|/L$ once $2L>|\log r(x)|$. After inversion and normalization they give $z\in\Sigma_{\GL_N}(E,v)$ for the Haar quotient measure.
\end{proof}

\begin{theorem}\label{th:spconverse}
Let $n\ge1$, $E$ a number field and $v$ a finite place. Assume \ref{R:arthur}, Hypothesis~\ref{hyp:ramn} and Hypothesis~\ref{hyp:ramsp}. Then every point of $\Sigma_H(E,v)$ for the Chevalley group $H$ of type $C_n$ has Arthur form. Hence Question~\ref{q:global} has an affirmative answer at $(E,v)$ for every realization with Cartan matrix of type $C_n$.
\end{theorem}

\begin{proof}
The Chevalley group has no additional central condition. The last assertion follows from the first by Lemma~\ref{lem:realind}, using also the central bound of Theorem~\ref{th:unit} for split realizations. We prove the first by induction on $n$, the hypotheses for $n$ containing those for smaller ranks.

\emph{Spectral points.} Call $z$ a spectral point if there are a standard parabolic $P=MN$, an irreducible $\pi\subset L^2_{\rm disc}(M(E)A_P^0\backslash M(\A))$ with $\pi^{K_{M,v}}\ne0$ and $\lambda\in i\mathfrak a_P^*$ with $z$ as in Lemma~\ref{lem:parhecke}. We show every spectral point lies in $\mathcal{AF}_{C_n}$.

First let $P=G$, so $M=\mathrm{Sp}_{2n}$ and $\lambda=0$. By \ref{R:arthur} and \ref{R:hll} the eigenvalues of $t_{z_\pi}$ on $V$ (or of its inverse, which has the same multiset) are those of $c\,\psi_v(\diag(b,b^{-1}))$, with $c$ semisimple, commuting with $\psi_v(\SL_2(\C))$, and with eigenvalues $\gamma_{i,j}$, $|\gamma_{i,j}|=1$ by Hypothesis~\ref{hyp:ramsp}.

Choose an isometry of the standard representation of $\mathrm{SO}_{2n+1}(\C)$ with $(V,B)$, and let $(h,e,f)$ be the differential of $\psi_v|_{\SL_2(\C)}$ applied to the standard triple. Then $\psi_v(\diag(b,b^{-1}))=\exp((\log b)h)$, and $\Ad(c)$ fixes the triple. Lemma~\ref{lem:spstrings}, (ii)$\Rightarrow$(i), gives $z_\pi\in\mathcal{AF}_{C_n}$.

Now let $P\ne G$, with $M=\prod_j\GL_{n_j}\times\mathrm{Sp}_{2m}$ and $m<n$. The quotient $M(E)A_P^0\backslash M(\A)$ is the product of the $X_j=\GL_{n_j}(E)A_j^0\backslash\GL_{n_j}(\A)$ and
\[
    X_0=\mathrm{Sp}_{2m}(E)\backslash\mathrm{Sp}_{2m}(\A),
\]
so $L^2=\widehat\bigotimes_jL^2(X_j)\,\widehat\otimes\,L^2(X_0)$, the $K_{M,v}$-fixed space is the tensor product of the fixed spaces, and the Hecke algebra of each factor acts on its own tensor factor.

The character $z_\pi$ restricts to characters $z_j$ and $z_0$ of the factors. Let $0\ne w\in\pi^{K_{M,v}}$ and expand $w=\sum_kw_k\otimes r_k$ along an orthonormal basis $(r_k)$ of the tensor product of the other factors. Each $w_k$ is a fixed vector of the $j$th factor on which its Hecke operators act by $a(z_j)$, and some $w_k\ne0$. For a block $\GL_{n_j}$ with $n_j\ge2$, Lemma~\ref{lem:glcut} gives $z_j\in\Sigma_{\GL_{n_j}}(E,v)$, and Proposition~\ref{prop:gln}(a) under Hypothesis~\ref{hyp:ramn} gives Arthur form with the central condition.

By Lemma~\ref{lem:strings} and $\prod_{a\in I_j}|\beta_a|=1$, the $\beta_a=z_j^{e_a}$, $a\in I_j$, form a union of strings $\mathrm{str}_p(u)$ with $|u|=1$. For $n_j=1$ the single $\beta_a$ is the eigenvalue of the unitary operator $R(\varpi)$ on $w_k$, so $|\beta_a|=1$ and it is $\mathrm{str}_1(\beta_a)$. For $m\ge1$ the factor $\mathrm{Sp}_{2m}$ is the Chevalley group of type $C_m$, so $z_0\in\Sigma_{C_m}(E,v)$ after inversion and normalization, and by induction $z_0\in\mathcal{AF}_{C_m}$, so by Lemma~\ref{lem:spstrings} for $m$ the eigenvalues of $t_{z_0}$ on the standard space of dimension $2m+1$ form a multiset orthogonal of Arthur type. For $m=0$ this multiset is $\{1\}=\mathrm{str}_1(1)$.

The twist by $\lambda$ multiplies the $\beta_a$, $a\in I_j$, by the number $q^{-\pair{\lambda}{e_a}}$, which is the same for all $a\in I_j$ and has absolute value one, and leaves those of $\mathrm{Sp}_{2m}$ unchanged, since $\mathrm{Sp}_{2m}$ has no rational characters. So the eigenvalue multiset of $t_z$ on $V$ is the union of the multisets $\mathcal S_j\cup\mathcal S_j^{-1}$, where $\mathcal S_j$ is a union of strings $\mathrm{str}_p(u)$ with $|u|=1$, and of a multiset orthogonal of Arthur type for $V_0$.

Since
\[
    \mathrm{str}_p(u)^{-1}=\mathrm{str}_p(u^{-1}),
\]
each string of $\mathcal S_j$ contributes $u$ to $A_p$ and $u^{-1}$ to $A_p^{-1}$. Hence the union is orthogonal of Arthur type, and $z\in\mathcal{AF}_{C_n}$ by Lemma~\ref{lem:spstrings}.

\emph{Separation.} Let $z_*\in\Sigma_H(E,v)$ and suppose $z_*\notin\mathcal{AF}_{C_n}$. Since $\mathcal{AF}_{C_n}$ is compact and Weyl invariant, and the functions $a_y$ span $\C[Y]^W$ and separate Weyl orbits (Section~\ref{sec:sat}), there are a finite $S\subset\mathrm{Sp}_{2n}(F)$ and $\delta>0$ with $\sum_{y\in S}|a_y(z)-a_y(z_*)|^2\ge\delta^2$ for all $z\in\mathcal{AF}_{C_n}$.

\emph{A lower bound.} Let $\Phi\in L^2(\mathrm{Sp}_{2n}(E)\backslash\mathrm{Sp}_{2n}(\A))$ be right $K_v$-invariant. We show
\[
    \sum_{y\in S}\|R(T_y)\Phi-a_y(z_*)\Phi\|^2\ge\delta^2\|\Phi\|^2,
\]
which contradicts $z_*\in\Sigma_H(E,v)$. By \ref{R:clay} it suffices to show the same inequality for each fibre $F_P(\lambda)$ of the family corresponding to $\Phi$, with $T_y$ acting by $\sum I_P(\lambda,y')$.

The operators $I_P(\lambda,k)$, $k\in K$, do not depend on $\lambda$, since $H_P$ is right $K$-invariant; the projection onto $K_v$-fixed vectors therefore acts fibrewise, and $F_P(\lambda)$ is $K_v$-fixed for almost all $\lambda$. For such $\phi=F_P(\lambda)$ we have
\[
    \|\phi\|^2=\int_{K^v}\|\phi_{k^v}\|^2dk^v,
\]
where $K^v$ is the product of the components of $K$ away from $v$.

Each $\phi_{k^v}$ lies in $L^2_{\rm disc}(M(E)A_P^0\backslash M(\A))^{K_{M,v}}$, which is the Hilbert sum of the $\pi^{K_{M,v}}$ by \ref{R:clay}; correspondingly $I_P(\lambda)\cong\bigoplus_\pi I_P(\pi,\lambda)$ \cite[p.~33]{ArthurClay}. By Lemma~\ref{lem:parhecke}, $\sum_{y'}I_P(\lambda,y')$ acts on the $\pi$-component by $a_y(z)$ for a spectral point $z$, and $\sum_{y\in S}|a_y(z)-a_y(z_*)|^2\ge\delta^2$ by the first step and the choice of $S$. Summing over $\pi$ and integrating over $k^v$ gives the fibrewise inequality.
\end{proof}

\begin{theorem}\label{th:spequiv}
Let $n\ge1$, $E$ a number field and $v$ a finite place, and assume \ref{R:arthur}. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item Question~\ref{q:global} has an affirmative answer at $(E,v)$ for $\mathrm{Sp}_{2n}$, or equivalently for every realization of type $C_n$.
\item Hypotheses~\ref{hyp:ramn} and \ref{hyp:ramsp} hold for $n$.
\end{enumerate}
The implication from (a) to Hypothesis~\ref{hyp:ramn} does not use \ref{R:arthur}. Hypothesis~\ref{hyp:ramsp} for $n$ and Hypothesis~\ref{hyp:ramn} for $n$ both follow from the generalized Ramanujan conjecture at $v$ for cuspidal representations of $\GL_N(\A_E)$, $N\le2n+1$, unramified there up to a unitary twist.
\end{theorem}

\begin{proof}
(b)$\Rightarrow$(a) is Theorem~\ref{th:spconverse}, together with Lemma~\ref{lem:realind} for the equivalence of the two forms of (a). Assume (a). Removing the first node of the diagram $C_n$ leaves $C_{n-1}$, so Proposition~\ref{prop:levidescent} gives (a) for $\mathrm{Sp}_{2m}$, $1\le m\le n$. For $n\ge2$ the nodes $1,\ldots,n-1$ form a subdiagram of type $A_{n-1}$, and Corollary~\ref{cor:subdiagram} gives Hypothesis~\ref{hyp:ramn} for $n$; for $n=1$ it is automatic.

For Hypothesis~\ref{hyp:ramsp}, let $\pi$ be as there, for some $m\le n$. A nonzero $\mathrm{Sp}_{2m}(\OO)$-fixed vector of $\pi$, which exists by the tensor product structure in \ref{R:arthur}, is an exact eigenvector of the $R(T_x)$ with character $a(z_\pi)$, so $z_\pi\in\Sigma_{C_m}(E,v)$ and $z_\pi$ has Arthur form. By Lemma~\ref{lem:spstrings} the absolute values of the eigenvalues of $t_{z_\pi}$ on the standard space lie in $b^\Z$.

By \ref{R:hll} these eigenvalues are the $\gamma_{i,j}b^{b_i-1-2l}$, $0\le l<b_i$, or their inverses, so $|\gamma_{i,j}|\in b^\Z$. The representation $\mu_i$ is cuspidal, self-dual, hence with central character of order dividing two and so unitary, and unramified at $v$ by \ref{R:hll}. For $N_i=1$ the character is already unitary. For $N_i\ge2$, \ref{R:lrs} gives $|\log_q|\gamma_{i,j}||<\frac12$, i.e.\ $|\gamma_{i,j}|\in(b^{-1},b)\cap b^\Z=\{1\}$.

For the last assertion, the $\mu_i$ in Hypothesis~\ref{hyp:ramsp} are cuspidal with unitary central character, unramified at $v$ by \ref{R:hll}, and of rank $N_i\le2m+1\le2n+1$.
\end{proof}

\begin{remark}[Scope and status]\label{rem:spscope}
Arthur's survey notes a historical caveat about stabilization of the twisted trace formula \cite[p.~1]{ArthurTIFR}. Its global discussion on p.~5 uses a hypothetical Langlands group. We impose \ref{R:arthur} in the cuspidal formulation above, with compatibility at the specified finite place. Atobe, Gan, Ichino, Kaletha, M\'inguez and Shin describe the remaining dependence on the twisted weighted fundamental lemma in their version of the classification \cite[abstract, p.~5 and \S0.4, p.~15]{AGIKMS}.

Theorems~\ref{th:spconverse} and~\ref{th:spequiv} are conditional on \ref{R:arthur}. The forward implication in Theorem~\ref{th:spequiv} to Hypothesis~\ref{hyp:ramsp} uses \ref{R:arthur}, \ref{R:hll} and \ref{R:lrs}. The implication to Hypothesis~\ref{hyp:ramn} uses Levi descent alone together with the type $A$ result.

The general linear Levi ranks are at most $n$, whereas the self-dual constituents can have degree up to $2n+1$. This packet comparison is limited to the symplectic groups. For instance the split odd special orthogonal group in \cite{HLL} is adjoint of type $B_n$, whereas the Chevalley group for this diagram is the spin group.
\end{remark}

\section{Marked lattices and formal neighbourhoods}

\subsection{Two linked flags and their successive equations}\label{sec:zip}

\sectionopening{In this subsection, we replace the separate local models of Section~\ref{sec:localfamily} by a pair of flags whose successive equations will define a common projective locus.}

The degree argument needs a simultaneous ambient space. The finite chart construction of Sections~\ref{sec:localfamily}--\ref{sec:transmember} has the required restrictions and tangent directions at rational chambers, but uses different smooth spaces at different sites. For a common ambient space we use both simple-root moves and linear lattice inclusions in mixed characteristic.

A difficulty with the latter is that an embedding of the reduced parameter space need not give forms which detect ordinary first-order deformations. We begin with the linear algebra responsible for the dimension estimates. The successive equations, the use of two Frobenius powers with product $Q$ each divisible by $p^2$, and the marked matrix construction follow the strategy of the authors credited in Section~\ref{sec:question}.

Theorem~\ref{apj:rules} specifies the systems on galleries which this approach must ultimately supply. We establish the linear and local results below without assuming that theorem's hypotheses on sections.

\subsubsection{Links and a finite filtration}

\sectionopening{Here we construct the filtration that measures the relative position of the two flags attached to the matrices of Section~\ref{sec:display}.}

Let $Q=p^f$, $f\ge4$, and $k=\overline{\F}_p$. In this construction $N$ denotes the linear rank and $m$ a positive integer, both unrelated to the final moment parameter. Fix
\[
      1\le t=|T|\le m,\qquad N\ge 2m^2+m+3,\qquad
      T\subset\{1,\ldots,N\},\qquad q_0'=p^2,\quad q_1'=p^{f-2}.
\]
Write $C_0$ for the coordinate space on $T$ in a vector space of dimension $N$, $C_1$ for its coordinate complement, $E$ for projection onto $C_0$ and $P=1-E$. Write $\bar l=1-l$ for the other index, and $q_l'$ as above so $q_l'q_{\bar l}'=Q$. On matrices $[q]$ in a superscript means entrywise $q$th powers, and on subspaces it means the span of the powered vectors. Over every field, perfect or not, this operation preserves ranks, intersections and dimensions, since minors are raised to the same power.

An ordered pair $(X,Y)$ of matrices is linked at $l$ if $X$ preserves $C_l$, $Y$ preserves $C_{\bar l}$ and the diagonal blocks of $Y$ are those of $X$ raised to $[q_l']$. Equivalently, for the projections $P_l$ onto $C_l$,
\begin{equation}\label{eq:link}
            P_{\bar l}XP_l=0,\qquad P_l Y=X^{[q_l']}P_l,\qquad
             YP_{\bar l}=P_{\bar l} X^{[q_l']} .
\end{equation}
The first equation is $XC_l\subseteq C_l$; evaluating the other two on both summands gives $YC_{\bar l}\subseteq C_{\bar l}$ and the two diagonal blocks. The first equation is needed over nonreduced rings: over $k[\epsilon]/(\epsilon^2)$, for a matrix unit $e_{ab}$ from $C_l$ to $C_{\bar l}$, the pair $X=1+\epsilon e_{ab}$, $Y=1$ satisfies the last two equations since $X^{[q_l']}=1$, but $P_{\bar l}XP_l=\epsilon e_{ab}\ne0$.

A change of the pair $x=(x_0,x_1)$ of invertible matrices to $y$ is given by
\begin{equation}\label{eq:zipchange}
             y_l\Phi_l=h_l x_l,\qquad
             (h_l,\Phi_{\bar l})\ \text{invertibly linked at }l.
\end{equation}

Use the character
\[
                      \chi(h)=\prod_l\det(h_l\mid k^N/C_l).
\]
This makes sense over any $k$-algebra via the coordinate summands. Over fields extending $k$, with $*$ the empty binary word, set
\begin{equation}\label{eq:ziprec}
 \begin{aligned}
          A_l(*)&=0,& J_l(s)&=x_l A_l(s),\\
          A_{\bar l}(0s)&=(P_{\bar l}J_l(s))^{[q_l']},&
          A_{\bar l}(1s)&=C_{\bar l}\oplus
                                 (J_l(s)\cap C_l)^{[q_l']} .
 \end{aligned}
\end{equation}
Each list $A_l,J_l$ is nested for the lexicographic order in which an initial segment precedes its extensions: the zero successor lies in every one successor, both operations are monotone, and $A_l(*)=0$. Under \eqref{eq:zipchange}, $A_l\mapsto\Phi_lA_l$ and $J_l\mapsto h_lJ_l$: for $0s$ by the quotient block of $h_l$, for $1s$ by its restriction to $C_l$ and $C_{\bar l}\subseteq A_{\bar l}(1s)$.

Use block diagonal changes to put both flags $J_l(s)\cap C_l$ and $P_{\bar l}J_l(s)$ into initial segments of their respective coordinate blocks. Then all $A_l(s)$ are coordinate spaces by \eqref{eq:ziprec}. A further shear in $h_l$ from $C_{\bar l}$ to $C_l$, with $\Phi_{\bar l}=1$, makes $J_l(s)$ itself the sum of the two coordinate segments for every $s$.

Indeed lift each basis vector of the projection at the first stage of the flag where it occurs and remove the $C_l$-component of the lift by the shear; the lifts remain valid at later stages. The dimensions of these segments (equivalently, the coordinate subsets) form the pattern; they are independent of choices since restriction and projection flags transform by invertibles. We use coordinates adapted to the two segments also before the final shear.

A single finite set of word classes, with maps $s\mapsto0s,1s$, replaces the words for all pairs at once: in adapted coordinates, for fixed $x$, the pair of coordinate subsets of $(A_0(s),A_1(s))$ determines both successor pairs. Extend these transitions arbitrarily to pairs not attained; a finite set has finitely many self-maps.

Identify words if they give the same composite transformation for every choice of the two maps, composing by the new map on the left at each step. This is a finite equivalence and is respected by both successors. It implies equality of the subsets in every adapted pair of flags. Denote the finite set of word classes by $\mathcal S$ and use any representative word for a class. When ordering nested flags retain the order of the chosen representatives.

For subspaces of one vector space set
\[
        \operatorname{rel}(A,B)=\dim A-\dim(A\cap B).
\]
Let $\mathfrak p_l$ be the space of endomorphisms preserving $C_l$, and $\mathfrak f_l$ those preserving every $J_l(s)$. Put
\begin{equation}\label{eq:ziplength}
      \ell_*(x)=\sum_l\operatorname{rel}(\mathfrak f_l,\mathfrak p_l),
             \qquad 0\le\ell_*(x)\le d_*=2t(N-t).
\end{equation}
This is invariant under changes. Using the matrix units $E_{ab}$ in split coordinates,
\[
 \operatorname{rel}(\mathfrak f_l,\mathfrak p_l)
   =\#\{(a,b):\ a\notin C_l,\ b\in C_l,\ \forall s\ (b\in J_l(s)\Rightarrow a\in J_l(s))\},
\]
where an index lies in a space if its coordinate vector does.

\begin{lemma}\label{lem:ziprel}
Suppose $\mathfrak e_l\subset\mathfrak p_l$ and $\mathfrak a_l$ are linear subspaces of the endomorphism space, with the following implication for each link at $l$,
\[
          X\in\mathfrak e_l\quad\Longrightarrow\quad
                   x_{\bar l}Y x_{\bar l}^{-1}\in\mathfrak a_{\bar l}.
\]
Then $\ell_*(x)\le\sum_l\operatorname{rel}(\mathfrak a_l,\mathfrak e_l)$.
\end{lemma}
\begin{proof}
Under \eqref{eq:zipchange} conjugate both subspaces on side $l$ by $h_l$; the hypothesis persists since conjugating a link by $(h_l,\Phi_{\bar l})$ gives a link. So we may use split coordinates. The stabilizer algebra of all $A_{\bar l}(s)$ preserves $C_{\bar l}=A_{\bar l}(1*)$. Its part strictly off the two diagonal blocks is linked to zero as the second entry of a link.

The allowed diagonal blocks are exactly those preserving the two coordinate flags of \eqref{eq:ziprec}. Their allowed matrix units are exactly the entrywise powers of the diagonal-block units in $\mathfrak f_l\cap\mathfrak p_l$, which preserve the two segment flags. Hence the image of $\mathfrak f_{\bar l}$ modulo $\mathfrak a_{\bar l}$ is spanned by the values of the semilinear map sending $X\in\mathfrak f_l\cap\mathfrak p_l$ to the conjugate by $x_{\bar l}$ of its entrywise powered diagonal blocks, with all other entries zero.

In the quotient this map kills $\mathfrak f_l\cap\mathfrak e_l$ by the hypothesis. A semilinear image is spanned by the images of a basis. Hence
\[
 \operatorname{rel}(\mathfrak f_{\bar l},\mathfrak a_{\bar l})
        +\operatorname{rel}(\mathfrak f_l,\mathfrak p_l)
     \le\operatorname{rel}(\mathfrak f_l,\mathfrak e_l)
     \le\operatorname{rel}(\mathfrak f_l,\mathfrak a_l)
                       +\operatorname{rel}(\mathfrak a_l,\mathfrak e_l).
\]
The second inequality follows by projecting $\mathfrak f_l$ modulo $\mathfrak a_l$ and the kernel modulo $\mathfrak e_l$. Sum over $l$.
\end{proof}

\subsubsection{Length under specialization}

\sectionopening{Here we prove that the length used in the lattice bounds of Section~\ref{sec:display} drops strictly when the prescribed incidence pattern specializes to a different one.}

Fix a pattern of coordinate spaces $A_l^*(s),J_l^*(s)$ arising from the construction. Suppose a new pair $x$ over a field satisfies, for all $l,s$,
\begin{equation}\label{eq:zipbound}
         J_l^*(s)\cap C_l\ \subseteq\ x_l A_l^*(s)\
                               \subseteq\ J_l^*(s)+C_l .
\end{equation}
These are closed conditions in the entries of $x_l,x_l^{-1}$. Let $\Delta_l(s)$ be the minor of $x_l$ on $J_l^*(s)\times A_l^*(s)$, each in one fixed order; the empty minor is $1$.

\begin{lemma}\label{lem:zipdrop}
If every indicated minor is nonzero then the flags $J_l(s)\cap C_l$ and $P_{\bar l}J_l(s)$ are the prescribed segments in \eqref{eq:zipbound}, and $A_l(s)=A_l^*(s)$ for every $s\in\mathcal S$. If a minor vanishes then $\ell_*(x)$ is strictly smaller than the length of the prescribed pattern.
\end{lemma}
\begin{proof}
Fix a leg, write $J_s=J_l^*(s)$, $C=C_l$, and let $B_s'$ be the middle space in \eqref{eq:zipbound}. Projection of $B_s'$ onto the coordinates $J_s$ is an isomorphism iff $B_s'\cap C=J_s\cap C$: it is the identity on $J_s\cap C$, and the image modulo $C$ lies in the projection of $J_s$, with equal dimension iff equality holds. If $B_s'\cap C\supsetneq J_s\cap C$, subtracting the part in $J_s\cap C$ gives a nonzero vector with zero projection. Induction along \eqref{eq:ziprec} gives the first assertion.

Let $\mathfrak a_l$ preserve all $B_s'$ and $\mathfrak e_l$ preserve all outer spaces of \eqref{eq:zipbound}; then $\mathfrak e_l\subseteq\mathfrak p_l$ by the empty word. For $X\in\mathfrak e_l$ a linked $Y$ preserves both successors of $A_l^*(s)$, by the two cut flags and \eqref{eq:link}, hence every $A_{\bar l}^*$. So Lemma~\ref{lem:ziprel} applies, and we bound its right side.

Order the coordinates with $C$ first, keeping the segment orders, so the outer flags are initial segments. An upper triangular change makes the middle flag a coordinate flag, with sets $B_s$: take a basis adapted to the successive distinct spaces of the middle flag, with pivot the last nonzero coordinate, and eliminate earlier pivots from each new vector in decreasing order of pivot index; placing each vector at its pivot column and filling unused columns by coordinate vectors gives an invertible upper triangular matrix. It preserves the outer flags, hence the relative dimension in question. We have
\[
           J_s\cap C\subset B_s\subset J_s\cup C,\qquad
                       |B_s|=|J_s| .
\]
If a minor vanishes, then $B_s'\cap C\supsetneq J_s\cap C$ for some leg and some $s$, so $B_s\ne J_s$.

Count $\operatorname{rel}(\mathfrak a_l,\mathfrak e_l)$ by the matrix units $(a,b)$ forbidden by $\mathfrak e_l$ but satisfying
\[
                        b\in B_s\ \Longrightarrow\ a\in B_s
                                      \quad\text{for every }s.
\]
Units from $C$ to its complement are forbidden, those in the reverse direction and diagonal units are not. First replace the consequent by $a\in J_s$. For fixed $b$ occurring in the flag $B_s$, by nesting only its earliest occurrence matters; this removes some first indices in $C$ and adds equally many outside $C$.

If $b\in C$ all added units count, and if $b\notin C$ none of the removed ones counted. If $b$ is ever in $B_s\setminus J_s$ then this is true at its earliest occurrence, and $b\in C$. The removed index $b$ itself did not count, so there is a strict increase. Columns never occurring have no constraint.

Next replace the antecedent by $b\in J_s$. For fixed $a$ take the last stage with $a\notin J_s$, if any; there the allowed columns change from the complement of $B_s$ to that of $J_s$, removing columns outside $C$ and adding equally many in $C$. If $a\notin C$ all added units count; if $a\in C$ no removed unit counted. So the count does not decrease.

The final count with $J_s$ on both sides is the summand for the prescribed pattern in \eqref{eq:ziplength}. Indeed within either block, preservation of the whole $J_s$ flag implies preservation of both segment flags, and the only forbidden direction between blocks is from $C$ to its complement. A lost minor gave a strict increase in the first step for some column. Summing and using Lemma~\ref{lem:ziprel} proves the strict drop.
\end{proof}

\subsubsection{Determinant characters}

\sectionopening{Here we compute the determinant characters that determine the powers of the canonical line in Section~\ref{sec:drad}.}

Join each vertex $(l,s)$ to $(\bar l,0s)$ and $(\bar l,1s)$, and by $q_l'-2$ additional edges to $(\bar l,*)$. This finite directed graph, of outdegree $q_l'$ at $(l,s)$, is strongly connected (reset to $*$, then follow any word). There are integers $m_l(s)>0$ with
\[
      q_l'm_l(s)=\sum_{(\bar l,s')\to(l,s)}m_{\bar l}(s')\qquad\text{(edges with multiplicity)}.
\]
Indeed $\operatorname{diag}(\text{outdegree})-\text{adjacency}$ annihilates $(1,\ldots,1)^{\mathsf t}$, hence has a nonzero integral left null vector $m$. For $|m|$ the balance equations become inequalities $\le$ whose sums are equal, hence equalities; positivity propagates along the graph.

Since every edge changes leg, the total
\[
                        W_*=q_l'\sum_{s\in\mathcal S}m_l(s)
\]
is independent of $l$. In coordinates adapted to the two segment flags put
\[
                      H(x)=\prod_{l,s}\Delta_l(s)^{q_l'm_l(s)} .
\]
For a change \eqref{eq:zipchange} between adapted coordinates we claim
\begin{equation}\label{eq:zipH}
                           \chi(h)^{W_*}H(y)=H(x).
\end{equation}
Indeed let $b_l(s)=\det(\Phi_l\mid A_l^*(s))$, and let $d_l(s)$ be the product of the determinants of $h_l$ on the intersection segment and on the projection segment in the quotient; these are defined since the segment coordinates are the same for both pairs. The determinant in \eqref{eq:zipbound}, using a basis for the intersection followed by lifts of a basis of the projection, gives
\[
                  \Delta_l(s;y)b_l(s)=d_l(s)\Delta_l(s;x).
\]
Indeed any change of the lifts adds only terms in $C_l$ and has no effect on the determinant evaluated in these coordinates once the intersection has been placed first. The linked diagonal blocks give
\[
        b_{\bar l}(0s)b_{\bar l}(1s)
            =\big(d_l(s)\det(h_l\mid k^N/C_l)\big)^{q_l'} .
\]
Multiply these identities with exponents $m_l(s)$ and use $b_l(*)=1$ on the extra edges. The balance equations give $\prod b_l(s)^{q_l'm_l(s)}$ on the left of the second product, and the factors $d_l(s)$ cancel with the first product. This is \eqref{eq:zipH}. It defines $H$ in all coordinates by transport, independently of the adaptation, and $H$ is nonzero for the actual pattern of every pair.

For $0\le n\le d_*$ define on field points with $\ell_*(x)\le n$ the rule
\[
 x\longmapsto\begin{cases}H(x),&\ell_*(x)=n,\\0,&\ell_*(x)<n.\end{cases}
\] It commutes with field extension. For a pair of invertible matrices over a valuation ring, $\ell_*(\text{residue})\le\ell_*(\text{generic})$, and if $\ell_*(\text{generic})\le n$ the value of the rule lies in the valuation ring and reduces to its value at the residue field.

Indeed adapt the two flags in each block over the fraction field by integral invertibles. Refine a flag to a complete one, divide a vector on its first line by a coordinate of least valuation, complete the resulting unimodular vector to a basis by a unit pivot, and continue in the quotient. Use these changes with the powered diagonal changes on the other leg.

They have unit character, and \eqref{eq:zipbound} for the generic pattern holds after reduction. If some minor vanishes, the length drops by Lemma~\ref{lem:zipdrop} and $H$ specializes to $0$; otherwise the pattern is unchanged and $H$ specializes to $H$ of the residue pair.

\subsubsection{Passing from field values to regular functions}\label{sec:zipdesc}

\sectionopening{Here we show how to raise the determinant functions to suitable powers so that they define regular equations for the support in Section~\ref{sec:drad}.}

Since ordinary first derivatives matter later, we give the descent argument; the powers taken here give the equations of the support.

\begin{lemma}\label{lem:zipdesc}
Let $R$ be a noetherian $k$-algebra and $\xi\mapsto\theta(\xi)\in K$ a rule on field-valued points $\xi:R\to K$, compatible with field extensions. Assume that for every map $R\to V$ to a valuation ring over $k$, the value at the generic point lies in $V$ and reduces to the value at the residue point. Then there are $a\ge0$ and $b\in R$ with $\theta(\xi)^{p^a}=\xi(b)$ for all $\xi$.
\end{lemma}
\begin{proof}
Pass to the reduction and argue by noetherian induction, the empty case being immediate. If $V(I)$ and $V(J)$ are proper closed subsets covering the spectrum, lift the two representatives for a common exponent to $b_I,b_J\in R$. Agreement at all field-valued points of the intersection gives $b_I-b_J\in\sqrt{I+J}$. A further common $p$-power makes the lifts agree modulo $I+J$, so they glue modulo $I\cap J=0$.

Suppose $R$ is a domain and let $c\in\operatorname{Frac}R$ be the generic value. By Lemma~\ref{lem:faithful}, $c$ is integral over $R$. Clearing denominators of finite module generators gives $0\ne h\in R$ with $hR[c]\subset R$. By induction some $b\in R$ represents the $p^a$-th power of the assignment on $V(h)$. For each prime of $R[c]$ containing $h$, dominate the localization by a valuation ring as in the same lemma. Specialization to its residue field gives
\[
                             c^{p^a}-b\in\sqrt{hR[c]}
\]
for the chosen exponent $a$, by checking at all these primes.

For some $r\ge0$ we have $c^{p^{a+r}}-b^{p^r}\in hR[c]\subset R$. Thus $c^{p^{a+r}}\in R$. Specializing in valuation rings dominating $R_{\mathfrak p}$ for each prime $\mathfrak p$ proves the claim at every residue field, hence at every field-valued point by compatibility.
\end{proof}

Apply the lemma first on the two general linear groups with $n=d_*$ and then successively on the zero schemes of the functions obtained, with $n=d_*-1,\ldots,0$. Lift each resulting function from its zero scheme to the coordinate ring of the original affine space of pairs of invertibles. This constructs regular functions $H_j$ and positive integers $\omega_j=W_*p^{a_j}$ for $0\le j\le d_*$, with the following properties on field points.
\begin{align}
      H_i(x)=0\quad(i<j)
              &\quad\Longleftrightarrow\quad\ell_*(x)\le d_*-j ,
                  &&0\le j\le d_*+1,\label{eq:zipzero}\\
       \chi(h)^{\omega_j}H_j(y)&=H_j(x)
                  &&\text{if }\ell_*(x)\le d_*-j,\quad j\le d_* .\label{eq:zipis}
\end{align}
Indeed $H\ne0$ on the actual pattern makes the vanishing criterion exact at each step; for $j=d_*+1$, \eqref{eq:zipzero} says there is no common zero.

We need congruences of regular functions on arbitrary rings. For any positive integer $L'$ impose $H_i(x)^{L'}=0$ for $i<j$ in the universal algebra of \eqref{eq:zipchange}, using matrix entries and inverses with all the polynomial equations of \eqref{eq:zipchange} and \eqref{eq:link}, in particular $P_{\bar l}h_lP_l=0$ before taking powers. The difference in \eqref{eq:zipis} vanishes at every prime by \eqref{eq:zipzero}, hence is nilpotent, and after a single $p$-power the equality holds in that universal algebra. This does not identify a nonreduced zero scheme with its field points.

\subsubsection{The return of the two flags}

\sectionopening{Here we relate the length bound for the two flags to the return map used for the marked lattices of Section~\ref{sec:display}.}

The small length used below is
\[
                     r_*=2m^2+2,\qquad c_*=d_*-r_*>0 .
\]
Then $r_*<N-t$, as $N-t\ge2m^2+3$. Call a pair short if $\ell_*(x)\le r_*$. For any pair of invertibles put
\[
                        Z_*= (x_1^{-1})^{[q_1']} P x_0^{-1}.
\]

\begin{lemma}\label{lem:zipturn}
On a short field point, for every $b\ge0$,
\begin{equation}\label{eq:zipturn}
                    E Z_*^{[Q^b]}\cdots Z_*^{[Q]} Z_* E=0 ,
\end{equation}
where for $b=0$ the middle product is just $Z_*$. This holds also on a reduced ring on which every field point is short.
\end{lemma}
\begin{proof}
Starting from $0$ on leg zero, apply alternately the zero successor there and the one successor on leg one. The two-step operation on leg zero is monotone, so the iteration stabilizes; write $A_l$, $J_l=x_lA_l$ for the limit stages. Thus
\[
            A_1=(P J_0)^{[q_0']},\qquad
            A_0=C_0\oplus(J_1\cap C_1)^{[q_1']} .
\]
Put $h'=t-\dim(J_0\cap C_0)$ and $a=\dim PJ_0$, so $\dim J_1=a$ and $\dim(J_1\cap C_1)=a-h'$. At a given stage the contribution to $\ell_*(x)$ on its leg is at least $\dim P_{\bar l}J_l\cdot\operatorname{codim}_{C_l}(J_l\cap C_l)$: in split coordinates, for a first index $i$ in the projected segment and a second index $j\in C_l$ outside the intersection segment, by nesting $j$ occurs at a stage only if $i$ does. Thus
\[
                \ell_*(x)\ge ah'+h'(N-t-a+h')=h'(N-t+h').
\]
Since $\ell_*(x)\le r_*<N-t$, this forces $h'=0$. Hence $C_0\subset J_0$ and $P J_0=J_0\cap C_1$. From the two stage formulas,
\[
            Z_*J_0\subset A_1^{[q_1']}=(J_0\cap C_1)^{[Q]} .
\]
Iterating its powered copies starting at $C_0$ proves \eqref{eq:zipturn}. Checking at all primes gives the last assertion.
\end{proof}

\subsection{Marked matrix pairs and rational lattice bounds}\label{sec:display}

\sectionopening{In this subsection, we apply the length calculation of Section~\ref{sec:zip} to bound a pair of marked lattices in terms of a rational lattice.}

We state the problem of constructing forms on linear inclusions. The determinant conditions refer to $\GL_N$, with $N$ much larger than the rank of a Chevalley representation, over the unramified coefficient field of the application.

\subsubsection{The required conditions on pairs}

\sectionopening{Here we specify the two inclusions and the change of basis law required of the functions constructed in Section~\ref{sec:dpairs}.}

Put $\kappa=\F_Q$, $O_0=W(\kappa)$, $F_0=O_0[1/p]$, $K_0=W(k)[1/p]$ as in Section~\ref{sec:truncation}, and $\Lambda_0=W(k)^N$. Write $\rho:W(S)\to S$ for the first Witt coordinate and $\sigma$ for the digitwise $Q$th power. For $I\subset S$ an ideal let $W(I)$ denote the kernel of reduction to $W(S/I)$. Take a subgroup $\Gamma'\subset\SL_N(F_0)$ with finitely many orbits on rational $O_0$-lattices of each fixed determinant valuation, and suppose
\begin{equation}\label{eq:displaysep}
          p^4 J\subset\delta J,\quad \delta\in\Gamma'
                       \quad\Longrightarrow\quad\delta=1
\end{equation}
for every rational lattice $J$. These are among the conclusions of Proposition~\ref{prop:paired} with depth four. With the notation of Section~\ref{sec:zip} set
\[
                       D=pE+P,\qquad D'=E+pP .
\]
Thus $DD'=p$, scalars denoting scalar matrices.

Let $S$ be a $k$-algebra complete and separated for $I$ (the discrete case $I=0$ is included). A marked pair $x$ consists of the data
\[
    L=A D A',\qquad R=B D B',\qquad
   \gamma\in\GL_N(F_0),\qquad G\in M_N(W(S)),\qquad i\ge0,
\]
where $A,A',B,B'$ are invertible over $W(S)$ and $i$ is an integer. Require, modulo $W(I)$,
\begin{equation}\label{eq:dpair}
                \sigma(GL)=GR,\qquad
                \det G=p^i u,\qquad GL H=P_0
\end{equation}
with $u$ a unit, $H$ integral, and fixed integral matrices $P_0,P'_0$ over $O_0$ satisfying exactly
\[
                       P_0P'_0=p,\qquad \det P_0\mid p^m .
\]
Here the last matrices need only exist for each datum.

A comparison from $x$ to $y$ consists of integral invertibles $b,l$ with
\begin{equation}\label{eq:dcompare}
     bL_x=L_y l,\qquad bR_x=R_y\sigma(l),\qquad
           \gamma_y G_y b=\delta\gamma_x G_x\quad(\delta\in\Gamma').
\end{equation}
Only the last equation is taken after passing to $S/\sqrt I$ and clearing rational denominators. Put
\[
        \alpha=\det\rho(A_y^{-1} b A_x)_{T,T},\qquad
        \beta=\det\rho(B_y^{-1} b B_x)_{T,T},\qquad
        v(x)=p^i\det\gamma .
\]
The two minors are units: after $\rho$, the two squares identify the images of the corresponding inclusions (as summands over $S$), so the base changes preserve the $P$-block and are invertible on it and on the quotient.

We seek a finite system of functions $s_j$ of a common positive even degree $d_0$ on these data. They must be natural for maps of these algebras carrying one ideal into the other, acting on all matrix entries and preserving the rational and integer indices. They must satisfy
\begin{equation}\label{eq:dpaircov}
                      \beta^{d_0}s_j(x)=\alpha^{p^2 d_0}s_j(y)
\end{equation}
for all comparisons. On $k$-points we require: no common zero, and $[s_j(x)]_j=[s_j(y)]_j$ projectively with $\operatorname{ord}_pv(x)=\operatorname{ord}_pv(y)$ implies a comparison from $x$ to $y$. For $S=k[\epsilon]/(\epsilon^2)$, $I=(\epsilon)$, projective stationarity of the system must imply
\begin{equation}\label{eq:dpairtangent}
            R_1\ker R_0=0,\qquad \rho(R)=R_0+\epsilon R_1 .
\end{equation}
Here stationarity means: writing $s_j=s_j^{(0)}+\epsilon s_j^{(1)}$, one has $s_j^{(1)}=\lambda s_j^{(0)}$ for all $j$ with one $\lambda\in k$. The definitions allow different splittings $A,A',B,B'$ and $p$-torsion in $W(S)$.

\subsubsection{Pairs of Witt matrices and marked displays}

\sectionopening{Here we associate to two semilinear maps with composite Frobenius the linked flags of Section~\ref{sec:zip} and describe the marking by rational Witt matrices.}

Let $\phi_l$ be digitwise $q_l'$-power on Witt vectors, so $\phi_{\bar l}\phi_l=\sigma$. These are the maps from leg $l$ to the other leg. If using structural embeddings of $O_0$ on both legs, use the original one on leg zero and the $p^2$-power twist on leg one. For a Witt vector $z$ with $\rho(z)=0$ the divided expression $\phi_l(z)/p$ will always mean the vector with entries
\begin{equation}\label{eq:ddiv}
                            z_{j+1}^{q_l'/p}\qquad(j\ge0).
\end{equation}
By \eqref{eq:wittshift}, $p\cdot(\phi_l(z)/p)=\phi_l(z)$ and $\phi_l(pz')/p=\phi_l(z')$. Since $q_l'/p\ge p$, the divided expression is unchanged when the digits of the argument change by elements of a square-zero ideal. The Witt operations preserve truncations by the ghost recursion; in particular $W(J)^2=0$ for a square-zero ideal $J$, since every monomial of the product polynomials involves both arguments (setting either to zero gives zero).

Over $S$ consider a pair $(V,U)$ of invertible Witt matrices, on legs zero and one respectively. A gauge consists of two such matrices $h_l$ with $\rho(h_l)$ preserving $C_l$. Define
\begin{align}
    \Psi_0(h_0)&=D\phi_0(h_0)D^{-1},&
    \Psi_1(h_1)&=D^{-1}\phi_1(h_1)D ,\label{eq:psigauge}\\
    U'&=h_1 U\Psi_0(h_0)^{-1},&
    V'&=h_0 V\Psi_1(h_1)^{-1} .\label{eq:changegauge}
\end{align}
Divisions on off-diagonal blocks use \eqref{eq:ddiv}, the residue block in question being zero. The formulas are multiplicative in the gauges. Such identities are checked over the universal ring of all digits with the forbidden residue blocks set to zero and residue determinants inverted: it is a domain, and over the Witt ring of its perfect closure $p$ is regular and the formula is conjugation after inverting $p$; equality descends digit by digit and specializes to every ring. In particular inverses give inverses. By inspection of the blocks, $(\rho h_l,\rho\Psi_l(h_l))$ is linked at $l$.

Put
\begin{equation}\label{eq:mslope}
        M=V D'\phi_1(U)D,\qquad Z'= \phi_1(U)^{-1}D V^{-1}.
\end{equation}
Then $Z'M=pD$, and $p^2 M^{-1}=D'Z'$ is an integral expression, with the same universal interpretation. Under the change we have $M'=h_0 M\sigma(h_0)^{-1}$ by cancellation in the conjugation formulas. Over a finite type $k$-algebra a marking is a choice at each closed point of a matrix $g\in\GL_N(K_0)$ of determinant valuation zero with
\begin{equation}\label{eq:dmark}
                           p\sigma(g)=g M ,
\end{equation}
such that for one common $n\ge0$ the values of $p^n g$ are given by an integral Witt matrix over the algebra. Thus \eqref{eq:dmark} and the marking live on closed points, while the matrix pair is given over the full algebra. A gauge acts by $g\mapsto gh_0^{-1}$ on closed points, commuting with left multiplication by $\Gamma'$.

A marked display in what follows is a matrix pair with such a marking, short at every closed point in the sense of the residue pair $(x_0,x_1)=(\rho V,\rho U)$ of Section~\ref{sec:zip}.

Write
\[
 r_l=\det(\rho h_l)_{T,T},\qquad v_l=\det\rho h_l,\qquad
 a_0=\det x_0,\quad a_1=\det x_1,\qquad
 \kappa_h=(r_0/r_1)^N(v_1/v_0)^t .
\]
By \eqref{eq:changegauge} the multipliers of $a_0,a_1$ are $v_0/v_1^{q_1'}$ and $v_1/v_0^{q_0'}$. In particular, for
\[
          \mathfrak u=a_1^{q_1'-1}/a_0^{q_0'-1},\qquad
          \mathfrak r=(a_1^{q_1'}a_0)^{-N}\mathfrak u^t ,
\]
the multipliers are $(v_1/v_0)^{Q-1}$ and $(\kappa_h\chi(h)^N)^{Q-1}$ respectively, since $\chi(h)=v_0 r_1/r_0$ on residue gauges.

\begin{proposition}\label{prop:whasse}
There are $d_*+1$ regular functions $F_j$ of the residue pair and positive weights $w_j$, for $0\le j\le d_*$, with
\begin{equation}\label{eq:whasse}
               F_j(V',U')\equiv\kappa_h^{w_j}F_j(V,U)
                                \pmod{(F_i(V,U):i<j)}
\end{equation}
over arbitrary $k$-algebras. The full system has no common zero. Over fields the zero locus of the first $c_*$ equations, indexed $0\le j<c_*$, is exactly the short locus. On a reduced base there the matrix $\rho Z'$ satisfies \eqref{eq:zipturn}.
\end{proposition}
\begin{proof}
Use $H_j,\omega_j$ of \eqref{eq:zipis}. Start with $b_0=0$. Given $b_j$ take $b_{j+1}\ge b_j$ so the equality in \eqref{eq:zipis} holds after raising to $p^{b_{j+1}}$ in the universal ring with $L'=N(Q-1)p^{b_j}$ from the end of Section~\ref{sec:zipdesc}. Here and below we use this congruence on the residue matrices. Put
\[
         F_j=H_j^{N(Q-1)p^{b_{j+1}}}
                   \mathfrak r^{\omega_j p^{b_{j+1}}},\qquad
         w_j=(Q-1)\omega_j p^{b_{j+1}} .
\]
Modulo the preceding $F_i$ the required powers $H_i^{L'}$ vanish since $\mathfrak r$ is a unit. The factors of $\chi$ therefore cancel and give \eqref{eq:whasse}. The field assertions follow from \eqref{eq:zipzero} and Lemma~\ref{lem:zipturn}, using $\rho Z'=Z_*$.
\end{proof}

One may even take a single $p$-power annihilating every entry of every matrix on the left of \eqref{eq:zipturn} modulo the first $c_*$ equations. Indeed in their universal residue coordinate ring the nilradical is finitely generated, hence nilpotent. Every indicated entry for every $b$ belongs to that same ideal by the field assertion.

\subsubsection{A sufficient integral condition for shortness}

\sectionopening{Here we deduce the length bound of Section~\ref{sec:zip} from integral factorizations of the two matrices.}

\begin{lemma}\label{lem:nearwindow}
Over a perfect field extending $k$, suppose integral matrices $G_1=G_2D,H_1$ satisfy
\begin{equation}\label{eq:wnear}
               p\sigma(G_1)=G_1 M,\qquad G_1 H_1=P_0
\end{equation}
with $P_0,P'_0$ as in \eqref{eq:dpair}. Then the matrix pair is short.
\end{lemma}
\begin{proof}
In this proof write $U'=\phi_1(U)$ and put $\widetilde G=\sigma(G_2)(U')^{-1}$, $\widetilde H=U'D\sigma(H_1)$. The matrices in \eqref{eq:wnear} are invertible over the fraction field because $P_0P'_0=p$. We have
\[
 \begin{aligned}
 G_1 V&=\widetilde G D,&
        \widetilde G U'D&=\sigma(G_1),&
        \widetilde G\widetilde H&=P_0,&
        D V^{-1}H_1&=\widetilde H,\\
 H_1 P'_0 G_2&=D',&
        V^{-1}H_1P'_0\widetilde G&=D'.
 \end{aligned}
\]
Indeed cancel the final $D$ from the first equation of \eqref{eq:wnear} and use $DD'=p$ for the first identity. The second is the definition, the third follows by $\sigma(P_0)=P_0$ and the fourth by multiplying the first by the appropriate inverse. The last two follow from $H_1 P'_0=pG_1^{-1}$.

Write $A_0,B_0$ for the residues of $G_1,H_1$, and $A_1,B_1$ for the inverse $q_1'$-powers of the residues of $\widetilde G,\widetilde H$. Reducing the identities gives
\begin{equation}\label{eq:wblocks}
 \begin{aligned}
        A_1 x_1P&=A_0^{[q_0']},&
            B_1&=x_1P B_0^{[q_0']},\\
        A_0 x_0&=A_1^{[q_1']}P,&
            P x_0^{-1}B_0&= B_1^{[q_1']} .
 \end{aligned}
\end{equation}

By the two identities involving $D'$, $\operatorname{im}B_0\supseteq C_0$ and $\operatorname{im}A_1^{\mathsf t}\supseteq C_0$. Both $A_0,B_1$ have corank $\le m$: the corresponding integral determinants divide $\det P_0$, and a residue kernel of dimension $s$ forces determinant valuation $\ge s$ (lift a basis beginning with a kernel basis).

Set
\[
     \mathfrak a_l=\{X:A_l X B_l=0\},\qquad
                       \mathfrak e_l=\mathfrak a_l\cap\mathfrak p_l .
\]
For the link at leg zero $YP=P X^{[q_0']}$ by \eqref{eq:link}. Thus
\[
       A_1 x_1 Y x_1^{-1}B_1=
           A_1 x_1P X^{[q_0']} B_0^{[q_0']}=(A_0 X B_0)^{[q_0']}.
\]
For the link at leg one $PY=X^{[q_1']}P$, giving
\[
       A_0 x_0 Y x_0^{-1}B_0=
          A_1^{[q_1']} X^{[q_1']} P x_0^{-1}B_0=(A_1 X B_1)^{[q_1']}.
\]
These are the link conditions of Lemma~\ref{lem:ziprel}. For $X\in\mathfrak a_0$ the $T$-columns lie in $\ker A_0$ (as $\operatorname{im}B_0\supseteq C_0$); their vanishing gives $X\in\mathfrak p_0$ and is at most $tm$ conditions. For $X\in\mathfrak a_1$ the covectors indexed by $T$ lie in the left kernel of $B_1$ (as $\operatorname{im}A_1^{\mathsf t}\supseteq C_0$); their vanishing gives $X\in\mathfrak p_1$ and is at most $tm$ conditions. So $\operatorname{rel}(\mathfrak a_l,\mathfrak e_l)\le tm$, and Lemma~\ref{lem:ziprel} gives $\ell_*(x)\le2tm\le r_*$.
\end{proof}

\subsubsection{Lattice pairs at closed points}

\sectionopening{Here we enclose the two lattices at each closed point between rational lattices, reducing the parameter problem of Section~\ref{sec:dsheets} to finite dimensions.}

For a marked display over $k$ put
\begin{equation}\label{eq:windowlat}
        X=g V D^{-1},\qquad Y=X\phi_1(U),\qquad
          L_0=g\Lambda_0,\qquad L_1=X\Lambda_0=Y\Lambda_0 .
\end{equation}
The level of a lattice is minus its determinant valuation. Then $XD\Lambda_0=L_0$ and $YD=\sigma(g)$ by \eqref{eq:dmark}, so the levels of $L_0,L_1$ are $0,t$, and
\begin{equation}\label{eq:latsand}
                     pL_1\subset L_0,\sigma L_0\subset L_1
\end{equation}
with both intermediate lattices between the outer bounds. Conversely, for such a lattice pair lift residue bases to bases $X,Y$ of $L_1$ adapted to $L_0,\sigma L_0$ respectively, i.e.\ whose columns outside $T$ reduce to bases of $L_0/pL_1$, resp.\ $\sigma L_0/pL_1$. Then
\[
      g=\sigma^{-1}(YD),\qquad V=g^{-1}XD,\qquad
                    U=\phi_1^{-1}(X^{-1}Y)
\]
give integral invertibles $V,U$ and a marking of level zero satisfying \eqref{eq:dmark}; shortness remains to be imposed.

Gauge changes act on the bases by
\begin{equation}\label{eq:latgauge}
         X'=X\phi_1(h_1)^{-1},\qquad
         Y'=YD\sigma(h_0)^{-1}D^{-1} .
\end{equation}
This follows from \eqref{eq:psigauge}--\eqref{eq:changegauge} for the first identity and $YD=\sigma(g)$ for the second. Conversely any two adapted bases on the same lattice pair differ by unique changes of this form. Indeed a right basis change preserves the $P$-block on reduction, and conjugating it by $D^{-1}$ on the left and $D$ on the right gives exactly an integral invertible preserving the $E$-block on reduction, by the two off-diagonal divisibility conditions.

Both power maps are invertible over $k$, so shortness depends only on the lattice pair. The two right changes in \eqref{eq:latgauge} have determinants on the $T$-quotient after reduction equal to $r_1^{-q_1'}$ and $r_0^{-Q}$ respectively.

\begin{theorem}\label{thm:shortlat}
Every short marked display over $k$ admits a rational lattice $J$ of level between $t$ and $N$ with
\begin{equation}\label{eq:shortlat}
           pJ_k\subset L_0\subset L_1\subset J_k,\qquad
                   J_k=J\otimes_{O_0} W(k).
\end{equation}
\end{theorem}
\begin{proof}
We have $\sigma(g)^{-1}=D^{-1}Z'g^{-1}$. For every $j\ge1$ the matrix
\[
        D^{-1}\sigma^{j-1}(Z')\,D^{-1}\sigma^{j-2}(Z')\cdots
                                   D^{-1} Z'D'
\]
is integral, with one $Z'$ factor for each of the $j$ successive powers. Indeed expand $D^{-1}=1+(p^{-1}-1)E$ at each occurrence and $D'=E+pP$ at the end. Between successive selected projections $E$ we have a product of consecutive Frobenius translates whose compression by $E$ at both ends is divisible by $p$, by \eqref{eq:zipturn} and its Frobenius translates.

For the last selected projection use the same assertion with the terminal $E$, or the factor $p$ of the terminal $pP$. Grouping these products at their common idempotent endpoints supplies one factor of $p$ for each denominator. Thus
\[
                     gD'\Lambda_0\subseteq\sigma^j L_0
                                      \qquad(j\ge0).
\]
Since $gD'\Lambda_0\subseteq J_0:=\bigcap_{j\ge0}\sigma^j L_0\subseteq L_0$, $J_0$ is a lattice. Moreover $J_0\subseteq\sigma J_0$ with equal determinant valuation, so $\sigma J_0=J_0$.

A $\sigma$-stable lattice is rational: project onto the first coordinate, take the pivot equal to the generator $p^a$ of the fractional image ideal and repeat on the kernel in the remaining coordinates. Reduce each entry below its pivot column successively modulo the pivots of the later columns using finite sums $\sum_{i<b}p^i[u_i]$ as representatives modulo $p^b W(k)$.

The pivots are $\sigma$-fixed and the reduced entries unique by the digit expansion, so the triangular basis is unique, hence $\sigma$-fixed on a stable lattice, and its entries lie in $F_0$.

Take $J$ rational with $J_k=p^{-1}J_0$. We have $pJ_k\subset L_0$ and
\[
                    pL_1=\sigma(gD'\Lambda_0)\subset J_0 .
\]
This proves \eqref{eq:shortlat}, and the two exterior inclusions give the asserted bounds on the level.
\end{proof}

\subsection{Projective parameters for marked lattices}\label{sec:dsheets}

\sectionopening{In this subsection, we construct a projective parameter space for the lattice pairs of Section~\ref{sec:display} modulo $\Gamma'$ and give local representatives of its points.}

We first put a projective topology on the set of lattice pairs modulo $\Gamma'$, using finite root extensions, and then construct local families of actual displays. Root extensions alone lose the first-order structure relevant to \eqref{eq:dpairtangent}, so the local data are set up for a formal quotient retaining the ordinary coordinates.

\subsubsection{Flags in a rational lattice}

\sectionopening{Here we express the inclusions of Section~\ref{sec:display} in a fixed rational lattice $J$ as incidence conditions on subspaces of $J/pJ$.}

For a fixed $J$ of level $b$ in Theorem~\ref{thm:shortlat}, \eqref{eq:latsand} and \eqref{eq:shortlat} identify the two lattices with the inverse images of subspaces
\begin{equation}\label{eq:dflags}
  R_0\subset R_1\subset(J/pJ)\otimes_\kappa k,\qquad
    \dim R_0=N-b,\quad \dim R_1=N-b+t,\qquad
                      F_Q R_0\subset R_1.
\end{equation}
Here $F_Q$ is the coordinatewise $Q$th power in a rational basis; the dimensions are the increases of level over $pJ_k$, which has level $b-N$. Conversely \eqref{eq:dflags} gives the lattice conditions, since $pL_1\subseteq pJ_k$. The incidence conditions are closed in a product of Grassmannians (vanishing of the maps to the quotient bundles); give this incidence scheme its reduced structure.

For a reduced finite type $k$-algebra $B$, the root extension of exponent $a$ is $B^{1/p^a}$ in the perfection of $B$. It is finite over $B$ (monomials in roots of generators), and $\Spc B^{1/p^a}\to\Spc B$ is a homeomorphism, since $x\mapsto x^{p^a}$ is an isomorphism $B^{1/p^a}\to B$. A matrix with bounded poles in $W(B)[1/p]$ integral at every closed point becomes integral over the Witt ring of such an extension.

Indeed, after clearing $p^n$ the first $n$ digits vanish at all closed points, hence vanish ($B$ is reduced of finite type); then use \eqref{eq:wittshift} with $p^n$th roots of the remaining digits, one root exponent serving for the entire list. Likewise a matrix of fixed determinant valuation has inverse with bounded poles after such an extension, by the adjugate and the same argument for the determinant, whose first nonzero digit is a unit.

On simultaneous flag charts choose bases adapted to $R_0\subset R_1\subset(J/pJ)\otimes_\kappa k$ and to $F_Q R_0\subset R_1$. Lift the columns by multiplicative representatives in a rational basis of $J$, multiplying the columns outside $R_1$ by $p$. In each basis put the $t$ columns complementing the smaller space inside $R_1$ at the indices $T$.

This gives the adapted $X,Y$ of \eqref{eq:windowlat}, with bounded poles and inverses of bounded poles. Their columns outside $T$ span the prescribed smaller lattice modulo $pL_1$, including the last columns lifted from outside $R_1$. The formulas following \eqref{eq:latsand} give $g,V,U$ after a finite root extension: inverse Frobenius on a whole matrix requires a single such extension, and the claimed integral entries are integral at every closed point by the basis calculation.

Hence shortness is a closed condition (the first $c_*$ equations of Proposition~\ref{prop:whasse}, raised to common $p$-powers); let $X_J$ be the resulting reduced projective subvariety.

Choose one $J$ from each of the finitely many $\Gamma'$-orbits at the levels $t,\ldots,N$. Two members $X_J,X_{J'}$ can have a pair in common modulo $\Gamma'$ only through an element $\delta$ with
\[
                          pJ\subset\delta J'\subset p^{-1}J .
\]
This follows from both instances of \eqref{eq:shortlat}, over $k$ and then on rational lattices (check the entries of basis changes). Two such $\delta_1\ne\delta_2$ would give $p^2J'\subset\delta_1^{-1}\delta_2J'$, contradicting \eqref{eq:displaysep}; in particular no member has internal identifications. After alignment write $J'$ for $\delta J'$.

A common pair is now between the lattices $p(J+J')_k$ and $(J\cap J')_k$. The two descriptions by flags are obtained by taking inverse images and inclusions from subspaces of
\[
                              (J\cap J')/p(J+J').
\]
This is killed by $p$; if $p(J+J')\not\subseteq J\cap J'$ the overlap is empty. These operations use the rational structures and commute with $F_Q$, so by the flag conditions and equality of the short sets they give isomorphic reduced closed intersections; on reduced triple intersections the isomorphisms compose by uniqueness of alignment.

\subsubsection{Projective coordinates on the quotient point set}

\sectionopening{Here we construct projective coordinates on the orbit space that will underlie the formal scheme of Section~\ref{sec:dformal}.}

Write $a=N(Q-1)$ and $b'=q_0'a$. On $X_J$ take
\begin{equation}\label{eq:Plwindow}
 \begin{aligned}
       \mathcal P_J
             &=\det(R_1/R_0)^{-b'}\det(R_1/F_Q R_0)^a\\
             &=(\det R_1^\vee)^{b'-a}(\det R_0^\vee)^{Qa-b'} .
 \end{aligned}
\end{equation}
Here $\det F_Q R_0=(\det R_0)^Q$ by the transition matrices, and both exponents on the second line are positive: $b'-a=(q_0'-1)a$, $Qa-b'=(Q-q_0')a$. So $\mathcal P_J$ is very ample (Pl\"ucker embeddings, powers, Segre map); constant factors are irrelevant. On an overlap the two quotient determinants on the first line are intrinsic, since both subspaces are modified by the same inverse image and inclusion of flags; hence these comparisons satisfy the cocycle condition on reduced intersections.

A section evaluated via the $T$-columns of $X,Y$ in the two quotients changes under $X\mapsto Xu,\ Y\mapsto Yv$ by the reciprocal of the change of trivialization,
\begin{equation}\label{eq:Plchange}
                 (\det\rho(u)_{T,T})^{b'}(\det\rho(v)_{T,T})^{-a}.
\end{equation}

We show that some power of the lines $\mathcal P_J$ has a finite list of compatible sections on the members inducing the correct quotient point set. Given a section on one member, add members one by one, replacing all sections so far by common $p$-powers as needed. On the next member the prescribed sections on the reduced intersections agree on reduced multiple intersections.

For two members the difference on their scheme intersection is locally nilpotent. One $p$-power kills it on a finite trivializing cover, so the sections glue by the exact sequence in Lemma~\ref{lem:vertorder}. Iteration gives a section on the reduced union. A further $p$-power extends to the new member since $H^1$ of the twisted ideal of this union vanishes for large twists, by \eqref{eq:Plwindow} and Lemma~\ref{aph:cech} applied to the direct image of the ideal.

See also \cite[Lemma 16.1(4), pp.~42--43]{Coh} on the projective member. A zero at a prescribed closed point can be imposed in this process by adding the point to the closed union, provided the prescribed values there vanish.

Extend in this way a basis of sections of $\mathcal P_J$ for each member; these have no common zeros. For any two inequivalent closed points we can also start with a section nonzero at the first and zero at the second if both occur in that member, and impose the zero at the second on every subsequent member containing its class. Choose another section nonzero at the second point.

Raising each to a suitable $p$-power equalizes their degrees (both are powers of $p$); their $2\times2$ minor is then nonzero at the pair of points. Only finitely many such pairs of sections are needed. On each product of two members the complement of the closed equivalence graph is noetherian, and the minor opens cover it, since a nonempty relatively closed subset there has a closed point.

After passing to a finite subcover, raise to a common degree by further $p$-powers, always raising both entries in a separating pair together. Each minor becomes the corresponding power of itself, so its nonvanishing set is unchanged. Write $b_0$ for the resulting common power of the lines \eqref{eq:Plwindow}.

Denote the image with its reduced structure by $\mathscr D$. It is closed in projective space, as a finite union of projective images. The map from each member to $\mathscr D$ is finite with purely inseparable residue extensions and is injective on geometric points. Indeed projection to the extended basis for that member is defined everywhere on its own image, and the composite is a closed immersion followed by a power Frobenius in coordinates.

This composite is finite (monomial basis on standard affine opens), hence so is the map to the intermediate image. Its graph in the fibre product is closed by separatedness and the projection from the fibre product to that image is finite by base change. The remaining assertions follow also from the composite, since over any algebraically closed field extension the powers are injective and each residue extension for the composite is purely inseparable.

Thus the point topology on $\mathscr D$ is the quotient topology from the finite closed cover. Its closed points are the classes of short pairs of lattices.

\subsubsection{Uniform descent after taking powers}

\sectionopening{Here we prove that a single Frobenius power suffices to descend all the functions needed for the quotient in Section~\ref{sec:dformal}.}

\begin{lemma}\label{lem:powerdesc}
Let $A\subset B$ be a finite inclusion of noetherian rings of characteristic $p$. Suppose $b\otimes1-1\otimes b$ is nilpotent in $B\otimes_A B$ for every $b\in B$. Then $B^{p^a}\subset A$ for one integer $a\ge0$.
\end{lemma}
\begin{proof}
Use induction on closed subsets of $\Spc A$, proving the assertion for quotients of $A$ and all finite inclusions with the hypothesis. At each minimal prime of $A$ pass first to the fibre over its residue field. A common $p$-power of any finite list of module generators has $x\otimes1=1\otimes x$ there, so it is scalar. Indeed the fibre is a nonzero algebra by finiteness and Nakayama; apply to one tensor factor a linear functional with $1\mapsto1$.

The localization of $A$ at a minimal prime is a zero-dimensional noetherian local ring, so its maximal ideal is nilpotent and a further power puts the generators' powers in that localization, simultaneously for the finitely many minimal primes. By additivity of powering, $B_1=A[B^{p^e}]$ equals $A$ after localization at each minimal prime for one $e$.

The conductor $I=\operatorname{Ann}_A(B_1/A)$ avoids those primes by finiteness and is an ideal in both rings. The diagonal nilpotence hypothesis holds also for $B_1$. Indeed two maps $B_1\to K$ to an algebraically closed field agreeing on $A$ extend separately to $B$: $B\otimes_{B_1}K$ is a nonzero finite $K$-algebra by the preceding Nakayama argument, hence has a $K$-point. The extensions agree on $B_1$ by the original diagonal hypothesis. This suffices by checking the tensor ring at its primes in algebraic closures of the residue fields. The property passes to $A/I\subset B_1/I$ by quotient. Induction on the proper closed subset $V(I)$ gives a common power putting $B_1$ in $A$ modulo $I$, hence in $A$. Composing powers gives the claim.
\end{proof}

We apply this to a reduced affine open of $\mathscr D$: inside the product of the rings of its preimages in the members, take the tuples of functions agreeing at closed points with the same image. This is a finite algebra containing the base ring (the preimages cover, the base is reduced noetherian), and the diagonal hypothesis holds.

Indeed closed points of the tuple algebra lift to the product by integrality as above, and the tensor product is a finite type $k$-algebra, so vanishing at its closed points suffices by the Nullstellensatz. Thus by Lemma~\ref{lem:powerdesc} one common power makes all such tuples functions on the affine open, uniformly in all (infinitely many) Witt digits.

\subsubsection{A pair of Witt matrices over each affine neighbourhood}\label{sec:actualwindow}

\sectionopening{Here we realize the marked matrices of Section~\ref{sec:display} in families on affine neighbourhoods after adjoining finitely many roots.}

On affine $k$-schemes of finite type we compare marked displays by the gauges of \eqref{eq:changegauge} and locally constant left changes by $\Gamma'$ on the marking, the marking still being imposed only at closed points. We first arrange a family with an exact equation over a reduced parameter scheme, and later vary it in nilpotent directions.

\begin{proposition}\label{prop:dsheet}
There is a finite cover of $\mathscr D$ by affine opens $W$ with the following data.
\begin{enumerate}[label=(\roman*)]
\item For $B=\mathcal O(W)^{1/p^b}$ with some $b\ge0$ there is a marked display over $B$ whose map on closed points is the projection onto $W(k)$, a bijection. For some $n\ge0$ its marking has an integral representative $G=p^n g$ with
\begin{equation}\label{eq:sheetmark}
                              p\sigma(G)=GM
                             \qquad\text{over } W(B).
\end{equation}
Here $W(B)$ denotes the Witt ring.
\item For any marked display on an affine finite type test, the point map to $\mathscr D$ is continuous. Locally over $W$, its reduction becomes isomorphic to a pullback of the family in (i) after a finite root extension of the reduced ring. This extension of the reduction can be realized as the reduction of a finite free faithfully flat extension of the test itself.
\end{enumerate}
Call the family of (i) a sheet over $W$ (this use of the word is local to the marked displays).
\end{proposition}

\begin{proof}
Fix a closed class in $\mathscr D$. Discard the closed images of members missing this class. For every remaining member translate its rational lattice so the given class is represented by the same pair of lattices. All overlaps between these members then use the identity alignment, by uniqueness applied at the chosen pair. Choose the flag charts of \eqref{eq:dflags} at the preimages and remove the closed images of their complements.

These shrinkings are possible by finiteness and uniqueness of the preimage on each member. Take an affine neighbourhood $W$ there; its preimages in the members are affine.

Start with the local adapted bases $X_j,Y_j$ on each such preimage, $j$ numbering the finitely many members. By induction on $j$ we make the bases agree on all reduced overlaps after finite root extensions. Suppose this done on the preceding members, with resulting bases $X'_i,Y'_i$. On the reduced overlaps with the next member prescribe the right changes
\[
                        X_j^{-1}X'_i,\qquad Y_j^{-1}Y'_i .
\]
These expressions have bounded poles, and at closed points are integral invertibles preserving $C_1$ on reduction by the adapted basis condition. Hence they and their inverses become integral over a common finite root extension by the digit criterion following \eqref{eq:dflags}. The changes agree at all closed points of multiple overlaps. Take a single $p$-power of all their digit functions so they belong to the rings of the reduced overlaps.

A further common $p$-power makes these functions regular on the reduced union of the overlaps, by the two-ideal gluing argument used for \eqref{eq:Plwindow}. The bound works for all digits at once since it uses only the nilpotence exponents of the finitely many intersections.

Lift the resulting functions to the affine preimage in the new member, using zero for the forbidden first digits, and take the indicated common roots. This gives two Witt matrices since the digits can be assigned independently. Their residue determinants are nonzero at the centre. Shrink $W$ by removing the finite images of the two zero loci and passing again to an affine neighbourhood (allowed since root extensions are homeomorphisms).

Changing the two new bases by these matrices gives the prescribed agreements at closed points and preserves adaptation, completing the induction.

Clear poles of the final bases and raise their digit functions to a common $p$-power to get compatible tuples on the members over $W$. By the application of Lemma~\ref{lem:powerdesc} above, all digits descend to $W$ after one further common power. Taking roots, the matrices therefore exist over a single root extension of $\mathcal O(W)$, with bounded poles. Enlarge the root exponent once more as necessary to obtain
\[
                      g=\sigma^{-1}(YD),\qquad
             V=g^{-1}XD,\qquad U=\phi_1^{-1}(X^{-1}Y)
\]
over $B$, using the inverse and integrality criteria following \eqref{eq:dflags}. Each inverse power operation on Witt digits needs just one root exponent for the entire matrix. The entries of both matrices are integral and the determinants are units by checking at closed points. Choose $n$ clearing the poles of $g$. Since \eqref{eq:dmark} holds at all closed points, \eqref{eq:sheetmark} holds over $B$ digitwise, by reducedness.

The marked display represents the specified pair at each closed point. A finite collection of such opens suffices by quasi-compactness and checking at closed points.

Now consider any marked display over a finite type $k$-algebra $S$. Fix $n$ with $p^n g$ given by an integral matrix over $W(S)$. At all closed points $p^{n(N-1)}g^{-1}$ is integral by the cofactor formula and the determinant valuation zero. Thus every $J$ intervening in \eqref{eq:shortlat} satisfies
\[
             p^{n(N-1)}\Lambda_0\subseteq J_k
                             \subseteq p^{-n-1}\Lambda_0 .
\]
These inclusions descend to the rational lattices (check matrix entries), leaving finitely many $J$ since $|O_0/p^lO_0|<\infty$.

For a fixed such $J$ the closed points satisfying \eqref{eq:shortlat} are cut out on the reduction by closed conditions. In a basis $J_*$ of $J$ we check the entries of
\[
                     J_*^{-1}gVD^{-1},\qquad
                          p\operatorname{adj}(g)J_*
\]
for integrality, using the determinant valuation in the second condition. Clearing powers of $p$ leaves finitely many equations in the initial digits. On this reduced closed piece, adjoining finitely many roots makes $J_*^{-1}g$ and $J_*^{-1}gVD^{-1}$ integral. The column spans of their initial digits define the maps in \eqref{eq:dflags}. Indeed the ranks have the prescribed values at all closed points, so larger minors vanish identically and invertible minors give local bases.

Incidence and shortness hold by checking at closed points. Translating to the chosen member gives the point map to $\mathscr D$ on this piece, continuous since root extensions are homeomorphisms; these maps agree on overlaps, so continuity follows from the finite closed cover.

Work locally on the preimage of $W$. On each remaining piece the change sending its rational lattice to the corresponding aligned member can be fixed, since distinct changes with the same target rational lattice are excluded by \eqref{eq:displaysep}. On intersecting pieces these changes agree, since the aligned pairs are identical and the original pair has trivial stabilizer: if $\gamma'$ stabilizes a pair, then $pJ_k\subseteq L_0\subseteq\gamma' J_k$, so $\gamma'=1$ by \eqref{eq:displaysep}.

Grouping the pieces by their changes gives a finite open and closed partition; write $\delta$ for the change on each part.

On the reduced test these maps give a morphism into $W$ after finite roots. Indeed apply a common power to the finitely many coordinate functions on the closed pieces, glue them after powering as above, and take roots. The relations hold by reducedness. A further root extension lifts the morphism to $\Spc B$. If $x$ is our test and $y$ the resulting sheet representative, the gauge on closed points is given by
\[
                     h_0=g_y^{-1}\delta g_x,\qquad
                       h_1=U_y\Psi_0(h_0)U_x^{-1}
\]
by the gauge and marking formulas. As before $g_y^{-1}$ has bounded poles after roots. Thus $h_0$ is integral after a further root extension by its values on closed points. Its residue has unit determinant and the required zeros, so $\Psi_0(h_0)$ and $h_1$ are defined, and all the equations and remaining unit conditions hold over the reduced ring by closed points.

Finally the required common root extension of the reduction can always be obtained on a cover of the full test. If $S$ is generated by $s_1,\ldots,s_l$ and the common power is $q$, take
\begin{equation}\label{eq:dflat}
                S'=S[z_1,\ldots,z_l]/(z_i^q-s_i:1\le i\le l).
\end{equation}
It is free of rank $q^l$ (monomials with exponents $<q$), with reduction $(S_{\rm red})^{1/q}$. The natural map $S'\to(S_{\rm red})^{1/q}$ is surjective by perfectness of $k$, and every element of its kernel has $q$-th power in the nilradical of $S$, hence is nilpotent. No flatness of the reduced root extension is used.
\end{proof}

\subsubsection{A unique correction in ordinary coordinates}\label{sec:dmove}

\sectionopening{Here we solve the change of basis equations uniquely in the rectangular blocks that give the ordinary parameters of Section~\ref{sec:dformal}.}

Write $W_0=V$, $W_1=U$ for the two Witt matrices. Use the $d_*=2t(N-t)$ entries of the two rectangular blocks
\begin{equation}\label{eq:dmoves}
        \Hom(C_0,C_1)\oplus\Hom(C_1,C_0)
\end{equation}
as coordinates for the change we need. For $z_l$ in the $l$-th block put $L_l(z_l)=1+[z_l]$ (entrywise multiplicative lifts, zero outside the block), invertible since $[z_l]^2=0$. A move of $y$ replaces $W_l^y$ by $L_l(z_l)W_l^y$, keeping the marking; moves have nilpotent entries, so closed-point values are unchanged.

\begin{lemma}\label{lem:dcorrect}
Suppose two matrix pairs $x,y$ over $S$ agree modulo $W(I)$ with $I$ nilpotent. There is a unique gauge $h$ congruent to the identity modulo $W(I)$ and a unique tuple $z$ of \eqref{eq:dmoves} with entries in $I$ satisfying
\begin{equation}\label{eq:dcorrect}
                 h_l W_l^x\Psi_{\bar l}(h_{\bar l})^{-1}
                             =L_l(z_l) W_l^y\qquad(l=0,1).
\end{equation}
The construction is natural in the test. An isomorphism between two given marked displays on an affine finite type test is unique if it exists.
\end{lemma}

\begin{proof}
Use trial gauges $h\equiv1\bmod W(I)$ and form
\[
                   K_l=W_l^y\Psi_{\bar l}(h_{\bar l})(W_l^x)^{-1}.
\]
In the order $C_l,C_{\bar l}$ write $\mu=\rho K_l$ in two by two blocks. The condition for $L_l(z_l)K_l$ to be a gauge on that leg is $z_l\mu_{11}+\mu_{21}=0$. Since $\mu\equiv1\bmod I$ this determines
\[
                z_l=-\mu_{21}\mu_{11}^{-1},\qquad
                     h_l^{\rm new}=L_l(z_l)K_l.
\]
For $a\ge1$, trials congruent modulo $W(I^a)$ give new gauges congruent modulo $W(I^{pa})$: $\Psi_{\bar l}$ improves the congruence by \eqref{eq:ddiv} and $q_{\bar l}'/p\ge p$, and the other operations preserve it. By nilpotence, iteration from the identity reaches a fixed point, unique by the same improvement.

These are exactly the equations \eqref{eq:dcorrect} with the stated restrictions, and the formulas commute with maps of tests.

At a closed point any automorphism of a marked display has trivial arithmetic change by \eqref{eq:displaysep} and the lattice bound, hence trivial gauges by \eqref{eq:latgauge}. Over the reduction this holds on all digits by checking at closed points. The nilradical of the test is nilpotent, so \eqref{eq:dcorrect} with identical matrix pairs and zero move shows the automorphism is trivial on the whole test. This proves uniqueness.
\end{proof}

Given an isomorphism on the reduction, lift the locally constant arithmetic change by the same open and closed partition, and lift the gauge by lifting digits while keeping its forbidden first digits zero. Its residue determinants remain units because the kernel is nilpotent. After this change Lemma~\ref{lem:dcorrect} applies with the nilradical for $I$.

Thus the first marked display matches a unique move of the second, all possible matches on the reduction being identical; no root of a nilpotent entry is extracted.

In particular, isomorphisms between given displays descend under open covers and finite faithfully flat covers. For the second assertion pull a comparison back in the two ways to the double overlap; the two results agree by uniqueness. Thus each gauge digit and each idempotent of the finite arithmetic partition descends by the equalizer for a faithfully flat map $S\to S'$: the sequence
\[
                    0\longrightarrow S\longrightarrow S'
                  \xrightarrow{a\mapsto a\otimes1-1\otimes a} S'\otimes_S S'
\]
becomes exact upon tensoring with $S'$, where multiplication gives a retraction. Indeed if
\[
    \sum x_i\otimes a_i\otimes1=\sum x_i\otimes1\otimes a_i,
\]
multiply the first two factors to get $\sum x_i\otimes a_i=\sum x_i a_i\otimes1$. Faithful flatness reflects exactness. It likewise detects the unit conditions by tensoring the quotient by a proposed unit.

The equations thus descend, and the marking comparison holds since every closed point lifts to a closed point. For open covers use gluing of regular functions on each digit and of the locally constant partitions. This proves descent of comparisons without requiring the integral representatives of the markings to descend.

\subsubsection{A uniform bound for two maps from the same sheet}\label{sec:coincidence}

\sectionopening{Here we bound the Frobenius power that identifies two maps from the same affine chart representing the same object of Section~\ref{sec:dformal}.}

\begin{lemma}\label{lem:dcoinc}
Fix a sheet as in Proposition~\ref{prop:dsheet} with ring $B$. There is a $p$-power $q_*$ such that for every finite type $k$-algebra $S$ and any two maps $u,v:B\to S$ giving isomorphic pulled back marked displays,
\begin{equation}\label{eq:dcoinc}
                           (u(b)-v(b))^{q_*}=0
                                      \qquad (b\in B).
\end{equation}
Here we pull back the exact sheet, without additional moves.
\end{lemma}

\begin{proof}
At closed points the projections to $W$ agree, so the sheet points coincide by injectivity, and the arithmetic change is $1$ since the stabilizer of the common lattice pair is trivial. Let $h$ be the comparing gauge from $u$ to $v$. Use subscripts for the pulled back data of \eqref{eq:sheetmark} and set $A=G_u-G_v h_0$. By the marking comparison every digit of $A$ is in the nilradical of $S$. Moreover
\[
                             p\sigma(A)=A M_u
\]
on the full test, by \eqref{eq:sheetmark} and $M_v\sigma(h_0)=h_0 M_u$. This is where the exact equation on the sheet is needed.

For some $l$, $p^l A=0$, since $p(a_0,a_1,\ldots)=(0,a_0^p,a_1^p,\ldots)$ entrywise and the nilradical has bounded nilpotence. If $p^l A=0$ then $p^{\max(l-f,0)}\sigma(A)=0$ by the digits. Multiplication by $D' Z'_u$ on the right gives
\[
                         p^2 A=p\sigma(A)D' Z'_u
\]
by \eqref{eq:mslope}. Thus $l$ may be replaced by $2+\max(l-f-1,0)$. Iterating for $l>2$ gives $p^2 A=0$ and in particular $\sigma(A)=0$, with no dependence on the test. It follows that
\begin{equation}\label{eq:dadj}
                   \sigma(\operatorname{adj}(G_v)G_u)
                       =\sigma(\det G_v)\,\sigma(h_0).
\end{equation}

On $B\otimes_k B$ take the matrix on the left of \eqref{eq:dadj} for the two universal maps. Impose vanishing of its digits of indices below $nN$ in every entry, and of digit $nN$ on the block from $C_0$ to $C_1$. These finitely many equations hold in $S$ for our two maps. Indeed on $B$ the first $nN$ digits of $\det G$ vanish and digit $nN$ is a unit, since this holds on closed points.

If $w_i=0$ for $i<r$, then $(wz)_i=0$ for $i<r$ and $(wz)_r=w_r z_0^{p^r}$. This follows by \eqref{eq:wittshift} over the perfection of the universal polynomial ring on the allowed digits, hence over the polynomial ring itself and over every test. Apply this to the right side of \eqref{eq:dadj}, using the zero residue block of $h_0$.

At a closed point satisfying the imposed equations, $h_*=g_v^{-1}g_u$ is integral invertible and preserves $C_0$ in residue. Indeed $\sigma$ preserves valuations, $\operatorname{ord}_p\det G_v=nN$ and $\operatorname{ord}_p\det h_*=0$. Thus the two $L_0$ agree. The two $L_1$ agree as well, since $L_1=\sigma(g)D^{-1}\Lambda_0$ and $D\sigma(h_*)D^{-1}$ is integral invertible by the residue block condition.

The closed point is on the diagonal by the sheet bijection. By the Nullstellensatz a power of each of the differences $b\otimes1-1\otimes b$ for a finite generating list of $B$ belongs to the ideal of the imposed equations. Take one common $p$-power. Applying the given maps and using additivity and multiplicativity of that power gives \eqref{eq:dcoinc} on the whole of $B$.
\end{proof}

\subsection{Ordinary parameters on the marked formal scheme}\label{sec:dformal}

\sectionopening{In this subsection, we construct a formal quotient of the local families of Section~\ref{sec:dsheets} that retains their ordinary infinitesimal directions.}

The ordinary displacement of a display matters even when only projective separation on closed points is required: the power used to put a function on $\mathscr D$ can kill its first variation. We construct a formal scheme carrying the original displacements by the method of a finite free section of the space of presentations from the work credited in Section~\ref{sec:question}, using formal additive translations.

\subsubsection{The space of presentations}

\sectionopening{Here we present the marked objects of Section~\ref{sec:dsheets} by local representatives and formal additive translations.}

Our tests in this subsection are affine $k$-schemes of finite type, with covers by open affines, by finite faithfully flat maps, and compositions of these. Write $\mathfrak X$ for the sheaf of marked display classes in this topology. More explicitly we allow a display on a cover with isomorphisms on the double overlaps and identify two presentations if they agree over a common refinement.

Comparisons between given displays descend by Section~\ref{sec:dmove} and are unique. Thus the triple overlap condition is automatic, and compatible local classes give a class by composing covers and descending their comparisons to the double overlaps. We show below that $\mathfrak X$ is represented by a noetherian formal scheme.

For an ideal $I$ of a noetherian ring $R$ the $I$-adic completion of finite modules is exact by the graded module calculation \eqref{api:AR}. Indeed the induced filtration on a submodule is cofinal with its own $I$-adic filtration. For the induced filtration the kernels in the quotient sequences have surjective transition maps, so compatible lifts are obtained by correcting one level at a time.

Applied to finite presentations this gives $\widehat M=M\otimes_R\widehat R$ for finite $M$. In particular $\widehat R/I^j\widehat R=R/I^j$ and the associated graded ring is noetherian, being generated over $R/I$ by the initial forms of generators of $I$. Hence $\widehat R$ is noetherian. For any ideal of $\widehat R$, lift a finite homogeneous generating list of its ideal of initial forms to the given ideal.

Subtract multiples to raise the order of a proposed element at each step. The coefficients correcting order $n$ for a generator of order $a$ lie in $I^{n-a}\widehat R$ for $n\ge a$, so the process gives convergent coefficients and proves generation. In particular over a complete noetherian ring all finite modules are complete and separated and their submodules are closed. Over a noetherian local ring completion at the maximal ideal detects vanishing of finite modules by Nakayama's lemma.

Fix a sheet as in Proposition~\ref{prop:dsheet} over $W$. Present its ring as $B=k[Y_1,\ldots,Y_s]/J_B$. Use variables $z$ in the two rectangles of \eqref{eq:dmoves} and form
\[
      P_*=\widehat{k[Y_1,\ldots,Y_s,z_1,\ldots,z_{d_*}]}_{\,I_*},
                       \qquad I_*=(J_B,z_1,\ldots,z_{d_*}).
\]
Write $I_*$ also for the extended ideal. A test point $x$ is a continuous homomorphism $P_*\to S$, with $S$ discrete, so $I_*(x)S$ is nilpotent. Lift the Witt digits of the two matrices of the sheet to polynomials in $Y$ and then apply the two left multipliers $L_l(z_l)$ of Section~\ref{sec:dmove}. The residue determinants stay invertible since they are units modulo $I_*$ and the ring is complete.

At closed points take the marking of the original sheet; it is a marking in the sense of Section~\ref{sec:display}, since the digits of $G$ also lift. Modulo $I_*$ we recover the exact sheet. By Proposition~\ref{prop:dsheet}(ii) and Lemma~\ref{lem:dcorrect}, every marked display over $W$ is locally obtained this way: first arrange the comparison on the reduction, lift the $Y$-coordinates arbitrarily, then use the unique move.

Given $x$ and an $s$-tuple $\xi$ of nilpotents in $S$, there is exactly one equivalent point with coordinates $Y(x)+\xi$. Take the polynomial lifts at the new coordinates and apply Lemma~\ref{lem:dcorrect} to match the original point; on the reduction the displays are identical, with only the identity comparison. Denote this point, including its new $z$, by $x+\xi$. Then
\begin{equation}\label{eq:dadd}
       (x+\xi)+\eta=x+(\xi+\eta),\qquad x+0=x .
\end{equation}
Indeed both sides represent the same class with the same $Y$-coordinates. Conversely any two equivalent points are so related: by the sheet bijection their $Y$-coordinates agree at closed points, hence differ by nilpotents.

These translations commute with maps of tests. Applying them on the universal tests modulo $(I_*,\xi)^a$ and taking limits gives power series for translation with coefficients in $P_*$. The identities on those tests are identities of series, since the coefficient of degree $j$ is determined modulo $I_*^{a-j}$ for all $a>j$. Put
\[
      A=\{f\in P_*: f(x+\xi)=f(x)\text{ on every such test}\}.
\]

\subsubsection{Functions on translated sheets}

\sectionopening{Here we construct functions that recover a fixed Frobenius power of the translation coordinates on the charts of Section~\ref{sec:dsheets}.}

\begin{lemma}\label{lem:dtrans}
Let $x_B$ be the point of $P_*$ defined by the quotient to $B$. For one $p$-power $q$ there exist $f_i\in P_*$ satisfying, with $T$ an $s$-tuple of formal variables,
\begin{equation}\label{eq:dtrans}
              f_i(x_B+T)=Y_i(x_B)^q\qquad\text{in }C=B[[T]] .
\end{equation}
\end{lemma}

\begin{proof}
Evaluating the translation at $x_B$ gives $\theta:P_*\to C$, with $I_*C\subseteq(T)$. Modulo $I_*C+(T)^j$ the initial and final points both lie on the exact sheet and are equivalent; these quotients are tests, so Lemma~\ref{lem:dcoinc} gives $T_i^{q_*}\in I_*C+(T)^j$ for all $j$, hence $T_i^{q_*}\in I_*C$ by closedness. So the $I_*$-adic and $(T)$-adic topologies on $C$ agree.

Modulo $I_*C$, the monomials in $T$ of individual exponents $<q_*$ span over $P_*/I_*$, since the starting coordinates are the final ones minus $T$, and the starting coordinates generate $B$. This finite list spans $C$ over $P_*$. After expressing an element modulo $I_*C$, write the error as a sum with coefficients in $I_*$ and repeat on the factors in $C$. Corrections at order $j$ have coefficients in $I_*^j$, and completeness and separation prove the assertion.

In $(C\otimes_{P_*} C)/I_*^j(C\otimes_{P_*} C)$ the two starting sheet points translate to a single final point. Indeed the images of $T$ are nilpotent by the preceding topology comparison. The ring is of finite type over $k$ by finiteness over $P_*/I_*^j$. By Lemma~\ref{lem:dcoinc} the differences of the starting coordinates have $q_*$-th powers zero.

This holds in the tensor ring itself by separation of this finite module. The differences of the two copies of $T_i$ have the same property since the final coordinates agree. The finite monomial spanning list now gives diagonal nilpotence for every element of $C$. Apply Lemma~\ref{lem:powerdesc} to $P_*/\ker\theta\subset C$ and lift the resulting powers of the starting coordinates to $P_*$. The power $q$ in \eqref{eq:dtrans} can be larger than $q_*$.
\end{proof}

\subsubsection{Lifting the coordinates to invariants}

\sectionopening{Here we extend the coordinate identities on the families of Section~\ref{sec:dsheets} to invariant functions on arbitrary formal points.}

Equation \eqref{eq:dtrans} concerns points obtained from an exact sheet; we extend it to arbitrary formal points.

\begin{lemma}\label{lem:dinv}
For the power $q$ of Lemma~\ref{lem:dtrans} there are $\rho_i\in A$ with $\rho_i\equiv Y_i^q\bmod I_*$. Here the subscripted $\rho_i$ are functions, distinct from the initial Witt digit $\rho$.
\end{lemma}

\begin{proof}
For a point $x$ over $S$ let $H=I_*(x)S$. Given $c=(c_i)$ with $c_i\equiv Y_i(x)^q\bmod H$, use the finite free algebra
\[
                 S_c=S[W_1,\ldots,W_s]/(W_i^q-c_i)_i .
\]
Write $F_x(c)_i$ for the coefficient of $1$ in
\[
                     f_i(x+W-Y(x))\in S_c
\]
in the monomial basis with exponents individually $<q$. This is well defined since $(W_i-Y_i(x))^q\in HS_c$ with $H$ nilpotent; it is coefficient extraction in a free module, with no division by its rank.

By \eqref{eq:dtrans}, $f_i(x+T)\equiv Y_i(x)^q\bmod H$. So $F_x$ preserves the congruence class, and $c\equiv c'\bmod K$ implies $F_x(c)\equiv F_x(c')\bmod HK$, since the coefficients of positive translation degree lie in $H$. One finite truncation of the series serves for all allowed $c$, by the same nilpotence bound.

In this polynomial, substitution of $W-Y(x)$ followed by reduction to the monomial basis uses polynomials in $c$. The constant term of the translation series is independent of $c$, proving the improved congruence. Hence the iteration from $Y(x)^q$ becomes stationary, and the fixed point is unique by the same improvement.

This construction commutes with maps of tests. For $x'=x+\xi$ use the nilpotent ideal $H'=H+I_*(x')S+(\xi_i)_i$. The two original fixed points lie in one congruence class modulo $H'$. Both iterations on this larger class are defined and have the same contraction property with $H'$ in place of $H$. They coincide there, since in the common algebra $S_c$ the final points with coordinates $W$ are identical by \eqref{eq:dadd}; so the fixed points agree.

Apply the construction modulo the successive powers of $I_*$ on $P_*$. The compatible values define the required $\rho_i$, with invariance on all tests by naturality.
\end{proof}

\subsubsection{A finite free presentation of the quotient}

\sectionopening{Here we prove that the local presentation over the quotient of Section~\ref{sec:dsheets} is finite free by adjoining roots of the invariant coordinates.}

Replacing $(q,\rho_i)$ by $(pq,\rho_i^p)$ preserves Lemma~\ref{lem:dinv} and gives $d\rho_i=0$ if desired; the following uses only the congruence and invariance. Fix $q,\rho_i$ on the chart.

\begin{proposition}\label{prop:dslice}
Put $J=A\cap I_*$. The ring $A$ is noetherian, complete and separated for $J$. The map $A\to P_*$ followed by the quotient below identifies
\begin{equation}\label{eq:dslice}
      D_*:=P_* /(Y_i^q-\rho_i)_i
                      \simeq A[W_1,\ldots,W_s]/(W_i^q-\rho_i)_i,
                         \qquad Y_i\longleftrightarrow W_i .
\end{equation}
Moreover
\begin{equation}\label{eq:dtop}
        B^q\subseteq A/J\subseteq B,\qquad
              \sqrt{JD_*}=I_*D_*,\qquad D_*/I_*D_*=B .
\end{equation}
Continuous maps $A\to S$ represent $\mathfrak X$ over $W$ on the indicated tests.
\end{proposition}

\begin{proof}
In the root algebra of \eqref{eq:dslice} first formed over $P_*$, translate the universal point by $W-Y$. This operation converges $I_*$-adically, since $(W_i-Y_i)^q=\rho_i-Y_i^q\in I_*$ and the algebra is finite free. For each $f\in P_*$ all coefficients of the translated value in the monomial basis belong to $A$. Indeed evaluate at any two points related by translation: the two algebras over the test coincide since the $\rho_i$ are invariant, and the two final points with coordinates $W$ agree by \eqref{eq:dadd}, so all coefficients agree.

Thus translation gives a homomorphism from $P_*$ into the root algebra over $A$. It fixes $A$ and sends $Y_i$ to $W_i$, hence factors through $D_*$. In the other direction substitute $Y$ for $W$. The composite on $D_*$ is translation by zero (check on every quotient by $I_*^j$), and the other composite fixes $A$ and all $W_i$. This proves \eqref{eq:dslice}.

The ring $D_*$ is noetherian, and $\mathfrak aD_*\cap A=\mathfrak a$ for every ideal $\mathfrak a\subseteq A$ (free basis containing $1$), so $A$ is noetherian. The quotient to $B$ factors through $D_*$ by the congruence for $\rho_i$. Their images yield $B^q\subset A/J$ since $k$ is perfect. Every element of $D_*/JD_*$ has $q$-th power in $A/J$. This last ring injects into $B$, so the kernel of $D_*/JD_*\to B$ consists of nilpotents.

As $B$ is reduced, this proves \eqref{eq:dtop}. The ring $A/J$ is of finite type since it is a submodule of the finite $B^q$-module $B$ and $B^q$ is noetherian of finite type. The two adic topologies on $D_*$ agree by \eqref{eq:dtop} and finite generation. This quotient is complete and separated for them, hence so is $A$ for $J$ by its direct summand description in \eqref{eq:dslice}. Each $A/J^l$ is of finite type by the finite module layers $J^i/J^{i+1}$ over $A/J$.

Given a continuous $A\to S$, adjoining the roots in \eqref{eq:dslice} provides a finite free faithfully flat cover on which it lifts to a continuous $P_*$-point by \eqref{eq:dtop}. If two $P_*$-points have the same $A$-values their $Y$-differences are nilpotent, by the congruences for the $\rho_i$. Translate both points to the common coordinates $W$ after adjoining the roots.

Their translated values on every $f\in P_*$ agree since the coefficients just constructed belong to $A$. Translating back to the second point's coordinates shows that translation by the original difference of $Y$-coordinates suffices over the cover, hence over $S$ by injectivity. Thus the two displays are equivalent already over $S$. Conversely equivalence preserves all $A$-values.

Continuous maps from $A$ descend along these covers by the equalizer in Section~\ref{sec:dmove} and gluing of functions on affine opens. The continuity condition descends too, since vanishing of the image of a power of $J$ is detected on the cover, using a finite subcover for open covers. Every class is locally represented by a $P_*$-point and equality of classes of such points is exactly equality on $A$. The lifts and descent just proved establish representability.
\end{proof}

\subsubsection{Gluing the charts}

\sectionopening{Here we glue the invariant rings over the projective point space of Section~\ref{sec:dsheets} and identify the topology of the reduction.}

On each chart the inclusions
\[
        \mathcal O(W)^q\ \subseteq\ A/J\ \subseteq\
                     B=\mathcal O(W)^{1/p^b}
\]
identify the three spectra topologically with $W$. Indeed the maps are finite and surjective, and $x^{qp^b}\in\mathcal O(W)^q$ for all $x\in B$; so a prime above a given prime is determined by which of these powers it contains. The closed-point indices for $\operatorname{Spf} A$ agree with those of $\mathscr D$ under this identification, by evaluation on the sheet.

We give the gluing in detail, since these coordinate rings need not be those of $\mathscr D$. On the underlying space use the basis consisting of the principal opens in the different affine reductions $\Spc(A/J)$. For an element $a\in A$ a test lies in the corresponding open exactly when the value of $a$ is a unit. This can be checked at closed points and is independent of its lift from $A/J$. The functor on that open is represented by
\[
                           \varprojlim_l (A/J^l)_a .
\]
Indeed the displayed ring is the completion of $A_a$ for the extended ideal, and the completion facts above identify its quotients. If a basis open $U$ in one chart is contained in a basis open $V$ in another, the description by indices gives an inclusion of the two represented subfunctors of $\mathfrak X$. Apply it to the universal tests for $U$ modulo its successive ideal powers.

Taking the limit gives a continuous homomorphism from the ring for $V$ to the ring for $U$. Each composite to a discrete level kills some power of the ideal of definition, as required for continuity. The homomorphism is unique, since every map to a test factors through one of the levels. Thus these maps compose and give the ordinary completed localization maps within one chart.

On the intersection of two charts these comparisons identify the sheaves. At any point take a basis neighbourhood from either chart and restrict to smaller basis neighbourhoods from the other. The induced maps on germs in the two directions compose to the identity by the nesting property just proved. They are induced on neighbourhoods by the continuous maps and hence preserve the sheaves of rings.

The ideals defining the reductions agree since on every basis open their elements are precisely those vanishing at all closed points, by reducedness and finite type of the reduction. The maps on stalks of the reductions are inverse ring isomorphisms and hence local. This gives the locally ringed formal space, with the cocycle again following by restriction.

We have constructed a noetherian formal scheme with a finite affine cover, representing $\mathfrak X$. Write $\mathcal J$ for the ideal given locally by $J$ and $C_{\rm red}$ for its zero scheme.

For any sufficiently large common $p$-power $q_\omega$, raising the functions of $\mathscr D$ to this power gives a finite surjective map
\begin{equation}\label{eq:dprojmap}
                         C_{\rm red}\longrightarrow
                                  \mathscr D^{(q_\omega)} .
\end{equation}
Here the target uses base change by the $q_\omega$-power automorphism of $k$. Indeed take $q_\omega\ge q$ for each of the finitely many $q$ in \eqref{eq:dtop}. On $W$ use $a\otimes\lambda\mapsto a^{q_\omega}\lambda$ into $A/J$. The maps agree on the reduced overlaps because they agree on their closed points. Their underlying maps are the identifications just proved, so the affine preimages are the indicated charts.

Finiteness follows from the displayed inclusions and noetherianity of the smallest ring, using $q_\omega$ there. In particular the map is a homeomorphism with purely inseparable residue extensions.

\subsubsection{The completed local rings}

\sectionopening{Here we identify the completed local ring at a closed class with a power series ring in the displacement coordinates of Section~\ref{sec:dmove}.}

\begin{theorem}\label{thm:dcompletion}
At a closed class $x$, choose a sheet representative with coordinates $y$. The completed local ring of $\mathfrak X$ is
\begin{equation}\label{eq:dcompletion}
                          \widehat A_x=k[[z'_1,\ldots,z'_{d_*}]] .
\end{equation}
On the maximal-ideal truncations its universal class is given by the two moves of \eqref{eq:dmoves} with coordinates $z'$ applied to that fixed representative.
\end{theorem}

\begin{proof}
The maximal completion of $P_*$ at the corresponding point is $k[[Y-y,z]]$, since the ideal of the original completion is inside the maximal ideal and each quotient by a power of the latter is unchanged. Translate to $Y=y$ by \eqref{eq:dadd} on each of its Artinian truncations and denote the new move coordinates by $z'$. They are invariant under translations that preserve the closed point, by composition of translations.

They give power series coordinates together with $Y-y$, since the inverse keeps the specified $Y$ and translates the point $(y,z')$ by $Y-y$. All these assertions are identities on the truncations and thus in the limit. Hence every $f\in A$, in particular each $\rho_i$, has an expansion in $z'$ alone (apply the translation by $y-Y$).

The maximal completion of the slice $D_*$ is now
\[
               k[[Y-y,z']]/(Y_i^q-\rho_i(z'))_i .
\]
It is the free monic root algebra on the $Y_i$ over $k[[z']]$. Indeed that polynomial quotient over $k[[z']]$ is already complete for $(z')$ by freeness and has local special fibre with nilpotent $Y-y$, since $\rho_i(0)=y_i^q$. The two topologies coincide, so substitution in each direction gives the assertion. By \eqref{eq:dslice} the same completed ring is the free monic root algebra on $Y$ over $\widehat A_x$.

Here too the fibre over $x$ has just one point with nilpotent maximal ideal. Finite freeness gives the completion by taking the limit coefficientwise, and the two topologies agree as before.

In each description the slice carries translations $Y_i\mapsto Y_i+\xi_i$ with $\xi_i^q=0$, fixing the coefficient ring. These are the same translations, since they come from \eqref{eq:dadd} on the whole completed chart, fixing the elements of $A$ and $z'$, and preserving the displayed relations. In a monic root algebra the invariant elements of these translations are exactly its coefficient ring.

Indeed, expand a proposed invariant in the $Y$-monomials of individual exponents $<q$. If a nonconstant term occurs, choose one of maximal total degree. Its coefficient is detected by the identical monomial in the $\xi_i$ in the translated element, since no other present exponent dominates that exponent coordinate by coordinate. The monomials in $\xi$ are independent over the full root algebra up to the stated bounds.

This uses the nilpotent translation algebra, also when the test has only one geometric point. Hence the two coefficient rings agree. Restricting $f\in A$ to $Y=y$ gives exactly its series in $z'$, proving the claimed interpretation of \eqref{eq:dcompletion}.
\end{proof}

\subsubsection{The canonical line and its character}

\sectionopening{Here we compute the action on the top exterior power of continuous differentials and compare it with the determinant characters of Section~\ref{sec:zip}.}

Write $\Omega$ for the sheaf of continuous differentials over $k$ on $\mathfrak X$. Choose lifts of finitely many algebra generators of $A/J$ and adjoin generators of $J$. From the polynomial ring on these variables, completed at the inverse image of $J$, we have a continuous surjection onto $A$. Indeed first lift modulo $J$, then lift errors degree by degree using the generators of $J$.

The completed polynomial ring is noetherian. Take the free module on the variable differentials modulo the differentials of a finite set of generators of the kernel of the surjection. The result represents continuous derivations into complete finite modules. The polynomial derivation extends to the completion since differentiating an ideal power lowers the order by at most one.

Factoring through the quotient requires exactly the displayed relations by the Leibniz rule. This describes a finite module and commutes with completed localization by the same calculation, using $d(a^{-1})=-a^{-2}da$.

On maximal completion the presentation similarly gives the continuous differentials of \eqref{eq:dcompletion}. Take the preimage of the maximal ideal in the polynomial ring. Completion there gives the series ring in the centred variables before imposing the kernel. Exactness on finite modules gives the completed relations and the completed quotient, and the same derivation formula works in the maximal topology.

Thus the completed module is free of rank $d_*$ with basis the $dz_i'$. All maximal ideals of $A$ contain $J$, since $1+J\subseteq A^\times$ by the convergent geometric series. At each such ideal lift a basis on the fibre. The map from the free module on this list becomes an isomorphism on completion by the determinant criterion. Exactness and detection of vanishing for the finite kernel and cokernel give a basis on the local ring, and then on a neighbourhood. Consequently $\Omega$ is locally free of rank $d_*$. Put
\[
                                  \omega=\det\Omega .
\]

\begin{proposition}\label{prop:dvolume}
Each marked display on a test provides a trivialization of the pullback of $\omega$, natural in that test. If $s$ is a section of $\omega^a$ and $s(x)$ its coefficient in the induced trivialization for $x$, then
\begin{equation}\label{eq:dvolume}
                   s(\delta h x)=\kappa_h^a s(x)
\end{equation}
for arithmetic changes $\delta$ and gauges $h$. The same rule holds for restrictions of the line to closed formal subschemes and displays factoring through them.
\end{proposition}

\begin{proof}
The two rectangles \eqref{eq:dmoves} identify the tangent space in the given presentation. More precisely, use the square-zero extension $S\oplus S^{d_*}$ with one basis vector for each entry of a move. The move with these entries induces a derivation on the chart into $S^{d_*}$ and thus, on dualizing, a map from the free module of displacements to the pullback of $\Omega^\vee$. On a sheet at a closed point this is an isomorphism by Theorem~\ref{thm:dcompletion}.

We check the change of presentation on the full square-zero extension. Applying a fixed gauge after deforming the matrix pair conjugates its left perturbation by $h_l$. In bringing this perturbation back to the move form, the correcting gauge reduces to the identity over $S$, and its $\Psi_l$ is the identity by \eqref{eq:ddiv}. Thus Lemma~\ref{lem:dcorrect} removes precisely the part allowed in the gauge, leaving the lower-left block of the initial digit in the ordering $C_l,C_{\bar l}$.

More explicitly, if the perturbed matrix is $(1+B)W_l$, the correction requires $L_l(z_l)(1+B)^{-1}$ to be a gauge. With $B$ in the square-zero Witt kernel this gives $z_l=(\rho B)_{21}$. For a conjugate perturbation this block is
\[
                    z_l\longmapsto D_l z_l A_l^{-1},
\]
where $A_l$ and $D_l$ are the restriction to $C_l$ and quotient by $C_l$ of $\rho h_l$, respectively. This follows by block multiplication of the upper triangular change matrix and its inverse. An arithmetic change leaves the moves untouched. These invertible transformations give the isomorphism at every closed point using its sheet representative. Hence the map on each test is an isomorphism, as failure would be detected at a closed point by its determinant.

Fix once and for all an ordering of the entries of the two rectangles. Since
\[
 \det\bigl(z_l\mapsto D_lz_lA_l^{-1}\bigr)=(\det D_l)^{\dim C_l}(\det A_l)^{-(N-\dim C_l)},
\]
the determinant of the change of tangent coordinates is
\[
          (v_0/r_0)^t r_0^{-(N-t)}
                         r_1^{N-t}(v_1/r_1)^{-t}=\kappa_h^{-1}.
\]
Here the preserved block on leg one is $C_1$, with determinant $v_1/r_1$. Taking the volume dual to the ordered tangent basis gives the claimed trivialization of $\omega$. The new volume pulls back by the displayed determinant, so its scalar coefficient changes by the reciprocal. This proves \eqref{eq:dvolume}, also after restriction of this ambient line.
\end{proof}

\subsection{The defining equations and their projective thickenings}\label{sec:drad}

\sectionopening{In this subsection, we prove that the successive equations define the topology of the formal quotient of Section~\ref{sec:dformal} and that its finite thickenings are projective.}

We determine the topology of the quotient by its own successive equations. Closed points do not suffice: on $\operatorname{Spf} k[[u]]$ with ideal $(u)$ the equation $0=0$ vanishes at all closed points, but $(0)$ does not define the topology. We check the equations at primes of the completed local rings.

\subsubsection{Successive sections}

\sectionopening{Here we interpret the successive equations of Section~\ref{sec:zip} as sections of powers of the canonical line on the preceding zero schemes.}

On $\mathfrak X$ the $F_j$ of Proposition~\ref{prop:whasse} give successive sections of $\omega^{w_j}$, each defined on the vanishing scheme of its predecessors. Work first over $A/J^l$ in a chart. The finite free algebra of \eqref{eq:dslice} reduced modulo $J^l$ gives an actual display there. Its two pullbacks to the double overlap are isomorphic by Proposition~\ref{prop:dslice}.

In the trivializations of Proposition~\ref{prop:dvolume}, the equality of \eqref{eq:whasse} for $j=0$ is exactly the equalizer condition for a section on this cover. The same equalizer proof as in Section~\ref{sec:dmove} applies to modules by tensoring, or just by trivializing the line. On the zero scheme of this first section the next congruence is an equality.

The cover stays finite free and faithful after base change to the quotient. Continuing gives all the successive sections at this level. This calculation works on every test mapping to the level with a representative, by comparison with the slice after adjoining the roots. In particular the constructions agree on the overlaps and under restriction from one level to the next.

Pass to the limit, locally in a trivialization of $\omega$. After each section is obtained choose a lift of its coefficient from the preceding quotient to append a generator to the ideal. The limit calculation is valid at every step since quotients of complete noetherian rings are complete and separated, and changing the lift adds only a combination of predecessors.

Write $\mathcal I$ for the ideal after the first $c_*$ steps, numbered $0\le j<c_*$. It is locally generated by $c_*$ elements, and $\mathcal I\subseteq\mathcal J$ by the shortness condition at closed points. We will show
\begin{equation}\label{eq:drad}
                              \sqrt{\mathcal I}=\mathcal J .
\end{equation}

\subsubsection{An exact marking over a completed prime}

\sectionopening{Here we construct an exact marking over a completed prime to apply the lattice criterion of Section~\ref{sec:display}.}

Write $I$ for the ideal of these $c_*$ local generators. We may work on charts with $\omega$ trivialized, shrinking by completed localization if necessary. Choose a closed point and a prime $\mathfrak p$ containing $I$ in its completed local ring \eqref{eq:dcompletion}. Write
\[
          R=k[[z'_1,\ldots,z'_{d_*}]]/\mathfrak p,\qquad
                                 \mathfrak m=\mathfrak m_R.
\]
It is a complete noetherian local domain with residue $k$. Use the two move matrices at the fixed sheet point over $R$, which are well defined by their Witt entries. They have the given closed marking $g_0$. On reduction modulo each $\mathfrak m^l$ this is the display representing the corresponding test, by Theorem~\ref{thm:dcompletion}. The first $c_*$ equations therefore vanish in the display trivialization at every such level.

By separation they vanish on the residue pair over $R$, so \eqref{eq:zipturn} holds there for $\rho Z'$ by Proposition~\ref{prop:whasse}.

\begin{lemma}\label{lem:dgeneric}
For $n$ sufficiently large there exists $B_*\in M_N(W(R))$ with
\begin{equation}\label{eq:dgeneric}
       B_*|_k=p^ng_0,\qquad B_* M=p\sigma(B_*) .
\end{equation}
The digits of $\det B_*$ of indices $<nN$ vanish and digit $nN$ is a unit.
\end{lemma}
\begin{proof}
Say that an integral matrix $B$ is stable if for all $j\ge0$
\begin{equation}\label{eq:dstable}
     \rho\big(\sigma^j(B)\,\sigma^{j-1}(Z')\cdots
                                      \sigma(Z')Z'\big)E=0 ,
\end{equation}
with $j$ factors involving $Z'$; for $j=0$ it reads $(\rho B)E=0$. On such matrices use
\[
                       \mathcal T(B)=\sigma(B)D^{-1}Z'.
\]
This is integral since the $T$-columns of $B$ have zero initial digit. The divided $Q$-power on those columns uses the shifted digits raised to $Q/p$, as in \eqref{eq:ddiv}. All identities can be checked by embedding into the Witt ring of the perfection of $R$, in which $p$ is regular. The initial matrix of $\mathcal T(B)$ is of the form
\[
                     (\rho\sigma(B))\rho Z'+H E\rho Z'
\]
for some $H$, since the division affects just the selected columns. In condition $j$ for this sum, the first contribution vanishes by the old condition $j+1$, and the second by \eqref{eq:zipturn} at $b=j$. Thus stability persists. If two stable matrices agree digit by digit modulo an ideal $\mathfrak a$, their images under $\mathcal T$ agree modulo $\mathfrak a^{Q/p}$, since the divided and undivided powers have this property before multiplication by $Z'$.

Choose $n$ so $p^ng_0$ is integral with zero initial matrix. Lift it as a constant matrix, which is stable. It is fixed over the closed point by the marking equation and \eqref{eq:mslope}, since $M D^{-1}Z'=p$ after inverting $p$. The first two iterates therefore agree modulo $\mathfrak m$, hence the $i$-fold and $(i+1)$-fold iterates agree modulo $\mathfrak m^{(Q/p)^i}$ for $i\ge0$, uniformly in the digits; here $Q/p>1$.

Completeness gives a stable fixed point $B_*$ with the original closed value. Right multiplication of the fixed point equation by $M$ gives \eqref{eq:dgeneric} by $Z'M=pD$.

Taking determinants and cancelling $p^N$ gives
\[
           \sigma(\det B_*)=(\det B_*)\det V\,\phi_1(\det U).
\]
With $u=\rho(\det V\,\phi_1(\det U))$, a unit, digit $a_i$ of $\det B_*$ obeys $a_i^Q=u^{p^i}a_i$ provided all earlier digits vanish. This is the leading digit calculation of Lemma~\ref{lem:dcoinc}. For $i<nN$ its closed value is zero since the determinant valuation of $g_0$ is zero. Hence $u^{p^i}-a_i^{Q-1}$ is a unit and the digit vanishes. Induction proves the asserted vanishing, and digit $nN$ is a unit by its closed value.
\end{proof}

\subsubsection{Comparison with a reduced test}

\sectionopening{Here we compare the completed marking with the reduced parameter space of Section~\ref{sec:dsheets} to identify the radical of the defining ideal.}

\begin{theorem}\label{thm:drad}
Equation \eqref{eq:drad} holds. Thus $\mathfrak X$ is also complete for $\mathcal I$, and for $l\ge1$ the spaces
\[
              C(l)=V(\mathcal I^l),\qquad C=C(1)
\]
are ordinary finite type $k$-schemes with reduction $C_{\rm red}$.
\end{theorem}

\begin{proof}
The entries of the solution $B_*$ in Lemma~\ref{lem:dgeneric} involve infinitely many digits. We change the matrix pair so that all the resulting data have coefficients in one finitely generated $k$-algebra, preserving the prescribed special value.

Work inside the perfection of $R$; only the rings $R^{1/p^a}$ with $a<\infty$ will be needed. Put $g=p^{-n}B_*$ and let $B'$ keep the first $nN+2$ digits of every entry of $B_*$, replacing all subsequent digits by their closed values in $k$. The difference $B'-B_*$ has zero digits of indices $<nN+2$, hence is divisible by $p^{nN+2}$ after adjoining roots of this order by the Witt shift. Since $\det B_*$ is $p^{nN}$ times a unit there, the adjugate gives an integral matrix
\[
        A_0=1+B_*^{-1}(B'-B_*),\qquad
        B'=B_* A_0,\qquad A_0\equiv1\bmod p^2 .
\]
So $A_0$ is invertible, and $A_0|_k=1$ since $B_*|_k$ is invertible after inverting $p$.

Use $h_0=A_0^{-1}$ for the first gauge. The new marking is $g'=g h_0^{-1}=p^{-n}B'$. The extra digit kept above ensures $\rho\Psi_0(h_0)=1$, since even in the divided block an increment divisible by $p$ remains. Put $U_1=U\Psi_0(h_0)^{-1}$, keep its first digit and replace every higher digit by its closed value to get $U'$. Then $h_1=U'U_1^{-1}$ has residue the identity and closed value the identity.

Thus this second change is also a gauge and both preserve both matrices on the special fibre. The new matrix $V'$ is integral invertible by \eqref{eq:changegauge}. By the transformed equation \eqref{eq:dgeneric} it is given by
\begin{equation}\label{eq:dsmall}
          V'=(g')^{-1}p\sigma(g')D^{-1}\phi_1(U')^{-1}(D')^{-1} .
\end{equation}

All digits of $B',U'$ belong to one finitely generated subalgebra over $k$, since only finitely many are nonconstant. Adjoin the inverse of digit $nN$ of $\det B'$ and the inverse of the first digit of $\det U'$, which are defined since these digits are units at the closed point. For the same assertion on \eqref{eq:dsmall}, first cancel the scalar denominators $p^{-n}$ of $g'$.

Division of $\det B'$ by $p^{nN}$ needs at most $nN$ root steps, and inversion of the resulting unit uses polynomial digit formulas with the first digit inverted. These follow successively from the product formula, whose coefficient of the new unknown in digit $i$ is the $p^i$-th power of the unit's initial digit. With the adjugate and the two diagonal inverses the remaining denominator is bounded by $p^{nN+2}$.

Since \eqref{eq:dsmall} is integral, clearing this denominator and shifting back uses at most another $nN+2$ root steps, independently of the digit sought. Taking such roots of a finite list of algebra generators suffices since $k$ is perfect. Adjoin also the inverse of the first determinant digit of $V'$. We have obtained a reduced finite type algebra $T_0\subset R'=R^{1/p^a}$ for one $a$, carrying the three integral matrices.

All identities descend to $T_0$ by injection on Witt digits. In particular $B'$ satisfies the exact marking equation, and the determinant has zero digits up to index $nN-1$ followed by a unit. The first $c_*$ equations hold by their successive transformation laws. This gives an actual marked display of level zero at all closed points of $\Spc T_0$, with both integral matrices defined over $T_0$.

Its class factors through $C_{\rm red}$ since a nilpotent ideal maps to zero in a reduced test. Here one may restrict to a principal neighbourhood of the special point in $\Spc T_0$ mapping into the original chart. The inverted function is a unit in $R'$.

The ring $R'$ is complete noetherian local with residue $k$, by its abstract powering isomorphism with $R$. Its quotients by powers of the maximal ideal are finite type tests. On each of them the fixed-coordinate representative for the original map and the display just descended are equivalent by $h_0,h_1$, with exactly the given marking at the unique closed point.

Hence their maps from the chart ring agree. The original map kills $J$ modulo every such power, thus in $R'$ by separation and in $R$ by injection.

For every maximal ideal $\mathfrak n$, the preceding argument gives
\[
    J\widehat A_{\mathfrak n}\subseteq\sqrt{I\widehat A_{\mathfrak n}}.
\]
Contracting powers by \eqref{aph:sep} in the quotient gives $J_{\mathfrak n}\subseteq\sqrt{I_{\mathfrak n}}$. If $I\subseteq\mathfrak p\subseteq\mathfrak n$ with $\mathfrak p$ prime, then $J_{\mathfrak n}\subseteq\mathfrak p_{\mathfrak n}$, hence $J\subseteq\mathfrak p$. This proves \eqref{eq:drad} without assuming flatness of the root extension.

By noetherianity on the finite cover there exists $h\ge1$ with $\mathcal J^h\subseteq\mathcal I$. Consequently the asserted topologies agree and $C(l)$ is locally a quotient of a chart modulo $J^{hl}$, of finite type as proved in Proposition~\ref{prop:dslice}. The equality of radicals gives its stated reduction.
\end{proof}

\subsubsection{The canonical power on the whole reduction}

\sectionopening{Here we compare a power of the canonical line on the reduction with the projective polarization of Section~\ref{sec:dsheets} and deduce ampleness on every thickening.}

\begin{proposition}\label{prop:dample}
Every $C(l)$ is projective and $\omega|_{C(l)}$ is ample. The same holds for $V(\mathcal J^l)$.
\end{proposition}

\begin{proof}
Recall $a=N(Q-1)$ and $b'=q_0'a$ in \eqref{eq:Plwindow}. Let $s_{\lambda,J}$, with $J$ a rational lattice, be the compatible list on the rational lattice members giving the projective image $\mathscr D$, in the common degree $b_0$ of that construction. Evaluate each section in the two quotient trivializations from the $T$-columns of the matrices $X,Y$ in \eqref{eq:windowlat}. At a closed display put
\[
           b_\lambda=\mathfrak u^{tQb_0}s_{\lambda,J}(X,Y),
                  \qquad m_0=Q(Q-1)b_0 .
\]
The intrinsic quotient identifications on the reduced intersections give the same values whichever member is used. Arithmetic changes transport the lattices and trivializations together. By \eqref{eq:latgauge} and \eqref{eq:Plchange} the multiplier under a gauge is
\[
    \left[(v_1/v_0)^{tQ(Q-1)}
        (r_1^{-q_1'})^{b'}(r_0^{-Q})^{-a}\right]^{b_0}
                            =\kappa_h^{m_0}.
\]
Indeed $q_1'b'=Qa$ and the $D$ factors cancel on the $T,T$ block of the second right change. This is a transformation identity even at zeros.

On each sheet the values $b_\lambda$ are regular after a bounded further root extension. Indeed, on the preimages of the sheet open in the finitely many members use the original regular trivializations of the flag charts in the proof of Proposition~\ref{prop:dsheet}. Their adjustments are residue changes of integral invertibles over a finite root extension.

Thus the quotient trivializations and their determinant inverses used for evaluation there are regular after such roots. The factor $\mathfrak u$ is a unit on the sheet. The finitely many sets of resulting values agree on all pairs of closed points with the same image, by the aligned bases and the compatibility of the sections. Raise to a common $p$-power to recover regular tuples on the original member preimages.

A further common power descends the tuples to the affine open by Lemma~\ref{lem:powerdesc} as applied after its proof. This establishes the stated regularity, including at a point belonging to several members.

On a sufficiently small principal open of the formal chart take a generator $\eta$ of $\omega$. Its coefficient $t_\eta$ in the trivialization on the sheet is a regular unit. By \eqref{eq:dtop}, applied also after localization, for one common sufficiently large $p$-power $q_\omega$ we have
\[
                    (b_\lambda/t_\eta^{m_0})^{q_\omega}
                                      \in A/J
\]
on the open, using $A,J$ for the localized chart data. Indeed we can first remove the extra roots and then apply the slice power, taking the largest exponent on a finite cover. Restoring $\eta^{m_0q_\omega}$ gives sections of $\omega^{m_0q_\omega}$ on $C_{\rm red}$. They agree on overlaps by comparison of the multipliers with \eqref{eq:dvolume} at closed points, which suffices on these reduced overlaps.

They have no common zero. Their map is precisely \eqref{eq:dprojmap} followed by the twisted projective embedding, since the ratios are the powered original ratios on closed points, hence as functions on the reduction.

\medskip
\proofstep{Passing to an ordinary thickening}
Take $h$ from Theorem~\ref{thm:drad} and fix $q_l^*=p^e\ge hl$. On $C(l)$ lift the local coefficients of the preceding sections arbitrarily. In a common trivialization two lifts differ by an element of $\mathcal J/\mathcal I^l$. Since $\mathcal J^{q_l^*}\subseteq\mathcal I^l$, their $q_l^*$-th powers glue to sections of $\omega^{m_0q_\omega q_l^*}|_{C(l)}$ with no common zero. They define a finite map to $\mathscr D^{(q_\omega q_l^*)}$. Over $W$ the ring map is
\[
           \mathcal O(W)^{q_\omega q_l^*}\longrightarrow A/I^l,
                  \qquad a^{q_l^*}\longmapsto \tilde a^{q_l^*}
                     \quad(a\in\mathcal O(W)^{q_\omega}),
\]
where $\tilde a$ is any lift of the corresponding function on the reduction. The expression is independent of choices, with the relative twist on constants as before. It respects localization and gives just the ratios of the lifted list. The underlying preimage of each such open is still the same affine chart with the indicated thickening. The reduction is finite over the powered subring by \eqref{eq:dprojmap} and finiteness of Frobenius on finite type $k$-algebras.

The kernel of reduction has a finite filtration by finite modules over the reduction, so the thickened ring too is finite over that subring. For $V(\mathcal J^l)$ the proof uses $q_l^*\ge l$.

In either case the source is finite over a projective scheme, hence proper: finite maps are separated by surjectivity of multiplication on the coordinate tensor products and remain closed after base change since the image of any closed subscheme of a finite algebra is the support of its finite quotient module, by Nakayama's lemma.

Let $\mathcal H$ be the line of the powered list $(s_i)$. Each $U_i=\{s_i\ne0\}$ is affine by finiteness over the corresponding standard open. Choose finitely many generators $a_{ij}$ of its coordinate ring. For all sufficiently large $m'$ the sections $a_{ij}s_i^{m'}$ on $U_i$ extend globally. Indeed, on each $U_k$ clear denominators by a power of $s_i/s_k$.

The resulting extensions agree upon restriction to $U_i$ on each pairwise overlap, which is affine. A further power of $s_i$ thus kills the discrepancies by localization. A common $m'$ works since the lists are finite. The sections $s_i^{m'}$ and these extensions give a closed immersion on each target open defined by $s_i^{m'}\ne0$, by the generating ratios.

The image is closed by properness, so these opens and its complement give a closed immersion, proving ampleness and projectivity.
\end{proof}

The power in the thickening argument can grow with $l$; it proves positivity but does not yet supply a global system of ordinary first derivatives.

\subsection{Finite projection and the conormal layers}\label{sec:dreg}

\sectionopening{In this subsection, we use the equations left after cutting out the support in Section~\ref{sec:drad} to compute the cohomology of its conormal layers.}

We now pass from positivity on individual thickenings to the loss in lifting sections through all the thickenings; this requires control of negative powers of the line even when $C$ has nilpotents. We give a direct argument using the remaining $r_*+1$ equations and a calculation with the Koszul complex. In this subsection and the next we abbreviate
\[
             d=d_*,\qquad c=c_*,\qquad r=r_*,\qquad
                         \mathcal L=\omega|_C .
\]
Then $d=c+r$, $c>0$, $r\ge2$. We assume $C\ne\emptyset$; otherwise there are no marked displays on nonempty tests and the separation statements are vacuous.

\subsubsection{A finite map using the remaining equations}

\sectionopening{Here we construct a finite morphism to projective space from the remaining sections of the ample line of Section~\ref{sec:drad}.}

Observation: if $\mathcal H$ is ample on a projective scheme $Y$ and a finite list of sections of $\mathcal H$ has no common zero, the map to projective space defined by the list is finite. Indeed take a power giving a closed immersion and add the corresponding pure powers of the proposed sections to its defining list; this is still a closed immersion. On each target open of a nonzero old coordinate it is the graph of regular functions over the previous closed affine image, and the full image is closed by properness. In the homogeneous coordinate ring of this embedding the quotient by the added coordinates is zero in high degrees. Each coordinate has a power in their ideal by the Nullstellensatz on the affine cone, since the only common zero on that cone is the origin.

Hence by induction on degree the ring is finite as module over the polynomial ring acting by the added coordinates, generated by the finitely many low-degree pieces. Localizing at one of the added coordinates and taking degree zero gives a finite module there, by dividing each homogeneous generator by the corresponding power of this coordinate. This proves finiteness for the powered list.

For the original map use the closed graph in the base change of that finite map along coordinate powering, which is separated. In particular the opens of nonvanishing of the chosen sections are affine, as are their finite intersections.

On $C$ we have the $r+1$ sections with indices $c,\ldots,d$ on the successive zero schemes. Their lines there are the restrictions of $\mathcal L^{w_j}$ with $w_j>0$. The final zero scheme is empty by Proposition~\ref{prop:whasse} and checking at field points. We can choose $b>0$ with $w_j\mid b$ for all these $j$ such that $\mathcal L^b$ is very ample and the powers with exponents $b/w_j$ extend to $C$.

Indeed embed by a very ample power of $\mathcal L$. For each of the finitely many closed domains of definition, apply Lemma~\ref{aph:cech} to its ideal in $C$ pushed to this projective space. The exact sequences on the coordinate cover give extension of sections for all sufficiently large multiples of the embedding degree. Choose a common such multiple divisible also by the weights.

At each closed point the first nonzero original equation among the remaining ones is defined there, and the corresponding extension is nonzero. Thus we have a finite morphism
\begin{equation}\label{eq:dproj}
           \nu:C\longrightarrow\mathbf P^r_k,\qquad
                            \nu^*\mathcal O(1)=\mathcal L^b .
\end{equation}
Here each powered equation is extended from its original successive zero scheme, and only nonvanishing at the indicated points is used to check the extended list.

\subsubsection{A local freeness calculation}

\sectionopening{Here we prove the local freeness criterion for a system of parameters in the completed local rings of Section~\ref{sec:dformal}.}

\begin{lemma}\label{lem:dregular}
Let $R=k[[z_1,\ldots,z_d]]$ and let $a_1,\ldots,a_d$ belong to its maximal ideal $\mathfrak m$. Suppose $\dim_kR/(a_1,\ldots,a_d)<\infty$. Then the list is a regular sequence in any order and $R$ is a finite free module over $k[[A_1,\ldots,A_d]]$ via $A_i\mapsto a_i$.
\end{lemma}

\begin{proof}
The Koszul complex $K(a)$ is the exterior algebra on $d$ generators of degree one with differential given by the graded Leibniz rule and $\partial e_i=a_i$. Multiplication by $a_i$ is homotopic to zero by wedge with $e_i$. Thus $(a_1,\ldots,a_d)H_\bullet K(a)=0$, and all homology modules are finite dimensional over $k$. Moreover $H_iK(z)=0$ for $i>0$ and $H_0K(z)=k$.

Indeed adjoining one entry gives the cone of multiplication by that entry on the preceding complex, and each $z_i$ is a nonzerodivisor on the series ring left after its predecessors. The exterior pairing in complementary degrees identifies the dual complex with the reversed complex up to signs, by the graded Leibniz rule. Hence
\[
              H^j\Hom_R(K(z),R)=0\qquad(j<d).
\]
For a module $M$ with a finite free resolution of length $s$, this implies
\[
              H^j\Hom_R(K(z),M)=0\qquad(j<d-s).
\]
Use induction on $s$ and the long exact cohomology sequence for $0\to M'\to F\to M\to0$ with $F$ free and $M'$ resolved in length $s-1$. For $s<d$, the case $j=0$ says $\{x\in M:\mathfrak mx=0\}=0$. In particular $M$ contains no nonzero submodule finite dimensional over $k$, since the descending powers of $\mathfrak m$ on such a submodule stabilize and then vanish by Nakayama's lemma.

If $i>0$ is largest with $H_iK(a)\ne0$, this homology is a submodule of
\[
                 \operatorname{coker}\big(K_{i+1}(a)\to K_i(a)\big).
\]
The part of the complex in degrees $d$ down to $i$ resolves this cokernel in length $d-i<d$, contradicting the preceding conclusion. Thus $H_iK(a)=0$ for $i>0$. In any ordering, remove the last element of the list. The cone sequence shows that multiplication by the last element is surjective on the positive homology of the shorter complex.

These finite modules vanish by Nakayama. In degree zero the same sequence gives injectivity of multiplication by that element on the quotient by its predecessors. Repetition proves regularity.

Since $\dim_kR/(a_i)_i<\infty$, we have $\mathfrak m^{N_0}\subseteq(a_i)_i$ for some $N_0$. Lifts of a basis of $R/(a_i)_i$ generate $R$ over the indicated series ring: first match the residue, express the error as a sum of the $a_i$ times elements of $R$, match those residues and continue. At step $n$ the new coefficients are homogeneous of degree $n$ in the variables $A_i$ and the remaining error lies in $\mathfrak m^{n+1}$. The resulting series give the desired expression.

For use also below, a finite module over a noetherian local ring whose maximal ideal is generated by a sequence regular on the module is free. More precisely it suffices that multiplication be injective on the successive module quotients. Lift a residue basis to generators and argue by induction on the length of the list, starting over the residue field.

Modulo the first generator the lifts are a basis by induction. Each relation is thus divisible coefficientwise by that generator, and the quotient is still a relation by injectivity on the module. The relation module equals its multiple by the first generator and is zero by Nakayama in the noetherian rings under consideration. Apply this with the variables $A_i$ and the regularity just proved.
\end{proof}

\subsubsection{The layers and their cohomology}

\sectionopening{Here we filter the successive ideal quotients of Section~\ref{sec:drad} by powers of the ample line and bound their cohomology on the finite projection.}

\begin{proposition}\label{prop:dlayer}
The projection \eqref{eq:dproj} is finite flat. Each $\mathcal E_i=\nu_*\mathcal L^i$ is locally free. For $l\ge0$ the layer $\mathcal I^l/\mathcal I^{l+1}$ on $C$ has a filtration by subbundles with one line factor
\begin{equation}\label{eq:dlayer}
              \mathcal L^{-w\cdot\alpha},\qquad
        w\cdot\alpha=\sum_{j<c}w_j\alpha_j ,
      \quad\text{for each }\alpha\in\mathbb N^c,\quad |\alpha|=l .
\end{equation}
In particular coincident weights retain their multiplicities.
\end{proposition}
\begin{proof}
At a closed point $x$ lift to $\widehat A_x$ the $c$ local equations $f_0,\ldots,f_{c-1}$ in trivializations and $r$ centred affine coordinates $t_1,\ldots,t_r$ from $\mathbf P^r$ at $\nu(x)$. Here the first list is lifted successively as in Section~\ref{sec:drad} and the second through the quotient by these equations. Together they generate an ideal of finite colength.

Indeed modulo the first list this is the completed fibre algebra at $x$, finite dimensional because $\nu$ is finite. By Theorem~\ref{thm:dcompletion} and Lemma~\ref{lem:dregular} we have a finite free extension
\begin{equation}\label{eq:dfree}
       k[[F_0,\ldots,F_{c-1},T_1,\ldots,T_r]]
                     \longrightarrow \widehat A_x,\qquad
               F_j\mapsto f_j,\quad T_i\mapsto t_i .
\end{equation}
The letters $F_j$ in this display are indeterminates. In particular the equations form a regular sequence in any order, also before completion by exactness and detection on finite modules.

Modulo all the $F_j$ this gives the completed local ring of $C$ as a free module over the completed coordinate ring at $\nu(x)$. At a closed point of the base the completion of $\mathcal E_i$ is the product over the finite fibre of the corresponding completed modules. Indeed the extended maximal ideal and its radical have cofinal powers in the finite algebra over the local base, since its fibre is Artinian.

The radical is the intersection of the finitely many maximal ideals and their powers are pairwise comaximal. This gives the product formula by the Chinese remainder theorem, with the local completions since each primary quotient is local. Trivialize the line on the local factors. Thus the completed module is free, and the finite module before completion is free by lifting a fibre basis and checking its kernel and cokernel on completion.

Freeness persists on a neighbourhood by finite presentation; covering all closed points proves the assertions on $\mathcal E_i$, and $i=0$ gives flatness.

For the conormal calculation take the ideal of the $F_j$ in the source of \eqref{eq:dfree}. Modulo its $(l+1)$-st power the $l$-th layer is free over the quotient by the ideal, with basis all degree $l$ monomials in those variables. Freeness in \eqref{eq:dfree} preserves this assertion on extension and exact completion detects it at the original local ring.

Thus on $C$ the conormal is locally free on the classes of the equations, with the first $j$ generators giving a subbundle. Modulo its predecessors the next generator is the image of a local generator of the dual line. Changes of lift contribute just combinations of the predecessors. The transition matrices are consequently triangular with successive line factors $\mathcal L^{-w_j}$.

The degree $l$ monomials admit a compatible ordering. Compare exponents from the largest index down, placing the smaller exponent first at the first difference. Replacing a generator by any predecessor moves a monomial earlier. This gives \eqref{eq:dlayer}, including the degree zero layer.
\end{proof}

For the following calculations we may take $H^j$ to mean cohomology of the alternating \v Cech complex on the inverse images of the coordinate affines under \eqref{eq:dproj}; then $H^0$ is the space of global sections. For $C(l)$ take the same open sets with the thicker structure. They are still affine: lift the defining sections of $\mathcal L^b$ in local trivializations and raise to one $p$-power at least $l$, as in Proposition~\ref{prop:dample}.

The kernel of reduction to $C$ has $l$-th power zero. Thus we obtain a list of sections of an ample line on $C(l)$ with the same nonvanishing sets, giving a finite map by the observation preceding \eqref{eq:dproj}. Intersections of these opens are affine too. Short exact sequences of coherent sheaves therefore give termwise exact sequences and the usual long exact sequences. Closed inclusions of thickenings use the very same complexes on the supported modules.

\begin{lemma}\label{lem:dvanish}
For some constant $B_0$ one has
\begin{align}
            H^1(C,\mathcal L^j)&=0\qquad (|j|\ge B_0),\label{eq:dboth}\\
            H^0(C,\mathcal L^j)&=0\qquad (j\le-B_0).\label{eq:dnegative}
\end{align}
Moreover $\dim_kH^i(C,\mathcal L^j)<\infty$ for $i=0,1$ and all $j\in\Z$.
\end{lemma}
\begin{proof}
For $0\le i<b$ and $a\in\Z$, by trivializing the twisting line on the coordinate opens we have
\[
      H^j(C,\mathcal L^{i+ba})
                =H^j(\mathbf P^r,\mathcal E_i(a)).
\]
The complexes coincide term by term. Lemma~\ref{aph:cech} proves finiteness and the assertion for positive twists. For any vector bundle $\mathcal E$ on $\mathbf P^r$ take a surjection of a sum of twists of $\mathcal O$ onto its dual, as in that lemma. It splits locally, so dualizing gives
\[
             0\longrightarrow\mathcal E\longrightarrow
              \bigoplus_j\mathcal O(b_j)\longrightarrow
                                    \mathcal F\longrightarrow0
\]
with $\mathcal F$ locally free. Embed $\mathcal F$ into a sum of twists in the same way. Sufficiently negative twisting therefore makes $H^0$ of both $\mathcal E$ and $\mathcal F$ zero. Since $r\ge2$, $H^1$ of every twist of $\mathcal O$ vanishes by Lemma~\ref{aph:cech}. Exactness gives $H^1$-vanishing for sufficiently negative twists of $\mathcal E$. Apply this to the finite list of $\mathcal E_i$.
\end{proof}

\subsection{Ordinary jets of one canonical power}\label{sec:dcount}

\sectionopening{In this subsection, we use the conormal calculation of Section~\ref{sec:dreg} and the Frobenius trace to prescribe ordinary jets of a single power of the canonical line.}

Here $b$ can be any positive integer for which $\mathcal L^b$ is very ample on $C$. Write
\[
       V_n=H^0(\mathfrak X,\omega^n),\qquad w=\max_{0\le j<c} w_j .
\]
For a finite nonempty set $\Sigma$ of closed points and integers $L_x\ge1$ put
\[
        \mathcal Q_n(L_\bullet)
          =\bigoplus_{x\in\Sigma}
             \widehat{\omega_x^n}/\mathfrak m_x^{L_x}\widehat{\omega_x^n},
                   \qquad L=\max_{x\in\Sigma}L_x ,
\]
where $\mathfrak m_x\subset\widehat A_x$ is the maximal ideal and the line is completed over $\widehat A_x$. ($L_x=1$ gives values, $L_x=2$ first jets; the $L_x$ may differ.) A trace on top forms removes the error in the count. The method of using a trace pairing against a section count is due to the authors credited in Section~\ref{sec:question}.

\subsubsection{The error in passage from finite layers to all orders}

\sectionopening{Here we estimate the codimension of the attainable jets by summing the cohomological obstructions of Section~\ref{sec:dreg} over all higher orders.}

\begin{lemma}\label{lem:dcount}
For all $n$, $\dim_kV_n<\infty$. There are constants $B_1,B_2$ independent of $\Sigma$ and the orders such that
\begin{equation}\label{eq:dcount}
  \operatorname{codim}_{\mathcal Q_n(L_\bullet)}
          \operatorname{im} V_n\ \le\ B_2(1+n)^{c-1}
\end{equation}
whenever $n\ge0$ and $n\ge b\sum_{x\in\Sigma}L_x+w(L-1)+B_1$.
\end{lemma}

\begin{proof}
We first give interpolation on $C$ itself for $\mathcal L^j$ when
\begin{equation}\label{eq:dinterp}
                         j\ge b\sum_{x\in\Sigma}L_x+B_1 .
\end{equation}
For each residue $i\bmod b$ choose $e_i\equiv i\bmod b$ large enough that $\mathcal L^{e_i}$ is globally generated. Indeed embed by $\mathcal L^b$ and apply the surjection by sums of twists in Lemma~\ref{aph:cech} to the direct image of $\mathcal L^i$. Take $B_1\ge\max_i e_i$ at least as large as the threshold in Lemma~\ref{lem:dvanish}.

Use $i\equiv j\bmod b$. Choose a section of $\mathcal L^{e_i}$ nonzero at every $x\in\Sigma$, and use the affine complement of a hyperplane missing $\Sigma$ in the embedding by $\mathcal L^b$. For each choice we avoid finitely many proper linear subspaces over an infinite field.

For each $y\in\Sigma\setminus\{x\}$ choose an affine linear form $h_y$ with $h_y(y)=0\ne h_y(x)$. Then $P_x=\prod_{y\ne x}h_y^{L_y}$ is a unit at $x$ and vanishes to order $\ge L_y$ at each $y\ne x$. Trivialize by the chosen section and the appropriate power of the hyperplane equation, then divide the desired jet at $x$ by $P_x$. The centred affine coordinates generate $\mathfrak m_x$, so their monomials of degree $<L_x$ span the jet algebra, including nilpotents. Multiply a polynomial representative by $P_x$. Its degree is at most $\sum_y L_y-1\le (j-e_i)/b$. Homogenize to degree $(j-e_i)/b$ with the chosen hyperplane, multiply by the section of $\mathcal L^{e_i}$ and sum over $x$.

Under the bound on $n$ in the lemma, each of the exponents $j=n-w\cdot\alpha$ for $|\alpha|=l<L$ satisfies \eqref{eq:dinterp}. Hence
\[
        \mathcal B_l=(\mathcal I^l/\mathcal I^{l+1})\otimes\mathcal L^n
\]
has zero $H^1$ and realizes all jets of this module of the given orders on $C$. Indeed both assertions hold for the line factors of \eqref{eq:dlayer}. In a successive extension lift a section of the quotient using vanishing for the subbundle, then correct the jets by sections of the subbundle. The jet sequence of this extension is exact since it splits locally.

Starting on $C$, lift successively to $C(l+1)$ using $H^1(\mathcal B_l)=0$ for $1\le l<L$. At $x$ the kernel on jets is
\[
 \frac{I^l+\mathfrak m_x^{L_x}}{I^{l+1}+\mathfrak m_x^{L_x}},
\]
a quotient of the layer jet since
\[
    \mathfrak m_x^{L_x}I^l\subseteq\mathfrak m_x^{L_x}.
\]
Simultaneous interpolation on $\mathcal B_l$ therefore corrects every error. Since $I^L\subseteq\mathfrak m_x^{L_x}$ for every $x$, sections on $C(L)$ realize all of $\mathcal Q_n(L_\bullet)$.

For every $n$, even without the bound in the lemma, we have
\begin{equation}\label{eq:dlimit}
            V_n=\varprojlim_l H^0(C(l),\omega^n|_{C(l)})
\end{equation}
by completeness applied in trivializations on formal opens and gluing. For fixed $n$ both $H^0(\mathcal B_l)$ and $H^1(\mathcal B_l)$ vanish for $l$ sufficiently large by \eqref{eq:dlayer} and Lemma~\ref{lem:dvanish}, since the weights are positive. The transition maps eventually are isomorphisms, proving finiteness by projectivity of the thickenings and Lemma~\ref{aph:cech}.

Each restriction has cokernel of dimension at most $\dim H^1(\mathcal B_l)$. Since
\[
    \dim\operatorname{coker}(gf)\le\dim\operatorname{coker}g+\dim\operatorname{coker}f,
\]
the layer filtration bounds the codimension in \eqref{eq:dcount} under the stated hypothesis on $n$ by
\[
                    \sum_{\alpha\in\mathbb N^c}
                           \dim H^1(C,\mathcal L^{n-w\cdot\alpha}).
\]
Only $|n-w\cdot\alpha|<B_0$ contributes, with bounded summands. For each of the finitely many values of $n-w\cdot\alpha$, the first $c-1$ coordinates of $\alpha$ lie in $[0,n+B_0]$ and determine the last, so at most $(n+B_0+1)^{c-1}$ such $\alpha$ occur. This proves the estimate after enlarging $B_2$.
\end{proof}

\subsubsection{An intrinsic trace on the formal scheme}

\sectionopening{Here we construct the trace on top differentials of the formal scheme of Section~\ref{sec:dformal} so that coefficient extraction is independent of the local parameters.}

Coefficient extraction on functions depends on the local parameters, so we use top forms. In the setting of a smooth morphism in characteristic $p$, the underlying formula is Cartier's theorem, as stated in \cite[Theorem~7.2, p.~200, (7.2.0)--(7.2.3)]{KatzCartier}. We prove the needed assertion for continuous forms on our formal scheme.

\begin{lemma}\label{lem:dtrace}
For every $q=p^e$ there is an additive map on sections
\begin{equation}\label{eq:dtrace}
                   \mathcal C_q: V_{1+q(n-1)}\longrightarrow V_n .
\end{equation}
In any completed parameters $u=(u_1,\ldots,u_d)$ at a closed point, in the trivializations given by the corresponding powers of $du_1\wedge\cdots\wedge du_d$, its rule on coefficients is
\begin{equation}\label{eq:dctop}
   \mathcal C_q(f)=\sum_{\nu\in\mathbb N^d}
       \left([u^{q\nu+(q-1)\mathbf1}] f\right)^{1/q}u^\nu,\qquad
              \mathcal C_q(g^q f)=g\,\mathcal C_q(f).
\end{equation}
In particular this map is semilinear for the inverse of the $q$-power automorphism of $k$.
\end{lemma}
\begin{proof}
Let $F$ be absolute Frobenius, so in $F_*M$ a scalar $a$ acts by $a^p$. It is finite on our affine chart rings. Indeed the polynomial ring over $k$ is free over its $p$-th powers on monomials of individual exponents $<p$ by perfectness. This finite module decomposition completes at any ideal $H$. The module filtration uses $H^{[p]}$, generated by the $p$-th powers, since $(H^n)^{[p]}=(H^{[p]})^n$. For $s$ generators of a proper nonzero $H$ we have
\[
                      H^{s(p-1)+1}\subseteq H^{[p]}\subseteq H^p
\]
by counting exponents, so these topologies coincide. The zero ideal is immediate. Passing to the quotient presentation in Section~\ref{sec:dformal} preserves finiteness. The same comparison of topologies and the fact that inverting $a$ inverts $a^p$ and conversely show that Frobenius pushforward on finite modules commutes with completed localization and with maximal completion.

The continuous exterior differentials give the complex $F_*\Omega^\bullet$ with linear differentials, since $d(a^p)=0$. They are defined by the ordinary rules on a completed polynomial presentation, where differentiation lowers ideal order by at most one. These rules respect the relations and their differentials, so give the same maps in overlapping presentations.

The terms and their cohomology sheaves are coherent and maximal completion computes the completed cohomology by exactness for finite modules.

Use the rule on functions and differentials
\[
                   a\longmapsto a^p,\qquad
                    da\longmapsto [a^{p-1}da]
\]
into the cohomology of this complex, with brackets denoting the class of a closed form. The rule for $da$ is additive: the cross terms of $(a+b)^{p-1}d(a+b)$ are exact, by differentiating the integral polynomial
\[
                        \frac{(X+Y)^p-X^p-Y^p}{p}
\]
before reduction. The product rule follows by expanding $(ab)^{p-1}d(ab)$ with the twisted scalar action. Constants have zero differential. This derivation is continuous by the ideal order estimate and the comparison with $H^{[p]}$. Thus it factors through $\Omega$. The exterior product gives a map on all degrees since wedge squares of the degree-one representatives vanish, including in characteristic two. The construction is intrinsic and commutes with restriction.

The resulting map from $\omega$ to degree $d$ cohomology is an isomorphism. Check this on the maximal completions of Section~\ref{sec:dformal}. In $k[[u]]$ decompose a series uniquely as a sum of terms $h_\alpha^p u^\alpha$ with $0\le\alpha_i<p$. If some $\alpha_i<p-1$ the corresponding top form is exact by integration in $u_i$, dividing by $\alpha_i+1$.

Explicitly use the volume with $du_i$ omitted and coefficient $(-1)^{i-1}h_\alpha^p u^\alpha u_i/(\alpha_i+1)$. No derivative has a term in this volume with all exponents congruent to $p-1$ modulo $p$, since differentiation in the contributing coordinate multiplies by a multiple of $p$. The last summand is exactly the image of the displayed map, and the decomposition proves both assertions of bijectivity. Its kernel and cokernel thus vanish on every chart.

Project top forms to their cohomology classes and invert this isomorphism. Iteration gives \eqref{eq:dctop} for a single top form, by using $e$ successive base-$p$ digits of each exponent. For \eqref{eq:dtrace} tensor this operation with $\omega^{n-1}$, putting its $q$-th power on the source side. The second identity of \eqref{eq:dctop} is exactly the compatibility with changing the trivialization of this extra line, so these maps glue.
\end{proof}

\subsubsection{Eliminating the error}

\sectionopening{Here we apply iterated trace to increasingly large sets of monomials to deduce exact jet interpolation from the estimates of Section~\ref{sec:dreg}.}

\begin{theorem}\label{thm:djet}
Fix $\Sigma$ as above, with positive orders $M_x$, and let $D_x=M_x+d-1$. Then the restriction $V_n\to\mathcal Q_n(M_\bullet)$ is surjective for
\begin{equation}\label{eq:djet}
                  n\ \ge\ b\sum_{x\in\Sigma}D_x+
                                 w\max_{x\in\Sigma}D_x+2 .
\end{equation}
\end{theorem}

\begin{proof}
Use parameters and the volume trivializations of Lemma~\ref{lem:dtrace} at the selected points. For a $p$-power $q$ put
\[
              L_x(q)=q(M_x-1)+d(q-1)+1=qD_x-d+1 .
\]
For $|\mu|<M_x$ the trace in \eqref{eq:dctop} extracts the coefficient of exponent $q\mu+(q-1)\mathbf1$, of total degree at most $q(M_x-1)+d(q-1)=L_x(q)-1$. Thus the trace descends to the indicated jets, explaining $D_x$ in \eqref{eq:djet}.

Suppose a nonzero $k$-linear functional $\lambda$ on the target kills the image. Fix $x\in\Sigma$ with $\lambda\ne0$ on the summand at $x$, and a monomial $u^\nu$ at $x$ with $\lambda(u^\nu)\ne0$ and $|\nu|$ maximal. Put
\[
  H=b\sum_y D_y+w\max_y D_y,\qquad
  n_1=\lfloor q/2\rfloor,\quad n_2=1+q(n-1)-n_1,\quad
  L'=\left\lfloor\frac{q}{4(b+w)}\right\rfloor .
\]
For sufficiently large $q$, $1\le L'<q$ and
\begin{align*}
      n_1&\ge bL'+w(L'-1)+B_1 ,\\
      n_2&\ge qH+q/2\ge
                b\sum_y L_y(q)+w(\max_y L_y(q)-1)+B_1 .
\end{align*}
Here the first line follows from $(b+w)L'\le q/4$, and the second from $n\ge H+2$ and $L_y(q)\le qD_y$.

Consider the map
\begin{equation}\label{eq:djetpair}
  V_{n_1}\longrightarrow \mathcal Q_{n_2}(L_\bullet(q))^\vee,\qquad
       f\longmapsto \big[G\mapsto
               \lambda\big(\mathcal C_q((\operatorname{jet} f)G)\big)^q\big],
\end{equation}
where $\operatorname{jet} f$ uses the orders $L_y(q)$. The final $q$-power cancels the inverse Frobenius of the trace, giving a bilinear pairing. Since $n_1+n_2=1+q(n-1)$, \eqref{eq:dtrace} sends products of global sections to $V_n$. Thus the image annihilates the jets of $V_{n_2}$ and has rank $O(q^{c-1})$ by Lemma~\ref{lem:dcount} with $n$ fixed.

Now for each $|\alpha|<L'$ take a column $G$ supported at $x$ with coefficient
\[
                            u^{q\nu+(q-1)\mathbf1-\alpha}.
\]
Since $0\le\alpha_i<q$ and $|\nu|<M_x$, the exponent is nonnegative and has total degree $<L_x(q)$. To contribute to $u^\mu$, the exponent in $f$ must be $\alpha+q(\mu-\nu)\ge0$, forcing $\mu\ge\nu$ coordinatewise. Maximality of $|\nu|$ leaves only $\mu=\nu$ after applying $\lambda$. Thus evaluation of \eqref{eq:djetpair} on this column gives
\[
                            \lambda(u^\nu)^q\,[u^\alpha] f_x .
\]
The kernel in \eqref{eq:djetpair} lies in the kernel of restriction to the single ordinary jet of order $L'$ at $x$. Lemma~\ref{lem:dcount} for $n_1$ and \eqref{eq:dcompletion} give the lower bound
\[
                           \binom{L'+d-1}{d}-O(q^{c-1})
\]
for the rank. The binomial is $\ge c'q^d$ for some $c'>0$ and all large $q$, whereas $c-1<d$, a contradiction. Taking the short jet in just one factor allows \eqref{eq:djet} to have the stated leading coefficients.
\end{proof}

For example, jets modulo the ideals $(u_i^{m_{xi}}:1\le i\le d)$ for positive $m_{xi}$ can be prescribed under the same inequality with $D_x=\sum_i m_{xi}$. Indeed all the surviving monomials have total degree at most $\sum_i(m_{xi}-1)$.

\subsubsection{One list for all thickenings}

\sectionopening{Here we choose a basis of sections whose evaluations on all finite thickenings give the functions needed for the matrix pairs in Section~\ref{sec:dpairs}.}

\begin{corollary}\label{cor:dembed}
For every
\begin{equation}\label{eq:dembed}
                          n\ge(2b+w)(d+1)+2
\end{equation}
the coefficients of a basis of $V_n$ in the display trivializations are functions on every finite type marked display, natural in the test, with multiplier $\kappa_h^n$ and no arithmetic multiplier. The list has no common zero at closed points, distinguishes any two distinct closed classes projectively, and detects both ordinary tangent rectangles. The maps defined by the list on $C(l)$ and $V(\mathcal J^l)$ are closed immersions for every $l$.
\end{corollary}
\begin{proof}
On a test the map to the formal space factors locally through a finite thickening and hence through one common thickening by quasi-compactness, since the images of the ideals of definition are locally nilpotent of bounded order on each affine piece of a finite cover. Thus \eqref{eq:dlimit} and Proposition~\ref{prop:dvolume} give the assertions about evaluation on the full test.

Apply Theorem~\ref{thm:djet} with orders two at one or two points. This prescribes independent values at two distinct closed classes, and at a single class gives combinations with first jets $1,u_1,\ldots,u_d$ in a common trivialization; the ratios of the last $d$ to the first have independent differentials, a property unchanged by a common unit factor. By Theorem~\ref{thm:dcompletion} it detects the full ordinary displacement of the display.

On each of the indicated thickenings the list gives a finite map to $\mathbf P(V_n^\vee)$ by Proposition~\ref{prop:dample} and the observation preceding \eqref{eq:dproj}. Above each closed target point the finite fibre is empty or has exactly one closed point. In the latter case it has zero tangent space, since the kernel of the differential is zero even on the full formal tangent space, which contains the tangent space of the thickening.

The fibre algebra is local with residue field $k$ and $\mathfrak m/\mathfrak m^2=0$, hence equals $k$ by Nakayama. Thus $1$ generates the finite algebra of the map as a module on every closed fibre, also in the empty case. The cokernel of the structure sheaf map to this algebra is coherent and zero by Nakayama and checking at closed points. This proves closed immersion.

In particular, on a fixed finite type test two marked displays with the same projective list have the same class, since both factor through one thickening. Their comparison descends by the uniqueness proved in Section~\ref{sec:dmove}.
\end{proof}

There is also a closed immersion of formal schemes into the completion of $\mathbf P(V_n^\vee)$ along the image of $C_{\rm red}$. Indeed write $\mathcal D$ for the ideal of this image and $X_l=V(\mathcal J^l)$. On $X_l$ the image of $\mathcal D$ is $\mathcal J/\mathcal J^l$ by the composite of the two closed immersions $X_1\subset X_l\subset\mathbf P(V_n^\vee)$. Thus cutting $X_{l+1}$ by $\mathcal D^l$ gives precisely $X_l$. On a target affine of ring $R$ the surjections
\[
                   R/\mathcal D^l(R)\longrightarrow
                    \mathcal O(X_l\cap\Spc R)
\]
therefore have kernels mapping onto the preceding kernels. Here $\mathcal D^l(R)$ denotes the sections of the ideal power on that affine. For surjectivity on kernels, lift a kernel element arbitrarily to the next level and subtract an element of the indicated ideal power matching its image there. One can consequently choose compatible lifts in the inverse limit.

These surjections of complete rings glue, giving the formal assertion. Whether its image is induced by an algebraic ideal on an ordinary neighbourhood is not decided here; we use the evaluations on the tests themselves.

\subsection{Functions on the marked matrix pairs}\label{sec:dpairs}

\sectionopening{In this subsection, we construct functions on the pairs of inclusions of Section~\ref{sec:display} with the prescribed transformation law and ordinary first derivatives.}

We return to the inclusions $L,R$ of Section~\ref{sec:display} and retain the numerical and group hypotheses there and in Section~\ref{sec:zip}. In particular $Q=p^f$ with $f\ge4$, $k=\overline{\F}_p$, $1\le |T|=t\le m$ and $N\ge2m^2+m+3$. The matrix argument and passage through finite type representatives follow the construction of the authors credited in Section~\ref{sec:question}. The tests will now be arbitrary $k$-algebras complete and separated in the indicated ideal topology.

\begin{theorem}\label{thm:dpairs}
For the marked pairs of \eqref{eq:dpair} there is a finite list of functions satisfying all the requirements of Section~\ref{sec:display} up to and including \eqref{eq:dpairtangent}. One may take any sufficiently large degree $d_0$ divisible by $2Np^2(Q-1)$. In particular the same degree may be used for finitely many choices of the data. On dual numbers with the ideal of the closed point, projective stationarity is equivalent to \eqref{eq:dpairtangent}.
\end{theorem}

The complete tests include rings with no common exponent killing their nilradical. In particular agreement at every geometric point cannot generally be upgraded to rational Witt equality by a single application of the Witt shift.

\subsubsection{Normalizing a pair}

\sectionopening{Here we convert the factorizations of the two inclusions into the marked semilinear data of Section~\ref{sec:display} by normalizing the determinant valuation.}

Use the given factorizations $L=ADA'$ and $R=BDB'$. Set
\begin{equation}\label{eq:dpairwindow}
 \begin{aligned}
         c_v&=\operatorname{ord}_p(\det\gamma)+i+t,&
                 -c_v&=Nj+a,\qquad 0\le a<N,\\
         d_{c_v}&=p^j\diag(p^a,1,\ldots,1),&
                 g&=d_{c_v}\gamma G B D,\\
         U&=\phi_0(A^{-1}B),&
                 V&=B'\sigma((A')^{-1}).
 \end{aligned}
\end{equation}
For this normalization use $d_{c_v}\Gamma' d_{c_v}^{-1}$ in the display construction. It has the required lattice finiteness and separation properties, by applying $d_{c_v}^{-1}$ to the rational lattices, shifting levels by a fixed amount. There are at most $N$ such groups since the scalar part of $d_{c_v}$ acts trivially by conjugation.

For $\ell\ge1$ put $S_*=S/I^\ell$, and write $W_{\Q}(S_*)=W(S_*)[1/p]$. In this ring all three identities in \eqref{eq:dpair} hold exactly. Indeed the discrepancy has all digits in the fixed nilpotent ideal $I/I^\ell$ and hence is killed by $p^b$ once $p^b\ge\ell$. The determinant shows that $G$ is invertible in this rational ring. The determinant of $g$ is the image of an integral unit, since the power of $p$ in the determinant has been cancelled in \eqref{eq:dpairwindow}. Set
\[
                            X_*=(A')^{-1}D'A^{-1}BD .
\]
Then $L X_*=pBD$ and $R\sigma(X_*)=BDM$ by \eqref{eq:mslope}. Thus, using $\sigma(GL)=GR$ and the rationality of $d_{c_v}\gamma$,
\[
                     p\sigma(GBD)=GBD M,\qquad p\sigma(g)=gM .
\]
At every geometric point of $\Spc S_*$ the unnormalized $G_1=GBD$ satisfies the integral equalities
\begin{equation}\label{eq:dpairnear}
                p\sigma(G_1)=G_1M,\qquad G_1 B'\sigma(H)=P_0 .
\end{equation}
Indeed apply $\sigma$ to $GLH=P_0$ and use that $P_0$ is fixed. Here rational equality of integral entries implies integral equality over the field. Lemma~\ref{lem:nearwindow} therefore gives shortness, before the rational normalization is made. Consequently the first $c_*$ residue functions are nilpotent in $S_*$, by checking at all primes. This property persists under a gauge by \eqref{eq:whasse}.

\subsubsection{A comparison on the reduction}

\sectionopening{Here we prove that the comparison of markings in Section~\ref{sec:display} holds in the rational Witt ring at every finite order.}

\begin{lemma}\label{lem:dprat}
Given \eqref{eq:dcompare}, the last equality holds in $W_{\Q}(S_*)$ for each $\ell$. Moreover $c_v(x)=c_v(y)$ for a nonzero complete test ring.
\end{lemma}
\begin{proof}
Equal determinant valuations follow at a geometric point of $S/\sqrt I$ by taking determinants, since $\delta$ has determinant one and the comparing matrix is integral invertible. Such a point exists for a nonzero test by separation, since $I=S$ would imply $S=0$. After clearing constant denominators let
\[
                    E_*=p^a(\delta\gamma_x G_x-\gamma_y G_y b)
\]
be integral for $a\gg0$, with all digits zero on the reduction. The reduction of $S/I^\ell$ is $S/\sqrt I$, so each digit is nilpotent. The two squares and the marking equations give
\[
                       \sigma(E_* L_x)=E_* R_x
\]
in the rational ring. Also $L_x H_x=R_x\sigma(H_x)$ there, since left multiplication by $G_x$ gives $P_{0,x}$ on both sides. Thus $\sigma(E_*L_xH_x)=E_*L_xH_x$ in the rational ring, and the digits of $E_*L_xH_x$ are nilpotent by reduction. After multiplication by one more power of $p$ the fixed point equation holds integrally, by the definition of localization and $\sigma(p)=p$.

Each digit $z$ of the result is then nilpotent with $z^Q=z$, hence $z=0$. Since $L_x H_x=G_x^{-1}P_{0,x}$ is rationally invertible, $E_*$ is zero in the rational ring. 
\end{proof}

\subsubsection{Finite type representatives of the normalized data}

\sectionopening{Here we reduce the normalized matrices modulo each power of the defining ideal to data over a finitely generated algebra to which Section~\ref{sec:dformal} applies.}

Over $S_*=S/I^\ell$, call a rational Witt entry defined over a finite type subalgebra if it belongs to $W_{\Q}(T_*)$ for some finitely generated $k$-subalgebra $T_*\subseteq S_*$. The digitwise injection $W(T_*)\hookrightarrow W(S_*)$ remains injective after inverting $p$, even in the presence of $p$-torsion. The subalgebras $T_*$ form a directed system, so these entries form a subring containing $F_0$ and stable under digitwise powers.

For $e\ge0$, an integral matrix satisfies $(\mathrm{D}_e)$ if the $p^e$-th powers of all its digits lie in a single such subalgebra.
\begin{enumerate}[label=(\roman*)]
\item Sums and products preserve $(\mathrm{D}_e)$ by the Witt polynomials. If the matrix is integral invertible, its inverse still satisfies $(\mathrm{D}_e)$, by adjoining the inverse of the $p^e$-th power of its initial determinant and using the triangular unit inversion formulas.
\item The image of an integral matrix in the rational ring is defined over a finite type subalgebra if and only if it satisfies some $(\mathrm{D}_e)$. In one direction multiply by $p^e$ and use \eqref{eq:wittshift}. In the other clear the denominator of its finite type expression, then multiply by a further power of $p$ to make the equality integral, and read the shifted digits.

In particular the inverse of a rational matrix defined over a finite type subalgebra whose determinant is the image of an integral unit is also so defined, by the adjugate and (i) for that unit.
\item If a gauge matrix satisfies $(\mathrm{D}_{e+1})$, then its image by $\Psi_l$ satisfies $(\mathrm{D}_e)$. Indeed the smallest power used on the digits in the divided blocks is $q_l'/p$, a multiple of $p$. The other blocks satisfy the same bound by \eqref{eq:psigauge}. Also $(\mathrm{D}_e)$ implies $(\mathrm{D}_{e+1})$.
\end{enumerate}

\begin{lemma}\label{lem:dmodel}
The normalized data over $S_*$ can be changed by a gauge so that both integral Witt matrices are defined digitwise over a common finite type subalgebra $T_*$ and the rational marking is defined over it as a rational Witt matrix. One may choose this subalgebra so that the resulting data give a marked display over $T_*$.
\end{lemma}

\begin{proof}
We first make the marking finite in the indicated sense. Put $K=\sigma(H)P'_0$. Then $GRK=p$ in the rational ring by applying $\sigma$ to the last identity of \eqref{eq:dpair}. Write
\[
                     \sigma(GL)=T_2+p^2 W_* ,
\]
where $T_2$ retains the first two digits of each entry of $\sigma(GL)$ and has zero higher digits. Here $W_*$ can be taken integral even on the present test. Subtract from $GL$ its own two-digit truncation before applying $\sigma$. The resulting difference has two initial zero digits, so after the $Q$-power we can shift by two using the remaining $p^{f-2}$-powers. Thus
\[
             C_*=B'(1-pK W_*)\ \text{ is integral invertible},
                \qquad g C_*=d_{c_v}\gamma T_2
\]
in the rational ring for the equality. Indeed the factor in parentheses has initial matrix the identity and $GR(1-pK W_*)=GR-p^2 W_*$. In particular $g C_*$ is defined over a finite type subalgebra.

Write $\tau$ for entrywise multiplicative lifting of a residue matrix, using zero for its zero entries. For an integral invertible $C$ the matrix $\tau(\rho C)$ is invertible with the same residue and satisfies $(\mathrm{D}_0)$. Take $h_0=\tau(\rho C_*)C_*^{-1}$. It has residue the identity and makes $g h_0^{-1}$ rationally defined over a finite type subalgebra.

With $U_1=U\Psi_0(h_0)^{-1}$ choose $h_1=\tau(\rho U_1)U_1^{-1}$. Thus the first change of gauges gives a matrix $U$ satisfying $(\mathrm{D}_0)$. Renaming the new data $g,U,V$, the determinant of $g$ is still the image of an integral unit. The rational identity
\[
                V=g^{-1}p\sigma(g)D^{-1}\phi_1(U)^{-1}(D')^{-1}
\]
comes from the transformed marking equation. By (i) and (ii), $V$ satisfies some $(\mathrm{D}_e)$.

If both matrices $W_0=V,W_1=U$ satisfy $(\mathrm{D}_{e+1})$, take simultaneously
\[
                         h_l=\tau(\rho W_l)W_l^{-1}.
\]
Both are gauges of residue identity satisfying $(\mathrm{D}_{e+1})$. The new matrices are $\tau(\rho W_l)\Psi_{\bar l}(h_{\bar l})^{-1}$, satisfying $(\mathrm{D}_e)$ by (iii). The changed marking remains rationally defined over a finite type subalgebra by (ii). Descending finitely many times gives $(\mathrm{D}_0)$ for both Witt matrices.

Take one finitely generated $T_*$ containing all their digits, the inverses of their initial determinants and the digits of an integral numerator of $g$. Make the determinant condition valid on every closed point of $T_*$ as follows. Since $\det g$ is the image of an integral unit $v$ and is rationally defined over a finite type subalgebra, (ii) gives $a\ge0$ such that $p^av$ has all its digits in one such subalgebra.

Include them and the inverse of digit $a$, which is a unit. The equality $p^a\det g=p^av$ holds rationally over $T_*$ by injection. At each closed point $\operatorname{ord}_p(p^av)=a$, so $\operatorname{ord}_p\det g=0$. The rational marking equation descends by the same injection and gives the required equality at every closed point.

The first $c_*$ residue functions are nilpotent in $S_*$ by \eqref{eq:dpairnear} and gauge covariance, hence also in $T_*$. Thus the data define a short marked display over $T_*$.
\end{proof}

\subsubsection{Independence of the representative}

\sectionopening{Here we show that the evaluations of Section~\ref{sec:dcount} are independent of the chosen finite type representative and compatible under reduction.}

For a fixed group of \eqref{eq:dpairwindow} choose a section of $\omega^n$. In the normalized data over $S_*$ take a gauge $h$ to a finite type representative of Lemma~\ref{lem:dmodel}. Evaluate the coefficient in its trivialization over $T_*$, map the result into $S_*$ and multiply by $\kappa_h^{-n}$. This is the candidate coefficient for the original matrix pair. Enlarging $T_*$ preserves the value by naturality on finite type tests.

We check that this prescription is independent of the gauge and transforms by \eqref{eq:dvolume} for comparisons of matrix pairs with rationally equal markings after transport. For this it suffices to compare any two finite type representatives over $S_*$ related by a gauge $h$ and arithmetic element $\delta'$ with
\[
                               g_y h_0=\delta' g_x
                                \quad\text{in }W_{\Q}(S_*) .
\]
Indeed the character is multiplicative, by the preserved blocks, so we can compose the chosen changes with the given comparison. The rational image of $h_0$ is defined over a finite type subalgebra by $g_y^{-1}\delta'g_x$ and (ii) above. Hence $h_0$ satisfies some $(\mathrm{D}_e)$. The equation $h_1=U_y\Psi_0(h_0)U_x^{-1}$ gives a finite bound for $h_1$ as well.

If both satisfy $(\mathrm{D}_{a+1})$, this equation and $h_0=V_y\Psi_1(h_1)V_x^{-1}$ show that both satisfy $(\mathrm{D}_a)$, since both Witt matrices of each representative satisfy $(\mathrm{D}_0)$. Thus both gauges have their actual digits in a common finitely generated subalgebra. Enlarge it to contain the two original subalgebras and the inverses of the initial gauge determinants.

The gauge equations hold there digit by digit, and the transported marking equation holds rationally by injection. This is an actual comparison at the finite type level, where \eqref{eq:dvolume} applies.

The construction also commutes with every map of $k$-algebras on these quotient tests preserving the data. Indeed take the image of the chosen finite type subalgebra. Its display is the pullback of the old one, and the comparison gauge maps to a comparison gauge. By independence we may use this representative in the target. This proves functoriality without a compatible initial choice of finite type models.

In particular all coefficients are compatible for successive $S/I^\ell$. Their limits in $S$ exist uniquely by completeness and separation. A map carrying $I$ into the target ideal respects the limits by its maps on the quotients. If a test is itself finite type with nilpotent $I$, we can take it as its own representative at all sufficiently large levels, with the marking given on closed points by \eqref{eq:dpairwindow}.

\subsubsection{Computing the two minors}

\sectionopening{Here we compute the two minors governing the change of basis in Section~\ref{sec:display} and choose a common exponent for their determinant factors.}

Take a comparison \eqref{eq:dcompare}. We may suppose the ring is nonzero. By Lemma~\ref{lem:dprat} the same normalization applies to both objects. Put
\[
 \begin{array}{ll}
     T_A=A_y^{-1}b A_x,& X=A'_y l(A'_x)^{-1},\\
     T_B=B_y^{-1}b B_x,& Y=B'_y\sigma(l)(B'_x)^{-1}.
 \end{array}
\]
We have $T_A D=DX$ and $T_B D=DY$. For a square $T'D=DJ'$ in block order $C_0,C_1$ the exact conditions are
\begin{equation}\label{eq:dpblock}
 \begin{aligned}
     p(T'_{11}-J'_{11})&=0,& T'_{12}&=pJ'_{12},\\
          J'_{21}&=pT'_{21},& T'_{22}&=J'_{22}.
 \end{aligned}
\end{equation}
In particular we get a gauge
\[
         h_0=Y,\qquad h_1=\phi_0(T_A),\qquad
             \Psi_0(h_0)=\phi_0(T_B),\quad
             \Psi_1(h_1)=\sigma(X).
\]
For the diagonal blocks use that $pw=0$ implies $w_i^p=0$ for every digit $w_i$ of $w$. On the off-diagonal blocks use \eqref{eq:ddiv} applied to actual multiples of $p$ in \eqref{eq:dpblock}, with $\phi_l(p)=p$. These are identities in the integral Witt ring, obtained without cancelling $p$.

Inserting the displayed identities gives
\[
 \begin{aligned}
     h_1 U_x&=\phi_0(A_y^{-1}b B_x)=U_y\Psi_0(h_0),\\
     h_0 V_x&=B'_y\sigma(l(A'_x)^{-1})=V_y\Psi_1(h_1).
 \end{aligned}
\]
Also $B_y D h_0=bB_x D$, so the marking comparison holds in each rational quotient with $\delta'=d_{c_v}\delta d_{c_v}^{-1}$ by Lemma~\ref{lem:dprat}. Thus the section coefficients obey \eqref{eq:dvolume} on each quotient and hence over $S$. The two preserved determinant calculations are
\begin{equation}\label{eq:dprpower}
                   r_1=\alpha^{p^2},\qquad r_0^p=\beta^p .
\end{equation}
For the second we used the first equality of \eqref{eq:dpblock} and then took determinants after the $p$-power. We retain this power in the possible presence of nilpotents.

Choose $n=(Q-1)h_*$ sufficiently large for Corollary~\ref{cor:dembed} for all the finitely many conjugated groups and take $2p^2\mid h_*$. Write $f_j$ for the limit coefficients of the chosen bases, padding lists to a common length with zeros. Use the basis for the group indexed by $a$ in \eqref{eq:dpairwindow}. Empty display spaces need no sections on nonempty tests by Lemma~\ref{lem:dmodel}. Set
\begin{equation}\label{eq:dpsystem}
                 d_0=Nn,\qquad s_j=f_j\,\mathfrak u^{-t h_*}.
\end{equation}
Here $\mathfrak u$ is the unit of Section~\ref{sec:display} evaluated at the actual $V,U$. Under a comparison the multiplier becomes
\[
              \kappa_h^n(v_1/v_0)^{-t(Q-1)h_*}
                             =(r_0/r_1)^{Nn}.
\]
Since $p\mid Nn$, \eqref{eq:dprpower} gives precisely \eqref{eq:dpaircov}. The expressions are natural in the marked data. For finitely many choices of $N,Q$ and the other data choose any sufficiently large common multiple of the displayed divisibilities on $d_0$, taking $n=d_0/N$ for each.

\subsubsection{Separation and the unraised derivative}

\sectionopening{Here we use the ordinary jets of Section~\ref{sec:dcount} to separate marked pairs and detect first derivatives before applying Frobenius.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:dpairs}]
At any $k$-point the correction in \eqref{eq:dpsystem} is a unit, so the list has no common zero by Corollary~\ref{cor:dembed}. Suppose two projective lists agree and the valuations of $v(x),v(y)$ agree. Then $c_v(x)=c_v(y)$, so their normalized displays were evaluated in the same basis and have equal classes. We obtain a gauge with
\[
                       g_y h_0=d_{c_v}\delta d_{c_v}^{-1}g_x
                              \quad\text{for some }\delta\in\Gamma' .
\]
Put
\[
                 b=B_yD h_0D^{-1} B_x^{-1},\qquad
                    l=\sigma^{-1}\big((B'_y)^{-1}h_0 B'_x\big).
\]
These are integral invertibles, since the lower-left block of $h_0$ in the order $C_0,C_1$ is divisible by $p$ over $W(k)$ and $k$ is perfect. By construction $b R_x=R_y\sigma(l)$, and substituting \eqref{eq:dpairwindow} gives $\gamma_y G_y b=\delta\gamma_x G_x$. Now
\[
        \sigma\big(\gamma_y G_y(b L_x-L_y l)\big)
                    =\delta\gamma_x G_x R_x-\gamma_y G_y R_y\sigma(l)=0 .
\]
Injectivity of $\sigma$ and rational invertibility give the other square. This proves the field converse without requiring the splittings themselves to match.

On the dual numbers write
\[
   \rho B=B_0+\epsilon\dot B,\qquad
   \rho B'=B'_0+\epsilon\dot B',\qquad
   \rho R=R_0+\epsilon R_1 .
\]
The $U$ in \eqref{eq:dpairwindow} is constant because $\phi_0$ kills every square-zero variation, and $V$ relative to its specialization has initial matrix
\[
                      1+\epsilon\dot B'(B'_0)^{-1}
\]
because $\sigma$ does the same. The gauge correction on the infinitesimal kernel has $\Psi_l=1$ there. Thus the only possible displacement in \eqref{eq:dmoves} is on leg zero, with coefficient
\begin{equation}\label{eq:dpblocktest}
                           P\dot B'(B'_0)^{-1} E .
\end{equation}
The marking is imposed at the unique closed point. Projective stationarity is therefore equivalent to vanishing of \eqref{eq:dpblocktest} by Corollary~\ref{cor:dembed}, since the factor in \eqref{eq:dpsystem} is a common unit. Here stationarity is exactly constancy of the ratios in the chart of any entry nonzero at the closed point, by differentiating those ratios.

We have $R_0=B_0 P B'_0$. For $v\in\ker R_0$ put $w=B'_0v$; then $B'_0\ker R_0=C_0$, and
\[
                   R_1v=\dot B P w+B_0 P\dot B'(B'_0)^{-1}w
                         =B_0P\dot B'(B'_0)^{-1}w .
\]
As $B_0$ is invertible, $R_1\ker R_0=0$ iff \eqref{eq:dpblocktest} vanishes. This is the unraised assertion \eqref{eq:dpairtangent}.
\end{proof}

\begin{example}\label{ex:dplost}
The converse on field points does not extend to all dual-number pairs. Take $I=(\epsilon)$, all splitting factors and $G,\gamma$ initially the identity, $i=0$, and $P_0=D$, $P'_0=D'$, $H=1$. Change just $A$ to $1+[\epsilon]e_{ab}$ with $a\in T$, $b\notin T$. All closed equations persist and the matrix pair and marking are unchanged, so the lists agree.

The images of $\rho L$ and $\rho R$ were originally equal. They now differ, since the $b$-th column in the first image has acquired the term $\epsilon e_a$ while the second image is still the $C_1$ summand. A single upper change in the two squares of \eqref{eq:dcompare} would preserve equality of those images. Thus the pairs admit no such comparison. This example explains why an application to adjacent gallery cuts needs a separate tangent calculation.
\end{example}

\section{The geometry of rational cuts}

\subsection{Wall lattices and lengths at the cuts}\label{sec:gcut}

\sectionopening{In this subsection, we compute the lattice lengths needed to apply Section~\ref{sec:dpairs} at each cut of a mixed gallery.}

We apply Theorem~\ref{thm:dpairs} to the mixed families of Section~\ref{apj:mixed}. At a cut we take the cyclic product starting just after the cut; the factors on one side carry a coefficient Frobenius. We use one lattice per threshold of a weight flag: their simultaneous stabilizer is the Iwahori, and each ordinary first derivative we need occurs at some threshold.

The use of the wall lattices, the two consecutive lengths and the marked linear systems follows the construction of the authors credited in Section~\ref{sec:question}. We give the determinant and first-order computations explicitly.

Take the simply connected semisimple group $\mathcal G$ of Section~\ref{sec:balls} and a word $s_1\cdots s_d$ of length $d\ge1$. Let $n$ be the rank of $M$ in Lemma~\ref{lem:faithful}, and index its weights $\lambda_a$, $1\le a\le n$, in a weight basis, now \emph{with} multiplicity. Write $h_a=\pair{\lambda_a}{r}$ for the separating heights of that subsection.

The weights generate $X$, satisfy $\sum_a\lambda_a=0$ (determinant one) and are permuted with multiplicities by each reflection. For each $b$ put
\begin{equation}\label{eq:gdepth}
    d_b(a)=\one_{h_a<h_b},\qquad
    D[b]=\diag_a(\varpi^{d_b(a)}) .
\end{equation}
We use the mixed ring $\Delta(S)$, $\theta$, $\sigma$ of Section~\ref{sec:truncation}. On a reduced base
\[
 I_\varpi(S)=\{g\in\mathcal G(\Delta(S)[1/\varpi]):\
          gD[b]\Delta(S)^n=D[b]\Delta(S)^n\ \text{for all }b\}.
\]
Indeed for $h_b$ minimal $D[b]=1_n$, and
\[
                \max_b\big(d_b(a)-d_b(c)\big)=d_c(a)
\]
is the divisibility condition on entry $(a,c)$ of the flag condition of Section~\ref{sec:balls}. Here $\varpi\Delta(S)$ is essential: the constant term of $\theta$ alone does not in general detect membership in that ideal.

\subsubsection{The wall calculation}

\sectionopening{Here we compute the changes of lattice depth across a wall and hence the lengths of the inclusions used in Section~\ref{sec:gcircuit}.}

For a letter $s$ write $a_s=\beta+m_s^0\delta$, with $m_s^0=0$ for an ordinary simple root and $m_s^0=1$ for an extra letter. Choose a rational linear functional $y_s$ on the weight space with
\[
 y_s(\beta)=m_s^0,\qquad y_s(\alpha)\le i
                         \quad\text{if }\alpha+i\delta>0 .
\]
Take $y_s=0$ for an ordinary letter; for the extra letter of a factor with highest root $\theta_{\rm hi}$ take $y_s=-\pair{\cdot}{r}/\pair{\theta_{\rm hi}}{r}$ on this factor and $0$ elsewhere. The bounds hold, also for negative finite parts, since every positive root of the factor is $\le\theta_{\rm hi}$. Set
\begin{equation}\label{eq:gwall}
 w_{b,s}(a)=\lceil y_s(\lambda_a-\lambda_b)\rceil,\qquad
                       D[b,s]=\diag_a(\varpi^{w_{b,s}(a)}).
\end{equation}

\begin{lemma}\label{lem:gwall}
Every element of $I_\varpi(S)$ preserves $D[b,s]\Delta(S)^n$. For $\mu\in\SL_2(\Delta(S))$ one has
\begin{equation}\label{eq:gswap}
         D[b,s]^{-1}\sigma_s^\varpi(\mu)D[b,s]=\phi_\beta(\mu).
\end{equation}
\end{lemma}
\begin{proof}
By the unit criterion of Section~\ref{sec:truncation}, $\varpi\in\operatorname{rad}_{\rm Jac}\Delta(S)$. Hence a point with reduction in $B$ modulo $\varpi$ lies in the opposite open cell, whose inverse image contains all maximal ideals. By the ordered root products and open cell for the split group over $\Z$ with the chosen positive system \cite[Theorem 5.1.13, p.~143]{Conrad}, all its negative-root parameters lie in $\varpi\Delta(S)$, by uniqueness after reduction.

By torus conjugation a term of degree $h$ in a root parameter of type $\alpha$ in position $(a,c)$ requires $\lambda_a-\lambda_c=h\alpha$. With $i=0$ for $\alpha>0$ and $i=1$ for $\alpha<0$,
\[
                      w_{b,s}(a)-w_{b,s}(c)\le hi ,
\]
so the term is divisible by $\varpi^{hi}$. Hence the root factors and their inverses preserve $D[b,s]\Delta(S)^n$, and the torus commutes with $D[b,s]$.

If $\lambda_a-\lambda_c=h\beta$ with $h\in\Z$, then $w_{b,s}(a)-w_{b,s}(c)=hm_s^0$, since $y_s(h\beta)=hm_s^0\in\Z$. Thus conjugation in \eqref{eq:gswap} undoes the power of $\varpi$ in either root parameter and fixes the torus. Locally $\SL_2$ is generated by the two unipotents and the diagonal torus (eliminate with a unit in the first column, using the signed interchange, itself a product of unipotents), and these local identities give \eqref{eq:gswap} over $\Delta(S)$.
\end{proof}

For $m_a=\pair{\lambda_a}{\beta^\vee}$ define
\begin{equation}\label{eq:gdegree}
 q_{b,s}=\sum_a\big(w_{b,s}(a)-d_b(a)\big)m_a,\qquad
                   A_s=2\sum_{b=1}^n q_{b,s}.
\end{equation}
Then $q_{b,s}\ge0$ and $A_s\in2\Z_{>0}$. Indeed $s_\beta$ sends $m_a\mapsto-m_a$ and $w_{b,s}(a)\mapsto w_{b,s}(a)-m_s^0m_a$; pairing the sum with its reflection gives
\[
 2q_{b,s}=\sum_a\left(m_s^0m_a+
     \one_{\pair{s_\beta\lambda_a}{r}<h_b}-d_b(a)\right)m_a .
\]
For an ordinary letter $\pair{s_\beta\lambda_a}{r}<h_a$ if $m_a>0$ and $\pair{s_\beta\lambda_a}{r}>h_a$ if $m_a<0$, so each summand is $\ge0$. For an extra letter use $m_a\in\Z$ and $\big|\one_{\pair{s_\beta\lambda_a}{r}<h_b}-d_b(a)\big|\le1$. In either case the summand $a=b$ is $>0$ if $m_b>0$, and $m_b>0$ for some $b$ by spanning and reflection.

\begin{example}\label{ex:gwalla}
In the standard representation of $\SL_2$ take the weights $\omega,-\omega$ in this order; the depths at $b=1,2$ are $(0,1),(0,0)$. At the ordinary wall $w_{1,s}=w_{2,s}=0$, so $(q_{1,s},q_{2,s})=(1,0)$. At the extra wall $y_s(2\omega)=-1$, the wall depths are $(0,1),(-1,0)$ and $(m_1,m_2)=(-1,1)$, so $(q_{1,s},q_{2,s})=(0,1)$. In both cases $A_s=2$.

This uses both end vertices of the alcove; the hypothesis on the finite diagram in Theorem~\ref{apj:rules} excludes it from that application.
\end{example}

\subsubsection{Simultaneous choices}\label{sec:gsize}

\sectionopening{Here we choose the residue field bound and the lattice depths in the order required for the simultaneous constructions of Section~\ref{sec:gcircuit}.}

We fix the order of the choices; $b$ is a weight index and $b_{\rm num}$ the integer of Lemma~\ref{api:num}, with $A_l=A_{s_l}$ there. These numbers and
\[
       g\ge b_M,\qquad |w_{b,s}(a)-d_b(a)|\le g+1
                              \quad\text{for all }a,b,s
\]
can be fixed integrally before choosing either residue cardinality or ramification. Use the parameters of Section~\ref{sec:distance}, writing $N_{\rm pre}$ for its bound on the initial segment. Put
\begin{equation}\label{eq:gsize}
 \begin{aligned}
    R&\ge\max\big(100(n_0(d)+d+1),4N_{\rm pre}\big),
                  & E_*&=gR, & c_0&=b_Md,\\
    \ell_0&=g+1, &h_0&=gd+2, &H&=2\ell_0d+h_0,\\
    K&=nH, & \rho_*&=5E_*, & W_*&=2\rho_*+4H .
 \end{aligned}
\end{equation}
Let $N_{\rm pre}$ also cover the initial segments of Section~\ref{api:balls}. In addition to earlier bounds impose, with $N$ the linear rank and $m$ as in Section~\ref{sec:zip},
\begin{equation}\label{eq:groom}
 \begin{gathered}
 Q=p^f,\quad f\ge4,\qquad
 e\ge\max(100E_*,W_*+K+1),\\
             N=en,\qquad m=nW_*,\qquad N\ge2m^2+m+3 .
 \end{gathered}
\end{equation}
For the application to Theorem~\ref{apj:rules} also require
\[
 b_{\rm num}>3d(d+1)\max_l A_l\max_{i,l}|p_{il}|,\qquad
                             Q\ge b_{\rm num}^{d+1}.
\]
The lower bounds on $e$ in \eqref{eq:groom}, including the rank condition, are independent of $Q$. For finitely many words take common maxima and a common $H$, increasing $h_0$ for shorter words so that still $h_0\ge gd+2$ and $H=2\ell_0d+h_0$.

Write $\mathcal R$ for restriction from $\Delta(S)$ to $W(S)$ in the power basis, using $n$ weight indices and $e$ layers numbered $0,\ldots,e-1$. Write $j_F$ for the corresponding inclusion on $\mathcal G(F)$ over $F_0$ and
\[
                      \Pi_a=\mathcal R(\varpi^a 1_n)\qquad(a\ge0).
\]
Apply Proposition~\ref{prop:paired} with $D=4$ in these coordinates and small-group trace depth at least that of \eqref{eq:separation}, enlarged if needed (by the same compactness calculation) to clear traces and inverse traces through bound $100E_*$. Thus $j_F(\Gamma)\subseteq\Gamma'$ and the hypotheses of Section~\ref{sec:display} hold. We use both implications of Proposition~\ref{prop:paired}.

For $t'\in\{K,K+1\}$ fix $t'$ coordinate indices $T$ in layers $\ge W_*$; this is possible as $n(e-W_*)\ge K+1$, and $1\le t'\le m$. Put $D_T=pE_T+1-E_T$, with $E_T$ the projection onto these coordinates. Take the lists of Theorem~\ref{thm:dpairs} for $t'=K,K+1$, of degrees $d_-,d_+$, fixed for all thresholds and cuts. The degrees may depend on the group and the field, but enter none of the preceding lower bounds.

\subsection{Marked pairs from a mixed gallery}\label{sec:gcircuit}

\sectionopening{In this subsection, we use the wall lattices of Section~\ref{sec:gcut} to associate a marked pair of inclusions to every cut of a mixed gallery.}

Consider a family $x$ over $(S,J)$ as in \eqref{apj:family}, with initial $h_x$, step matrices $M_l=\sigma_{s_l}^\varpi(\mu_l^x)$ and terminal trivialization $D_x$. In particular $S$ is reduced noetherian, complete and separated for the radical ideal $J$. Write $r_j=h_x M_1\cdots M_j$. Assume there is $a_x\in\mathcal G(F)$, fixed for the whole family, with $a_x^{-1}D_x$ of bound $\le4E_*$; this covers all the families of Section~\ref{apj:consequence}.

\subsubsection{The circuit and its marking}

\sectionopening{Here we start the cyclic product at a chosen cut and construct the marking required in Section~\ref{sec:dpairs}.}

At cut $0\le j\le d$ put
\begin{equation}\label{eq:gcircuit}
   P_{x,j}=\sigma(r_j^{-1}r_d)r_j,\qquad
                          Z_{x,j}=D_x r_d^{-1}r_j .
\end{equation}
Over $S/J$ we have $Z_{x,j}=\sigma(D_x)r_j$. For each threshold $b$ put
\begin{equation}\label{eq:gmatrix}
 \begin{aligned}
    B_{x,b,j}&=\varpi^H D[b]^{-1}P_{x,j}^{-1}D[b],
       & G_{x,b,j}^{\rm mix}&=\varpi^{\rho_*}a_x^{-1}Z_{x,j}D[b],\\
    L&=\Pi_H,\qquad R'=\mathcal R(B_{x,b,j}),
       &G&=\mathcal R(G_{x,b,j}^{\rm mix}),\qquad \gamma=j_F(a_x).
 \end{aligned}
\end{equation}
Here $R'$ is the right inclusion of Section~\ref{sec:display} (not the radius). Write $B_1\mid B_2$ if $B_2=B_1C$ with $C$ integral. Then
\begin{equation}\label{eq:gdiv}
        R'\mid\Pi_{2H},\qquad G\mid\Pi_{2\rho_*},\qquad
                         GL\mid\Pi_{2\rho_*+H}.
\end{equation}
Indeed $r_j^{-1}r_d=M_{j+1}\cdots M_d$, so $P_{x,j}$ has bound $c_0$, $D[b]^{-1}P_{x,j}^{-1}D[b]$ has bound $c_0+1\le H$, and $a_x^{-1}Z_{x,j}D[b]$ has bound $\le4E_*+2c_0+1\le\rho_*$. This gives integrality; multiplying by the padded inverses gives the first two divisibilities, and the third follows as scalar shifts commute with restricted matrices.

Modulo $J$ the equation $\sigma(D_x)r_d=D_x$ gives
\[
         \sigma(Z_{x,j})P_{x,j}=\sigma(D_x)r_j=Z_{x,j} .
\]
As $\sigma(a_x)=a_x$, this yields $\sigma(GL)=GR'$ modulo $W(J)$; here $S/J$ is reduced, so $\Delta(S/J)\hookrightarrow\Delta(S/J)[1/\varpi]$. Choose
\begin{equation}\label{eq:gwitness}
                P_0=\Pi_{W_*},\qquad
        P'_0=\mathcal R(p\varpi^{-W_*}1_n).
\end{equation}
Then $P_0P'_0=p$ by \eqref{eq:groom} and $GL\mid P_0$ by \eqref{eq:gdiv}.

For $Y\in M_n(\Delta(S))$, $\det\mathcal R(Y)$ is the norm of $\det Y$: over arbitrary $\Delta(S)$ this is a polynomial identity in independent power-basis coordinates over $O_0$, checked over a splitting field of $F/F_0$, where restriction becomes a direct sum over embeddings and the polynomial ring injects.

By the relation for $\varpi^e$ in Section~\ref{sec:truncation} the norm of $\varpi$ has $p$-valuation one; as group matrices have determinant one, $\det\gamma=1$ and
\begin{equation}\label{eq:glabel}
  \det L\sim p^K,\qquad \det R'\sim p^K,\qquad
  \det P_0\sim p^m,\qquad
  \det G\sim p^{i_b},\quad i_b=n\rho_*+\sum_a d_b(a),
\end{equation}
where $\sim$ is equality up to a unit. Thus $v(x)$ of Section~\ref{sec:display} has valuation $i_b$, independent of $j,x$, and $i_b+K$ before the normalization in \eqref{eq:dpairwindow}.

\subsubsection{Specifying the cokernel bases}

\sectionopening{Here we choose bases of the two cokernels over the Witt ring so that the minors of Section~\ref{sec:dpairs} can be computed in the prescribed order.}

We need factorizations with the prescribed minors of \eqref{eq:dcompare}; this is a question over $W(S)$, useful also after mapping to rings where $p$ has torsion.

\begin{lemma}\label{lem:gsplit}
Let $S$ be a $k$-algebra and $B$ an $N\times N$ matrix over $W(S)$ with $B\mid\Pi_{W_*}$ and $\det B\sim p^{t'}$. Let $X$ be $t'$ columns spanning $\operatorname{coker}(\rho B)$ over $S$, and $T$ an ordered set of $t'$ coordinate indices in layers $\ge W_*$. Then $B=AD_TA'$ with $A,A'$ integral invertible and the $T$-columns of $\rho A$ representing the classes of $X$ in order. In particular these classes are a basis.
\end{lemma}
\begin{proof}
Let $E^0$ be the inclusion of the coordinate space on $T$. Its columns lie in $\operatorname{im}\rho\Pi_{W_*}$ (multiplication by $t^{W_*}$ in $S[t]/(t^e)$), hence in $\operatorname{im}\rho B$; adding multiples of them to $X$ we may assume $(E^0)^{\mathsf t}X=1$. By spanning,
\[
                           XC+(\rho B)Y=1 .
\]
Let $A$ have $T$-columns lifting $X$ and, in the complementary coordinates, the columns of $B\widetilde Y$, where $\widetilde Y$ is a Witt lift of $Y$. After $\rho$, projection along $X$ onto $\ker(E^0)^{\mathsf t}$ sends the latter columns to the complementary standard basis, so $\rho A$, hence $A$, is invertible. As $B\mid p$, $AD_T=BV$ with $V$ integral.

Determinants give $p^{t'}\det A=p^{t'}u\det V$ with $u$ a unit, and the digit of index $t'$ and \eqref{eq:wittshift} show that $(\rho\det V)^{p^{t'}}$ is a unit. Hence $V$ is invertible and $A'=V^{-1}$. The cokernel claim follows by reduction.
\end{proof}

For $L$ use the coordinate columns of layers $0,\ldots,H-1$ in a fixed order. For $R'$ factor $B_{x,b,j}$, from left to right, as follows.
\begin{enumerate}[label=(\roman*)]
\item Use the inverse steps $j,\ldots,1$, in decreasing order, each in the form below.
\item Insert $\varpi^{h_0}1_n$ followed by $D[b]^{-1}h_x^{-1}D[b]$.
\item Use the inverse steps $d,\ldots,j+1$, in decreasing order, applying $\sigma$ to their factors.
\end{enumerate}
At step $l$ the form before any twist is
\begin{equation}\label{eq:gstep}
  \diag_a(\varpi^{\ell_0+w_{b,s_l}(a)-d_b(a)})
  \ \phi_{\beta_l}((\mu_l^x)^{-1})\
  \diag_a(\varpi^{\ell_0+d_b(a)-w_{b,s_l}(a)}).
\end{equation}
Its exponents are $\ge0$ since $|w_{b,s}(a)-d_b(a)|\le g+1=\ell_0$, and by Lemma~\ref{lem:gwall} it equals $\varpi^{2\ell_0}D[b]^{-1}M_l^{-1}D[b]$. By the inverse of \eqref{eq:gcircuit} the whole product is $B_{x,b,j}$, also when a step list is empty.

After restriction, a diagonal factor of depths $c_a$ gets the columns in layers $0\le i<c_a$ at each $a$, in a fixed order; they span the first-digit cokernel by \eqref{eq:wittflat}. An invertible factor gets the empty list. For $B_1B_2$ with lists $X_1,X_2$ take
\begin{equation}\label{eq:gconcat}
                           (X_1,\ (\rho B_1)X_2).
\end{equation}
It spans (subtract combinations of the first, then of the second list), and has length $n(2\ell_0d+h_0)=K$. Each partial product has determinant $\sim p^{\ell}$, $\ell$ the length of its list, and divides some $\Pi_a$ with $a\le4\ell_0d+h_0\le2H$, since a diagonal factor divides the shift by its maximal depth and shifts commute with restricted matrices. Thus Lemma~\ref{lem:gsplit} applies, with subsets of these coordinate indices for shorter products.

If invertible changes intertwine the two factors with a common intermediate change, the induced matrix on the concatenated cokernel is block triangular: the first list maps to the prescribed combinations of the new first list modulo the image of the new first factor, which modulo the new product is spanned by the second part of \eqref{eq:gconcat}; the second part maps by the second change followed by the new first factor. Hence the diagonal blocks are the two cokernel changes and, with the same ordering convention on both sides, the determinants multiply without sign.

Thus \eqref{eq:gmatrix} with these lists is a marked pair $\mathcal X_{x,b,j}$ of length $K$. Its values are independent of the lifts of the prescribed bases and of $a_x$: take both changes in \eqref{eq:dcompare} equal to the identity; the two minors are one, and
\[
                     \gamma G=\mathcal R(\varpi^{\rho_*}Z_{x,j}D[b])
\]
in the rational ring; the equality after clearing denominators holds as the base is reduced. The same comparisons give naturality for maps of reduced families, even with a different rational reference on the target.

\subsubsection{Adding one column}

\sectionopening{Here we enlarge the marked pair by one column to obtain functions that detect the rational cuts of Section~\ref{sec:gorder}.}

Write $\mathcal X=\mathcal X_{x,b,j}$ and also allow twists $\mathcal X^{(a)}$ obtained by applying $\sigma^a$ to the matrices, with $Q^a$-powers on the prescribed columns, keeping the rational data fixed. We may pass to any quotient $S/J^u$ and any algebra over it with the induced nilpotent ideal. First take a tuple $v$ of length $K$ with a unit entry.

Extend it by zeros off the first $H$ layers, in the order used for $L$. Complete it to a basis of covectors using the standard coordinate forms away from the pivot and lift the resulting matrix to $g_v\in\GL_N(W(S))$, so that $e_1^{\mathsf t}\rho(g_v)$ is the extended vector. The same notation applies over these quotients and the algebras over them. For $D_o=\diag(p,1,\ldots,1)$ form
\begin{equation}\label{eq:gplus}
            C_v=\sigma(g_v^{-1})D_o,\qquad
            L^+=LC_v,\qquad R^+=R'\sigma(C_v)
\end{equation}
with $G,\gamma,i_b$ unchanged. Append the column $\rho\sigma(g_v^{-1})e_1$ for $C_v$, and its twist for $\sigma(C_v)$, using \eqref{eq:gconcat}; before composition these are single-column bases of the two cokernels, as $\rho D_o=\diag(0,1,\ldots,1)$.

Since $\rho\Pi_H$ has image in layers $\ge H$, $e_1^{\mathsf t}\rho(g_v\Pi_H)=0$, so $e_1^{\mathsf t}\sigma(g_v\Pi_H)$ is divisible by $p$ by \eqref{eq:wittshift}. Hence $C_v\mid\Pi_H$, by twisting $\sigma(C_v)\mid\Pi_H$, and
\[
    L^+\mid\Pi_{2H},\qquad R^+\mid\Pi_{3H},\qquad
                                  GL^+\mid\Pi_{2\rho_*+2H}.
\]
For the second use $R^+\mid R'\Pi_H=\Pi_HR'$ and \eqref{eq:gdiv}; no commutation with $C_v$ is needed. Right multiplication of $\sigma(GL)=GR'$ by $\sigma(C_v)$ gives $\sigma(GL^+)=GR^+$ on the marked quotient. Now $\det L^+\sim\det R^+\sim p^{K+1}$; Lemma~\ref{lem:gsplit} with the indicated spanning lists gives both factorizations in the coordinate indices for $K+1$, \eqref{eq:gwitness} works for both lengths, and the valuation before normalization is $i_b+K+1$.

Length $K$ suffices for the blocks of Theorem~\ref{apj:rules}; length $K+1$ imposes further vanishing at a specified position with the same weight for every entry of a block. Its dependence on $v$, including independence of the pivot and of $g_v$, is determined in Proposition~\ref{prop:grow}.

\subsection{Transformation of the cut coordinates}\label{sec:gcompar}

\sectionopening{In this subsection, we determine how the coordinates of Section~\ref{sec:gcircuit} transform under a change of representatives and passage to the next cut.}

For $U\in M_n(\Delta(S))$ let $[U]_H$ be multiplication by $\theta(U)$ on $(S[t]/(t^H))^n$, using the order of the first $H$ layers in Section~\ref{sec:gcircuit}. Thus $[U]_H$ is the action of $\rho\mathcal R(U)$ on the quotient formed by those layers. For a pair $\mathcal X$ of that subsection put $B_{\mathcal X}=B_{x,b,j}$ and $T_{\mathcal X}=[B_{\mathcal X}]_H$, and use their twists for twisted pairs.

We first consider comparisons $\mathcal X\to\mathcal Y$ as in \eqref{eq:dcompare} with
\[
               b_{\rm map}=l_{\rm map}=\mathcal R(U),\qquad
                      U\in\SL_n(\Delta(S)).
\]
In particular
\begin{equation}\label{eq:ginter}
 U B_{\mathcal X}=B_{\mathcal Y}\sigma U,\qquad
        [U]_H T_{\mathcal X}=T_{\mathcal Y}[\sigma U]_H .
\end{equation}
The first identity follows from its restriction by reading the columns of layer zero. The left minor is $\alpha=1$, since $[U]_H$ acts by $\theta(U)(0)$ on each successive layer; write $u=\beta$ for the right minor. Thus for the length $K$ list $b_a(\mathcal X)$, $a$ running over the fixed list of sections,
\begin{equation}\label{eq:gshort}
                     b_a(\mathcal Y)=u^{d_-} b_a(\mathcal X).
\end{equation}

\subsubsection{Comparison after a change of trivialization}

\sectionopening{Here we compute the right minor of Section~\ref{sec:dpairs} in terms of the torus elements comparing two presentations of a path.}

\begin{proposition}\label{prop:gdet}
For families $x,y$ as in Theorem~\ref{apj:fixed}, with its notation $i_j,t_j,u_l,\delta$, there is such a comparison
\begin{equation}\label{eq:gfromy}
    \mathcal X_{y,b,j}^{(1)}\longrightarrow\mathcal X_{x,b,j}^{(1)},
        \qquad U=D[b]^{-1}\sigma(i_j)D[b] .
\end{equation}
Its right minor is
\begin{equation}\label{eq:gright}
        u=\prod_{l=1}^d u_l^{q_{b,s_l}\varepsilon_{jl}},
        \qquad
         \varepsilon_{jl}=
             \begin{cases}1& l\le j,\\ Q& l>j.\end{cases}
\end{equation}
\end{proposition}
\begin{proof}
Write $i_j=r_j(x)^{-1}\sigma(\kappa)r_j(y)$. By \eqref{apj:change}, $i_d=\kappa$ and $\sigma(i_j)\in I_\varpi(S)$ for all $j$, so $U\in\SL_n(\Delta(S))$. Direct substitution gives
\begin{equation}\label{eq:grotate}
 \begin{aligned}
        P_{y,j}&=\sigma(i_j)^{-1} P_{x,j} i_j,\\
        Z_{y,j}&=\delta Z_{x,j} i_j \qquad\text{over the residue field}.
 \end{aligned}
\end{equation}
Indeed
\[
    r_j(y)^{-1}r_d(y)=i_j^{-1}r_j(x)^{-1}r_d(x)\kappa.
\]
Applying $\sigma$ and multiplying by $r_j(y)$ gives the first identity over the full ring; the inverse suffix and $D_y=\delta\bar D_x\bar\kappa$ give the second. Inverting and twisting the first gives \eqref{eq:ginter} for the indicated arrow; the other square follows by commutation with $\Pi_H$.

The last relation of \eqref{eq:dcompare} uses $j_F(\delta^{-1})\in\Gamma'$, by the once-twisted second identity of \eqref{eq:grotate}. This explains the direction of the arrow and the twist, needed even if $i_j$ has no integral representative.

Contribution of a diagonal factor: let $i\in I_\varpi(S)$ preserve two lattices of depths $a_0(c),a_1(c)$ with diagonal matrices $D_0,D_1$, and take the factor $\varpi^sD_0^{-1}D_1$ with exponents $e_c=s+a_1(c)-a_0(c)\in[0,e]$; it intertwines $D_0^{-1}iD_0$ on the target with $D_1^{-1}iD_1$ on the source. If $t_i$ is the torus value of $i$, its determinant on the first-digit cokernel is
\begin{equation}\label{eq:gomitted}
                      \prod_c\lambda_c(t_i)^{a_1(c)-a_0(c)} .
\end{equation}
Indeed order the omitted basis vectors $(c,v)$, $0\le v<e_c$, increasingly by absolute depth $v+a_0(c)$, then by height. A nonzero entry of the induced map from $(c,v)$ to $(a,v')$ has $v'+a_0(a)\ge v+a_0(c)$: if $a_0(c)>a_0(a)$ the conjugated coefficient is divisible by $\varpi^{a_0(c)-a_0(a)}$, and otherwise $v'\ge v$. Equality requires the coefficient of degree zero in $\theta(i_{ac})$, as $\theta$ respects multiplication by nonnegative powers of $\varpi$; a division by $\varpi^b$, $b>0$, would force $v'=v-b$, which is impossible. At equal depth a nondiagonal Borel contribution strictly raises the height, and on a weight space the torus acts by a scalar.

Thus the matrix is triangular with diagonal entries $\lambda_c(t_i)$ of multiplicity $e_c$, and $\prod_c\lambda_c(t_i)^{e_c}=\prod_c\lambda_c(t_i)^{a_1(c)-a_0(c)}$, i.e.\ \eqref{eq:gomitted}, since $\sum_c\lambda_c=0$.

For the initial segment of \eqref{eq:gfromy} use
\[
           i_l M_l(y)^{-1}=M_l(x)^{-1} i_{l-1}
\]
after applying $\sigma$. By \eqref{eq:gswap} the middle unit in \eqref{eq:gstep} connects the actions on the corresponding wall lattice, with determinant one on its zero cokernel. The first diagonal has $(a_0,a_1)=(d_b,w_{b,s_l})$ and torus $t_l$, the last $(a_0,a_1)=(w_{b,s_l},d_b)$ and torus $t_{l-1}$. By \eqref{eq:gomitted} and the product rule for \eqref{eq:gconcat} the contribution is
\[
         \prod_a\lambda_a(t_l t_{l-1}^{-1})^{w_{b,s_l}(a)-d_b(a)}
                              =u_l^{q_{b,s_l}},
\]
using $t_l=t_{l-1}\beta_l^\vee(u_l)$ in \eqref{api:changerule}. The uniform shift has $a_0=a_1$, and its middle unit connects $i_0$ to $\sigma(i_d)$ before the common twist, as $i_0=h_x^{-1}\sigma(i_d)h_y$. Each suffix step carries one more $\sigma$ and so contributes $u_l^{Qq_{b,s_l}}$. This gives \eqref{eq:gright}, including the two end cuts.
\end{proof}

\subsubsection{Consecutive cuts and changes of coefficient ring}

\sectionopening{Here we compare the two marked pairs of Section~\ref{sec:gcircuit} on the entire hypersurface $X_l=0$ at a stationary step and check compatibility with base change.}

Let $z$ be a path over $k$ with a stay in position $l$, and set $X_l=0$ in the deformation \eqref{apj:bend}. Then $M_l$ is constant and lies in $I_\varpi(k)$: the lower left entry of $\mu_l^z$ vanishes on the residue field, hence lies in $\varpi\Delta(k)$, which for an ordinary letter is the Borel reduction.

For an extra letter, conjugation by $\diag(\varpi,1)$ puts the upper entry in $(\varpi)$, leaves the lower entry integral, and maps the lower root to the positive highest root. In both cases $M_l$ preserves every lattice of \eqref{eq:gdepth}, and $r_l=r_{l-1}M_l$ gives
\begin{equation}\label{eq:gstays}
                P_{x,l}=\sigma(M_l)^{-1} P_{x,l-1} M_l,
                  \qquad Z_{x,l}=Z_{x,l-1}M_l .
\end{equation}
Consequently there is a comparison
\[
    \mathcal X_{x,b,l}\longrightarrow \mathcal X_{x,b,l-1},
                    \qquad U=D[b]^{-1}M_lD[b]
\]
over all of $k[[X_1,\ldots,X_d]]/(X_l)$, with arithmetic element one; we need only that its right minor is a unit common to the list. For a general reduced family with zero residue move, $\theta$ maps the lower left entry into $t\,S[t]/(t^e)$; subtracting a multiple of $\varpi$ and applying \eqref{eq:wittker} gives divisibility by $\varpi$ after $\sigma$, so the once-twisted comparison exists on this locus.

Direct comparison. Pull two reduced families with the same word back to a common complete $k$-algebra $T'$, carrying both ideals of definition into an ideal for which $T'$ is complete and separated. Suppose their data $h_x$, $\mu_l^x$ agree over the entire mixed ring of $T'$, and the terminal trivializations agree modulo the radical of this ideal.

Then the pairs at corresponding cuts have identity comparisons with both minors one. For the only potential division in the right inclusion, combine the central shift with the following unit; their product has entries
\[
                 \varpi^{h_0+d_b(c)-d_b(a)}(h_x^{-1})_{ac},
\]
with nonnegative exponents. The added columns are those of the shift, so matrices and ordered columns agree over $T'$ without cancelling $\varpi$; clearing finitely many rational denominators in the terminal trivializations gives the last equation of \eqref{eq:dcompare} on the reduction. The same argument, using identities over the rings themselves, applies to coefficient twists and to \eqref{eq:gplus} with a common completion of $v$ to a basis.

\subsubsection{One common list of indices}\label{sec:gshort}

\sectionopening{Here we put the coordinates at every cut in a common order so that the comparisons of Section~\ref{sec:gtests} use corresponding entries.}

Fix an integer $m_-\ge1$ and put $c=m_-d_-/2$, integral since $d_-$ is even. For each threshold and each cut take the following list in the same order, evaluated on $\mathcal X=\mathcal X_{x,b,j}$,
\begin{equation}\label{eq:gshortlist}
                    b_a(\mathcal X)^{\,m_--1} b_{a'}(\mathcal X)
                                    \quad\text{for all }a,a'.
\end{equation}
For $m_-=1$ this is the original list, with the redundant first index suppressed. We also allow additional natural entries at each threshold, indexed alike across the cuts and transforming by $u^{2c}$ under every comparison \eqref{eq:ginter}; by \eqref{eq:gshort}, $u^{2c}$ is the multiplier of \eqref{eq:gshortlist}. Let $C_j$ be the list of all products of one entry at each threshold.

These are rules as in Section~\ref{apj:consequence}, of step weight $E(e_j)$ in \eqref{api:weight}. Naturality follows from the construction of the ordered columns and independence of choices. For the powered comparison on $S$, give the target ring the structural map from $k$ precomposed with $\lambda\mapsto\lambda^Q$; then the $Q$-power map from the original ring to this target is a $k$-algebra map sending the defining ideal into itself.

It fixes $\kappa$ and induces $\sigma$ on coefficients of the mixed ring, so by naturality the $Q$-th powers of the \emph{values} are the evaluations on the twisted data with the new scalar structure (twisting the matrices with fixed $k$-structure would not justify this). Applying \eqref{eq:gfromy} on the new target, \eqref{eq:gright} and \eqref{eq:gdegree} give
\begin{equation}\label{eq:gmult}
 C_j(y)^Q=
       \left(\prod_l u_l^{-2c\varepsilon_{jl}\sum_b q_{b,s_l}}\right)C_j(x)^Q
       =\left(\prod_l u_l^{-c A_l\varepsilon_{jl}}\right)C_j(x)^Q .
\end{equation}
The negative sign comes from the direction of \eqref{eq:gfromy}. At a stay the untwisted comparison after \eqref{eq:gstays} makes the lists at the two cuts proportional by a single unit on the hypersurface, as all constituents at a threshold have the same multiplier; thus they satisfy \eqref{api:matched} with corresponding indices.

\subsection{The three gallery conditions}\label{sec:gtests}

\sectionopening{In this subsection, we prove that the cut coordinates of Section~\ref{sec:gcompar} separate gallery orbits, detect tangent vectors and agree projectively at stationary steps.}

\begin{theorem}\label{thm:gblocks}
Use the choices \eqref{eq:gsize}--\eqref{eq:groom} and the arithmetic pair of Section~\ref{sec:gsize}. The cut blocks of Section~\ref{sec:gshort}, even with just the entries \eqref{eq:gshortlist} at each threshold, satisfy (i)--(iii) of Theorem~\ref{apj:rules} for every $m_-\ge1$, with $A_l$ as in \eqref{eq:gdegree} and $c=m_-d_-/2$.

In particular let $d\ge2$, let all letters occur, let the finite diagram have no isolated vertices and impose the additional bound on $Q$ in Section~\ref{sec:gsize}. For the galleries of Section~\ref{api:balls} we obtain the normal projective $d$-fold, smooth along the prescribed support, of Theorem~\ref{apj:main}. On it the two-move locus has the ample flag of Theorem~\ref{api:flag}.

The tower maps use the common Frobenius relabelling of Theorem~\ref{apj:rules}. Proposition~\ref{apj:oneopen} and, for an action as in Corollary~\ref{api:row}, Corollary~\ref{apj:use} hold on this model.
\end{theorem}

\subsubsection{One arithmetic element for the entire list}

\sectionopening{Here we show that the comparisons of Section~\ref{sec:dpairs} at the individual cuts come from a single arithmetic element acting on the whole gallery.}

At a path over $k$ each threshold has some $b_a\ne0$ by Theorem~\ref{thm:dpairs}, and the corresponding pure terms ($a'=a$) give a nonzero product in $C_j$. Dividing by it the product obtained by replacing $b_a^{m_-}$ with $b_a^{m_--1}b_{a'}$ at one threshold gives $b_{a'}/b_a$ there, on the unit chart over every coefficient ring. Hence even when $p\mid m_-$ these products still detect all first derivatives.

Let $x,y$ have proportional blocks at every cut. The same pure terms are nonzero at both, so the short lists are proportional for each pair $(b,j)$. The valuations agree by \eqref{eq:glabel}, so Theorem~\ref{thm:dpairs} gives comparisons $\mathcal X_{x,b,j}\to\mathcal X_{y,b,j}$, a priori with different arithmetic elements $\eta_{b,j}\in\Gamma'$ and with the general comparing invertibles of \eqref{eq:dcompare}, not necessarily from the mixed group.

Put $A_0=O_0^N$, $A_x=j_F(a_x)A_0$, and let $A_{x,k}$ be its extension to $W(k)$, with the same reference $a_x$ (resp.\ $a_y$) at every threshold and cut. By \eqref{eq:gdiv}, $G_x\mid\Pi_{2\rho_*}\mid p$, and hence
\[
            p A_{x,k}\subseteq\gamma_xG_x W(k)^N\subseteq A_{x,k}.
\]
The marking equation carries this intermediate lattice under $\eta_{b,j}$ to the corresponding one at $y$. Therefore for every candidate $\eta=\eta_{b,j}$,
\begin{equation}\label{eq:gnear}
                p A_y\subseteq\eta A_x\subseteq p^{-1}A_y .
\end{equation}
The inclusions descend from $W(k)$ by checking basis matrices and using $F_0\cap W(k)=O_0$. Two candidates satisfy $p^2 A_x\subseteq\eta_1^{-1}\eta_2 A_x$, so agree by the first implication of Proposition~\ref{prop:paired}. The second implication applied to \eqref{eq:gnear} gives $\eta=j_F(\delta)$ for $\delta\in\Gamma$.

Let $C_{x,j}^{\rm ch}=\sigma(D_x)r_j(x)$ be the chamber representative. The marking equation now forces the upper comparison matrix: cancelling the padding $\varpi^{\rho_*}$ in the mixed group of invertible matrices over the field gives
\[
     b_{\rm map}=\mathcal R\left(
       D[b]^{-1}(C_{y,j}^{\rm ch})^{-1}\delta C_{x,j}^{\rm ch} D[b]\right).
\]
Cancellation is valid once the arithmetic element is identified, as all three restricted factors then commute with the scalar shift. Integrality of $b_{\rm map}^{\pm1}$ gives the mixed integrality by considering the columns of layer zero, and taking all $b$ gives $(C_{y,j}^{\rm ch})^{-1}\delta C_{x,j}^{\rm ch}\in I_\varpi(k)$ by \eqref{eq:gdepth}.

Thus a single $\delta\in\Gamma$ takes the entire ordered list at $x$ to that at $y$. Conversely, given such an element, Theorem~\ref{apj:fixed} with zero maximal ideal and \eqref{eq:gmult} give proportionality, the $Q$-power being an automorphism of $k$. This proves (i).

\subsubsection{An ordinary derivative at each cut}

\sectionopening{Here we use the cut ratios of Section~\ref{sec:gcompar} over $k[\epsilon]/(\epsilon^2)$ to recover the ordinary tangent directions of the path.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:gblocks}]
In the deformation of a path $z$ substitute $X_i=\epsilon v_i$ with $v_i\in k$, $\epsilon^2=0$, and suppose all blocks are projectively stationary. By the ratio calculation on the unit charts each length $K$ list is stationary, so the condition \eqref{eq:dpairtangent} holds by Theorem~\ref{thm:dpairs}. The factorizations over this ring are images of those on the reduced power series ring, so $\varpi$ need not be regular on the new ring.

Suppose inductively $v_i=0$ for $i<l$, and use cut $j=l$, whose initial segment begins with the inverse step $l$. Steps $i<l$ are constant by induction, and steps $i>l$ carry $\sigma$ on their coefficients, which kills the square-zero change. In \eqref{eq:gstep} the inverse of the bend lies to the left of $(\mu_l^z)^{-1}$, so for each threshold $b$ the mixed right matrix over this ring is
\begin{equation}\label{eq:gtangent}
 \begin{aligned}
          B&=\diag_a(\varpi^{f_a}) X M',\qquad
                   f_a=\ell_0+w_{b,s_l}(a)-d_b(a),\\
          X&=x_{-\beta_l}(-[\epsilon v_l]),\qquad
                       M'\in M_n(\Delta(k)).
 \end{aligned}
\end{equation}
Here $x_{-\beta_l}$ is the linked negative root parametrization; $X$ is independent of $b$, and the factors forming $M'$, including the initial Iwahori contribution, are integral and constant. Thus \eqref{eq:gtangent} specializes a product of integral matrices.

At $\epsilon=0$, $B_0\mid\varpi^{2H}1_n$ before restriction, by the bound used in \eqref{eq:gdiv}; as $e\ge2H$ choose $Y$ over $\Delta(k)$ with $B_0Y=\varpi^e1_n$. Cancelling the diagonal over this discrete valuation ring gives
\[
                            M'Y=\diag_a(\varpi^{e-f_a}).
\]
Write $\rho\mathcal R(B)=R_0+\epsilon R_1$. Since $\theta(\varpi^e)=0$, $R_0\rho\mathcal R(Y)=0$, and the derivative condition gives $R_1\rho\mathcal R(Y)=0$. Hence $\rho\mathcal R(BY)=0$; its columns of layer zero and \eqref{eq:gtangent} give
\[
           t^{e+f_a-f_c}\theta(X_{ac})=0
                  \quad\text{in }(k[\epsilon]/(\epsilon^2))[t]/(t^e).
\]
Hence $\theta(X_{ac})(0)=0$ whenever $f_a<f_c$, since $1,t,\ldots,t^{e-1}$ is a free basis.

A nonidentity contribution of the root subgroup in position $(a,c)$ requires $\lambda_a-\lambda_c=-h\beta_l$ with $h\in\Z_{>0}$. Take $b=c$. For an ordinary letter $w_{c,s_l}(a)=w_{c,s_l}(c)$ and $d_c(a)=1>d_c(c)$; for an extra letter $w_{c,s_l}(a)=w_{c,s_l}(c)-h$ and $d_c(a)\ge d_c(c)=0$. In either case $f_a<f_c$, so $x_{-\beta_l}(-\epsilon v_l)=1$ over the dual numbers.

The root line is a closed immersion by \cite[Theorem 4.1.4, p.~110]{Conrad}, applied to the split maximal torus with the chosen root generator over $\Z$ and then by base change. The matrix realization is a closed immersion by Lemma~\ref{lem:faithful}. Hence $v_l=0$ even in bad characteristic. This proves the induction and (ii).

Condition (iii) is the comparison on the hypersurface in Section~\ref{sec:gshort}, with unit entries on each side by (i). Under the extra hypotheses of the theorem, apply Theorem~\ref{apj:rules} with \eqref{eq:gmult} and the common indexing just constructed; the added block there retains the individual subset terms of \eqref{api:added}. Thus the finite morphism and completed local identifications satisfy Theorem~\ref{api:flag}, and the stated consequences follow.
\end{proof}

The order of the argument matters: the marked-pair sections use the projective parameter space of displays and the jet estimate of Theorem~\ref{thm:djet}; the three conditions use these sections on complete rings before the projective model of the galleries is constructed; and the growth bound for that model follows from the conditions by Appendix~\ref{apj:model}.

No extension of a coefficient action to the ambient model is used, and the two scheme structures arising from different Frobenius parametrizations are never identified via a bijection on closed points alone.

\subsection{Homogeneous polynomials in a covector and the position coordinates}\label{sec:grow}

\sectionopening{In this subsection, we construct additional coordinates from the enlarged matrices of Section~\ref{sec:gcircuit} to detect the Iwahori condition at a cut.}

We add sections detecting, together with the order of vanishing, where the circuit at a cut is Iwahori. The method of an extra column and a distinguished argument of a resultant is due to the authors credited in Section~\ref{sec:question}. We use all coefficients in the auxiliary scalars of the resultant, which avoids simultaneous choices of numerical substitutions.

\subsubsection{Change of the covector}

\sectionopening{Here we determine the transformation law of the homogeneous polynomials obtained by varying the extra column of Section~\ref{sec:gcircuit}.}

For $\mathcal X$ of Section~\ref{sec:gcircuit}, write $P_{\mathcal X,i}(v)$ for the length $K+1$ values on \eqref{eq:gplus}, using the fixed basis of sections in that length. Here $P_{\mathcal X,i}$ is a function of a covector $v$, distinct from the mixed matrix $P_{x,j}$ of \eqref{eq:gcircuit}. We call a covector generating if its entries generate the unit ideal.

\begin{proposition}\label{prop:grow}
The values are independent of the completion of a covector with a unit entry to a basis. They are restrictions of homogeneous polynomials, natural in the data, of degree
\begin{equation}\label{eq:growdeg}
                           B_{\rm tuple}=Q(Q-p^2)d_+>0 .
\end{equation}
On a $k$-path these polynomials have no common projective zero. For a comparison \eqref{eq:ginter} with right minor $u$ the following identities hold as polynomials, using the twists of Section~\ref{sec:gcircuit},
\begin{equation}\label{eq:growchange}
 \begin{aligned}
    P_{\mathcal Y^{(1)},i}(v)&=u^{Qd_+} P_{\mathcal X^{(1)},i}(v[U]_H),\\
    P_{\mathcal Y^{(2)},i}(v)&=u^{Q^2d_+} P_{\mathcal X^{(2)},i}(v[\sigma U]_H).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Compare the modifications of $\mathcal X^{(1)},\mathcal Y^{(1)}$ given by covectors $v,v'$ with unit entries and $v'[U]_H=\zeta v$, $\zeta$ a unit. The same equality holds for the zero extensions with $\rho\mathcal R(U)$, which preserves the layers $\ge H$. Hence
\[
                     Z=g_{v'}\mathcal R(U)g_v^{-1}
\]
satisfies $e_1^{\mathsf t}\rho(Z)=(\zeta,0,\ldots,0)$. There is an integral invertible $V'$ satisfying
\begin{equation}\label{eq:gdivide}
        D_o V'=\sigma(Z)D_o,\qquad
                C_{v'} V'=\sigma(\mathcal R(U)) C_v .
\end{equation}
Indeed, in blocks of sizes $1,N-1$,
\[
 \sigma(Z)=\begin{pmatrix}z_{11}&z_{12}\\ z_{21}&z_{22}\end{pmatrix},\qquad
 V'=\begin{pmatrix}z_{11}&p^{-1}z_{12}\\ pz_{21}&z_{22}\end{pmatrix},
\]
with $p^{-1}z_{12}$ integral by \eqref{eq:wittshift}. This gives the first identity, hence the second, and $\rho V'$ is block upper triangular with invertible diagonal blocks.

For the longer pairs take $\sigma(\mathcal R(U))$ and $V'$ in \eqref{eq:dcompare}. The left inclusion uses \eqref{eq:gdivide}, the right its twist, and the residual marking the twisted original comparison. In the coordinates of $\sigma(g_{v'})$ the last left cokernel vector maps to the first column of $\rho\sigma(Z)$ modulo the last $N-1$ coordinates, giving the multiplier $\zeta^Q$. Twisting gives $\zeta^{Q^2}$ on the right. Thus \eqref{eq:gconcat} gives the two minors
\[
                          \alpha=\zeta^Q,\qquad \beta=u^Q\zeta^{Q^2}.
\]
The identity comparison on an \emph{untwisted} pair gives the same extra scalars directly when $v'=\zeta v$, by taking $Z=g_{v'}g_v^{-1}$ in \eqref{eq:gdivide}. Thus \eqref{eq:dpaircov} gives independence when $\zeta=1$ and homogeneity with degree \eqref{eq:growdeg} for arbitrary such $\zeta$.

For polynomiality, for each $a\ge1$ take over $S/J^a$ the universal covector with $K$ indeterminate coordinates and invert one variable at a time. These algebras are complete for the induced nilpotent ideal, so Theorem~\ref{thm:dpairs} gives elements of the localized polynomial rings, agreeing on intersections by independence.

In the Laurent polynomial ring the $K$ single-variable localizations intersect in the polynomial ring, since a monomial lies in the localization inverting one variable only if all its other exponents are nonnegative, and $K\ge2$; this coefficientwise argument is valid with zero divisors. Scaling by an invertible indeterminate forces the single degree $B_{\rm tuple}$, and the coefficients are compatible in $a$ by naturality.

The limits are natural polynomials over $S$. On a generating covector the evaluations agree locally wherever a pivot is invertible, first on the quotients, hence on complete algebras admitting that pivot. On a field every nonzero covector has such a pivot and the length $K+1$ sections have no common zero.

For $\zeta=1$ apply the comparison above with $v$ on the source equal to the covector on the target multiplied by $[U]_H$. This proves the first identity of \eqref{eq:growchange} on the universal generating covectors modulo every $J^a$, since an invertible substitution preserves generating covectors. Equality holds in the polynomial ring by injection into a single-variable localization, hence over $S$ by separation.

The once-twisted comparison gives the second identity; the twists are on the \emph{data}, with the scalar structure unchanged.
\end{proof}

\subsubsection{An elimination polynomial in arbitrary characteristic}

\sectionopening{Here we prove the resultant identity needed in Section~\ref{sec:gorder} to control the order of vanishing in arbitrary characteristic.}

\begin{lemma}\label{lem:gresult}
Let $K\ge2$ and $B\ge1$. There is a polynomial $\mathcal D$ over $k$ in the coefficients of $K$ homogeneous forms of degree $B$ in $K$ variables such that: $\mathcal D$ has the same degree $e_D>0$ in each form; over every algebraically closed extension of $k$, $\mathcal D=0$ exactly at systems with a common projective zero; and $\mathcal D$ is invariant under simultaneous determinant-one linear changes of the variables over every $k$-algebra.
\end{lemma}
\begin{proof}
In the $i$th form let $a_i$ be the coefficient of the $B$th power of the last variable, and $C$ the remaining coefficients. Setting the last variable to one gives $a_i+H_i(C,z)$ in $K-1$ variables $z$. The substitution
\[
       k[C,a_1,\ldots,a_K]\longrightarrow k[C,z],\qquad
                   a_i\longmapsto-H_i(C,z)
\]
has principal prime kernel. Indeed $H_1,\ldots,H_{K-1}$ are algebraically independent over $k(C)$: for any finite set of distinct monomials in them the coefficient matrix in $z$ has full column rank at the specialization $H_i=z_i^B$ ($i<K$), hence over $k(C)$. By transcendence degree $H_K$ is algebraic over $k(C)(H_1,\ldots,H_{K-1})$.

Take the minimal polynomial of $-H_K$ in the last variable over the fraction field of the embedded $k[C,a_1,\ldots,a_{K-1}]$. Its primitive form $\mathcal D$ generates the kernel by clearing denominators and Gauss's lemma. In particular $\mathcal D$ is nonconstant and irreducible.

The relation vanishes also when the common zero is on the hyperplane at infinity. Normalize one of the other coordinates to one, vary the last coordinate from zero to a parameter $z_0$, and subtract the resulting value of each form from its coefficient of the chosen pure power. For $z_0\ne0$ the resulting system has a common point in the first chart. Its coefficients at $z_0=0$ are the original ones, so polynomial specialization gives the assertion.

Conversely suppose the forms have no common projective zero over an algebraically closed field extending $k$. Their ideal contains every monomial in some degree $l\ge B$, since by the Nullstellensatz the radical contains all the variables \cite[Theorem 34.1, p.~68]{ComAlg32}. Hence the map $(g_1,\ldots,g_K)\mapsto\sum_ig_if_i$, with $f_1,\ldots,f_K$ the given forms and $g_i$ forms of degree $l-B$, to the forms of degree $l$ has at this system a nonzero minor of size the dimension of the target.

Universally each such minor belongs to the kernel above. Indeed after the substitution, evaluation at $(z,1)$ annihilates the image and takes the last pure power to one. Thus $\mathcal D$ cannot vanish at the specified system.

An invertible linear change of variables over $k$, a permutation of the forms, or a rescaling of any one form preserves the principal ideal $(\mathcal D)$, by the common-zero criterion and the Nullstellensatz. Each thus acts on $\mathcal D$ by a nonzero scalar. Rescaling over the infinite field $k$ forces homogeneity in each list of coefficients by comparing monomials.

Permutations force equal degrees, necessarily positive. For a shear the scalar is a polynomial in its parameter (consider a fixed nonzero coefficient), without zeros over $k$ and equal to one at zero, hence identically one; this polynomial identity holds over every $k$-algebra. Over a local ring every determinant-one matrix is a product of shears.

Eliminate using unit pivots in generating columns and signed interchanges. In two coordinates
\[
 \begin{pmatrix}1&a\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-a^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&a\\0&1\end{pmatrix}
   =\begin{pmatrix}0&a\\-a^{-1}&0\end{pmatrix},
\]
so products of shears give the interchanges and paired unit diagonal scalings. Finally equality after localization at every maximal ideal gives the assertion over an arbitrary algebra.
\end{proof}

\subsubsection{Matching degrees before choosing the shorter list}

\sectionopening{Here we match the degrees of the resultant coefficients with those of Section~\ref{sec:gcompar} so that they can be included in the same projective coordinates.}

Apply Lemma~\ref{lem:gresult} with $B=B_{\rm tuple}$. For each index $i$ take the resultant of these $K$ forms in $v$ with independent indeterminates $Z_{\lambda a}$,
\begin{equation}\label{eq:gresult}
     P_{\mathcal X^{(2)},i}(v T_{\mathcal X}),\qquad
          \sum_a Z_{\lambda a}\,P_{\mathcal X^{(1)},a}(v)
                                        \quad(1\le\lambda<K).
\end{equation}
Let $\mathcal D_\nu(\mathcal X)$ be the finite list of all coefficients in $Z$ of these resultants, $i$ varying; these functions are natural. Under the comparison \eqref{eq:ginter} the first form undergoes the substitution
\[
                 v T_{\mathcal Y}[\sigma U]_H
                           =v [U]_H T_{\mathcal X}.
\]
Thus all $K$ arguments undergo the common change $v\mapsto v[U]_H$ of determinant one, with additional multipliers $u^{Q^2 d_+}$ on the first and $u^{Q d_+}$ on each other argument by \eqref{eq:growchange}. Consequently
\begin{equation}\label{eq:gresdegree}
   \mathcal D_\nu(\mathcal Y)=u^{M_{\rm res}}\mathcal D_\nu(\mathcal X),
                  \qquad M_{\rm res}=Qd_+ e_D(Q+K-1).
\end{equation}
For fixed coefficients of the $P$'s, these expressions are homogeneous of degree $B_{\rm tuple}e_D$ in the entries of $T_{\mathcal X}$, which enters exactly one distinguished argument.

We can arrange
\begin{equation}\label{eq:gpure}
    d_-=M_{\rm res},\qquad m_-=1,\qquad 2c=M_{\rm res},\qquad
              N_*=B_{\rm tuple} e_D .
\end{equation}
Indeed take $d_+$ large and divisible by $2Np^2(Q-1)$, beyond both existence thresholds of Theorem~\ref{thm:dpairs} (lengths $K,K+1$). The longer system and the polynomial of Lemma~\ref{lem:gresult} use the length $K$ \emph{matrices} and their trivializations, not the basis of functions at that length. Thus $M_{\rm res}\ge d_+$ is fixed before choosing those functions and is divisible by $2Np^2(Q-1)$, as required. We have
\begin{equation}\label{eq:gratio}
              Q\mid c,\qquad
          \frac c{N_*}=\frac{Q+K-1}{2(Q-p^2)}\le K .
\end{equation}
The bound uses $Q\ge2p^2$ and $Q+K-1\le KQ$; it depends only on the word and the representation, not on the degrees of the sections, $Q$ or $e$.

At a chosen cut $j$ retain all original products of short entries and adjoin, for all choices, the products of one $\mathcal D_\nu$ at some threshold $b$ with one short entry at every other threshold: these are the \emph{position coordinates} of the cut. Equations \eqref{eq:gshort} and \eqref{eq:gresdegree} give the common multiplier required in Section~\ref{sec:gshort}.

The scalar change of base of Section~\ref{sec:gshort} applies coefficientwise, even when the coefficients of $\mathcal D$ are not fixed by $Q$-power. The addition may be made at every cut or at a chosen subset, using in the latter case the short sublists for \eqref{api:matched}. The unit, separation and tangent conditions use only the original products, so Theorem~\ref{thm:gblocks} still applies.

In \eqref{api:added} keep the same short sublists for the pair sums and allow all choices of a generating coordinate at the cuts. The positive degree $h$ and the integers in \eqref{api:balance} are unchanged, and there are still exactly $d+2$ independent degrees.

\subsection{The ideal of a rational cut}\label{sec:gorder}

\sectionopening{In this subsection, we determine how the ordinary powers of the position ideal compare with those of the ideal defined by the circuit of Section~\ref{sec:gcircuit}.}

Take a cut $j$ with the additional coordinates of Section~\ref{sec:grow}. In the ring $S$ of a family as in Section~\ref{sec:gcircuit}, write $\mathfrak a_j$ for the ideal of all entries of all $T_{\mathcal X_{x,b,j}}$, and $\mathfrak d_j$ for the ideal generated by the position coordinates.

\begin{theorem}\label{thm:gorder}
Suppose $S/J$ is of finite type over $k$. Put
\[
     v_0=n^2 c_0+\#\{(a,c):h_a<h_c\},\qquad M_0=1+v_0(N_*-1).
\]
Then
\begin{equation}\label{eq:gpower}
     \mathfrak d_j\subseteq\mathfrak a_j^{N_*},
     \qquad
     \mathfrak a_j^{M_0}=\mathfrak d_j\,\mathfrak a_j^{M_0-N_*}.
\end{equation}
These relations persist after arbitrary scalar extension. The first inclusion does not require the finite type hypothesis.

Let $P^t$ be any ordinary loop match for $P_{x,j}$ of width $w$ with $c_0\le w<e$. For every ideal $\mathfrak b$ of $S$ we have
\begin{equation}\label{eq:gposition}
    \mathfrak a_j\subseteq\mathfrak b
               \quad\Longleftrightarrow\quad
          P^t\bmod\mathfrak b\in I_t(S/\mathfrak b).
\end{equation}
In particular, on a path over $k$ the position coordinates vanish simultaneously exactly when the $j$th chamber is rational.
\end{theorem}

\subsubsection{A common list of coefficients}

\sectionopening{Here we express the Iwahori condition using a common list of truncated coefficients for all the lattice thresholds of Section~\ref{sec:gcut}.}

For the entry in position $(a,c)$ put
\begin{equation}\label{eq:gpolars}
 V_{ac}=\theta\big((\varpi^{c_0}P_{x,j}^{-1})_{ac}\big)
                                    \pmod {t^{c_0+d_c(a)}} .
\end{equation}
These truncated polynomials have $\sum_{a,c}(c_0+d_c(a))=v_0$ coefficients. By the definition of $B_{x,b,j}$, $\theta$ of its $(a,c)$ entry modulo $t^H$ is
\begin{equation}\label{eq:gsymbol}
                       t^{H-c_0+d_b(c)-d_b(a)} V_{ac}.
\end{equation}
Indeed the exponent is $\ge H-c_0-d_c(a)\ge0$, as $d_b(a)-d_b(c)\le d_c(a)$. Hence the tuple $(T_{\mathcal X_{x,b,j}})_b$ is a fixed linear function of the $v_0$ scalars. At $b=c$ the exponent is $H-c_0-d_c(a)$, so the column of layer zero recovers every coefficient of $V_{ac}$; thus this linear map is injective on independent variables and the actual coefficients generate $\mathfrak a_j$.

Such $P^t$ exist with $w=c_0$: use the lifts at the end of Section~\ref{apj:mixed} for $h_x$ and each $\mu_l^x$ in the suffix and initial segment expression \eqref{eq:gcircuit} ($d$ steps in total), with coefficient Frobenius on the suffix only. For any match as in the theorem, by the comparison on inverses,
\[
       t^w ((P^t)^{-1})_{ac}\equiv
            t^{w-c_0}\theta\big((\varpi^{c_0}P_{x,j}^{-1})_{ac}\big)
                                         \pmod{t^e}.
\]
Thus the coefficients of $((P^t)^{-1})_{ac}$ vanish in degrees $<-c_0$, and those in degrees $-c_0,\ldots,d_c(a)-1$ are exactly the coefficients in \eqref{eq:gpolars}; after shifting by $w$ the last index is $\le w<e$. Their vanishing modulo $\mathfrak b$ is the flag condition on $(P^t)^{-1}$, and integrality of $P^t$ follows from determinant one and the adjugate formula.

The group equations then hold over the power series ring by the closed realization and regularity of $t$. The flag condition is valid over the quotient, proving \eqref{eq:gposition} with no reducedness assumption on $S/\mathfrak b$.

On a path over $k$, \eqref{eq:matchedI} gives the equivalent membership $P_{x,j}\in I_\varpi(k)$. As $P_{x,j}=\sigma(Z_{x,j})^{-1}Z_{x,j}$ on that path, this means that $\sigma$ fixes the chamber, i.e.\ rationality by Section~\ref{sec:balls}.

\subsubsection{An equality of ordinary powers}

\sectionopening{Here we prove the equality of ideal powers by substituting independent variables for the truncated coefficients of the circuit in Section~\ref{sec:gcircuit}.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:gorder}]
Freeze all coefficients of the short list and of the polynomials in $v$ in $S$. Substitute independent variables $z_1,\ldots,z_{v_0}$ for the coefficients in \eqref{eq:gpolars} in the matrix factor of \eqref{eq:gresult}, via \eqref{eq:gsymbol}. Thus the position coordinates are the values at the actual coefficients of forms $F_i(z)$ of degree $N_*$ over $S$, giving the first inclusion of \eqref{eq:gpower}.

At every maximal ideal $\mathfrak m$ of $S$ the resulting forms over $k$ have no common projective zero. Indeed $\mathfrak m\supseteq J$ by completeness and $S/\mathfrak m=k$ by the finite type hypothesis, so the specialization is a path. A nonzero tuple $z$ gives a nonzero matrix at some threshold by the recovery in \eqref{eq:gsymbol}; choose a covector whose product with it is nonzero.

By Proposition~\ref{prop:grow} for the twice-twisted pair some first form of \eqref{eq:gresult} is nonzero at this covector, so its projective zero set has dimension $\le K-2$. As the once-twisted polynomials in $v$ have no common zero, a linear combination can be chosen vanishing identically on no irreducible component: the bad coefficients lie in finitely many proper linear subspaces, which do not cover a vector space over an infinite field (multiply nonzero linear equations).

Each such choice lowers the dimension of a nonempty zero set by $\ge1$, so after $\le K-1$ choices, choosing the remaining linear combinations arbitrarily, there is no common projective zero. By Lemma~\ref{lem:gresult} the resultant is nonzero, so some coefficient in $Z$ is nonzero; with a nonzero short entry at every other threshold the product is one of the $F_i(z)$, proving the assertion.

In the same fibre choose $v_0$ linear combinations of the $F_i$ with no common projective zero, by the preceding avoidance argument starting with $\mathbf P^{v_0-1}$. In the power series ring at the origin their quotient is finite dimensional, since already in the polynomial ring their ideal contains all sufficiently high degree monomials by the Nullstellensatz.

They form a regular sequence by Lemma~\ref{lem:dregular}, also in the graded polynomial ring: a series relation exhibiting membership in the ideal of the previous forms yields a polynomial one on taking the relevant homogeneous component, so a homogeneous element of a multiplication kernel in a successive polynomial quotient gives one in the series quotient; the kernels are graded, hence zero.

The successive multiplication exact sequences give the Hilbert series
\[
                \frac{(1-z^{N_*})^{v_0}}{(1-z)^{v_0}}
                          =(1+z+\cdots+z^{N_*-1})^{v_0}
\]
for the last quotient ($z$ the degree variable), which vanishes in degree $M_0=1+v_0(N_*-1)$. Hence multiplication by all $F_i$ onto degree $M_0$ is surjective in this fibre; as a map of finite free $S$-modules surjective at every maximal ideal, it is surjective by Nakayama. Evaluating the resulting homogeneous identities at the original coefficients gives
\[
                     \mathfrak a_j^{M_0}
                           \subseteq \mathfrak d_j\,\mathfrak a_j^{M_0-N_*}.
\]
The opposite inclusion follows from the first part, and the identities persist under any scalar extension. In particular $\sqrt{\mathfrak d_j}=\sqrt{\mathfrak a_j}$, proving the statement on rational chambers.
\end{proof}

\begin{corollary}\label{cor:gvaluation}
Under the hypotheses of Theorem~\ref{thm:gorder}, for every homomorphism to a discrete valuation ring with order $\nu$, extended to ideals by the minimum on the image and $\nu(0)=+\infty$,
\[
                     \nu(\mathfrak d_j)=N_*\nu(\mathfrak a_j).
\]
If an ordinary chart is replaced by its $Q$-power pullback on coefficients, the order on the right acquires the additional factor $Q$ relative to the original chart.
\end{corollary}
\begin{proof}
If $\nu(\mathfrak a_j)<\infty$, the equality in \eqref{eq:gpower} gives $M_0\nu(\mathfrak a_j)=\nu(\mathfrak d_j)+(M_0-N_*)\nu(\mathfrak a_j)$. If $\nu(\mathfrak a_j)=\infty$, the first inclusion gives $\nu(\mathfrak d_j)=\infty$. The last assertion follows by taking $Q$-th powers of the generators of the ideal, with the loop variable fixed.
\end{proof}

\subsubsection{Terminal data on a closed locus}

\sectionopening{Here we extend the comparison to the terminal data of Section~\ref{sec:gnear} when the required identities hold only on a closed subscheme.}

Suppose that $S,J$ are as in Theorem~\ref{thm:gorder}, but that the final trivialization $D_x$ is given only over $S/J$, with the stated bound relative to $a_x$ there. The panel matrices and $h_x$ are given over the original ring, and \eqref{apj:family} holds on $S/J$. Take the cut systems above, using the original short entries for the matched sublists.

\begin{proposition}\label{prop:gterminal}
All these coordinates and the added block \eqref{api:added} have natural values over $S$ with this weaker requirement. The coordinate assignment, its naturality and the scalar comparison \eqref{eq:gmult} under the hypotheses used in its proof require no finite type hypothesis on $S/J$. For $S/J$ of finite type over $k$ the ideal assertions of Theorem~\ref{thm:gorder} continue to hold.

When the model of Theorem~\ref{thm:gblocks} is used, these values have the unique extension of Corollary~\ref{apj:eval} to its normalized ring $N$. On a common algebra separated for its marking ideal, the comparison of extended values by a character on degrees follows from that of the given coordinates, as in that corollary.
\end{proposition}
\begin{proof}
The two inclusions and their prescribed columns are defined over $S$ independently of $D_x$. Construct $G$ by \eqref{eq:gmatrix} over $S/J$ and lift its Witt digits arbitrarily to $S$. Since \eqref{eq:dpair} is imposed only modulo $J$, the three equations hold there with the prescribed $i_b$. This also applies to the modification determined by $v$ and to the twists.

Any two lifts have identity comparisons with both minors one, also after pullback to the affine charts for the covector $v$. Hence the values, including the polynomial coefficients, agree. These comparisons give naturality and agree with the original definition when $D_x$ lifts with the bound. The move coordinates and initial torus are unchanged. Up to this point it is enough that $S$ be reduced noetherian, complete and separated for the radical ideal $J$, with the fixed bounds.

Indeed Theorem~\ref{thm:dpairs} applies over arbitrary complete algebras. The coefficient calculation with tuples uses only polynomial rings localized at one variable over the nilpotent quotients and then completeness. The scalar comparison uses the two squares of \eqref{eq:dcompare} over $S$ and the marking square over $S/J$, followed by cancellation of $Q$-powers in the reduced ring when an unpowered formula is desired.

In particular one may enlarge the marking ideal by the identity of $S$ whenever both completions have the stated properties and the markings agree after reduction.

Now suppose $S/J$ is of finite type over $k$. The proof of Theorem~\ref{thm:gorder} uses only $P_{x,j}$, the displayed polynomial formulas and the specialization to paths at maximal ideals, so it applies unchanged.

For the last assertions let $\psi$ be the evaluation of the coordinate polynomial ring. The trivializations generate the unit ideal by checking at maximal ideals, and $\psi(I_A)\subseteq J$ by checking on the reduced finite type quotient. In each maximal completion, enlarge the marking ideal to the maximal ideal. The terminal trivialization is now specified over $k$ and may be lifted as a constant trivialization, preserving the bound.

By independence and naturality the values are unchanged in that completion, so \eqref{apj:atpoint} holds by the comparison of Theorem~\ref{apj:fixed} with the closed path. Proposition~\ref{apj:finitecomp} gives the extension. The uniqueness argument on each thickening at the end of Corollary~\ref{apj:eval} gives the comparison on separated algebras.
\end{proof}

\subsection{Lifting a bounded ordinary loop}\label{sec:glift}

\sectionopening{In this subsection, we lift bounded ordinary loops to mixed characteristic so that the identification in Section~\ref{sec:gtests} preserves ordinary orders of vanishing.}

Theorem~\ref{thm:gblocks} parametrizes the correct closed lists. Its proof uses an extra Frobenius in \eqref{eq:integraltail}, which could change ordinary orders on a chart. We compare the reduced flag scheme of Theorem~\ref{thm:projectivesupport} with the chosen support in the projective $d$-fold \emph{without} this preliminary Frobenius.

We lift only a terminal trivialization and start from its Frobenius translate, so that the subsequent panel parameters are free of the extra power; this needs trivializations on open subsets of the reduced flag scheme itself.

\subsubsection{A fixed polynomial correction}

\sectionopening{Here we use smoothness of the integral realization of Section~\ref{sec:models} to construct a polynomial correction that improves the defining equations to second order.}

Choose generators $P_i$ of the ideal of the closed realization $\mathcal G\subseteq M_n$ over $\Z$, including the determinant minus one. We claim there is a matrix of integral polynomials $\Psi(Y)$ with
\begin{equation}\label{eq:gpoly}
 \begin{aligned}
    \Psi(Y)-Y&=\sum_i A_i(Y) P_i(Y),\\
    P_j(\Psi(Y))&=\sum_{i,l}B_{jil}(Y)P_i(Y)P_l(Y)
 \end{aligned}
\end{equation}
for integral polynomial matrices $A_i$ and polynomials $B_{jil}$.

Proof: let $L=\Z[Y]/(P_i)^2$, with $(P_i)$ the ideal generated by all the $P_i$, and $I=(P_i)L$. The universal group point over $L/I$ lifts locally to $L$. Indeed the translates of the open cell $U^-TU$ by integral Weyl representatives cover $\mathcal G$, since over every geometric field a point is in $B\dot w B$ by \cite[Theorem 21.80, pp.~450--451]{Milne} for the split connected reductive group with the specified Borel and torus.

After translating by $\dot w^{-1}$, order the factors of the first unipotent radical so that those becoming negative precede those becoming positive. This places the translated point in $U^-TU$. The integral representatives exist by the pinned root formulas, and the ordered products and cell over $\Z$ have the asserted description by \cite[Corollary 5.1.9(1), pp.~140--141 and Theorem 5.1.13, p.~143]{Conrad}.

On this cell lift root coordinates arbitrarily and torus units to units across the square-zero ideal. Local existence follows, as $L$ and $L/I$ have the same underlying topological space.

Writing a lift as $Y+E$ with entries of $E$ in $I$, its equations are just
\[
                 P_j(Y)+\sum_{a,c}(\partial_{ac}P_j)(Y)E_{ac}=0 .
\]
Thus $(P_j(Y))_j$ lies locally in the image of the fixed $L$-linear map $E\mapsto\big(\sum_{a,c}(\partial_{ac}P_j)(Y)E_{ac}\big)_j$ from $M_n(I)$ to $\bigoplus_jI$, hence globally, its class in the cokernel vanishing at all maximal ideals. Polynomial representatives of the entries of a preimage in $L$ prove \eqref{eq:gpoly}. Fix $D_0\ge1$ bounding the degrees of all $P_i,A_i,B_{jil}$; it depends only on the integral realization.

\subsubsection{Controlling the precision of the inverse}

\sectionopening{Here we lift a bounded loop and control its inverse to the same precision required for the gallery comparison of Section~\ref{sec:gordinary}.}

Take $u\ge1$ and put
\begin{equation}\label{eq:gliftbounds}
        a=uD_0,\qquad C=3a,\qquad b=CD_0,\qquad
                         e\ge 3a+b+1 .
\end{equation}
\begin{lemma}\label{lem:glift}
Over every reduced $k$-algebra $S$, each $A\in\mathcal G(S((t)))$ of bound $u$ has a mixed match $A^\tau\in\mathcal G(\Delta(S)[1/\varpi])$ of bound $nC$. For fixed $u$ the lift can be taken to commute with maps of reduced bases and coefficient Frobenius, taking the identity to the identity.
\end{lemma}
\begin{proof}
Write $K_\theta=\ker\theta$. We have
\begin{equation}\label{eq:gkerprod}
                 K_\theta^2\subseteq pK_\theta=\varpi^e K_\theta .
\end{equation}
Indeed the Witt vectors of first digit zero are $V(x)=(0,x_0,x_1,\ldots)$, and $V(x)V(y)=pV(xy)$: on universal ghost components both sides vanish at index zero and equal $p^2w_{j-1}(x)w_{j-1}(y)$ at index $j>0$, as $w_j(V(x))=pw_{j-1}(x)$. Specializing and using the power basis gives the inclusion; the equality is the unit relation for $\varpi^e$.

Lift the coefficients of each entry of $A$ term by term by multiplicative representatives, replacing $t$ by $\varpi$, to get $Y_0$; the positive tail converges digitwise since $\varpi^{er}\Delta(S)\subseteq p^r\Delta(S)$ has the first $r$ digits zero in each component. Then $\theta(\varpi^uY_0)\equiv t^uA\pmod{t^e}$, and $\theta(\varpi^aP_i(Y_0))=0$ by the ordinary equations. Thus
\[
              P_i(Y_0)\in\varpi^{-a}K_\theta.
\]
Set $Y_{j+1}=\Psi(Y_j)$. At $Y_0$ each coefficient in \eqref{eq:gpoly} has pole at most $a$, whence
\[
     Y_1-Y_0\in\varpi^{-2a}K_\theta,\qquad
       P_i(Y_1)\in\varpi^{e-3a}K_\theta\subseteq\varpi^b K_\theta
\]
entrywise. The entries of $Y_1$ have poles at most $C$. If the same pole bound holds at $Y_j$ with $P_i(Y_j)\in\varpi^{b+j-1}K_\theta$ for $j\ge1$, the coefficients now have poles at most $b$. Thus
\[
   Y_{j+1}-Y_j\in\varpi^{j-1} K_\theta,\qquad
     P_i(Y_{j+1})\in\varpi^{e+b+2j-2}K_\theta
                                  \subseteq\varpi^{b+j}K_\theta.
\]
This proves the induction including the pole bound.

The matrices $\varpi^CY_j$ converge in every finite digit range. The fixed polynomial equations cleared by $\varpi^{CD_0}$ commute with this limit, each digit of the value depending on finitely many digits of the argument, and vanish at the limit. Hence the limit $A^\tau$ is a group element and agrees with $A$ under $\theta$ after clearing by $\varpi^C$, the first-digit kernel being closed for digitwise convergence.

By the determinant-one equation, adjugates give the inverse match at width $(n-1)C$: $\theta$ of the adjugate of $\varpi^CA^\tau$ is the adjugate of $t^CA$ modulo $t^e$. Increasing both widths to $nC$ proves the assertion. Every operation commutes with base change and the indicated Frobenius, and the identity lifts termwise to itself and is fixed by \eqref{eq:gpoly}.
\end{proof}

\subsection{The ordinary reduced gallery in the new model}\label{sec:gordinary}

\sectionopening{In this subsection, we identify the reduced gallery scheme with the selected support in the projective model of Section~\ref{sec:gtests}.}

Write $Z_{\rm gal}$ for the scheme of Theorem~\ref{thm:projectivesupport}, $X$ for the model of Theorem~\ref{thm:gblocks} and $Z$ for its selected reduced support. Keep the hypotheses for this model. We may use any of the additions of Section~\ref{sec:grow}, taking the short lists for the adjacent conditions. Use $\Phi$ for coefficient $Q$-power on ordinary loops, fixing $t$. In the notation of Sections~\ref{sec:distance}, \ref{sec:gsize} and \ref{sec:glift}, take
\begin{equation}\label{eq:gwide}
  n_0=n_0(d),\qquad u=b_M(3n_0+d),\qquad
    B=b_M R\ge 10\max\{nC,\,3a+b+1,\,(r_*+1)c_0,\,1\}.
\end{equation}
Here $r_*\ge1$ is any prescribed finite number of levels, and $a,C,b$ in \eqref{eq:gliftbounds} are taken for this $u$. This further lower bound on $R$ is imposed before choosing $e$ and the arithmetic pair; in particular \eqref{eq:gliftbounds} holds and $e\ge100B$.

\begin{theorem}\label{thm:gordinary}
The identification by the ordinary closed lists gives a $k$-isomorphism $Z_{\rm gal}\to Z$. More precisely a list of chambers goes to the point given by its actual mixed path, without applying an additional Frobenius to the list. The isomorphism and the regular trivializations below are compatible with the transports \eqref{eq:chartlabels}.
\end{theorem}

\subsubsection{The initial flag and the terminal trivialization}

\sectionopening{Here we apply the lifting procedure of Section~\ref{sec:glift} at the terminal chamber and use its Frobenius translate to specify the initial flag.}

For a centre $g\in\mathcal R$ of Section~\ref{sec:projectivesupport} use the open
\[
           V_g=Z_{\rm gal}\setminus
       \bigcup_{\substack{h\in\mathcal R\\
                        Z_h^{n_0}\not\subseteq Z_g^{3n_0}}}
                           Z_h^{n_0}.
\]
Here $\mathcal R$ is the set of centre representatives, not the restriction operation. Then $Z_g^{n_0}\subseteq V_g\subseteq Z_g^{3n_0}$, by the alignment of centres at distance $\le2n_0$ when the smaller balls meet and the finite closed cover by those balls; containments on closed points suffice by reducedness. In particular $V_g\subseteq U_g$, so the same lifts and transports are available.

On a reduced affine in $V_g$, shrunk near any closed point, the local trivializations of Section~\ref{sec:projectivesupport} give a regular loop representative $A$ of the last flag relative to $g$. It has bound $u$: at every closed point it differs on the right by an Iwahori element from a product of at most $3n_0+d$ panel matrices, so all coefficients violating the bound on $A$ or $A^{-1}$ vanish on the reduced affine.

Write the successive flags in representatives
\begin{equation}\label{eq:gunraised}
         L_j^t=\Phi(A)\nu_1\cdots\nu_j,\qquad (L_d^t)^{-1}A\in I_t .
\end{equation}
Indeed the first flag is the Frobenius of the last, by reducedness and the closing equation on closed points. Given the trivialization of the preceding flag, translate the next flag back by it; this is regular in an enlarged interval by the subbundle calculation of Section~\ref{sec:projectivesupport}, and the translated flag lies in the indicated panel, since it does at all closed points and the panel is closed immersed by the same section. A pivot chart gives $\nu_l=\sigma_{s_l}^t(\mu_l^t)$ with
\[
               \mu_l^t=L(x_l)\quad\text{or}\quad
                        \begin{pmatrix}x_l&-1\\1&0\end{pmatrix}
\]
for a regular function $x_l$ and $L$ as in \eqref{apj:bend}. A finite succession of such choices gives \eqref{eq:gunraised}, locally at every closed point.

Take $A^\tau$ from Lemma~\ref{lem:glift}, form $\mu_l$ from the same pivot with $[x_l]$ in place of $x_l$, and set
\begin{equation}\label{eq:gpath}
 \begin{aligned}
     L_j^\tau&=\sigma(A^\tau)\prod_{l\le j}\sigma_{s_l}^\varpi(\mu_l),\\
     D&=g L_d^\tau,\qquad h=\sigma\big((L_d^\tau)^{-1}A^\tau\big),\\
     r_j&=\sigma(L_d^\tau)^{-1} L_j^\tau,\qquad
             \sigma(D)r_j=g L_j^\tau .
 \end{aligned}
\end{equation}
The ordinary and mixed $L_j$ match at width $nC+c_0\le B/5$. Thus $(L_d^\tau)^{-1}A^\tau$ matches $(L_d^t)^{-1}A$ at width $\le2nC+c_0<e$. By \eqref{eq:matchedI}, $h\in I_\varpi$ on this reduced affine. Moreover $r_j=h\prod_{l\le j}\sigma_{s_l}^\varpi(\mu_l)$, $\sigma(D)r_d=D$, and $g^{-1}D$ has bound $\le B$, as required.

This is a path over the chart, and at closed points its mixed list agrees with the pointed comparison of Proposition~\ref{prop:balltransfer}: compare each $L_j^t$ with a panel representative of its flag from the rational centre, of bound $u$, and $L_j^\tau$ with the matching mixed representative; their relative products match at width $u+nC+c_0<e$, so the Iwahori conditions are equivalent over $k$.

\subsubsection{Comparison of scalar trivializations}\label{sec:gframes}

\sectionopening{Here we compare the local trivializations of the cut lines on overlaps by the torus multipliers of Section~\ref{sec:gcompar}.}

On a common affine of two charts, use the subscripts $x,y$ to index the choices and $g_x,g_y$ for the rational trivializations. Let $\delta=\gamma_{g_y g_x}$, carrying the $x$-lift to the $y$-lift. With the convention of Section~\ref{sec:projectivesupport} take
\[
          H_{xy}=(g_x^{-1}\delta^{-1}g_y)^\flat .
\]
In particular $H_{xy}$ translates the $y$-flags into the $x$-trivialization. The two ordinary lists and two mixed paths have comparisons
\begin{equation}\label{eq:gframematch}
 \begin{aligned}
    i_j^t&=(L_j^t(x))^{-1}H_{xy} L_j^t(y)\in I_t,\\
    \kappa&=(\delta D_x)^{-1}D_y,\qquad
    i_j=r_j(x)^{-1}\sigma(\kappa)r_j(y)
          =(L_j^\tau(x))^{-1} g_x^{-1}\delta^{-1}g_y L_j^\tau(y).
 \end{aligned}
\end{equation}
The first line follows from the transition on flags, the second from \eqref{eq:gpath}. Since $i_j^t,i_j$ match at width $<5B$ (allowing $4B$ for the transition), $\sigma(i_j)\in I_\varpi$ and its torus value is the $Q$-th power of the torus $t_j^t$ of $i_j^t$, by the last calculation of Section~\ref{apj:mixed}. Also $i_d=\kappa$.

For each step, Lemma~\ref{apj:panel} applied to $i_{l-1}^t$ and the two ordinary pivots gives, with $v_l=\ell/\lambda$ there,
\[
     t_l^t=t_{l-1}^t\beta_l^\vee(v_l),\qquad
                 m_l(y)=\beta_l(t_{l-1}^t)v_l m_l(x).
\]
With $i_0=h_x^{-1}\sigma(i_d)h_y$ these give \eqref{api:changerule} for the torus values of $\sigma(i_j)$ with $u_l=v_l^Q$. These relations, $\sigma(i_j)\in I_\varpi$, the defining identities for $i_j$, $i_d=\kappa$ and the marking identity for $D_y$ suffice for Proposition~\ref{prop:gdet}. The marking ideal is zero, so \eqref{eq:gmult} holds on the whole overlap, and cancelling $Q$-powers by reducedness gives, for every homogeneous polynomial $b'$ of multidegree $g'$ in the blocks,
\begin{equation}\label{eq:gframeval}
                    b'(y)=\prod_l v_l^{e(g')_l}\ b'(x),
\end{equation}
where $e(g')$ is the extended step weight of Theorem~\ref{apj:rules}; the added block is included by the calculation for the moves after \eqref{api:changerule}.

Each block generates at every closed point and its ratios agree on overlaps, defining a morphism from $Z_{\rm gal}$ to the product of projective spaces. By \eqref{eq:gpath} each closed list maps to its own point of Theorem~\ref{thm:gblocks}, proving injectivity on closed points. The changes of lift are the $\gamma_{gh}$ of \eqref{eq:chartlabels}, so the transports along specialization chains agree in these charts.

\subsubsection{Tangent directions of the reduced scheme}

\sectionopening{Here we use the tangent condition of Section~\ref{sec:gtests} to prove that the morphism from the reduced gallery is a closed immersion.}

We need a remark on digits when division has preceded Frobenius. Let $S$ be reduced, $Y\in M_n(\Delta(S)[1/\varpi])$ have pole at most $w\le e$ and suppose $\sigma(Y)$ is integral. If $Y'$ satisfies the same conditions and the digits of $\varpi^w(Y-Y')$ lie in an ideal $I$ of $S$, then
\begin{equation}\label{eq:gtangentloss}
    \text{all digits of }\ \sigma(Y)-\sigma(Y')
                                 \ \text{belong to } I^{[Q/p]} .
\end{equation}
Indeed
\[
    p(\sigma(Y)-\sigma(Y'))=\sigma((p/\varpi^w)\varpi^w(Y-Y')).
\]
The vector before the last $\sigma$ has digits in $I$ by reduction. By \eqref{eq:wittshift}, in each power-basis component the digit of index $j$ on the left before multiplication by $p$ has $p$-power equal to the $Q$-power of the digit of index $j+1$ of the integral argument of $\sigma$. This proves \eqref{eq:gtangentloss} by reducedness.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:gordinary}]
At a closed point of a chart take a tangent over the dual numbers killing all projective ratios. Apply \eqref{eq:gtangentloss} to $Y=(L_d^\tau)^{-1}A^\tau$ and its constant specialization $Y'$, with $I$ the maximal ideal of that point; the required bound was checked after \eqref{eq:gpath}. As $Q/p\ge2$, the initial $h$ is constant on this tangent.

The same is true of the central part of the right inclusion in Section~\ref{sec:gcircuit}; where a conjugation by $D[b]$ involves division, use the combined matrix
\[
             \varpi^{h_0}D[b]^{-1}h^{-1}D[b]
\]
with entries $\varpi^{h_0+d_b(c)-d_b(a)}(h^{-1})_{ac}$, $h_0+d_b(c)-d_b(a)\ge0$; so constancy here requires no cancellation on dual numbers.

At a pivot $\mu_l$ the specialization to the tangent equals its constant value times a right lower unipotent of parameter
\[
      \pm\big([x_l]-[x_l(0)]\big),
\]
where $x_l(0)$ is its value at the point and the minus sign occurs in the second pivot chart, by direct matrix multiplication. The parameter has first digit $\pm\epsilon\,dx_l$, vanishes entirely if $dx_l=0$, and in either case has $\sigma$-image zero on the tangent.

Apply the induction around \eqref{eq:gtangent} to the short ratios. It used only the first digit of the parameter in the root factor, its vanishing under $\sigma$ in the suffix, and its full vanishing at steps already shown constant; the present pivots have these properties. The terminal marking need hold only over the closed field when applying Theorem~\ref{thm:dpairs} on the tangent.

Thus $dx_l=0$ for every $l$. As $\Phi(A)$ is constant on dual numbers, \eqref{eq:gunraised} gives constancy of all ordinary flags, so the tangent is zero, the scheme on $V_g$ being locally immersed in the product of flag intervals of Section~\ref{sec:projectivesupport}. This covers the entire tangent space of the reduced scheme at the point, also at points on several components.

The projective map from $Z_{\rm gal}$ is a closed immersion by the projective fibre argument of Section~\ref{sec:projectivesupport}: it is finite, a relative hyperplane avoiding each finite closed fibre; every nonempty closed fibre has one closed point, with residue field $k$ and zero cotangent space, so the fibre algebra is $k$ by Nakayama; and by the same lemma the cokernel of the map to the finite algebra vanishes at all closed points.

Also $Z$ maps by a closed immersion by Theorem~\ref{apj:main}. The two reduced images have the same closed points by \eqref{eq:gpath} and the correspondence of Theorem~\ref{thm:gblocks}, hence are the same closed subscheme, proving the isomorphism.
\end{proof}

\subsection{Presentations on the smooth neighbourhood}\label{sec:gnear}

\sectionopening{In this subsection, we extend the path presentations of Section~\ref{sec:gordinary} to the completion of the smooth ambient variety along the reduced gallery.}

Keep the hypotheses and bounds of Section~\ref{sec:gordinary}. In this subsection $\mathcal I_Z$ is the ideal of the selected support in $X$. For $0\le r\le r_*$ put
\[
                    W_r=V\big(\mathcal I_Z^{[Q^r]}\big)
                                             \subseteq X ,
\]
where the bracket denotes the ideal generated by the indicated powers. We take $r_*\le h_*$ in Proposition~\ref{prop:finitetower}, increasing $h_*$ before the choice of $R$ if necessary. Since a trivialization on $Z$ need not extend as a bounded mixed loop to any neighbourhood, we keep this part of the data on $Z$ throughout.

\subsubsection{Solving for the panel parameters}

\sectionopening{Here we invert the Jacobian of the cut ratios of Section~\ref{sec:gtests} to solve for the panel parameters over the completed affine ring.}

Take an affine open of the smooth locus of $X$ whose intersection with $Z$ is a chart of \eqref{eq:gpath} under Theorem~\ref{thm:gordinary}, i.e.\ lies in the domain of all the chosen trivializations; it may be shrunk around a chosen closed point of $Z$. Write $S$ for the completion of the coordinate ring along $Z$ and $J$ for the extended ideal.

Then $J$ is radical, $S/J$ is of finite type over $k$, and $S$ and its maximal completions are reduced by Section~\ref{apj:whole}. All maximal ideals of $S$ contain $J$.

\begin{lemma}\label{lem:gpresent}
On such affines, locally at every closed point of $Z$, there are $h,\mu_l$ over $S$ and $D$ over $S/J$ as in Proposition~\ref{prop:gterminal}, specializing modulo $J$ to \eqref{eq:gpath}, such that the evaluated homogeneous coordinates give the map to $P$ of Theorem~\ref{apj:main} on the completion. Some $d$ coordinate ratios have invertible Jacobian over $S$ in the additional right bends \eqref{apj:bend} at zero.
\end{lemma}

\begin{proof}
Keep $D$ and lift $h$ in the open cell. An integral element that is Borel modulo $\varpi$ has open cell coordinates since $\varpi\in\operatorname{rad}_{\rm Jac}\Delta(S)$, geometric series converging digitwise by the power basis and $\varpi^e\Delta(S)=p\Delta(S)$; likewise over $S/J$. Lift the negative root coordinates written as $\varpi$ times integral elements.

The other root coordinates lift arbitrarily. Torus units lift to units, since the kernel of $\Delta(S)\to\Delta(S/J)$ lies in the Jacobson radical. For this last fact reduce first modulo the ideal of vectors with zero initial digit in each power-basis component, which lies in that radical by \eqref{eq:gkerprod} and geometric summation. The assertion then follows from $J\subseteq\operatorname{rad}_{\rm Jac} S$ and nilpotence of $t$ modulo $t^e$. Lift the panel pivots using any lifts of their scalars.

Adjoin independent extra bends $Y_1,\ldots,Y_d$ in these panels. Proposition~\ref{prop:gterminal} over $S[[Y]]$ with marking ideal $(J,Y)$ gives all the entries. At the chosen closed point choose one nonzero denominator per block. By the tangent condition of Theorem~\ref{thm:gblocks}, $d$ of the ratios by these denominators have invertible Jacobian in $Y$ there.

The specialization in $k[[Y]]$ is the prescribed deformation of that path. Shrink the original affine so that the denominators at zero, the corresponding local coordinates used as denominators on $X$ and that determinant are units along the intersection with $Z$. These are open conditions modulo $J$ and the evaluated entries commute with passage to the new completion. In the power series ring the denominators are now units.

Let $F(Y)$ be the vector of the $d$ chosen ratios minus their values on $X$. By Theorem~\ref{thm:gordinary}, $F(0)\equiv0\bmod J$. For a solution $Y\in J^{\oplus d}$ modulo $J^a$, $a\ge1$, the unique correction modulo $J^{a+1}$ is $-DF(Y)^{-1}F(Y)$ in $(J^a/J^{a+1})^{\oplus d}$, since the quadratic terms lie in $J^{2a}$. Completeness gives a unique solution in $J^{\oplus d}$.

Use the resulting panels as $\mu_l$. The minor remains a unit for further bends from these panels, since its reduction modulo $J$ is unchanged.

At a maximal completion $T'$ of $S$ take the specialized closed path $z$. Equation \eqref{apj:atpoint} holds with the marking enlarged to the maximal ideal, by Proposition~\ref{prop:gterminal}. Thus the new ratios in $T'$ are obtained by one substitution from the independent bend series at $z$. The actual ratios from $X$ are obtained by another such substitution, by Theorem~\ref{apj:main} and the identification of completions after Corollary~\ref{apj:eval}.

Minus their constants, the $d$ chosen series are formal coordinates: invert the linear part and solve successively in higher homogeneous degrees. The two substitutions agree on these coordinates, hence on every ratio in $T'$, and faithful local completion at all maximal ideals gives equality in $S$.

The comparison on the normalized coordinates in their local trivializations also follows by Proposition~\ref{prop:gterminal}, or from \eqref{apj:atpoint} with the extended series at each maximal completion.
\end{proof}

We call these families \emph{presentations}. They give marked evaluations on the whole formal neighbourhood, even for singular $Z$; no retraction to $Z$ is used.

\subsubsection{Exact representatives on the reduction}

\sectionopening{Here we choose ordinary representatives of the partial products whose reductions agree exactly with the gallery of Section~\ref{sec:gordinary}.}

Put $T=L_d^t$ on $S/J$. Choose ordinary matches $R_j$ for the products $r_j$ of a presentation in such a way that
\begin{equation}\label{eq:gprescribed}
              \Phi(T)\bar R_j=L_j^t,\qquad
                         \Phi(T)\bar R_d=T
                       \qquad\text{over } S/J .
\end{equation}
Here and until the end of the section a bar denotes reduction modulo $J$. Prescribe the ordinary initial Iwahori element on the reduction to be
\[
                       \Phi\big((L_d^t)^{-1} A\big).
\]
It is congruent to $\theta(\bar h)$ modulo $t^{e-B}$ by the comparison after \eqref{eq:gpath}: clear by width $B$, use the equality modulo $t^e$ and compare the first $e-B$ coefficients. The same congruence holds for the open cell parameters. Lift to $I_t(S)$ taking parameters modulo $t^{e-B}$ from $\theta(h)$ and lifting the remaining coefficients of the prescribed ordinary parameters arbitrarily.

This gives a match at width $B$. For the panels take the pivots of the proof of Lemma~\ref{lem:gpresent} times, on the right, the ordinary lower matrices of the solved bends, with the same parameters in $S$. Their reductions are the $\mu_l^t$ of \eqref{eq:gunraised}, and multiplication gives \eqref{eq:gprescribed}. In particular
\[
 \begin{aligned}
      &R_0\in I_t(S),\qquad R_j=R_0\prod_{l\le j}
                                \sigma_{s_l}^t(\widetilde\mu_l),\\
      &R_j,\ r_j\text{ of pole bound }c_0,\qquad
          (R_j,r_j)\text{ matching at width }B+c_0 ,
 \end{aligned}
\]
where $\widetilde\mu_l$ are the lifted ordinary panels; the bounds include inverses, and the extra width concerns only the truncation of the comparison, not the pole bounds.

\subsubsection{Comparison on an overlap}\label{sec:gcomparewide}

\sectionopening{Here we compare two lifted presentations on an intersection while retaining the arithmetic transition of Section~\ref{sec:gordinary} on the reduction.}

Work on the completed affine pieces of an intersection, with the full ideal $J$, so that the comparison element on $S/J$ is the one specified by \eqref{eq:gframematch}; in particular it can vary with the point of $Z$.

\begin{lemma}\label{lem:galign}
Let $x,y$ be two presentations, $\delta$ as in Section~\ref{sec:gframes}, and $\kappa_0=(\delta D_x)^{-1}D_y$ over $S/J$. There is a unique $\kappa$ over $\Delta(S)[1/\varpi]$ reducing to $\kappa_0$ such that
\begin{equation}\label{eq:galigned}
      i_j=r_j(x)^{-1}K r_j(y),\qquad
      K=\sigma(\kappa),\qquad i_d=\kappa,\qquad
                         \sigma(i_j)\in I_\varpi(S).
\end{equation}
If $K^t\in I_t(S)$ matches $K$ at width zero, then
\begin{equation}\label{eq:gapprox}
  i_j^t=R_j(x)^{-1}K^tR_j(y)\in I_t(S),\qquad
                         \Phi(i_d^t)=K^t+O(t^{e-3B}).
\end{equation}
The torus of $\sigma(i_j)$ is the $Q$-th power of the torus of $i_j^t$. Here $O(t^a)$ means a matrix with entries in $t^a S[[t]]$.

The same conclusion holds for two such families having identical projective ratios, the specified residual comparison \eqref{eq:galigned} over $S/J$, and the invertible bend minor on the second family. The ordinary comparisons only require the indicated widths for $R_j$. For this comparison $S/J$ need not be of finite type. Assume $S$ reduced noetherian and complete and separated for the radical ideal $J$, and use only the stated coordinate ratios with unit denominators, as permitted by Proposition~\ref{prop:gterminal}.
\end{lemma}

\begin{proof}
Over $S/J$ the hypothesis for the given presentations follows from \eqref{eq:gframematch}. We adapt the iteration of Theorem~\ref{apj:fixed}. Use trial matrices $K'$ in $\mathcal G(\Delta(S))$ reducing to $\sigma(\kappa_0)$ over $S/J$ and having Borel constant term under $\theta$. There is an initial trial by lifting the mixed Iwahori element as in Lemma~\ref{lem:gpresent}. Give the second family additional right bends $Y_l$ in $J$. We solve
\[
 B_j(K')=r_j(x)^{-1}K'r_j(y[Y]),\qquad
                              \sigma(B_j(K'))\in I_\varpi(S).
\]
For this iteration only, use the width-zero Iwahori matches and the panel lifts at the end of Section~\ref{apj:mixed}, without the prescription \eqref{eq:gprescribed}. Thus the ordinary products match at width $2c_0$, and their Iwahori conditions are equivalent to the specified mixed ones by \eqref{eq:matchedI}; the initial one holds. At the next step denote by $D'$ the incoming upper triangular action of Lemma~\ref{apj:panel} and by $A',B'$ the two current pivot matrices at $t=0$ before the extra bend. The required line $(1,Y_l)^{\mathsf t}$ is that of
\[
                         (D' B')^{-1} A'\binom10 .
\]
Write this vector as $(\eta_1,\eta_2)^{\mathsf t}$. By the residual comparison over the reduced ring $S/J$ it spans the first coordinate line modulo $J$, so $\eta_1$ is a unit over $S$, $\eta_2\in J$, and $Y_l=\eta_2/\eta_1$ is the unique bend. This also yields the torus multipliers of Lemma~\ref{apj:panel}.

Replace the trial by $\sigma(B_d(K'))$, a mixed Iwahori element with the same prescribed reduction. If two trials agree digitwise modulo $J^a$, their ordinary lifts agree there modulo $t^e$; as in \eqref{apj:depth}, comparison at successive steps needs at most $2c_0$ powers of $t$ before determining the first two coefficients for the incoming action.

Hence the bends agree modulo $J^a$ by the unit formulas, the last two products agree in digits modulo $J^a$ after clearing by $\varpi^{2c_0}$, and \eqref{eq:gtangentloss} puts the difference of the new trials in the digit kernel for
\[
                          (J^a)^{[Q/p]}\subseteq J^{2a}.
\]
Trial matrices form a complete separated space for the digit congruences modulo $J^a$, the group equations and the two reduction conditions being closed for them. As $Q/p\ge2$, iteration converges to a unique fixed trial; being a value of the iteration map, it lies in the mixed Iwahori. Put $\kappa=B_d(K')$ there.

This gives \eqref{eq:galigned} with $y[Y]$ in place of $y$, and the ordinary panel calculation in the iteration gives \eqref{api:changerule} with $u_l=v_l^Q$ as at the end of Theorem~\ref{apj:fixed}. In particular \eqref{eq:grotate} holds with its second equality over $S/J$ by the prescribed reduction of $\kappa$. All the comparisons in Proposition~\ref{prop:gdet} are therefore available, using Proposition~\ref{prop:gterminal} for the markings.

By \eqref{eq:gmult} and reducedness, including the added block as in Section~\ref{sec:gframes}, the projective ratios of $y[Y]$ agree with those of $x$, hence with those of $y$, and the unique correction argument with the invertible minor gives $Y_l=0$ for each $l$. Uniqueness: any solution for the original pair gives a fixed trial with these bends.

Now use the prescribed $R_j$: $i_j^t$ matches $i_j$ at width $2(B+c_0)<3B$, giving its Iwahori membership and the torus assertion by Section~\ref{apj:mixed}. Hence $\Phi(i_d^t)$ and $K^t$ both match $K$ at width $3B$, and, being integral, they agree through degree $e-3B-1$, proving \eqref{eq:gapprox}.
\end{proof}

\section{The two completions and specialization}

\subsection{The finite tower in the projective model}\label{sec:gtower}

\sectionopening{In this subsection, we identify the finite gallery tower with the Frobenius thickenings of the support in the smooth model of Section~\ref{sec:gnear}.}

Put $Z_0=Z_{\rm gal}$ and use $Z_r$ and $j_{r-1}$ as in Proposition~\ref{prop:finitetower}. Let $\iota_{r-1}:W_{r-1}\to W_r$ be the inclusion.

\begin{theorem}\label{thm:gtower}
Under the hypotheses of Section~\ref{sec:gnear} there are isomorphisms
\begin{equation}\label{eq:giso}
 \alpha_r: W_r\xrightarrow{\ \sim\ } Z_r \quad (0\le r\le r_*),
       \qquad \alpha_r\iota_{r-1}=j_{r-1}\alpha_{r-1}\quad (r\ge1),
\end{equation}
where $\alpha_0$ is inverse to Theorem~\ref{thm:gordinary}, and the $\alpha_r$ preserve the transports on the support. On the ordinary chart of a presentation the trivializations in \eqref{eq:grecord} below have transition torus given by the exact $i_j^t$ of \eqref{eq:gapprox} on each $W_r$.
\end{theorem}

\subsubsection{Recovering the last list}

\sectionopening{Here we recover the final list of chambers from the presentation of Section~\ref{sec:gnear} modulo $\mathcal I_Z^{[Q^r]}$.}

The ring of $W_r$ on a completed chart is $S/J^{[Q^r]}$, and likewise on the original affine, since if $J$ is generated by $b'$ elements then
\[
           J^{b'(q-1)+1}\subseteq J^{[q]}\subseteq J^q
\]
by counting exponents, also before completion. With $T,R_j$ of \eqref{eq:gprescribed} and $r\ge1$, take the flags of
\begin{equation}\label{eq:grecord}
         Y_j^{(r)}=\Phi^r(T)\,
                 \Phi^{r-1}(R_d)\cdots\Phi(R_d)\,R_j .
\end{equation}
The middle product is empty at $r=1$. In $\Phi^r(T)$ use the ring map $S/J\to S/J^{[Q^r]}$, $[x]\mapsto x^{Q^r}$ ($x$ any lift); so this factor satisfies the group equations. Although this map also raises scalars of $k$, the entries are functions on the chart and define flags over $k$ by the given rational equations. All factors are bounded with their inverses, $T$ with bound $u$ by \eqref{eq:gunraised}, so by \eqref{eq:gwide} the whole product has bound
\[
                u+r_*c_0<B,
\]
well inside the flag interval of Section~\ref{sec:projectivesupport}.

Since $\Phi^{r+1}(T)\Phi^r(R_d)=\Phi^r(T)$ by \eqref{eq:gprescribed}, \eqref{eq:grecord} reads $Y_j^{(r)}=\Phi(Y_d^{(r)})R_j$. As $R_0$ is Iwahori, the initial flag is the Frobenius of the last; the factors of $R_j$ give the successive panels over this ring. On the reduction, $Y_j^{(r)}=L_j^t$ by repeated use of \eqref{eq:gprescribed}.

Applying $\Phi^r$ to the flags gives a list in the original $U_g$ (apply the coefficient ring map to the reduced list; the chart is rational), and the criterion after Proposition~\ref{prop:finitetower} applies: the successive lists are the flags of $\Phi^{r-i}(Y_j^{(r)})$, $i=0,\ldots,r$, each starting at the previous last flag.

This gives a morphism of the affine piece to $Z_r$. On $W_{r-1}$ the first two factors combine by \eqref{eq:gprescribed} if $r\ge2$, and give the original list if $r=1$; this is the compatibility in \eqref{eq:giso} on each chart.

\subsubsection{Transitions with their torus values}

\sectionopening{Here we prove that the local tower maps glue and compute their torus transitions from the comparisons of Section~\ref{sec:gordinary}.}

On an intersection let $H=H_{xy}$ (Section~\ref{sec:gframes}); it is rational with both bounds $\le4B$. The matrices of Lemma~\ref{lem:galign} satisfy on the marking
\begin{equation}\label{eq:gbackward}
                    T_y=H^{-1}T_x\bar i_d^t+O(t^{e-12B}).
\end{equation}
Indeed $D_y=\delta D_x\kappa_0$, so
\[
       g_y^{-1}D_y=(g_y^{-1}\delta g_x)(g_x^{-1}D_x)\kappa_0 .
\]
The factors on the right match $H^{-1},T_x,\bar i_d^t$ at widths $\le4B,B,3B$, the left matches $T_y$ at width $\le B$; increasing both widths to $12B$ and comparing ordinary coefficients gives \eqref{eq:gbackward}. The inverse occurs because $H$ takes the $y$-list into the $x$-trivialization.

Apply $\Phi^r$ to \eqref{eq:gbackward} over $S/J^{[Q^r]}$. In the remaining product of \eqref{eq:grecord} use
\[
                   R_j(y)=(K^t)^{-1}R_j(x)i_j^t .
\]
By \eqref{eq:gapprox} each intervening pair satisfies $\Phi^{a+1}(i_d^t)\Phi^a(K^t)^{-1}=1+O(t^{e-3B})$, integral with its inverse, and the ordinary pole bounds of the other factors sum to $\le4B+u+r_*c_0\le5B$. Replacing the pairs successively gives
\[
              Y_j^{(r)}(y)=H^{-1}Y_j^{(r)}(x)i_j^t
                                      +O(t^{e-17B}) .
\]
Left multiplication by $Y_j^{(r)}(x)^{-1} H$ increases the bound by $\le5B$, whence
\begin{equation}\label{eq:grealtransition}
          Y_j^{(r)}(x)^{-1}H Y_j^{(r)}(y)
                       =i_j^t+O(t^{e-22B})\in I_t .
\end{equation}
For the membership: the left side is a group element over the Laurent series ring, integral, with invertible constant term, Borel on reduction; its closed matrix equations hold over the power series ring since $t$ is regular there, and its constant term is that of $i_j^t$, also over the nonreduced base. Level zero follows from level one by restriction.

Hence the morphisms glue, including the earlier lists since $H$ is rational; the transports are those of \eqref{eq:chartlabels} by construction.

The transition calculation uses only these bounds and the displayed identities, so it applies to any presentation on a completed chart with the same residual comparison and prescribed ordinary representatives, provided $T$ has matching width $\le B$ and actual bound $\le B-r_*c_0$, \eqref{eq:gprescribed} holds for the residual lists compared, and the hypotheses of Lemma~\ref{lem:galign} hold.

\subsubsection{The completed local rings}

\sectionopening{Here we use the panel parameters of Section~\ref{sec:gnear} to identify the completed local rings on both sides of the finite tower map.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:gtower}]
Let $r\ge1$. At a closed point pass to the maximal completion of $S$ and apply Theorem~\ref{apj:fixed} to our presentation and its specialized path, with $\delta=1$, the marking enlarged to the maximal ideal, and the constant terminal trivialization (Proposition~\ref{prop:gterminal}). The second family now consists of the specialized panels with independent right bends evaluated at the solution of that theorem.

Denote the bend values by $b_l$. The same width computation, with constant ordinary lifts of the specialized initial and panel matrices followed by the lower bends $L(b_l)$, gives the Iwahori comparisons \eqref{eq:gapprox} between $R_j$ and the ordinary representatives $R'_j$ of the second family.

By \eqref{eq:gtangentloss} for $i_d$ and its constant specialization (width $2c_0$, maximal ideal), $K=\sigma(i_d)$ is constant on every dual-number tangent; so is $K^t$, chosen by the open cell lift of Section~\ref{apj:mixed}, since its construction from $\theta(K)$ commutes with reduction of coefficients. The ordinary comparisons are used over the completed ring before specialization.

Let a tangent vector of $W_r$ map to $0$ in $Z_r$. Then the flags of \eqref{eq:grecord} are constant along it, and so are the factors preceding $R_j$ (positive Frobenius powers kill first-order variations). Hence the flags of $R_j$, and by $R_j^{-1}K^tR'_j\in I_t$ those of $R'_j$, are constant. Start from the constant initial trivialization and remove at each step the preceding trivialization and the current pivot; by the first-column criterion over Artin rings (Section~\ref{sec:projectivesupport}) the line of $(1,b_l)^{\mathsf t}$ equals that of $(1,0)^{\mathsf t}$, so $b_l=0$, successively.

By \eqref{apj:atpoint} all projective ratios are constant on the tangent; as $W_r\to P$ is a closed immersion (Theorem~\ref{apj:main}), the tangent is zero.

Locally at this point the completed rings of $W_r$ and $Z_r$ have presentations
\[
             k[[U_1,\ldots,U_d]]/\mathfrak a^{[Q^r]},
            \qquad
             k[[V_1,\ldots,V_d]]/\mathfrak b^{[Q^r]},
\]
respectively, by smoothness of $X$ along $Z$ and by \eqref{eq:thicklocal}; here $\mathfrak a,\mathfrak b$ cut out the completed reduced supports (reduced by the completion argument of Section~\ref{apj:whole}), and bracket powers commute with extension of ideals by the Frobenius identity. Neither presentation has a linear relation.

By the tangent condition the completed map lifts to a substitution $k[[V]]\to k[[U]]$ with invertible linear part, an isomorphism. It maps $\mathfrak b$ onto $\mathfrak a$ (on reduction it is the isomorphism at level zero), hence $\mathfrak b^{[Q^r]}$ onto $\mathfrak a^{[Q^r]}$; this is the isomorphism of completed local rings.

Both schemes are projective and, by its reduction, the map has one-point closed fibres, so it is finite by the relative hyperplane argument of Section~\ref{sec:projectivesupport}. At each closed point the fibre is local Artinian, so the completion of the finite algebra is the one just compared; by faithful completion the kernel and cokernel of the map of finite modules vanish, proving \eqref{eq:giso}.
\end{proof}

\subsection{Rational cuts in the ambient variety}\label{sec:gcore}

\sectionopening{In this subsection, we use the finite tower of Section~\ref{sec:gtower} to determine the scheme structure of the rational cuts in the ambient variety.}

Let $r_*\ge3$ and $Q\ge Q_*$ (Section~\ref{sec:finitejets}), with the preceding bounds; as there are finitely many words and cuts, all their rotations may be included in the maximum defining $Q_*$. In $\mathcal B_j,S_j,C_{i,j,g}$ of \eqref{eq:partfrob}, $j$ is a cut and $i$ a level. Let $\mathcal R$ be a set of representatives of rational chambers modulo $\Gamma$. Every nilpotent in $S_j$ is retained.

Define the closed subscheme $C_{j,g}=\alpha_3^{-1}(C_{3,j,g})\subset W_3\subset X$ and put
\[
          C_j=\coprod_{g\in\mathcal R} C_{j,g},\qquad
                  \mathfrak b_j=\mathcal I_{C_j/X}.
\]
The union is finite with disjoint supports by the displacement bound. In this subsection $C_j$ denotes this scheme; \emph{cut block} means the coordinate list at $j$.

\begin{proposition}\label{prop:gambientcore}
For every $j,g$ there is a canonical identification in the $g$-chart of $C_{j,g}$ with $S_j$, given by the reordered list $(l,b)$. For each $i\le r_*$ one has
\begin{equation}\label{eq:gcoreslice}
                    C_{j,g}\cap W_i=\alpha_i^{-1}(C_{i,j,g}).
\end{equation}
Moreover
\begin{equation}\label{eq:gcoredepth}
 \mathcal I_Z^{[Q^2]}\subseteq\mathfrak b_j,\qquad
          \mathcal I_Z^{[Q^{m+2}]}\subseteq \mathfrak b_j^{[Q^m]}
                          \qquad(m\ge1).
\end{equation}
For $1\le m\le r_*-2$ the $Q^m$ bracket neighbourhood of $C_{j,g}$ in $X$ is isomorphic by \eqref{eq:jetturn} and $\alpha_{m+2}^{-1}$ to that of $S_j$ in $\mathcal B_j$. It also identifies the ordinary neighbourhoods through power $Q^m$.
\end{proposition}
\begin{proof}
For $i\ge3$ apply Theorem~\ref{thm:thickchart} with $m=1$. On $S_j$ we have $p_0=1$, so $h=1$ in \eqref{eq:shortLang} on the scheme itself, and at every such level the isomorphism of cores is the same list formula. The insertions preserve that list and the recorded list is a local immersion, so these cores agree under the insertions.

For $i<3$ the pullback of the defining equation on the recorded chamber is the same fibre condition, proving \eqref{eq:gcoreslice}.

Every local section $f$ of $\mathcal I_Z$ restricts to a nilpotent on $C_j$. By the argument preceding Theorem~\ref{thm:thickchart}, $\mathfrak F^2$ on each $S_j$ factors through its reduction; as coefficient conjugation on this rational scheme preserves its nilradical, $f^{Q^2}=0$ on $C_j$. This is the first inclusion of \eqref{eq:gcoredepth}.

The second follows by taking bracket powers. Hence the $Q^m$ bracket neighbourhood of $C_{j,g}$ lies in $W_{m+2}$, where its ideal is the same bracket power of the restricted ideal (bracket powers commute with quotients); now apply \eqref{eq:gcoreslice} and Theorem~\ref{thm:thickchart}. Ordinary powers through $Q^m$ give the same quotients before and after truncation since
\[
    \mathfrak b_j^{[Q^m]}\subseteq\mathfrak b_j^{Q^m}.
\]
\end{proof}

In particular the overlap formulas of Section~\ref{sec:jetoverlap} apply in $X$ to both orders of the two cuts of a word $D D^*$: for two such neighbourhoods in $W_i$, their scheme intersection in $X$ is that in $W_i$, both being defined by the sum of the ideals.

\subsubsection{Determining the entire ideal from level three}

\sectionopening{Here we prove that level three of the tower determines the entire ideal of the rationality condition in Section~\ref{sec:gorder}.}

\begin{theorem}\label{thm:gambientideal}
In every presentation of Lemma~\ref{lem:gpresent}, the ideal $\mathfrak a_j$ of Theorem~\ref{thm:gorder} is exactly $\mathfrak b_j S$. This equality holds before taking powers or radicals.
\end{theorem}
\begin{proof}
The ordinary product
\[
                       P_j^t=\Phi(R_j^{-1}R_d)R_j
\]
matches $P_{x,j}$ of \eqref{eq:gcircuit} at width $3(B+c_0)<e$. On $W_i$, $i\ge1$, put $Y_j=Y_j^{(i)}$; then $Y_j=\Phi(Y_d)R_j$ gives
\begin{equation}\label{eq:grealposition}
               \Phi(Y_j)^{-1}Y_j
                  =\Phi(Y_j^{-1}Y_d)R_j=P_j^t .
\end{equation}
This persists at level zero by restriction. Over every quotient of the chart ring of $W_i$, by \eqref{eq:gposition}, $\mathfrak a_j$ maps to $0$ iff the recorded flag at $j$ equals its coefficient Frobenius; here flag equality is the Iwahori condition for the relative matrix over that quotient (lattice and Borel criterion of Section~\ref{sec:projectivesupport}).

We show that this fixed condition is the union of the scheme fibres in \eqref{eq:gcoreslice}. At a closed point of its support the cut chamber is rational (Theorem~\ref{thm:gorder}), hence at exactly one of the indicated sites; translate to the chart of that site, which contains the point since the first flag is at distance $\le d$ from it.

The translations are rational and commute with coefficient Frobenius, and on this chart the chamber specializes to $o$. In affine Grassmannian minor charts for the subspaces of the flag interval, with graph coordinates relative to the standard subspaces at $o$ and rational complements, the fixed condition is $x^Q-x=0$ for every graph entry $x$.

Since $x^Q-x=-x(1-x^{Q-1})$ with $1-x^{Q-1}$ a unit at this point, the local ideal is generated by all the $x$, i.e.\ it is the fibre ideal of $o$. Away from the indicated supports both ideals are the unit ideal at closed points. This determines the ideals on $W_i$: the criterion over every quotient determines an ideal (use each of the two ideals in turn as quotient ideal), and equality of coherent ideals is local at closed points.

Take $i=3$ and write $I=\mathfrak b_j S$. We have shown
\[
                  \mathfrak a_j+J^{[Q^3]}=I ,
                      \qquad J^{[Q^3]}\subseteq I^{[Q]}
\]
by \eqref{eq:gcoredepth}. At a maximal ideal $\mathfrak m\supseteq I$ we have $J^{[Q^3]}\subseteq I^{[Q]}\subseteq\mathfrak mI$ as $Q>1$, so $I/\mathfrak a_j=0$ there by Nakayama's lemma. At any other maximal ideal $\mathfrak m$ still $J\subseteq\mathfrak m$, so the displayed equality gives a unit in $\mathfrak a_j$ locally. Hence $\mathfrak a_j=I$. 
\end{proof}

A single finite level determines the full ideal because of the independent bound on the nilpotents of the two rotated fibres; identifying the reduced supports alone would not suffice.

\subsubsection{A bound on ordinary powers near the support}

\sectionopening{Here we extend the ideal identities of Section~\ref{sec:gorder} to one neighbourhood of the support for every ordinary power and every selected cut.}

Assume the position coordinates were included at cut $j$, and let $\mathcal J_j\subseteq\OO_X$ be their ideal, the image of the evaluation map from copies of the inverse cut line; in a local trivialization it is generated by their coefficients.
\begin{corollary}\label{cor:gambientpower}
For $M_0,N_*$ of Theorem~\ref{thm:gorder} one has
\begin{equation}\label{eq:gambientpowers}
 \mathcal J_j\subseteq\mathfrak b_j^{N_*}\quad\text{on } X,\qquad
 \mathfrak b_j^{M_0+(l-1)N_*}
             =\mathcal J_j^l\mathfrak b_j^{M_0-N_*}
                  \quad(l\ge1)\quad\text{near }Z .
\end{equation}
One open neighbourhood of $Z$ works for all $l$ and the finitely many selected cuts; on it the common zero set of the position coordinates is $|C_j|$, and for a discrete valuation ring mapping into it, $\operatorname{ord}\mathcal J_j=N_*\operatorname{ord}\mathfrak b_j$ (infinite orders allowed).
\end{corollary}
\begin{proof}
A unit denominator in the cut block gives the projective trivialization on the presentation, so $\mathcal J_j S=\mathfrak d_j$. By Theorems~\ref{thm:gorder} and~\ref{thm:gambientideal} and faithful local completion, the inclusion and the equality for $l=1$ hold at each closed point of $Z$. The inclusion holds elsewhere since $\mathfrak b_j=\OO_X$ off $C_j$.

The equality for $l=1$ fails exactly on $\operatorname{Supp}\big(\mathfrak b_j^{M_0}/\mathcal J_j\mathfrak b_j^{M_0-N_*}\big)$, a closed set disjoint from $Z$; on its complement the higher equalities follow by iteration. Intersect these opens over the cuts. Taking radicals gives the zero sets. For finite orders the equality for $l=1$ gives $M_0\operatorname{ord}\mathfrak b_j=\operatorname{ord}\mathcal J_j+(M_0-N_*)\operatorname{ord}\mathfrak b_j$; for infinite order use the inclusion.
\end{proof}

\subsection{The cut lines in the ordinary trivializations}\label{sec:gline}

\sectionopening{In this subsection, we express the cut lines on the tower of Section~\ref{sec:gtower} in terms of the ordinary determinant lines of the chambers.}

Let $\mathscr H_j$ be the pullback to $X$ of $\OO(1)$ on the projective factor of cut $j$; in the next comparison line bundles are written additively. Recall that $B_{j,i}$ of \eqref{eq:unpowered} is the descended $(Q-1)$-st power of the normalized determinant of the recorded chamber on $Z_i$, taken without a preceding $\mathfrak F^i$.

\begin{theorem}\label{thm:gline}
For every $0\le i\le r_*$ there is an identification
\begin{equation}\label{eq:gline}
                 \mathscr H_j|_{W_i}
                         \simeq 2c\,\alpha_i^* B_{j,i}.
\end{equation}
It is compatible with restrictions to lower levels. In the neighbourhoods of Proposition~\ref{prop:gambientcore} for the cut $a$ the corresponding line on $\mathcal B_a$ is
\begin{equation}\label{eq:glinechart}
        2c(Q-1)
             \begin{cases}
                \mathcal D(l_j)& j\le a,\\
                \mathcal D(b_{j-a})& j\ge a .
             \end{cases}
\end{equation}
At the common index $a$ use the normalized endpoint projection. Here $\mathcal D$ is \eqref{eq:detflag} and $b,l$ are the two galleries in \eqref{eq:partfrob}.
\end{theorem}

\subsubsection{A relative determinant on one panel}

\sectionopening{Here we compute the relative determinant for two adjacent chambers of Section~\ref{sec:gordinary} by cancelling the common lattice factors.}

On a common ordinary chart let $y_j$ be the recorded chamber and $\mathcal D_j=\mathcal D(y_j)$. We compute coefficients of sections in a basis (the inverse factor occurs in the change of basis). Put
\[
               \chi_{b,s}(t')=\prod_a
                       \lambda_a(t')^{w_{b,s}(a)-d_b(a)},\qquad
                  \chi_s=\prod_b\chi_{b,s}.
\]
By \eqref{eq:gdegree}, $\chi_s(\beta^\vee(v))=v^{A_s/2}$. Let $t_j$ be the torus of $i_j^t$ in \eqref{eq:gapprox}. We claim that the coefficient change from the $x$- to the $y$-presentation for $\mathcal D_l-\mathcal D_{l-1}$ is
\begin{equation}\label{eq:grelative}
                         \chi_{s_l}(t_l t_{l-1}^{-1}).
\end{equation}

For each $b$ let $\Lambda_b$ be the lattice with depths $d_b(a)$ in the ordinary disc, and $\Lambda'$ that with depths $w_{b,s_l}(a)+u'$, with $u'$ large enough that $\Lambda'\subseteq\Lambda_b$. Then $\Lambda'$ is preserved by Iwahori elements and by a panel factor of type $s_l$: the proof of \eqref{eq:gswap} applies with uniformizer $t$ over arbitrary coefficient rings, by the same open cell coordinates and integral root formulas.

Hence the two trivializations at $l-1,l$ in \eqref{eq:grecord} (at level zero, their restrictions) give the same translate of $\Lambda'$. With this common sublattice the relative determinant factor for $b$ has a basis from the two copies of $\Lambda_b/\Lambda'$ in a fixed monomial order (determinant at $l-1$, inverse at $l$); by refinement to a common deeper cutoff it agrees with the ratio in \eqref{eq:detflag}.

An Iwahori element with torus $t'$ has determinant $\chi_{b,s_l}(t')$ on $\Lambda_b/\Lambda'$: order the monomials by their actual exponent of $t$, then by increasing height; integrality forbids a decrease of exponent, and at equal exponent only the Borel reduction occurs, whose diagonal acts on each weight space by the scalar $\lambda_a(t')$.

Thus the determinant is $\prod_a\lambda_a(t')^{w_{b,s_l}(a)+u'-d_b(a)}$, and the terms in $u'$ cancel as $\sum_a\lambda_a=0$. By \eqref{eq:grealtransition} the torus of each comparison is $t_j$ over the actual ring of the finite scheme, so transporting the basis at $y$ into the $x$-chart gives the multiplier $\chi_{s_l}(t_{l-1})/\chi_{s_l}(t_l)$.

This proves \eqref{eq:grelative} for coefficients; the fixed rational lines from translating the two cutoffs cancel in the relative determinant.

\subsubsection{The section multipliers}

\sectionopening{Here we identify the section multipliers of Section~\ref{sec:gcompar} with the ordinary determinant characters on the tower.}

\begin{proof}[Proof of Theorem~\ref{thm:gline}]
By Lemma~\ref{lem:galign} and \eqref{eq:gapprox}, $(t_l t_{l-1}^{-1})^Q=\beta_l^\vee(v_l^Q)$ over $S$; as $S$ is reduced, cancellation in split torus coordinates gives $t_l t_{l-1}^{-1}=\beta_l^\vee(v_l)$. With the residual markings of Lemma~\ref{lem:galign}, the same cancellation in \eqref{eq:gmult} gives the multiplier $\prod_l v_l^{-c A_l\varepsilon_{jl}}$ for $\mathscr H_j$ in the marked trivializations. Only then restrict to $W_i$, where Frobenius need not be injective.

In particular \eqref{eq:grelative} and the local trivializations give the isomorphism with
\begin{equation}\label{eq:gtelescope}
       -2c\sum_{l=1}^d\varepsilon_{jl}
                          (\mathcal D_l-\mathcal D_{l-1})
          =2c\big((Q-1)\mathcal D_j+\mathcal D_0-Q\mathcal D_d\big)
\end{equation}
in the ordinary charts. On the left, a generating tuple of evaluated coordinates gives the basis of the pullback of $\OO(1)$ in which those entries are the coefficients of its sections; on the right, the relative determinant bases above. Equality of coefficient changes glues these local identifications.

Since the initial flag is $\mathfrak F y_d$ as a scheme equation, the rational determinant formula identifies $\mathcal D_0$ with $Q\mathcal D_d$ on the chart. This respects translation of the cutoffs: the same one-dimensional rational space occurs at every position, and any change by $\lambda\in\kappa^\times$ satisfies $\lambda^Q=\lambda$.

Hence \eqref{eq:gtelescope} and the descent of Theorem~\ref{thm:recorded} give \eqref{eq:gline}; all bases restrict from the top level since \eqref{eq:grecord} restricts as matrices. Finally \eqref{eq:jetturn} uses negative translations $\mathfrak F h,h$ of the two portions, which the normalized projections of Section~\ref{sec:negchart} remove compatibly with composition.

At the joining index the two trivializations agree by $(\mathfrak F h)p_0=h$ and multiplicativity of the projection identification, proving \eqref{eq:glinechart} with its normalization.
\end{proof}

\subsubsection{Both opposite degrees and the ordinary separation order}\label{sec:gdegrees}

\sectionopening{Here we compute the two opposite degrees for $w=DD^*$ and the separation order along the rational cuts of Section~\ref{sec:gcore}.}

Let $w=D D^*$ have length $2L$, with the hypotheses already imposed. Use \eqref{eq:gpure} and the position coordinates at $r_0=2L$, $r_1=L$, in multiplicative notation. For an integer $b\ge1$ put
\[
    F_a=\mathscr H_{r_a}^{\,b},\qquad
        C=\frac{2cb}{Q},\qquad
        u_0=QC(Q-1),\qquad u_1=C(Q-1),\qquad s=bN_* .
\]
These are integral since $Q\mid c$ by \eqref{eq:gratio}; this $C$ is only the common degree factor.

\begin{corollary}\label{cor:gcost}
On each of the neighbourhoods of Proposition~\ref{prop:gambientcore} at a site of side $a$,
\begin{equation}\label{eq:gopposite}
             F_a\simeq\OO,\qquad F_{1-a}\simeq\lambda_a^{u_a}.
\end{equation}
The same holds on the cores, and both lines are globally generated. For every point $x$ outside the cores of side $a$ with $\overline{\{x\}}\cap Z\ne\emptyset$, some section of $F_a$ vanishes to ordinary order $\ge s$ on all scheme cores of side $a$ and is nonzero at $x$. All this holds also on each $W_i$ for the corresponding intersections. The ratios satisfy
\begin{equation}\label{eq:gcost}
     \frac{u_0}{Qs}=\frac{u_1}{s}=
                 \frac{(Q-1)(Q+K-1)}{Q(Q-p^2)}
                   \le 2K ,
\end{equation}
and are $<2$ for $Q\ge K-1+2p^2$. The constants use only $K$ of \eqref{eq:gsize}, independent of ramification and of both linear system degrees.
\end{corollary}
\begin{proof}
Use \eqref{eq:glinechart}. The opposite chamber is the middle chamber of $l$ on side zero, and on side one the terminal chamber of the first, unraised gallery $b_\bullet$ in \eqref{eq:partfrob}, with $\mathcal D(b_L)^Q=\lambda_1$ by Section~\ref{sec:negchart}; this gives $u_0,u_1$. For smaller levels intersect the core or neighbourhood with $W_i$ and restrict.

Global generation follows from the projective coordinates. The open of Corollary~\ref{cor:gambientpower} contains every point whose closure meets $Z$; the $b$-th power of a position coordinate nonzero at the given point has order $\ge bN_*=s$ by the global inclusion there, also after restriction since products map to products. Equation \eqref{eq:gratio} gives \eqref{eq:gcost}; the strict inequality follows from $Q+K-1\le 2(Q-p^2)$ and $Q-1<Q$.
\end{proof}

Thus, under its length and exponent hypotheses, Corollary~\ref{cor:openlines} applies on $X$ with these two lines and the pullback convention, and on $Z_i$ with the pushforward convention and the restricted lines. For comparison with \eqref{eq:sharpnew}, choose $b$ divisible and large enough that $C=(Q+2)u$ with $u$ in the range of Corollary~\ref{cor:recordsep}, simultaneously at the finitely many positive levels.

Then \eqref{eq:gline} gives the same lines as there, and the finite system of that corollary gives order $QC(Q-1)/(Q+2)\ge s=QC(Q-p^2)/(Q+K-1)$, since
\[
     (Q-1)(Q+K-1)-(Q+2)(Q-p^2)
                         =(K+p^2-4)Q+2p^2-K+1
                         =K(Q-1)+(p^2-4)Q+2p^2+1>0
\]
as $p\ge2$. Only the ambient sections are needed for the common lower order.

Proposition~\ref{prop:linearjets} also needs a formal trivialization of $F_a$ at its own cores; there is one on an actual open neighbourhood. Indeed, by properness, on each irreducible component of the reduced cores a section of $F_a$ is constant in the trivialization of \eqref{eq:gopposite} (as in the proof of that proposition), so global generation and avoidance of finitely many proper linear subspaces give a single section nowhere zero on their union.

Its nonvanishing open contains all the scheme cores, so for either side the linear extension bound of Proposition~\ref{prop:linearjets} holds with $L=F_a$, $M=F_{1-a}$ and the displayed $s$. This trivialization may differ from the normalized endpoint trivialization by a unit; comparison with an entire tower completion in the normalized trivializations needs an additional argument.

\subsection{Completion along a rational cut}\label{sec:gformal}

\sectionopening{In this subsection, we extend the comparison of Section~\ref{sec:gcore} from finite transverse orders to the full completions along a rational cut.}

Proposition~\ref{prop:gambientcore} compares a bounded number of transverse orders. We construct an isomorphism of the full completions, compatible with the chosen finite models to \emph{every} order inside each; this matters since the ideal of a cut in $W_i$ need not be nilpotent.

Fix a cut $a$ and a rational centre $g$. Recall the tower $\mathcal B_a$ of \eqref{eq:partfrob}: suffix gallery $b$ of length $d-a$, initial gallery $l$ of length $a$ starting at $\mathfrak F b_{d-a}$. On the negative chart of the endpoint $l_a$ let $p_0\in N^-$ represent it; by Section~\ref{sec:negchart} the coefficients of $p_0-1$ generate the scheme ideal of $S_a$.

Both bounds on $p_0$ are $\le c_0$, since a panel representative has this bound and $p_0$ differs from it on the right by an Iwahori element. For each $0\le i\le r_*$ there is a morphism of completions
\begin{equation}\label{eq:greverse}
       m_i:\widehat{(Z_i)}_{C_{i,a,g}}\longrightarrow
                       \widehat{(\mathcal B_a)}_{S_a}.
\end{equation}
Explicitly, in the $g$-chart with recorded flags $y_j$ let $h'$ be the negative representative of $y_a$. Then
\begin{equation}\label{eq:gchartinverse}
     b_v=(h')^{-1}y_{a+v},\qquad
     l_j=\Phi(h')^{-1}y_j,\qquad p_0=\Phi(h')^{-1}h' .
\end{equation}
Here $0\le v\le d-a$, $0\le j\le a$. The first two equalities give the starting conditions by $y_0=\mathfrak F y_d$; in the last, both sides are negative representatives agreeing as flags, hence as matrices. Existence of $h'$ on the nonreduced chart follows by pullback from the reduced unrestricted gallery tower (Section~\ref{sec:finitejets}).

On the core $h'=1$, and the formulas at all orders are compatible, giving \eqref{eq:greverse} as in Section~\ref{sec:finitelines}.

Enlarge $n_0$ so that $n_0\ge d$ before fixing the bounds in \eqref{eq:gwide}. Then the open $V_g$ of Section~\ref{sec:gordinary} contains the reduced core at $g$, and $h'$ there, where defined, has both bounds $\le u$: on this chart the initial flag is at distance $\le3n_0$ from the centre, so the argument preceding \eqref{eq:gunraised} applies to the chamber at $a$. Let $b_h=nC$ with $C$ chosen at $u$ in \eqref{eq:gliftbounds}, and fix
\begin{equation}\label{eq:gextra}
                  u'=\max(2b_h,c_0)
\end{equation}
and impose \eqref{eq:gwide} also with the three constants of \eqref{eq:gliftbounds} computed at $u'$. Both $u$ and $u'$ are fixed before $R$, independently of $Q$ and $e$.

\begin{theorem}\label{thm:gformal}
With these bounds and the hypotheses of Section~\ref{sec:gcore} there is an isomorphism
\begin{equation}\label{eq:gfull}
        \psi_{a,g}:\widehat{(\mathcal B_a)}_{S_a}
                     \xrightarrow{\ \sim\ }\widehat X_{C_{a,g}}
\end{equation}
taking the scheme core to the scheme core. For each $0\le i\le r_*$ the composite $\psi_{a,g}m_i$ is the completion of
\[
             Z_i\xrightarrow{\ \alpha_i^{-1}\ } W_i
                                   \lhook\joinrel\longrightarrow X
\]
along $C_{i,a,g}$. Hence $\psi_{a,g}$ induces the maps of Proposition~\ref{prop:gambientcore} to their indicated orders.
\end{theorem}

\subsubsection{Choosing one lift of the endpoint}

\sectionopening{Here we choose the lift of the endpoint in Section~\ref{sec:glift} compatibly over a whole reduced chart of the opposite unipotent subgroup.}

We need control on a whole reduced chart, not only at the identity. For $h\in N^-$ with both bounds $\le u$ over a reduced algebra let $H(h)$ be its lift from Lemma~\ref{lem:glift}; it has both bounds $\le b_h$, and $H(1)=1$.

\begin{lemma}\label{lem:gbeta}
Let $S'$ be a reduced noetherian algebra, complete and separated for a radical ideal $J'$, and $p_0\in N^-(S')$ with both bounds $\le c_0$ and $p_0\equiv1\bmod J'$. There is a choice $\beta$ matching $p_0$ at width $\le B/10$ with $\beta\equiv1\bmod J'$, commuting with continuous base changes between these data. If after such a change
\[
                 p_0=\Phi(h)^{-1}h,\qquad
                 h\equiv1\bmod J',\qquad h\in N^-(S')
\]
with both bounds on $h$ at most $u$, the chosen lift satisfies
\begin{equation}\label{eq:gbeta}
                     \beta=\sigma(H(h))^{-1}H(h).
\end{equation}
Here $S',J'$ denote the new pair.
\end{lemma}
\begin{proof}
Consider the reduced affine scheme of negative matrices $h$ with both bounds $\le u$: take variables for the coefficients of $t^0,\ldots,t^{-u}$, impose the closed group equations, the constant opposite unipotent condition and the adjugate bound, and take the radical. Thus every regular function on it has a polynomial representative in these coefficients. Use its universal matrix.

For an ordinary polynomial matrix $A$ in nonnegative powers of $t$ let $\mathcal T(A)$ denote its termwise multiplicative lift with $t$ replaced by $\varpi$. In the mixed ring of the affine scheme form
\[
   \varpi^{u'}\sigma(H(h))^{-1}H(h)
               -\mathcal T\big(t^{u'}\Phi(h)^{-1}h\big) .
\]
It is integral by \eqref{eq:gextra}, and its $\theta$-image is $0$ by the width comparison, so all first digits in the power basis vanish. Polynomial representatives of the other digits, with first digits identically zero, give a matrix $\mathcal L$ in $K_\theta$ on any coefficient tuple of the indicated size, with value $0$ at the identity tuple since the lift takes the identity to itself.

Over $S'$ use the coefficientwise limit, in the $J'$-adic topology,
\begin{equation}\label{eq:gnegativeinfty}
           h_\infty=\lim_{v\to\infty}
                 \Phi^{v-1}(p_0)\cdots\Phi(p_0)p_0 .
\end{equation}
The limit exists since $\Phi^v(p_0)\equiv1\bmod (J')^{Q^v}$ and each coefficient of a product of two polynomials in $t^{-1}$ is a finite sum. Only the coefficient tuple $[h_\infty]_{\le u}$ of $t^0,\ldots,t^{-u}$ is used; no uniform degree bound for the product is claimed.

Take the initial matrix $Y_0$ of the iteration in Lemma~\ref{lem:glift} now with
\begin{equation}\label{eq:gbetastart}
       \varpi^{u'}Y_0=\mathcal T(t^{u'}p_0)
                              +\mathcal L([h_\infty]_{\le u}).
\end{equation}
It has initial pole bound $u'$ and the same cleared $\theta$-image as the usual initial matrix, so the initial errors in the polynomial equations have the bounds of that lemma. The iteration gives a mixed group element matching $p_0$ at the claimed width (by the extra choice of $B$), $\equiv1\bmod J'$ since modulo $J'$ \eqref{eq:gbetastart} starts at $Y_0=1$. The finite coefficient truncations and digit limits defining this lift commute with the stated base changes.

If $p_0=\Phi(h)^{-1}h$, the finite product in \eqref{eq:gnegativeinfty} is $\Phi^v(h)^{-1}h$, so $h_\infty=h$ and the polynomial representatives in \eqref{eq:gbetastart} give $Y_0=\sigma(H(h))^{-1}H(h)$, already a group element and hence fixed by the polynomial correction. This proves \eqref{eq:gbeta}.
\end{proof}

\subsubsection{The morphism from the tower}

\sectionopening{Here we use the local presentations of Section~\ref{sec:gnear} to define a morphism from the completed tower to the completed ambient variety.}

Complete affine pivot charts of $\mathcal B_a$ along $S_{a,\mathrm{red}}$, and let $S',J'$ be their rings (reduced by Section~\ref{apj:whole}) and extended radical ideals. Completing along the scheme fibre or its reduction gives the same result, since on a finite affine cover some power of the radical lies in the original ideal.

The lift $\beta$ of Lemma~\ref{lem:gbeta} depends only on $p_0$ with the fixed polynomial choices, hence agrees on the completed intersections.

Take ordinary trivializations $A_v$ of the first gallery $b$, starting at $A_0=1$, by successive pivots, and set $A=A_{d-a}$. In the original word order consider the list
\begin{equation}\label{eq:gordered}
                l_0,\ldots,l_a=p_0 o,\quad
                              p_0 b_1,\ldots,p_0 b_{d-a}.
\end{equation}
Starting at $\Phi(A)$, choose successive pivot matrices as in \eqref{eq:gunraised} representing this list by $E_j$; this is possible on a cover by smaller charts, by the panel action on the last $d-a$ steps. In particular
\[
                         E_d^{-1}p_0A\in I_t.
\]
Let $A^\tau$ be the lift of $A$ by the product of the corresponding mixed pivots of $b$, and $M_j$ the lifts of the $E_j$ starting at $\sigma(A^\tau)$ with the mixed pivots for \eqref{eq:gordered}; the matching widths are $\le c_0$ for $A$ and $\le2c_0$ for each $E_j$. Define
\begin{equation}\label{eq:gmarkedrot}
 \begin{aligned}
      D&=gM_d,& h&=\sigma(M_d^{-1}\beta A^\tau),\\
      r_j&=\sigma(M_d^{-1}\beta)M_j,&
                    R_j&=\Phi(E_d^{-1}p_0)E_j .
 \end{aligned}
\end{equation}
The initial matrices $h,R_0$ are Iwahori by \eqref{eq:matchedI}, the product inside $\sigma$ matching at width $\le B/10+3c_0$. Both are followed by the matched panel steps, so both relative words have actual bounds $c_0$ and matching widths $\le B/10+4c_0\le B+c_0$. Since $\sigma(D)r_j=g\sigma(\beta)M_j$, closing holds on $S'/J'$.

For two choices $x,y$ on an overlap put $i_j=M_j(x)^{-1}M_j(y)$. Then $i_d=D_x^{-1}D_y$ and
\[
           r_j(x)^{-1}\sigma(i_d)r_j(y)=i_j
\]
by the common $\beta$. By construction $E_j(x)^{-1}E_j(y)\in I_t$, so $\sigma(i_j)\in I_\varpi$ by \eqref{eq:matchedI}. The panel calculation of Section~\ref{sec:gframes} applies to these ordinary comparisons with exactly these $i_j$ on the mixed side, so \eqref{eq:gframeval} holds by the proof there, including the added block.

Locally one denominator per block is a unit, so we get a morphism to the product $P$ of projective spaces on every thickening of the reduced fibre. On the reduction it gives the reordered list of Proposition~\ref{prop:gambientcore} in $Z$: on $S'/J'$ we have $p_0=\beta=1$, the mixed pointed comparison identifies the values at all closed points, and both schemes compared are reduced.

This map to $P$ comes from a unique morphism into the completion of $X$. At each closed point of the reduced fibre apply Theorem~\ref{apj:fixed} over the maximal completion to \eqref{eq:gmarkedrot}, with the closed specialization as target and $\delta=1$; by \eqref{apj:atpoint} the ratios are obtained by substitution into the bend series.

Theorem~\ref{apj:main} gives a homomorphism from the completed local ring of $X$ to this maximal completion with the prescribed projective ratios. Modulo the extended $J'$ these agree with the ratios of $S_{a,\mathrm{red}}\simeq C_{a,g,\mathrm{red}}\hookrightarrow X$, which are topological generators (independent linear parts); so the two homomorphisms agree modulo the extended $J'$, and the ideal of $C_{a,g,\mathrm{red}}$ maps into the extended $J'$.

Hence modulo $(J')^v$ the projective map factors through the closed image in $P$ of the $v$-th ordinary neighbourhood of $C_{a,g,\mathrm{red}}$ in $X$, on the entire thickening (check the image ideal at all closed maximal completions and use faithful completion). That neighbourhood maps by a closed immersion, so the factorizations are unique and compatible; their limit defines $\psi_{a,g}$ in \eqref{eq:gfull}.

\subsubsection{Agreement to every order inside a fixed finite level}\label{sec:ginternal}

\sectionopening{Here we verify agreement with the finite comparison of Section~\ref{sec:gtower} to every infinitesimal order inside a fixed tower level.}

At a closed point of $C_{a,g}$ put
\[
              S=\widehat{\OO}_{X,x},\qquad J=\mathcal I_Z S,\qquad
                T_i=S/J^{[Q^i]},\qquad T_0=S/J .
\]
Thus $S$ is a power series ring and $T_0$ is reduced (Section~\ref{apj:whole}); in general $T_0$ is not of finite type over $k$. Also $S$ is complete and separated for $J$: a $J$-adic Cauchy sequence converges in the maximal ideal topology, where each $J^v$ is closed by separatedness of the quotient. We use the coordinate part of Proposition~\ref{prop:gterminal} with marking $J$.

Via $\alpha_i$ take the recorded list over $T_i$ at this point and the tower point $m_i$ of \eqref{eq:gchartinverse}. Lift it to $S$ by lifting the parameters on a smooth pivot chart: on a smaller open each successive panel has one free parameter (also at the Frobenius join, by pullback of the panel bundle), and each inverted function is a unit at the closed point, so arbitrary lifts work.

The resulting homomorphism from the tower chart extends to its completion along the reduced core by maximal ideal completeness of $S$. Use the pulled back data \eqref{eq:gmarkedrot} on $S$. Over $T_0$, $h'$ of \eqref{eq:gchartinverse} has both bounds $\le u$, $h'=1$ at the closed point, and $\Phi(h')^{-1}h'=p_0$. Therefore
\[
                         \beta=\sigma(H(h'))^{-1}H(h')
                                     \quad\text{over }T_0
\]
by Lemma~\ref{lem:gbeta}, applied with the maximal ideal of $T_0$, for which the map from the tower completion to $T_0$ is continuous.

Keep $h$ and the panel matrices of \eqref{eq:gmarkedrot} over $S$, but for the marking $J$ take
\begin{equation}\label{eq:gchangedmark}
           D^\dagger=g\sigma(H(h'))M_d\quad\text{over }T_0 .
\end{equation}
Exact closing holds by direct multiplication:
\[
 \sigma(D^\dagger)r_j=g\sigma^2(H(h'))\sigma(\beta)M_j
                            =g\sigma(H(h'))M_j
                                      \quad\text{over }T_0 .
\]
The terminal trivialization relative to $g$ has bound $\le b_h+2c_0<B$. The scalar values of all polynomial coordinates in $S$ are unchanged: enlarge the marking to the maximal ideal for both choices of terminal trivialization (naturality in Proposition~\ref{prop:gterminal}); there the terminal trivializations agree since $H(1)=1$ and all other data coincide, and enlarging the marking acts by the identity on the value ring.

Modulo $J$ the ordinary matches for the trivializations relative to $g$ are
\begin{equation}\label{eq:gnewmatch}
            L_j^t=\Phi(h')E_j,\qquad T=L_d^t .
\end{equation}
These represent the given reduced list in the $g$-chart by \eqref{eq:gchartinverse}, including the suffix since $\Phi(h')p_0=h'$. We have the exact identities
\[
           \Phi(T)\bar R_j=\Phi(h')E_j,\qquad
           \Phi(T)\bar R_d=T
\]
by \eqref{eq:gmarkedrot}. In \eqref{eq:gnewmatch} the widths are $\le b_h+2c_0$ and the actual bounds $\le u+2c_0$, so the requirements following \eqref{eq:grealtransition} hold.

For equality of projective ratios over $T_0$, compare \eqref{eq:gnewmatch} with the original reduced presentation on $V_g$ pulled back along the reduced list, with centre $g$ itself. The ordinary comparisons are Iwahori since the flags agree; the mixed ones have the form \eqref{eq:gframematch} by exact closing and the common centre.

They match at widths $<5B$, so \eqref{eq:matchedI} gives the Iwahori property after $\sigma$, and the proof of \eqref{eq:gframeval} gives equality of the ratios in $T_0$ by reducedness. This comparison on $T_0$, with zero marking, uses only the coordinate assertion of Proposition~\ref{prop:gterminal}.

Let $\phi:S\to S$ be the local homomorphism induced by the lifted tower point and $\psi_{a,g}$. Since the projective ratios just compared generate the completed local ring, the reduction of $\phi$ modulo $J$ is the original map to $T_0$; thus $\phi(J)\subseteq J$. Take the pullback by $\phi$ of the presentation of Lemma~\ref{lem:gpresent} as the second family in Lemma~\ref{lem:galign}.

Take \eqref{eq:gmarkedrot} with \eqref{eq:gchangedmark} as the first. Their ratios agree by construction of $\psi_{a,g}$ and the identity on scalar values just proved; the residual comparison has been checked, and the second family retains its invertible minor. Hence \eqref{eq:grealtransition}, applied over the reduced $S$ before the passage to $T_i$, computes the recorded flags after $\phi$ over $T_i$ from \eqref{eq:gnewmatch} and $R_j$ of \eqref{eq:gmarkedrot}.

Let $i\ge1$. Since $Q^i$-th powers kill $\ker(T_i\to T_0)$, the first factor in \eqref{eq:grecord} may be computed with the actual $h',E_d$ over $T_i$ as lifts of their reductions, and \eqref{eq:grecord} telescopes over $T_i$ to
\begin{equation}\label{eq:ginternal}
    Y_j^{(i)}
       =\Phi^{i+1}(h')\,\Phi^i(p_0)\cdots\Phi(p_0)E_j
       =\Phi(h')E_j .
\end{equation}
The last step uses \eqref{eq:gchartinverse} over $T_i$; these are the original flags there. Since the recorded flags determine the morphism into $Z_i$, $\psi_{a,g}m_i$ is the specified map by Theorem~\ref{thm:gtower}. For $i=0$ this is the comparison over $T_0$.

Thus the equality holds at the completed local rings at all closed points of the core, hence on each finite ordinary neighbourhood of the core in $Z_i$ by contracting the ideal of the diagonal from those completions: on such a neighbourhood both maps into the formal target factor through finite neighbourhoods of the reduced target core, since the ideal of the reduction pulls back to a nilpotent ideal.

The target is separated and vanishing of the pulled back diagonal ideal is detected by faithful completion; passing to the limit gives the equality on the whole completion in \eqref{eq:greverse}.

\subsubsection{Recovering the ambient completion from the first tangent condition}

\sectionopening{Here we use the tangent map at the first level of Section~\ref{sec:gtower} to prove that the morphism of ambient completions is an isomorphism.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:gformal}]
At a closed point, $W_1\hookrightarrow X$ is an isomorphism on Zariski tangent spaces since its local ideal lies in the square of the maximal ideal. By the equality just proved for $i=1$, $\psi_{a,g}m_1$ is this inclusion after $\alpha_1^{-1}$, so the tangent map of $\psi_{a,g}$ is surjective. Both ambient schemes are smooth of dimension $d$ at these points.

By formal inversion $\psi_{a,g}$ is an isomorphism on completed local rings, taking the ideals of the completed reduced cores onto each other since on reductions it is the known isomorphism.

For $v\ge1$ the map from the $v$-th neighbourhood of the reduced tower core to that of the reduced core in $X$ is projective with one-point closed fibres, hence finite by the relative hyperplane argument of Section~\ref{sec:projectivesupport}. The local isomorphism identifies the $v$-th powers of the two ideals, hence the completed local rings of these neighbourhoods.

By faithful completion, as in Theorem~\ref{thm:gtower}, these finite schemes are isomorphic over the target, compatibly in $v$; this is the formal isomorphism.

Since $h'=1$ on $C_{3,a,g}$, there $m_3$ gives exactly the two portions of the list, so $\psi_{a,g}$ identifies the two scheme cores with their nilpotents. On the neighbourhood of \eqref{eq:jetchart} at $i=m+2$, \eqref{eq:gchartinverse} is the inverse of \eqref{eq:jetturn}, giving the asserted compatibility.
\end{proof}

The choice in Lemma~\ref{lem:gbeta} gives \eqref{eq:ginternal} at every internal order; the argument neither infers agreement of arbitrary mixed lifts from agreement of their finite truncations nor enlarges the fixed number $r_*$ of finite models.

\subsection{Horizontal lines on the two completions}\label{sec:gframesfull}

\sectionopening{In this subsection, we identify the pullbacks of the cut lines under the isomorphism of completions in Section~\ref{sec:gformal}, including their torus actions.}

We use additive notation. On $\mathcal B_a$ write
\[
          \mathcal E_{a,j}=
          \begin{cases}
              \mathcal D(l_j)&j<a,\\
              0&j=a,\\
              \mathcal D(b_{j-a})&j>a .
          \end{cases}
\]
The last gallery is used in its original coordinates; $l_0=o$ if $a=d$, and $l_0=\mathfrak F b_{d-a}$ if $a<d$. We use the determinant linearizations of Section~\ref{sec:negchart}, and on the negative open $\mathcal U_a$ identify $\mathcal D(l_a)$ with the trivial line by $\vartheta(l_a)$.

\begin{proposition}\label{prop:gfullframes}
For the isomorphism of Theorem~\ref{thm:gformal} there are isomorphisms
\begin{equation}\label{eq:gfullframes}
                   \psi_{a,g}^*\mathscr H_j
                            \simeq 2c(Q-1)\mathcal E_{a,j}
\end{equation}
on the tower completion. For $0\le i\le r_*$, via $m_i$ they restrict, to every order on the completion in $Z_i$, to the isomorphisms of Theorem~\ref{thm:gline} after removing the two negative translations in \eqref{eq:gchartinverse}. Consequently, on the sides of Section~\ref{sec:gdegrees}, $F_a,F_{1-a}$ satisfy \eqref{eq:gopposite} on the entire corresponding completion.
\end{proposition}
\begin{proof}
Let $\mathcal D_j'$ be the determinant of the flag of $E_j$ in \eqref{eq:gordered}. The comparisons in the proof of \eqref{eq:gmarkedrot} have ordinary matrices $E_j(x)^{-1}E_j(y)$, so the omitted-layer determinant computation of \eqref{eq:grelative} applies with these trivializations over the completed chart; by \eqref{eq:gframeval} the resulting isomorphism is
\[
       \psi_{a,g}^*\mathscr H_j\simeq
             2c\big((Q-1)\mathcal D'_j+\mathcal D'_0-Q\mathcal D'_d\big).
\]
Only the panel computation up to \eqref{eq:gtelescope} is used, since the initial and last flags of \eqref{eq:gordered} need not satisfy the closing equation on the whole tower. Instead $\mathcal D'_0=Q\mathcal D(b_{d-a})$ and $\mathcal D'_d=\mathcal D(p_0 b_{d-a})$ (also if $b_{d-a}=o$), and negative translation identifies $\mathcal D(p_0 b_{d-a})$ with $\mathcal D(b_{d-a})$, so $\mathcal D'_0-Q\mathcal D'_d=0$.

Removing $p_0$ likewise on the suffix, and using the normalized projection at $a$, gives \eqref{eq:gfullframes}.

For the completed $Z_i$ use the local rings of Section~\ref{sec:ginternal}. For the first presentation there the change of terminal marking leaves the coefficients of every block unchanged; for the second the ratios come from $X$. The change between the two local coefficient bases is \eqref{eq:gmult} with the $Q$-powers cancelled in $S$, as for \eqref{eq:grelative}.

By \eqref{eq:grealtransition} it agrees with the change of relative determinant bases for the two sets of recorded trivializations; this is a statement in $T_i$ about the constant matrices of the actual transitions. By \eqref{eq:ginternal}, and \eqref{eq:gnewmatch} at level zero, the first set is $\Phi(h') E_j$.

Simultaneous left translation by $\Phi(h')$ carries the common wall sublattices and their quotient bases to those of the translated pair, so contributes no factor to the relative determinants. At the two ends the negative identifications for $\Phi(h')p_0$ and $h'$ agree by \eqref{eq:gchartinverse}, and commute with coefficient Frobenius since all reference projections are rational.

This gives agreement at all completed local rings, hence at every order by faithful completion. The two exponents follow as in Corollary~\ref{cor:gcost}.
\end{proof}

In particular the trivializations at the sites in the last paragraph of Section~\ref{sec:gdegrees} may now be the normalized ones, using Proposition~\ref{prop:linearjets} directly with these formal trivializations; it concerns sections on the entire completion and requires no lifting of an isolated section of a single thickening.

\subsubsection{One auxiliary line with the same weights at every cut}

\sectionopening{Here we combine the determinant lines of Section~\ref{sec:gline} into an auxiliary ample line with the same weight at every cut.}

Let $\mathscr H_*$ be the pullback of the line on the added block \eqref{api:added}. Write $t_j$ for the entries of $mh$ there, so the monomial $T_{0,\nu}$ in that formula has original degrees $(t_j)_j$. There is a morphism of lines on $X$
\begin{equation}\label{eq:ganchor}
              \sum_{j=0}^d t_j\mathscr H_j\longrightarrow \mathscr H_* ,
                      \qquad \xi_\nu(mh)\longmapsto T_{0,\nu},
\end{equation}
invertible on an open containing $Z$. The source sections generate since the cut blocks do. By \eqref{api:added}, in each germ of Theorem~\ref{apj:main} the two lists have identical values in their defining trivializations, so all cross products agree as sections on the integral variety $X$ (check at one such completed local ring by injectivity into the completion, then at the generic point).

The maps on the opens of the nonzero monomials glue, and are isomorphisms along $Z$ since some monomial is a unit there in the defining trivializations. On the completion of each site this identification is given by the same monomials in the tower coefficients.

Choose $M'>\max_j t_j$ integral and put
\begin{equation}\label{eq:gaux}
             \mathcal H=k'\bigg(\mathscr H_*+
                         \sum_{j=0}^d(M'-t_j)\mathscr H_j\bigg).
\end{equation}
The line in parentheses is the pullback of a very ample line under the finite map of Theorem~\ref{apj:main}, hence ample by \cite[Lemma~17.2, p.~44]{Coh} applied over the projective image. Choose $k'$ a sufficiently large multiple of a very ample exponent so that $\mathcal H$ is very ample and both $\mathcal H-F_i$ have nonnegative coefficients, hence are globally generated. By \eqref{eq:ganchor} its identification on $W_i$ in \eqref{eq:gline} is
\[
                        2ck'M'\sum_j \alpha_i^* B_{j,i} .
\]
On each tower this gives the line $2ck'M'(Q-1)\sum_j\mathcal E_{a,j}$ on the negative open. To extend to the projective tower, replace the zero summand at $j=a$ by $\mathcal D(l_a)$, trivialized on the open by $\vartheta(l_a)$. The sum then involves all of $b,l$ with positive determinant powers, and is very ample by the successive panel flag immersion of Section~\ref{sec:projectivesupport}, applied first to $b$, then to $l$ with the graph of the Frobenius matching condition.

Each determinant uses all weight blocks with positive multiplicities. The two $F_i$ have generated extensions there by \eqref{eq:glinechart}, with the endpoint factor also at equality, and increasing $k'$ keeps every coefficient of both differences nonnegative, hence generated. These choices include the linearizations at the sites and give the auxiliary lines of Section~\ref{sec:polaropen} on $Z_3$ and on the towers, with the same further power at all positions.

\subsubsection{Isolating a whole site over an affine base}\label{sec:gsiteopen}

\sectionopening{Here we choose an open neighbourhood of an entire rational cut of Section~\ref{sec:gcore} that is projective over an affine scheme.}

We need projectivity over an affine scheme retaining every component of one core. Fix a side $i$, with $F_i$ of Section~\ref{sec:gdegrees}, a site $c'=(i,g)$ and $C_{c'}=C_{r_i,g}$. Let $\mathcal J$ be the ideal generated in $F_i$ by the $b$-th powers of the position coordinates. By Corollary~\ref{cor:gambientpower}, $\mathcal J\subset\mathfrak b_{r_i}^s$ and near $Z$ its zero set is the union of the same-side cores. We use the normalized trivializations of Proposition~\ref{prop:gfullframes}.

\begin{lemma}\label{lem:gsiteopen}
For a common positive integer $B_\circ$ there is for each site $c'$ of side $i$ a section $\sigma_{c'}$ of $B_\circ F_i$ equal to $1$ in the normalized trivialization on $C_{c'}$, vanishing on all other same-side cores and on the residual zero set of $\mathcal J$ off the cores. On $V_{c'}^{\rm ord}=X_{\sigma_{c'}}$ the map given by a generating system of $B_\circ F_i$ containing this section and the $B_\circ$-th powers of the indicated generators in $F_i$ is projective to an affine chart.

The ideal $\mathfrak a$ of the latter coordinates on that chart satisfies $|V(\mathfrak a)|=|C_{c'}|$ in $V_{c'}^{\rm ord}$.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{prop:linearjets} with near line $F_i$, trivial fixed twist and far exponent zero. The separating system in its proof may consist of the distinguished generators above, so that there $J=\mathcal J$, $b=1$, $n_*=s$: any point off the own cores whose closure meets one of them lies in the near open of Corollary~\ref{cor:gambientpower} and is separated there.

Each irreducible component of $V(\mathcal J)$ meeting $Z$ lies in one core (consider its generic point), so each thickening by a power of $\mathcal J$ is a disjoint union of open and closed parts at these cores and a residual part disjoint from $Z$.

Prescribe the formal section $1$, in the prescribed trivialization, at $c'$ and $0$ at the other cores on that side. Take $n=1$ and a common exponent $B_\circ\ge 1/s+D_*$ for both sides. In the proof of Proposition~\ref{prop:linearjets} prescribe the section modulo $\mathcal J^m$ to be zero on the residual part; multiplication by the clearing section preserves this.

This gives $\sigma_{c'}$ with the required values on the scheme cores and vanishing on the residual part, without selecting one component of a fibre.

Form the full linear system by adjoining the indicated sections to a generating list; its projective morphism from $X$ is the graph embedding followed by the projection from a product with $X$, and its restriction to the affine chart of $\sigma_{c'}$ is a base change. On that open the $B_\circ$-th powers vanish set-theoretically exactly on the chosen core, all other parts of $V(\mathcal J)$ having been excluded.
\end{proof}

In particular on $V_{c'}^{\rm ord}$ the $\mathfrak a$-adic topology is that of the entire scheme core: the two ideals have equal radical, so their powers are mutually cofinal by finite generation on a finite affine cover. This gives the affine base for the horizontal construction with no assumption on the marked system away from $Z$.

\subsection{A degeneration from a completed comparison}\label{sec:gspecial}

\sectionopening{In this subsection, we use the completed comparison of Section~\ref{sec:gformal} to construct a degeneration whose special fibre lies in a smooth neighbourhood.}

We replace the ambient space at an ordinary site by a family smooth along its special fibre, to compare with the matrix family of Section~\ref{sec:localfamily} for closed subschemes of the ordinary support, including the multiplicities of their limits. We treat a single site, with parameter $v$.

\subsubsection{Two schemes over affine bases}

\sectionopening{Here we formulate the comparison of Section~\ref{sec:gformal} for two projective schemes over affine bases with isomorphic completions.}

Let $V$ be projective over $\Spc D$ with $D$ a finite type $k$-algebra. Take an ideal $\mathfrak a\subset D$ and a closed subscheme $C$ of $V$ whose support is the inverse image of $V(\mathfrak a)$. Let $U$ be a smooth integral $d$-fold projective over an affine space with coordinates $z_1,\ldots,z_b$. Suppose $U$ carries a $\mathbb G_m$-action over an action on the base with $\operatorname{wt}(z_\nu)>0$ for $1\le\nu\le b$. Put $S=V(z_1,\ldots,z_b)\subset U$, assumed nonempty. Suppose given
\begin{equation}\label{eq:gformaldata}
         \widehat V_C\simeq\widehat U_S,\qquad
                  \widehat A\simeq\widehat A_U
\end{equation}
over this isomorphism, for relatively very ample lines $A,A_U$ on the two schemes, the second linearized for the action. Relative very ampleness here uses embeddings into projective space over the respective affine bases. For instance take $V=V_{c'}^{\rm ord}$ in Lemma~\ref{lem:gsiteopen}, $U$ the negative tower open at that site with the positive coordinates of Section~\ref{sec:negchart}, and the lines of \eqref{eq:gaux} and Proposition~\ref{prop:gfullframes}.

Relative very ampleness follows by taking the graph of the given embedding on the larger projective variety since the restricted morphism to the affine base is proper. We may take common powers throughout. Write $T_r^U$ for the action on $U$, with the convention that a weight $j$ section satisfies $(T_r^U)^{-1}f(T_r^U x)=r^j f(x)$ using the action on its fibres.

For $m\ge0$ let $M_m=\Gamma(V,A^m)$, $M'_m=\Gamma(U,A_U^m)$. We have topological identifications
\begin{equation}\label{eq:gexpansion}
       \widehat M_m^{\,\mathfrak a}
       \ \simeq\ \Gamma(\widehat V_C,\widehat A^m)
       \ \simeq\ \Gamma(\widehat U_S,\widehat A_U^m)
       \ \simeq\ \prod_j (M'_m)_j ,
\end{equation}
where $(\cdot)_j$ denotes the weight-$j$ part and the product has the topology of agreement through each weight. On each side apply \cite[Theorem~20.5, pp.~54--55]{Coh} in degree zero (proper scheme over a noetherian affine base, the base ideal, the coherent line); the two ideals on $V$ with the same zero set have cofinal ordinary powers.

By \cite[Lemma~16.1(3), pp.~42--43]{Coh}, $M'_m$ is finite over the polynomial ring in the $z_\nu$, and a finite system of module generators can be split into weight components: pull each section back along the action, use the linearization and expand as a Laurent polynomial in the group variable; the expansion is finite by a finite affine cover, and the group law gives the weight identity on its coefficients.

Hence for fixed $m$ the weights are bounded below and $\dim_k(M'_m)_j<\infty$ for each $j$. The lower weight of $(z_1,\ldots,z_b)^aM'_m$ increases with $a$; conversely,
\[
   (M'_m)_j\subseteq(z_1,\ldots,z_b)^aM'_m\qquad
   \text{for }j>\max(\text{generator weights})+(a-1)\max_\nu\operatorname{wt}(z_\nu).
\]
This proves the topology assertion, also for a zero-dimensional base (no variables, finitely many weights).

Moreover $(M'_0)_j=0$ for $j<0$ and $(M'_0)_0=k$: an element of negative weight would give arbitrarily low weights by taking powers in the domain $M'_0$, and $(M'_0)_0$ is a finite dimensional domain over the algebraically closed field $k$.

The same comparison applies to formally identified lines $L,L_U$, with $L_U$ linearized, after tensoring with $A^m,A_U^m$. For a coherent ideal $\mathscr I$ on $V$, the completion of $\Gamma(V,\mathscr I A^m)$ identifies with the sections of the completed ideal times the completed line, a closed subspace of the product in \eqref{eq:gexpansion}.

Indeed apply the same formal functions theorem to the ideal times the line, and exactness of completion on finite modules \cite[Lemmas~97.2, 97.4, p.~227]{ComAlg32}, also on affine opens for the sheaves; the completed quotient is separated, and the subspace topology is ideal-adic by \eqref{api:AR}. The transported formal ideal on the tower need not be invariant under the action.

\subsubsection{The filtration and its algebra}

\sectionopening{Here we filter sections by the weights of their expansions under the isomorphism of Section~\ref{sec:gformal} and prove finite generation of the resulting algebra.}

For $f\in M_m$ write $f_j$ for its component of weight $j$ in \eqref{eq:gexpansion}. Form the algebra
\begin{equation}\label{eq:gfiltered}
  \mathfrak D=\bigoplus_{\substack{m\ge0\\n\in\Z}}
             F^n M_m\,v^{-n},\qquad
         F^nM_m=\{f\in M_m:f_j=0\ \text{for all }j<n\}.
\end{equation}
Here $m$ is the projective degree and $n$ the weight for the action fixing the ordinary variables with $v\mapsto r^{-1}v$ on points. The completed line identifications give $F^nM_m\,F^{n'}M_{m'}\subseteq F^{n+n'}M_{m+m'}$ (each coefficient of a product is a finite sum), and $v\in\mathfrak D$ is a nonzerodivisor by the Laurent embedding. Replacing $M_m$ by $\Gamma(V,L\otimes A^m)$ gives the module $\mathfrak D(L)$.

\begin{proposition}\label{prop:gfiltration}
The algebra $\mathfrak D$ is of finite type over $k$, and $\mathfrak D(L)$ is finite over it. After inverting $v$ these give the ordinary section algebra and module with a Laurent variable. For each $a\ge1$ there are isomorphisms
\begin{equation}\label{eq:gparameter}
 \mathfrak D/(v^a)\ \simeq\
      \left(\bigoplus_{m\ge0}M'_m\right)[v]/(v^a),
       \qquad f v^{-n}\longmapsto
                 \sum_{0\le j-n<a} f_j v^{j-n}
\end{equation}
and the analogous module isomorphisms. They respect both gradings, products and the transition maps in $a$.
\end{proposition}
\begin{proof}
The assertion after localization holds since weights are bounded below for each $m$. The map in \eqref{eq:gparameter} is multiplicative and $v$-linear by the lower zeros in \eqref{eq:gfiltered}. For $a=1$ it is $fv^{-n}\mapsto f_n$, with kernel $v\mathfrak D$ by definition of $F^{n+1}$; its image contains every weight-$n$ section on $U$ by density in \eqref{eq:gexpansion} through weight $n$, with all lower coefficients prescribed to be zero.

This proves the first isomorphism for $a=1$, and likewise for modules. As $v$ is regular, multiplication by $v^{a-1}$ gives
\[
   \mathfrak D/(v)\simeq\ker\big(\mathfrak D/(v^a)\to\mathfrak D/(v^{a-1})\big),
\]
and likewise on the right of \eqref{eq:gparameter}; induction on $a$ gives the formulas.

For finite generation: by \cite[Lemma~16.1(1),(3),(5), pp.~42--43]{Coh} for the two projective schemes and their ample lines, the ordinary and tower section algebras are finitely generated over their affine bases, the section modules are finite, and the degree-zero algebras are finite over the bases. Choose generators of the tower algebra over $k$ homogeneous in degree and weight (splitting as above), and lift them at their indices by \eqref{eq:gparameter} for $a=1$.

In addition to these lifts take the following elements of $\mathfrak D$.
\begin{enumerate}
\item Take $v$ and algebra generators of $M_0$ over $k$ at index zero. All the latter are allowed since on the tower the scalar weights are nonnegative.
\item Take the images of generators of $\mathfrak a$ at index one. Their weight-zero components vanish: their restrictions to $S_{\rm red}$ are zero by \eqref{eq:gformaldata}, and every function of positive weight restricts there to zero, since the global functions on this reduced projective scheme form a product of copies of $k$ with trivial action of the connected torus.

For the latter use finiteness of global functions \cite[Lemma~16.1(3), pp.~42--43]{Coh}, reducedness, invariance of each idempotent under the connected group, and that only finitely many weights survive on the fibre by the module calculation; finally the weight-zero part lies in $k$ and $S\ne\emptyset$.
\item Take positive-degree generators of the ordinary section algebra over $M_0$ at indices $-bm$, for a common integer $b\ge0$ large enough for this finite list (here $b$ is an index bound). Products then supply every element of $M_m$ at all indices $\le-bm$.
\end{enumerate}

For fixed $m,n$ there is $t\ge n$ such that $F^tM_m$ is supplied at index $n$ by these generators. This is immediate if $n+bm\le0$; otherwise $F^t M_m\subseteq\mathfrak a^{n+bm}M_m$ for $t\gg0$ by \eqref{eq:gexpansion}, as a finite module and its completion have the same quotient by a fixed ideal power \cite[Lemma~97.4, p.~227]{ComAlg32}.

Use the generators of $\mathfrak a$ at index one. For $f\in F^n M_m$ subtract polynomial lifts of $f_n$, homogeneous in degree and weight; the remainder lies in $F^{n+1}M_m$. Repeat through index $t-1$, multiplying the higher-index lifts by powers of $v$ to place them at index $n$. By the preceding inclusion this terminates, proving finite generation.

For $\mathfrak D(L)$ include lifts of finitely many homogeneous tower module generators and ordinary module generators at indices $-bm-b_L$ with a common $b_L\gg0$. Thus the whole ordinary module in degree $m$ is available at $-bm-b_L$. The same argument with $n+bm+b_L$ gives the finite module assertion.
\end{proof}

\subsubsection{The two fibres and the line modules}

\sectionopening{Here we identify the general and special fibres of the filtered algebra and describe the specialization of the lines of Section~\ref{sec:gline}.}

Put
\[
                       \mathfrak X=\operatorname{Proj}_m\mathfrak D,
\]
using degree $m$, with the weight action. It is of finite type over $k$: for homogeneous algebra generators and a common multiple $b'$ of their positive degrees, the corresponding powers in degree $b'$ generate a subalgebra over the degree-zero algebra over which $\mathfrak D$ is finite (reduce exponents), and localizing at such a power and taking degree zero gives a finite module over the affine chart of that subalgebra (homogeneous module generators).

These charts cover, and the degree-zero algebra is of finite type by the nonnegative grading. The same calculation gives coherent sheaves from the modules of Proposition~\ref{prop:gfiltration}.

We have compatible identifications
\begin{equation}\label{eq:gfilteredfibres}
      \mathfrak X[v^{-1}]=V\times\mathbb G_m,\qquad
             \mathfrak X\bmod v^a=U\times\Spc\big(k[v]/(v^a)\big)
                                           \qquad (a\ge1).
\end{equation}
The sheaf associated to $\mathfrak D(L)$ restricts to the pullbacks of $L$ and $L_U$ respectively. This follows from Proposition~\ref{prop:gfiltration}, since localization in homogeneous denominators and passage to degree zero commute with these base changes, and since a projective scheme over an affine base and its line are recovered from the section algebra and module.

In detail, let the sections $x_\nu$ give a projective embedding over the affine base. The kernel of the evaluation map from a free sheaf to the ample line is coherent, and its $H^1$ vanishes after twisting by a large power of the line \cite[Lemma~16.1(4), pp.~42--43]{Coh}; so the ideal of the $x_\nu$ contains all sufficiently high degrees of the section algebra.

Inverting one $x_\nu$ and taking degree zero gives the functions or line sections on its nonvanishing affine, by clearing a power of the denominator on a finite affine cover: local numerators on the principal opens agree after a further power on finitely many overlap affines. The same argument gives injectivity, and gluing proves the assertions.

By localization $v$ acts injectively on the structure sheaf and the module sheaves. The family is flat over $k[v]$: its affine chart rings are torsion-free over this principal ideal domain (Laurent description, injectivity of $v$), hence flat.

The punctured open is schematically dense, so $\mathfrak X$ is integral if $V$ is, by reducedness on the punctured open. At a closed point of the special fibre the local ring modulo $v$ is regular of dimension $d$; lifts of $d$ generators of its maximal ideal together with $v$ generate the maximal ideal, and the local dimension is $\ge d+1$, since a chain of primes containing $v$ extends downwards by a minimal prime avoiding the nonzerodivisor $v$.

Thus the cotangent dimension is at most the local dimension, giving regularity and smoothness there by \cite[Lemma~140.2(1),(2),(4), p.~375]{ComAlg32} for finite type algebras over the algebraically closed field $k$. Smoothness along the whole special fibre follows by openness around these closed points.

The module sheaves are invertible. Off $v=0$ this is clear. At a local ring over $v=0$ a lift of a generator modulo $v$ gives a surjection from the ring onto the module (Nakayama's lemma), with kernel $K_0$ say. If $vx\in K_0$ then $x\in K_0$, by regularity of $v$ on the module; as the map is an isomorphism modulo $v$, this gives $K_0=vK_0$, so $K_0=0$ by Nakayama.

For multiplicatively compatible choices in \eqref{eq:gformaldata}, products identify tensor products of these lines, since they do so on the punctured open and modulo $v$. We use the lines for $A$ and for the two $F_i$, with the weight action including the given linearizations on $U$.

\subsubsection{The special scheme of a horizontal closure}\label{sec:gsaturate}

\sectionopening{Here we recover the ideal of a horizontal closure modulo every power of the parameter from the completed ideal of Section~\ref{sec:gformal}.}

Let $W\subseteq V$ be a closed subscheme of ideal $\mathscr I$. Let $\overline W$ be the scheme closure of $W\times\mathbb G_m$ in $\mathfrak X$ and $\mathscr I^\wedge$ the ideal of the corresponding closed formal subscheme of $\widehat U_S$. Define
\begin{equation}\label{eq:gsaturated}
       N_m=\Gamma(V,\mathscr I A^m),\qquad
       \mathfrak K=\bigoplus_{m,n}
                         (N_m\cap F^nM_m)v^{-n}.
\end{equation}

\begin{theorem}\label{thm:gsaturate}
The horizontal closure is cut out on $\mathfrak X$ by the homogeneous ideal $\mathfrak K$. On \eqref{eq:gfilteredfibres} over $v^a=0$ its ideal sheaf is given by the image of the entire list
\begin{equation}\label{eq:gformalspecial}
 \begin{gathered}
       \sum_{0\le j-n<a} f_j v^{j-n},\qquad m\ge0,\quad n\in\Z,\\
       f\in\Gamma(\widehat U_S,\mathscr I^\wedge\widehat A_U^m),
                         \qquad f_j=0\quad(j<n).
 \end{gathered}
\end{equation}
In particular this determines the special scheme with its torus action from the identified formal ideal and the linearized line data.
\end{theorem}
\begin{proof}
After inverting $v$, the ideal $\mathfrak K$ of \eqref{eq:gsaturated} cuts out $W\times\mathbb G_m$ by the localization on nonvanishing affines of \eqref{eq:gfilteredfibres}, applied to $\mathscr I$. Since the Laurent coefficients must lie individually in $N_m$, $\mathfrak K$ is the contraction of that ordinary homogeneous ideal, so $v$ is injective on $\mathfrak D/\mathfrak K$.

This persists after homogeneous localization and passage to degree zero, so on each chart the quotient injects into its localization at $v$; that is, the kernel defines the scheme closure.

Under \eqref{eq:gparameter}, the image of $\mathfrak K$ modulo $v^a$ lies in the span of \eqref{eq:gformalspecial} by the expansion. Conversely, by the ideal version of \eqref{eq:gexpansion} and the continuous inclusion into the product there, each formal $f$ in that list agrees through weight $n+a-1$ with some member of $N_m$.

The approximant vanishes in weights $<n$, so it lies in $N_m\cap F^nM_m$ and gives the specified sum. Hence the image ideals, and so the ideal sheaves, are equal.
\end{proof}

The calculation does not take initial forms of a chosen generating list: \eqref{eq:gformalspecial} allows cancellations in the whole ideal. Nor is it assumed that the quotient of a section algebra in a fixed low degree gives every section on $W$.

\subsection{Matching the two specializations as schemes}\label{sec:gmatrixfam}

\sectionopening{In this subsection, we apply the construction of Section~\ref{sec:gspecial} to the projective model and the matrix family and compare their scheme structures at specialization.}

We apply Section~\ref{sec:gspecial} twice. Fix a site $c$ of side $i$ and put $a=r_i$, $U=\mathcal U_i$, $S=S_a$. The smooth projective model near the ordinary support gives the first choice $V=V_c^{\rm ord}$ in Lemma~\ref{lem:gsiteopen}, with $A=\mathcal H$ of \eqref{eq:gaux}. Denote the family \eqref{eq:gfilteredfibres} for this choice by $\mathfrak X_c$.

We compare with the family $\mathfrak S_c$ of \eqref{eq:localLangmatrix}. Throughout this subsection $c$ as a subscript names the site.

\subsubsection{Projectivity over the endpoint coordinates}

\sectionopening{Here we prove projectivity over the affine base defined by the endpoint coefficients of Section~\ref{sec:localfamily}.}

On $U$ let $z_\nu$ be the coefficients of $p_0-1$ that are not identically zero, in the matrix truncation of Section~\ref{sec:localfamily}, taken as large as in Lemma~\ref{lem:plustower} and strictly beyond the polynomial degrees of $p_0$ and $p_0^{-1}$. By that subsection and the contraction of Section~\ref{sec:negchart}, $\operatorname{wt}(z_\nu)\ge q_i$ under $T_r^B$.

They cut out $S$ and give a projective map of $U$ to the affine coefficient space. For projectivity: the projection minor ratios of Section~\ref{sec:negchart} are regular functions of these coefficients on the scheme of negative representatives with the specified bounds, since the trivialization and its inverse give the subbundles (moving-cutoff calculation) and the standard projections are invertible.

That scheme is closed in the coefficient space (equations on the polynomial loops, adjugate bounds, constant-term condition), so the map to the affine minor ratios factors through a closed affine subscheme of the coefficient space containing the image. The map to the minor ratios is projective by Section~\ref{sec:negchart}, and the graph over it is closed by separatedness; this proves projectivity.

Let $O\ni1$ be a principal affine as in Section~\ref{sec:weightsites}, contained in the invertible truncated matrices. The fibre $\mathcal S_c$ at $v=1$ is projective over $O$: $(\sigma H_0)^{-1}H_0$ prescribes the entire truncated endpoint, $\mathcal S_c$ is the corresponding fibre product with $U$, and coordinates omitted from the endpoint impose their constant equations.

By the same base change, $\mathfrak S_c$ is projective over the closed affine locus of $(z,H_0,v)$ with $H_0\in O$ satisfying \eqref{eq:localLangmatrix} with endpoint coefficients $v^{\operatorname{wt}(z_\nu)}z_\nu$. In both cases the pullback of the relatively very ample $A_U$ of \eqref{eq:gaux} is relatively very ample.

On $\mathcal S_c$ let $\mathfrak a$ be the base ideal of $H_0=1$. Projection to $U$ identifies the completion along this fibre with $\widehat U_S$: to every nilpotent order in $p_0-1$, $H_0=(\sigma H_0)p_0$ has a unique solution near $1$, the truncated product in \eqref{eq:shortLang} for any sufficiently large exponent.

Conversely $p_0-1=(\sigma H_0)^{-1}(H_0-\sigma H_0)$, and near the fibre the ideals generated by the entries of $H_0-\sigma H_0$ and of $H_0-1$ agree, by $x-x^Q=x(1-x^{Q-1})$ for the entries $x$ of $H_0-1$. These identities commute with all quotients and give \eqref{eq:gformaldata} for the second choice $V=\mathcal S_c$, $A$ the pullback of $A_U$.

\subsubsection{The filtration on the matrix family}

\sectionopening{Here we identify the filtration of Section~\ref{sec:gspecial} on the matrix family with the grading obtained by rescaling the endpoint coordinates.}

\begin{lemma}\label{lem:gmatrixfamily}
For the second choice the family of \eqref{eq:gfilteredfibres} identifies equivariantly with $\mathfrak S_c$, with the ordinary coordinates of Lemma~\ref{lem:smoothsite}. Its identifications \eqref{eq:gfilteredfibres} over $v^a=0$ for all positive exponents $a$ are the projection to the tower and parameter. The same comparison holds for lines pulled back from linearized lines on the tower.
\end{lemma}
\begin{proof}
The zero fibre of $\mathfrak S_c$ is $U$ with $H_0=1$, as a scheme, the other coefficient Frobenius fixed matrices having been excluded. At every nilpotent order in $v$, projection to $U$ and the parameter is an isomorphism with the product, by successive use of the unique lift of Lemma~\ref{lem:smoothsite} starting at $H_0=1$.

Compare the graded section algebra on $\mathfrak S_c$ with \eqref{eq:gfiltered}, transporting the lines over the punctured open by the linearization. By regularity of $v$ the former embeds into the Laurent algebra there, a section on that open being a finite Laurent sum of ordinary sections (calculation on a finite affine cover).

For $f\in M_m$ the expansion of its transported section in the completed parameter direction, allowing poles, is
\begin{equation}\label{eq:gmatrixpower}
                            \sum_j v^j f_j .
\end{equation}
There are only finitely many negative terms. For the pullback from $U$ of a finite sum of weight sections this is the definition of the linearization in the coordinates $(T_v^B m',H_0,v)$. In general approximate $f$ by such sums modulo $\mathfrak a^t M_m$, $t$ arbitrary, by \eqref{eq:gexpansion}; this is legitimate since the comparison of completions is induced by projection and completion preserves the quotient by $\mathfrak a^t$.

The transported sections of finitely many module generators of $M_m$ over the coordinate ring of $O$ have a common pole bound $b_m$ (clear powers of $v$ on a finite affine cover). Functions of $H_0$ regular on $O$ stay regular on the whole family, and every entry of $H_0-1$ is divisible by $v$ there by the scheme zero fibre; so the difference after transport has order $\ge t-b_m$.

Taking partial sums in increasing weight and letting $t$ grow proves \eqref{eq:gmatrixpower}. This proof never requires an action on all tower points by the scalar $0$.

A finite sum $\sum_n f^{(n)}v^{-n}$ has no pole iff $f^{(n)}_j=0$ for all $j<n$: in a fixed negative exponent $j-n$ the terms for distinct $n$ have distinct weights $j$ as sections on $U$, so cannot cancel. Conversely, absence of negative terms suffices for regularity on $\mathfrak S_c$: clear a power $v^b$ so that the result is regular on the whole family.

By the expansion and the product identification the result vanishes on the thickening $v^b=0$; divide locally by $v^b$ and glue (uniqueness by regularity of $v$). Hence the graded algebra is \eqref{eq:gfiltered}, with reduction maps \eqref{eq:gparameter}, and likewise for the line modules; taking projective spectra as in Section~\ref{sec:gspecial} proves the lemma.
\end{proof}

\subsubsection{Scheme limits with the same multiplicities}

\sectionopening{Here we deduce from the equality of completed ideals in Section~\ref{sec:gformal} that the two horizontal closures agree modulo $v^t$ for every $t\ge1$.}

\begin{theorem}\label{thm:gspecialcompare}
Fix $0\le l\le r_*$ and let $W$ be any closed subscheme of $W_l$, viewed also in $Z_l$ by $\alpha_l$. At the site $c$ take the following two horizontal closures.
\begin{enumerate}
 \item In $\mathfrak X_c$ close $(W\cap V_c^{\rm ord})\times\mathbb G_m$.
 \item In $\mathfrak S_c$ close the punctured family of the corresponding subscheme in the ordinary chart \eqref{eq:siteembed}, using the recorded flags at level $l$.
\end{enumerate}
With the indicated tower coordinates, the two restrictions to $v^t=0$ agree as equivariant closed subschemes of $U\times\Spc(k[v]/(v^t))$ for every $t\ge1$. The comparisons include the linearized lines of Proposition~\ref{prop:gfullframes} and \eqref{eq:gaux}.
\end{theorem}
\begin{proof}
For the second closure take the finite truncation and affine open $O$ common to the finitely many levels considered. Use Lemma~\ref{lem:plustower} with $Z_l,P_l$ in the ordinary part for $l>0$; the verification that it is a closed immersion uses only the kernel of Theorem~\ref{thm:recorded} and recovery of the recorded flags from the negative representative.

So it works at each stated level: the negative representative on the single-chamber chart is recovered by the two projection minors and lower elimination, and by the kernel defining $P_l$ it suffices to verify its group and inverse equations on the reduced chart and all recorded families, where they hold by pullback of the trivializations on the reduced unrestricted towers.

Its coefficients give an immersion, since they recover all subspaces of the flag. Take a common truncation beyond their degrees and those of their inverses, and a common principal neighbourhood of $1$ on which the single-chamber images are closed. Over it the matched part of the list chart is projective (projective chamber map), and \eqref{eq:siteembed} has an inverse on the image, given by $((\sigma h)l_\bullet,h b_\bullet)$.

These formulas are regular in the flag intervals, so the map is a proper immersion, hence a closed immersion, giving the required closed subscheme of $\mathcal S_c$.

Under the completed projection $\mathcal S_c\to U$, \eqref{eq:gchartinverse} describes the embedding by $m_l$ on the completed recorded list, which by Theorem~\ref{thm:gformal} agrees with the embedding induced by $W_l\hookrightarrow X$. By exact completion of the ideal sequence for $W\subseteq W_l$, both charts give the same ideal in $\widehat U_S$; shrinking either ordinary open around the entire site does not change the completion. Proposition~\ref{prop:gfullframes} and \eqref{eq:ganchor} identify the linearized lines. Hence \eqref{eq:gformalspecial} gives identical ideals modulo $v^t$ for every $t\ge1$, and Lemma~\ref{lem:gmatrixfamily} identifies the second construction with the matrix family.
\end{proof}

In particular, for $W$ integral of dimension $j$ in the reduced support the two specializations give the same dimension-$j$ cycle on $U$ (lengths at the generic points), hence, closing components, the same cycle on the projective tower. If $W$ is disjoint from the reduced site, both special schemes are empty by \eqref{eq:gformalspecial} for the unit ideal.

For the image of a closed invariant subscheme $Y'$ of the reduced core the special scheme is $Y'$: on the matrix side the family $H_0=1,\ m'\in Y'$ is closed, with the correct punctured open and with $v$ regular. These comparisons justify using the projective graph of Section~\ref{sec:splicefinite} for the resulting special cycles even when the two ordinary ambient opens have not been identified.

\subsection{The supported classes on the new family}\label{sec:greplace}

\sectionopening{In this subsection, we use the comparison of Section~\ref{sec:gmatrixfam} to transport the identities for supported classes to the new family.}

We transfer the identities of Sections~\ref{sec:finiteG5}--\ref{sec:finiteG6}. The ordinary open now has ambient space $X$, integral and smooth near $Z$; the coefficient transports remain on closed supports, so no coefficient local system on $X$ is needed.

Take a word $D D^*$ with the two cuts and positions of Section~\ref{sec:gdegrees}, the hypotheses of Theorem~\ref{thm:gformal} including those for the marked systems, and $b$ as at the end of Corollary~\ref{cor:gcost}, so that the two lines $F_i$ on $X$ agree on $Z$ with those used in Section~\ref{sec:finiteG5}. In applications to \eqref{eq:marginbound} use the common smaller order $s$ of \eqref{eq:gcost} from the outset in Section~\ref{sec:moment}.

Lemma~\ref{lem:gxhinterval} verifies the simultaneous inequalities for this order and the recorded one. The exponents $a_i$ of those sections are $u_i$ of \eqref{eq:gopposite}; below, $a,i$ are again side indices and $c=(a,g)$ is a site. Use $\mathcal C_*, T_*$ of \eqref{eq:unioncharts}. For a site write $C_c$ for the scheme core in $X$, with reduction $C_{c,\mathrm{red}}$ in $Z$.

\subsubsection{Ambient and support}

\sectionopening{Here we glue the local degenerations of Section~\ref{sec:gmatrixfam} along their punctured parts and specify the closed support in the resulting family.}

Over the parameter open where at most one $v_c$ vanishes take
\[
 \begin{array}{ll}
   X\times T_* &\text{over the torus},\\
   \mathfrak X_c\times\mathbb G_m^{\mathcal C_*\setminus\{c\}}&
        \text{as a chart about the divisor } v_c=0 .
 \end{array}
\]
Glue each punctured chart by \eqref{eq:gfilteredfibres} over $V_c^{\rm ord}\times T_*$ to obtain $\mathfrak X$. It is integral of finite type, since each chart has a dense integral ordinary open and the whole ordinary part is integral, and separated, by checking the relative diagonal over the parameter open with the cover by squares used for \eqref{eq:unioncharts}.

It is smooth near the special fibres by Section~\ref{sec:gspecial}, and on the ordinary part along $Z\times T_*$ by Theorem~\ref{apj:main}.

Here $\mathfrak X_c$ is the single-site $\mathfrak X$ of \eqref{eq:gfilteredfibres}, on which the old $U$ is the open tower $\mathcal U_a$; below, $U$ denotes a twist. The lines of Section~\ref{sec:gspecial} for $F_i$ glue equivariantly by their ordinary identifications, with the other invertible parameters acting trivially on the lines.

In particular the ordinary restrictions on $Z$ and the linearized restrictions on every $D_c^0$ are precisely those used in \eqref{eq:twoglobal}.

Let $\mathfrak Y\subset\mathfrak X$ be the closed union, defined by the intersection of ideals, of the scheme closure of $Z\times T_*$ and all special divisors; so each $D_c^0$ is still the entire scheme fibre. Define $\mathfrak A$ on $\mathfrak Y$ by the equivariant presentation of Section~\ref{sec:finiteG5}, with the transport of \eqref{eq:transportM}.

Indeed the ordinary anchors are again indexed by $x\in Z$, and the other anchors lie in individual divisors. By Theorem~\ref{thm:gspecialcompare} at level zero, if the closure of $\overline{\{x\}}\times T_*$ meets $D_c^0$ then $\overline{\{x\}}\cap C_{c,\mathrm{red}}\ne\emptyset$, so $x$ lies in the ordinary matrix chart of $c$, whether or not all of $V_c^{\rm ord}\cap Z$ does.

Hence the transport $\epsilon_g(x)$ to this divisor is well defined, and the mixed cocycle, hence the cocycle condition for all new transports, follows from \eqref{eq:compatiblelabels} at an intermediate ordinary anchor specializing to the same divisor.

Equivalently, use equivariant coherent sheaves on $\mathfrak X$ with the same anchors and support in their closures: closed direct image from $\mathfrak Y$ gives the isomorphism, inverted via the filtration by powers of the ideal of $\mathfrak Y$ (finite on any such sheaf by coherence and the support condition), adding the factors with their original coefficient and anchor.

Two finite filtrations with factors killed by this ideal give the same class by the intersection refinements in the proof of Theorem~\ref{thm:finiteG4}, which respect the action and stay in the smaller support in a transport relation. Induced filtrations on a subobject and quotient give additivity. The argument works for any further closed support and on invariant opens.

\subsubsection{Detection in common coordinates}

\sectionopening{Here we show that restriction to the common coordinates of Section~\ref{sec:gmatrixfam} detects the required identities between supported classes.}

On $\mathfrak A$ define $J,I_c,R_c$ as for $\mathcal A$, by the free torus factors, closed direct image and \eqref{eq:twoT} respectively, the terms of \eqref{eq:twoT} being computed on sheaves even when multiplication has a kernel. The kernel-cokernel sequence gives additivity in either presentation just given. The ordinary and special targets of the restrictions are common to both models.

\begin{proposition}\label{prop:gcommon}
The two maps given by $J$ and all $R_c$ identify $\mathcal A$ and $\mathfrak A$ with the same subspace of
\[
         \mathcal M\ \oplus\
           \bigoplus_{c=(a,g)} K_a\otimes V .
\]
The resulting isomorphism preserves all $I_c$, the twists $T_c$, and the two twists by $F_i$.
\end{proposition}
\begin{proof}
First the localization step on $\mathfrak Y$: for a fixed ordinary anchor, an equivariant coherent sheaf on the ordinary open with support in its closure extends equivariantly inside its quasi-coherent direct image, with support still in the closure. As the charts meet only in the ordinary open, it suffices to treat one chart.

Remove the other free factors and cover the projective spectrum in \eqref{eq:gfilteredfibres} by the finitely many affine opens defined by homogeneous weight denominators. On $\mathfrak Y$ they remain affine, with ordinary part the principal open $v_c\ne0$; take there finitely many weight generators, sections of the direct image on the corresponding affine.

Positive powers of the denominators are sections of one common invertible sheaf (the twist by a common multiple of their degrees) trivialized by them. Each generator times a sufficiently high power of its denominator extends as a twisted section of the direct image over the chart: on each affine of a finite trivializing cover clear denominators by localization, and on overlaps kill the differences by a further common power (quasi-compactness).

Its designated weight part may be taken, since restriction and multiplication are homogeneous and sections on the finite invariant affine cover decompose into weights. The sum of the images of the resulting equivariant maps from invertible sheaves is a coherent extension of the original sheaf, with the support assertion inside the direct image.

Two such extensions have the same class modulo boundary terms: take the closure of the graph of their ordinary identification in the direct sum, i.e.\ the inverse image of the direct image of the graph; the two projections have kernel and cokernel on the boundary. Inverse image also extends subobjects, giving additivity modulo boundary terms.

For a transport relation choose a common extension at the smaller closure. By the power filtration and the disjointness of the divisors, boundary terms are sums from the individual $I_c$. As in Proposition~\ref{prop:resker}, refine into factors supported on invariant irreducible subsets of one divisor, transport to those anchors and then use its whole fibre anchor. Consequently
\[
   \ker J=\sum_c\im I_c,\qquad R_cI_c=(T_a-1)\otimes1,\qquad
   R_c I_{c'}=0\quad(c'\ne c)
\]
on this model also. The last two equalities use zero and invertible multiplication, respectively. Injectivity of $T_a-1$ in Proposition~\ref{prop:Ktest} gives joint detection.

By \eqref{eq:leadingG} and induction on dimension, every class of $\mathcal M$ is a sum of integral structure classes with coefficients at the corresponding generic anchors. Lift each such generator $[\OO_W]$ in both models by the structure sheaf of the closure of $W\times T_*$; these lifts agree on $J$, and $v_c$ is injective on them since their sheaves embed in the direct image from the ordinary part.

So $R_c$ takes the special structure class twisted by $T_a$, with coefficient transported into the site trivialization; these classes agree in both models by Theorem~\ref{thm:gspecialcompare}, including linearizations. The remaining generators $I_c$ have identical images by the formulas just proved. Hence the subspaces are equal. Line twists commute with the restrictions and the lines agree on each target, giving the compatibility.
\end{proof}

\subsubsection{Supports for the relation}

\sectionopening{Here we determine the closed supports on which the transported relation of Section~\ref{sec:finiteG5} holds before restricting the quotient coordinates.}

Apply Proposition~\ref{prop:gcommon} to \eqref{eq:concreteG4} and \eqref{eq:finiteG5}, writing $E_i^X,\Xi^X_i$ for the new classes. The following support assertion does not follow from an arbitrary isomorphism of groups. Set
\begin{equation}\label{eq:gsupport}
    \mathfrak Z_i=
       \bigcup_{i(c)=i}
               \overline{C_{c,\mathrm{red}}\times T_*}
                 \ \cup\ \bigcup_{i(c)=\bar i}D_c^0
                           \quad\subset\mathfrak Y .
\end{equation}
For the own-side summands of $E_i$ in the proof of Theorem~\ref{thm:finiteG4}, the comparison uses exactly the closures of the same ordinary subvarieties in the new model, with unchanged twists $T_c^{l-1}$ and coefficients $\rho(\epsilon_g(x))f_c$; they are supported in the first union, and so are the representatives after applying $\beta_i' P_i(T)$.

The corrections for $\Xi^X_i$ use only $I_c$ at the opposite sites and are supported in the second union. In particular we have, for the twists $A_i$ by the negatives of \eqref{eq:twoglobal} on the new family,
\begin{equation}\label{eq:gsupportrel}
   \Xi^X_i\ \text{represented on }\mathfrak Z_i,\qquad
   J\Xi^X_i=\beta_i'\xi_i^\circ,\qquad
      \sum_i (A_{\bar i}-1)^h\Xi^X_i=0
                       \quad\text{in }\mathfrak A .
\end{equation}
This holds on the full support, before any open conditions on the quotient coordinates are imposed.

\subsection{The projective test variety in a smooth neighbourhood}\label{sec:gprojective}

\sectionopening{In this subsection, we compute the degree on the graph of the class obtained from Section~\ref{sec:greplace} by passage to a projective bundle.}

We use the ordinary projective bundle and its deformations with parts of the ambient removed, first fixing the class and degree with only the removals needed to define the class.

\subsubsection{A class supported on the union}

\sectionopening{Here we combine the two classes of Section~\ref{sec:greplace} into a class on the union of their supports in the bundle of quotient lines.}

Take the bundle of quotient lines of $m_0^{\oplus h}\oplus m_1^{\oplus h}$ over $\mathfrak X$, with coordinates and tautological line $\omega$ as in Section~\ref{sec:finiteG6}. Remove for both $i$ the locus over $\mathfrak Z_i$ where block $\bar i$ is zero. Write $p:\mathfrak W\to\mathfrak X$ for the resulting open over $\mathfrak X$ and take the class group $\mathfrak B$ with support in $p^{-1}\mathfrak Y$.

Its anchors are invariant generic points in that support, with transports from their projected anchors. By the filtration argument of Section~\ref{sec:greplace} we can also use sheaves on the support itself. Flat pullback with the induced anchors is defined exactly as for $\mathcal B$. Write $U$ for twist by $\omega$.

Under the assumptions of Corollary~\ref{cor:finiteG5} we have
\begin{equation}\label{eq:gphism}
  \Phi_X=\sum_{i=0,1}\sum_{l=0}^{h-1}
     (UA_{\bar i}-1)^l(A_{\bar i}-1)^{h-1-l}A_{\bar i}p^*\Xi^X_i,
       \qquad (U-1)\Phi_X=0\quad\text{in }\mathfrak B .
\end{equation}
Indeed the Koszul complex of block $\bar i$ contracts locally against the representatives of $p^*\Xi^X_i$ by \eqref{eq:gsupport}, so $(UA_{\bar i}-1)^h p^*\Xi_i^X=0$. Subtracting the two powers in the difference-of-powers identity as in Proposition~\ref{prop:finiteG6} leaves the pullback of the negative of the sum in \eqref{eq:gsupportrel}.

These operations respect the anchors, so the identity holds on every invariant open of $\mathfrak W$ by restriction.

\subsubsection{Changing the ordinary ambient in a derived restriction}

\sectionopening{Here we compare the derived restriction of Section~\ref{sec:finiteG6} with the one computed in the new smooth ambient variety.}

Fix a side-zero site $c=(0,g)$ and the retracing test variety $Y'$ of Section~\ref{sec:finiteG6}. Write $Y$ for its image in $Z\subset X$. Let $j_c$ be the ordinary embedding from \eqref{eq:siteembed}. In restriction to the ordinary site open in $Z$ and in its coefficient trivialization, we claim that
\begin{equation}\label{eq:gtor}
    \operatorname{Tor}^{\OO_X}_j(\OO_Y,\mathcal E)
       \simeq
    \operatorname{Tor}^{\OO_{\mathcal S_c}}_j
                    (\OO_{Y'},(j_c)_*\mathcal E)
                         \qquad(j\ge0)
\end{equation}
as sheaves on $Y\simeq Y'$ for any coherent $\mathcal E$ on that open. Closed direct image into $X$ near $Y$ is understood on the left.

Use the ambient completion comparison of Theorem~\ref{thm:gformal} followed by the inverse of the completed projection of the matrix chart to the open tower used in Theorem~\ref{thm:gspecialcompare}. The compatibility with $m_0$ there identifies the formal embeddings of the \emph{whole} ordinary support at the site (here the subscript of $m_0$ denotes level zero).

It takes the inclusion of $Y$ to that of $Y'$. On affine opens complete a finite free resolution; by exactness of noetherian completion on finite modules and compatibility with tensoring a finite module (Section~\ref{sec:gspecial}), this computes the Tor sheaves of the two completed arguments, which are the completions of the ordinary Tor sheaves.

The latter are killed by the ideal of $Y$, resp.\ $Y'$ (first argument), so completion along the reduced site does not change them. This proves \eqref{eq:gtor}; the isomorphisms glue by naturality of base change of Tor, or by comparing the completed resolutions on intersections.

Only finitely many terms are nonzero, locally uniformly along $Y$. In a smooth neighbourhood of dimension $d$, complete at a closed point: the Koszul resolution of the residue field $k$ on the $d$ parameters of the power series ring gives $\operatorname{Tor}_j(M,k)=0$ for $j>d$ and every finite module $M$. In a minimal free resolution all differential matrices have entries in the maximal ideal.

Hence the ranks in degrees $>d$ vanish, also over the original local ring by faithful completion, so the higher Tor sheaves vanish at every closed point and are zero; likewise with further polynomial coordinates on a bundle chart. Consequently \eqref{eq:gtor} identifies the alternating restriction from $X$ with $\iota_c^!$ of \eqref{eq:basegraph}, including on the two classes $\xi_i^\circ$.

\subsubsection{The value in the new family}

\sectionopening{Here we evaluate the class of Section~\ref{sec:greplace} on the graph by pulling back the ordinary restriction from its base.}

Take sections $s_i$ of $P_* F_i$ on $X$ nonvanishing along their own cores (they exist by the argument after Corollary~\ref{cor:gcost}). Remove the ordinary free factors by the unit section and impose \eqref{eq:graphdet} over $Y$; the resulting graph, again denoted $V_c$, satisfies \eqref{eq:graphprod}, has dimension $L+h-1$, and lies in the indicated open since $s_0$ is a unit there and $s_1$ cannot vanish on any opposite core.

Define $\operatorname{res}_{V_c}^X$ on $\mathfrak B$ by ordinary restriction in the site trivialization, removal of the free factors and alternating Tor restriction to the graph in the ordinary bundle over $X$. For the first operation use the open of $X$ obtained by deleting the complement in $Z$ of the ordinary site chart. The site trivialization is defined for every contributing anchor, by generization inside that chart.

The transports there agree by \eqref{eq:compatiblelabels}; the bundle is smooth near $V_c$ and the restriction has finite amplitude as proved above. These operations are additive and commute with twisting by ambient lines. Write $\deg_{V_c}^X$ for the subsequent Euler characteristic on the projective graph.

\begin{theorem}\label{thm:gdegree}
Under the assumptions of Section~\ref{sec:greplace} and Corollary~\ref{cor:finiteG5}, for every such choice of the sections and any invariant open containing the graph with its ordinary free factors, the restriction of $\Phi_X$ to the graph is a sum of point classes with coefficients, and
\begin{equation}\label{eq:gphivalue}
      \deg_{V_c}^X\Phi_X
        = b'_0\Big(\sum_d\mu_{0,d}-r'_0\Big)(-1)^{|\Phi^+|+L}f_c .
\end{equation}
\end{theorem}
\begin{proof}
For all $x\in\mathfrak A$,
\[
        \operatorname{res}_{V_c}^X p^*x
              =\pi^*\iota_c^! Jx,\qquad \pi:V_c\longrightarrow Y .
\]
Indeed, represent the ordinary restriction by sheaves on $Z$; pulling an ambient locally free resolution back to the bundle and restricting to the graph computes the flat pullback by $\pi$ of the restriction to $Y$. This is local on the smooth base, with the canonical Tor identifications on overlaps, and \eqref{eq:gtor} applies; the ratios of the sections drop out.

By \eqref{eq:gsupportrel} and the Frobenius calculation of Theorem~\ref{thm:nonzeroV}, the two classes $\iota_c^!J\Xi_i^X$ on $Y$ are in filtration zero, so all base twists fix their pullbacks (a line is trivial on a point). Thus \eqref{eq:gphism} gives on the graph
\[
   (U-1)^{h-1}\pi^*\iota_c^!
                  (\beta'_0\xi_0^\circ+\beta'_1\xi_1^\circ).
\]
On each projective fibre the line is $\OO(1)$, so by the successive hyperplane sequences $(U-1)^{h-1}$ sends the fibre class to a point class, also for $h=1$. This is the restriction to the test variety in Theorem~\ref{thm:nonzeroV}, proving the formula; restriction to a smaller open containing $Y$ leaves the Tor sheaves unchanged.
\end{proof}

In particular the choice of sections for later geometric purposes is free subject to the stated nonvanishing. The formula is nonzero for the nonexceptional spectral points in Theorem~\ref{thm:onlydegree}. A proof of vanishing still requires a further argument.

\section{The projective incidence and its coefficient modules}

\subsection{Sections on the integral family}\label{sec:gweights}

\sectionopening{In this subsection, we construct an integral multigraded algebra of sections that retains the ordinary projective bundle of Section~\ref{sec:gprojective} and its specializations.}

The construction of Section~\ref{sec:polaropen} used relations on a possibly nonreduced support. We give here the graded domain needed on the larger ambient. We must recognize its selected affine charts, including every point with one vanishing degeneration parameter.

\subsubsection{An additive lower index}

\sectionopening{Here we bound the least weight in the expansion of Section~\ref{sec:gspecial} by an additive function of the horizontal degree.}

Retain the choices of Sections~\ref{sec:greplace}--\ref{sec:gprojective}. Use a free abelian group $\Lambda$ on $\mathcal H,F_0,F_1$ with $\mathcal H$ from \eqref{eq:gaux}. Write $L(g)$ for the corresponding line of degree $g$ on $X$ and use the same notation for the indicated linearized lines on the open tower at $c=(i,g')$. We use tensor identifications on products.

Let $\ell_c:\Lambda\to\Z$ be defined as follows. In this subsubsection write $U_c=\mathcal U_i$ for the tower open and $S$ for its scheme core.

Over $K=k(U_c)$ the orbit of the generic point, with parameter $z$, extends across $z=0$: its coordinates on the affine endpoint base have positive weights, and on the projective factor of a relative embedding one clears the poles and divides out the common order at $z=0$. The image lies in the closed subscheme by density; the extension is equivariant by equality on $z\ne0$ and separatedness.

Trivialize the pullbacks of the three basis lines over $\A^1_K$ ($K[z]$ is principal). There $r$ acts on $L(g)$ by a unit of $K[z,r,r^{-1}]$ equal to $1$ at $r=1$, i.e.\ by $r^{-\ell_c(g)}$ with $\ell_c$ additive. Hence a nonzero weight-$j$ section restricts on the orbit to an element of $K^\times z^{j-\ell_c(g)}$, and $j\ge\ell_c(g)$.

Keep the numbers $a_i=u_i$ of \eqref{eq:gopposite}, $q_0=1,\ q_1=Q$, and $R_i^0,R_i^+$ of \eqref{eq:margin}. Then
\begin{equation}\label{eq:glower}
        \ell_c(F_i)=0,\qquad
        |\ell_c(F_{\bar i})|\le R_i^0,\qquad
        j\ge\ell_c(g)+lq_i
\end{equation}
for every nonzero weight-$j$ component of a formal section of $L(g)$ in the $l$th ordinary power of the scheme core ideal. The first equality uses the weight-zero trivialization of $F_i$ in the comparison of Proposition~\ref{prop:gfullframes}. For the second, the $a_i$th power of a weight generator of $\lambda_i$ nonzero at the orbit limit (generating list of Section~\ref{sec:weightsites}) has value of $z$-exponent $0$.

For the third, each component in \eqref{eq:gexpansion} vanishes modulo the same power, since restriction is equivariant and the target is finite dimensional by projectivity of the core thickening. By Section~\ref{sec:negchart} the scheme ideal on $U_c$ is generated by endpoint functions of weights $\ge q_i$, so its pullback to the extended orbit lies in $(z^{q_i})$; compare exponents of $z$.

Upper bound on $S_{\rm red}$: for $g=p'F_i+qF_{\bar i}$, $q\ge0$, every section of weight $j>q R_i^0$ vanishes on $S_{\rm red}$. Otherwise take the orbit of a closed point with nonzero value, extend it to infinity by projectivity of the reduced core, and divide by the near trivialization and the $(a_i q)$th power of a weight generator nonzero at that limit. The ratio is regular at the limit, but on the orbit it lies in $k^\times z^{e}$ with $e>0$; contradiction.

\subsubsection{A domain graded by the full degree lattice}

\sectionopening{Here we combine the filtrations of Section~\ref{sec:gspecial} at the different sites in one multigraded domain.}

For $f\in\Gamma(X,L(g))$ and each $c$ put $\nu_c(f)=\min\{j:f_j\ne0\}$, with $\min\emptyset=+\infty$, where $f_j$ are the weight components of the expansion \eqref{eq:gexpansion} at $c$. If $f\ne0$ then $\nu_c(f)<\infty$, by integrality and injectivity into a completed local ring at a core point. In the Laurent algebra of sections on $X$ put
\begin{equation}\label{eq:gdomain}
   R_\infty=
    \bigoplus_{g\in\Lambda,\ j\in\Z^{\mathcal C_*}}
       \{ f v^{-j}: f\in\Gamma(X,L(g)),\
                       \nu_c(f)\ge j_c\ \text{for every }c\},
       \qquad v^{-j}=\prod_c v_c^{-j_c}.
\end{equation}
The notation retains the degree $g$ even when two lines are isomorphic. It is a domain (trivialize at the generic point; the $v_c$ are free Laurent variables), and $(R_\infty)_0=k$ by projectivity and integrality of $X$. Every homogeneous element is a section on $\mathfrak X$ of its line with the indicated internal indices.

On each site chart this follows from the line module of Proposition~\ref{prop:gfiltration} in horizontal projective degree zero, after inverting the other parameters. At $v_c=0$ the section is its weight-$j_c$ term. In particular $\deg v_c=-\mathbf e_c$.

Write $\ell(g)=(\ell_c(g))_c$ and $r(f)=f v^{-\ell(g)}$ for an ordinary homogeneous section at the additive lower index. This is a multiplicative lift by \eqref{eq:glower}, additive in each fixed degree. Take $M\subset\Lambda$ as in \eqref{eq:monoidbase}. The sheaf of $M$-graded algebras of the $L(g)$ on $X$ is generated over $\OO_X$ by finite generating lists in the five given degrees, by \eqref{eq:gaux}.

Thus the algebra of its global sections is finite as a module over the polynomial ring on the lists by the argument of Lemma~\ref{lem:vertorder}. The conclusion applies also to a single generated ray, and to $V_c^{\rm ord}$ and $U_c$ with generators over their affine bases. We can take weight generators on $U_c$.

For each site define the algebra
\begin{equation}\label{eq:glocalM}
    D_c(M)=
       \bigoplus_{g\in M,\ j\in\Z}
          F^j\Gamma(V_c^{\rm ord},L(g))\,v_c^{-j},
\end{equation}
where $F^j$ is the filtration in \eqref{eq:gfiltered}. Use $D_c(\Lambda)$ for the same formula in all horizontal degrees. The algebra $D_c(M)$ is finitely generated, by: lifts of homogeneous generators of the tower section algebra at their weights (by density in each horizontal degree); generators over $k$ of the ordinary $M$-section algebra at indices $\ell_c(g)$; the parameter; and the generators of $\mathfrak a$ of Lemma~\ref{lem:gsiteopen} at index one. The last have positive initial index by \eqref{eq:glower} or the argument of Proposition~\ref{prop:gfiltration}.

Fix $g,j$. If $j\le\ell_c(g)$ all elements are generated. Otherwise choose $t>j$ with
\[
 F^t\Gamma(V_c^{\rm ord},L(g))
      \ \subset\
   \mathfrak a^{j-\ell_c(g)}\Gamma(V_c^{\rm ord},L(g)),
\]
by \eqref{eq:gexpansion} and the unchanged quotient by an ideal power; subtract lifted weight components through $t-1$ and use the generators of $\mathfrak a$ as in Proposition~\ref{prop:gfiltration}. Reduction modulo $v_c$ is the $M$-section algebra of $U_c$ with its weights, by the same leading term and density computation.

\subsubsection{Simultaneous trivializations in the spectrum of the finitely generated algebra}

\sectionopening{Here we characterize the points of the finite type algebra that arise from simultaneous trivializations of the lines of Section~\ref{sec:gprojective}.}

For lines $L_1,\ldots,L_s$ on $B$ their space of simultaneous trivializations is
\[
  \Spc_B\left(\bigoplus_{a\in\Z^s}
                   \bigotimes_{i=1}^s L_i^{a_i}\right).
\]
Locally this is $B\times\mathbb G_m^s$, with homogeneous functions given by evaluation in the chosen trivializations. For the vertical indices use the existing action on the parameters of Section~\ref{sec:gspecial}. This gives evaluation maps graded by $\Lambda\oplus\Z^{\mathcal C_*}$ without duplicating the parameter torus.

Let $\Sigma_c=r(\sigma_c)$ for the isolating section of Lemma~\ref{lem:gsiteopen}. Upon inverting all the $v_c$, \eqref{eq:gdomain} gives all ordinary section spaces in all degrees with Laurent parameters, by \eqref{eq:glower}. We have also
\begin{equation}\label{eq:glocalall}
 R_\infty[\Sigma_c^{-1},v_d^{-1}\ (d\ne c)]
           =D_c(\Lambda)[v_d^{\pm1}\ (d\ne c)] .
\end{equation}
Here $\sigma_c$ is a unit in line bundle trivializations on $V_c^{\rm ord}$, and both it and its inverse have leading coefficient one of weight zero in the near trivialization, since its difference from the prescribed one vanishes to order one at the site and \eqref{eq:glower} applies to the difference. This gives $\subseteq$. Conversely, an ordinary coefficient regular on $V_c^{\rm ord}$ times a high power of $\sigma_c$ is a global section on $X$, by localization of sections of an invertible sheaf on the quasi-compact separated scheme $X$ \cite[Lemma~18.2(2), pp.~22--23]{Prop}, with no loss of index at $c$. Assigning sufficiently low indices at all other sites and inverting the indicated elements gives $\supseteq$ in \eqref{eq:glocalall}.

Choose a finitely generated graded subalgebra $R^\flat$ of $R_\infty$ containing
\begin{enumerate}
\item the parameters and all $r(f)$ with horizontal degree in $M$,
\item numerators in \eqref{eq:glocalall} for a finite homogeneous generating system of each $D_c(M)$.
\end{enumerate}
This is possible by the two finite generation results above; further finite homogeneous additions in $R_\infty$ are allowed. A horizontal degree is \emph{positive} if it is
\begin{equation}\label{eq:gposframe}
             m\mathcal H+u F_0+w F_1,\qquad
             m>0,\quad u,w\ge0 .
\end{equation}

\begin{lemma}\label{lem:gframes}
Let $\mathfrak p$ be a prime of $R^\flat$ and $f\notin\mathfrak p$ homogeneous of positive horizontal degree. Suppose $v_d\notin\mathfrak p$ for all $d$, or $\Sigma_c\notin\mathfrak p$ and $v_d\notin\mathfrak p$ for all $d\ne c$. Then evaluation identifies a neighbourhood of $\mathfrak p$ in $\Spc R^\flat$ with an open in the trivialization space over $\mathfrak X$. These identifications agree on overlaps and persist, on the inverse images of these neighbourhoods, under any of the indicated further additions.
\end{lemma}
\begin{proof}
After inverting the indicated parameters (and possibly $\Sigma_c$) the algebra contains the full $M$-indexed parts of the respective ordinary or local algebra, with the allowed parameters. After inverting $f$ as well it equals the corresponding localization of $R_\infty$: $g+n\deg_{\Lambda} f\in M$ for $g\in\Lambda$ and $n\gg0$. The bounded deficits in the two $F_i$ coefficients can be absorbed by the generators $\mathcal H-F_i$, with the remaining $\mathcal H$-coefficient nonnegative; multiply by $f^n$ and divide. In particular the identifications persist.

In the ordinary case the nonvanishing open of the ordinary coefficient of $f$ is affine. The line of \eqref{eq:gposframe} is very ample, by the embedding for $\mathcal H$ and the graph of the morphisms for generated lines, followed by the product embedding. One can include any prescribed extra section as a projective coordinate. On the old affine charts its ratios give a closed graph, and the image is closed by projectivity.

Thus the open is closed in an affine chart. In each degree the localization is the section module on this open by the same localization lemma, so the spectrum is the trivialization space there with the free torus factors. Inverting $\Sigma_c$ restricts that open.

Now let $v_c\in\mathfrak p$, the other parameters being inverted. By \eqref{eq:glocalall} we work in $D_c(\Lambda)[f^{-1}]$. By \eqref{eq:gparameter} in each degree, its reduction modulo $v_c$ is the algebra of sections on $U_c$ in all degrees localized at the leading section of $f$; in particular that leading section is nonzero.

Its nonvanishing open is affine by the same embedding argument over the affine endpoint base, using \eqref{eq:gaux}. Hence $\mathfrak p$ modulo $v_c$ is a trivialization above a point of $U_c$.

Choose a homogeneous denominator $b'$ of positive projective degree in the original $\mathcal H$-graded algebra of \eqref{eq:gfiltered}, nonzero at this point modulo $v_c$. Such denominators cover the special fibre by \eqref{eq:gfilteredfibres}. Localize at $b'$ as well. In each fixed horizontal degree $g$ the fractions in $D_c(\Lambda)[(b')^{-1}]$ are exactly the degree-zero localization of the line module of Section~\ref{sec:gspecial} for $L(g)$, with degree measured by the extra copies of $\mathcal H$.

Indeed a numerator over $(b')^n$ has horizontal degree $g+n\deg_{\Lambda} b'$. This is the module on the affine projective-spectrum chart, with the prescribed multiplication of lines, so we obtain the trivialization space over this chart restricted by $f\ne0$. On overlaps the fractions agree, including the ordinary identifications after inverting $v_c$. 
\end{proof}

\subsubsection{Centres of the ordinary projection}\label{sec:gcentres}

\sectionopening{Here we describe the centres of the ordinary projection by sections generating the ideals of the rational cuts in Section~\ref{sec:gcore}.}

We give a consequence that also applies after taking a quotient. Choose finitely many $a_\nu$ in one large positive multiple of $\mathcal H$ generating the ideal of $Z$ in that twist, using \cite[Proposition~27.13(7), p.~44]{Prop}. Put $\tau_*=\prod_c v_c$. In the trivialization charts of Lemma~\ref{lem:gframes} with $\Sigma_c\ne0$ at each occurring special divisor, the ideal
\begin{equation}\label{eq:gprodideal}
                        (\tau_*)\,(r(a_\nu))_\nu
\end{equation}
cuts out the inverse image of $\mathfrak Y$ set-theoretically, since off the divisors the lifted sections are the ordinary ones up to units and on them the product vanishes.

Let $P'$ be an integral separated scheme of finite type over $k$ with a dense open where $\tau_*\ne0$ and a morphism from that open to $X$. Suppose the parameters and additive lifts of degrees in $M$ on these trivialization charts are read on $P'$ as sections of their indicated lines, compatibly with products.

Assume their values come locally from these charts, possibly after passing to line bundle trivializations. In particular the parameters have disjoint zero sets, $\Sigma_c\ne0$ at a zero of $v_c$, and over $\tau_*\ne0$ the lifts in any one degree are the ordinary sections pulled back along the morphism, in a common trivialization up to a common unit. Denote by $S'$ the support of \eqref{eq:gprodideal}. Take the reduced graph closure
\[
                   P'\xleftarrow{u}G'\xrightarrow{w}X .
\]
Then $u$ is projective and surjective, and
\begin{equation}\label{eq:gcentres}
 w(u^{-1}V(v_c))\subseteq |C_c|,\qquad
                  w^{-1}|Z|=u^{-1}S' .
\end{equation}
Moreover the pullbacks of the ideal of $Z$ and of \eqref{eq:gprodideal} have cofinal powers.

Indeed for ordinary forms $a,b$ in the same degree in $M$ we have
\begin{equation}\label{eq:gcross}
                    u^*r(a)\, w^*b=u^*r(b)\, w^*a
\end{equation}
in the product line, by density and integrality. Over $v_c=0$ take $a=\sigma_c$ and take first a $b$ of that degree nonzero at the $X$-image, available by generation. Then $w^*\sigma_c$ is nonzero at the point. Next take for $b$ each of the $B_\circ$th powers of the distinguished generators in $F_i$ from Lemma~\ref{lem:gsiteopen}. Their additive lifts vanish at this divisor by \eqref{eq:glower}, since the lower index is zero and each generator belongs to the scheme ideal of the core.

Hence all these $b$ vanish at the centre, which in $X_{\sigma_c}$ places it in $|C_c|$. Over $\tau_*\ne0$ the graph is the ordinary graph by separatedness. As $|C_c|\subset Z$, this gives \eqref{eq:gcentres}. Finally $u$ is projective since $X$ is, and surjective since its image contains the dense open.

More precisely let $\mathfrak i$ be the extended ideal of $Z$ and $\mathfrak d=(u^*r(a_\nu))_\nu$ in local trivializations. By \eqref{eq:gcross} with $b$ a generating section nonzero at the centre, $\mathfrak d\subseteq\mathfrak i$, with equality on $\{\tau_*\ne0\}$. The first inclusion of \eqref{eq:gcentres} implies $\mathfrak i^\alpha\subseteq(\tau_*)$ for some $\alpha\ge1$ by noetherianity.

Also $(\tau_*)^\beta\mathfrak i\subseteq\mathfrak d$ for some $\beta\ge0$ by the same argument applied to the annihilator of the coherent quotient $\mathfrak i/\mathfrak d$. Thus
\begin{equation}\label{eq:gcofinal}
     \mathfrak i^{\,\alpha(\beta+1)+1}
              \ \subseteq\ (\tau_*)\mathfrak d
              \ \subseteq\ \mathfrak i .
\end{equation}
These inclusions persist under extension along any further morphism; they compare the two neighbourhood systems, not individual orders.

If an ordinary point of $S'$ specializes to the $c$-divisor, its ordinary image $x$ specializes to the core, by projecting the closure of its graph point under the proper $u$. Thus the transition $\epsilon_g(x)$ used in Section~\ref{sec:greplace} is defined, also after passage through $P'$. Take the old transitions on the ordinary part and identity transitions on each special divisor.

The cocycle holds by \eqref{eq:compatiblelabels}. On graph points over $S'$ write $\eta=1$ on the ordinary part and $\eta=\epsilon_g(w(-))^{-1}$ on a $c$-divisor. For any specialization $y\leadsto y'$ there one has
\[
      m_{P'}(uy,uy')\,\eta(y')
                        =\eta(y)\,m(wy,wy') .
\]
For an ordinary-to-special specialization this is
$\epsilon_g(wy)\epsilon_g(wy')^{-1}=m(wy,wy')$.
On the same divisor it follows from the same formula after multiplying on the left by $\epsilon_g(wy)^{-1}$. On the ordinary part it is the definition of the transitions.

\subsection{The selected open for the graded domain}\label{sec:grays}

\sectionopening{In this subsection, we choose a degree in the algebra of Section~\ref{sec:gweights} whose projective spectrum contains the required ordinary and special loci.}

We adapt the choice of degree in Theorem~\ref{thm:polaropen} to Section~\ref{sec:gweights}. The finite ring now has many sections at additive lower indices. The divisibility criterion below will apply to arbitrary further homogeneous additions, before the choice of the degree.

\subsubsection{Required finite lists}

\sectionopening{Here we choose finite lists of sections in the degrees of Section~\ref{sec:weightsites} that retain the prescribed values and first derivatives.}

Take the entries $[p',q;m,n]_i$ in the notation of Section~\ref{sec:weightsites}. Thus the horizontal part is $p' F_i+qF_{\bar i}$ and the indices are $m$ on side $i$, $n$ on the other side. Assume \eqref{eq:marginbound} and take $N$ sufficiently large with all the earlier integer requirements. Put $H_i,E$ as in \eqref{eq:Hdegree}. We keep the common lower separation order $s$ of Corollary~\ref{cor:gcost}.

For $p',q\ge0$, if
\begin{equation}\label{eq:gslack}
                    m+qR_i^+\le0,\qquad n+p'R_{\bar i}^+\le0 ,
\end{equation}
all ordinary sections of this horizontal degree occur in $R^\flat$ at the indicated indices. Indeed $j\le\ell(g)$ for $g=p'F_i+qF_{\bar i}$, and every form in this degree is
\begin{equation}\label{eq:gforced}
                    r(f)\prod_c v_c^{\ell_c(g)-j_c}
\end{equation}
for its ordinary coefficient $f$, by \eqref{eq:gdomain} and inclusion of the additive lifts in $R^\flat$. The same holds with the indices bounded above by the indicated side values. Strict inequality on one side implies divisibility by each of its parameters \emph{in the finite ring}. By global generation some form in this degree, in particular in $H_i$, survives at each ordinary trivialization.

At $c$ of side $i$, for each member $f$ of a fixed finite generating list of $F_i$, let $a_{c,f}$ be its weight-zero coefficient in the near trivialization. By \eqref{eq:gexpansion}, $a_{c,f}\in k$. Include in $R^\flat$ the finitely many quotients needed for
\begin{equation}\label{eq:ganchorprime}
    r(f)^{B_\circ}-a_{c,f}^{B_\circ}\Sigma_c\in(v_c),\qquad
       \Sigma_d\in(v_c)\quad (d\ne c,\ i(d)=i).
\end{equation}
Division by $v_c$ is possible in $R_\infty$: the ordinary coefficients on the left have no constant term at $c$ by Lemma~\ref{lem:gsiteopen}, and their other indices satisfy the additive lower bounds. Include also the distinguished generators of $F_i$ at
\[
                         [1,0;s q_i,-R_{\bar i}^+]_i
\]
by \eqref{eq:glower} and Corollary~\ref{cor:gcost}. At every ordinary point over $Z$ outside the side-$i$ cores one of these survives.

Use Proposition~\ref{prop:linearjets} in the normalized trivializations of Proposition~\ref{prop:gfullframes}, permitted by Section~\ref{sec:gdegrees}. For $P_*\gg0$ it gives $s_i\in\Gamma(X,L(P_*F_i))$ with $s_i\equiv1$ modulo the scheme core ideal at every site of side $i$.

By \eqref{eq:gslack} it occurs in degree $H_i$, with value $1$ on each own divisor in the prescribed trivialization after removing the other free parameters (by \eqref{eq:glower}), and value $0$ on the opposite divisors (by the strict inequality). Thus \eqref{eq:commonhyper} defines forms of degree $\omega-E$ upon adjoining the bundle variables.

On $\mathfrak W$ their common zero scheme avoids the special divisors, because there some own coordinate is nonzero. The graph with free factors of Theorem~\ref{thm:gdegree} for these sections is closed in this zero scheme and so in $\mathfrak W$. Indeed over the torus it is the inverse image of the closed $Y$ in that scheme.

Boundary analogue of Proposition~\ref{prop:vprescribe}: given $p',q>0$ satisfying \eqref{eq:vroom} with the indicated $m,n$, let $\zeta$ be any weight $m$ section of $\lambda_i^{a_i q}$ on $U_c$. For all $j\gg0$ there is a section in $R_\infty$ of degree $j[p',q;m,n]_i$ taking value $\zeta^j$ on this divisor and zero on the others, in the indicated trivializations. For the proof choose
\[
         \max(0,(m+qR_i^0)/q_i)<t_0<p's,\qquad
                              l=\lceil jt_0\rceil .
\]
Transfer $\zeta^j$ to the completion by the formal chart and prescribe zero at the other same-side sites. These are sections on the entire formal schemes. Lift to $jp' F_i+jq F_{\bar i}$ modulo the $l$th powers of those ideals by Proposition~\ref{prop:linearjets}, since $jp'\ge l/s+D_*$ for large $j$. The errors have weights $\ge lq_i-jq R_i^0>jm$ by \eqref{eq:glower}.

At the opposite sites the same bound with order zero gives weights $\ge-jp'R_{\bar i}^0>jn$.

Include the finite mixed and single lists given by this argument as follows. For $u>0,\ 0\le t\le u$, use \eqref{eq:mixedv} for $u m_i+t m_{\bar i}$. The inequalities directly after that formula prove \eqref{eq:vroom}. For each weight generator of $\lambda_i$ of weight $j_0$ take
\[
             u=W_i^*+(P_*+1)a_i j_0,\qquad
             t=E_i^*-a_i j_0 .
\]
Then $u>t>0$, $q=W_i^*+(P_*+1)E_i^*$, and $m=a_i q j_0$. Lift the $(a_i q)$th power of this generator up to a common further power. At every point of $D_c^0$ this supplies a surviving multiple of a strictly mixed combination. For $t=0$ take all nonvanishing opens on $U_c$ of weight $uE_i^*$ sections of $\lambda_i^{a_i u}$ for positive $u$. Take a finite subcover of their union by noetherianity and lift each of those sections up to power.

Thus some positive multiple of $m_i$ occurs wherever such a section is nonzero. The prescription is finite although $u$ in the nonvanishing criterion is unbounded.

Finally, for every site $c$ of side zero include the following additional forms. Take the functions $z_l$ of Lemma~\ref{lem:diffblock} at this site and prescribe them via \eqref{eq:gfull} with zero at all the other side-zero sites, modulo the squares of the scheme core ideals. Lift these formal sections by Proposition~\ref{prop:linearjets} with a sufficiently large common near exponent $B$ and far exponent zero.

At the site the functions have weights $\ge1$ and the errors weights $\ge2$, by \eqref{eq:glower}. The bound $\ge2$ holds also at the other side-zero sites; at opposite sites use the lower bound $-B R_1^0$. Thus we can take the resulting forms $\pi_l$ in the common degree
\begin{equation}\label{eq:ggamma}
                           \gamma=[B,0;1,-B R_1^+]_0 .
\end{equation}
On the ordinary $Y$ of this site they vanish and have the prescribed differentials in their trivializations, since the errors lie in the squared maximal ideal at every closed point. We have used no powering on these values.

\subsubsection{Choice of the degree}

\sectionopening{Here we select a positive ray in the grading of Section~\ref{sec:gweights} and prove that its projective spectrum is integral.}

Adjoin the variables of the two blocks to the finite ring,
\[
       R^\sharp=R^\flat[X_{i,l}],\quad
         \deg X_{i,l}=\omega-m_i,\qquad
       \Gamma_*=\Lambda\oplus\Z^{\mathcal C_*}\oplus\Z\omega .
\]
Then $R^\sharp$ is a finitely generated domain, and $R^\sharp_0=k$ since the $\omega$-coefficient counts total variable degree. Before this step we may adjoin to $R^\flat$ any finite list of homogeneous elements of \eqref{eq:gdomain}. Let $\Lambda_0$ be the subgroup of base degrees with zero $\mathcal H$-coefficient, generated by $F_0,F_1$ and the vertical degrees. Use the cones $C(x)$ of Section~\ref{sec:polaropen} for this enlarged algebra.

\begin{theorem}\label{thm:gselect}
There is a degree $\theta\in\Gamma_*$ of positive $\omega$-coefficient such that the open
\[
                W^\circ=\{x\in\Spc R^\sharp:\theta\in C(x)\}
\]
has the following properties.
\begin{enumerate}
\item It is an open in the space of horizontal trivializations with a chosen trivialization of the quotient line over $\mathfrak W$, and is the inverse image of an invariant open there. It contains all ordinary trivializations over $Z$ allowed in $\mathfrak W$, and all ordinary trivializations over $X$ with both blocks nonzero. The open is smooth along the inverse image of $|\mathfrak Y|$.
\item Each point has a cone containing $\theta$ in its full interior. The stabilizers for the grading torus are finite. The projective spectrum of the $\theta$-ray algebra is an integral projective scheme with the affine invariant charts of Theorem~\ref{thm:polaropen}.
\item A common positive multiple of $\omega$ is generated by forms throughout the inverse image of $|\mathfrak Y|$ in $W^\circ$. For any fixed $\gamma'\in\Lambda_0$ the degrees $j\omega+\gamma'$, $j\gg0$, are generated on the ordinary part of this inverse image, and on all ordinary trivializations with both blocks nonzero.
\end{enumerate}
\end{theorem}
\begin{proof}
Use
\[
  q_\omega=\omega-E,\quad
  \widetilde{\mathcal H}=(\mathcal H,\ell(\mathcal H)-\mathbf1),
    \quad \theta_0=b'(a q_\omega+\omega)+\widetilde{\mathcal H}.
\]
Choose $a,b'$ in that order and then a rational perturbation with denominators cleared as in \eqref{eq:chooseTheta}. This works for the new cones since there are only finitely many closed rational cones. Every cone containing $\theta$ contains it in its full interior and contains all of $\theta_0,a q_\omega+\omega,q_\omega$. Every cone containing $\theta_0$ in its full interior retains $\theta$.

Throughout, for integral $\gamma$: $\gamma\in C(x)\iff$ some form of degree $n\gamma$, $n>0$, survives at $x$ (rational expression argument of Section~\ref{sec:polaropen}).

For a point in $W^\circ$, a surviving monomial at a positive multiple of $q_\omega$ gives in the base a surviving form of degree $\sum_i b_i H_i$, with $b_i\ge0$ the number of block-$i$ variables and $b_0+b_1>0$. If $v_c=0$ for some site of side $i$, \eqref{eq:gslack} holds with strict inequality at that site whenever $b_{\bar i}>0$, since
\[
              W_i^*+E_i^*>P_*R_i^+ .
\]
By \eqref{eq:gforced} the form would then vanish. Hence $b_{\bar i}=0$, and no opposite parameter vanishes. A positive pure multiple of $F_i$ in the additive lift survives by \eqref{eq:gforced}. At least one $r(f)$ from the chosen generating list of $F_i$ survives, since the nonnegative section algebra of $F_i$ is finite over the polynomial ring on that list (Section~\ref{sec:gweights}).

Modulo the generating variables it vanishes in high degree. A sufficiently high power of the nonzero positive-degree section therefore belongs to their ideal, and the same holds in the additive lift. Now \eqref{eq:ganchorprime} gives $\Sigma_c\ne0$ and excludes a second parameter zero on that side.

A surviving monomial of degree $j\theta_0$, $j>0$, has base coefficient of degree
\[
               j\widetilde{\mathcal H}+jb'E+\sum_i b_i' H_i ,
\]
where $b_i'$ counts the variables from block $i$. The horizontal degree is positive in the sense of \eqref{eq:gposframe}, so Lemma~\ref{lem:gframes} applies. A quotient coordinate survives, and the degrees $\omega-m_i$ identify the variables on this chart with quotient coordinates up to common scaling. Homogeneous nonvanishing defines an open saturated under all independent changes of trivialization, since each multiplies a homogeneous value by a unit.

Over a special divisor the block of its own side must be nonzero by the criterion in degree $q_\omega$. If only block $i$ survives, the criterion in degree $a q_\omega+\omega$ gives base cone membership of $aH_i+m_i$. Every section of any positive multiple $j(aH_i+m_i)$ vanishes over the ordinary side-$i$ cores. Its expansion at each such core starts in weight $\ge jE_i^*>jR_i^0$, while its far exponent is $j$.

Thus all components vanish on the reduced core by the upper bound in Section~\ref{sec:gweights}, and restriction to the core uses only finitely many components. The vanishing holds also on the closures. This excludes one live block $i$ over $\mathfrak Z_i$ by \eqref{eq:gsupport}, so the open lies over $\mathfrak W$. Smoothness along the stated support follows from Section~\ref{sec:greplace} and the local bundle and trivialization charts.

Conversely, at every ordinary trivialization the base forms in $j(m_0+m_1)+\gamma'$ generate for all large $j$ by \eqref{eq:gslack} and \eqref{eq:marginbound}, since the strict margins for $m_0+m_1$ absorb the shift. At a point over $Z$ off the side-$i$ cores the same holds for $j m_i+\gamma'$. Use $jP_*$ copies of the surviving distinguished generator of $F_i$ with the indicated increased indices.

The remaining horizontal entries are $j+O(1)$ on each side and the two left sides in \eqref{eq:gslack} for the remaining degree are at most
\[
    j(E_i^*+R_i^+-P_*s q_i)+O(1),\qquad
    j((P_*+1) R_{\bar i}^+-W_{\bar i}^*)+O(1).
\]
Both leading coefficients are strictly negative by \eqref{eq:marginbound}. The bounds are uniform for a fixed shift. With only block $i$ surviving, multiply by $j$ copies of a live coordinate. With both surviving use counts $\lceil j/2\rceil,\lfloor j/2\rfloor$ and absorb the parity remainder in a fixed further shift.

In particular $\omega,q_\omega,H_i\in C(x)$ at each indicated ordinary point $x$ (for $q_\omega$ by a live coordinate, with $i$ the side of $x$), and $\widetilde{\mathcal H}$ lies in the full base interior: for either sign of any basis shift in the base, high multiples plus that shift have horizontal degrees in $M$, generated there, and the decrease by the parameter powers is available since the lower indices are additive and the difference grows with the multiple.

This gives a neighbourhood in the base hyperplane. Adding $b'(a q_\omega+\omega)$, with $b'$ varied slightly in both directions, puts $\theta_0$ in the full interior, so these trivializations are retained. The conclusion refers to the actual trivializations, since at such a trivialization a positive horizontal embedding section in its additive lift survives, and the ordinary evaluation of Lemma~\ref{lem:gframes} is an isomorphism there.

Over $D_c^0$, if both blocks survive, the mixed lifts give a multiple of $\omega$ using the corresponding variable counts. If only block $i$ survives, it is the own block. A surviving multiple $u(aH_i+m_i)$ gives at that point a nonzero weight $u E_i^*$ value of a section of $\lambda_i^{a_i u}$. The finite single lists therefore give a surviving multiple of $m_i$, and again a multiple of $\omega$ survives. Take finite subcovers of the indicated support by the nonvanishing opens and use common powers.

Finally the stabilizers, finite generation of the ray algebra and projective invariant charts follow by the last part of the proof of Theorem~\ref{thm:polaropen}. Those arguments use only a finite graded presentation, the degree-zero component $k$, and full interior for the stabilizer assertion. The projective spectrum is integral since the ray algebra is a domain and the selected open is nonempty by the ordinary inclusion.
\end{proof}

\subsubsection{A smooth section through the graph}\label{sec:gsmoothsection}

\sectionopening{Here we choose a form of degree $j\omega$ whose zero scheme contains the graph of Section~\ref{sec:gprojective} and is smooth along it.}

Fix the site $c$ of side zero. Denote by $\widehat V_c$ the inverse image of the graph $V_c$ with all free factors and trivializations in $W^\circ$. It is closed there by the equations \eqref{eq:commonhyper} and the ordinary condition on the base. It is smooth since its projection to $V_c$ is locally a product with a torus.

\begin{corollary}\label{cor:gsection}
For all $j\gg0$ divisible by the common generation exponent in Theorem~\ref{thm:gselect} one can choose a list of forms of $R^\sharp$ of degree $j\omega$ generating on the whole inverse support, with the following additional properties.
\begin{enumerate}
\item Its first member $G$ vanishes on $\widehat V_c$ and cuts out a smooth hypersurface in a neighbourhood of $\widehat V_c$.
\item Two of the other entries have quotient transcendental over $k(X)$ in the function field of the ordinary bundle.
\end{enumerate}
\end{corollary}
\begin{proof}
Take the two coefficient systems of \eqref{eq:transdeg}, with $\gamma$ of \eqref{eq:ggamma}, in the new ring. They exist and generate on $V_c$ by Theorem~\ref{thm:gselect}, since $-\gamma$ and $E$ belong to $\Lambda_0$. Form \eqref{eq:wholemember} with independent coefficients $A_l,B_l$. All terms have degree $j\omega$ and vanish on the inverse graph. We verify the hypotheses of the incidence argument of Theorem~\ref{thm:transmember} here.

The ordinary graph is still \eqref{eq:graphprod}, with \eqref{eq:etaM} for the original middle-chamber map $\eta$. On a second-block chart, vanishing of the differential of the member forces $B_l=0$ for all $l$, since the derivatives of the $G_l$ in the first block have matrix $s_0$ times the identity. The remaining condition is $\sum_l A_l\,d\pi_l=0$ in the base.

By \eqref{eq:gfull} and the construction of the lifts, the latter condition is precisely that of Lemma~\ref{lem:diffblock} on the smooth tower. The bad incidence is closed since the ambient is smooth along the graph and these conditions compute vanishing of the differential there in local trivializations. It descends to the projective $V_c$, as changing a trivialization multiplies the differential at a zero by a unit.

For each irreducible projected locus $U'\subset V_c$ of that incidence, the joint projective values of $\eta$ and the two coefficient systems have image of dimension $\le\dim\eta(\pi U')+h-1$ by \eqref{eq:imagebound}. Its proof applies verbatim since no $\mathcal H$ occurs in the coefficient degrees, and all evaluation lines restrict trivially on the fibres of $(\eta,\operatorname{pr}_2)$.

As in the proof of Theorem~\ref{thm:transmember}, choose a middle value on this locus avoiding all the finitely many strata closures of Lemma~\ref{lem:diffblock} that fail to contain $\eta(\pi U')$. The simultaneous kernel bound imposes at least $\dim\eta(\pi U')$ independent conditions on the $A_l$-values over the joint value there. There are $h$ further independent conditions on the $B_l$-values.

The coefficients $A_l,B_l$ are independent and evaluation in each is onto. For each such component the projective fibre dimension estimate following \eqref{eq:imagebound} now gives
\[
 \dim\big(\text{image of the incidence in joint values}\times\text{parameters}\big)
       \le\dim(\text{parameter space})-1 .
\]
Thus one can avoid the entire bad locus.

Hence $dG\ne0$ along the graph, also on its trivialization space. The local rings of $W^\circ$ there are regular. At each closed point the nonzero differential makes $G$ part of a regular parameter system, giving smoothness of the hypersurface there and hence in a neighbourhood of the graph over $k$.

Adjoin a finite generating list of forms of degree $j\omega$ on the inverse support. Choose also a nonzero monomial term $P'$ of a member of the second coefficient system, counting the $X_{i,l}$ as variables and using a homogeneous base coefficient. Include
\begin{equation}\label{eq:gindep}
                         P's_0 X_{0,1},\qquad P's_1 X_{1,1}.
\end{equation}
They are nonzero since $R^\flat$ is a domain and the $s_i$ are units at their own cores. The quotient on the ordinary bundle over $k(X)$ is the nonzero rational base factor $s_0/s_1$ in generic trivializations times a ratio of independent coordinates, hence transcendental over $k(X)$. In fact the two forms themselves are algebraically independent over the fraction field of $R^\flat$ by their distinct exponent vectors of the same positive total variable degree, as at the end of Section~\ref{sec:transmember}.
\end{proof}

Thus the smooth hypersurface, the closed graph and the identity \eqref{eq:gphism} are available on the same selected open. The grading stabilizers there may still be nonreduced; their finiteness does not give smoothness of the quotient near the support.

\subsection{All the old degrees and a hyperplane lemma}\label{sec:gfullray}

\sectionopening{In this subsection, we refine the grading of Section~\ref{sec:grays} to retain each original cut line and prove a geometric irreducibility criterion for the ensuing hyperplane sections.}

Before forming the finite cover we carry all the original line degrees separately, for later comparisons of sections.

\subsubsection{Keeping all the degrees}

\sectionopening{Here we replace the three horizontal degrees of Section~\ref{sec:gweights} by the individual degrees of the original projective factors.}

In place of the three horizontal basis degrees, take
\[
   \Lambda=\bigoplus_{j=0}^d\Z\mathscr H_j\oplus\Z\mathscr H_*,
        \qquad M=\sum_{j=0}^d\Z_{\ge0}\mathscr H_j+\Z_{\ge0}\mathscr H_* .
\]
Take $\mathcal H$ as in \eqref{eq:gaux} and $F_i=b\mathscr H_{r_i}$. The three degrees are independent since $r_0\ne r_1$ and $\mathcal H$ has positive $\mathscr H_*$-coefficient. Choose $k'$ large as in \eqref{eq:gaux}. In $\Gamma_*$ replace the horizontal lattice by this $\Lambda$, keeping the vertical and quotient degrees. As before, $\Lambda_0$ is the integral span of $F_0,F_1$ and the vertical degrees alone.

\begin{proposition}\label{prop:glabels}
Theorem~\ref{thm:gselect} and Corollary~\ref{cor:gsection} hold for these choices. The finite domain can be chosen to contain an injective graded lift of the entire algebra
\begin{equation}\label{eq:gfullold}
          N^+=\bigoplus_{g\in M}\Gamma(X,L(g)),
                 \qquad f\longmapsto r(f),\qquad
                      g\longmapsto (g,\ell(g),0) .
\end{equation}
At every ordinary trivialization in the selected open, the degrees of surviving homogeneous elements generate $\Gamma_*$ as a group.
\end{proposition}
\begin{proof}
Every basis line has its formal comparison by Proposition~\ref{prop:gfullframes} and \eqref{eq:ganchor}. All are generated on $X$ by the defining projective blocks and on $U_c$ by the determinant coordinates and the products in \eqref{eq:ganchor}. Taking the additive indices on this basis restricts to the old indices, since products of trivializations on the generic orbit give the same characters.

The finite generation arguments for $M$ in Section~\ref{sec:gweights} apply with these lists. In particular we can include all of \eqref{eq:gfullold} and the local numerators, and the lift is injective by the Laurent description. In Lemma~\ref{lem:gframes} use the positive degrees of \eqref{eq:gposframe}. Each has strictly positive coefficients in the new basis, so high translates of any degree lie in the new $M$. The proof gives the actual enlarged trivialization charts, including all inverse line coordinates.

The finite lists of Section~\ref{sec:grays} require only the two cut degrees, while \eqref{eq:gforced} holds because \eqref{eq:gfullold} contains all their additive lifts. Hence the same criteria involving $q_\omega$ and $\theta_0$ still force a trivialization chart. The choice of $\widetilde{\mathcal H}$ gives full interior in the enlarged base lattice since $\mathcal H$ has positive coefficients in every direction of its basis and the vertical decrease is strict.

The shifts used for transversality are still in $\Lambda_0$, so the generation and incidence calculations apply with no change in their dimensions. On the ordinary open, parameters of every vertical direction survive and for each basis line an additive lift of a generating section survives. A nonzero block coordinate supplies the remaining $\omega$ generator modulo the base.
\end{proof}

In what follows take this enlarged version. If $r=\operatorname{rank}\Gamma_*$, the dimensions are
\begin{equation}\label{eq:gframedim}
      \dim R^\sharp=d+r+2h-1,\qquad
      \dim\widehat V_c=L+h-1+r.
\end{equation}
Indeed the ordinary trivialization opens include all points with both blocks nonzero and the graph has all free trivializations. In particular $\dim R^\sharp>r$ and $\dim\widehat V_c>r$, since $L\ge1$.

\subsubsection{Eliminating the remaining base locus}\label{sec:gsupplem}

\sectionopening{Here we remove the residual base locus of Section~\ref{sec:grays} by adjoining sections that generate a common power of $\omega$ throughout the selected open.}

Theorem~\ref{thm:gselect}(3), also in the enlarged version of Proposition~\ref{prop:glabels}, strengthens to generation of a common multiple of $\omega$ on the \emph{entire} selected open and of the shifted degrees on its entire ordinary part. The extra finite choices are made before the selection of $\theta$.

For side $i$ let $\mathcal J_i$ be the distinguished ideal of Lemma~\ref{lem:gsiteopen}. The part of its zero set outside the own cores, the \emph{residual part}, is closed and disjoint from them. Use Proposition~\ref{prop:linearjets} with the given distinguished generators in $F_i$, near line $F_i$, trivial fixed twist, and far exponent zero.

In its proof $b=1$ and $n_*=s$ for this separating system. In particular the lifts produced there vanish on the residual part, by the zero prescription on that clopen piece modulo $\mathcal J_i^m$.

Fix an even integer $B'\ge 2D_*$, positive and common for both sides. For every member $f$ of a generating list of $F_i$, prescribe $f^{B'}$ in the near trivializations modulo the $l$th powers of the scheme core ideals, $l=B's/2$. Obtain a lift $f'$ in $B' F_i$ vanishing on the residual part, since $B'\ge l/s+D_*$.

The differences $f^{B'}-f'$ vanish to order $\ge l$ at all these cores, and have no common zero on the residual part. Together with $B'$th powers of the distinguished sections they cover the complement of the cores by their nonvanishing opens. Include them in $R^\flat$ at
\[
                       [B',0;l q_i,-B' R_{\bar i}^+]_i
\]
by \eqref{eq:glower}.

For an ordinary point outside the own cores use $\lfloor jP_*/B'\rfloor$ copies of a surviving such form for the degree $jm_i+\gamma'$. The remaining horizontal entries are $j+O(1)$ on each side. The bounds in the proof of Theorem~\ref{thm:gselect} become
\[
 j(E_i^*+R_i^+-P_*s q_i/2)+O(1),\qquad
 j((P_*+1)R_{\bar i}^+-W_{\bar i}^*)+O(1).
\]
Both are strictly negative for large $j$ by \eqref{eq:marginbound}. Thus the same shifted generation and ordinary inclusion now hold outside the own cores throughout $X$. The exclusions used in selecting $\theta$ hold for arbitrary finite additional forms and the boundary proof is unchanged; $B'$ imposes no divisibility condition on $P_*$.

We take this version from now on. The finite list in Corollary~\ref{cor:gsection} may be made to generate everywhere, by taking $j$ a sufficiently large multiple of the common exponent. We may also ensure that its projective image has dimension $\ge2$. Indeed $F_1$ has two sections with nonconstant ratio. Its restriction to the retracing variety is $\eta^*\OO(a_0)$ by \eqref{eq:etaM}, where the middle map is nonconstant even on a curve obtained by varying one panel of $D$ and keeping all later chambers equal to the chamber just reached.

This gives positive degree on that curve by the flag embedding. A generated line with constant projective image would be trivial. Take two such sections $a,b$ of $F_1$ and multiply their additive lifts by a common nonzero form of degree $j\omega-(F_1,\ell(F_1),0)$, using shifted generation. Add these two entries. Their quotient is the original nonconstant ratio over $X$.

Together with the quotient of \eqref{eq:gindep} it gives two algebraically independent functions, retained under every subsequent injective extension. This works also when $h=1$.

\subsubsection{A double incidence argument}

\sectionopening{Here we use the incidence of pairs of points to prove geometric irreducibility of the generic parameter fibre in Section~\ref{sec:ginc}.}

The distinction between irreducibility and geometric reducedness will matter for the generic parameter fibre of the incidence in Section~\ref{sec:ginc}, over the parameter field.

\begin{lemma}\label{lem:gdouble}
Let $Y^o$ be an integral variety of dimension $n$ over the algebraically closed field $k$, and $\varphi:Y^o\to\mathbb P^s$ a morphism whose image closure has dimension $r_0\ge2$. Let $D=(\mathbb P^s)^\vee$ and
\[
       I=\{(y,H)\in Y^o\times D:\varphi(y)\in H\}
\]
with its single incidence equation. Then $I\to D$ is dominant with integral, geometrically irreducible generic fibre. Over a nonempty open in $D$ the fibres are geometrically irreducible. If $k(I)$ is separably generated over $k(D)$, the generic fibre is geometrically integral.
\end{lemma}
\begin{proof}
We use the dimension and transcendence degree formulas for finite type algebras over a field \cite[Lemmas~115.4, 116.1, 116.3, pp.~275--277]{ComAlg32}. In particular, for a dominant map $Y\to Y'$ of integral varieties with generic fibre $Y_\eta$ one has $\dim Y=\dim Y'+\dim Y_\eta$ (tower law of transcendence degrees); for varieties $Y,Y''$ over a field $F$ and an extension $F'/F$, $\dim Y_{F'}=\dim Y$ and $\dim(Y\times_F Y'')=\dim Y+\dim Y''$.

Indeed on affine pieces use a finite injective polynomial normalization for each, preserved by field extension or by tensoring the two over the field. The product $Y^o\times Y^o$ is integral. On two integral affine charts the product of nonzero elements in their tensor algebra is nonzero, since one can specialize the first factor to a common closed point where both remain nonzero in the second domain.

For this, express each with linearly independent coefficients in the second factor and use density of closed points. These reduced integral charts meet pairwise.

$I\to Y^o$ is a $\mathbb P^{s-1}$-bundle. Over $\{(y,y')\in Y^o\times Y^o:\varphi(y)\ne\varphi(y')\}$ the double incidence $I\times_D I$ is a $\mathbb P^{s-2}$-bundle, since the two evaluations are independent. The equal-image locus $\{\varphi(y)=\varphi(y')\}\subset Y^o\times Y^o$ has dimension $\le2n-2$. For a component projecting dominantly to the first factor, the generic fibre has dimension $\le n-r_0$, by base extension of the generic fibre over the image closure of $\varphi$.

Otherwise the first projection has closure of dimension $\le n-1$, and over its generic point the second factor satisfies a fixed image condition, of dimension $\le n-1$. Indeed after any field extension this is a proper closed condition on the second factor, which is irreducible over every extension. For this last assertion use \cite[Lemma~8.7, p.~16]{Var32} and the product calculation above.

Thus the part of $I\times_D I$ over equal images has dimension $\le2n+s-3$. All components of $I\times_D I$ have dimension $\ge2n+s-2$ by the two local equations and \cite[Lemma~60.12(1), pp.~143--144]{ComAlg32} on the noetherian affine charts of the integral product. Hence $I\times_D I$ is irreducible of dimension $2n+s-2$.

Let $b=\dim\overline{\operatorname{pr}_2(I)}$ for $\operatorname{pr}_2:I\to D$. Over its generic point the fibre square has dimension $2(n+s-1-b)$. Closing a component of maximal dimension gives $2(n+s-1)-b\le 2n+s-2$, so $b=s$. Since the incidence is integral and dominates $D$, its generic fibre is integral.

Localizing the double incidence shows that the square of the generic fibre is irreducible. Thus the fibre is geometrically irreducible by \cite[Lemma~8.7, p.~16]{Var32}. This persists on a nonempty open of $D$ by \cite[Lemma~27.5, p.~80]{MoreMor32}, since $D$ is irreducible and the morphism has finite type. Finally, for any extension $K/k(D)$ and any nonempty affine chart of the generic fibre with ring $A$, flatness gives $A\otimes_{k(D)}K\hookrightarrow k(I)\otimes_{k(D)}K$. The target is reduced under the stated field hypothesis by \cite[Lemma~43.6, p.~101]{ComAlg32}.
\end{proof}

\subsection{A finite cover with a free torus action}\label{sec:gcover}

\sectionopening{In this subsection, we construct a finite cover of the graded affine scheme of Section~\ref{sec:gfullray} on which the torus acts freely over the selected open.}

Our aim is to preserve smoothness along the support, smoothness of the graph and transversality of a chosen member. Finiteness of stabilizers alone would not justify all these passages to the quotient. We give the construction, including the checks for $p$ dividing the degree of a monic equation.

\subsubsection{The assertion on the graded affine}

\sectionopening{Here we specify the finiteness and smoothness conditions needed to remove the stabilizers on the open of Section~\ref{sec:grays}.}

Write $A=R^\sharp$ with the degrees of Proposition~\ref{prop:glabels}. Let $\epsilon:\Gamma_*\to\Z$ be the $\omega$-coefficient. Then $\epsilon\ge0$ on degrees occurring in $A$, and $\epsilon(\theta)>0$. Write $T_{\Gamma_*}$ for the split grading torus with character lattice $\Gamma_*$.

\begin{theorem}\label{thm:gcover}
There is a finite free graded extension $A\subset A'$ by a domain with the same lattice, degree-zero component $k$ and generically separable fraction field extension. On the inverse image $W'$ of $W^\circ$ the following hold.
\begin{enumerate}
\item The positive $\theta$-ray open of $A'$ is exactly $W'$. The degrees of surviving homogeneous elements generate $\Gamma_*$ at every point of $W'$.
\item The inverse images of any fixed finite list of invariant smooth locally closed subschemes of $W^\circ$ are smooth. The list is specified before constructing $A'$.
\item We may include $\widehat V_c$ in this list and require its entire inverse image to be integral and generically separable over it. This can be done simultaneously for the finitely many specified side-zero graphs.
\end{enumerate}
\end{theorem}

Take in the list the smooth ambient open, the graphs under consideration, and the smooth loci of the hypersurfaces of Corollary~\ref{cor:gsection} containing those graphs. The ambient is smooth along the closed support by Theorem~\ref{thm:gselect}. Finiteness and freeness give a surjective flat morphism. Hence the pulled-back hypersurfaces are still Cartier near the inverse graphs. Smoothness of both their ambient and the hypersurfaces implies nonvanishing of each defining differential there.

\subsubsection{A monic equation}

\sectionopening{Here we adjoin a homogeneous root of a monic polynomial whose coefficients have the degrees provided by Section~\ref{sec:gfullray}.}

We prove the theorem by successive extensions. Write $A$ also for the algebra at an intermediate step, $W^\circ$ for the current inverse open, and $r=\operatorname{rank}\Gamma_*$. Inductively $A$ is a finitely generated $k$-domain with $\epsilon\ge0$ on its degrees and $A_0=k$. The graphs are taken with their full inverse images. We retain the dimensions \eqref{eq:gframedim} by finiteness and surjectivity.

On those graphs surviving degrees already generate $\Gamma_*$, by the last assertion of Proposition~\ref{prop:glabels} and pullback, hence also at the generic point of $\Spc A$.

Fix an integral $\chi$ interior to every cone of the retained points and with $\epsilon(\chi)>0$. Adjoin $u$ of degree $\chi$. We cut by an equation of degree $m\chi$, with $m$ sufficiently large and divisible, and $p\mid m$. Choose nonzero homogeneous algebra generators for $A$, and include $u$ in the presentation of $A[u]$. There are finitely many patterns of coordinates nonzero on $W^\circ\times\A^1$. For each such pattern let $b$ be the number of surviving coordinates. Their degree map
\[
                             \Z^b\longrightarrow\Gamma_*
\]
has rank $r$, since the old cone already contains $\chi$ in its full interior. Choose a basis of the kernel, giving Laurent monomials $z_1,\ldots,z_{b-r}$. Extend it to an integral basis of $\Z^b$, possible since the image is free. Denote the other Laurent coordinates by $t_1,\ldots,t_r$.

Express $\chi$ as a positive rational combination of \emph{all} $b$ surviving degrees. Indeed subtract a small positive rational multiple of their sum, use rational cone membership, and add back the same multiple. If the coefficients are $a_\nu$, take the monomial $b_0$ with exponents $m a_\nu$, and include
\begin{equation}\label{eq:gbz}
                     b_0,\quad b_0 z_1,\ldots,b_0 z_{b-r}
\end{equation}
in the linear system. For sufficiently divisible large $m$ their exponents are nonnegative integers. Use every pattern. In particular, at $u=0$ we obtain a constant-in-$u$ monomial nonzero over any point of the old open, including every generic point of the base locus of the degree $\chi$ there. Include $u^m$.

At the generic point of $\Spc A$ and of each specified graph, express $\chi$ as an integral combination of the surviving old degrees, with coefficients $d_\nu$ of either sign. Use the pattern with $u=0$. Include the monomial $a u$ where $a$ has the old exponents $m a_\nu-d_\nu$, nonnegative by increasing $m$. This monomial is in the system degree and $a$ is nonzero at the prescribed generic point. All choices can be made for the same $m$.

Parametrize linear combinations by the projective space of coefficients, allowing repetitions. By $\epsilon$ every term has $u$-exponent $\le m$, and the coefficient of $u^m$ is scalar by $A_0=k$. Require this coefficient to be nonzero. Require further that the coefficient of $u^0$ be nonzero at the generic points of the base-locus components and at all the indicated generic points of the affine and the graphs.

Finally require that the discriminant at each of the latter generic points be nonzero. These are finitely many nonempty open conditions; for the last ones, $\frac{d}{du}(u^m+a u)=a$ since $p\mid m$. A polynomial condition over a residue extension of $k$ gives an open nonvanishing condition on $k$-parameters by expansion in a basis of the finite span of its coefficients. Thus all the stated conditions can be imposed together.

\subsubsection{Smoothness on the prescribed loci}

\sectionopening{Here we choose the coefficients so that the inverse images of the smooth loci of Section~\ref{sec:grays} remain smooth even when $p$ divides the degree.}

Let $B$ be a smooth invariant locally closed subscheme on the current list. Intersect $B\times\A^1$ with one pattern, in the Laurent coordinates $(z,t)$ just chosen. The grading torus acts trivially on the $z$ and transitively on the $t$-torus on $k$-points. For the latter assertion diagonalize the integral map of full rank between the lattices and use existence of roots in $k$. No surjectivity on tangent spaces is used. Thus the reduced intersection has the form
\[
                       D_0\times\mathbb G_m^r ,
\]
by slicing at $t=1$ and taking the reduction. The two reduced locally closed loci agree since their closed points agree over the algebraically closed field. The equation divided by $b_0$ depends only on $z$, since each surviving monomial divided by $b_0$ has degree zero, hence is a Laurent monomial in the kernel basis.

On any reduced irreducible component $D_1$ of $D_0$ of dimension $l$, the bad condition at a closed point is vanishing of the divided equation and of its differential on $D_1$. These impose at least $1+l$ independent linear equations on coefficients. The list \eqref{eq:gbz} supplies $1$ and all $z_i$, which give the value and span the cotangent space, of dimension $\ge l$ even at a singular point.

To see that variation of the point requires at most $l$ parameters, work on finitely many affine opens in the torus where the piece is closed in an open neighbourhood. Stratify by ranks of the matrices of differentials of local defining equations. On each nonzero minor chart eliminate their pivot columns to compute the quotient cotangent space. The conditions on parameters are then linear with regular coefficients, of rank at least $1+l$.

Further splitting by minors solves for that many coefficients on each chart. The closure of the image in parameter space has codimension $\ge1$, since $\dim D_1=l$.

Avoid these finitely many closed subsets. At every zero of the equation on $B\times\A^1$ at a closed point its differential is nonzero already on a reduced piece through that point, since $b_0$ is a unit there. It is therefore nonzero on the smooth scheme $B\times\A^1$. This gives a smooth hypersurface on that scheme by the cotangent criterion \cite[Lemma~140.2(1),(2),(4), p.~375]{ComAlg32}. Any failure of smoothness would have a closed point. The same argument applies to every member of the list.

\subsubsection{Integrality and iteration}

\sectionopening{Here we use the incidence argument of Section~\ref{sec:gfullray} to preserve integrality at each successive extension of the graded algebra.}

All the open conditions imposed so far have a common $k$-point, by irreducibility of the coefficient space and algebraic closedness of $k$. Choose one, divide by the leading coefficient, and let $F(u)$ be the resulting monic polynomial. Then $A'=A[u]/(F)=\bigoplus_{j=0}^{m-1}Au^j$ and $\Spc A'\to\Spc A$ is surjective. We verify integrality before any further equation.

Denote the grading torus by $\mathbb T_*$. Keep at least one side-zero graph in the list, adding one if needed. For every current inverse graph $B$ we use the induction assertions that $B$ is smooth integral,
\begin{equation}\label{eq:gmonicinvariant}
                     \Gamma(B,\OO_B)^{\mathbb T_*}=k,
                        \qquad \dim B>r ,
\end{equation}
and the ambient is smooth along it. At the first step the graph with all its free factors and trivializations is a torus bundle over the smooth integral projective $V_c$. In an ordinary chart the free parameter coordinates, the line bundle trivializations and the quotient trivialization give a Laurent algebra, and taking invariants recovers its base.

Thus an invariant regular function on the torus bundle over the graph descends to a regular function on $V_c$ and is constant, since a projective integral variety over $k$ has only constant regular functions (the image of such a function in $\mathbb P^1$ is closed, irreducible and misses $\infty$). The dimension bound is \eqref{eq:gframedim}.

On the pattern at the generic point of $B$ with $u=0$, some invariant coordinate $z_i$ is nonconstant on $B$. Indeed the $z_i$ and the $r$ other Laurent coordinates generate its function field since $B$ is locally closed in the affine presentation. Equation~\eqref{eq:gbz} gives two regular functions $b_0,b_1=b_0 z_i$ on $B$ of degree $m\chi$ with this ratio in its function field. For every $j>0$ one has
\[
                           \Gamma(B,\OO_B)_{-j\chi}=0 .
\]
Otherwise for a nonzero element $f$ of that degree, $f^m b_0^j$ and $f^m b_1^j$ are both nonzero invariant regular functions. By \eqref{eq:gmonicinvariant} their ratio is constant, contradicting nonconstancy of $z_i^j$ over the algebraically closed field.

The monic basis $1,u,\ldots,u^{m-1}$ gives a direct sum of sheaves on $B$, so every invariant function on the inverse graph $B'$ has a unique expansion $\sum_{j=0}^{m-1}f_j u^j$ with $f_j\in\Gamma(B,\OO_B)_{-j\chi}$. The preceding vanishing gives $\Gamma(B',\OO_{B'})^{\mathbb T_*}=k$. Every open and closed subset is invariant since the orbit of each closed point is connected and equality of the two inverse images in $\mathbb T_*\times B'$ can be checked on closed points.

Hence $B'$ is connected, since a disconnection would give a nonconstant invariant idempotent. It is smooth by the preceding calculation and therefore integral, since distinct components of a smooth variety cannot meet at a point with regular local ring. Its dimension is unchanged under the finite surjection and the generic field extension is separable by the discriminant condition. This proves the assertions on all the inverse graphs, retaining the full rank.

For one such $B$ let $\mathfrak p$ be its generic point in $\Spc A$. The fibre $A'\otimes_A\kappa(\mathfrak p)$ is a field, since it is the entire generic fibre of the finite integral inverse graph just considered. Every maximal ideal of the finite algebra $A'\otimes_A A_{\mathfrak p}$ contracts to the maximal ideal of $A_{\mathfrak p}$. Thus this algebra is local and is the local ring of the unique point above $\mathfrak p$.

The inverse image of the prescribed smooth ambient open is smooth along $B'$, so the ring is regular and a domain. Freeness embeds $A'$ into it. Therefore $A'$ is a domain and its generic field extension is separable by the discriminant condition over $\operatorname{Frac}A$. The degree-zero component is still $k$ by the monic basis and $\epsilon(\chi)>0$. This argument uses the smoothness of the ambient only near a retained graph.

For every point $x'$ of $\Spc A'$ with image $x$ one has $C(x')=C(x)$. In fact if a homogeneous element survives, apply integrality and take the component in the degree of the leading term of a monic dependence. Some old coefficient of degree a positive multiple of the element's degree must survive. The other inclusion follows by pullback.

Thus the ray open is precisely the inverse open. The base locus where all forms of degree $\chi$ vanish has strictly decreased in dimension if it was nonempty. Over each old component generic point $u$ is nonzero everywhere by the constant-term condition. The new base locus is closed in the inverse open and contained in the inverse image of the old base locus, and the map is finite.

Repeat until $\chi$ is generated, then do so for the finite list
\[
                \theta,\qquad \delta+n_\delta\theta
               \quad(\delta\ \text{in a basis of }\Gamma_*).
\]
Choose the $n_\delta$ large enough that each has positive $\epsilon$ and is interior to every retained cone, possible by the finite list of cones and Theorem~\ref{thm:gselect}. Every generation already achieved persists. At the end the surviving degrees generate the lattice at each point. Freeness and generic separability persist under composition, as do the asserted smoothness and integrality conditions. This proves Theorem~\ref{thm:gcover}.

\subsubsection{The projective quotient}

\sectionopening{Here we form the projective quotient of the cover over the selected open of Section~\ref{sec:grays} and prove local triviality of the torus bundle.}

Set
\[
           Y_1=\operatorname{Proj}\bigoplus_{n\ge0} A'_{n\theta}.
\]
The ray algebra argument of Theorem~\ref{thm:polaropen} gives an integral projective scheme. We claim that $W'\to Y_1$ is a Zariski locally trivial $T_{\Gamma_*}$-bundle and that every degree gives a line there, with homogeneous forms giving sections.

At a point of $W'$ take a product $b$ of surviving elements whose degrees generate the lattice. By interior, $n\theta-\deg b$ lies in the cone for $n$ large. Take a surviving monomial in a positive multiple of this degree and multiply by the corresponding power of $b$. Inverting this ray form supplies units of every degree. Choose one unit in each basis degree.

Every homogeneous element of the localization is a Laurent monomial in those units times an element of degree zero, uniquely by the grading. This gives the claimed product chart over the degree-zero part, which is the projective-spectrum chart. These charts cover the target too. In an arbitrary ray localization the degree-zero ring is a module summand by projection, so the spectrum maps onto its spectrum, as is seen by tensoring with each residue field.

A lift admits one of the above charts, and on overlapping ray opens one can use equal powers to compare their denominators by a degree-zero ratio. The Laurent descriptions glue, and the degree sectors give the indicated lines with their product isomorphisms.

Write $S_1\subset Y_1$ for the descended closed support given by \eqref{eq:gprodideal} and $V_1\subset Y_1$ for the descent of the inverse of $\widehat V_c$. The ideals defining these closed loci descend in the Laurent charts, since every homogeneous ideal there is generated by its degree-zero part. Smoothness near $S_1$, smoothness of $V_1$ and smoothness of the hypersurface $G=0$ near $V_1$ descend as well.

On a product with $T_{\Gamma_*}$, the local dimension and the cotangent dimension at a closed point both increase by $r=\operatorname{rank}\Gamma_*$, so regularity follows downstairs. Integrality of $V_1$ follows from its integral inverse image by these same charts and surjectivity. In particular $V_1$ is smooth integral projective.

\subsubsection{The inverse graph and the pulled class}

\sectionopening{Here we pull back the graph and the class of Section~\ref{sec:gprojective} and compute the change in degree under the finite flat map.}

On the ordinary open the old $W^\circ$ itself is a $T_{\Gamma_*}$-bundle over the selected ordinary open in the quotient-line bundle over $X$. Indeed remove the parameter factors by the unit section and then the horizontal and quotient trivializations. Equivalently, one may invert at each point a product of surviving elements whose degrees generate the lattice, using Proposition~\ref{prop:glabels} and the Laurent chart argument above.

Equivariance of the covering morphism $W'\to W^\circ$ identifies the resulting map on ordinary opens with a finite locally free map
\[
                              \rho_1:Y_1^{\rm ord}\longrightarrow W_{\rm ord}
\]
of rank $\delta_1=\operatorname{rank}_A A'$ (here $A$ denotes the original $R^\sharp$). On a trivializing chart of the old torus bundle, pull the covering back to the unit section and recover it by torus translation; this gives the quotient chart and the rank. The same argument describes $V_1$ as the scheme inverse image of $V_c$.

Its map $\rho_V:V_1\to V_c$ has rank $\delta_1$ as well. Both maps are generically separable: the extensions upstairs are separable by Theorem~\ref{thm:gcover}, and adjoining independent Laurent variables does not make an inseparable finite extension separable (a minimal polynomial over a field stays irreducible after adjoining independent indeterminates, by clearing denominators and polynomial factorization).

Let $\mathcal B_1$ be the coefficient group on $Y_1$ with support in $S_1$ and the transitions of Section~\ref{sec:gcentres}. This applies since the lines, the lifts \eqref{eq:gfullold} and \eqref{eq:gprodideal} descend, the ordinary map to $X$ is projection after $\rho_1$, and all value and incidence conditions used in \eqref{eq:gcross} hold in the trivialization charts. Let $\omega_1$ be the line corresponding to $\omega$.

\begin{proposition}\label{prop:gdescend}
There is an induced class $\Phi_1\in\mathcal B_1$ fixed by twist by $\omega_1$. Its ordinary derived restriction in the site trivialization satisfies
\[
       \operatorname{res}_{V_1}\Phi_1
            =\rho_V^*(\operatorname{res}_{V_c}^X\Phi_X),\qquad
       \deg_{V_1}\Phi_1=\delta_1\,\deg_{V_c}^X\Phi_X .
\]
\end{proposition}
\begin{proof}
Restrict to the selected open, pull back to the horizontal and quotient trivializations with their natural equivariance and the given parameter action, then pull back along the finite flat map to $W'$. Both pullbacks are exact by flatness. Descent along the torus bundle is exact on equivariant coherent sheaves since in Laurent charts it takes the degree-zero summand, and homogeneous units recover every other degree. This also identifies the descended twists and places the support over $S_1$.

Anchors: for any invariant irreducible closed subset in $W'$ its image closure in the original bundle has invariant generic anchor, and downstairs the subset is the inverse image of a unique irreducible closed subset by the Laurent charts. When a pulled sheaf has several components, filter it into factors supported in individual invariant irreducible components, by successive products of their ideal sheaves in a repeated finite list (a power of the product annihilates the sheaf). Each component is invariant since the torus is irreducible. Give a factor the anchor of that component and the coefficient transported from the old anchor to the generic point of the image closure. All these transitions are defined by containment.

They agree with the downstairs transitions, since over the torus they are the old ones, from ordinary to special they use precisely $\epsilon_g(x)$, and within a divisor they are identities. In comparing two filtrations, refine using intersections as in Theorem~\ref{thm:finiteG4}, and further split each common factor by the components of its support.

The two coefficients agree there by composition of the same transports. Induced filtrations in a short exact sequence give additivity, and the same argument at smaller anchors gives compatibility with the transport relations; hence a well-defined map on classes. Applying it to \eqref{eq:gphism} gives the claimed twist identity.

On the ordinary part in the chosen site chart, removing all free trivializations gives just flat pullback by $\rho_1$ in a common coefficient trivialization. The closed graph lies there. Pull back local free resolutions around it in the old smooth ambient. They remain resolutions by flatness and give, after restriction to the inverse graph, the flat pullbacks of the old restricted complexes by $\rho_V$.

Hence the Tor sheaves pull back as claimed. The old class on $V_c$ is a sum of point classes with coefficients by Theorem~\ref{thm:gdegree}. A point sheaf pulls back to the structure sheaf of a finite scheme of length $\delta_1$, since $k$ is algebraically closed and the map is finite locally free of that rank. Its Euler characteristic is $\delta_1$, including all multiplicities.
\end{proof}

\subsection{The incidence and the distinguished fibre}\label{sec:ginc}

\sectionopening{In this subsection, we construct the incidence variety over the finite cover of Section~\ref{sec:gcover} and compute the degree of the induced class on the distinguished fibre.}

Write $Y_1,V_1,S_1,\omega_1$ as in Section~\ref{sec:gcover}. Use Section~\ref{sec:gsupplem} in the choices preceding that construction. Take the sections of the generated line $M=j\omega_1$ in the order
\begin{equation}\label{eq:gsectionlist}
            (S_0^{\rm lin},\ldots,S_s^{\rm lin})
               =(G,S_1',\ldots,S_{s-2}',a'_1,-a'_0),
              \qquad a_i'=P's_i X_{i,1} .
\end{equation}
In this subsection the list has length $s+1$ ($s$ unrelated to the earlier separation order). The middle entries include the generating list and the two additional entries from Section~\ref{sec:gsupplem}; repetitions may increase $s$. These sections define a morphism to $\mathbb P^s$ with image of dimension $\ge2$, since the two ratios remain algebraically independent in the function field.

\subsubsection{Two projective bundles}

\sectionopening{Here we use the sections of Section~\ref{sec:gcover} to express the incidence variety and its pullback to the graph as projective bundles.}

Put
\begin{align}
  \mathcal P&=\big\{(y,[B_0:\cdots:B_s])\in Y_1\times\mathbb P^s:
                          \textstyle\sum_{\nu=0}^s
                                  B_\nu S_\nu^{\rm lin}(y)=0\big\},
    \label{eq:gincidence}\\
  \pi&:\mathcal P\to Y_1,\qquad
      \sigma:\mathcal P\to\mathbb P^s,\qquad
      \mathcal T=\sigma^*\OO(1),\qquad
      S_{\mathcal P}=\pi^{-1}S_1 .\nonumber
\end{align}
Take the equation shown, including its scheme structure. For the kernel bundle
\[
       0\longrightarrow\mathcal K\longrightarrow\OO_{Y_1}^{s+1}
                  \xrightarrow{(S_\nu^{\rm lin})} M\longrightarrow0 ,
\]
$\mathcal P$ is the bundle of one-dimensional subspaces of $\mathcal K$. Indeed on each open of a nonzero entry one eliminates its parameter coordinate and uses the usual projective bundle charts. Thus $\mathcal P$ is integral projective and smooth along $S_{\mathcal P}$. It contains the smooth integral projective subvariety
\begin{equation}\label{eq:gdetector}
         D=V_1\times \{o_*\},\qquad o_*=[1:0:\cdots:0] ,
\end{equation}
by the transverse vanishing of $G$, with $\dim D=L+h-1$. As $\dim Y_1=d+2h-1$ and $d=2L$,
\[
       \dim\mathcal P=d+2h+s-2,\qquad
       \operatorname{codim}_{\mathcal P}D=L+h+s-1 .
\]

Take $\mathcal G_1$ to be the reduced closure of the graph of $Y_1^{\rm ord}\to X$ of Proposition~\ref{prop:gdescend}. Form the fibre square
\[
     \mathcal G=\mathcal G_1\times_{Y_1}\mathcal P,\qquad
     \mathcal P\xleftarrow{\ u\ }\mathcal G
                       \xrightarrow{\ w\ }X .
\]
As a projective bundle over $\mathcal G_1$ it is integral and contains the ordinary graph of the projected map of $\mathcal P$ densely, so it is the reduced closure of that graph. The map $u$ is projective and birational. On this graph, \eqref{eq:gcentres} and \eqref{eq:gcofinal} give
\begin{equation}\label{eq:gsuppinc}
                  w^{-1}|Z|=u^{-1}S_{\mathcal P}
\end{equation}
and the explicit comparison of powers of the two ideals. Indeed take $P'=Y_1$ there, use the actual lifts of the old degrees in Proposition~\ref{prop:glabels}, and extend both ideals to $\mathcal G$. All boundary points satisfy the $\Sigma_c$-condition by Theorem~\ref{thm:gselect}. The transition formula of Section~\ref{sec:gcentres} holds on this graph by the same pullback.

\subsubsection{The function field of the incidence}

\sectionopening{Here we apply the hyperplane argument of Section~\ref{sec:gfullray} to prove geometric integrality of the generic incidence fibre.}

Let $F=k(X)$, $K=k(t_1,\ldots,t_s)$ for the parameter space with $t_i=B_i/B_0$. We will show
\begin{equation}\label{eq:gdominc}
                  (w,\sigma u):\mathcal G
                      \longrightarrow X\times\mathbb P^s
                \quad\text{is surjective}.
\end{equation}
In addition the generic parameter fibres $\mathcal P_K,\mathcal G_K$ are geometrically integral. We use the order and the sign in \eqref{eq:gsectionlist} to check separability instead of inferring it from dominance.

Over the ordinary open the quotient is finite locally free and generically separable over a dense open of the ordinary projective bundle. Thus $k(Y_1)$ is finite separable over $F(z_1,\ldots,z_{2h-1})$ for independent coordinate ratios in generic trivializations. We take $z_1=a'_1/a'_0$, one such ratio times an element of $F^\times$. The field of $\mathcal P$ is obtained from $k(Y_1)$ by adjoining independent $t_1,\ldots,t_{s-1}$, with
\begin{equation}\label{eq:gparamlast}
          t_s=-S_0^{\rm lin}/S_s^{\rm lin}
                  -\sum_{\nu=1}^{s-1}
                         (S_\nu^{\rm lin}/S_s^{\rm lin})t_\nu
\end{equation}
on a dense open, by eliminating the last coordinate. The coefficient of $t_{s-1}$ is $z_1$. Hence the derivation with respect to $z_1$ fixing
\[
                F'=F(z_2,\ldots,z_{2h-1},t_1,\ldots,t_{s-1})
\]
has nonzero value on $t_s$. It extends uniquely through the finite separable extension by differentiating each successive minimal polynomial, whose derivative at its root is nonzero. The asserted nonvanishing follows from the coefficient one of $t_{s-1}$ in the derivative of \eqref{eq:gparamlast} and independence over $k(Y_1)$.

If $t_s$ were algebraic over $F'$, its minimal polynomial over $F'$ would stay irreducible over $F'(z_1)$ and would have to be separable there. Differentiating would give derivative zero for $t_s$. Therefore $t_s$ is transcendental over $F'$. Take the primitive irreducible relation $P(z_1,t_s)=0$ over $F'$. Its partial derivative in the second variable is nonzero at the pair by separability over $F'(z_1)$.

Differentiation now shows that the partial derivative in the first variable is also nonzero there. Primitive factorization in the other direction shows that $z_1$ is finite separable over $F'(t_s)$. The entire incidence field, finite separable over $F'(z_1)$, is consequently finite separable over $F'(t_s)$ by passing through their compositum.

In particular $t_1,\ldots,t_s$ are independent over $F$, giving dominance and then surjectivity in \eqref{eq:gdominc} by projectivity. Also $F/k$ is finitely generated and $k$ is perfect, so $F$ is separably generated over $k$ by \cite[Definitions~42.1, 45.1 and Lemma~45.2, pp.~98, 104--105]{ComAlg32}. A separating basis for $F/k$ together with $z_2,\ldots,z_{2h-1}$ is a separating basis for the incidence field over $K$ by the preceding calculation.

Lemma~\ref{lem:gdouble} applies to both $Y_1$ and $\mathcal G_1$ with the given sections or their pullbacks, since the projective images coincide, and the incidence fields agree. Hence both generic parameter fibres are geometrically integral over $K$, of dimension $d+2h-2$.

On these generic fibres $u_K$ is birational, since the dense ordinary graph meets the generic parameter fibre (the generic point of the total graph maps to the generic parameter point). Also $w_K$ is surjective onto $X_K$ by \eqref{eq:gdominc}, and the support equality and ideal power bounds persist. In particular the generic support is nonempty when $Z$ is.

On the generic parameter fibre of $\mathcal P$ the ambient local rings along this support are regular, since they are localizations of those on the smooth locus of $\mathcal P$. Only regularity is asserted; smoothness over the imperfect field $K$ would be stronger.

\subsubsection{The full scheme fibre at the chosen parameter}

\sectionopening{Here we prove that the parameters $B_i/B_0$ form a regular sequence along the fibre cut out by the section $G$ of Section~\ref{sec:gcover}.}

The sequence $t_1,\ldots,t_s$ on $\mathcal P$ is regular in every local ring at a point over $o_*$. To see this first work on the ambient product with the parameter chart $B_0\ne0$, trivializing $M$ locally. The sequence
\[
              t_1,\ldots,t_s,\quad
              S_0^{\rm lin}+\sum_{\nu=1}^s t_\nu S_\nu^{\rm lin}
\]
is regular at each common zero. Indeed after the polynomial variables the last equation becomes the nonzero local equation of $G$ on the integral $Y_1$. One can move the last equation to the front. In a noetherian local ring let $a,b$ be a regular sequence in the maximal ideal. If $bx=0$, then $x=ay$ (reduce modulo $a$) and $by=0$ (cancel $a$); iterating, $x=0$ by Krull intersection \cite[Lemma~51.4, p.~121]{ComAlg32}. If $ax=by$, then $y=ay'$ and $x=by'$ likewise. Thus $b,a$ is regular. Apply these exchanges in the successive quotients and pass to the incidence.

At a closed point of $D$, the completed local ring of $Y_1$ has parameters consisting of lifts of parameters on $V_1$ and normal parameters in its ideal beginning with $S_0^{\rm lin}$. Indeed the surjection on cotangent spaces has kernel spanned by the images of the ideal, including the nonzero differential of $G$. Extend that differential to a basis of the kernel and choose the indicated lifts.

These give formal coordinates by smoothness. After the normal parameters are set to zero the remaining parameters give the completed ring of $V_1$ by formal inversion. In the completed ambient product, replace the first normal coordinate by the full incidence equation, an invertible linear change to first order with the other parameters kept. Passing to $\mathcal P$ thus leaves $t_1,\ldots,t_s$ and the other normal coordinates as generators of the ideal of $D$.

In particular all finite parameter thickenings here are given by the corresponding powers in independent formal coordinates. This describes the scheme fibre along $D$ and the regular embedding in that fibre.

\subsubsection{A power of the parameter difference}

\sectionopening{Here we show that $(1-T)^s$ annihilates the pullback of the class constructed in Section~\ref{sec:gcover}.}

Use the anchored coherent group on $\mathcal P$ with support in $S_{\mathcal P}$ and transitions pulled back by $\pi$. Let $T$ denote twist by $\mathcal T$ and put
\[
                              \zeta=\pi^*\Phi_1.
\]
This flat pullback is defined with the generic anchors of the corresponding projective bundles over the anchor closures.

\begin{theorem}\label{thm:gincdegree}
For the geometric hypotheses of Section~\ref{sec:greplace} and the spectral and numerical hypotheses of Corollary~\ref{cor:finiteG5}, the class just constructed satisfies
\begin{align}
          (1-T)^s\zeta&=0,\label{eq:gincnil}\\
          \deg_D\zeta
             &=\delta_1 b'_0\Big(\sum_d\mu_{0,d}-r'_0\Big)
                                (-1)^{|\Phi^+|+L}f_c .\label{eq:gincdegree}
\end{align}
The alternating restriction underlying the second assertion is in filtration zero. Here $\mathbb P^s$ is the parameter space and $\delta_1$ is the full covering rank.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:gdescend}, twist by $M^{-1}$ fixes $\Phi_1$. The dual kernel sequence, locally split, gives for $1\le a\le s$ the exact sequences
\[
     0\to M^{-1}\otimes\bigwedge^{a-1}\mathcal K^\vee
       \longrightarrow\bigwedge^a\OO^{s+1}
       \longrightarrow\bigwedge^a\mathcal K^\vee\to0 .
\]
Tensor with representatives of $\Phi_1$ and use induction and Pascal's identity to obtain
\[
                     [\bigwedge^a\mathcal K^\vee]\Phi_1
                                 =\binom{s}{a}\Phi_1 .
\]
On $\mathcal P$ the tautological inclusion $\mathcal T^{-1}\to\pi^*\mathcal K$ gives a nowhere zero section of $\mathcal T\otimes\pi^*\mathcal K$. Its Koszul complex is locally contractible, hence exact also on representatives of $\zeta$ with the same coefficients and anchors. The alternating sum gives $(1-T^{-1})^s\zeta=0$. Multiplication by $(-T)^s$ proves \eqref{eq:gincnil}.

The derived restriction to $D$ is taken in the chosen trivialization at the ordinary site in a smooth neighbourhood, exactly as in Section~\ref{sec:gprojective}. A local free resolution pulled up along the flat $\pi$ and restricted to $D$ computes the restriction to $V_1$, since $\pi|_D$ identifies $D$ with $V_1$. Hence the restricted classes agree, including their coefficients. Apply Proposition~\ref{prop:gdescend} and \eqref{eq:gphivalue}.
\end{proof}

Theorem~\ref{thm:gincdegree} leaves a geometric vanishing question for a class with the pullback description above, the full support comparison \eqref{eq:gsuppinc}, and the distinguished smooth transverse subvariety $D$.

\subsection{Graph comparisons in the old degrees}\label{sec:grational}

\sectionopening{In this subsection, we compare the line bundles on $X$ with their counterparts on the incidence variety of Section~\ref{sec:ginc}.}

Write $\widetilde g=(g,\ell(g),0)$, and use $L_g$ for $L(g)$ on $X$. Use $M_{\widetilde g}$ for the line with that degree on $Y_1$ and its pullback on $\mathcal P$. We included \emph{all} of $N^+$ in \eqref{eq:gfullold}. The normalized algebra $N$ of Theorem~\ref{apj:main} maps into it in the nonnegative degrees by its realization in global sections.

All lifts below apply to its elements in those degrees, in particular to the coordinate polynomials and to sections obtained by normalization.

\subsubsection{Comparison without a chosen graph point}

\sectionopening{Here we characterize the pairs of points on the projection graph by comparing sections of the degrees retained in Section~\ref{sec:gfullray}.}

For $y\in Y_1$ or $\mathcal P$ and $x\in X$, consider the following relation. For every pair $a,b$ of the same ordinary degree in $N^+$ and every pair $a',b'$ of the same degree on the new side satisfying
\[
                    a' r(b)=b' r(a)
\]
as sections, require
\begin{equation}\label{eq:gcrosstest}
          a'(y)\ne0,\quad b(x)\ne0
                \quad\Longrightarrow\quad a(x)\ne0,\quad b'(y)\ne0 .
\end{equation}
Below it suffices to impose \eqref{eq:gcrosstest} for $a'=r(a)$, $b'=r(b)$, with $a,b$ among the homogeneous polynomials in a very ample embedding system of the original $X$ and the finitely many site sections used below. These conditions make sense over distinct residue fields. Any graph point gives such a pair. Indeed on the ordinary graph the two lifted forms differ from the original ones by a common invertible factor in local trivializations. The resulting identity
$u^*a'\,w^*b=u^*b'\,w^*a$ on $\mathcal G$ follows by density, and likewise on $\mathcal G_1$.

Conversely, for any pair satisfying \eqref{eq:gcrosstest}, if $\tau_*(y)\ne0$ then $x$ is the ordinary projection of $y$ as a scheme point. Indeed for each multiple of a very ample degree use a section in that multiple nonzero at the projection and one nonzero at $x$. Taking $a'=r(a),b'=r(b)$ shows that both survive at both points. By varying the two sections we obtain equality of homogeneous vanishing ideals in that embedding, hence equality of points.

For $v_c(y)=0$, take $a=\sigma_c$ so $a'=r(a)$ survives. Vary $b$ through a generating system of the same degree and then through the distinguished powers from the proof of \eqref{eq:gcentres}. The first conditions imply $\sigma_c(x)\ne0$ and the second imply that every distinguished power vanishes at $x$. Thus $x\in |C_c|$.

Consequently, for every related pair, $y$ lies in the full support if and only if $x$ does. For pairs $(y,x)$ specializing in both entries to $(y',x')$ in those supports, the formula
\[
       m_{\mathcal P}(y,y')\,\eta(y',x')
                    =\eta(y,x)\,m(x,x')
\]
holds, with $\eta=1$ on ordinary pairs and $\eta(y,x)=\epsilon_g(x)^{-1}$ on the divisor $c=(i,g)$. The analogous assertion holds over $Y_1$. Indeed these specializations are either both ordinary, from ordinary to one divisor, or within that divisor. The three identities proved in Section~\ref{sec:gcentres} use only the projection in the ordinary case, membership of the special centre in the core, and the two given specializations. No specialization in a chosen graph is required.

\subsubsection{Line comparisons with prescribed degrees}

\sectionopening{Here we construct the sections $d_e$ comparing the two pullbacks of each generating line bundle on the graph of Section~\ref{sec:ginc}.}

On $\mathcal G$ take for each basis degree $e$ of $\Lambda$ the following section in multiplicative notation:
\begin{equation}\label{eq:gdcompare}
   d_e=\frac{u^*r(a)}{w^*a}
            \in H^0\big(\mathcal G,
                    u^* M_{\widetilde e}\otimes w^*L_e^{-1}\big).
\end{equation}
Use $a$ a generator in degree $e$ wherever its value at the centre is nonzero. The cross products \eqref{eq:gcross} prove that the local expressions agree and give a regular section, a unit over $\tau_*\ne0$. Put $d_g=\prod_e d_e^{g_e}$, rationally if some exponents are negative. For every $g$ in the nonnegative monoid of Proposition~\ref{prop:glabels} one has
\begin{equation}\label{eq:gexactd}
                    u^* r(f)=d_g\,w^* f
                      \qquad(f\in\Gamma(X,L_g)).
\end{equation}
Over the ordinary open, division by a surviving product of generators of the basis lines gives the same ratio on both sides by ordinary evaluation, also when $f$ is not polynomial in those generators. Both sides are regular, so equality holds everywhere. It persists under pullback even to nonreduced parameter fibres. All these constructions apply on $\mathcal G_1$ as well.

There is a further degree with no loss near the support. Write $e_*$ for the added basis degree and put
\[
                \delta=e_*-\sum_{j=0}^d n_j e_j
\]
where $n_j$ denotes the multiplicity written $t_j$ in \eqref{eq:ganchor}. Denote the comparison section in that formula by $\lambda\in H^0(X,L_\delta)$. The chosen formal comparison takes it to one in the indicated tower trivializations. Hence $\ell(\delta)=0$, since the tower line for the added block uses the product linearization. Its lift in vertical index zero belongs to $R_\infty$.

This gives a regular section $\lambda'$ of $M_{\widetilde\delta}$ even if absent from the finite list of generators. Indeed the full localization agreement of Lemma~\ref{lem:gframes} applies at every selected point. The section descends by the free trivialization charts on $W'$, and is a unit near the support since it is a unit near $Z$ in ordinary trivializations and has leading value one on the special divisors.

The identity
\[
          d_{e_*}\, w^*\lambda
                        = u^*\lambda'\prod_j d_{e_j}^{n_j}
\]
follows over the ordinary part by multiplication and everywhere by density. Thus $d_\delta=u^*\lambda'/w^*\lambda$ is a unit near the inverse support by \eqref{eq:gsuppinc}. In particular the $d_g$ are regular there and multiplicative on the larger monoid
\begin{equation}\label{eq:glarger}
             \{g\in\Lambda : g_j+n_j g_*\ge0\quad(0\le j\le d)\}.
\end{equation}
Indeed write $g=g_*\delta+\sum_j(g_j+n_jg_*)e_j$.

\subsubsection{The ideal on a completed graph chart}

\sectionopening{Here we determine the ideal of the graph after completion along a special divisor of the cover in Section~\ref{sec:gcover} (Lemma~\ref{ed:endpointideal}).}

Work after pulling the graph to the free trivialization space of Section~\ref{sec:gcover}, using the pullback from $Y_1$ for the incidence. Projection to the old affine presentation, then to the horizontal trivialization charts of Lemma~\ref{lem:gframes}, gives a map $p_c$ to $\mathfrak X_c$ on the open of $\Sigma_c\ne0$ with the other parameters invertible.

The graph maps there by $w$ into $V_c^{\rm ord}=X_{\sigma_c}$, by the relations just proved and the ordinary formula. Suppress the other invertible parameter factors throughout, using their unit trivializations, and put $v=v_c$. We may check equalities on this cover since it is locally a product with a torus. The graph after this pullback is integral, by those same charts over an integral base. In particular the ordinary open is schematically dense.

\begin{lemma}\label{ed:endpointideal}
Let $\mathfrak b$ be the ideal of the scheme core $C_c$ on $V_c^{\rm ord}$. Choose affine endpoint coordinates $z_\nu$ of weights $w_\nu\ge q_i$ generating the scheme core ideal on $U_c$. Then
\begin{equation}\label{eq:gendpointideal}
        w^{-1}\mathfrak b\cdot\OO\ \subseteq\ (v^{q_i}),\qquad
   (w^{-1}\mathfrak b\cdot\OO)^\wedge
              =\big(v^{w_\nu}p_c^*z_\nu\big)_\nu
\end{equation}
on the indicated graph chart and its $v$-adic completion respectively. Here $p_c^*z_\nu$ uses the completed product identification \eqref{eq:gfilteredfibres}.

\end{lemma}
\begin{proof}
Any $f\in\Gamma(V_c^{\rm ord},\OO)$ gives a regular function of index zero on $\mathfrak X_c$ by \eqref{eq:gfiltered}, since its weights are nonnegative. On pullback by $p_c$ this function equals $w^*f$ by ordinary density. If $f$ lies in $\mathfrak b$, the latter is divisible by $v^{q_i}$ by \eqref{eq:glower}. For generators near the core, transfer $z_\nu$ to the site completion and use \eqref{eq:gexpansion} to approximate each by an ordinary function $f_\nu$ modulo $\mathfrak b^2$.

This approximation is of a formal function, so density and the agreement of the topologies apply. The $f_\nu$ vanish on $C_c$ and generate $\mathfrak b/\mathfrak b^2$ there. By Nakayama they generate the ideal in a neighbourhood of the core, which contains every centre on $v=0$. This gives the first inclusion, hence a morphism of the completed graph to the site completion. For any formal scalar section $f$ there,
\[
                      w^*f=\sum_{l\ge0}v^l p_c^* f_l
\]
in the completion, with coefficients from \eqref{eq:gexpansion}. For ordinary $f$ this is the identity at index zero in \eqref{eq:gparameter}. Changing the formal section by a term of order $m$ in $\mathfrak b$ changes both sides by multiples of $v^{m q_i}$, by the first inclusion and \eqref{eq:glower}. Hence the identity holds by approximation. Applied to the formal $z_\nu$, which generate the completed ideal on the site, it gives the completed ideal formula.
\end{proof}

Take $\rho_*$ bounding the numbers of generators of $\mathcal I_Z$ in a finite affine cover. By \eqref{eq:gcoredepth} and the pigeonhole principle
\begin{equation}\label{eq:gendpointpower}
              \mathfrak i^{\,\rho_*(Q^2-1)+1}\subseteq(v^{q_i})
\end{equation}
in the same chart, for $\mathfrak i=w^{-1}\mathcal I_Z\cdot\OO$. Each product of the given length contains a $Q^2$th power of some generator. In particular we can take $\alpha=\rho_*(Q^2-1)+1$ for the first ideal bound in the proof of \eqref{eq:gcofinal} on $\mathcal G$.

\subsubsection{Signed degrees}

\sectionopening{Here we use the special divisors of Section~\ref{sec:gcover} to bound the poles introduced by negative powers of the sections $d_e$.}

For each $c$ and basis degree $e$, take a finite generating list of weight sections for the corresponding line on $U_c$. Put
\[
 D_{c,e}=\max_{\text{nonzero listed sections}}(j-\ell_c(e)),
         \qquad
 \mu_c(g)=\sum_e D_{c,e}\max(0,-g_e)
\]
where $j$ is the weight of the section under the maximum. Then $D_{c,e}\ge0$ and $\mu_c(g)\ge0$ by \eqref{eq:glower}. We claim that $v^{D_{c,e}}/d_e$ is regular on the graph chart of \eqref{eq:gendpointideal}. At a point on $v=0$ take a listed section of weight $j$ nonzero at its $U_c$-coordinate. By \eqref{eq:gexpansion} choose an ordinary section $a$ on $V_c^{\rm ord}$ with exactly this initial coefficient and no weights below $j$.

Then $a v^{-j}$ gives a regular line section on the family by the corresponding line module, nonzero at this special point. The equality
\begin{equation}\label{eq:glocald}
             d_e\,w^*a = v^{j-\ell_c(e)}p_c^*(a v^{-j})
\end{equation}
holds in the chosen trivializations. Indeed on the ordinary open $d_e$ is multiplication by $v^{-\ell_c(e)}$ in these identifications, as can be checked on any nonvanishing global generator in \eqref{eq:gdcompare}. Both sides of \eqref{eq:glocald} are regular, so agree everywhere. Dividing by the nonvanishing section gives the claim there. Where $v$ is invertible the comparison is already a unit.

The same argument for the two generated cut degrees $F_i,F_{\bar i}$ gives bounds $0,2R_i^0$ using the chosen trivialization on the near chart and the powered generators of $\lambda_i$.

Thus for $g\in\Lambda$ and integers $n_c\ge\mu_c(g)$, write
\[
             \Delta(g,n)=\Big(\prod_c v_c^{n_c}\Big)d_g .
\]
It is a regular line section on $\mathcal G$, by the local formulas in the trivialization charts and descent on the torus bundle by the Laurent units. Its degree is $\widetilde g-\sum_c n_c\mathbf e_c$, since the comparison uses the actual parameter twists. We have
\begin{equation}\label{eq:gsignedmult}
             \Delta(g,n)\Delta(g',n')=\Delta(g+g',n+n').
\end{equation}
Indeed $\mu_c(g+g')\le\mu_c(g)+\mu_c(g')$, and \eqref{eq:gsignedmult} holds on the dense ordinary open. For a formal section $f$ in degree $g$ along $C_c$, in the completed graph chart, suppressing the other parameter factors as before, one has
\begin{equation}\label{eq:gsignedseries}
           (v^{n_c}d_g)\, w^* f
                = v^{n_c}\sum_{j\ge\ell_c(g)}
                      v^{j-\ell_c(g)} p_c^* f_j .
\end{equation}
For an ordinary local section this is the expansion of the section at index $\ell_c(g)$ from the line module, compared on the ordinary open and then by regularity after multiplication by $v^{n_c}$. Approximation modulo $\mathfrak b^m$ on the left changes it by a multiple of $v^{m q_i}$ by \eqref{eq:gendpointideal}, and on the right by at least the same power by \eqref{eq:glower}.

To make the cofinality estimate explicit, let $g_0$ be the positive multiple of the degree of $\mathcal H$ used for the equations $a_\nu$ of $Z$ in \eqref{eq:gprodideal}. By \eqref{eq:gexactd} the pulled ideal in that formula is exactly $(\tau_* d_{g_0})\mathfrak i$ in local trivializations. Consequently one may take
\[
        \beta=\max_c\sum_e (g_0)_e D_{c,e}
\]
in \eqref{eq:gcofinal}, since $\tau_*^\beta/d_{g_0}$ is regular by the individual bounds. Both constants are independent of the order of any subsequent thickening.

\subsection{Scalar formal sections on the incidence}\label{sec:gscalar}

\sectionopening{In this subsection, we compare ordinary germs with formal sections along the support of the incidence variety of Section~\ref{sec:ginc}.}

For a projective scheme $B$ over a field, a closed subset $S$ with defining ideal $\mathcal I$ and a coherent sheaf $\mathcal E$ put
\[
   U_S(\mathcal E)=\varinjlim_{V\supset S}\Gamma(V,\mathcal E),\qquad
   \widehat U_S(\mathcal E)=
            \varprojlim_m\Gamma(B,\mathcal E/\mathcal I^m\mathcal E).
\]
Cofinal ideal powers give the same $\widehat U_S(\mathcal E)$. The natural map $U_S(\mathcal E)\to\widehat U_S(\mathcal E)$ is called \emph{scalar restriction}. Its domain consists of ordinary germs, so no extension through a prescribed point outside $S$ is required.

\subsubsection{From lines to coherent sheaves}

\sectionopening{Here we extend the comparison for line bundles on the varieties of Section~\ref{sec:ginc} to torsion-free coherent sheaves.}

Scalar restriction is injective: a representative in the kernel has stalk in $\bigcap_m\mathcal I_x^m\mathcal E_x=0$ at each $x\in S$ \cite[Lemma~51.4, p.~121]{ComAlg32}, hence vanishes near $S$. Both functors are left exact; for $U_S$ by shrinking.

For formal sections use exactness of completion of finite modules over noetherian rings \cite[Lemmas~97.2, 97.4, p.~227]{ComAlg32} on affine opens. On an affine one has the module completion; on a finite affine cover the sections are computed by the equalizer over the cover and its intersections, which commutes with inverse limits.

Suppose $U_S(\mathcal E)\to\widehat U_S(\mathcal E)$ is an isomorphism of finite dimensional spaces and $\mathcal E'\subseteq\mathcal E$ is coherent. Lift a formal section of $\mathcal E'$ to a germ of $\mathcal E$; its image in $U_S(\mathcal E/\mathcal E')$ vanishes by injectivity, so by left exactness the germ lies in $U_S(\mathcal E')$. Finite dimensionality follows by inclusion.

Suppose $B$ is integral and restriction has this property for arbitrarily high powers of a very ample line $H$. For any torsion-free coherent $\mathcal E$, choose such a power $H^n$ with $\mathcal E^\vee\otimes H^n$ globally generated by \cite[Proposition~27.13(7), p.~44]{Prop}. Dualizing a generating surjection gives $\mathcal E\hookrightarrow\mathcal E^{\vee\vee}\hookrightarrow(H^n)^{\oplus m}$. The first map is generically an isomorphism and has torsion-free kernel, hence is injective. Apply the subsheaf assertion.

\subsubsection{Extension of the ground field}

\sectionopening{Here we prove that the comparison of germs and formal sections on the fibres of Section~\ref{sec:ginc} persists under extension of the ground field.}

For a fixed $\mathcal E$ suppose scalar restriction is a finite dimensional isomorphism. It remains so for the extended sheaf and support under any field extension. At each finite order the space of sections commutes with field extension, by tensoring an affine equalizer, and is finite dimensional by projectivity. Write $H_m$ for these finite-order spaces before extension.

The images $\im(H_n\to H_m)$, $n\ge m$, decrease and stabilize at $J_m=\bigcap_{n\ge m}\im(H_n\to H_m)\subseteq H_m$. A single large $n$ realizes both $J_m$ and $J_{m+1}$, so $J_{m+1}\to J_m$ is onto. Successive lifting identifies $J_m$ with the image of the inverse limit.

In the finite dimensional inverse limit the projection kernels decrease to zero, hence vanish eventually. Thus $J_{m+1}\to J_m$ is eventually an isomorphism. Flat base extension preserves each finite-order image and therefore the same stabilization indices.

The inverse limit thus commutes with field extension. Extending representatives of a basis of ordinary germs gives surjectivity, and injectivity holds as above. If the extended scheme is integral and the original property holds for arbitrarily high very ample powers, the twisted dual argument applies to every torsion-free coherent sheaf on the extension, whether or not it descends.

\subsubsection{Comparison through a projective graph}

\sectionopening{Here we use the projective graph of Section~\ref{sec:grational} to transfer the comparison of formal sections from $X$ to the incidence variety.}

For a projective morphism $f:B'\to B$ and coherent $\mathcal E'$ on $B'$, we have natural identifications
\begin{equation}\label{eq:gprojgerms}
       U_S(f_*\mathcal E')\simeq U_{f^{-1}S}(\mathcal E'),
       \qquad
       \widehat U_S(f_*\mathcal E')\simeq
                                \widehat U_{f^{-1}S}(\mathcal E') .
\end{equation}
Indeed $f_*\mathcal E'$ is coherent. On each noetherian affine base open the preimage is projective, so its section module is finite by \cite[Lemma~16.1(3), pp.~42--43]{Coh} with the relative embedding line, and sections localize by the affine equalizer. For the first identification, given an open $V'\supseteq f^{-1}S$, the open $V=B\setminus f(B'\setminus V')\supseteq S$ satisfies $f^{-1}V\subseteq V'$. For the second apply \cite[Theorem~20.5, pp.~54--55]{Coh} to this coherent sheaf upstairs over each affine open downstairs with the ideal defining $S$. In degree zero the comparison is between completion of its finite section module and the inverse limit of the sections modulo the extended ideal powers.

These maps are induced by restriction to the closed neighbourhoods and commute with passing to smaller affines. Taking the equalizers gives the stated formula. Both identifications respect scalar restriction.

\begin{theorem}\label{thm:gscalar}
Let $(B,S)$ be one of the pairs
\[
        (Y_1,S_1),\qquad (\mathcal P,S_{\mathcal P}),\qquad
                           (\mathcal P_K,S_{\mathcal P,K}).
\]
Use also the corresponding projection graphs with inverse supports. In all these cases scalar restriction is an isomorphism of finite dimensional spaces for every torsion-free coherent sheaf. It remains so after any field extension of the field of definition.
\end{theorem}
\begin{proof}
On $(X,Z)$, \eqref{apj:ordinary} in Theorem~\ref{apj:main} gives the asserted property for the indexed lines, in particular all powers of $\mathcal H$. Here the scalar formal sections are along the full reduced support, with its ideal powers. Using the bracket powers instead gives the same limit by the generator count of \eqref{eq:gendpointpower}. The regular sections in \eqref{apj:ordinary} are exactly ordinary germs by integrality.

Thus the first two arguments of this subsection give the assertion on $X$ and on $X_K$. In the latter case integrality also follows directly from the purely transcendental extension.

For any of the three pairs write $B\xleftarrow{u}G\xrightarrow{w}X'$ for the corresponding graph, where $X'$ is $X$ or $X_K$. All these graph varieties are integral and both projections are dominant and projective by Sections~\ref{sec:gcover}--\ref{sec:ginc}. For $Y_1$ the ordinary map to $X$ is dominant because both nonzero blocks are retained over all of $X$ and the finite map is surjective.

In all three cases $u^{-1}S$ is the inverse image of the original support by $w$, by \eqref{eq:gcentres} and \eqref{eq:gsuppinc}. For a torsion-free coherent sheaf on $G$, direct image by $w$ is torsion-free. Indeed a nonzero local function downstairs remains nonzero at the generic point upstairs, so multiplication is injective on the relevant sections. Apply \eqref{eq:gprojgerms} to $w$ to get the assertion on $G$.

For a line $\mathcal L$ on $B$ the result for $u^*\mathcal L$ now gives it for $u_*u^*\mathcal L$ by \eqref{eq:gprojgerms} for $u$. The natural map $\mathcal L\to u_*u^*\mathcal L$ is injective by dominance. Apply the subsheaf argument, and finally the twisted-dual argument for arbitrary torsion-free coherent sheaves. For any further field extension apply the stable image proof to very ample powers and repeat this last argument.

The schemes remain integral by geometric integrality in Section~\ref{sec:ginc} for the generic fibres, and by the algebraically closed ground field and the product argument of Lemma~\ref{lem:gdouble} for the original varieties. For reducedness in the latter case use \cite[Lemma~43.6, p.~101]{ComAlg32} on the function fields, separably generated over $k$, and the injections of scalar-extended affine rings into the corresponding extended fields of fractions.
\end{proof}

\begin{corollary}\label{cor:gscalarclear}
For any of the pairs of Theorem~\ref{thm:gscalar}, fix a very ample line $A$, a line $L$ and a scheme point $x$ of the support. There is an integer $l>0$ and a section $a\in\Gamma(B,A^l)$ nonzero at $x$ such that
\[
            a\widehat U_S(L)\subseteq \Gamma(B,A^l\otimes L)
\]
under formal restriction. This remains true with arbitrary constant vector space coefficients and the same $a$.
\end{corollary}
\begin{proof}
A basis of the finite dimensional space has ordinary representatives on a common open containing $S$. Choose a homogeneous polynomial in the embedding by $A$ vanishing on the closed complement and nonzero at $x$, using any positive-degree nonvanishing coordinate if the complement is empty. The principal nonvanishing open is inside this common open.

By \cite[Lemma~18.2(2), pp.~22--23]{Prop} a common positive power of the polynomial clears all the representatives to global sections. These agree with the indicated products on the original common open by integrality, since they agree on the dense principal open. For a constant vector space $V$, tensor the finite-order spaces with $V$ before taking the limit.

Sections at each order commute with that tensor product by the affine equalizer. The proof with stable images applies to this tensor product too, since tensoring over a field is exact. The resulting space is exactly $\widehat U_S(L)\otimes V$.
\end{proof}

The assertion about constant coefficients concerns ordinary formal sections. For a covering with different values on different sheets the spaces need not be finite dimensional, and the same operation of moving a tensor product outside an inverse limit must be justified separately.

\subsection{Transport of sections with sheets}\label{sec:glifted}

\sectionopening{In this subsection, we extend the comparison of Section~\ref{sec:gscalar} to formal sections with coefficients on the sheets of the covering.}

We use the specialization and shift convention of Section~\ref{aph:formal}. It suffices here that the moves multiply under composition of specializations, on a noetherian closed support. The definition by \eqref{aph:slots} works over $k$ and over the parameter field $K$, with tensors over the corresponding field. On base change the moves are evaluated at the projected points.

\subsubsection{Descent on the projection graph}

\sectionopening{Here we use the scalar comparison of Section~\ref{sec:gscalar} to descend sections with coefficients through the projection graph.}

Write $B\xleftarrow{u}G\xrightarrow{w}X'$ as in Theorem~\ref{thm:gscalar} with support $S$ in $B$. Denote by $\mathscr H_{B,S}(\mathcal L,V)$ the space of lifted formal sections of a line $\mathcal L$ with coefficients in a vector space $V$. In this subsubsection take on the graph the sheet system pulled from $B$.

\begin{proposition}\label{prop:glifted}
For every line $\mathcal L$ on $B$ and every coefficient space $V$, pullback gives an isomorphism
\begin{equation}\label{eq:glifted}
     u^*:\mathscr H_{B,S}(\mathcal L,V)\xrightarrow{\ \sim\ }
         \mathscr H_{G,u^{-1}S}(u^*\mathcal L,V) .
\end{equation}
It is compatible with line products, with the shifts and with substitution of linear families in \eqref{aph:slots}.
\end{proposition}
\begin{proof}
We first show $u_*\OO_G=\OO_B$ near $S$. For $Y_1$ and $\mathcal P$ the local ring at each closed point of $S$ is smooth over $k$, with completion $R=k[[x_1,\ldots,x_n]]$. This $R$ is normal: if $z\in\operatorname{Frac}R$ is integral over $R$, by module finiteness some nonzero $b\in R$ has $bz^n\in R$ for all $n\ge0$. For a large $p$-power $q$ write
\[
                      b=\sum_{0\le\alpha_i<q} x^\alpha b_\alpha^q .
\]
One $b_\alpha$ is a unit, by choosing $q$ greater than all exponents of some nonzero monomial of $b$. Such expansions exist uniquely over $R$ by perfection and separation into residue classes of exponents. Uniqueness persists with fraction field coefficients by clearing a common $q$th power. Applied to $bz^q=\sum_\alpha x^\alpha(b_\alpha z)^q\in R$ this gives $b_\alpha z\in R$ for all $\alpha$, so $z\in R$.

Integral closedness descends to the original local ring, since divisibility by a nonzero denominator contracts by exactness and separation for the principal quotient.

Now $u_*\OO_G$ is a finite module algebra by the projective calculation in \eqref{eq:gprojgerms}. It embeds in the common function field since $u$ is birational and $G$ integral. Thus its stalk at each indicated point equals the local ring of $B$. The cokernel of the inclusion of $\OO_B$ is coherent, so it vanishes near the whole support, as one checks at closed points.

For the parameter field case use the preceding conclusion on $\mathcal P$. Restriction of the projective direct image to the generic parameter fibre commutes with localization on the parameter base by an affine equalizer.

Trivialize the sheets as in Section~\ref{aph:formal} on the support of a small affine open of $B$ where the sheaf equality holds and $\mathcal L$ is trivial. The same trivialization pulls back to the inverse support. For each fixed sheet, compatible stalk values at a finite order define an ordinary section, by the primary decomposition argument following \eqref{aph:slots}, which applies over either field.

On the inverse open apply this argument on its affine charts and glue. With vector coefficients the section spaces at each order are tensors with $V$ by the finite affine equalizer.

Over that affine open the scalar comparison of \eqref{eq:gprojgerms} for $u^*\mathcal L$ is a topological isomorphism, with the topologies of the two inverse limits, by \cite[Theorem~20.5, pp.~54--55]{Coh}. The left side is the ordinary module completion on this affine by $u_*\OO_G=\OO_B$ and the line trivialization. This suffices for arbitrary $V$. Choose a basis $(e_\alpha)$ of $V$. An element of the limit of the tensors is the same as a family of scalar limit elements indexed by $\alpha$, all but finitely many projecting to zero at each given order. Continuity of the comparison sends such families to such families, since a fixed order in the target is controlled by one order in the source for \emph{all} basis indices.

Likewise for the continuous inverse. Thus comparison is bijective on each sheet, with no finiteness condition on $V$.

These identifications glue by naturality and uniqueness on smaller affine opens, since the permutations of the sheets are locally constant. Pullback is compatible with multiplication, shifts and substitution by the finite tensor calculation at each stalk and order. The inverse has the same compatibilities by bijectivity.
\end{proof}

\subsubsection{The pullback in an old degree}

\sectionopening{Here we determine how the change of sheet affects pullback under the line bundle comparisons of Section~\ref{sec:grational}.}

On $X'$ use the original sheets over $Z$ or their scalar extension. Write $w^\#$ for formal pullback to the graph in the sheets pulled from $B$. In a graph pair $(y,x)$ a sheet $\delta'$ at $y$ takes the old entry on sheet $\delta'\eta(y,x)$ at $x$. This rule is compatible with specialization by \eqref{eq:gcrosstest} and the formula following it. It commutes with left shifts.

The full ideals on the graph give the same limits by \eqref{eq:gcofinal}, so this defines pullback at every required order, using a sufficiently high old order. In the case over $K$ one can first pull the old data over $k$ to the base change. This uses the maps of local rings and extension of the coefficients, with the moves at the projected points.

For $g$ in the enlarged monoid \eqref{eq:glarger} define
\begin{equation}\label{eq:gtransport}
     \mathcal R_g(\phi)
           =(u^*)^{-1}\big(d_g\, w^\#\phi\big)
        \quad\text{in }\mathscr H_{B,S}(M_{\widetilde g},V).
\end{equation}
For $B=Y_1$ use the analogous graph sections on $\mathcal G_1$. Regularity near the support, the line comparison and Proposition~\ref{prop:glifted} prove this is well defined. For arbitrary signed degrees use $\Delta(g,n)$ with $n$ as in Section~\ref{sec:grational} and decrease the target degree by $\sum_c n_c\mathbf e_c$. Keep $n$ as part of the degree, adding the vectors when multiplying.

For an ordinary global section $f$ in nonnegative degree the unshifted map gives exactly the formal restriction of $r(f)$ by \eqref{eq:gexactd}. It does the same with any constant coefficient tensor.

All these maps commute with linear changes of coefficients and with ordered multiplication of sections with algebra coefficients. More generally for a linear family $H:V\to\mathscr H_{X',Z'}(L_{g'},W)$, where $Z'$ denotes the old support, and $\phi$ of degree $g$ with coefficients in $V$, one has
\begin{equation}\label{eq:gsubstitution}
         \mathcal R_{g+g'}(H[\phi])
             =(\mathcal R_{g'}\circ H)[\mathcal R_g(\phi)] .
\end{equation}
The same rule holds with the extra exponents added in the signed case. To prove it pull both sides to the graph. There, at a fixed point, sheet and order, take an old order high enough for both $\phi$ and $H$ and write the entry of $\phi$ as a finite tensor sum at that order. Both sides use exactly the same sheet correction and the same finite substitutions.

The scalar factors agree by the product rule for $d_g$ or \eqref{eq:gsignedmult}. This gives equality on the graph without exchanging operator factors; conclude by injectivity in Proposition~\ref{prop:glifted}. If the data started over $k$ and $B$ is over $K$, the same formula applies to the old maps on $k$-coefficients followed by pullback and linear extension on the coefficient vectors. It does not require a base change isomorphism for spaces of lifted sections.

\subsubsection{The positive operator degrees}

\sectionopening{Here we transfer the operators to the incidence variety by clearing denominators in the positive degrees of Section~\ref{sec:grational}.}

To avoid confusion with the base scheme, in this subsubsection denote the positive degree $B$ of Theorem~\ref{aph:labels} by $B_{\rm op}$, and the degree of its further denominator in Corollary~\ref{aph:alglift} by $L_0$. Write $s_X$ for that denominator. Use the data under the hypotheses of Corollary~\ref{apj:use}. In particular the action and realization assumptions of the cited results in Theorem~\ref{apg:state} and Proposition~\ref{aph:couple} are imposed here.

The algebraic entries of $b,s_X,\mathcal A$ can be taken in the homogeneous ring of Theorem~\ref{apj:main}, with the indicated coefficients. The choices in Corollary~\ref{apj:use} take $B_{\rm op},L_0$ in nonnegative degrees since they use positive powers of the embedding degree and the monomial used there to normalize the trivialization. Thus \eqref{eq:gfullold} and \eqref{eq:gtransport} apply with no added parameter factors.

Write a prime on the sections obtained by this transport, using $r$ on algebraic coefficients and using Section~\ref{sec:grational} on the generic fibre. Keep the order of multiplication and distinguish the section $\Phi$ of \eqref{aph:prod} from the coherent class of \eqref{eq:gphism}. Use $C$ now for a measurable set of the action. The degrees on the new variety are
\[
 \begin{array}{c|c}
    \text{sections or linear families}&\text{degree}\\ \hline
       \Phi',\Psi',b' & \widetilde{B_{\rm op}}\\
       E'_C,P'_C      & 2\widetilde{B_{\rm op}}\\
       \Sigma'        & 4\widetilde{B_{\rm op}}\\
       H'             & 6\widetilde{B_{\rm op}}\\
       \mathcal A'    & \widetilde{L_0}+6\widetilde{B_{\rm op}}
 \end{array}
\]
Here $H$ is the invariant family of \eqref{aph:central}. In particular for the realization of Proposition~\ref{aph:couple},
\begin{align}
    \Phi'\Psi'=\Psi'\Phi'&=(b')^2\,1,\qquad
               \Sigma'[E'_C]=(b')^6 d'_C,\label{eq:gthesection}\\
    \mathcal A'_{\rm f}[E'_C]&=s'_X(b')^6 P'_C,\qquad
                [\mathcal A'_{\rm f}(v),P'_C]=0,\label{eq:gthesectiontwo}\\
       P'_C P'_{C'}&=(b')^2 P'_{C\cap C'},\qquad
                     P'_\Omega=(b')^2\,1 .\label{eq:gthesectionthree}
\end{align}
The symbol $d'_C$ here is the original coefficient element of \eqref{aph:symb}. The subscript $\rm f$ denotes formal restriction. The shift relations of \eqref{aph:prod}, \eqref{aph:symb} and Proposition~\ref{aph:couple} hold with the same group elements.

Indeed use \eqref{eq:gsubstitution} on \eqref{aph:symb} and on the algebraic lift of Corollary~\ref{aph:alglift}. For the last line, before transport apply \eqref{aph:both} twice and use the Boolean multiplication of $\bar\epsilon_C$, with the middle factors giving $b^2\,1$. The same formula and the conjugating pair in \eqref{aph:both} give finite additivity on disjoint unions.

Hence $\sum_C\mathcal A'_{\rm f}[E'_C]=s'_X(b')^8\,1$ over a finite measurable partition, and this scalar is generically nonzero: on the ordinary graph both factors are nonzero generically by dominance over $X'$, including over the parameter field by \eqref{eq:gdominc}. Equations \eqref{eq:gexactd} and \eqref{eq:gtransport} give precisely these ordinary algebraic factors.

These are identities of sections and substitutions with the given coefficient actions; a comparison of coherent realizations of the actions, with the bounds required for degree vanishing, is a separate step.

\subsubsection{One finite algebra of sections}\label{sec:gpresentation}

\sectionopening{Here we construct a finitely generated graded algebra containing the sections needed for the comparisons of Section~\ref{sec:grational}.}

Use a free lattice containing $\Gamma_*$, an index for $\mathcal T$ and an additional degree for a very ample line $H$ on $\mathcal P$. Repetitions of lines are harmless. We may add any fixed finite list of further line degrees. Write $L_g$ also for the resulting lines on $\mathcal P$ or on $\mathcal P_K$ when the base is explicit.

We take $H$ in a sufficiently high power of a fixed projective embedding. All sections in positive pure $H$-degrees on both $\mathcal P$ and $\mathcal P_K$ can be taken to be polynomials in the embedding coordinates, with coefficients in the respective ground fields. Indeed the original embedding together with $\sigma$ gives a closed immersion in the product with the parameter projective space by closedness of its graph.

On the generic parameter fibre we thus have a closed immersion over $K$ given by the original coordinates. For either embedding the ideal sheaf in the ambient projective space has vanishing first cohomology in high twists by \cite[Lemma~16.1(4), pp.~42--43]{Coh}. Use a common Veronese beyond both thresholds and retain the monomials in the old embedding coordinates.

Increasing further by multiples preserves this property. We fix the final power after the choice in Section~\ref{sec:gfrobframes} below.

For each lattice basis degree $e$, take generating lists on $\mathcal P$ in degrees $E_0 H\pm e$ with a common sufficiently large $E_0\ge1$, using \cite[Proposition~27.13(7), p.~44]{Prop}. Use as $A_{\rm inc}$ the subalgebra of the direct sum of indexed section spaces on $\mathcal P$ generated by these lists, the embedding coordinates, the finitely many homogeneous generators of $A'$ of Theorem~\ref{thm:gcover}, the $S_\nu^{\rm lin}$, the parameter coordinates $B_\nu$ and the section $\lambda'$ of Section~\ref{sec:grational}.

The map $A'\to A_{\rm inc}$ is injective, being restriction to a dense open of an integral affine followed by descent on its trivialization charts and pullback along the surjective projective bundle map.

For fixed $g$ and all $l\gg0$, $\Gamma(\mathcal P,L_{g+lH})\subseteq A_{\rm inc}$. Indeed products of the signed lists generate the line of degree $g+mH$ where $m=E_0\sum_e|g_e|$. The coherent kernel of the evaluation map from a finite free sheaf has vanishing first cohomology after sufficiently high twist, proving surjectivity for sections in the higher translates by multiplication by pure $H$-sections.

On inverting an embedding coordinate we therefore have all the indexed sections on its open, by \cite[Lemma~18.2(2), pp.~22--23]{Prop}.

Write $A^\circ$ for the homogeneous localization at $B_0$ and all $B_0$-homogenizations of nonzero polynomials in $B_i/B_0$ over $k$. Here $B_i$ always denotes the parameter coordinates of \eqref{eq:gincidence}. Equivalently
\begin{equation}\label{eq:ggenring}
      A^\circ=
      \big((A_{\rm inc}\otimes_k K)/
            (B_i-t_i B_0:1\le i\le s)\big)[1/B_0].
\end{equation}
Indeed use independent indeterminates $t_i$ before taking their field of fractions, invert $B_0$ and eliminate the indeterminates. Passing to the field inverts precisely the indicated additional homogeneous denominators since $B_0$ is already a unit. All these denominators are nonzero by \eqref{eq:gdominc}. This embeds the localization in the indexed sections on $\mathcal P_K$ by restriction, since every nonzero numerator stays nonzero at the generic point.

The parameter degree is retained even though $B_0$ trivializes its line. On this fibre the generation of the signed lists persists. The argument using the evaluation kernel over $K$ and the pure embedding degrees again shows that all sections in sufficiently high translates of a fixed degree are in the new ring, and gives full localization at the embedding coordinates.

\subsection{Uniform scalar bounds in signed degrees}\label{sec:gquant}

\sectionopening{In this subsection, we bound the order needed to recover the formal sections of Section~\ref{sec:gscalar} in terms of the degree $g$.}

Put $P^\circ=\mathcal P_K$, $S^\circ=S_{\mathcal P,K}$, and let $I^\circ$ be the extension to $P^\circ$ of the chosen ideal of the full support on $\mathcal P$. Set $D'=\dim P^\circ=d+2h-2$. We use ordinary powers of $I^\circ$. With the free degrees of Section~\ref{sec:gpresentation} write $\|g\|_1=\sum_e|g_e|$ and set
\[
        J_n(g)=\Gamma(P^\circ,L_g/(I^\circ)^n L_g)
                     \qquad (n\ge1).
\]
The section calculations below work on the whole incidence as well, using its dimension and ground field. We give the generic parameter case to keep track of the absolute Frobenius over $K$.

\begin{theorem}\label{thm:gquant}
There are constants $C_1,C_2,C_3>0$ independent of $g$ with the following properties.
\begin{enumerate}
\item For $v\ge1$ and $n\ge C_1(1+\|g\|_1+v)$ one has
\[
   \im\big(J_n(g)\to J_v(g)\big)=\im\big(U_{S^\circ}(L_g)\to J_v(g)\big).
\]
\item At any single scheme point of $S^\circ$, reduction of an ordinary germ modulo the maximal ideal to the power $\lceil C_2(1+\|g\|_1)\rceil$ is injective. The same assertion holds for scalar formal sections. Their dimension is $\le C_3(1+\|g\|_1)^{D'}$.
\item There is a finite list of sections of $L_{-g}\otimes H^l$ with no common zero on $S^\circ$, where $0<l\le C_2(1+\|g\|_1)$, each taking all the ordinary germs by multiplication into global sections of $H^l$. Both the multipliers and these products belong to $A^\circ$.
\end{enumerate}
\end{theorem}

\subsubsection{A finite collection of Frobenius trivializations}\label{sec:gfrobframes}

\sectionopening{Here we construct a finite collection of local bases for Frobenius on the total space of Section~\ref{sec:ginc} before passing to the generic fibre.}

Let $F$ denote absolute Frobenius. We first choose local bases on the \emph{total} space $\mathcal P$, over the perfect field $k$. On any affine the monomials in the algebra generators with individual exponents below $p$ generate the coordinate algebra over its $p$th powers. Thus $F_*\OO$ is coherent. At a closed point of $S_{\mathcal P}$ choose regular parameters $y_1,\ldots,y_a$, with
\[
                              a=D'+s .
\]
The classes of $y^\beta$, $0\le\beta_i<p$, are a basis of $F_*\OO$ over the local ring. Indeed modulo the maximal ideal of the module one has the local ring modulo $(y_i^p)_i$ with Frobenius scalars, and these monomials form a basis by completion and perfection. Nakayama gives generation. A relation on the monomials with $p$th power coefficients would give one in the completed power series ring, where independence follows by separating exponents modulo $p$.

Hence there is a basis on an open neighbourhood, by coherence. Take finitely many nonvanishing opens of forms in the original embedding, refining these neighbourhoods and covering the support. It suffices to cover the closed points since the complement of the opens in the support is closed.

Choose the final high multiple $H$ of Section~\ref{sec:gpresentation} so that on each of the chosen opens a power $t$ of its defining form has degree $H$ and clears the local basis vectors and their dual maps. More precisely, multiplication by $t$ on the local dual maps gives global homomorphisms
$\theta_i:F_*\OO\to H$, and multiplication by $t^p$ on the local monomials gives sections $V_i$ of $H^p$. This uses \cite[Lemma~18.2(2), pp.~22--23]{Prop} for the coherent dual and the structure sheaf and then further powers. In the following formula $\theta_i(f)$ is applied with the Frobenius module structure, so $\theta_i(c^p f)=c\theta_i(f)$. We have
\begin{equation}\label{eq:gframep}
                        \sum_i V_i\theta_i(f)^p=t^{2p} f .
\end{equation}
Indeed after dividing by the indicated powers of $t$ this is expansion in the basis on its open, and the equality extends by integrality. The finitely many $t$ have no common zero on the total support.

These formulas restrict to $P^\circ$ by localization. For example in a localized Frobenius module $f/c$ in the underlying localized ring can be written $(1/c)\cdot(c^{p-1}f)$ with the module action. The rank used here is $p^{D'+s}$. The parameter variables contribute to that rank even on passing to the generic parameter fibre.

For each trivialization and every $q=p^v$, $v\ge0$, construct
\begin{equation}\label{eq:gframeq}
 \theta_{\beta,q}:F_*^v\OO\to H^2,\qquad
 V_{\beta,q}\in H^0(H^{2q}),\qquad
 \sum_\beta V_{\beta,q}\,\theta_{\beta,q}(f)^q=t^{4q} f .
\end{equation}
For $q=1$ take multiplication by $t^2$ and coefficient $t^2$. Given this system for $q$, use at $pq$ the maps
\[
    f\longmapsto(\theta_i\otimes H)
                    \big(t^{p-2}\theta_{\beta,q}(f)\big)
\]
and coefficients $t^{(p-2)q} V_{\beta,q} V_i^q$. Here $\theta_i\otimes H$ has source $F_*H^p$ by the local tensor identification with $F_*\OO\otimes H$. In line bundle trivializations the inner sum from \eqref{eq:gframep} before raising to $q$ introduces $t^{2p+p-2}$ times $\theta_{\beta,q}(f)$. Hence the exponent of $t$ is $(p-2)q+(3p-2)q+4q=4pq$, and \eqref{eq:gframeq} follows by induction.

Tensor the maps in \eqref{eq:gframeq} by $H$ to project from $F_*^v H^q$ to $H^3$. The identity there holds also with $f$ a section of $H^q$ and these twisted maps, by computation in trivializations. Take $\rho_0\ge1$ bounding the number of generators of $I^\circ$ on a finite affine cover. For $u\ge1$ the projections take
\begin{equation}\label{eq:gframeorder}
     (I^\circ)^{n(q,u)} H^q\quad\text{into}\quad (I^\circ)^u H^3,
       \qquad n(q,u)=q(u-1)+\rho_0(q-1)+1 .
\end{equation}
Indeed a generator monomial of this length contains $u$ groups of $q$ equal factors, by division with remainders less than $q$. These groups pass through the projections as $u$ factors. Thus the projections on the indicated quotients are well defined as additive sheaf maps.

\subsubsection{An order bound in a very ample degree}

\sectionopening{Here we bound the order of vanishing at one point of a nonzero section of a power of the very ample line in Section~\ref{sec:gpresentation}.}

There is an integer $C_0>0$ with
\[
        \operatorname{ord}_x f<C_0(1+n)\qquad
           (0\ne f\in\Gamma(P^\circ,H^n),\ n\ge0,\ x\in P^\circ),
\]
where $x$ may be a nonclosed scheme point and $\operatorname{ord}_xf=\max\{j:f\in\mathfrak m_x^j\}$ for the maximal ideal $\mathfrak m_x$ of the local ring at $x$, in any line bundle trivialization.

To verify the order bound it suffices to use closed points. In an affine trivialization, membership in $\mathfrak p^j\OO_{\mathfrak p}$ holds after inverting some $s\notin\mathfrak p$. Choose a closed point of $D(s)\cap V(\mathfrak p)$. There $\operatorname{ord}f\ge j$, since its maximal ideal contains $\mathfrak p$. This persists at a point above it over an algebraic closure of $K$, where the section remains nonzero on the integral base change by Theorem~\ref{thm:gscalar} and its proof.

The closed-point existence here uses the Nullstellensatz \cite[Theorem~34.1, p.~68]{ComAlg32} and the finite type hypothesis. We may therefore work over an algebraically closed field with the standard homogeneous coordinate domain $R$ of the embedded geometric fibre. At positive degrees the sections are exactly the homogeneous coordinates in $R$ by the choice of $H$ and the affine equalizer for base change. At degree zero global functions are constants by properness and integrality over that field.

For $a\ge0$ write $h_R(a)=\dim R_a$, and put $h_R(a)=0$ for $a<0$. The ring is finite over a polynomial ring on $D'+1$ independent linear forms. Indeed if the degree-one generators are dependent algebraically, use a nonzero homogeneous relation and an invertible linear change over the infinite field to make the last variable occur with nonzero pure coefficient of the full degree.

That generator is integral over the others. Repeat on their algebra until there are no relations. The number left equals the transcendence degree $D'+1$ by finiteness, computed using an affine coordinate chart and one homogeneous unit. Thus $h_R(a)=O((1+a)^{D'})$. Modulo the first normalizing variable the ring is finite over the remaining $D'$ variables. By injectivity of multiplication by the first one we have for a constant $C$
\[
          h_R(a)-h_R(a-1)\le C(1+a)^{D'-1}\qquad (a\ge0),
\]
since $D'\ge1$.

At a closed point of the geometric fibre let $\mathfrak m$ be the maximal ideal in the local ring. Apply the same linear normalization argument to the graded ring associated to its $\mathfrak m$-adic filtration, generated in degree one over its residue field. The elimination needs no domain assumption on this ring, since a monic relation still yields finiteness.

The number of polynomial variables left is $\ge D'$. To see this, lift the linear forms to the maximal ideal. Modulo the forms the associated graded ring vanishes in high degrees, so the lifted ideal contains a power of the maximal ideal by Nakayama on the quotient. Its radical is the maximal ideal of height $D'$ by \cite[Lemmas~116.1 and 116.3, pp.~276--277]{ComAlg32}.

The bound on the number of lifts follows from \cite[Lemma~60.12(1), pp.~143--144]{ComAlg32}. Counting monomials of degree $<j$ in the polynomial subring gives $\dim\OO/\mathfrak m^j\ge\binom{D'+j-1}{D'}$ for the local ring $\OO$.

The degree $j-1$ polynomials surject onto that jet for $j\ge1$ using a nonvanishing coordinate for the trivialization. Indeed the centred affine coordinates generate the maximal ideal, and successive subtraction of their monomials through degree $j-1$ gives a representative. A nonzero section of degree $n$ with order $\ge j$ kills in this map all its multiples in degree $j-1$. Hence
\[
       \binom{D'+j-1}{D'}
       \le h_R(j-1)-h_R(j-1-n)
       \le C n j^{D'-1}.
\]
This proves the order bound for a common $C_0$. We also have the same polynomial upper bound on dimension of the pure embedding degrees over $K$, by base change.

\subsubsection{A common finite order and a covering family of denominators}

\sectionopening{Here we use the comparison of Section~\ref{sec:gscalar} to obtain a common order of approximation and finitely many denominators along the support.}

\begin{proof}[Proof of Theorem~\ref{thm:gquant}]
By Theorem~\ref{thm:gscalar} and Corollary~\ref{cor:gscalarclear} in degree $3H$, choose finitely many sections $b_j$ of one common $H^B$, $B>0$, whose nonvanishing opens cover $S^\circ$, each multiplying all ordinary germs of $H^3$ into global sections of $H^{B+3}$ (take a finite subcover, then common powers). Fix integers
\[
                 r\ge C_0(2B+12),\qquad u\ge r
\]
with the image of $J_u(3H)$ at order $r$ already equal to the stable image. Such a $u$ exists by finite dimensionality and the argument in Section~\ref{sec:gscalar}. The stable image consists of ordinary germs restricted to this order.

Now take $g$ arbitrary. Set $m=E_0\|g\|_1$, and let the $c_\nu$ be the products of the signed lists generating $H^m\otimes L_{-g}$, with the empty product when $g=0$. For a $p$-power $q\ge\max(1,m)$ and $x\in J_{n(q,u)}(g)$ use any of the Frobenius trivializations of Section~\ref{sec:gfrobframes}. Project
\[
                               c_\nu\, t^{q-m} x
\]
by the twisted maps of \eqref{eq:gframeq}. This gives sections $y_\beta\in J_u(3H)$ by \eqref{eq:gframeorder}. Choose global sections $z_\beta$ of $H^{B+3}$ equal to $b_j y_\beta$ at order $r$, by the choice of $u$ and the multiplier property. For every triple $\lambda=(t,b_j,c_\nu)$ put
\begin{equation}\label{eq:gfractions}
      A_\lambda=\sum_\beta V_{\beta,q}z_\beta^q,\qquad
      D_\lambda=c_\nu t^{5q-m} b_j^q,\qquad l=(B+5)q.
\end{equation}
Thus $A_\lambda\in\Gamma(P^\circ,H^l)$, $D_\lambda\in\Gamma(P^\circ,H^l\otimes L_{-g})$, and the $D_\lambda$ have no common zero on $S^\circ$. Both lists are in $A^\circ$ by the pure embedding degrees and the signed lists of Section~\ref{sec:gpresentation}.

These choices give
\begin{equation}\label{eq:gfracjet}
                   A_\lambda=D_\lambda x
                        \pmod{(I^\circ)^{qr}} .
\end{equation}
In fact $n(q,u)=qu+(\rho_0-1)(q-1)\ge qr$. Apply the twisted identity of \eqref{eq:gframeq} to a local representative. The discrepancies at order $r$ after multiplication by $b_j$ vanish at order $qr$ on taking $q$th powers. The factor $t^{4q}$ in the identity combines with $t^{q-m}$ from $c_\nu t^{q-m}x$.

By \eqref{eq:gfracjet}, for any two triples $\lambda,\lambda'$ and every $x\in S^\circ$,
\[
   \operatorname{ord}_x(A_\lambda D_{\lambda'}-A_{\lambda'}D_\lambda)\ge qr .
\]
Multiply by any nonzero product from the opposite signed lists in $H^m\otimes L_g$. The result is a global section of $H^{2l+m}$ and
\[
                  C_0(1+2l+m)\le C_0 q(2B+12)\le qr .
\]
The support is nonempty, so the preceding order bound gives zero. Cancel the extra multiplier in the rational line. The ratios for the nonzero denominators agree and give an ordinary germ along $S^\circ$, with reduction equal to $x$ through order $qr$ by \eqref{eq:gfracjet}. Every ordinary germ restricts to all thickenings. Choosing the first $p$-power $q\ge\max(1,m,v)$ therefore proves equality of the two images at order $v$ for every source order
\[
                       n\ge p(u+\rho_0)(1+E_0\|g\|_1+v).
\]
This proves the first assertion.

For an ordinary germ $x$ use the first $p$-power $q_0\ge\max(1,m)$ and apply the projections on its domain. Now the $y_\beta$ are ordinary germs and $b_j y_\beta$ have exact global representatives. Consequently \eqref{eq:gfractions} gives $D_\lambda x=A_\lambda$ in the rational line, simultaneously for all $x$ with the same denominator list. Here
\[
                    l=(B+5)q_0\le p(B+5)(1+E_0\|g\|_1).
\]
At a specified support point use a denominator nonzero there. If the germ vanishes modulo the maximal ideal to the power $C_0(1+l)$, its product with that denominator is zero by the order bound. Multiplication by one such denominator also embeds the entire space into $H^0(P^\circ,H^l)$, proving the dimension estimate. Increasing the constants once gives the stated bounds. For scalar formal sections use Theorem~\ref{thm:gscalar}.
\end{proof}

With coefficients in a constant vector space the finite-order assertions follow by tensoring over the ground field. For the formal assertion, in each fixed degree the scalar stable images are eventually isomorphic to the ordinary germ space by the injectivity just proved. Their tensor products therefore compute the limit also for an infinite-dimensional constant vector space.

Detection at one point here applies to compatible sections. The first assertion about arbitrary truncated sections uses the entire thickening.

\subsection{A graded algebra for the coefficient actions}\label{sec:gwbase}

\sectionopening{In this subsection, we construct a graded algebra of words in the operators of Section~\ref{sec:glifted} with coefficients in the section algebra.}

We return to the total incidence $\mathcal P$ of \eqref{eq:gincidence} over $k$. In the following calculation put
\[
 P=\mathcal P,\quad Z_P=S_{\mathcal P},\quad a=\dim P=D'+s,\quad
 A=A_{\rm inc},\qquad P_*=\sigma^{-1}(o_*).
\]
Give $P_*$ its scheme structure. Write $G_P$ for the free group of degrees of Section~\ref{sec:gpresentation}. In particular $H$ denotes the very ample degree there. Write $r=p^e$ for a variable power, independent of the fixed residue size in the gallery construction.

In the construction by words of \textit{constantterm} \cite{GLN}, one takes fractions with a fixed denominator while the central homogeneous coordinates act through their $r$th powers. Two issues arise: the large algebra must have cohomology and local properties that allow restriction to $P_*$ and then to $D$, and its elements must act on the coefficient objects used to measure these restrictions. We prove the first set of properties here and in Section~\ref{sec:gwkoszul}. In particular a denominator that vanishes along $D$ will never be inverted as a local function on $D$.

\subsubsection{The charts and the ray of the very ample line}

\sectionopening{Here we describe the homogeneous localizations of the algebra of Section~\ref{sec:gpresentation} and the modules obtained by twisting by multiples of $H$.}

For a graded $A$-module $M$ put $M(g)_j=M_{g+j}$. Use the standard affine opens of the $H$-embedding, with coordinates $x$. By Section~\ref{sec:gpresentation} the full graded ring on each is $A[1/x]$ with all its degrees. It is locally a Laurent polynomial algebra over the degree-zero ring. Indeed we may refine by inverting homogeneous sections that, together with $x$, provide units in all basis degrees.

The generating systems of Section~\ref{sec:gpresentation} do this at every point. Division by monomials in a choice of those units then proves the assertion. In particular
\[
                 \widetilde{M(g)}=\widetilde M\otimes L_g,
\]
where the tilde uses degree zero after localization. This operation is exact. We can detect equality of graded modules or maps \emph{on the opens} by the degree-zero calculation in all twists. Equivalently we can use the full graded charts. These assertions work for arbitrary $M$.

A grade $g$ is \emph{good} for $M$ if the augmented complex
\begin{equation}\label{eq:gwgood}
  0\to M_g\to\bigoplus_i M[1/x_i]_g\to
                  \bigoplus_{i<j}M[1/(x_ix_j)]_g\to\cdots
\end{equation}
is exact for the alternating restrictions, i.e.\ $H^0(P,\widetilde{M(g)})=M_g$ and $H^i(P,\widetilde{M(g)})=0$ for $i>0$. We compute cohomology by these affine complexes throughout. Principal refinements preserve it, since on each affine intersection the augmented covering complex becomes contractible after inverting any covering element (insert its index), and these elements generate the unit ideal.

The two orders of the double complex prove the comparison, also for infinite modules. The same proof applies on the full graded charts and then in each degree. One can in particular replace the coordinates by any generating list of $H$. For an open on which a form $t$ of degree $mH-g$ generates its line we can use it as a homogeneous unit. If a list of such forms generates everywhere, for each coordinate $x_i$ some identity
\begin{equation}\label{eq:gwaxis}
                      x_i^N=\sum_j u_j t_j,\qquad
                        u_j\in A_{(N-m)H+g}
\end{equation}
holds. This follows by clearing on the affine chart, or directly by high vanishing for the kernel of the evaluation of the $t_j$ after twisting. Such lists exist in every fixed translate for $m\gg0$. These identities remain valid after quotient by any homogeneous ideal.

Choose $a+1$ linear forms $x_0,\ldots,x_a$ in the $H$-coordinates over which the embedding ring is finite, by the normalization argument of Section~\ref{sec:gquant}. Use these as our coordinates in \eqref{eq:gwgood}. They generate $H$, since modulo them the embedding ring has zero components in all sufficiently high degrees. Write $T_0=k[x_0,\ldots,x_a]$, with the ordinary integer grading.

The embedding ring equals $\bigoplus_{n\in\Z}A_{nH}$. This follows in positive degrees from Section~\ref{sec:gpresentation}, in degree zero by projectivity and integrality. A nonzero negative-degree section would, after taking a sufficiently high power, embed a space of opposite-degree sections of dimension greater than one into $k$ by multiplication, since $a>0$.

For each $v\in G_P$ the module
\begin{equation}\label{eq:gwfinite}
                         \bigoplus_{n\in\Z}A_{v+nH}
\end{equation}
is finite torsion-free over $T_0$. To see finiteness, use a finite homogeneous generating set of $A$ over $k$. Among the monomials whose degrees belong to $v+\Z H$ there are only finitely many minimal exponent vectors under coordinatewise order. Indeed every sequence in $\Z_{\ge0}$ has a nondecreasing subsequence; extract successively for the finitely many coordinates.

Dividing by a minimal monomial leaves one of degree in $\Z H$. This gives finiteness, and torsion-freeness follows from the inclusion in the indexed rational lines, a domain after choosing multiplicative trivializations.

\subsubsection{Uniformity for ordinary sections}\label{sec:gwtwist}

\sectionopening{Here we establish uniform cohomology estimates for the twists $r(g+nH)+\beta$ on the incidence variety of Section~\ref{sec:ginc}.}

Write $E(g)=E\otimes L_g$ for a coherent sheaf $E$ on $P$. First, for fixed $E,g,\beta$ there is a common $n_0$ such that for \emph{all} $n\ge n_0$ and integers $r\ge1$,
\begin{align}
    H^i(P,E(r(g+nH)+\beta))&=0\quad(i>0),\label{eq:gwpos}\\
    A_{r(g+nH)+\beta}&=H^0(P,L_{r(g+nH)+\beta}). \label{eq:gwfill}
\end{align}
Choose $n_1$ so that $U=g+n_1H$ has an embedding system from $A$. Indeed take a generating system one step earlier, multiply by embedding coordinates, and use the graph of the morphism given by that generating system followed by the Segre embedding. For $r\gg0$, $H^i(P,E(\beta-jH+rU))=0$ for $i>0$ and $0\le j\le a$ by \cite[Lemma~16.1(4), pp.~42--43]{Coh} for this embedding.

Propagate to $E(\beta+rU+lH)$ for all $l>0$ by the Koszul complex on the $a+1$ forms $x_i$. It is locally split since they generate the line. The exact resolution of the next twist by the previous $a+1$ twists gives the vanishing by successive cohomology sequences. For finitely many smaller $r$ use high vanishing in $H$. This proves \eqref{eq:gwpos} and also gives uniform propagation in the additional $H$-twists for large $r$ with this same $U$.

For \eqref{eq:gwfill} choose $m\ge0$ such that $\beta+mH$ has a generating list from $A$. In degree $rU$ all sections are polynomials in the embedding system of $U$ for $r$ large by high vanishing for the projective ideal. Use vanishing of first cohomology for the evaluation kernel of the list twisted by $rU$ to obtain all sections in $rU+\beta+mH$ in the ring.

For the kernel of the evaluation of the $x_i$ use the propagation just proved, starting at $rU+\beta+mH$. Thus multiplication by these coordinates fills all further $H$-degrees. Now $r(n-n_1)-m\ge0$ for $n>n_1$ and $r\ge m$. For the finitely many omitted values of $r$ use Section~\ref{sec:gpresentation}.

Second, with $c=\dim\operatorname{Supp} E$ for $E\ne0$,
\begin{equation}\label{eq:gwsize}
                    \dim_k H^i(P,E(g))\ll_E (1+\|g\|_1)^c.
\end{equation}
The fixed finite list of basis lines is understood. Express each as a difference of two very ample lines. In each of the resulting very ample systems take a section that acts injectively on $E$. On a finite affine trivializing cover take prime filtrations by successively adjoining a cyclic submodule whose nonzero generator has maximal annihilator among nonzero elements of the remaining quotient.

Such an annihilator is prime, by applying maximality after multiplication by one factor of a product. The filtration is finite by noetherianity. Avoid the finitely many vanishing conditions at its primes, possible over $k$, and also avoid vanishing at the generic points of the components of the support. This proves injectivity, and the cokernel has support of dimension $<c$.

Moving in either direction by one such twist changes the cohomology dimension by at most a sum of two cohomology dimensions of the corresponding twisted cokernel. Induction on $c$ and summation along $O(1+\|g\|_1)$ such moves give \eqref{eq:gwsize}. In dimension zero use the finite length bound. The same proof applies to coherent sheaves on any projective scheme over $k$ with finitely many given lines.

Third, if $U$ is ample, then for fixed $\beta$
\begin{equation}\label{eq:gwneg}
                    \dim_k H^i(P,L_{\beta-rU})=O(r^{a-1})
                            \qquad(0\le i<a,\ r\ge1).
\end{equation}
Taking a very ample multiple and separating the finitely many residues reduces to very ample $U$. Use the normalization by $a+1$ linear forms as above for the new embedding. It gives a finite surjective map $P\to\mathbb P^a$ pulling the hyperplane line back to $U$. Indeed the embedding ring is finite over the subring on the forms. Taking degree-zero localizations proves finiteness on charts, and independence of the forms gives dominance.

The direct image of $L_\beta$ is coherent torsion-free by finiteness, dominance and integrality. Embed it into a sum of copies of $\OO(b)$ by taking a generic basis from global generators of its dual twisted sufficiently high. The map has zero kernel by torsion-freeness, and the cokernel has support of dimension $\le a-1$. For $r>b$, $H^i(\mathbb P^a,\OO(b-r))=0$ for $i<a$.

Indeed the coordinate complex splits by Laurent monomials. For a nonempty proper set of negative exponents insertion of an index outside this set contracts the corresponding complex, and a full set can contribute only in degree $a$. A monomial with no negative exponents contributes just its polynomial section. Apply \eqref{eq:gwsize} to the cokernel and the cohomology sequence.

The direct image computes the same groups, since the chart preimages and their intersections are affine. This proves \eqref{eq:gwneg}.

\subsubsection{Fractions of words}\label{sec:gwfrac}

\sectionopening{Here we use the operators of Section~\ref{sec:glifted} to define fractions of words with a common denominator over the Frobenius powers.}

Write
\[
       B=\widetilde{B_{\rm op}},\qquad L=\widetilde{L_0},\qquad
       g_*=2B,\qquad \delta=L+6B,\qquad c_*=s'_X(b')^8\in A_{g_*+\delta}.
\]
By \eqref{eq:gthesectiontwo}--\eqref{eq:gthesectionthree} this is a nonzero form. Take for $V$ the coordinate space of Theorem~\ref{aph:labels}, and choose a $k$-basis. Use basis elements as letters of degree $\delta$. The free associative algebra over $A$ is $\bigoplus_w Aw$, over finite ordered words $w$ including the empty word. Write $\mathsf L$ for the $A$-linear inclusion of $A\otimes_k V$ by words of length one.

Form a graded algebra $W$ by taking, in degree $g$, fractions
\begin{equation}\label{eq:gwfrac}
       \frac{(F_r)_r}{c},\qquad 0\ne c\in A_\beta,\qquad
       F_r=\sum_{|w|\le m}a_{r,w}w,\qquad
             a_{r,w}\in A_{rg+\beta-|w|\delta}.
\end{equation}
Here $r=p^e$ with $e\ge0$, and $m$ and $c$ are fixed for the fraction. Each sum is finite but the words that occur may depend on $r$. Identify $(F_r)_r/c$ and $(F'_r)_r/c'$ when $c'F_r=cF'_r$ for all $r\gg0$. Use a common denominator for addition and concatenate words in products, multiplying the denominators. These operations give a ring by the corresponding identities at each $r$, and $(F_r)_r/c=0$ if and only if $F_r=0$ for all $r\gg0$, by the domain property of $A$. Take the direct sum of the degrees. The central graded map
\[
                        A\longrightarrow W,\qquad
                          x\longmapsto (x^r)_r/1
\]
defines its $A$-algebra and $k$-algebra structures. In particular a fixed form $x$ acts centrally on fractions by $F_r\mapsto x^rF_r$, while expanding \eqref{eq:gwfrac} to the larger denominator $zc$ replaces $F_r$ by $zF_r$.

\begin{proposition}\label{prop:gwfrac}
For $W$ all grades $nH$, $n\ge1$, are good. For fixed $g$, the grades $g+nH$ with $n\gg0$ are good as well. For each prescribed finite number of steps there is a graded resolution on the opens with terms direct sums of copies of $A$ at one shift per step.
\end{proposition}
\begin{proof}
First compute \eqref{eq:gwgood} on the $H$-ray using $T_0$. In each fixed denominator and word bound the fractions on that ray form a graded $T_0$-module. Increasing the bound and multiplying the denominator and all numerators by a common homogeneous element gives a directed union. For the finitely many translates $v=\beta-j\delta$, $0\le j\le m$, choose homogeneous generic bases from generators of the modules \eqref{eq:gwfinite} over $T_0$.

Each basis spans a free graded submodule containing a common nonzero homogeneous $z\in T_0$ times the whole corresponding module. Indeed clear denominators for the finite lists of generators in the generic bases. The annihilator of a homogeneous class in the quotient is homogeneous, so one can keep a nonzero homogeneous component of a clearing factor and take products.

Consequently the inclusion from denominator $c$ to $zc$ factors, as a map of modules on the ray, through a finite sum of systems with grade $n$ of the form
\begin{equation}\label{eq:gwrows}
             \prod_{e\ge0}\big((T_0)_{rn-d_0}\big)^{(I)}
                   \ \Big/\ \bigoplus_{e\ge0}\big((T_0)_{rn-d_0}\big)^{(I)} .
\end{equation}
Here $I$ is the set of words of a given length, parentheses on the superscript denote finite support, and $d_0$ is the integer degree of a basis element minus $\deg_{T_0}z$. Indeed the first map expands $z a_{r,w}$ in the bases and the second restores those basis vectors over denominator $zc$. Both commute with the action by $r$th powers.

Discard the finitely many indices $r\le |d_0|$. Sort the remaining monomials by writing their exponents as $r\alpha+\nu$, $0\le\nu_i<r$. Then
\[
                  j=\frac{|\nu|+d_0}{r}\in\{0,\ldots,a+1\},
                           \qquad |\alpha|=n-j .
\]
For each $j$, the possible residue vectors $\nu$ depend only on $r,d_0,j$. Taking $r$th roots of the scalar coefficients, possible and unique over $k$, identifies the summand with $T_0(-j)$ tensored over $k$ with a fixed vector space. Indeed, for each $r$, the vector space has basis indexed by the residue vectors and $I$, and we take the product of these spaces over $r$ modulo the direct sum.

This commutes with tensor by $(T_0)_{n-j}$ since that space is finite dimensional. The map is $T_0$-linear since a monomial multiplier adds a multiple of $r$ to each exponent and the scalar action also uses the $r$th power.

For $n\ge1$ we have $n-j\ge-a$. By the monomial calculation on $\mathbb P^a$, the augmented complex in that degree is exact, including at the polynomial term. Thus the map between the two stages induces zero on all augmented cohomology there. The finite localization complexes and cohomology commute with the directed union, by exactness of directed limits.

If $M$ has good grades $nH$ for $n\ge b$, multiplication by the $x_i$ gives a surjection
\[
                            M_{nH}^{\,a+1}\to M_{(n+1)H}
                                \qquad(n\ge b+a).
\]
Indeed the Koszul resolution of the last twist on the opens is split locally. Its terms are in the good range, so its complex of sections is exact, by the two orders of its finite double complex with the chart cover. Choose such an $n$ and send a free module, on a basis in degree $nH$, to $M$. It surjects on all later ray grades and on the opens. For the latter, on $x_i\ne0$ a degree-zero section is a fraction from a ray grade which one can take arbitrarily high.

Exactness in the other local degrees follows using the Laurent refinements. The free source has good ray grades eventually by the ordinary calculation, also for an arbitrary basis by direct sums. The augmented complexes therefore give the same property for the graded kernel by exactness term by term in sufficiently high ray grades. Repeat for this kernel to get any fixed number of free steps, starting with $M=W$.

To obtain vanishing of positive cohomology in a fixed translate, resolve $L_g$ on $P$ by sums of twists of $H$ through more than $a$ steps by successive high generation. Each step splits locally since the preceding quotient is locally free, starting with $L_g$. Tensor by $\widetilde W$ and twist by $nH$. The ray calculation gives $H^i=0$ for $i>0$ on the free terms for $n\gg0$. Successive cohomology sequences and the bound $a$ on the chart complex give the required vanishing.

For comparison at the unlocalized term use the following quantifier in the proof of \eqref{eq:gwfill}. Once $g+n_1H$ has an embedding system in $A$, for every $n>n_1$ and every fixed $\beta$ the equality holds for \emph{sufficiently large} $r$. Here $n_1$ is independent of $\beta$ because the proof with $r\ge m$ allows the lower bound on $r$ to depend on $\beta$.

Take a section in twist $g+nH$ written on the charts as fractions in $W$ divided by central powers $x_i^{N_i}$. On the finite cover choose a common denominator $c$ in \eqref{eq:gwfrac} and common word bound. Agreement on overlaps implies, for $r\gg0$, equality of the coefficients with central chart denominators $x_i^{rN_i}$ on each overlap. Indeed after clearing a further central chart power one has eventual equality of polynomials, and $A$ is a domain. Thus for each word of length $j$ these coefficients glue on $P$ as sections of degree
\[
                           r(g+nH)+\beta-j\delta .
\]
There are only finitely many shifts $\beta-j\delta$, even if the words change with $r$. Hence for all large $r$ they give numerators in $A$ by the stated quantifier. Only finitely many words occur for each such $r$ by finiteness of the cover. Setting the omitted components equal to zero gives the required element of $W_{g+nH}$. Injectivity holds by torsion-freeness for the central coordinates.
\end{proof}

\subsection{Restriction of the word algebra}\label{sec:gwkoszul}

\sectionopening{In this subsection, we study the restriction of the algebra $W$ of Section~\ref{sec:gwfrac} to the distinguished fibre $P_*$.}

With central multiplication put
\[
                   W_*=W/(B_1,\ldots,B_s)W .
\]
The equations are those of the whole scheme fibre $P_*$, including any part off the smooth support.

\subsubsection{The parameter resolution}

\sectionopening{Here we use the regular sequence of Section~\ref{sec:ginc} to construct a Koszul resolution of $W_*$ on the standard affine opens.}

\begin{proposition}\label{prop:gwkoszul}
The Koszul complex on $B_1,\ldots,B_s$ with coefficients in $W$ resolves $W_*$ on the opens. At points of $P_*$ each successive parameter acts injectively on the quotient by the preceding ones. Moreover, for each fixed $g$, $H^i(P,\widetilde{W_*}(g+nH))=0$ for $i>0$ and $n\gg0$.
\end{proposition}
\begin{proof}
Fix an initial segment $f_1,\ldots,f_l$ of the parameters with $l\ge1$. At a point of $P_*$ it is a regular sequence on the full graded chart, in the sense of vanishing of positive Koszul homology there locally. Indeed divide by the unit $B_0$, apply the regularity calculation of Section~\ref{sec:ginc}, and use the Laurent refinement. The ordinary Koszul homology over $A$ is finite graded, so some homogeneous $t\in A$ nonvanishing at this point kills all of its positive parts.

One can clear a common denominator outside the homogeneous prime for the finitely many generators. The prime consists of forms vanishing at the point in each degree, and the Laurent units identify its homogeneous localization with the local chart in all degrees.

We claim that
\begin{equation}\label{eq:gwkill}
          (t^l)^r H_i\big(K(f_1^r,\ldots,f_l^r;A)\big)=0
                          \qquad(i>0,\ r\ge1).
\end{equation}
Take over $A[X_1,\ldots,X_l]$ the tensor product of the two Koszul complexes on $(X_i^r)_i$ and $(X_i-f_i)_i$. Both lists are regular by monic division in successive variables, and the corresponding complexes resolve their quotients by successive mapping cones. Taking homology in the two orders identifies the desired homology with that of the $X_i-f_i$ complex modulo $(X_i^r)_i$.

Filter this last complex by total powers of the variable ideal. There are $l(r-1)+1$ layers, each a sum of ordinary complexes for the $-f_i$. Thus $t$ kills positive homology on each layer. The homology sequences give the claim since $l(r-1)+1\le lr$.

For a homogeneous positive cycle over $W$, take a common denominator and a common length bound for its entries. The cycle equations hold for $r\gg0$, separately at each word, with $f_i$ replaced by $f_i^r$. By \eqref{eq:gwkill} after central multiplication by $t^l$ each such cycle has a primitive over $A$ in those same word positions.

The powered shifts at index $r$ allow us to retain only the prescribed homogeneous components of the primitives. Insert zeros for missing words and omitted indices. We obtain a primitive in $W$ with the original denominator, so positive homology vanishes at the point. Writing $K_j=K(f_1,\ldots,f_j;W)$ locally, the cone sequence gives, up to internal shift,
\[
   H_1(K_l)\twoheadrightarrow\ker\big(f_l:H_0(K_{l-1})\to H_0(K_{l-1})\big),
\]
whence successive injectivity.

Off $P_*$ the full complex contracts locally, giving the resolution on the opens. The final assertion follows from the finite resolution and Proposition~\ref{prop:gwfrac}, by using large $n$ for each of its finitely many shifts.
\end{proof}

\subsubsection{Flatness along the support}

\sectionopening{Here we prove that the algebra of Section~\ref{sec:gwfrac} is flat along the support by comparing successive Frobenius powers.}

\begin{proposition}\label{prop:gwflat}
The sheaf $\widetilde W$ is flat over $P$ at every point of $Z_P$. In particular $\widetilde{W_*}$ is flat over $P_*$ at every point of $D$.
\end{proposition}
\begin{proof}
On the full graded charts above $Z_P$ Frobenius is finite locally free. Finiteness follows from the monomials in finitely many algebra generators over the perfect field. For freeness use the power series argument of Section~\ref{sec:gfrobframes}, now for the smooth Laurent charts. The charts are smooth over a neighbourhood of $Z_P$ by \eqref{eq:gincidence} and the Laurent description. We require a single clearing factor that works through all Frobenius powers.

At a chosen point take the homogeneous prime in $A$ as above. In the module $F_* A$, graded by dividing the old degrees by $p$, select elements $b_i$ from finite homogeneous generators that give a basis at this prime. Indeed the localized module is free, and generators can be chosen to form a basis modulo the maximal ideal. They form a basis there by Nakayama and rank.

The resulting map from the graded free module is injective globally by generic independence. Kill the finite graded cokernel by one homogeneous $z$ outside the prime. Taking the unique coordinates of the multiple by $z$ gives additive maps $\theta_i$ on $A$ such that
\[
            z^p y=\sum_i b_i\theta_i(y)^p,\qquad
                   \theta_i(x^p y)=x\theta_i(y).
\]
Here the left side is written in the underlying ring.

For $r=p^e$ we obtain additive maps with
\begin{equation}\label{eq:gwflat}
             (z^2)^r y=\sum_\nu b_{\nu,r}\theta_{\nu,r}(y)^r,
              \qquad \theta_{\nu,r}(x^r y)=x\theta_{\nu,r}(y).
\end{equation}
First produce an expansion with exponent $d_e$ of $z$, where $d_0=0$ and $d_e=p+p d_{e-1}$. Multiply the first-step formula by $z^{p d_{e-1}}$ and expand $z^{d_{e-1}}\theta_i(y)$ inside each $p$th power by the preceding formula. This composes the maps with the required scalar rule. As $d_e=p+\cdots+p^e\le2r$, apply the result to $z^{2r-d_e}y$.

Let $(f_i)$ be a finite homogeneous tuple over $A$, with the corresponding grading shifts, and take a finite homogeneous matrix of generators $G$ for its syzygies. If $\sum_i f_i^r y_i=0$, the vector $(\theta_{\nu,r}(y_i))_i$ lies in the image of $G$ for each $\nu$. Taking the $r$th powers of these expressions and combining by \eqref{eq:gwflat} gives
\[
                           (z^2)^r y\in \im(G^{[r]}),
\]
where the entries of the matrix are raised separately. Apply this to each word of a relation in $W$ for all $r\gg0$. As in the proof of \eqref{eq:gwkill} take homogeneous components in the resulting preimages. Hence the syzygies from $A$ generate all syzygies in $W$ locally at the prime, since the central multiplier $z^2$ is a unit there.

For an arbitrary tuple in the local ring of $P$ take homogeneous numerators of a common degree over one common denominator, using the affine embedding chart. Localization is exact, and taking degree zero in the Laurent description gives the same assertion for the local module $\widetilde W$.

Thus tensor with this module preserves the inclusion of every finite ideal in the local ring. To see flatness directly, for a submodule of a finite free module project to the last coordinate. Use the assertion for the image ideal and right exactness to reduce an element in the tensor kernel to the submodule on the first coordinates. Induction proves injectivity.

For a submodule of an arbitrary free module restrict a given tensor expression to its finitely many coordinates. Finally for an arbitrary inclusion pull it back under a free surjection onto its target. A tensor in the kernel lifts to this pullback, and its image in the free module comes from a tensor on the kernel of the surjection. Subtract that lift to reduce to the case of a submodule of a free module. This proves flatness at the chosen point. Base change along $P_*\hookrightarrow P$ proves the assertion on $D$.
\end{proof}

\subsubsection{Representatives with prescribed colours}\label{sec:gwlocal}

\sectionopening{Here we construct representatives in the algebra of Section~\ref{sec:gwfrac} for the colour projections on a chosen sheet.}

A piece will mean a closed subset of $Z_P$ with a compatible choice of sheet under specialization. Every irreducible closed subset is such a piece after choosing a sheet at its generic point and specializing it. In particular we can use $D$ with the site choice of Section~\ref{sec:ginc}. Write $I$ for a homogeneous ideal of the full reduced support, and $J$ for a homogeneous ideal defining a closed subscheme carried by a piece.

Coherent ideal sheaves of closed subschemes can be so presented, since high $H$-twists are generated and all sections of those pure degrees belong to $A$. Set
\[
                     J^{[r]}=(f^r:f\in J).
\]

\begin{lemma}\label{lem:gwpiece}
For fixed $J,\beta$, all $r=p^e$ and all $n$ above a fixed threshold, restriction gives an exact sequence
\begin{equation}\label{eq:gwrestrict}
 0\longrightarrow (J^{[r]})_{rnH+\beta}
  \longrightarrow A_{rnH+\beta}
  \longrightarrow H^0\big(V(J^{[r]}),L_{rnH+\beta}\big)
  \longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
Take a graded free resolution of $A/J$ beginning with $A$ and a finite generating list of $J$, with finite free terms ($A$ is noetherian), through at least $a+2$ steps. Pull back on the opens by the $e$-fold Frobenius, raising each matrix entry to the $r$th power and multiplying its degree by $r$. This remains exact up to the last kernel.

On the prescribed support this follows from the local freeness of Frobenius used in Proposition~\ref{prop:gwflat}. Elsewhere the original resolution splits locally, starting with the zero quotient and working back through locally free kernels. After twisting by $rnH+\beta$, the free terms involve finitely many shifts $r(nH-g_i)+\beta$. Choose $n$ as in \eqref{eq:gwpos}--\eqref{eq:gwfill} for all these shifts.

The cokernel of the first matrix on sections computes the sections of the quotient. Indeed in the double complex put $A$ in degree zero and the last free term in degree $-t$ with $t\ge a+2$. Only that quotient and possibly the left kernel occur in the sheaf homology, and the latter can contribute in total degrees $\le a-t\le-2$. Thus it cannot affect degree zero.

Taking chart cohomology first gives just the complex of the indicated graded pieces. Its first image is exactly the stated graded part of the ideal.
\end{proof}

For a measurable set $C$ restrict the coordinate $E'_C$ of Section~\ref{sec:glifted} to the chosen sheet on $V(J^{[r]})$. This only uses a finite order on the original support. Indeed on a finite affine cover take $v$ with $I^v\subseteq J$ as sheaf ideals and let $b$ bound the number of local generators of $I$. Then
\[
                        I^{rv+b(r-1)}\subseteq J^{[r]}
\]
there by division of exponents. The restricted coordinate is an ordinary section with coefficients in $V$, by the compatible stalk description of Section~\ref{aph:formal}. At this fixed order it uses finitely many basis entries, by quasi-compactness. Take $n$ in Lemma~\ref{lem:gwpiece} for $\beta=g_*$ and take any $t\in A_{nH}$. For every $r$ choose
\[
            U_{r,t,C}\in A_{rnH+g_*}\otimes_k V,\qquad
            U_{r,t,C}|_{V(J^{[r]})}=t^r E'_C|_{V(J^{[r]})}.
\]
Form the word element and its local value
\begin{equation}\label{eq:gwcolour}
        z_{t,C}=\frac{(\mathsf L(U_{r,t,C}))_r}{c_*}\in W_{nH},
       \qquad
        \psi_{J,C}=\frac{z_{t,C}}{t}\pmod{J\widetilde W}
                              \quad(t\ne0).
\end{equation}
The second quotient is on the indicated chart with the central action. The first is in the algebra \eqref{eq:gwfrac} and uses $g_*+\delta=\deg c_*$. This distinction is essential even on $D$.

\begin{proposition}\label{prop:gwcolour}
Formula \eqref{eq:gwcolour} gives well-defined sections of $\widetilde W/J\widetilde W$ on all of $V(J)$. The sections are compatible with further restrictions in the same sheets. They give lifted formal sections $\psi_C$ with coefficients in $\widetilde W$ in degree zero. They are additive on disjoint sets and obey $S_\gamma\psi_{\gamma C}=\psi_C$. On $D$ one can equally take the image in $\widetilde{W_*}$ modulo the ideal of $D$ there.
\end{proposition}
\begin{proof}
For two choices with degrees $nH,n'H$, the entries of
\[
                       (t')^r U_{r,t,C}-t^r U_{r,t',C}
\]
lie in $J^{[r]}$ by \eqref{eq:gwrestrict} at $n+n'$. Express them in the $r$th powers of one finite homogeneous generating list of $J$, taking components of the required degrees. Passing to the words of length one with denominator $c_*$ expresses the cross difference of the $z$'s in $JW$ by central multiplication, since the shifts of the coefficients are $r$ times the generator degrees.

Hence the local values glue and are independent of the choices. If the second closed subscheme is contained in the first, with the same sheet on it, apply this proof to the second ideal. Inclusion as sheaf ideals suffices since the two restrictions agree on its Frobenius pullback. We may always choose the two degrees large enough for both subschemes. This also proves independence from the presenting ideals.

On a closed subset where the sheet is changed by $\gamma$, the same argument applies with the colour changed by $\gamma$, by the shift identity of $E'_C$. Additivity follows using sums of lifts. The image on $D$ factors through the parameter quotient since $B_1,\ldots,B_s$ vanish there.

We justify the formal assertion also when a sheet trivialization on a neighbourhood of a point fails to extend over the whole union of components through it. Use the irreducible components of $Z_P$ separately. For each choose a sheet and construct \eqref{eq:gwcolour} modulo every power of its ideal. On the intersection of two components the relative change between the two chosen sheets is locally constant.

In fact it is constant on comparable points, hence constant on each irreducible component of the intersection and equal on components that meet. Each resulting clopen is closed in $P$. On that closed set the two sections, with the indicated change of colour, agree to all orders by the restriction just proved. For this, given an order on the smaller closed set take the two component orders sufficiently high for containment of the defining ideals. The same applies on restriction to an open where the two sheets match.

For more than two components we glue as follows. Work in a small affine open in the smooth locus with a sheet trivialization as in Section~\ref{aph:formal}. Use the flat module $M$ of $\widetilde W$ there, with flatness given by the proof of Proposition~\ref{prop:gwflat} at every smooth point. For ideals $J_i$ of the finitely many components the map
\begin{equation}\label{eq:gwglue}
           \varprojlim_n M/(\bigcap_i J_i)^n M
                \ \longrightarrow\ \prod_i\varprojlim_n M/J_i^n M
\end{equation}
is injective with image the tuples agreeing to all orders on the pairwise intersections. For two ideals $U,V$ use
\[
 0\to R/(U^n\cap V^n)\to R/U^n\oplus R/V^n
              \to R/(U^n+V^n)\to0
\]
over the affine ring $R$ and tensor with $M$. The sums $U^n+V^n$ are cofinal with the powers of $U+V$ by the binomial formula, and the intersections $U^n\cap V^n$ with the powers of $U\cap V$: for fixed $b$ the graded ideal $\bigoplus_n (U^b\cap V^n)t^n$ of $R[Vt]$ is finite, so for $n$ sufficiently large
\[
   U^n\cap V^n\subseteq U^b\cap V^n\subseteq U^b V^b\subseteq(U\cap V)^b .
\]
Also $(U\cap V)^n\subseteq U^n\cap V^n$. At each $n$ we obtain a unique element in the left term from an agreeing pair and these elements are compatible. For the induction step compare the already glued element for $J_1,\ldots,J_l$ with the one for $J_{l+1}$, using
\[
   \sqrt{\textstyle\bigcap_{i\le l}J_i+J_{l+1}}
        =\sqrt{\textstyle\bigcap_{i\le l}(J_i+J_{l+1})} .
\]

Use cofinal powers and the injectivity for the shorter list of pairwise sums to get equality on that intersection. The two-ideal case then proves the induction step.

Apply \eqref{eq:gwglue} separately in each local sheet, translating the chosen sheets on the components. The moves are constant on each nonempty open of an irreducible component on which both lifts are defined. Uniqueness gives gluing on overlapping trivializations. The same injectivity applied to the components of any smaller piece gives agreement with the construction there, since each such component lies on an original component.
\end{proof}

The sections $\psi_C$ are universal representatives by words. Boolean idempotence on a particular module requires the action on that module to have additional relations. The identities in \eqref{eq:gthesectiontwo}--\eqref{eq:gthesectionthree} will enter this calculation.

\subsection{Action on the normalized Frobenius modules}\label{sec:gwscale}

\sectionopening{In this subsection, we define the action of the algebra of Section~\ref{sec:gwfrac} on normalized direct images under Frobenius.}

Keep $a,P,Z_P,W,H,V$ as in Sections~\ref{sec:gwbase}--\ref{sec:gwkoszul}. We apply the operator construction under the hypotheses of Section~\ref{sec:glifted} on the original data. We retain the \emph{same} algebra $W$ through changes of coefficients. In particular its letters and their degrees were chosen before any of the coefficient categories below.

\subsubsection{One functor for all degrees}

\sectionopening{Here we construct a single functor implementing the action of the words of Section~\ref{sec:gwfrac} in all degrees.}

Use the rich base $F_*$ of Theorem~\ref{aph:labels}, containing the extension required there. Write $\mathcal C$ for a split category $\mathcal S(T)$ over $F_*$ with central $k=\overline{\F}_p$. One can start with such a system by Theorem~\ref{apd:extend} over $\F_p$. The modules of columns in Section~\ref{apd:actions} give a fully faithful exact realization in ordinary right modules with the central field action.

We will use this realization on the target also. In particular an exact calculation in ordinary modules that identifies its answer by a finite diagram of objects and arrows in the category gives an answer in the category itself.

For each $r=p^e$ apply Lemma~\ref{apd:scale} with scale $r^{-a}$ and then Proposition~\ref{aph:couple} applied to this functor and with
\[
                         \iota_r:k\longrightarrow k,\qquad
                                     c\longmapsto c^{1/r}
\]
for the scalar embedding. This gives a $k$-linear exact $T_r:\mathcal C\to\mathcal C_r$ into a split system over $F_*$ with scale $r^{-a}$. In the ring $C_r=\End(T_r)$ we use the $k$-algebra structure via $\iota_r$. Write $\epsilon_{r,C}$ for the natural projection from $j(\bar\epsilon_C)$. It has rank $r^{-a}\mu(C)\ell(U)$ on $T_r(U)$. In the notation of \eqref{eq:gthesectiontwo} take
\begin{equation}\label{eq:gwletter}
             A_r:V\to A_\delta\otimes_k C_r,\qquad
             L_{1,r}=j[\Psi'],\qquad L_{2,r}=j[\Phi'] .
\end{equation}
Here $A_r$ denotes the algebraic map $\mathcal A'$ for these choices. The $L_{i,r}$ are the corresponding \emph{formal} sections in degree $B$. In particular on the chosen sheet of each piece, using $b'$ as in Section~\ref{sec:glifted},
\begin{align}
    L_{1,r} L_{2,r}=L_{2,r} L_{1,r}&=(b')^2\,1,\qquad
                P_{r,C}=L_{1,r}\epsilon_{r,C} L_{2,r},\label{eq:gwrpair}\\
    (A_r)_{\rm f}[E'_C]&=s'_X(b')^6 P_{r,C},\qquad
                 [(A_r)_{\rm f}(v),P_{r,C}]=0 .\label{eq:gwrsub}
\end{align}
The scalar forms are independent of $r$. The two coefficient actions in Proposition~\ref{aph:couple} need only the stated intertwining on maps of a given move.

Fix a nonprincipal ultrafilter $\mathcal U$ on the nonnegative integers $e$. Use the brackets $[\,\cdot\,]$ for the single limiting functor of Corollary~\ref{apd:limit} applied to the $\mathcal C_r$ with all scales one. Its target $\mathcal C'$ is again a split system over $F_*$ with central $k$. In the following formulas tensor by a finite-dimensional $k$-space means finite copies with the indicated matrix action. Define, for each fixed index $\beta$,
\begin{align}
       N_r^\beta&=F^e_*L_\beta,\label{eq:gwpush}\\
       R^\beta(U)_g
           &=\big[H^0(P,N_r^\beta(g))\otimes_k T_r(U)\big].
                       \label{eq:gwfamily}
\end{align}
We write $F^e$ for the $e$-fold absolute Frobenius of $P$. The sections before tensoring in \eqref{eq:gwfamily} are the ordinary sections of $L_{\beta+rg}$ with scalar action $c\cdot v=c^r v$, by the local tensor rule. Thus matrices in ordinary bases are obtained by taking $r$th roots of their scalar entries. This agrees with the scalar structure of $C_r$ in \eqref{eq:gwletter}, so balancing a scalar in that formula does not change the induced arrow.

A central $x\in A$ acts by $x^r$ on the ordinary sections. In particular a central $c\in k$ acts by exactly $c$, which is also the effect of $T_r(c\,1_U)$.

These are bounded families by \eqref{eq:gwsize}. In each grade $R^\beta$ is exact and $k$-linear, and for any arrow $f$ in $\mathcal C$,
\begin{equation}\label{eq:gwrank}
       \operatorname{rank} R^\beta(f)_g
         =\operatorname{rank}(f)\,
                \lim_{\mathcal U}r^{-a}\dim_k H^0(P,L_{\beta+rg}).
\end{equation}
Here rank is length of image as in \eqref{apd:rank}, and \eqref{eq:gwrank} is \eqref{apd:limitformula} with the normalization already in $T_r$.

A second multiplication, by a fixed nonzero $t\in A_\eta$ \emph{without powering}, gives a natural graded isomorphism
\begin{equation}\label{eq:gwresid}
                    [t]: R^\beta(U)\xrightarrow{\sim} R^{\beta+\eta}(U).
\end{equation}
Indeed multiplication is injective on ordinary sections for each $r$, and its cokernel there is bounded in dimension by the sections of the twisted divisor quotient, $O(r^{a-1})$ by \eqref{eq:gwsize}. Thus in the limiting category the kernel and cokernel have zero length. Two residual indices can always be mapped to a common high index by nonzero forms, by generation. In particular the multiplier in \eqref{eq:gwrank} is independent of $\beta$.

For each $r$, evaluate a word by the ordered product of the $A_r(v)$, multiplying ordinary sections and composing coefficient actions, with the rightmost factor applied first. The numerator in \eqref{eq:gwfrac}, with denominator degree here denoted $\eta$, takes grade $g'$ of $R^\beta(U)$ to grade $g'+g$ of $R^{\beta+\eta}(U)$. It gives an arrow of the family category because the two objects are bounded, regardless of the number of terms for that value of $r$.

Divide in the target grade by \eqref{eq:gwresid} for $c$. These maps give a natural graded action of $W$ on $R^\beta(U)$. Indeed the residual scalar multiplications commute with the evaluations at each $r$ in the corresponding shifts. Clear all the fixed denominators in any of the required identities and use concatenation, addition or equality for all $r\gg0$.

The same argument gives compatibility with every residual isomorphism \eqref{eq:gwresid}. This evaluation uses neither commutation of different letters nor a uniform bound on the size of the expansions of $A_r(v)$.

\subsubsection{Computing the sheaf from finite diagrams}\label{sec:gwhigh}

\sectionopening{Here we compute the cohomology of the normalized modules by the covering complexes of Section~\ref{sec:gwbase}.}

Set $\mathcal R^\beta(U)=\widetilde{R^\beta(U)}$ in the module realization. The following calculation will also apply after an exact $k$-linear change of coefficients with an exact faithful module realization. That is, we apply the functor grade by grade and compute the sheaf anew. The brackets on the right of the formulas are always taken first and the change is applied afterwards.

\begin{proposition}\label{prop:gwhigh}
The module $R^\beta(U)$ gives the sections of $\mathcal R^\beta(U)$ in every grade, and one has
\begin{equation}\label{eq:gwcompute}
      H^i(P,\mathcal R^\beta(U)(g))
          =\big[ H^i(P,N_r^\beta(g))\otimes_k T_r(U)\big]
                         \qquad(i\ge0).
\end{equation}
The identification is natural. In particular, for ample $g$,
\[
 H^i(P,\mathcal R^\beta(U)(g))=0\quad(i>0),\qquad
 H^i(P,\mathcal R^\beta(U)(-g))=0\quad(i<a).
\]
The sheaf is flat over $P$ along $Z_P$. The parameters resolve the ordinary quotient on the opens as in Proposition~\ref{prop:gwkoszul}.
\end{proposition}

\begin{proof}
First consider degrees $l=g+nH$ with $n\gg0$. By \eqref{eq:gwpos}, $H^i(P,N_r^\beta(l+n'H))=0$ for $i>0$, all $r$ and all $n'\ge0$. We used here that absolute Frobenius has the identity map of underlying spaces, with the changed module structure as in \eqref{eq:gwfamily}. For $b\ge1$ use the cochain Koszul complex on $x_0^b,\ldots,x_a^b$ starting in degree $l$.

Its term at a subset of size $j$ is the piece in degree $l+jbH$. For each $r$, before taking sections, this complex of sheaves is locally contractible. After taking sections it is still exact, by acyclicity of all its terms and the two filtrations of the double complex on the affine cover. All maps are the central actions, so on ordinary sections before the Frobenius scalar convention they use $x_i^{br}$.

Each such finite exact complex remains exact on tensoring by $T_r(U)$ by splitting over $k$, and then on applying the brackets and any indicated exact change. The families involved are bounded for each fixed $b$. Now take the direct limit in the ordinary module realization with transition from $b$ to $b+1$ given on a subset by multiplication by the product of its coordinates.

This is exactly \eqref{eq:gwgood}, since the empty subset is unchanged and the others give the indicated localizations. Thus these high grades are good. The argument uses no interchange of a coefficient limit with an infinite localization.

For arbitrary fixed $g$ take a single power $b$ so large that all the nonempty subsets of this complex starting in degree $g$ occur in the preceding high range. Delete the empty subset and put the singleton terms in cohomological degree zero. This gives on the opens a resolution of the initial sheaf, since the entire cochain complex is locally contractible.

Both for the new sheaf and for each scalar sheaf the resolution has acyclic terms. Consequently the section complexes of this one finite diagram give the two sides of \eqref{eq:gwcompute} by exactness of the family functor. Their augmentations by \eqref{eq:gwfamily} identify the original grade with the kernel at degree zero, since this holds for each scalar sheaf.

A larger power gives the same identification by the transition maps, which are the identity on the resolved term. Any given finite diagram can use a common power. This proves naturality for coefficient maps, central multiplications and residual multiplications.

For an ample $g$ use a very ample multiple and separate residues of $r$ to see that $H^i(P,N_r^\beta(g))=0$ for $i>0$ and $r\gg0$. In the opposite degree use \eqref{eq:gwneg} and the normalization $r^{-a}$ to see that the indicated objects have length zero. In particular these conclusions continue to hold after the exact change.

For flatness use the finite tuple and the graded syzygy generators in Proposition~\ref{prop:gwflat}. Consider their homology in each sufficiently high translate of a fixed grade, both before and after the central multiplier $z^2$ there. All the scalar section spaces concerned agree with the corresponding pieces of $A$ with changed scalar action, by \eqref{eq:gwfill} for the finite list of shifts.

In those pieces \eqref{eq:gwflat} proves that the induced map on the homology is zero. The assertion uses just the finite kernels and images in the two complexes and the map between them. It therefore holds on $R^\beta(U)$ and after the change of coefficients. Every localized cycle on an embedding chart can be represented in arbitrarily high translates by clearing the denominators and multiplying by further powers of the chart coordinate to kill the differential.

Thus the assertion holds on the opens. At the chosen point $z^2$ is invertible in local trivializations. The same argument with tuples and ideals as in Proposition~\ref{prop:gwflat} proves the asserted flatness. Use \eqref{eq:gwkill} for each parameter initial segment in precisely this finite calculation, replacing $z^2$ by $t^l$ for an initial segment of length $l$. This proves the parameter assertion even at a point of $P_*$ outside the smooth locus.
\end{proof}

By the proof, the comparison by the deleted complex is available whenever all sufficiently high translates have been computed by sections of scalar sheaves with no higher cohomology, with the central maps between them. The comparison then concerns the sheaf cohomology in \emph{all} twists. For agreement with a specified original graded piece one must further compare its augmentation.

\subsubsection{Coherent sheaves on the support}\label{sec:gwtests}

\sectionopening{Here we extend the calculation of Section~\ref{sec:gwhigh} to tensor products with coherent sheaves supported on $Z_P$.}

Let $E$ be a coherent sheaf supported in $Z_P$, with any scheme structure in its annihilator. In particular it may have embedded associated points. There are natural identifications of objects
\begin{equation}\label{eq:gwecomp}
 H^i(P,\mathcal R^\beta(U)\otimes E(g))
        = \big[ H^i(P,N_r^\beta\otimes E(g))\otimes_k T_r(U)\big].
\end{equation}
They are compatible with the cohomology sequences of short exact sequences of such sheaves, and with the residual comparisons \eqref{eq:gwresid}. They persist after the changes of coefficients specified before Proposition~\ref{prop:gwhigh}.

Indeed take finitely many steps of a resolution of $E$ by finite sums of twists of $H$, through degree $-t$ with $t\ge a+2$. One may take negative twists of arbitrarily large magnitude at each step by high generation. Near the support, tensor by $N_r^\beta$ or by $\mathcal R^\beta(U)$ preserves exactness by the two flatness assertions. Off that support the original resolution splits locally.

After a sufficiently large twist $g+nH$ all terms are acyclic by \eqref{eq:gwpos} and Proposition~\ref{prop:gwhigh}. At all such twists the two section calculations use precisely the same presentation matrices at each index $r$, since the entries come from $A$ and the central maps in \eqref{eq:gwfamily} are scalar multiplication on the $N_r^\beta$.

As in the proof of Lemma~\ref{lem:gwpiece}, the uncomputed left kernel cannot contribute in degrees $-1$ or higher. Thus positive cohomology vanishes and the two cokernels agree through the family functor. The scalar section dimensions in each such twist are $O(r^a)$ by the free presentation.

For naturality it suffices to lift a given morphism between two sheaves to their first two presentation terms. Keep a presentation of the target and take a sufficiently negative free cover of the source for the composite to lift through the target cover. This uses vanishing of first cohomology of the target kernel after the corresponding high twists.

Then take sufficiently negative generators of the relations of the source for their induced map to the target kernel to lift to its chosen generators by the same argument. The entries of the lifted maps belong to $A$. Two choices of presentation are compared by lifting the identity from one new sufficiently negative presentation to both. This proves independence and naturality on the cokernels, with common choices for any finite list of comparisons.

Now use the deleted Koszul complex of Proposition~\ref{prop:gwhigh} on these sheaves to obtain \eqref{eq:gwecomp}. In particular the scalar cohomology dimensions involved in that formula are $O(r^a)$, by this finite computation. For a short exact sequence the high sections in each of the finitely many degrees are exact by flatness and vanishing of the higher groups.

The short exact sequence of deleted complexes gives the required cohomology sequence on both sides, including its connecting maps.

In particular, ordinary multiplication by $t$ as in \eqref{eq:gwresid} induces an isomorphism in \eqref{eq:gwecomp} even for $E$ supported on the zero locus of $t$. The isomorphism is obtained on the initial sheaf and then tensored by $E$; on a single Frobenius thickening multiplication need not be injective, e.g.\ $z\cdot z^{r-1}=0$ in $k[z]/(z^r)$.

\subsection{Colour projections and their lengths}\label{sec:gwcolouraction}

\sectionopening{In this subsection, we compute the lengths of the images of the colour projections constructed in Section~\ref{sec:gwlocal}.}

In the action of the formal representatives of \eqref{eq:gwcolour} the two scalar multiplications of Section~\ref{sec:gwscale} play different roles.

\subsubsection{Action on an arbitrary coherent sheaf}

\sectionopening{Here we determine the action of a prescribed colour on the tensor products considered in Section~\ref{sec:gwtests}.}

Suppose $E$ is supported on a piece with its given sheet. One has
\begin{equation}\label{eq:gwtensor}
                 N_r^\beta\otimes E
             = F^e_*\big(L_\beta\otimes(F^e)^*E\big).
\end{equation}
On an affine this is the balancing rule for tensoring with scalars acting through their $r$th powers, so these identifications glue. If the homogeneous ideal $J$ annihilates $E$ on the opens, then $J^{[r]}$ annihilates $(F^e)^*E$. Use for example a homogeneous presentation of the sheaf annihilator as in Section~\ref{sec:gwlocal}.

Consider any family $B_r$ of formal sections of a fixed degree $\eta$ with coefficients in $C_r$, on the chosen sheet. For each $r$, restrict to $V(J^{[r]})$. Each restriction is an ordinary section with a finite sum of coefficients in $C_r$, by the finite-order argument before \eqref{eq:gwcolour}. It acts by multiplication on the inner expression in \eqref{eq:gwtensor} together with the coefficient action on $T_r(U)$, changing $\beta$ to $\beta+\eta$.

This gives arrows of the families on the right of \eqref{eq:gwecomp} in all indices. In fact the scalar maps on cohomology with the Frobenius convention take ordinary scalar factors to their $r$th roots, precisely the convention used for $C_r$. Each resulting arrow has rank bounded by the source length. The arrows thus pass to the bracket simultaneously for all the given data, are natural in $U$, and commute with the central actions.

They are natural for maps of these sheaves on any common sheet. For this last assertion one can first use a common annihilating ideal, and independence of a smaller such ideal follows by restriction.

Write $\langle B_r\rangle$ for the resulting maps, always specifying a residual index by the source. These maps preserve products in the given order, with the intermediate residual index shifted accordingly. They are induced by sheaf maps; we give details, since the formal entries need not have global representatives in their degree.

In high translates the comparison \eqref{eq:gwecomp} gives the maps on sections compatible with the central coordinates. On $x_i\ne0$ a section of the indicated quasi-coherent sheaf in a line twist is represented by a section after a high twist divided by a power of $x_i$. In fact on each chart of a finite affine cover clear a denominator and then multiply the local extensions by a further common power to kill the discrepancies on the finitely many overlaps.

The same argument kills a section vanishing where $x_i$ is nonzero. This proof works for arbitrary module sheaves of the kind used here. Consequently the high maps give sheaf maps by localization. Their compatibility with all twists follows by multiplying locally by forms of degrees $nH-g$ nonvanishing on a cover, since these too are central. On arbitrary cohomology groups the induced maps are exactly $\langle B_r\rangle$ by the finite deleted complexes and the commutation with their central differentials. This also proves compatibility with the indicated exact changes of coefficients.

\begin{theorem}\label{thm:gwcolouraction}
On $\mathcal R^\beta(U)\otimes E$ multiplication by the representative $\psi_C$ gives the endomorphism
\begin{equation}\label{eq:gwproject}
        p_C=[(b')^2]^{-1}\langle L_{1,r}\rangle
                 \langle\epsilon_{r,C}\rangle\langle L_{2,r}\rangle .
\end{equation}
These are Boolean projections and commute with the action of $W$. They are natural in $U$ and for maps of such sheaves on the same piece. If the target sheet over the common support of a map is the $\gamma$-translate of the source sheet, the induced map $f$ satisfies $f p_C=p_{\gamma C} f$. In degree $g$ and cohomological index $i$ their ranks are
\begin{equation}\label{eq:gwprojectrank}
      \operatorname{rank}\big(p_C\mid H^i(P,\mathcal R^\beta(U)\otimes E(g))\big)
          =\mu(C)\ell(U)\lim_{\mathcal U}r^{-a}
                      \dim_k H^i(P,N_r^\beta\otimes E(g)).
\end{equation}
The identities of maps are preserved by the exact coefficient changes above. For one of scale $c$ the resulting ranks are multiplied by $c$.
\end{theorem}

\begin{proof}
In the presence of $E$ a numerator of \eqref{eq:gwfrac} still acts as the componentwise multiplication of Section~\ref{sec:gwscale}. To see this first use the free presentations in the high twists of \eqref{eq:gwecomp}. The assertion holds on the free terms by definition, and the componentwise multiplications commute with all arrows of the presentation. It follows on the cokernel, then by localization on the sheaf and by the deleted complexes on its cohomology. The inverse residual multiplications are available by \eqref{eq:gwresid} and the last paragraph of Section~\ref{sec:gwtests}.

In particular take the numerator in \eqref{eq:gwcolour} with $J$ as above. By \eqref{eq:gwrsub} at index $r$ it acts on \eqref{eq:gwtensor} with coefficients by
\[
                     t^r\,s'_X(b')^6 L_{1,r}\epsilon_{r,C} L_{2,r}.
\]
Indeed the representative $U_{r,t,C}$ and $t^r E'_C$ agree on the entire scheme annihilating the pulled-back sheaf. Dividing by $c_*$ in the sense of \eqref{eq:gwresid} cancels the factor $s'_X(b')^6$ and introduces the inverse residual multiplier for $(b')^2$. The remaining $t^r$ gives the central action of $t$, which one cancels on its chart. This proves \eqref{eq:gwproject} on a cover. No cancellation of a central multiplier on a global cohomology group was used.

By \eqref{eq:gwrpair}, $\langle L_{2,r}\rangle$ from residual degree $\beta$ to $\beta+B$ is invertible with inverse $[(b')^2]^{-1}\langle L_{1,r}\rangle$, since the residual multipliers commute with all these expressions. Thus \eqref{eq:gwproject} is conjugation of the ordinary coefficient projections on the latter residual degree. This proves the Boolean identities, including the identity at $\Omega$.

In the same residual degree the rank of $\langle\epsilon_{r,C}\rangle$ on cohomology is the limit of the scalar dimensions times $r^{-a}\mu(C)\ell(U)$. The total limiting dimension factor for $\beta+B$ is the same as for $\beta$ by \eqref{eq:gwresid} with $b'$, also after tensoring with $E$. More explicitly the length of the whole cohomology object at $\beta+B$ equals that at $\beta$, and the projection takes the fraction $\mu(C)$ of the former. This proves \eqref{eq:gwprojectrank} also if the source has length zero.

The second equality in \eqref{eq:gwrsub} holds for every $r$ on the entire required thickening. Commute the indicated formal operator with each product of letters and then with the whole finite sum for this $r$. This proves commutation with every numerator, even with varying words and numbers of summands. The inverse residual multiplications commute by their scalar rule, so we have commutation with $W$.

The prescribed shift law is the one proved for $\psi_C$ in Proposition~\ref{prop:gwcolour}. For a map of two such sheaves factor through its image, supported on their intersection. Restriction to that image is compatible with the representatives by the same proposition. Applying the shift law there proves the formula for $f$. All operations used on cohomology can be computed by the finite diagrams already described, proving the assertions about naturality and change of coefficients.
\end{proof}

For a finite diagram of maps with the same sheet on the support, these projections commute also with the connecting maps for short exact sequences. Indeed the maps of the high section complexes just used commute with the representatives on the sheaves. Use one sufficiently large common power for the deleted complexes. Their exact sequences and induced connecting maps then give this assertion. In particular the projected alternating length in \eqref{eq:gwprojectrank} is additive on such sheaves. It is
\begin{equation}\label{eq:gweuler}
     \mu(C)\ell(U)\lim_{\mathcal U} r^{-a}
             \chi\big(P,L_{\beta+rg}\otimes(F^e)^*E\big),
\end{equation}
by \eqref{eq:gwtensor}. Positive tensor homology of this Frobenius pullback is absent on the support by the local freeness there.

\subsection{Euler weights and intersections on the chosen fibre}\label{sec:gweuler}

\sectionopening{In this subsection, we evaluate the normalized Frobenius limits of Section~\ref{sec:gwscale} by Euler characteristics and intersections on $P_*$.}

For a coherent sheaf $E$ supported in $Z_P$ put
\begin{equation}\label{eq:gwweight}
          w_P(E)=\lim_{e\to\infty} r^{-a}
                        \chi(P,(F^e)^*E),\qquad r=p^e .
\end{equation}
We first prove existence as an ordinary limit, with the same value if the sheaf inside the Euler characteristic is tensored by a fixed line. This will allow signed classes and individual sheet changes to be kept in the detector calculation. No ordinary convergence of each separate cohomology dimension is needed.

\subsubsection{Frobenius on classes with a given support}

\sectionopening{Here we compute the action of Frobenius on the filtration by dimension of support for the coherent classes of Section~\ref{sec:gwtests}.}

For a closed subset $Y$ of a smooth equidimensional $k$-scheme $U$ of dimension $m$, of finite type, use the rational group of coherent sheaves with support in $Y$ modulo short exact sequences. Write $\mathcal F_d$ for the subgroup generated by the classes $[E]$ with $\dim\operatorname{Supp}E\le d$, and put $\mathcal F_d=0$ for $d<0$. The argument works also if $U$ is smooth just on a neighbourhood of $Y$, of dimension $m$ there.

Let $\mathcal F$ denote the group endomorphism given by absolute Frobenius pullback. The operation is exact here by the smooth-locus calculation of Proposition~\ref{prop:gwflat} for the scalar Frobenius. Off the support the modules are zero, since Frobenius induces the identity on the topological space.

\begin{lemma}\label{lem:gwweight}
$\mathcal F$ acts on $\mathcal F_d/\mathcal F_{d-1}$ as the scalar $p^{m-d}$. Consequently
\begin{equation}\label{eq:gweigen}
                 \prod_{j=0}^d(\mathcal F-p^{m-j})\,\mathcal F_d=0.
\end{equation}
\end{lemma}
\begin{proof}
For a single sheaf take the finitely many irreducible components of its support. A power of the product of their reduced ideals annihilates the sheaf by noetherianity on a finite cover. Multiply the sheaf by the successive ideals in this product, with repetitions, to give a filtration by sheaves on the integral components. Modulo smaller support a sheaf on an integral component equals its generic rank times the structure sheaf.

Indeed remove its torsion and identify its generic vector space with that of a free sheaf. Their intersection inside the rational vector space is coherent by clearing denominators on affines, and both quotients have smaller support. Thus the class in the indicated quotient is given by the generic lengths on the components of dimension $d$ times their structure sheaf classes. This expression suffices without any assertion of independence of those classes.

Let $\xi$ be the generic point of such a component $Y_0$. The Frobenius pullback of $\OO_{Y_0}$, pushed forward by Frobenius again, has length $p^m$ at $\xi$ by the tensor rule and local rank. Each simple factor before pushforward contributes $p^d$ to that length, since $[\kappa(\xi):\kappa(\xi)^p]=p^d$. Indeed a rational function field in $d$ variables over $k$ has this degree by the monomial basis.

For a finite extension $K_1/K_0$ one has $[K_1:K_1^p]=[K_0:K_0^p]$, by computing $[K_1:K_0^p]$ through $K_0$ and through $K_1^p$, since $[K_1^p:K_0^p]=[K_1:K_0]$. Hence the length before pushforward is $p^m/p^d=p^{m-d}$, the claimed action on the generators. Now apply the factors of \eqref{eq:gweigen} successively in descending order of $j$.
\end{proof}

Apply the lemma to $P$ with $Y=Z_P$. The distinct factors of \eqref{eq:gweigen} over $\Q$ give polynomial projections
\[
      \Pi_j=\prod_{\substack{0\le i\le d\\i\ne j}}
                  \frac{\mathcal F-p^{a-i}}{p^{a-j}-p^{a-i}}
                       \qquad(0\le j\le d)
\]
on $\mathcal F_d$. By interpolation $\sum_j\Pi_j=1$, and $\mathcal F\Pi_j=p^{a-j}\Pi_j$. Thus for $[E]\in\mathcal F_d$,
\begin{equation}\label{eq:gwpower}
   r^{-a}\chi\big(P,L_\beta\otimes(F^e)^*E\big)
        =\sum_{j=0}^d r^{-j}\chi(P,L_\beta\otimes\Pi_j[E]).
\end{equation}
Here $\chi$ is extended by additivity. We have $\Pi_0\mathcal F_d\subseteq\mathcal F_0$, since the factors for $i=d,\ldots,1$ successively lower the support filtration. Tensor by a line fixes $\mathcal F_0$ since it fixes each point class. This proves existence in \eqref{eq:gwweight}, with value $\chi(P,\Pi_0[E])$ and error $O_{E,\beta}(r^{-1})$ in \eqref{eq:gwpower}. The weight $w_P$ is additive and $w_P(\OO_x)=1$ for each closed point $x$. In particular the expression in \eqref{eq:gweuler} is
\begin{equation}\label{eq:gwlimit}
                             \mu(C)\ell(U)w_P(E(g)).
\end{equation}

For example on $\mathbb P^a$, take $E$ to be the structure sheaf of a linear $\mathbb P^d$, twisted by $l$. Frobenius pullback uses the $r$th powers of the $a-d$ coordinate equations and twist $rl$. Their Koszul complex is a resolution, by the monic polynomial calculation on affine charts. For all $b\in\Z$, $\chi(\mathbb P^a,\OO(b))=\binom{a+b}{a}$ with the polynomial convention.

Indeed the Laurent calculation gives the polynomial dimension in nonnegative degrees, zero for $-a\le b<0$, and $(-1)^a\binom{-b-1}{a}$ for $b<-a$. Thus
\[
           w_{\mathbb P^a}(E)
                 =\frac1{a!}\sum_{j=0}^{a-d}(-1)^j
                        \binom{a-d}{j}(l-j)^a.
\]
For a line in a plane this is $l-\tfrac12$, negative at $l=0$: the Euler weight is signed.

\subsubsection{A dimension bound for each sheet change}\label{sec:gwtor}

\sectionopening{Here we bound the contribution of each change of sheet to the alternating sum of the Tor sheaves on the fibre of Section~\ref{sec:ginc}.}

Use the closed immersions
\[
                D\xrightarrow{\ i\ }P_*\xrightarrow{\ j\ }P.
\]
Set $d_D=\dim D=L+h-1$ in the gallery notation for $L$, and $m=a-s=D'=2d_D$. The calculation of Section~\ref{sec:ginc} gives a smooth neighbourhood of $D$ in $P_*$ of dimension $m$ and a regular immersion of $D$ there. In particular $\OO_D$ has finite locally free dimension over $P_*$ bounded by $m-d_D$. To see the local assertion, take generators as in that calculation at a closed point.

The completed Koszul complex resolves the quotient by the indicated subset of parameters. Its homology calculation descends by exactness of completion and separation of finite modules, and spreads to a neighbourhood by coherence. Outside $D$ the assertion is trivial.

For later use this gives a bounded resolution of $i_*\OO_D$ on $P_*$ by vector bundles. Start with free sums of negative twists as in Section~\ref{sec:gwtests}. After $m-d_D$ steps the remaining kernel is locally free. At a local ring its first Tor against the residue field vanishes by dimension shifting against the local Koszul resolution. Indeed tensoring a free resolution of the residue field with either resolution of the module and comparing the two filtrations computes the same Tor groups in the given finite range.

A free cover of the remaining module by lifts of a basis modulo the maximal ideal has kernel zero modulo that ideal by the Tor sequence, and hence zero by Nakayama. This proves the assertion by finite presentation.

Take any coherent $E_0$ on $P_*$ with support $Y$ mapping into $Z_P$. We use the sheaves on $D$
\[
                 G_b=\operatorname{Tor}^{P_*}_b(\OO_D,E_0).
\]
More explicitly the direct images of these sheaves are the homologies of the preceding resolution tensored by $E_0$. They are annihilated by the ideal of $D$, as one sees locally on the Koszul resolution by exterior multiplication by a basis vector giving the homotopy for the corresponding generator. Homology is independent of the resolution by lifting along free bases locally.

Two lifts agree up to homotopy by successively lifting their difference after subtracting the preceding homotopy. This also gives the naturality of the comparisons.

Let $Y_\lambda$ be any clopen part of $Y\cap D$, and $G_{b,\lambda}$ the corresponding summand. Such summands exist since a sheaf supported on a finite disjoint union of closed sets decomposes by restriction to the complements of the other sets and gluing with zero. The operation is exact on sheaves with this support. If $Y$ is a piece and $D$ has its chosen sheet, we use in particular the parts of constant relative move.

\begin{proposition}\label{prop:gwtor}
Suppose $\dim(Y\cap U)\le d_E$ in some smooth open neighbourhood $U$ of $D$ in $P_*$ of dimension $m$. In the rational group of coherent classes on $D$ with support in $Y_\lambda$ one has
\begin{equation}\label{eq:gwtor}
                      \sum_b(-1)^b[G_{b,\lambda}]
                               \ \in\ \mathcal F_{d_E+d_D-m}.
\end{equation}
In particular, with $i:D\hookrightarrow P_*$ and $j:P_*\hookrightarrow P$ the inclusions, for every $g\in G_P$ and each such part,
\[
   \sum_b(-1)^bw_P\big((ji)_*G_{b,\lambda}(g)\big)=
   \begin{cases}0&(d_E<d_D),\\
   \sum_b(-1)^b\chi(D,G_{b,\lambda})&(d_E=d_D).\end{cases}
\]
\end{proposition}
\begin{proof}
It suffices to use the given sheaf on $U$. Alternating Tor restriction followed by selection of the part is an additive map on classes with support, by the bounded locally free resolution and the homology sequences. It intertwines $\mathcal F_U$ and $\mathcal F_D$. In fact locally take a free resolution of that sheaf through more steps than the Tor bound.

Applying Frobenius on $U$ is exact and keeps the terms free. Restricting that complex to $D$ gives the same complex as first restricting and then pulling back by the flat Frobenius of $D$, since the square of the inclusion with the absolute Frobenius maps commutes. The comparison on homologies is independent of these resolutions by the lifting and homotopy argument above. Thus it is global, and taking the clopen part commutes with it as Frobenius fixes all points.

By \eqref{eq:gweigen} the resulting class is killed by $\prod_{j=0}^{d_E}(\mathcal F_D-p^{m-j})$. This polynomial acts on the filtration quotient of index $l>d_E+d_D-m$ by a nonzero rational number, since $d_D-l<m-d_E$. Descend successively from the largest index to obtain \eqref{eq:gwtor}. If $d_E<d_D$ the filtration group is zero. For $d_E=d_D$ the class is in $\mathcal F_0$.

Direct image sends point classes to point classes, and on these the line twist is trivial and $w_P$ equals the ordinary Euler characteristic. The formulas concern the alternating class even if some individual Tor sheaves have larger support.
\end{proof}

\subsection{Two modules on the special fibre}\label{sec:gwthin}

\sectionopening{In this subsection, we compare two modules over the algebra $W_*$ of Section~\ref{sec:gwkoszul} and compute their intersections with $D$.}

In this subsection write $T$ for the degree of $\mathcal T$ in $G_P$. We keep track of actual graded pieces in addition to their associated sheaves. We use the short notation
\[
                  R=R^0(U),\qquad \mathcal R=\mathcal R^0(U)
\]
for the module and sheaf of Section~\ref{sec:gwscale}. As there, the constructions may be followed by a fixed exact $k$-linear change of coefficients with an exact faithful module realization. Write $\rho$ for its scale, with $\rho=1$ if there is no change. Define
\begin{align}
      v_P(g)&=\lim_{\mathcal U} r^{-a}\dim_k H^0(P,L_{rg}),\label{eq:gwsec}\\
      v_*(g)&=\sum_{b=0}^s(-1)^b\binom{s}{b}v_P(g-bT).\label{eq:gwsecstar}
\end{align}
Throughout the section a high threshold means a threshold on $g=g_0+nH$ for fixed $g_0$, valid also on the entire subsequent ray.

\subsubsection{The graded comparison}

\sectionopening{Here we determine the graded pieces of the two quotients obtained from the normalized modules of Section~\ref{sec:gwscale}.}

The first module is
\[
                         M_1=R/(B_1,\ldots,B_s)R .
\]
For the second, take a homogeneous ideal $J$ defining a closed subscheme carried by a piece, and another homogeneous ideal $J^0$ containing both $J$ and the $B_\nu$, $1\le\nu\le s$. View $E_0=\OO_{V(J^0)}$ as a sheaf on $P_*$. Take
\[
       R_J(g)= H^0(P,\mathcal R\otimes\OO_{V(J)}(g)),\qquad
       M_2(C')=p_{C'}\big(R_J/J^0R_J\big).
\]
Here $R_J(g)$ is the grade $g$ of $R_J$, and $C'$ is a measurable set on the chosen sheet of the piece. These section objects and their maps are defined by \eqref{eq:gwecomp} and carry the action of $W$; $p_{C'}$ commutes with it by Theorem~\ref{thm:gwcolouraction}. In every grade $B_\nu M_1=B_\nu M_2(C')=0$ ($1\le\nu\le s$).

\begin{proposition}\label{prop:gwthin}
As sheaves on $P_*$ the modules give respectively
\begin{equation}\label{eq:gwthin}
              \mathcal R|_{P_*},\qquad
                    p_{C'}\big((\mathcal R|_{P_*})\otimes E_0\big).
\end{equation}
All sufficiently high grades are good. At such grades
\begin{align}
       \ell((M_1)_g)&=\rho\ell(U)v_*(g),\label{eq:gwone}\\
       \ell((M_2(C'))_g)&=\rho\ell(U)\mu(C')w_P((j_* E_0)(g)).
                                                    \label{eq:gwtwo}
\end{align}
The first threshold depends only on the degrees and fixed geometric data, the second may also depend on the two ideals. Both are independent of the colour and the object, and hold with the same choices after the specified changes of coefficients.
\end{proposition}
\begin{proof}
For $M_1$ the sheaf assertion is immediate. The parameter resolution of Proposition~\ref{prop:gwhigh} has finitely many shifts $-bT$; take each $g-bT$ high enough for goodness of $R$ by that proposition. By the two filtrations of the double complex, the section complex in grade $g$ then resolves the sections of the quotient, and the quotient has no higher cohomology. Its alternating lengths give \eqref{eq:gwone} by \eqref{eq:gwrank}.

For the second module, the canonical map $R/JR\to R_J$ respects the full $W$-action by restriction. It is an isomorphism in high translates by the free presentation used to prove \eqref{eq:gwecomp}, starting now with $A$ and a finite list of generators of $J$. In computing the quotient by $J^0$ use a fixed finite list of generators and make the comparison for all its source shifts and the target simultaneously.

The resulting cokernel agrees with the corresponding graded piece of $R/J^0 R$, since $J\subseteq J^0$. Applying the same presentation calculation to $J^0$ identifies it by the natural restriction with
\[
                 H^0(P,\mathcal R\otimes j_*E_0(g)).
\]
In these twists the higher cohomology vanishes. The map from $R_J$ to these sections commutes with the earlier projector by Theorem~\ref{thm:gwcolouraction}, since both restrictions use the same sheet. Therefore the same statements hold on its image summand. The sheaf identification follows by localizing the high comparisons, or directly by right exactness and the description of the sections on affine charts.

Formula \eqref{eq:gwtwo} follows from \eqref{eq:gwlimit}. All comparisons used a fixed finite number of shifts for each starting translate, and the high thresholds in Section~\ref{sec:gwscale} apply before the coefficient choices.
\end{proof}

On high translates \eqref{eq:gwsecstar} also has an ordinary limit description. For each $r$, the scalar Koszul complex for the $B_\nu$ on $N_r^0$ resolves its restriction to $P_*$, by \eqref{eq:gwkill} with the local initial segment homology already zero. It computes, before the Frobenius change of scalars, the quotient by $B_1^r,\ldots,B_s^r$.

This quotient has a filtration with $r^s$ copies of $\OO_{P_*}$. Indeed the entire support lies on $B_0\ne0$, where one uses the functions $B_\nu/B_0$. For a nonzerodivisor $x$, multiplication by $x^i$ identifies the quotient by $x$ with the layer $(x^i)/(x^{i+1})$. Apply this to each variable in turn modulo the powers of the others. These nonzerodivisor conditions follow by permuting the local regular sequence as in Section~\ref{sec:ginc} and using the initial segment calculation with arbitrary powers.

For the latter, in \eqref{eq:gwkill} use $X_i^{r_i}$ in place of $X_i^r$, with $r_i$ the chosen powers, and the same filtration by total powers. The leading form trivializes each layer globally.

Thus when $g$ and the indicated shifts are sufficiently positive,
\begin{equation}\label{eq:gwfibreleading}
              v_*(g)=\lim_{r\to\infty}
                     r^{-m}\dim_k H^0(P_*,L_{rg}|_{P_*}),
                         \qquad m=a-s .
\end{equation}
Indeed for large $r$ all twists of the resolution and of the layers have no higher cohomology, and the alternating formula gives the equality; in particular the limit exists. Here $\dim P_*=m$, since $P_*$ is the hypersurface of the nonzero section $G$ on the integral $Y_1$, with dimension $m$ along $D$ and no component of larger dimension.

For a very ample $g$, $r\mapsto\dim_k H^0(P_*,L_{rg}|_{P_*})$ is eventually a polynomial of degree $\le m$. Take a section acting injectively as in the proof of \eqref{eq:gwsize}; for large $r$ the first difference is then the section dimension of a quotient of smaller support dimension. Induction on the support dimension, starting with constant length on finite support, and discrete summation prove the assertion.

For high $g$ we take $g$ very ample. The factor $r^s$ explains why the initial normalization uses $a$ even when sections on the fibre enter the answer.

\subsubsection{The detector and the order of the two projections}\label{sec:gwdtor}

\sectionopening{Here we compute the two successive colour projections on the Tor sheaves of Section~\ref{sec:gwtor} in the order dictated by the change of sheet.}

We use the detector \emph{over $P_*$}, with chosen sheet the site sheet of Section~\ref{sec:ginc}. We calculate first on the Tor sheaves and then on total cohomology, with coefficients carrying an extended length as specified below; this avoids assuming that an arbitrary action of $W_*$ satisfies the Boolean identities.

For either $M=M_1$ or $M_2(C')$, take the tensor homology
\[
                \mathcal G_b(M)=
                 \operatorname{Tor}^{P_*}_b(\OO_D,\widetilde M).
\]
It carries the action of $\widetilde{W_*}|_D$, since the matrices in the resolution of $i_*\OO_D$ are scalar and the ideal of $D$ kills the homology; in particular the detector sections $\psi_C$ act on it. Define
\[
       \alpha_{\rm hom}(M(g),C)=\sum_{b,l}(-1)^{b+l}
            \operatorname{rank}\big(\psi_C\mid H^l(D,\mathcal G_b(M)(g))\big).
\]
The ranks will be ranks of projections on the objects computed by Section~\ref{sec:gwtests}.

On the intersection with the support of $E_0$ let $\gamma$ take the earlier sheet to the detector sheet by left multiplication. If the earlier sheet has index $1$ at an anchor $x$ and the detector sheet index $1$ at $z$, then at a common specialization $y$
\begin{equation}\label{eq:gwmove}
                       \gamma=m_P(z,y)m_P(x,y)^{-1},
\end{equation}
where $m_P$ denotes the specialization move of the incidence. Indeed the two indices at $y$ are the right transports of $1$. For arbitrary starting indices use the same quotient of transported indices. This is constant along specializations by cancellation of the common right factor and gives a finite partition into clopen sets as in Section~\ref{sec:gwlocal}. Write $G_{b,\gamma}$ for the summands of $G_b$ on these sets.

\begin{theorem}\label{thm:gwdtor}
For every $g$ and measurable $C$,
\begin{align}
 \alpha_{\rm hom}(M_1(g),C)
     &=\rho\ell(U)\mu(C)\,w_P((ji)_*\OO_D(g)),\label{eq:gwdone}\\
 \alpha_{\rm hom}(M_2(C')(g),C)
     &=\rho\ell(U)\sum_{b,\gamma}(-1)^b\mu(C\cap\gamma C')\,
                                  w_P((ji)_*G_{b,\gamma}(g)).
                                  \label{eq:gwdtwo}
\end{align}
Here twisting on $D$ always uses the restriction of $L_g$. If the dimension hypothesis of Proposition~\ref{prop:gwtor} holds with $d_E\le d_D$, the second formula is independent of $g$ and uses the ordinary alternating Euler characteristic on each part. For $d_E<d_D$ it vanishes.
\end{theorem}
\begin{proof}
For $M_1$, $\mathcal R|_{P_*}$ is flat over $P_*$ along $D$ by Proposition~\ref{prop:gwhigh} and base change, so $\mathcal G_0(M_1)=\mathcal R|_D$ and $\mathcal G_b(M_1)=0$ for $b>0$. The action on $\mathcal R|_D$ is the one of Theorem~\ref{thm:gwcolouraction} on the sheaf $(ji)_*\OO_D$, since the parameter equations vanish there. Apply \eqref{eq:gwlimit}; cohomology on the closed subscheme and after direct image agree by the affine chart complexes.

For $M_2(C')$ first omit the projection. Use the finite locally free resolution on $P_*$ of Section~\ref{sec:gwtor}. After tensoring by $E_0$, its terms, kernels, images and homologies are coherent with support on the earlier piece. Tensor by $\mathcal R|_{P_*}$ is exact on them by flatness along that support. Thus the homology in index $b$, pushed forward to $P$, is $\mathcal R\otimes (ji)_*G_b$.

The whole calculation is $W$-linear by scalarity of the matrices. In particular the action of $\psi_C$ from the detector ideal on this homology is the one calculated by \eqref{eq:gwproject} on the detector sheet. The earlier projector on the tensor complex is also the projector on these homologies for its own sheet, by naturality on the terms and subquotients in Theorem~\ref{thm:gwcolouraction}. It commutes with all operator actions. Its image gives the calculation for $M_2(C')$ by additivity on direct summands.

On the part of relative move $\gamma$, the earlier projector with index $C'$ equals the detector projector with index $\gamma C'$. Indeed the shift rule identifies the value for $C'$ on sheet $\delta$ with that for $\gamma C'$ on sheet $\gamma\delta$. The product is the projection for $C\cap\gamma C'$ by the Boolean identities on this sheaf. Apply \eqref{eq:gwlimit} on each part, sum with sign $(-1)^b$ and use Proposition~\ref{prop:gwtor}.
\end{proof}

For comparison, taking the derived restriction over $P$ of an object already reduced to $P_*$ could introduce extra tensor homology. For $\OO_{P_*}$ itself against $\OO_D$ over $P$, the parameter Koszul resolution restricts to a complex with zero differentials, with trivial lines in multiplicities $\binom{s}{b}$ since $B_0$ generates on $D$. Its alternating sum of multiplicities is $\sum_b(-1)^b\binom{s}{b}=(1-1)^s$. Over $P_*$ the same object gives just $\OO_D$.

\subsubsection{Detection on total cohomology}\label{sec:gwextend}

\sectionopening{Here we pass from the projected Tor sheaves of Section~\ref{sec:gwdtor} to the alternating sum of the lengths on total cohomology.}

Fix a finite disjoint list of measurable sets $C_1,\ldots,C_t$. Let $u_1,\ldots,u_t$ be endomorphisms of an object $Y$, $\ell(Y)<\infty$, in an abelian category with additive nonnegative length (possibly zero on some nonzero objects). A subquotient is \emph{invariant} if it is stable under all $u_j$; an invariant subquotient is \emph{of type $i$} if $u_i-1$ and $u_j$ ($j\ne i$) have images of length zero on it. Define
\begin{equation}\label{eq:gwtype}
      \beta_i(Y)=\sup_{\mathcal L}
           \sum_{\substack{V\text{ a factor of }\mathcal L\\
                                 V\text{ of type }i}}\ell(V)
\end{equation}
over finite invariant filtrations. These numbers are additive on exact sequences respecting the endomorphisms, and $\sum_i\beta_i(Y)\le\ell(Y)$. If the endomorphisms are pairwise orthogonal projections then $\beta_i(Y)=\ell(\im u_i)$.

Indeed type is preserved by invariant subquotients. A factor $V$ of two types $i\ne i'$ has $\ell(V)=0$, since $\im 1_V\subseteq\im u_i+\im(u_i-1)$ and both images have length zero on $V$. Two finite invariant filtrations $(U_j)$ and $(V_l)$ admit refinements with corresponding factors
\[
       \frac{U_j\cap V_l}
                 {(U_{j-1}\cap V_l)+(U_j\cap V_{l-1})}.
\]
For the first use $U_{j-1}+(U_j\cap V_l)$ between $U_{j-1}$ and $U_j$, and for the second interchange the two lists. The formula follows by projecting the intersection onto the successive quotient. Refinement can only increase each count. The two resulting filtrations have isomorphic lists of factors up to order, hence equal count vectors. In particular the refinement of the first filtration dominates the original counts of \emph{both} filtrations.

For each $i$ choose a finite invariant filtration whose count of type $i$ exceeds $\beta_i(Y)-\epsilon$. Iterated refinement as above gives a single filtration dominating all $t$ of these count vectors, without requiring a chain containing all the original filtrations. A factor of positive length has at most one type, so $\sum_i\beta_i(Y)\le\ell(Y)+t\epsilon$. Let $\epsilon\downarrow0$.

For $0\to Y'\to Y\to Y''\to0$, concatenating filtrations of $Y'$ and $Y''$ by inverse images gives $\beta_i(Y)\ge\beta_i(Y')+\beta_i(Y'')$. Refining any filtration of $Y$ against $0\subseteq Y'\subseteq Y$ splits its refined count between the two induced filtrations, giving the reverse inequality. For orthogonal projections use $Y=\bigoplus_i\im u_i\oplus\im(1-\sum_i u_i)$. The last summand has zero operators, hence zero counts, and additivity gives the formula.

For the total calculation we assume explicitly (this was not used for the Tor sheaves) that the ordinary coefficient module category carries a nonnegative additive length on the modules and subquotients used below, extending that on finite coefficient objects.

Use a graded resolution of $M$ over $W_*$ formed as follows. For each graded module $N$ take the multiplication surjection
\[
                       W_*\otimes_k N\longrightarrow N
\]
with the commuting auxiliary left $R$-action on $N$ and the left $W_*$-action on the first factor. Equivalently the auxiliary action is a right $R^{\rm op}$-action. Here $R$ is the ring for the coefficient realization used for the total calculation below. Both actions restrict to the specified $k$-action, and multiplication respects them by commutation on $N$.

Repeat with its kernel, retaining the last kernel, through $m-d_D$ surjections. This is functorial and exact as a construction on modules, since tensor over $k$ is exact and the kernel sequence then gives exactness on kernels. Sheafify to get the bounded resolution $Q^\bullet$, ending in degree zero. Its induced terms are sums of twists of $\widetilde{W_*}$ on forgetting the auxiliary action and so are flat over $P_*$ near $D$ by Proposition~\ref{prop:gwflat}.

The last kernel $K$ satisfies $\operatorname{Tor}^{P_*}_b(\OO_D,K)=0$ for $b>0$, by dimension shifting over those terms and the bound in Section~\ref{sec:gwtor}; off $D$ this is automatic.

Hence $i^*Q^\bullet$ computes derived restriction to $D$: in the tensor product of $Q^\bullet$ with the locally free resolution of $i_*\OO_D$, both augmentations are quasi-isomorphisms, since all needed positive tensor homologies of the terms vanish. On $i^*Q^\bullet$ the local representatives $\psi_{C_j}$ agree term by term on overlaps, and commute with the differentials.

Their actions on the homology sheaves are the ones in Theorem~\ref{thm:gwdtor}. To see this at a point, take any local lift of a representative through the ideal of $D$. The comparison by the double resolution is equivariant for its left multiplication on the resolution $Q^\bullet$, since the other resolution has scalar differentials. On homology the ideal kills the action of the difference between lifts. This gives the asserted coincidence globally.

Let $\mathbb H^n$ be the cohomology of the total affine covering complex of $i^*Q^\bullet(g)$ on $D$, with endomorphisms induced by the $t$ representatives. For the two modules of Proposition~\ref{prop:gwthin},
\begin{equation}\label{eq:gwdtotal}
             \sum_n(-1)^n\beta_j(\mathbb H^n)
                       =\alpha_{\rm hom}(M(g),C_j).
\end{equation}
In fact taking tensor homology first on each affine intersection and then covering cohomology gives the page
\[
                        H^l(D,\mathcal G_b(M)(g))
                                  \quad\text{in total degree }l-b .
\]
All its terms have finite length and the endomorphisms there are orthogonal projections by Theorem~\ref{thm:gwdtor} and its proof. All further pages are invariant subquotients. The final page gives a finite filtration of the total cohomology (both directions are bounded), so the $\mathbb H^n$ have finite length by the extension hypothesis. In passing between pages, each boundary contributes in two consecutive total degrees, cancelling by additivity of \eqref{eq:gwtype}.

The same additivity on the final filtration proves \eqref{eq:gwdtotal}; no splitting of that filtration compatible with the operators is needed.

\subsection{Lifting sections over nilpotent coefficient rings}\label{sec:gwdeform}

\sectionopening{In this subsection, we lift the modules of Section~\ref{sec:gwthin} to the rings $k[[u]]/(u^l)$ with bounds independent of $l$.}

Put $\Lambda=k[[u]]$, $S_l=\Lambda/(u^l)$ for $l\ge1$, and $A_\Lambda=A\otimes_k\Lambda$. Here $u$ is a new scalar parameter. Fix $\mathbf a=(a_1,\ldots,a_s)\in(u\Lambda)^s$ and an ideal $J$ on a piece as in Section~\ref{sec:gwthin}. We use the homogeneous ideals
\begin{align}
     I_{\mathbf a}&=(B_\nu-a_\nu B_0:1\le\nu\le s),\label{eq:gwarc}\\
     I_{\mathbf a,J}&=(I_{\mathbf a}+J A_\Lambda):u^\infty,\qquad
     J^0=(I_{\mathbf a,J}+(u))/(u).\label{eq:gwsaturated}
\end{align}
Here $I:u^\infty=\bigcup_{n\ge0}\{f:u^nf\in I\}$. This union stabilizes in the noetherian ring $A_\Lambda$ and removes exactly the $u$-power torsion of the quotient. Localization commutes with this union. On our Laurent refinements $u$ has degree zero and there are homogeneous units in all degrees.

Consequently these operations give the same sheaf ideals as saturating and then taking the special fibre on the projective charts. In particular $J^0\supseteq J+(B_1,\ldots,B_s)$; we retain its full scheme structure.

\subsubsection{Ordinary presentations with a common threshold}

\sectionopening{Here we obtain presentations of sections over the truncated coefficient rings by using the parameter resolution of Section~\ref{sec:gwkoszul}.}

Take $\mathcal I$ to be any of $0,J A_\Lambda,I_{\mathbf a},I_{\mathbf a,J}$, and denote by $V_l$ its quotient sheaf over $P\times\Spc S_l$. Write
\[
                D^\beta_{r,l}=(N_r^\beta\otimes_k S_l)
                         \otimes_{\OO_P\otimes_k S_l}V_l .
\]
We allow any fixed residual index $\beta$. In $I_{\mathbf a}$ use exactly the generators of \eqref{eq:gwarc}. In the other cases choose any fixed finite homogeneous generating list. For a generator $f_\lambda$ write $d_\lambda$ for its degree in $G_P$. In the matrices on $N_r^\beta\otimes S_l$ the first-factor elements of $A$ act by their $r$th powers in ordinary coordinates and $S_l$ acts on the second factor. For example a column in \eqref{eq:gwarc} acts by
\[
                      B_\nu^r\otimes 1-B_0^r\otimes a_\nu .
\]
\begin{theorem}\label{thm:gwdeform}
For each fixed $g_0$ and $\beta$ there is a threshold for $g=g_0+nH$ such that, simultaneously for all $r$ and $l$, there is an exact presentation
\begin{equation}\label{eq:gwfree}
\begin{split}
 \bigoplus_\lambda H^0(P,N_r^\beta(g-d_\lambda))\otimes_k S_l
   \ \xrightarrow{(f_\lambda)}\ & H^0(P,N_r^\beta(g))\otimes_k S_l\\
            &\longrightarrow H^0(P,D^\beta_{r,l}(g))\longrightarrow0.
\end{split}
\end{equation}
The last module is free over $S_l$ of rank $h^0(P,D^\beta_{r,1}(g))=O_g(r^a)$ and its reduction to $S_{l'}$, $1\le l'\le l$, gives the corresponding module there. The last sheaf has no positive cohomology in this twist. For $I_{\mathbf a}$ the threshold is independent of the series $\mathbf a$. For $I_{\mathbf a,J}$ it may depend on the saturated ideal and its presentation.
\end{theorem}
\begin{proof}
We first show exactness of $D^\beta_{r,l}\otimes_{S_l}-$ on finite $S_l$-modules. It is immediate for the two constant ideals. In the saturated case the quotient before reduction is $u$-torsion-free. For any such $\Lambda$-module $M$, multiplication by $u^i$ gives $M/uM\xrightarrow{\sim}u^iM/u^{i+1}M$. Thus any lifts of a $k$-basis of $M/uM$ are an $S_l$-basis modulo $u^l$.

Successive subtraction gives spanning, and the first nonzero layer of a finite relation gives independence, also for infinite bases. Apply it on stalks of the quotient, where torsion-freeness persists by localization and the degree-zero calculation. At its support $N_r^\beta$ is locally free since the support is in the chosen piece in $Z_P$. This proves the claim there.

For $I_{\mathbf a}$ consider the Koszul complex of the deformed equations on $N_r^\beta\otimes_k S_l$. At $u=0$ it has no positive homology on the opens by the powered parameter calculation preceding \eqref{eq:gwfibreleading}. The terms of the complex before reduction are free over $S_l$ on stalks. Hence tensoring it by a finite $S_l$-module and filtering that module by powers of $u$ proves the same positive homology vanishing, by successive homology sequences.

Its zeroth homology is the ordinary tensor of the desired quotient with the finite module. The homology sequence for a short exact sequence of finite modules proves the required exactness. This argument includes any singular points of $P_*$. For each of the four ideals reduction of the sheaves themselves to $S_{l'}$ gives $D^\beta_{r,l'}$ by the cokernel description.

At $l=1$ the parameter case follows by its Koszul resolution, and the other nontrivial cases by the finite free steps of Lemma~\ref{lem:gwpiece}, with the reductions of the chosen generators in the first map. Redundant generators are allowed. In the latter calculation one uses the resolution for the unpowered ideal after tensoring by $N_r^\beta$, which is the same scalar calculation by \eqref{eq:gwtensor}.

Off the support it splits as before and on the support the tensor is exact. The uniform vanishing \eqref{eq:gwpos} at the finitely many shifts gives the asserted exact presentation at $l=1$ and no higher cohomology there. Its last dimension is $O_g(r^a)$ by the middle term and \eqref{eq:gwsize}. In the parameter case the shifts for this choice are just the fixed subset shifts in the $B_\nu$.

For any finite $S_l$-module $M$, filter by the powers of $u$. Exactness on sheaves proved above and vanishing for the special fibre give
\[
              H^i(P,D^\beta_{r,l}(g)\otimes_{S_l} M)=0\qquad(i>0)
\]
for the same twists. Thus $M\mapsto H^0(P,D^\beta_{r,l}(g)\otimes_{S_l}M)$ is exact, and a finite free presentation of $M$ identifies it with $H^0(P,D^\beta_{r,l}(g))\otimes_{S_l}M$. This proves the reduction assertion, and exactness on the inclusions and quotients of the powers of $u$ identifies the successive layers of the section module with its reduction. It is finite by its finite filtration, and the basis argument above gives freeness.

Finally the second arrow of \eqref{eq:gwfree} is surjective modulo $u$, hence surjective by nilpotence. Since its target is free, its kernel reduces to the kernel of that reduction. The first arrow lands in this kernel and maps onto its reduction by the $l=1$ calculation, hence onto the kernel itself. This proves the presentation at every order with the same threshold.
\end{proof}

\subsubsection{The actual nilpotent inputs}

\sectionopening{Here we use these presentations to prove exactness for nilpotent coefficients and recover the modules of Section~\ref{sec:gwthin} when $u=0$.}

Let $\mathcal T(\mathcal C)$ consist of pairs $(U,u)$ with $U\in\mathcal C$ and $u$ nilpotent, and maps commuting with $u$. If $u^n=0$, series act modulo $(u^n)$. Kernels and cokernels inherit $u$, giving a $\Lambda$-linear abelian category with the underlying length. By \eqref{eq:gwfamily} each grade of $R^\beta$ gives an exact $\Lambda$-linear functor to $\mathcal T(\mathcal C')$ by applying it to both $U$ and $u$. Naturality makes the $W$-action commute with $u$.

For the ideals of Theorem~\ref{thm:gwdeform} take graded quotients using the central $A_\Lambda$-action. These are $W$-modules. In particular put
\begin{equation}\label{eq:gwtestfamily}
          M_{\mathbf a}= R^0/I_{\mathbf a}R^0,\qquad
          N_{\mathbf a,J}= R_J/I_{\mathbf a,J}R_J,\qquad
          N_{\mathbf a,J,C'}=p_{C'}N_{\mathbf a,J}.
\end{equation}
The notation $R_J$ uses the earlier sections in Section~\ref{sec:gwthin}, with their induced $u$-action. The projections commute with the ideals by naturality and centrality, so they descend through the actual graded cokernels and split in every degree. The restriction $R^0\to R_J$ followed by the quotient induces a map $M_{\mathbf a}\to N_{\mathbf a,J}$.

For $J\subset J'$ one has $I_{\mathbf a,J}\subseteq I_{\mathbf a,J'}$. The induced maps of the second quotients retain the move for the corresponding restriction by precomposition with the original epimorphisms. All these assertions apply in every grade, even before the high comparisons below. If $u^lU=0$, then $B_\nu^l=0$ ($\nu>0$) on every grade of each module in \eqref{eq:gwtestfamily}, since there $B_\nu=a_\nu B_0$.

\begin{proposition}\label{prop:gwtestfamily}
At each sufficiently high grade the functors in \eqref{eq:gwtestfamily} are exact on $\mathcal T(\mathcal C)$. Their entire subsequent $H$-ray is good. When $uU=0$, the first and last evaluations agree with $M_1$ and $M_2(C')$ of Section~\ref{sec:gwthin} for \eqref{eq:gwsaturated}. For arbitrary $U$ their high grade lengths are still given by \eqref{eq:gwone} and \eqref{eq:gwtwo}, respectively, using $\ell(U)$.

The high thresholds have the dependence of Theorem~\ref{thm:gwdeform}, with the finite presentation comparisons for the earlier ideal also imposed.
\end{proposition}
\begin{proof}
For a finite $S_l$-module $M$ and an object killed by $u^l$, define tensor over $S_l$ by the cokernel of a finite free presentation acting on copies of the object. This is canonical: a map of modules lifts on free generators and carries relations to relations, and two lifts differ by a map through the target relations, hence induce the same arrow on cokernels. Applied to identity maps this compares different presentations. It is right exact since a cokernel can be presented by the target relations and the images of the source generators. For a free $M$ of finite rank the construction is an exact operation on the object, being finite copies. Reducing the presentation shows that for an object killed by $u^{l'}$, $l'\le l$, we may equally use $M/u^{l'}M$ and $S_{l'}$.

With $u^lU=0$, for every ideal $\mathcal I$ from Theorem~\ref{thm:gwdeform} this tensor construction gives a canonical identification in the high grades of \eqref{eq:gwfree}:
\begin{equation}\label{eq:gwtensored}
       (R^\beta/\mathcal I R^\beta)(U)_g
         =\big[H^0(P,D^\beta_{r,l}(g))\otimes_{S_l} T_r(U)\big].
\end{equation}
On the right $T_r(U)$ carries $T_r(u)$. Indeed use \eqref{eq:gwfree} as the presentation. The matrices become the defining maps on the section copies of \eqref{eq:gwfamily}, with the series coefficients acting via $T_r(u)$ and the stated convention on the scalar factors. The families are bounded by the section estimates at the finite list of shifts.

Their cokernels give the indicated objects since the brackets are exact. The reductions of Theorem~\ref{thm:gwdeform} show independence from the choice of $l$. On any finite diagram we can take a common exponent. In particular \eqref{eq:gwtensored} gives exactness for every short exact sequence in $\mathcal T(\mathcal C)$ by freeness of the \emph{section module} over $S_l$, exactness of $T_r$ and exactness of the brackets. No freeness is required of $T_r(U)$.

For the second quotient in \eqref{eq:gwtestfamily} first use the isomorphism $R^0/JR^0\to R_J$ on high translates in the proof of Proposition~\ref{prop:gwthin}, now with its natural endomorphism. Take that comparison also at the sources for the generators of $I_{\mathbf a,J}$. Since $J\subseteq I_{\mathbf a,J}$, their cokernel agrees with the corresponding grade of $R^0/I_{\mathbf a,J}R^0$.

This proves \eqref{eq:gwtensored} for this second quotient as well. The image of the earlier projection is a natural direct summand of an exact functor at these grades, so is exact. For $uU=0$ the defining cokernels simply use the constant terms of the generators, giving exactly the modules of Section~\ref{sec:gwthin}, including their earlier projections.

For general $U$ take the finite filtration by the images of $u^i$. Its factors $u^iU/u^{i+1}U$ are killed by $u$, and $\sum_i\ell(u^iU/u^{i+1}U)=\ell(U)$. Exactness on the high grades gives the two length formulas by additivity. For the assertion of goodness start at any such grade and use all positive powers of the covering coordinates in the cochain complexes of Proposition~\ref{prop:gwhigh}.

At $u=0$ these finite Koszul complexes (fixed power) are exact, since the grades on the entire ray are good by Proposition~\ref{prop:gwthin} and the complexes are locally contractible. At arbitrary $U$ the filtration and the high-grade exactness give exactness of each complex. Passing to the direct limit over powers in the module realization proves goodness. Every finite exactness statement and every short exact comparison here survives an exact change of coefficients. In particular the passage to a common exponent for a finite diagram imposes no additional condition on the starting grade.
\end{proof}

\section{Cohomology and phase decompositions}

\subsection{An exact module realization with extended length}\label{sec:gwlength}

\sectionopening{In this subsection, we construct an exact realization of the coefficient categories of Section~\ref{sec:gwdeform} in modules with an additive extended length.}

The length hypothesis in Section~\ref{sec:gwextend} can be met simultaneously with the infinite constructions needed for the section functor. We prove the required statement for general small coefficient categories. The construction with two successive rings of operators on families of Hom spaces is due to \textit{constantterm} \cite{GLN}.

\begin{theorem}\label{thm:gwlength}
Let $\mathcal C$ be a small $k$-linear abelian category with a finite nonnegative additive length detecting zero objects. There is a unital $k$-algebra $R$, a faithful exact $k$-linear functor into left $R$-modules, and a nonnegative, possibly infinite length $\lambda$ on all left $R$-modules. It extends the given length on the functor's images, is zero at zero, additive on short exact sequences and continuous on directed unions. Furthermore,
\begin{align}
  \lambda(M)&\le\sup_n\lambda(M/N_n)
                      &&(N_n\text{ decreasing in }M,\ \bigcap_n N_n=0),
                          \label{eq:gwmint}\\
  \lambda(\operatorname{coker}\partial)&\le
               \sum_{n\ge0}\lambda(\operatorname{coker}u_n)
                      &&(u_n:M_{n+1}\longrightarrow M_n).
                          \label{eq:gwmilnor}
\end{align}
Here $\partial$ is the endomorphism of $\prod_{n\ge0}M_n$ given by
$\partial(x)_n=x_n-u_n x_{n+1}$. In particular
\begin{equation}\label{eq:gwprod}
              \lambda\Big(\prod_{n\ge0}M_n\Big)
                                 \le\sum_{n\ge0}\lambda(M_n).
\end{equation}
\end{theorem}

\subsubsection{One construction with a set of test objects}

\sectionopening{Here we define a length on modules by means of the cokernels of maps from test objects in the coefficient category of Section~\ref{sec:gwdeform}.}

Begin with any $k$-linear abelian category with small Hom sets and with an additive nonnegative extended length $L$, zero at zero. Write $c(f)=L(\operatorname{coker} f)$. We have
\[
                           c(fg)\le c(f)+c(g)
\]
by the surjection of $\operatorname{coker}g$ onto $\im f/\im(fg)$ and additivity. Let $(P_i)_{i\in I}$ be a nonempty set of objects. Call $Y$ covered if $c(f)=0$ for some $f:P_i\to Y$. Require every subobject of each $P_i\oplus P_j$ to be covered (in particular $P_i\oplus P_j$ and every subobject of $P_i$).

Given $f:P_i\to Y$ and $g:P_j\to Y$, cover the pullback by a test object, with component maps $u,v$ satisfying $fu=gv$. We have
\begin{equation}\label{eq:gwpullcost}
                  c(v)+ L\big(Y/(\im f+\im g)\big)\le c(f).
\end{equation}
Indeed the projection of the pullback to $P_j$ has image $g^{-1}(\im f)$ and
\[
   P_j/g^{-1}(\im f)\simeq(\im f+\im g)/\im f,
\]
so $c(v)\le L\big((\im f+\im g)/\im f\big)$, the cover having $c=0$; add $L(Y/(\im f+\im g))$. No infinite quantity is subtracted.

Fix a free ultrafilter $\mathcal V$ on the positive integers by extending the cofinite filter. For sequences of indices $a,b$ write $f:a\to b$ for a sequence of arrows $P_{a_i}\to P_{b_i}$ and set $c_*(f)=\lim_{\mathcal V}c(f_i)$. These limits exist in $[0,\infty]$ (compactness, e.g.\ via $x\mapsto x/(1+x)$) and are additive by continuity of addition on $[0,\infty]$.

Take the unital $k$-algebra $S$ on symbols $[f]$, imposing linearity for fixed endpoints, equality for sequences with the same endpoints agreeing on a member of $\mathcal V$, and
\[
                            [fg]=[g][f]
\]
for composable sequences. Identity symbols are not required to equal $1$. On the vector space
\begin{equation}\label{eq:gwhom}
            V(Y)=\left(\prod_{j\in I}\Hom(P_j,Y)\right)^{\Z_{>0}}
                        \big/\mathcal V
\end{equation}
identify vectors that agree on a member of $\mathcal V$. At index $i$, $[f]$ sends the $b_i$ component $\xi$ to $\xi f_i$ in the $a_i$ component and all other components to $0$; the relations hold. Postcomposition makes $V$ a $k$-linear functor to left $S$-modules.

If a complex is exact at a term after applying $\Hom(P_j,-)$ for every $j$, then it is exact there after applying $V$: a kernel element satisfies the kernel equation componentwise for all $i$ in a member of $\mathcal V$; take componentwise preimages there and $0$ elsewhere. In particular $V$ preserves kernels.

For a left $S$-module $M$, an element $x$ and a sequence $b$, set
\begin{equation}\label{eq:gworder}
          o_b(x)=\inf_{\substack{f:a\to b\\ [f]x=0}}c_*(f),
                  \qquad \lambda_S(M)=\sup_{b,\ x\in M}o_b(x).
\end{equation}
Zero maps qualify, so $o_b(0)=0$; $o_b$ is unchanged on submodules and nonincreasing under homomorphisms. Hence $\lambda_S$ is zero at zero and continuous on directed unions. For a covered object,
\begin{equation}\label{eq:gwcovered}
                              \lambda_S(V(Y))=L(Y).
\end{equation}
For \eqref{eq:gwcovered} fix $b$ and a representative $x$. Let $f_i$ be a cover of $\ker(x_i:P_{b_i}\to Y)$ composed with the inclusion; then $[f]x=0$ and $c(f_i)\le L(\im x_i)\le L(Y)$. Conversely let $x$ have constant component a cover $p:P_j\to Y$, $b_i=j$. If $[f]x=0$, then $pf_i=0$ on a member of $\mathcal V$, so $L(Y)=c(pf_i)\le c(p)+c(f_i)=c(f_i)$.

\subsubsection{Additivity and a relative estimate}

\sectionopening{Here we prove additivity of the extended length and estimate the contribution of a submodule as required in Section~\ref{sec:gwextend}.}

Take $0\to M'\to M\to M''\to0$. If $[f]$ kills the image of $x\in M$, then $[f]x\in M'$; if $[g]$ kills $[f]x$, then $[fg]x=[g][f]x=0$ and $c_*(fg)\le c_*(f)+c_*(g)$. Taking infima, $\lambda_S(M)\le\lambda_S(M')+\lambda_S(M'')$. Conversely fix $y\in M'$, $z\in M''$, a lift $x$ of $z$ and index sequences $a,b$. For each $i$, cover $P_{a_i}\oplus P_{b_i}$ with component maps $q_1,q_2$ from indices $d$. Use
\[
                          w=[q_1]y+[q_2]x\in M.
\]
If $[h]$ kills $w$ at $d$, then $[q_2 h]$ kills $z$. Apply \eqref{eq:gwpullcost} componentwise to $qh$ and the inclusion of the first summand. This gives $qhu=(v,0)$ with
\[
                       c_*(v)+c_*(q_2h)\le c_*(h).
\]
Indeed the remaining quotient in \eqref{eq:gwpullcost} is the cokernel of $q_2h$, and $c(q_i)=0$ for every $i$. Applying $[u]$ to $[h]w$ shows $[v]y=0$. Therefore $o_a(y)+o_b(z)\le o_d(w)$. Taking suprema proves additivity.

For a module homomorphism $\varphi$ and $f:a\to b$ such that $[f]\varphi(x)=0$ one has
\begin{equation}\label{eq:gwrelative}
                          o_a([f]x)+o_b(\varphi(x))\le o_b(x).
\end{equation}
In fact take any $h$ annihilating $x$ at $b$. For each $i$, cover the pullback in \eqref{eq:gwpullcost} for $h,f$. In $hu=fv$ the map $v$ gives an annihilator of $[f]x$. For $\varphi(x)$ use a cover of the sum of the two sources composed with $(h,f)$. The resulting symbol annihilates $\varphi(x)$ by linearity and the composition rule, and its value of $c_*$ is at most the ultralimit of the quotient term in \eqref{eq:gwpullcost}. Add the bounds and take the infimum over $h$.

\subsubsection{Inverse systems}

\sectionopening{Here we control the length of an inverse limit by the cokernels of the maps to a fixed object in the realization of Section~\ref{sec:gwlength}.}

Suppose $T_n:a_n\to b$ and $t_n:a_{n+1}\to a_n$ satisfy $T_{n+1}=T_n t_n$ componentwise and $c_*(T_n)<C_0<\infty$ for each $n\ge0$. For each $i$ put $j_i=\max\{j\le i:c(T_{j,i})\le C_0\}$ when this set is nonempty. For each fixed $n$, $j_i$ exists and $j_i>n$ on a member of $\mathcal V$, since $c(T_{n+1,i})\le C_0$ there.

Put $G_i=T_{j_i,i}$ if $j_i$ exists and $G_i=0$ otherwise. For each $n$ let $g_n$ be the symbol of the composites from level $j_i$ down to $n$, using zero when $j_i$ is undefined or $j_i<n$ and with the same source index sequence as $G$. Then
\begin{equation}\label{eq:gwdiagonal}
            c_*(G)\le C_0,\qquad g_{n+1}[t_n]=g_n,\qquad
                                       g_n[T_n]=[G].
\end{equation}
For each $n$ these identities hold on a member of $\mathcal V$ depending on $n$.

For \eqref{eq:gwmint} assume $B_0=\sup_n\lambda_S(M/N_n)<\infty$, the other case being immediate. Fix $b$ and $x\in M$, with images $x_n\in M/N_n$. Choose $\delta_n>0$ with $\sum_n\delta_n<\delta$. Take $T_0$ killing $x_0$ with $c_*(T_0)\le o_b(x_0)+\delta_0$. After choosing $T_n$ killing $x_n$ take $t_n$ killing $[T_n]x_{n+1}$ with $c_*(t_n)\le o_{a_n}([T_n]x_{n+1})+\delta_{n+1}$.

By \eqref{eq:gwrelative} applied to $M/N_{n+1}\to M/N_n$, one has $o_{a_n}([T_n]x_{n+1})+o_b(x_n)\le o_b(x_{n+1})$. It follows inductively that $T_{n+1}=T_n t_n$ kills $x_{n+1}$ with $c_*(T_{n+1})\le o_b(x_{n+1})+\sum_{i\le n+1}\delta_i$. Use \eqref{eq:gwdiagonal} with $C_0=B_0+\delta$. Then $[G]x\in\bigcap_nN_n=0$. Letting $\delta\to0$ gives $o_b(x)\le B_0$. For \eqref{eq:gwprod} apply \eqref{eq:gwmint} with $N_n=\prod_{m\ge n}M_m$, so that $\lambda(M/N_n)\le\sum_{m<n}\lambda(M_m)$ by additivity.

For \eqref{eq:gwmilnor} let $B_0=\sum_n\lambda_S(\operatorname{coker}u_n)<\infty$, and take a representative $y=(y_n)$ of a class in the cokernel. Fix $b$. Begin with $T_0$ the identity sequence at $b$ and $z_0=0$. Choose $t_n$ killing the class of $z_n-[T_n]y_n$ in $\operatorname{coker}u_n$ with $c_*(t_n)\le\lambda_S(\operatorname{coker}u_n)+\delta_n$. Thus we can choose $z_{n+1}\in M_{n+1}$ with
\[
                    u_n z_{n+1}=[t_n]\big(z_n-[T_n]y_n\big).
\]
Use $T_{n+1}=T_n t_n$. We have $c_*(T_n)<B_0+\delta$ for every $n$, so \eqref{eq:gwdiagonal} gives
\[
                  g_n z_n-u_n(g_{n+1}z_{n+1})=[G]y_n .
\]
Hence $[G]$ kills the class of $y$, and $\delta\to0$ proves \eqref{eq:gwmilnor}. All of this holds for arbitrary $S$-modules.

\subsubsection{Two applications and exactness}

\sectionopening{Here we apply the construction to the opposite category and then to its image to obtain the exact realization required in Section~\ref{sec:gwdeform}.}

\begin{proof}[Proof of Theorem~\ref{thm:gwlength}]
First apply the construction to the opposite category $\mathcal C^{\rm op}$, with all its objects as test objects, obtaining $S,\lambda_S,V$. On reversing a short exact sequence $0\to X\to Y\to Z\to0$ we get
\[
      0\longrightarrow V(Z)\longrightarrow V(Y)\longrightarrow
                          V(X)\longrightarrow Q\longrightarrow 0 ,
           \qquad \lambda_S(Q)=0 .
\]
Opposite notation on objects is suppressed. Exactness at the first two terms is kernel preservation, and $\lambda_S(Q)=0$ follows from \eqref{eq:gwcovered} and additivity, these lengths being finite.

Call an $S$-module $M$ null if $\lambda_S(M)=0$. The sum $T(M)$ of all null submodules of $M$ is null by additivity and continuity on directed unions, so $U=M/T(M)$ has no nonzero null submodule. We show that $M$ maps with null kernel into an injective module with no nonzero null submodule. First embed $U$ into $J=\Hom_k(S,U)$ by $v\mapsto(t\mapsto tv)$, with action $(sf)(t)=f(ts)$.

Evaluation at $1$ identifies $\Hom_S(B,J)$ with $\Hom_k(B,U)$ by the inverse $h\mapsto(b\mapsto(t\mapsto h(tb)))$. Thus $J$ is injective by extension on vector space bases. Choose a maximal submodule $A$ containing $U$ disjoint from $T(J)$, and a maximal submodule $N$ disjoint from $A$, using chain unions. Extend the projection $A\oplus N\to A\subseteq J$ to a map $\psi:J\to J$ by injectivity.

The inverse image $\psi^{-1}(T(J))$ contains $N$ and is disjoint from $A$, so equals $N$. Since $\psi$ kills $N$, its image is disjoint from $T(J)$. This image contains $A$, so equals $A$. Thus $A$ is an injective direct summand as required.

Choose such a target for every $V(X)$, then add one for every quotient of a sum of two chosen targets and iterate countably. This remains a set, using the submodules of each given module to index its quotients. Include a target for zero. In the opposite of the category of left $S$-modules, with length $\lambda_S$, these targets satisfy exactly the covering condition.

A subobject there of a sum corresponds to a quotient in the module category, and a cover corresponds to a map to a test object with null kernel. The opposite objects of the $V(X)$ are covered too. Applying the construction again gives a ring $R$, length $\lambda_R$ and a functor $V'$ on this opposite category.

The composite $X\mapsto V'(V(X)^{\rm op})$ is exact. Indeed for every test object $A$ of the second construction apply $\Hom_S(-,A)$ to the displayed sequence. There are no nonzero maps from $Q$ to $A$ since their images would be null. A map from $V(Y)$ vanishing on $V(Z)$ factors through the image in $V(X)$ and then extends to $V(X)$ by injectivity. Maps on $V(Z)$ extend to $V(Y)$ as well.

Thus the sequence is exact after applying each $\Hom_S(-,A)$, and the observation following \eqref{eq:gwhom} gives exactness under $V'$. Both applications are $k$-linear, and \eqref{eq:gwcovered} twice gives the original length on every object. Faithfulness follows from exactness and detection of zero objects, applied to images of differences of arrows. Finally \eqref{eq:gwmint}--\eqref{eq:gwprod} for $\lambda=\lambda_R$ were proved in the previous subsubsection.
\end{proof}

Applied to the target coefficient category of Section~\ref{sec:gwscale}, this gives an ordinary module realization satisfying the extra length hypothesis of Section~\ref{sec:gwextend}. In this realization all the finite comparisons of Sections~\ref{sec:gwhigh}--\ref{sec:gwdeform} remain valid by exactness. In particular \eqref{eq:gwdtotal} applies.

Null modules for the extended length are closed under subquotients, extensions, arbitrary direct sums and filtered colimits by additivity and directed continuity, and under countable products by \eqref{eq:gwprod}.

\subsection{Cohomology in finitely many grades and limits of graded complexes}\label{sec:gplocal}

\sectionopening{In this subsection, we use the length of Section~\ref{sec:gwlength} to control graded complexes by finitely many cohomology groups.}

We need one functor on a category of coefficient modules that is exact on certain sequences checked in finitely many grades. In constructing it we will have to optimize over subobjects, even though the available lengths are real and need have no positive minimum. Sections~\ref{sec:gpsize} and~\ref{sec:gptower} give the triangle and convergence arguments used for this purpose.

We follow the method of \textit{constantterm} \cite{GLN} for the passage to complexes, the two limits and the phase estimates.

\subsubsection{The localization}

\sectionopening{Here we localize graded complexes at maps whose cones have cohomology of length zero on the affine opens of Section~\ref{sec:gwbase}.}

Use a field $k$ and a coefficient algebra $R$ with a length $\lambda$ on all left modules as in Theorem~\ref{thm:gwlength}. A module $M$ is null if $\lambda(M)=0$ (possibly $M\ne0$). A map with null kernel and cokernel preserves $\lambda$, also when infinite; we call it an isomorphism modulo null modules, and likewise for a zigzag of such maps.

Let $\mathcal B$ be an associative graded $k$-algebra, graded by a free abelian group of finite rank. Take central elements $z_0,\ldots,z_r$ of the same nonzero degree $h$ with $r\ge1$. Here $r$ is unrelated to the Frobenius powers of Section~\ref{sec:gwbase}; repetitions and zero entries are allowed. We assume: for every degree $g$ there are $N\ge1$ and homogeneous central elements $b_{i\nu},c_{i\nu}$ with
\begin{equation}\label{eq:gpaxis}
          z_i^N=\sum_\nu b_{i\nu}c_{i\nu},\qquad
             \deg c_{i\nu}=m_{i\nu}h-g,\quad m_{i\nu}\in\Z.
\end{equation}
Exponents can be made common by multiplying the $b_{i\nu}$ by powers of $z_i$. For $W$ and its homogeneous quotients this is \eqref{eq:gwaxis} with $h=H$, by the central action of $A$. On tensoring with a graded algebra with central projective coordinates $y_0,\ldots,y_q$ of integer degree one, use $h=(H,1)$ and all pairs $x_i y_j$ as the $z$'s. For $g=(g',g'')$ take the same sufficiently large $m$ in \eqref{eq:gwaxis} for $g'$, with $m\ge g''$.

Enlarge $N$ so that $N\ge m-g''$, and multiply each second factor by $y_j^{m-g''}$, each first factor by $y_j^{N-m+g''}$. This proves \eqref{eq:gpaxis} for the product, including after quotienting.

Use cochain complexes of graded left $\mathcal B$-modules carrying a commuting left $R$-action in degree zero, with the $k$-actions identified. Use degree-preserving maps, internal twists $E(g)_a=E_{g+a}$ and cochain shifts $E[1]^n=E^{n+1}$ with sign change on the differential. Complexes need not be bounded. Work with sets in a fixed universe, enlarging for the category of fractions and sets of its subobjects as needed.

A complex $E$ is \emph{locally null} if $\lambda\big(H^n(E[1/z_i])_g\big)=0$ for all $i$, $n$ and internal grades $g$. A local equivalence is a map with locally null cone.

The homotopy category is triangulated by cone triangles, by \cite[Proposition~10.3]{Der32} for the additive category of graded modules with these two actions. Local nullity defines a strictly full triangulated subcategory closed under summands. Indeed central localization is the filtered colimit along multiplication, hence exact. Apply the exact cohomology sequence and the closure of null modules under extensions and subquotients.

We invert the local equivalences. The quotient $\mathcal D_{\rm all}$ is triangulated, the images of the cone triangles and their isomorphic copies are its distinguished triangles, and the objects becoming zero are exactly the locally null ones. These are the hypotheses and conclusions of \cite[Lemma~6.6, Proposition~5.6, Definition~6.7 and Lemma~6.9]{Der32}. We use $\operatorname{fib}(f)=\operatorname{cone}(f)[-1]$.

Maps are roofs with a local equivalence on the backward leg. To lift $Y\to X$ along a local equivalence $S\to X$, take the fibre of the difference $S\oplus Y\to X$. Projection of that fibre to $Y$ is a local equivalence by the triangle with third term $\operatorname{cone}(S\to X)$. If a difference of maps vanishes after postcomposition with a local equivalence, it factors through the fibre of that equivalence.

On restricting to the fibre of the factorization it vanishes, and the restriction is a local equivalence. The dual arguments with cones give the other order of roofs. These refinement rules work in the homotopy category, so representatives of their arrows can be taken to be actual chain maps.

Direct sums of complexes remain coproducts in the quotient. Sums of local equivalences are local equivalences by exactness of sums and closure of null modules under sums. Thus roofs from the individual summands to a fixed object can be combined by summing their backward legs. For uniqueness take a roof with backward leg $S\to\bigoplus X_j$ whose composite with each inclusion is zero.

Lift each inclusion as above, refining the new source further until the corresponding composite to the target is zero in the homotopy category. Summing gives a map into $S$ whose composite to $\bigoplus X_j$ is a sum of local equivalences and whose composite to the target vanishes. That map into $S$ is itself a local equivalence, proving uniqueness.

Let $\widehat E$ be the total complex with columns
\[
 \bigoplus_{|I|=j+1} E[1/z_I],\qquad
 z_I=\prod_{i\in I}z_i,\qquad 0\le j\le r ,
\]
using alternating restrictions in the fixed index order and the usual total signs. Write
\[
              H_g^n(E)=H^n\big((\widehat E)_g\big).
\]
Inverting $z_i$ contracts the augmented direction by insertion of $i$, so $E\to\widehat E$ is a local equivalence. For a bounded auxiliary direction, acyclic columns give an acyclic total by the finite column filtration. Exactness in the auxiliary direction at each cochain degree also suffices. Remove the first column and its isomorphic image in the second as a contractible subcomplex, then repeat on the quotient. Thus either order of calculation works even for unbounded cochains.

Further localization of a complex with null cohomology still has null cohomology, by exactness of filtered colimits and the null-module closures. Consequently the groups $H_g^n$ of a locally null complex are null, by the finite filtration. A local equivalence induces isomorphisms modulo null modules on all $H_g^n$. Thus lengths, ranges of non-null degrees, and sums alternating in $n$ when finite are well defined on objects up to isomorphism in $\mathcal D_{\rm all}$.

We use actual cohomology sequences on representatives for maps and triangles. Any finite cover with the same union of principal opens in the central coordinate ring gives the same calculation by the double covering complex. On a principal chart the other cover generates the unit ideal. The augmented calculation there is exact by contracting after each covering localization and checking vanishing after those localizations. This proves the assertion for arbitrary modules and hence for complexes by the bounded-direction argument.

\subsubsection{Propagation of bounds}\label{sec:gpsize}

\sectionopening{Here we deduce bounds in every fixed degree from the cohomology at the grades $0,h,\ldots,rh$ by the central factorizations of Section~\ref{sec:gplocal}.}

Call $E$ finite if the sizes
\begin{equation}\label{eq:gpsize}
      n_g(E)=\sum_{\ell\in\Z}\lambda H_g^\ell(E),
       \qquad n(E)=\sum_{j=0}^{r}n_{jh}(E)
\end{equation}
give $n(E)<\infty$ and if the non-null degrees $\ell$ at $g=0,h,\ldots,rh$ are in a bounded interval. This last requirement is separate, since a convergent series may have infinitely many positive terms. Write $\mathcal D$ for the full subcategory of finite objects. For a triangle $A\to E\to B\to A[1]$ the long cohomology sequence gives
\[
                      n(E)\le n(A)+n(B).
\]
It also bounds the range for $E$ by the union of the ranges for $A,B$. Rotation gives the corresponding bounds on either other object, with shifted ranges. Thus $\mathcal D$ is triangulated and closed under summands.

\begin{proposition}\label{prop:gpsize}
The size detects zero in $\mathcal D_{\rm all}$. For each fixed $g$, twisting by $g$ takes $\mathcal D$ to itself, with
\[
                         n(E(g))\le C_g n(E).
\]
A common interval for the non-null cohomological degrees at $g=0,h,\ldots,rh$ gives a common interval after each of finitely many fixed twists. The constants and changes of interval can be chosen independently of the coefficient algebra and length.
\end{proposition}
\begin{proof}
First use the cochain Koszul complex on the $z_i$ with coefficients in $E(jh)$, with terms $E((j+\ell)h)^{\binom{r+1}{\ell}}$ for $0\le\ell\le r+1$. This is the total of the indicated multiplications, with cochain shifts $[-\ell]$ on the terms; it is contractible on every chart, since one multiplication is invertible. Hence in the quotient the extreme term at either end, with an additional shift, is isomorphic to the part consisting of the other terms.

Filter the latter by columns. This gives
\[
 n_{(j+r+1)h}(E)\le\sum_{\ell=0}^{r}\binom{r+1}{\ell}n_{(j+\ell)h}(E),\qquad
 n_{jh}(E)\le\sum_{\ell=1}^{r+1}\binom{r+1}{\ell}n_{(j+\ell)h}(E),
\]
and a range bound by enlarging the interval by at most $r+1$ at each end. Starting with $0,h,\ldots,rh$ and adding one end at a time gives every fixed diagonal degree. Equivalently this argument can be made after applying the total covering complex and taking grade zero. Here the size at a single grade means $n_g$, without summing over the list again.

For the other twists we prove a more precise assertion. Each $E(g)$ can be built by extensions and taking summands from a fixed finite list of
\begin{equation}\label{eq:gptwistlist}
                              E(mh)[-j],\qquad 0\le j\le r.
\end{equation}
Put $D=E(g)$. By \eqref{eq:gpaxis} the arrow $D\xrightarrow{z_i^N}D(Nh)$ factors through $V_i=\bigoplus_\nu E(m_{i\nu}h)$. Let $K_i$ be totalization with the first $i$ two-term directions $1\xrightarrow{z_\ell^N}(Nh)$ in degrees zero and one, $0\le\ell<i$. These are exact functors on the quotient by the finite column filtration. For composable arrows $A\xrightarrow{f}B\xrightarrow{u}C$ there is a triangle
\[
                    \operatorname{fib}(uf)\longrightarrow
            A\oplus\operatorname{fib}(u)\longrightarrow B
                          \longrightarrow\operatorname{fib}(uf)[1].
\]
For chain maps the second arrow is the difference of $f$ and the fibre projection. Its fibre reduces to that of $uf$ by cancelling an identity pair on $B$. This also proves the assertion after localization by using roofs for two composable arrows. Apply the triangle after $K_i$ to the factorization through $V_i$. It expresses $K_iD$ as a summand of an extension with ends $K_{i+1}D$ and $K_iV_i$.

The first end vanishes for $i=r$. Working downwards and filtering $K_iV_i$ by columns gives \eqref{eq:gptwistlist}, with multiplicities and shifts depending only on the displayed factorizations. Now the diagonal estimates give both claims about twists. The reverse size estimate follows by twisting back.

If $n(E)=0$, these estimates make every $H_g^\ell(E)$ null; hence $\widehat E$ is locally null by exactness of filtered colimits, and $E\simeq\widehat E=0$ in the quotient. The converse holds by local nullity.
\end{proof}

On $\mathcal D$, each $\sum_\ell(-1)^\ell\lambda H_g^\ell$ is additive on triangles: the non-null terms lie in finitely many degrees, images outside them are null, and the long exact sequence splits at its images. Hence so is every finite linear combination of these.

\subsubsection{Two convergence assertions}\label{sec:gptower}

\sectionopening{Here we use the size estimates of Section~\ref{sec:gpsize} to prove convergence for direct and inverse systems of complexes.}

For an arrow $f$ put $d(f)=n(\operatorname{cone} f)$. For a representative chain map the exact sequence gives
\begin{equation}\label{eq:gpcost}
 d(f)=\sum_{j=0}^r\sum_{\ell\in\Z}
     \big(\lambda\ker H_{jh}^\ell(f)+
                        \lambda\operatorname{coker} H_{jh}^\ell(f)\big).
\end{equation}
For a roof use its forward leg; $d(f)$ is invariant under isomorphisms of source and target in the quotient.

\begin{theorem}\label{thm:gptower}
Let $E_0,E_1,\ldots$ be finite, with a common interval for their non-null cohomological degrees at $g=0,h,\ldots,rh$. Let $f_i$ be arrows between $E_i$ and $E_{i+1}$, all forward or all backward, with $\sum_i d(f_i)<\infty$. There exists a finite $E_\infty$, with compatible arrows $s_i:E_i\to E_\infty$ in the forward case and $s_i:E_\infty\to E_i$ in the backward case, such that
\begin{equation}\label{eq:gptail}
                        d(s_i)\le \sum_{j\ge i}d(f_j).
\end{equation}
In the forward case we may take the telescope. Every compatible family of maps from $E_i$ to a given object then extends to a map from $E_\infty$.
\end{theorem}
\begin{proof}
Starting at $E_0$, arrange for the arrows to be chain maps. In the forward case use a roof that changes the new target by a local equivalence, and in the backward case one that changes the new source. At each step the previous choices remain fixed. Isomorphism to the original diagram identifies the cohomological ranges and the cone sizes.

For the forward system put $T|_{E_i}=f_i$ into the next summand of $\bigoplus_i E_i$ and set $E_\infty=\operatorname{cone}(1-T)$. The inclusions into the target sum give compatible maps, with the extension property by coproducts and Hom exactness. Covering complexes commute with sums. On $\bigoplus_i H_g^\ell(E_i)$ the map $1-T$ is injective by induction from the first coordinate. Thus $H_g^\ell(E_\infty)=\operatorname{coker}(1-T)=\varinjlim_i H_g^\ell(E_i)$ by the defining relations.

For a single grade $g\in\{0,h,\ldots,rh\}$ and degree $\ell$ write $W_j=H_g^\ell(E_j)$, $u_j=H_g^\ell(f_j)$. One has $\ker(W_i\to\varinjlim W_j)=\bigcup_{j\ge i}\ker(W_i\to W_j)$, and $W_i\to W_j$ embeds $\ker(W_i\to W_{j+1})/\ker(W_i\to W_j)$ in $\ker u_j$. With $\bar W_j$ the image of $W_j$ in $\varinjlim W_j$, one has $\operatorname{coker}(W_i\to\varinjlim W_j)=\bigcup_{j\ge i}\bar W_j/\bar W_i$, and each $\bar W_{j+1}/\bar W_j$ is a quotient of $\operatorname{coker}u_j$.

Hence
\[
  \lambda\ker\big(W_i\to\varinjlim W_j\big)\le\sum_{j\ge i}\lambda\ker u_j,\qquad
  \lambda\operatorname{coker}\big(W_i\to\varinjlim W_j\big)\le\sum_{j\ge i}\lambda\operatorname{coker}u_j .
\]
With \eqref{eq:gpcost} this gives \eqref{eq:gptail}, finiteness and the common range.

In the backward case first augment each complex into $F_i=\widehat E_i$ and use the induced chain maps. Form the degreewise product of graded complexes $P=\prod_i F_i$ and take
\[
        E_\infty=\operatorname{fib}(\partial:P\to P),
           \qquad \partial(v)_i=v_i-\widehat f_i(v_{i+1}).
\]
The maps to $F_i$ are compatible in the homotopy category; compose with the inverted augmentations.

For each $N\ge1$ take the cochain Koszul construction on $z_0^N,\ldots,z_r^N$, starting with internal shift zero. On $F_i$ its total complex is acyclic in all grades (each covering entry inverts at least one $z_j$; filter by the covering direction). Hence it is acyclic on $P$, as the construction commutes with products and products of modules are exact, and on the fibre by the exact cohomology sequence. The forward limit of these constructions is the augmented covering calculation. On a subset $I$ the transition to $N+1$ multiplies by $z_I$, and the limit in grade $g$ consists of fractions with denominators $z_I^N$ and numerators in grade $g+N|I|h$. The empty subset contributes the original complex, and the differentials become alternating restrictions.

Exactness of filtered colimits proves that $E_\infty\to\widehat E_\infty$ and $F_i\to\widehat F_i$ are quasi-isomorphisms in every grade. By naturality the projections can now be calculated on ordinary cohomology, identifying $H^\ell((F_i)_g)$ with $W_i$. This avoids commuting any individual central localization with the product.

Consider the inverse system $W_i$ and $u_i:W_{i+1}\to W_i$ at one grade $g\in\{0,h,\ldots,rh\}$ and degree $\ell$. The cokernel of its product difference is null. Indeed discarding any finite beginning induces an isomorphism on cokernels, since the omitted equations can be solved in reverse order. Use \eqref{eq:gwmilnor} on every tail, whose sum of cokernel lengths tends to zero by \eqref{eq:gpcost}. The cohomology sequence for $\partial$ on $P$ thus gives a surjection
\[
                     H_g^\ell(E_\infty)\longrightarrow
                                    \varprojlim W_j
\]
with null kernel, the difference cokernel in degree $\ell-1$. In particular degrees outside the common range remain null by \eqref{eq:gwprod}.

Let $K=\ker(\varprojlim W_j\to W_i)$. For $m\ge i$ its projection through index $m$ embeds in $\ker(W_m\to W_i)$ by the last coordinate. Here $\lambda\ker(W_m\to W_i)\le\sum_{j=i}^{m-1}\lambda\ker u_j$, by iterating $\ker f\hookrightarrow\ker(gf)\xrightarrow{f}\ker g$ with exactness at the middle term. The projection kernels decrease to zero, so \eqref{eq:gwmint} gives $\lambda K\le\sum_{j\ge i}\lambda\ker u_j$.

For $j\ge i$ put
\[
             K_j=\ker(W_j\to W_i),\qquad Y_j=\im(W_j\to W_i),
                         \qquad Y=\bigcap_{j\ge i}Y_j .
\]
One has $\lambda(W_i/Y)\le\sum_{j\ge i}\lambda\operatorname{coker} u_j$ by \eqref{eq:gwmint} for $Y_j/Y$ and the surjections
$\operatorname{coker}u_j\to Y_j/Y_{j+1}$. Also
\[
        \operatorname{coker}(K_{j+1}\to K_j)
                         \longrightarrow \operatorname{coker}u_j
\]
is injective, since $u_j^{-1}K_j=K_{j+1}$. The product difference on the $K_j$ therefore has null cokernel by the same tail argument. In the short exact sequence of products for $K_j,W_j,Y_j$, take kernels and cokernels of the three vertical difference maps. The cokernel from $\varprojlim W_j$ to $\varprojlim Y_j=Y$ embeds in this null cokernel. This proves the desired cokernel estimate on projection to $W_i$. Summing both estimates and using \eqref{eq:gpcost} proves \eqref{eq:gptail} and finiteness.
\end{proof}

One can replace $n$ in the convergence criterion by a nonnegative function $M$ satisfying $c n\le M\le C n$ for fixed positive $c,C$ on finite objects. Apply the theorem with $d(f_i)\le c^{-1}M(\operatorname{cone} f_i)$ and then bound $M(\operatorname{cone}s_i)$ by $C$ times \eqref{eq:gptail}. In particular this use of completeness only requires common ranges on the sequences to which it is applied.

\subsection{Phase cuts, projection and mass}\label{sec:gpcuts}

\sectionopening{In this subsection, we introduce phase cuts and a mass function for the finite complexes of Section~\ref{sec:gplocal}.}

\subsubsection{Conventions}

\sectionopening{Here we specify the shift convention and the sector condition for charges on the categories of Section~\ref{sec:gplocal}.}

We use a variant of the phase and mass formalism of Bridgeland \cite[Definitions~3.3 and~5.1, and p.~15]{Brid32}. His finite filtration by semistable factors has phases $\varphi$ increasing by one under $[1]$. Our angles correspond to $-\pi\varphi$, with complex conjugation on the charge for that change of convention. Here one works directly with cuts at real thresholds and allows infinitely many distinct angles on one object.

We will define the mass by variation, which in the finite filtration case is the sum of the absolute charges of the factors. No existence, deformation or local finiteness theorem about stability conditions is assumed.

In a triangulated category, a system of cuts consists of classes written $X\le t$, $X>t$ for $t\in\R$. They are full, closed under isomorphisms, and mutual orthogonals in the order
\[
                         \Hom(X,Y)=0\qquad (X\le t,\ Y>t).
\]
For $s\le t$: $X\le s\Rightarrow X\le t$ and $X>t\Rightarrow X>s$. Each object lies between some finite bounds, written $a<X\le b$, and $a<X\le b\iff a-\pi<X[1]\le b-\pi$. We require a triangle
\begin{equation}\label{eq:gpcut}
                 L_tX\longrightarrow X\longrightarrow H_tX
                      \longrightarrow (L_tX)[1],
        \qquad L_tX\le t,\qquad H_tX>t .
\end{equation}
Here $H_t$ denotes the upper cut, distinct from the cohomology $H_g^\ell$ of Section~\ref{sec:gplocal}. Write $(a,b]$ for the class of $X$ with $a<X\le b$; it contains $0$.

Hom exactness gives extension and summand closure. For $Y\le t$, \eqref{eq:gpcut} induces $\Hom(Y,L_tX)\simeq\Hom(Y,X)$ since $H_tX,(H_tX)[-1]>t$. Dually $\Hom(H_tX,Z)\simeq\Hom(X,Z)$ for $Z>t$. Hence both cuts are unique and functorial, and filling a square gives compatible triangles. By these universal properties $L_aL_b\simeq L_{\min(a,b)}$ and $H_aH_b\simeq H_{\max(a,b)}$. For $a<b$ the octahedron of $L_aX\to L_bX\to X$ gives
\[
       L_aX\to L_bX\to V,\qquad V\to H_aX\to H_bX .
\]
Rotation in the first triangle gives $V\le b$ and in the second gives $V>a$. Hence $V=H_a L_bX=L_b H_a X$ up to the canonical identifications. If $a<X\le b$ and $a\le t\le b$, then $L_tX,H_tX\in(a,b]$. These facts use the truncation argument in \cite[Definition~1.3.1, Propositions~1.3.3 and~1.3.5]{BBD32}.

A \emph{charge} $Z$ is a complex number attached to each isomorphism class, additive on triangles, with the following sector property. For some $h_0>0$, any nonzero $X$ in $(a,b]$, $0<b-a<h_0$, has $Z(X)\ne0$ and
\begin{equation}\label{eq:gpsector}
                       Z(X)=|Z(X)|e^{iu},\qquad a<u\le b .
\end{equation}
In particular $Z(X[1])=-Z(X)$ by the triangle through zero. Cuts equipped with such a charge are called phase cuts. The sector property then holds for every $0<b-a\le\pi$: subdivide into sufficiently short subintervals and add the charges of the intervening objects. Each nonzero summand has strictly positive imaginary projection after rotation by $-a$, except for direction $b$ when $b-a=\pi$.

In that case a sum consisting solely of those exceptional summands still has direction $b$. The projections after rotation by $-b$ are nonpositive. At least one summand is nonzero if $X$ is, by the cut triangles. This proves the assertion including the endpoint. It also proves that
\[
                   X\le t+\epsilon\ \text{for all }\epsilon>0
                                  \quad\Longrightarrow\quad X\le t ,
\]
since $H_tX$ would otherwise have a single nonzero charge with argument in every sufficiently short $(t,t+\epsilon]$. We do not assume the corresponding strict upper bound at a limiting threshold.

\subsubsection{The heart of a cut}\label{sec:gpheart}

\sectionopening{Here we show that the phase interval $(a,a+\pi]$ of Section~\ref{sec:gpcuts} is abelian and identify its short exact sequences.}

The following calculation works before specifying a charge. For fixed $a$ take $\mathcal D^{\le0}$ to be the class $\le a+\pi$ and $\mathcal D^{\ge0}$ the class $>a$. These give a $t$-structure. Indeed $\mathcal D^{\le0}[1]\subseteq \mathcal D^{\le0}$ and $\mathcal D^{\ge0}[-1]\subseteq\mathcal D^{\ge0}$. The latter shift is the class $>a+\pi$, right orthogonal to $\mathcal D^{\le0}$, and the cut at $a+\pi$ supplies the required triangle.

We give the argument of Beilinson, Bernstein and Deligne \cite[Sections~1.2.0--1.2.3, Proposition~1.2.4 and Theorem~1.3.6]{BBD32} for the precise heart properties we use.

\begin{lemma}\label{lem:gpheart}
The interval $\mathcal H=(a,a+\pi]$ is abelian. Its short exact sequences are precisely the sequences $0\to X\to Y\to Z\to0$ for which $X\to Y\to Z$ extends to a triangle. In $\mathcal H$ a quotient of an object $\le t$ remains $\le t$ for $t\ge a$, and a subobject of one $>t$ remains $>t$ for $t\le a+\pi$.
\end{lemma}
\begin{proof}
Finite sums remain in the interval. For $f:X\to Y$ there, the cone $C$ lies in $(a-\pi,a+\pi]$ by the triangle $Y\to C\to X[1]$. Its cut at $a$ has the form $K[1]\to C\to Q$ with $K,Q$ in $\mathcal H$. For $T$ in $\mathcal H$, the map $\Hom(T,K)\to\Hom(T,C[-1])$ is an isomorphism by orthogonality to $Q[-2],Q[-1]$. Since $\Hom(T,Y[-1])=0$, the arrow $K\to X$ is a kernel.

Dually $\Hom(Q,T)\to\Hom(C,T)$ is an isomorphism by vanishing on $K[2],K[1]$, and $\Hom(X[1],T)=0$ shows that $Y\to Q$ is a cokernel.

The octahedron of $K[1]\to C\to X[1]$ now gives compatible triangles
\[
                        K\to X\to J,\qquad J\to Y\to Q
\]
in which $X\to J\to Y$ is $f$ with the usual rotation signs. The first triangle gives $J\le a+\pi$, the second gives $J>a$. Any triangle in the heart is a kernel and cokernel pair by the same Hom calculation. Thus $J$ identifies the coimage with the image of $f$, proving abelianness. If $f$ is monic, then $K=0$, so $C$ is the cokernel, proving the converse for short exact sequences. Finally for any such sequence $X\to Y\to Z$ rotate the triangle and use $X[1]\le a$ and $Z[-1]>a+\pi$ to obtain both bounds.
\end{proof}

\subsubsection{Variation and the projection inequality}\label{sec:gpmass}

\sectionopening{Here we express mass as the variation of the charge of the lower cuts of Section~\ref{sec:gpcuts} and prove a triangle inequality.}

For phase cuts consider the function
\[
                              F_X(t)=Z(L_tX).
\]
One has $F_X(t)=0$ for $t\ll0$, $F_X(t)=Z(X)$ for $t\gg0$, and $F_X(b)-F_X(a)=Z(H_aL_bX)$ by the cut formulas. For $b-a\le h<\pi$ project the increments on any subdivision onto the direction of the midpoint of the whole interval. Each projection is at least $\cos(h/2)$ times the absolute increment by \eqref{eq:gpsector}. Thus
\begin{equation}\label{eq:gpvar}
   |F_X(b)-F_X(a)|\le {\rm Var}_{[a,b]} F_X\le
                  \frac{|F_X(b)-F_X(a)|}{\cos(h/2)},
\end{equation}
where ${\rm Var}_{[a,b]}F=\sup\sum_{j=1}^n|F(t_j)-F(t_{j-1})|$ over partitions $a=t_0<\cdots<t_n=b$. Common refinements give ${\rm Var}_{[a,c]}F={\rm Var}_{[a,b]}F+{\rm Var}_{[b,c]}F$ for $a\le b\le c$. The total variation $m(X)$ on the line is finite by subdivision of any interval $[A,B]$ with $A<X\le B$. Moreover $m(X)=0$ implies $X=0$, since on such a subdivision with small mesh every intervening object has zero charge and hence vanishes.

One has ${\rm Var}_{[a,b]}F_X=m(H_aL_bX)$, since $F_{H_aL_bX}$ is constant outside $[a,b]$ and equals $F_X-F_X(a)$ on $[a,b]$. In particular mass adds across cuts: $m(X)=m(L_tX)+m(H_tX)$.

For a continuous function $f$ write $\int f(u)\,dm_X(u)$ for the limit of the Riemann--Stieltjes sums of values at sample points times interval variations. Use an interval $[A,B]$ with $A<X\le B$, so $F_X$ is zero on $(-\infty,A]$ and equals $Z(X)$ on $[B,\infty)$. Enlarging the interval does not change the limit, since the added intervals have zero variation. In particular no initial jump is omitted.

A common refinement changes a Riemann--Stieltjes sum by at most $m(X)$ times the modulus of continuity at the original mesh size. This proves convergence and independence of the sample points. By \eqref{eq:gpvar} on a subinterval of length at most $h<\pi$, its complex increment differs from $e^{iu}$ times its variation, for any sample point $u$ there, by at most $(h+1-\cos(h/2))$ times that variation. Consequently
\begin{equation}\label{eq:gpintegral}
                   Z(X)=\int e^{iu}\,dm_X(u),\qquad
                          |Z(X)|\le m(X).
\end{equation}
Under $[1]$ the distribution of variation translates by $-\pi$, so $m(X[1])=m(X)$. Also $m(X\oplus Y)=m(X)+m(Y)$. Indeed cuts preserve finite sums by uniqueness, and projecting the increments on a partition of mesh $h$ onto the interval midpoints gives, by \eqref{eq:gpvar},
\[
                 m(X\oplus Y)\ge\cos^2(h/2)\,\big(m(X)+m(Y)\big);
\]
the reverse inequality is the triangle inequality. Let $h\to0$. In particular $m(X)\le m(X\oplus Y)$.

Write $p_v(X)=\Re(e^{-iv}Z(X))$ and $I_v(X)=\Im(e^{-iv}Z(X))$. Define
\begin{align}
 \kappa(x)&=\begin{cases}
          \cos x& |x|\le\pi/2,\\
          0& |x|>\pi/2 ,
                 \end{cases}\notag\\
 r_v(X)&=\int\kappa(u-v)\,dm_X(u)
             =p_v(L_{v+\pi/2}X)-p_v(L_{v-\pi/2}X).
                                                    \label{eq:gprank}
\end{align}
The second identity is \eqref{eq:gpintegral} on the cut interval, since the continuous kernel vanishes at both endpoints.

\begin{proposition}\label{prop:gpmass}
For every triangle $A\to E\to B$ one has
\begin{equation}\label{eq:gpmass}
                  r_v(E)\le r_v(A)+r_v(B),\qquad
                   m(E)\le m(A)+m(B).
\end{equation}
If at one threshold $t$ one knows in addition that
\begin{equation}\label{eq:gpequality}
                 Z(H_tE)=Z(H_tA)+Z(H_tB),
\end{equation}
then $H_tA\to H_tE\to H_tB$ with the induced arrows extends to a triangle.
\end{proposition}
\begin{proof}
Let $V=\operatorname{cone}(L_tA\to L_tE)$ and $W=\operatorname{cone}(H_tA\to H_tE)$. They can be chosen in a triangle
\begin{equation}\label{eq:gpdef}
                              V\to B\to W .
\end{equation}
To see the maps, let $D$ be the cone of $L_tA\to E$. The two factorizations via $A$ and via $L_tE$ give by the octahedron
\[
                   H_tA\to D\to B,\qquad V\to D\to H_tE.
\]
The composite $H_tA\to D\to H_tE$ is the induced map because the composite from $A$ agrees with $A\to E\to H_tE$. Its octahedron gives \eqref{eq:gpdef} by rotation, with $D\to B\to W$ equal to $D\to H_tE\to W$. In particular the two maps from $E$ to $W$ agree.

Rotation gives $V\le t$ and $W>t-\pi$. Factor $V\to B$ through $L_tB$ and let $J$ be the cone of $V\to L_tB$. The octahedron gives
\[
                     V\to L_tB\to J,\qquad J\to W\to H_tB .
\]
Thus $J\le t$ by the first triangle, and $J>t-\pi$ by rotating the second. The second triangle is the cut of $W$. Under $H_tW\simeq H_tB$ the composite $H_tE\to W\to H_tB$ is the induced map by uniqueness of factorization from $E$. Formula \eqref{eq:gpequality} implies $Z(W)=Z(H_tB)$ and hence $Z(J)=0$. The width $\pi$ sector property forces $J=0$, proving the assertion on upper cuts.

For general triangles the two descriptions of $V$ give
\[
          p_v(L_tE)=p_v(L_tA)+p_v(L_tB)-p_v(J).
\]
At $t=v+\pi/2$ we have $p_v(J)\ge0$ by its interval, and at $t=v-\pi/2$ we have $p_v(J)\le0$. Subtracting proves the first inequality in \eqref{eq:gpmass}. Since $\int_{\R}\kappa(x)\,dx=2$, we have
\[
                          \int_{\R} r_v(X)\,dv=2m(X).
\]
Indeed the kernel in \eqref{eq:gprank} is uniformly continuous on a compact rectangle containing the relevant $u$ and $v$. The defining Riemann--Stieltjes sums for variation converge uniformly in $v$, and the integral of each such sum is $2m(X)$. Integration proves the mass inequality. By rotating the triangle and using $m(X[1])=m(X)$, each of $m(A),m(E),m(B)$ is at most the sum of the other two.
\end{proof}

\subsubsection{Bounds in the limit}\label{sec:gpclose}

\sectionopening{Here we integrate the projection inequality of Section~\ref{sec:gpmass} to control the mass on either side of a limiting phase.}

For $0<w\le\pi$ integrate the first inequality in \eqref{eq:gpmass} over $v\le a-\pi/2$. Integrating cosine from $\pi/2-w$ to $\pi/2$,
\[
  \int_{v\le a-\pi/2}\kappa(u-v)\,dv\ \begin{cases}=0&(u\ge a),\\ \le2&(\text{all }u),\\ \ge1-\cos w&(u\le a-w).\end{cases}
\] Intervals may be split at the given thresholds before taking Riemann--Stieltjes sums. Integrating instead over $v\ge a+\pi/2$ gives the reflected assertion. Thus
\begin{align}
 (1-\cos w)m(L_bE)&\le 2m(L_a A)+2m(L_a B)
                              && (b\le a-w),\label{eq:gplo}\\
 (1-\cos w)m(H_bE)&\le 2m(H_a A)+2m(H_a B)
                              && (b\ge a+w).\label{eq:gphi}
\end{align}
Write $X\le^* t$ (resp.\ $X>^*t$) if $X\le t+\epsilon$ (resp.\ $X>t-\epsilon$) for all $\epsilon>0$. For phase cuts $X\le^*t$ implies $X\le t$. Both weakened bounds are preserved under extensions and summands. Suppose arrows $E_i\to E$ (or $E\to E_i$) satisfy $m(\operatorname{cone})\to0$. If $E_i\le^*t$ for all $i$ then $E\le^*t$, and likewise for $>^*t$.

Indeed write $E$ as a middle term with one end $E_i$ and the other the error cone or its shift. For $E_i>^*t$ take $b<t$, choose $a$ strictly between $b$ and $t$ and $0<w\le\min(\pi,a-b)$ in \eqref{eq:gplo}. Then $L_aE_i=0$, the other lower cut has mass at most the full error mass, and $m(L_bE)=0$. This gives $E>b$. For $E_i\le^*t$ use \eqref{eq:gphi} with $t<a<b$.

The same proof allows errors in the phase bounds that tend to zero, since the argument only needs $E_i>a$ or $E_i\le a$ eventually.

\subsection{Constructing cuts by minimizing a projection}\label{sec:gpopt}

\sectionopening{In this subsection, we construct phase cuts by minimizing a real projection of the charge introduced in Section~\ref{sec:gpcuts}.}

We give a common proof of the two constructions of phase cuts we will need. In the first, two charges are combined after rotating them in opposite directions. In the second, an exact functor approximately respects a system of cuts, and its charge is to be pulled back exactly. The method of choosing an optimal part and then proving nesting is due to \textit{constantterm} \cite{GLN}.

\subsubsection{The comparison data}

\sectionopening{Here we formulate the angular and convergence hypotheses under which exact functors determine cuts in the sense of Section~\ref{sec:gpcuts}.}

Work in a triangulated category with preliminary cuts $\rho$ as in \eqref{eq:gpcut}, with no preliminary charge required. Let $U_i$ be a nonempty finite list of exact functors to categories with phase cuts. In any one target we allow a fixed angle $\theta$ to be added to all phases, with the charge multiplied by the unit complex number of argument $\theta$; $Z_i,m_i$ and comparisons in that target are taken \emph{after} this convention. The mass is unaffected, by translating the path and rotating its values. Assume for some $e\ge0$ that
\begin{equation}\label{eq:gpprelim}
 \begin{aligned}
     X>_\rho t &\iff U_i X>t\ \text{for all }i,\\
     X\le_\rho t &\ \Longrightarrow\ U_i X\le t+e\ \text{for all }i,\\
     U_i X\le t\ \text{for all }i &\ \Longrightarrow\ X\le_\rho t .
 \end{aligned}
\end{equation}
Take numbers $a_i>0$, $|\delta_i|\le\phi$ and put
\begin{equation}\label{eq:gprotation}
 \begin{aligned}
 M(X)&=\sum_i a_i m_i(U_i X),&
 Z(X)&=\sum_i a_i e^{i\delta_i} Z_i(U_i X),\\
 R_t(X)&=\sum_i a_i\Re(e^{-it}Z_i(U_i X)),&
 \omega&=\phi+e,\qquad\omega+3e<\pi/2 .
 \end{aligned}
\end{equation}
Here $R_t$ is the projection before the extra rotations $\delta_i$. Write $p_t,I_t$ for the real and imaginary parts of $e^{-it}Z$.

Require $M$ to detect zero. On any sequence in a common bounded $\rho$-interval with summable $M$ of the successive cones, assume the two convergence assertions of Theorem~\ref{thm:gptower}, using convergence to zero for the masses $M$ of the comparison cones in place of the numerical bound \eqref{eq:gptail}. For the forward direction require the extension assertion there.

In our applications $M$ is bounded above and below by fixed positive multiples of a size as in \eqref{eq:gpsize} and common bounded $\rho$-intervals imply common cohomology ranges at the grades involved, so Section~\ref{sec:gptower} supplies this hypothesis.

\begin{theorem}\label{thm:gpopt}
Under these hypotheses there are phase cuts $\sigma$ with charge $Z$. For every $\omega<\beta<\pi/2$ one has
\begin{equation}\label{eq:gpcompare}
 \begin{aligned}
   X\le_\sigma t&\ \Longrightarrow\ X\le_\rho t+\beta,&
   X>_\sigma t&\ \Longrightarrow\ X>_\rho t-\beta,\\
   X\le_\rho t&\ \Longrightarrow\ X\le_\sigma t+\beta,&
   X>_\rho t&\ \Longrightarrow\ X>_\sigma t-\beta.
 \end{aligned}
\end{equation}
The new mass satisfies $m_\sigma\ge(\cos\omega) M$. In each of the following two cases one also has $m_\sigma\le M$.
\begin{enumerate}
\item $e=0$ and $|\delta_i|=\phi$ for every $i$.
\item There is a single functor with coefficient one and $\phi=0$.
\end{enumerate}
\end{theorem}

We use invariance under shifts, the triangle inequality of Proposition~\ref{prop:gpmass} and the estimates
\begin{align}
           |Z(X)|,\ |R_t(X)|&\le M(X),\notag\\
           p_u(X)&\ge\cos(h+\omega) M(X)
           \qquad (u-h<_\rho X\le_\rho u,\quad h+\omega<\pi/2).
                                                    \label{eq:gpthin}
\end{align}
The second follows by projecting \eqref{eq:gpintegral}, since by \eqref{eq:gpprelim} all rotated target directions lie in $[u-h-\phi,\,u+e+\phi]$. We write $a<_\rho X$ for $X>_\rho a$.

\subsubsection{The signs at one threshold}

\sectionopening{Here we use the sector inequalities of Section~\ref{sec:gpcuts} to determine which changes of a triangle decrease the projection at a fixed angle.}

Fix $t$ and call a triangle $A\to X\to B$ wide if
\begin{equation}\label{eq:gpwide}
                         A\le_\rho t+\pi/2,\qquad
                         B>_\rho t-\pi/2 .
\end{equation}
Define $X$ to be low at $t$ if $X\le_\rho t+\pi/2$ and $I_t(B)\le0$ in every wide triangle on $X$. Define $X$ to be high at $t$ if $X>_\rho t-\pi/2$ and $I_t(A)>0$ in every such triangle with $A\ne0$.

If $X$ is low and $Y$ high at $t$, then $\Hom(X,Y)=0$. For $f:X\to Y$, cut its fibre $K$ preliminarily at $u=t+\pi/2$. The octahedron of $L^\rho_u K\to K\to X$ factors $f$ through an object $J$ with triangles
\[
                    L^\rho_u K\to X\to J,\qquad
                          J\to Y\to (H^\rho_u K)[1].
\]
Rotation gives $J\le_\rho u$ and $J>_\rho u-\pi$ respectively, so both triangles are wide. Lowness of $X$ gives $I_t(J)\le0$, and highness of $Y$ gives $I_t(J)>0$ unless $J=0$. Hence $J=0$ and $f=0$.

We verify \eqref{eq:gpcompare} for the proposed classes. If
\[
                t+\beta<_\rho V\le_\rho t+\pi/2,\qquad V\ne0,
\]
then $I_t(V)>0$. Indeed the rotated directions relative to $t$ lie in $[\beta-\phi,\pi/2+\omega]\subset(0,\pi)$ and $M(V)>0$. If $t-\pi/2<_\rho V\le_\rho t-\beta$ and $V\ne0$ then $I_t(V)<0$, using $[-\pi/2-\phi,-\beta+\omega]\subset(-\pi,0)$. Therefore $H^\rho_{t+\beta}X=0$ for low $X$ and $L^\rho_{t-\beta}X=0$ for high $X$; these are the first two assertions.

If $X\le_\rho t-\beta$, every wide triangle on $X$ has $B\le_\rho t-\beta$ by rotation, as $A[1]\le_\rho t-\pi/2$. The second sign shows that $X$ is low. If $X>_\rho t+\beta$, then $A>_\rho t+\beta$ since $B[-1]>_\rho t+\pi/2$. The first sign shows that $X$ is high. This gives the other two assertions.

\subsubsection{Ordering the candidate triangles}\label{sec:gporder}

\sectionopening{Here we order the triangles of Section~\ref{sec:gpopt} by factorization and restrict the minimization to a shorter phase interval.}

Choose angles
\begin{equation}\label{eq:gpbuffer}
       \omega<b_0,\qquad b_0+e<b_2,\qquad b_2<b_3,\qquad
                                      b_3+e<\pi/2 .
\end{equation}
There is room by \eqref{eq:gprotation}. For a wide triangle on $E$, call $I_t(A)$ its objective. We first reduce to the bounds
\begin{equation}\label{eq:gpnarrow}
                         A\le_\rho t+b_0,\qquad B>_\rho t-b_0 .
\end{equation}
Cut $A$ preliminarily at $t+b_0$ and replace $A\to E$ by $L^\rho_{t+b_0}A\to A\to E$. The new right term is an extension of $B$ by that remainder, hence is still $>_\rho t-\pi/2$. The objective decreases strictly if the remainder is nonzero by the first sign above. Next cut this new right term at $t-b_0$ and compose the map out of $E$ with the projection to its upper term.

The fibre is an extension of the moved lower piece by the preceding left term, so retains the first bound of \eqref{eq:gpnarrow}. The objective decreases strictly if this lower piece is nonzero, by the second sign. The two assertions about extensions follow from the octahedra of the indicated composites. Thus the reduction never increases the objective and decreases it strictly at any nontrivial step.

Call a triangle $A_x\to E\to B_x$ a candidate $x$ on $E$ if for every $i$
\begin{equation}\label{eq:gpcandidate}
                      U_i A_x\le^* t+b_2,\qquad
                      U_i B_x>^* t-b_2 .
\end{equation}
These triangles are wide by \eqref{eq:gpprelim} with a small relaxation. Every triangle satisfying \eqref{eq:gpnarrow} is a candidate by the buffers \eqref{eq:gpbuffer}. In particular the preliminary cut at $t$ supplies a candidate on any $E$.

Write $x\preceq y$ if $A_x\to E$ factors through $A_y\to E$. The factorization is unique, since $\Hom(A_x,B_y[-1])=0$ by $A_x\le_\rho t+b_3$ and $B_y[-1]>_\rho t-b_3+\pi$. Thus $\preceq$ is an order up to isomorphism. By the octahedron a comparison has a cone $D$ fitting into
\begin{equation}\label{eq:gpdiff}
                   A_x\to A_y\to D,\qquad D\to B_x\to B_y .
\end{equation}
Rotating the first triangle gives $U_iD\le^*t+b_2$, and the second gives $U_iD>^*t-b_2$. Therefore
\begin{equation}\label{eq:gpincrease}
 |I_t(A_y)-I_t(A_x)|\le M(D)
            \le\frac{R_t(A_y)-R_t(A_x)}{\cos b_2}.
\end{equation}
For the second inequality apply \eqref{eq:gpintegral} in each target before the rotations $\delta_i$, using $\cos(b_2+\epsilon)$ and then letting $\epsilon$ decrease to zero. If $R_t(A_y)=R_t(A_x)$, detection gives $D=0$ and the comparison is an isomorphism.

Every $A_x\to E$ is bracketed in this order by the preliminary lower cuts at $t-b_3$ and $t+b_3$. The lower cut at the smaller threshold maps over $E$ to $A_x$ by orthogonality to $B_x$, and $A_x$ maps over $E$ to the larger cut since $A_x\le_\rho t+b_3$. These two exterior triangles have component bounds \eqref{eq:gpcandidate} with $b_3+e$ in place of $b_2$.

Thus \eqref{eq:gpdiff} and \eqref{eq:gpincrease} apply to either comparison with denominator $\cos(b_3+e)>0$. In particular both $R_t(A_x)$ and $I_t(A_x)$ range over bounded subsets of $\R$.

\begin{lemma}\label{lem:gpcandlimit}
Each increasing sequence of candidates has an upper bound among the candidates with both projections equal to the respective limits. Each decreasing sequence has such a lower bound.
\end{lemma}
\begin{proof}
For the successive arrows on the left terms the $M$ of the cones are summable, since \eqref{eq:gpincrease} telescopes in the increasing direction of $R_t$ and the exterior bounds are fixed. The $A_x$ have a common bounded preliminary interval. Indeed they are $\le_\rho t+b_3$, while in $B_x[-1]\to A_x\to E$ both outside terms have a common strict lower bound since $B_x>_\rho t-b_3$.

Use the convergence hypothesis to obtain $A_*$ with the indicated comparison maps. In the increasing case take the extending map $A_*\to E$. In the decreasing case use the common composite $A_*\to A_x\to E$. Let $B_*$ be its cone. The octahedra over $E$ give comparisons of $B_*$ with the $B_x$ with cones isomorphic to shifts of the respective comparison cones on the left terms.

For example for $A_x\to A_*\to E$ the triangle is $\operatorname{cone}(A_x\to A_*)\to B_x\to B_*$. Since all $a_i>0$ and the $U_i$ are exact, both component errors have mass tending to zero for each $i$, so Section~\ref{sec:gpclose} preserves \eqref{eq:gpcandidate} and the triangle $A_*\to E\to B_*$ is a bound in the required direction. Its projections on the left converge as asserted since the absolute changes are bounded by $M$ of the comparison cones by additivity and \eqref{eq:gpthin}.
\end{proof}

\subsubsection{Attainment without a discrete length}\label{sec:gpattain}

\sectionopening{Here we use the convergence estimates of Section~\ref{sec:gptower} to attain the minimum even when the possible lengths are not discrete.}

\begin{lemma}\label{lem:gpextrema}
From any candidate one can pass to a larger one with high right term, without increasing the objective. One can also pass to a smaller one with low left term, without increasing the objective. Here larger and smaller allow equality.
\end{lemma}
\begin{proof}
Start with $x_0$ and allow increases with nonincreasing objective. For $j\ge1$ let $s_{j-1}$ be the supremum of $R_t$ on the left terms of the increases allowed from $x_{j-1}$; this set includes the current candidate and is bounded. Choose such an increase $x_j$ with $R_t(A_{x_j})>s_{j-1}-1/j$. Apply Lemma~\ref{lem:gpcandlimit} to get an upper bound $x_*$ with limiting projections. There is no further allowed increase to a strictly larger candidate: any such increase would have been available from every $x_{j-1}$, so its projection would be at most $\lim_j R_t(A_{x_j})$, contrary to \eqref{eq:gpincrease}.

If $B_{x_*}$ were not high, its preliminary lower bound would force a wide triangle $X\to B_{x_*}\to Y$ with $X\ne0$ and $I_t(X)\le0$. Reduce this triangle to \eqref{eq:gpnarrow}. The new left term still has nonpositive projection and is nonzero, since any genuine change strictly decreases the projection. With $X,Y$ denoting the reduced terms, compose $E\to B_{x_*}\to Y$.

The new fibre is in a triangle $A_{x_*}\to A'\to X$. The bounds \eqref{eq:gpcandidate} hold for $A',Y$ by extension closure. This is an allowed increase with nonzero comparison cone $X$, a contradiction.

For decreases use $-R_t$ and the same nonincreasing objective, taking a lower bound of the resulting sequence. The comparison estimate applies to the arrows pointing back along this sequence. If the terminal left term $A$ is not low, a wide triangle $X\to A\to Y$ has $I_t(Y)>0$, hence $I_t(X)<I_t(A)$. Reduction to \eqref{eq:gpnarrow} keeps this strict inequality.

Compose the resulting left arrow with $A\to E$. Its cone is an extension of the old right term by the new $Y$, so this gives a smaller candidate of strictly smaller objective. The same supremum argument rules it out.
\end{proof}

\begin{proposition}\label{prop:gpatcut}
On each $E$ the objective attains its minimum at a candidate with low left term and high right term. These classes are mutual orthogonals at $t$.
\end{proposition}
\begin{proof}
We first construct an increasing minimizing sequence. By Lemma~\ref{lem:gpextrema} any candidate decreases to one with low left term, which is left orthogonal to every high object. Suppose $x$ is a candidate with this orthogonality and let $z$ be arbitrary. Increase $z$ to $z'$ with high right term and no greater objective.

The map $A_x\to E$ lifts through $A_{z'}$ by orthogonality, so $x\preceq z'$. Use the cone $D$ of this comparison as in \eqref{eq:gpdiff}.

The identity triangle $D\to D\to0$ is a candidate on $D$, its left term having the required bound by \eqref{eq:gpdiff}. Decrease this candidate to a triangle $X\to D\to Y$ with low $X$ and $I_t(X)\le I_t(D)$. Define
\[
           B_y=\operatorname{cone}(X\to D\to B_x),\qquad
           A_y=\operatorname{fib}(E\to B_x\to B_y).
\]
The two octahedra yield
\[
             A_x\to A_y\to X,\qquad Y\to B_y\to B_{z'} .
\]
Thus $y$ is a candidate by \eqref{eq:gpcandidate}, and $x\preceq y$. Its left term remains orthogonal to every high object by extension closure. Its objective satisfies
\[
      I_t(A_y)=I_t(A_x)+I_t(X)
         \le I_t(A_x)+I_t(D)=I_t(A_{z'})\le I_t(A_z).
\]

Use successively $z$'s with objective tending to its infimum, which is finite by the exterior bounds. This gives the required increasing sequence. Its bound from Lemma~\ref{lem:gpcandlimit} attains the infimum. Increase this minimizer once more by Lemma~\ref{lem:gpextrema} to get a high right term. Any failure of lowness of the left term would give a strict decrease of the objective, by the last paragraph of that lemma's proof. Thus the left term is low.

Both classes are closed under summands. For instance a wide triangle on a summand of a low object extends to one on the entire object by placing the other summand on the left. The preliminary bound on that summand holds by closure of the preliminary classes under summands. For a high object place the other summand on the right. Now if $E$ is left orthogonal to every high object, its arrow to the high term in the constructed triangle is zero.

Hence $E$ is a retract of the low term by Hom exactness. Such a retraction exhibits a summand, since the triangle on a split monomorphism splits. Indeed if $P\to Q$ is split monic, the connecting arrow from its cone is zero by postcomposing with the shifted split monomorphism. The map from $Q$ to the cone then has a section, giving the direct sum by Hom exactness.

Dually right orthogonality to every low object implies highness. This proves the mutual orthogonality and hence extension closure of both classes.
\end{proof}

\subsubsection{Nesting and the sector property}\label{sec:gpnest}

\sectionopening{Here we show that the minimizing triangles of Section~\ref{sec:gpattain} give nested cuts satisfying the sector condition.}

For $\omega<b<\pi/2$ we claim
\begin{equation}\label{eq:gpcos}
     p_{t+b}(X)\ \ge\ \cos b\cos\omega\,M(X)
               \qquad (X\text{ high at }t,\ X\le_\rho t+b).
\end{equation}
In fact $X>_\rho t-b$ by the comparison already proved. Subdivide the preliminary interval $(t-b,t+b]$ with mesh at most $h<\pi/2-\omega$. Let $X_j$ be its successive cut pieces and $t+u_j$ the corresponding right endpoints, with $u_n=b$. Then \eqref{eq:gpthin} gives
\[
       p_t(X_j)+\tan(u_j)I_t(X_j)=
                  p_{t+u_j}(X_j)/\cos u_j
                       \ge\cos(h+\omega) M(X_j).
\]
Every partial sum $S_j=\sum_{\ell\le j}I_t(X_\ell)$ is $\ge0$ by highness, since the preliminary cut giving this initial segment is wide (if its left term vanishes, $S_j=0$). Consequently
\[
       \sum_j\tan(u_j)I_t(X_j)
       = \tan(b)I_t(X)-\sum_{j<n}(\tan u_{j+1}-\tan u_j)S_j
       \le \tan(b)I_t(X).
\]
Sum the preceding inequalities using $M(X)\le\sum_j M(X_j)$. Multiply by $\cos b$ and let $h$ tend to zero to get \eqref{eq:gpcos}.

Let $g=(\pi/2-\omega)/3$. If $X\ne0$ is high at $t$ and low at $t'$ with $|t'-t|\le g$, we have
\begin{equation}\label{eq:gpone}
           t<t',\qquad Z(X)=|Z(X)|e^{iu}
                       \quad\text{for some }t<u\le t'.
\end{equation}
Indeed \eqref{eq:gpcompare} with $\beta=\omega+g$ gives $X\le_\rho t+\omega+2g$ and $X>_\rho t'-\omega-2g$. Thus $X\to X\to0$ is wide at $t$ and $0\to X\to X$ is wide at $t'$, so $I_t(X)>0$ and $I_{t'}(X)\le0$. Choose $t<u<t+\pi$ representing the argument. Formula \eqref{eq:gpcos} with $b=\omega+2g=\pi/2-g$ forces $u<t+\pi-g\le t'+\pi$. Since $u>t'-\pi$, the second imaginary projection yields $u\le t'$.

Suppose $E$ is low at $t$ and $t'\in[t,t+g]$. Take its triangle $A\to E\to B$ at $t'$ from Proposition~\ref{prop:gpatcut}. With $\beta=\omega+g$ we have
\[
                    A[1]\le_\rho t'+\beta-\pi\le t-\beta
\]
since $g+2\beta\le\pi$. Thus $A[1]$ is low at $t$ by \eqref{eq:gpcompare}. Rotation and extension closure make $B$ low at $t$, while $B$ is high at $t'$, so $B=0$ by \eqref{eq:gpone}. Thus $E$ is low at $t'$. Subdivision gives nesting for all thresholds, and the opposite nesting for high objects follows by orthogonality.

Shifting by $[1]$ translates both definitions by $-\pi$, since $Z$ changes sign and the preliminary cuts have the same shift rule. Boundedness follows from the comparison, and \eqref{eq:gpone} gives \eqref{eq:gpsector}. This proves the construction of $\sigma$ in Theorem~\ref{thm:gpopt}.

\subsubsection{Comparing the two masses}\label{sec:gpmcomp}

\sectionopening{Here we compare the mass of the cuts constructed in Section~\ref{sec:gpnest} with the sum of the masses of their images.}

Fix $\omega<b<\pi/2$. Partition a bounded interval containing $E$ for the new cuts into subintervals of lengths at most $h<b-\omega$. Every piece $X$ with left threshold $t$ is high at $t$ and is $\le_\rho t+b$ by \eqref{eq:gpcompare}, choosing $\omega<\beta<b-h$. Thus \eqref{eq:gpcos} and \eqref{eq:gpintegral} give
\[
           \cos b\cos\omega\,M(X)\le p_{t+b}(X)
                           \le(\cos b+h)m_\sigma(X).
\]
The last bound holds since cosine is $1$-Lipschitz. Sum by the triangle inequality for $M$ and additivity of $m_\sigma$ across the new cuts. Sending $h$ to zero proves the lower bound of Theorem~\ref{thm:gpopt}.

In case (1) every preliminary cut maps to the corresponding cut in each component by \eqref{eq:gpprelim} with $e=0$ and uniqueness. Hence $M$ adds across preliminary cuts. For a preliminary piece $X$ in $(t,t+h]$, the new bounds are between $t-\phi-2h$ and $t+\phi+2h$ by comparison with $\beta=\phi+h$, for sufficiently small $h$. Every target before the extra rotation has bounds $t,t+h$. Therefore
\[
          \cos(\phi+2h)m_\sigma(X)\le p_t(X)
                                 \le(\cos\phi+h)M(X).
\]
Here the right side uses $|\delta_i|=\phi$. Sum over a preliminary subdivision, this time using the triangle inequality for $m_\sigma$, then let $h$ decrease to zero. This proves $m_\sigma\le M$.

For case (2) let $U$ be the single functor and $\tau$ the target cuts. For every $d$ with $2e<d<\pi/2$ we have
\begin{equation}\label{eq:gpturn}
         E\le_\sigma t\ \Longrightarrow\ UE\le_\tau t+d,
           \qquad E>_\sigma t\ \Longrightarrow\ UE>_\tau t-d
\end{equation}
by taking $\beta=d-e$ in \eqref{eq:gpcompare} and then using \eqref{eq:gpprelim}. Such $d$ exist by \eqref{eq:gprotation}.

For any phase cuts consider a triangle $A\to X\to B$ with $A\le t+\pi$ and $B>t-\pi$. We claim
\begin{equation}\label{eq:gpimage}
                              I_t(L_t X)\le I_t(A).
\end{equation}
The cone $W$ of $L_tA\to X$ is an extension of $B$ by $H_tA$, so $W>t-\pi$. The fibre of $X\to W\to H_tW$ is an extension of $L_tW$ by $L_tA$, hence is $\le t$. This fibre is $L_tX$ by the cut criterion. Now $I_t(L_tW)\le0$ by its interval $(t-\pi,t]$ and $I_t(H_tA)\ge0$ by its interval $(t,t+\pi]$. Additivity yields \eqref{eq:gpimage}.

Apply this to the image of a new cut triangle on $E$ under $U$. The outer terms satisfy the indicated bounds for $\tau$ by \eqref{eq:gpturn}, and the new charge is exactly the target charge of the image. Hence
\[
                       I_t^\tau(L_t^\tau UE)
                                    \le I_t^\sigma(L_t^\sigma E).
\]
Use $I_{v-\pi/2}=p_v$ and $I_{v+\pi/2}=-p_v$ to add these inequalities at the two endpoints in \eqref{eq:gprank}. The result is $r_v^\sigma(E)\le r_v^\tau(UE)$. Integrating gives $m_\sigma(E)\le m_\tau(UE)=M(E)$, completing Theorem~\ref{thm:gpopt}.

\subsection{Rigidity of phase cuts}\label{sec:gprigid}

\sectionopening{In this subsection, we determine when the charge and an angular bound uniquely specify the cuts constructed in Section~\ref{sec:gpopt}.}

We give three consequences needed to compare constructions in different orders. An exact functor $U$ from cuts $\sigma$ to cuts $\tau$ has angular loss at most $d\ge0$ if
\begin{equation}\label{eq:gpangle}
     E\le_\sigma t\ \Longrightarrow\ UE\le_\tau t+d,\qquad
     E>_\sigma t\ \Longrightarrow\ UE>_\tau t-d.
\end{equation}
Losses add under composition. If $d\le\pi/2$ and $U$ detects zero, then
\[
     UE\le_\tau t\ \Longrightarrow\ E\le_\sigma t+d,\qquad
     UE>_\tau t\ \Longrightarrow\ E>_\sigma t-d.
\]
If $UE\le_\tau t$, then $UH^\sigma_{t+d}E>_\tau t$, and also $UH^\sigma_{t+d}E\le_\tau t$ by rotation, since $U\big((L^\sigma_{t+d}E)[1]\big)\le_\tau t+2d-\pi$; hence $H^\sigma_{t+d}E=0$. If $UE>_\tau t$, then $UL^\sigma_{t-d}E\le_\tau t$ and also $UL^\sigma_{t-d}E>_\tau t$, since $U\big((H^\sigma_{t-d}E)[-1]\big)>_\tau t-2d+\pi$; hence $L^\sigma_{t-d}E=0$, which is the second reverse bound.

Two systems $\sigma,\tau$ on one category are within $b$ if $X\le_\sigma t\Rightarrow X\le_\tau t+b$ and $X\le_\tau t\Rightarrow X\le_\sigma t+b$ for all $X,t$. By mutual orthogonality this is equivalent to \eqref{eq:gpangle} for the identity in either direction. For example $X>_\sigma t$ is right orthogonal to all $Y\le_\tau t-b$ by the implication for $Y$, hence $X>_\tau t-b$. Conversely the upper implication gives the lower one in the reverse direction by the same reasoning.

\begin{proposition}\label{prop:gprigid}
Let $\sigma,\tau$ be phase cuts within $b\le\pi$. If $Z_\sigma=Z_\tau$, their cuts agree. More generally suppose $b<\pi$ and
\begin{equation}\label{eq:gpdelta}
          |Z_\tau(X)-Z_\sigma(X)|\le\delta\,m_\sigma(X)
                               \qquad\text{for all }X .
\end{equation}
The systems are within $h$ whenever
\[
       0<h<b,\qquad h\le1,\qquad h+b\le\pi,\qquad
                          \delta<\sin h\cos(b/2).
\]
For each fixed $b<\pi$ and all sufficiently small $\delta\ge0$ they are within $2\delta$.
\end{proposition}
\begin{proof}
First take $b=\pi$ and equal charges. If $X>_\sigma t$, then $J=L^\tau_tX$ is in $(t-\pi,t]$ for $\tau$. Its complement $H_t^\tau X$ is $>_\sigma t-\pi$, so rotation gives $J>_\sigma t$. Also $J\le_\sigma t+\pi$. A nonzero $J$ would have a common nonzero charge in two disjoint half-open semicircles, by \eqref{eq:gpsector}. This proves $X>_\tau t$. Exchange the two systems, then take orthogonals. This also proves equality for all smaller $b$.

Now take $b<\pi$ and $h$ as in the statement. For $X\le_\sigma t$ take $J=H^\tau_{t+h}X$. We have
\[
     t+h<_\tau J\le_\tau t+b,\qquad
     t+h-b<_\sigma J\le_\sigma t .
\]
The last upper bound follows by rotation, since
\[
    (L^\tau_{t+h}X)[1]\le_\sigma t+h+b-\pi\le t.
\]
For $X>_\sigma t$ take $J=L^\tau_{t-h}X$. Then
\[
     t-b<_\tau J\le_\tau t-h,\qquad
     t<_\sigma J\le_\sigma t+b-h .
\]
Here $(H^\tau_{t-h}X)[-1]>_\sigma t-h-b+\pi\ge t$ gives the strict lower bound.

If $J\ne0$, arguments $u_\sigma,u_\tau$ of $Z_\sigma(J),Z_\tau(J)$ chosen in the indicated intervals satisfy $h\le|u_\sigma-u_\tau|\le2b-h<2\pi-h$. Thus the smaller circular angle is at least $h$. The distance from $Z_\sigma(J)$ to the ray through $Z_\tau(J)$ is at least $\sin h\,|Z_\sigma(J)|$. For an acute angle this follows by perpendicular projection; for an obtuse or right angle the closest point is zero.

Midpoint projection of \eqref{eq:gpintegral} gives $|Z_\sigma(J)|\ge\cos(b/2)m_\sigma(J)$. These inequalities contradict \eqref{eq:gpdelta}, so $J=0$ in both cases; this is \eqref{eq:gpangle} with loss $h$ for the identity.

For $b>0$ first improve the comparison to a fixed $0<h_0<\min(1,b,\pi-b)$ by taking $\delta$ small. Then apply the result with $b$ replaced by $h_0$ and $h=2\delta$ for sufficiently small positive $\delta$, using
\[
    \lim_{\delta\to0}\sin(2\delta)\cos(h_0/2)/\delta=2\cos(h_0/2)>1.
\]
The cases $b=0$ and $\delta=0$ are immediate from the definition and the equal-charge assertion, respectively.
\end{proof}

\subsubsection{Two functors with opposite rotations}\label{sec:gppair}

\sectionopening{Here we specialize the construction of Section~\ref{sec:gpopt} to two exact functors whose charges are rotated in opposite directions.}

Suppose that the preliminary bounds are exactly the simultaneous bounds on $D_0E,D_1E$ in one target system $\tau$. Suppose that a common offset $\gamma$ has then been added to the preliminary and both target systems. In case (1) of Theorem~\ref{thm:gpopt} take $U_i=D_i$, $\delta_0=-\phi,\delta_1=\phi$. Write $\alpha=\gamma-\phi,\ \beta=\gamma+\phi$, with $0\le\phi<\pi/2$. The result has charge
\[
                a_0e^{i\alpha}Z_\tau(D_0E)+
                                  a_1e^{i\beta}Z_\tau(D_1E).
\]
For its bounds the following endpoint implications use the \emph{original} system $\tau$.
\begin{equation}\label{eq:gppair}
 \begin{aligned}
     E\le_\sigma t&\ \Longrightarrow\ D_i E\le_\tau t-\alpha\quad(i=0,1),\\
     D_0E\le_\tau t-\alpha,\quad D_1E\le_\tau t-\beta
                    &\ \Longrightarrow\ E\le_\sigma t,\\
     E>_\sigma t&\ \Longrightarrow\ D_i E>_\tau t-\beta\quad(i=0,1),\\
     D_0E>_\tau t-\alpha,\quad D_1E>_\tau t-\beta
                    &\ \Longrightarrow\ E>_\sigma t .
 \end{aligned}
\end{equation}
Indeed, $H^\rho_{t+\phi}E=0$ for low $E$: a nonzero remainder would have rotated component directions in $(t,t+\pi/2+\phi]$ and $I_t>0$, in a wide triangle. Also $L^\rho_{t-\phi}E=0$ for high $E$: its rotated directions would lie in $(t-\pi/2-\phi,t]$, giving $I_t\le0$, which highness forbids for a nonzero left term. This proves the first and third assertions directly at the endpoints.

In the second assertion $E\le_\rho t+\phi$. For any wide triangle $A\to E\to B$, the component bounds on $A[1]$ after both rotations are at most $t-\pi/2+\phi$. Those on $E$ after both rotations are at most $t$ by hypothesis. Hence the rotated components of $B$ are at most $t$ and are strictly above $t-\pi/2-\phi$ by wideness. They give $I_t(B)\le0$.

For the last assertion $E>_\rho t-\phi$, and the rotated components of $B[-1]$ are strictly above $t+\pi/2-\phi$. Thus the rotated components of $A$ lie in $(t,t+\pi/2+\phi]$ by rotation of the triangle and wideness. If $A\ne0$, some component is nonzero, so $I_t(A)>0$. These are exactly the two required sign conditions.

\subsection{The comparison on products of projective lines}\label{sec:glline}

\sectionopening{In this subsection, we prepare the application of Section~\ref{sec:gppair} to complexes on products of projective lines.}

We construct the phase cuts needed for a later comparison with general graded algebras. Products of lines allow us to add one coordinate at a time using Theorem~\ref{thm:gpopt}(1). The construction and the quantitative use of the height of a complex parameter follow \textit{constantterm} \cite{GLN}. We prove in particular the invariance needed for permutation graphs in arbitrary characteristic.

\subsubsection{Coordinates and box invariants}

\sectionopening{Here we describe the cohomological sizes of Section~\ref{sec:gplocal} on $(\mathbb P^1_k)^r$ in the degrees $\epsilon\in\{0,1\}^r$.}

Let $L_r=(\mathbb P^1_k)^r$. Use the polynomial ring
\[
            T_r=k[x_{j0},x_{j1}:1\le j\le r],\qquad
                            \deg x_{ji}=\mathbf e_j\in\Z^r .
\]
The open charts are the rectangles $\{x_{1i_1}\cdots x_{ri_r}\ne0\}$, $(i_1,\ldots,i_r)\in\{0,1\}^r$. Thus the central elements of Section~\ref{sec:gplocal} for this calculation are the $2^r$ products $x_{1i_1}\cdots x_{ri_r}$, of degree $\mathbf1=(1,\ldots,1)$. The ring $T_r$ satisfies \eqref{eq:gpaxis} since a product raised to a high power can be divided by a monomial of degree $m\mathbf1-g$ in its chosen coordinates.

We use the same localization with coefficients as in that subsection. At $r=0$ take complexes of left $R$-modules and invert maps with null cone cohomology. The covering calculation is then the identity. All limit statements in Section~\ref{sec:gptower} for a single grade hold there by their proofs, omitting the covering replacement.

Equivalently we may use the total of the $r$ two-chart covering calculations, one in each pair. For the comparison use both this complex and the one for the rectangles successively. On an intersection of rectangles, in each pair at least one coordinate is already a unit, so we can insert that index in the corresponding augmented calculation. Conversely on any intersection used by the product of the two-chart calculations, one rectangle has all its chosen coordinates invertible; insert its index. The finite filtrations of Section~\ref{sec:gplocal} prove that the two calculations agree on arbitrary complexes.

We will use the invariants
\begin{equation}\label{eq:glbox}
      B(E)=\sum_{\epsilon\in\{0,1\}^r}
                    \sum_{\ell\in\Z}\lambda H^\ell_\epsilon(E),
       \qquad
      \chi_g(E)=\sum_{\ell\in\Z}(-1)^\ell\lambda H^\ell_g(E)
\end{equation}
with the same bounded range convention on the finite category for the second expression. Call $\{0,1\}^r$ the box at zero. Any translate of this box defines an equivalent size and condition on cohomological ranges. Indeed, the two-element Koszul complex in each coordinate gives a triangle
\begin{equation}\label{eq:glkoszul}
                E(g-\mathbf e_j)\longrightarrow E(g)^{\oplus2}
                              \longrightarrow E(g+\mathbf e_j)
\end{equation}
by exactness on the opens; its maps are the column $(-x_{j1},x_{j0})$ and the linear form $(x_{j0},x_{j1})$. Hence
\[
   n_{g\pm\mathbf e_j}(E)\le 2n_g(E)+n_{g\mp\mathbf e_j}(E),
\]
and ranges grow by at most one cohomological degree at each end. Starting with the box, apply this recurrence in one coordinate at a time to reach any fixed grade.

In particular we control the sizes at the diagonal grades in Proposition~\ref{prop:gpsize}, and the converse bound follows from that proposition. Thus $B$ detects zero, its finite category is exactly the preceding one, and Theorem~\ref{thm:gptower} applies with convergence for $B$. These statements hold for translated boxes as well.

For one line, the two-chart complex of its polynomial algebra at degree $d$ splits according to the exponent pair $(c,d-c)$ of a Laurent monomial. The first chart permits $d-c\ge0$, the second $c\ge0$, and their intersection permits all pairs. If $c,d-c\ge0$ there is one copy of $k$ in cohomological degree zero, represented by the common monomial; if $c,d-c<0$ there is one copy in degree one; otherwise the complex is contractible. These computations, including the splitting into the indicated cohomology and contractible directions, remain valid after tensoring over $k$ with any complex of coefficient modules.

\subsubsection{Removing a line and evaluating}\label{sec:glmono}

\sectionopening{Here we construct the evaluation functors that remove the last projective line in the comparison of Section~\ref{sec:glline}.}

Write $C$ for the two-chart calculation in the last line, with all grades retained, and $\eta_E:E\to CE$ for its augmentation. It is a local equivalence. For an integer $i$ let $D_iE$ be $CE$ in last grade $i$, and set
\[
                   I_iJ=J\otimes_k k[x_{r0},x_{r1}](-i)
\]
for $J$ on the first $r-1$ lines. Both are exact functors on the localized categories. Indeed after inverting a rectangle in the remaining pairs the terms for $D_i$ are obtained by localizations on rectangles of the full product, perhaps followed by one further localization. They have null cohomology on locally null complexes. For $I_i$ the analogous assertion follows by direct sums of copies and localization. We have
\begin{align}
             H_g^\ell(D_iE)&=H_{(g,i)}^\ell(E),&
             D_{i-1}E&\longrightarrow (D_iE)^{\oplus2}
                                        \longrightarrow D_{i+1}E ,
                                           \label{eq:gldefs}\\
             D_i I_i&\simeq 1,& D_0 I_1&=0,\qquad
                                  D_1 I_0\simeq 1^{\oplus2}.
                                           \label{eq:glvalues}
\end{align}
The first line is the product calculation and a triangle from \eqref{eq:glkoszul}. The second follows from the monomial calculation in degrees $0,-1,1$. For $D_iI_i$ we use the isomorphism from the identity given by the constant section. These formulas show that the functors preserve the finite categories.

More precisely $I_i$ is left adjoint to $D_i$. Multiplication gives a natural map
\[
        I_i D_iE\longrightarrow CE,\qquad v\otimes f\longmapsto fv .
\]
Follow it by $\eta_E^{-1}$ in the quotient to obtain the counit. Naturality for complexes gives naturality also for roofs. The unit is the constant section just specified. The composite on $I_iJ$ is the identity by multiplication of that section by $f$.

For the other composite one must identify the two maps $CE\to CCE$ obtained by applying $\eta$ in either order. Write $C$ as tensor with the cochain complex $P$ of the two localizations of the polynomial algebra in the last pair mapping by second minus first to their common localization. Define $P\otimes P\to P$ by coordinatewise multiplication in degree zero and
\[
         (a_0,a_1)\otimes b\longmapsto a_0 b,\qquad
             b\otimes (a_0,a_1)\longmapsto b a_1
\]
in degree one, and zero on degree two. Products use restriction to the intersection when necessary. This is a chain map since
\[
                a_1 c_1-a_0 c_0=(a_1-a_0)c_1+a_0(c_1-c_0).
\]
It takes both insertions of $(1,1)$ to the identity. After tensor with $E$, each insertion is a quasi-isomorphism in every grade. In fact on each entry of the other copy of $P$ one coordinate is already invertible, so the augmented extra direction contracts, and the remaining direction has only two terms. Thus the insertions agree after inversion even upon taking the last grade $i$.

Applying $D_i$ to multiplication after inserting the constant section gives $(\eta_{CE})_i$, whereas $D_i\eta_E$ is $(C\eta_E)_i$. This proves the second unit-counit identity and the adjunction.

The same calculation applies in any order of the lines. Composing the adjunctions shows that for the functor $D_g$ of taking the full covering calculation at a multidegree $g$, the left adjoint is $I_gJ=T_r(-g)\otimes_k J$. In particular for two corners $a,b$ in one translated box,
\begin{equation}\label{eq:glcorner}
       D_b I_a J\simeq
       \begin{cases}
        0&\text{if some } b_j<a_j,\\
        J^{\oplus 2^{\sum_j(b_j-a_j)}}&\text{otherwise}.
       \end{cases}
\end{equation}
This is the product of the preceding three monomial calculations. The context distinguishes removal of one line from evaluation at a multidegree.

\subsubsection{Orthogonality on a translated box}\label{sec:glbox}

\sectionopening{Here we use the evaluation maps of Section~\ref{sec:glmono} to prove orthogonality from cohomology bounds on a translated set of degrees (Lemma~\ref{ed:boxorth}).}

For complexes of coefficient modules at $r=0$ the ordinary cohomological truncations at any integer $n$ descend to the localization. Indeed they induce truncations of cohomology and therefore preserve the inverted arrows. Concretely, the lower truncation of $X$ replaces $X^n$ by $\ker(X^n\to X^{n+1})$ and discards $X^m$ for $m>n$; it respects homotopies by restriction. The upper truncation dually starts with $\operatorname{coker}(X^n\to X^{n+1})$ in degree $n+1$.

The cone of the first inclusion maps by a quasi-isomorphism to the upper complex, as seen from their cohomology. If $H^\ell(X)$ is null for $\ell>n$ and $H^\ell(Y)$ is null for $\ell\le n$, then $\Hom(X,Y)=0$ in the quotient. Replace $Y$ by its upper truncation and in a roof to it replace the source of the forward leg by the lower truncation. This changes that source by an inverted arrow and makes the forward map zero degreewise.

Fix a translated box. Call $A$ bounded above by $n$ on the box if $\lambda H^\ell_\epsilon(A)=0$ for all $\epsilon$ in the box and $\ell>n$, and $B$ strictly above $n$ on the box if $\lambda H^\ell_\epsilon(B)=0$ for all $\epsilon$ in the box and $\ell\le n$.

\begin{lemma}\label{ed:boxorth}
For any translated box and any integer $n$, one has
\begin{equation}\label{eq:glorth}
        A\text{ bounded above by }n,\quad
        B\text{ strictly above }n
                         \quad\Longrightarrow\quad\Hom(A,B)=0
\end{equation}
with both bounds taken on this box.
\end{lemma}
\begin{proof}
Order its corners by increasing sum of coordinates, breaking ties arbitrarily. Starting at $A$, for the current object $Y$ and corner $a$ take the cone of evaluation
\[
                                I_aD_aY\longrightarrow Y .
\]
It clears the corner $a$ by the unit-counit identity, and leaves previously cleared corners unchanged by \eqref{eq:glcorner}. The evaluation source is bounded above by $n$ on the box, so the cone still satisfies this bound. Maps from the evaluation source to $B$ vanish by adjunction and the preceding assertion at $r=0$. Thus a map from $Y$ to $B$ factors through the new cone. The last cone vanishes by detection on the box, proving \eqref{eq:glorth}.
\end{proof}

The box truncation triangle exists also for arbitrary objects. Start with any $Y$ and replace the current $Y$ at each corner by the cone of
\[
                    I_a\,\tau_{\le n}D_aY\longrightarrow Y
\]
using the ordinary lower truncation on coefficient modules. At $a$ only cohomology above $n$ remains, and the earlier corners are unchanged. The final object is strictly above $n$ on the box, and the fibre of the composite to it is bounded above by $n$ by the successive octahedra and \eqref{eq:glcorner}. At every corner this fibre retains the original cohomology through $n$ modulo null modules, by the long exact sequence.

Thus the fibre is finite as soon as these lower cohomology groups have finite length and a common bounded range modulo null modules; no bound on the higher cohomology of the original $Y$ is needed.

On finite objects these triangles give bounded cuts. Both classes are closed under summands, so the orthogonality and triangles identify the mutual orthogonals as in Proposition~\ref{prop:gpatcut}. The shift rule uses thresholds $n\pi\le t<(n+1)\pi$, and boundedness follows from the common finite range on the box of each finite object.

\subsection{A symmetric family of phase cuts}\label{sec:glfamily}

\sectionopening{In this subsection, we construct a symmetric family of phase cuts on the products of projective lines studied in Section~\ref{sec:glline}.}

For $\mathbf z=(z_1,\ldots,z_r)$ with $\Im z_j>0$ write
\[
      \alpha_j=\arg(1-z_j)\in(-\pi,0),\qquad
      \beta_j=\arg z_j\in(0,\pi),\qquad
                      \phi_j=(\beta_j-\alpha_j)/2 .
\]
Then $0<\phi_j<\pi/2$, since
\begin{equation}\label{eq:glarea}
   |1-z_j|\,|z_j|\sin(\beta_j-\alpha_j)
              =\Im\big(\overline{(1-z_j)}z_j\big)=\Im z_j>0 .
\end{equation}
Set
\[
    w_\epsilon(\mathbf z)=
        \prod_{\epsilon_j=0}(1-z_j)\prod_{\epsilon_j=1}z_j,\qquad
    a_j^-=\min(|1-z_j|,|z_j|),\quad
    a_j^+=\max(|1-z_j|,|z_j|).
\]

\begin{theorem}\label{thm:glfamily}
The finite category on $L_r$ admits phase cuts indexed by $\mathbf z$, with
\begin{align}
        Z_{\mathbf z}(E)&=\sum_{\epsilon\in\{0,1\}^r}
                               w_\epsilon(\mathbf z)\chi_\epsilon(E),
                                                     \label{eq:glcharge}\\
    \left(\prod_{j=1}^r a_j^-\cos\phi_j\right) B(E)
             &\le m_{\mathbf z}(E)
                    \le \left(\prod_{j=1}^r a_j^+\right) B(E).
                                                     \label{eq:glmass}
\end{align}
At fixed parameters, common phase bounds give common cohomology ranges on the box. The cuts are continuous in the comparison of Section~\ref{sec:gprigid} and equivariant under simultaneous permutation of the factors and parameters. The bounds on $E(g)$ at $\mathbf z$ equal those on $E$ at $\mathbf z+g$ for $g\in\Z^r$. In particular the angular loss of twisting by $g$ at $\mathbf z$ is at most
\begin{equation}\label{eq:glturn}
                          4\sum_{j=1}^r |g_j|/\Im z_j .
\end{equation}
\end{theorem}

\subsubsection{Induction on the number of factors}

\sectionopening{Here we apply the two rotations of Section~\ref{sec:gppair} successively to obtain the charge and mass bounds in $r$ factors.}

At $r=0$ use the ordinary cuts of Section~\ref{sec:glbox}, giving angle $j\pi$ to cohomological degree $j$. Take charge $\sum_j(-1)^j\lambda H^j(E)$. An interval of width $<\pi$ contains at most one angle $j\pi$, and a nonzero object with phases there has $\lambda H^j(E)>0$ for that $j$. Thus this is a charge, with mass $\sum_j\lambda H^j(E)$ by the definition of variation.

Assume the construction for $r-1$ factors with resulting cuts $\tau$. Define the preliminary bounds on $E$ by requiring them on both $D_0E$ and $D_1E$ in $\tau$. To construct a preliminary triangle at $t$, form the successive cones
\[
           I_0 L_t^\tau D_0E\longrightarrow E\longrightarrow E',
           \qquad
           I_1 L_t^\tau D_1E'\longrightarrow E'\longrightarrow E''
\]
using adjunction. By \eqref{eq:glvalues}, $D_0 E'\simeq H_t^\tau D_0E$, $D_0 E''\simeq D_0 E'$ and $D_1 E''\simeq H_t^\tau D_1 E'$. Thus $D_0E'',D_1E''>_\tau t$, the strict preliminary lower bound. The fibre of $E\to E''$ is an extension of the second evaluation source by the first. Both sources have both images $\le_\tau t$ by \eqref{eq:glvalues}. Both are left orthogonal to all objects with images $>_\tau t$ by adjunction.

If $D_0E,D_1E\le_\tau t$, then $D_0E'',D_1E''\le_\tau t$ by rotation, so $E''=0$ by detection on the box at zero. Consequently all preliminarily lower objects have the required orthogonality, and we have cut triangles for all $E$. Closure under summands identifies the mutual orthogonals. Nesting and shifting follow from the definitions. The two images are individually bounded and together they give exactly the terms of the box sum $B$ in \eqref{eq:glbox}. Hence preliminary bounds are finite on each object and common preliminary bounds give common cohomological ranges.

Use the last parameter $z=z_r$, with $\alpha,\beta,\phi$ its angles. Add $\gamma=(\alpha+\beta)/2$ to all preliminary and target angles. Take $U_i=D_i$, $a_0=|1-z|$, $a_1=|z|$, $\delta_0=-\phi,\delta_1=\phi$, $e=0$ in Theorem~\ref{thm:gpopt} (the coefficients $a_i$ here refer to that theorem). The hypotheses \eqref{eq:gpprelim} hold by construction.

The function $M$ is comparable with $B$ by the preceding induction step and the two positive coefficients. It detects zero and the required convergence follows from Theorem~\ref{thm:gptower} and Section~\ref{sec:glline}. Thus we obtain charge
\[
                 (1-z)Z_\tau(D_0E)+z Z_\tau(D_1E).
\]
This is \eqref{eq:glcharge}. The two bounds $\cos\phi\,M\le m_{\mathbf z}\le M$ give exactly \eqref{eq:glmass} by induction. Formula \eqref{eq:gpcompare} transfers common bounds to preliminary ones and hence gives common ranges. We have proved this much for any chosen ordering of the factors.

\subsubsection{Independence of the ordering}

\sectionopening{Here we use the rigidity theorem of Section~\ref{sec:gprigid} to prove that the cuts are independent of the order of the factors.}

For the last line in the chosen construction, \eqref{eq:gppair} gives
\begin{equation}\label{eq:glpair}
 \begin{aligned}
     E\le_{\mathbf z} t
        &\ \Longrightarrow\ D_0E,\ D_1E\le_\tau t-\alpha,\\
      D_0E\le_\tau t-\alpha,\quad D_1E\le_\tau t-\beta
        &\ \Longrightarrow\ E\le_{\mathbf z}t .
 \end{aligned}
\end{equation}
Consider two nearby tuples with respective last angles $\alpha,\beta$ and $\alpha',\beta'$. If the two preceding systems are within $\eta$, then \eqref{eq:glpair} bounds the new systems within
\[
                   \eta+\max(\beta'-\alpha,\beta-\alpha').
\]
Indeed in the first direction both components are bounded by $t-\alpha+\eta$ in the second preceding system, which suffices for the new bound $t-\alpha+\eta+\beta'$. The other direction interchanges the parameters. By induction on the number of lines and continuity of the individual arguments this gives a fixed local bound $b<\pi$ near every tuple, since $\beta-\alpha<\pi$. Moreover \eqref{eq:glcharge} gives
\[
   |Z_{\mathbf z'}(E)-Z_{\mathbf z}(E)|
       \le B(E)\max_\epsilon
                        |w_\epsilon(\mathbf z')-w_\epsilon(\mathbf z)|.
\]
At the fixed tuple the lower bound in \eqref{eq:glmass} converts this to \eqref{eq:gpdelta} with $\delta\to0$. Proposition~\ref{prop:gprigid} proves continuity. This induction starts with the constant system in zero factors.

Iterating \eqref{eq:glpair} in either direction gives
\begin{equation}\label{eq:glbounds}
 \begin{aligned}
 E\le_{\mathbf z} t
    &\ \Longrightarrow\ H_\epsilon^\ell(E)\text{ null whenever }
                      \ell\pi>t-\sum_j\alpha_j,\\
 H_\epsilon^\ell(E)\text{ null whenever }\ell\pi>u
    &\ \Longrightarrow\ E\le_{\mathbf z}u+\sum_j\beta_j ,
 \end{aligned}
\end{equation}
where each cohomology condition uses all corners. For the second inequality, at the last step both images satisfy the same upper bound $u+\sum_{j<r}\beta_j$, so adding $\beta_r$ suffices for both hypotheses.

For $z_j=1/2+iy$ with $y>0$ sufficiently small, $\sum_j(\beta_j-\alpha_j)<\pi$. By \eqref{eq:glbounds} any two orders then give systems within $\pi$. They have the same charge and hence agree. The locus of agreement is open by continuity and the same equal-charge assertion of Proposition~\ref{prop:gprigid}. It is also closed, since at a limit point the two systems are within arbitrarily small bounds by continuity and addition of comparison bounds.

The product of the open upper half-planes is convex, so all orders agree everywhere. Relabelling coordinates transports the construction to the corresponding order for the relabelled tuple. Indeed the evaluation functors and preliminary bounds transport under this relabelling, and the new classes at each threshold are defined by \eqref{eq:gpwide} and the two signs, independently of the choices in the attainment argument. This proves permutation equivariance.

\subsubsection{Shifts and changes in the real part}\label{sec:gltwist}

\sectionopening{Here we relate integral twists to translations of the parameters in Section~\ref{sec:glfamily} and bound the resulting change of phase.}

Choose a coordinate and place it last. Varying only the last parameter, write $z$ for that coordinate and $E(-1)$ for twisting by $-\mathbf e_r$. The charge of $E(-1)$ at $z+1$ equals that of $E$ at $z$, since \eqref{eq:gldefs} gives
\[
             Z_\tau(D_{-1}E)=2Z_\tau(D_0E)-Z_\tau(D_1E).
\]
Write $\alpha',\beta'$ for the angles at $z+1$. We have $\alpha'=\beta-\pi$ and $\beta'<\beta$, the latter since adding a positive real number decreases the argument in the upper half-plane.

If $E\le_z t$, the first implication in \eqref{eq:glpair} and the triangle of \eqref{eq:gldefs} give
\[
                  D_{-1}E\le_\tau t-\alpha+\pi,\qquad
                  D_0E\le_\tau t-\alpha.
\]
Since $\beta-\alpha<\pi$, we have $-\alpha\le-\alpha'$ and $-\alpha\le\pi-\beta'$, so $E(-1)\le_{z+1} t+\pi$ by the second implication. Conversely $E(-1)\le_{z+1}t$ gives $D_{-1}E,D_0E\le_\tau t+\pi-\beta$. By the same triangle $D_1E$ satisfies that bound too. Hence $E\le_z t+\pi$. The cuts transported along the twist are therefore within $\pi$ and have equal charges, so they agree by Proposition~\ref{prop:gprigid}. Apply this in either direction and in each coordinate to get the asserted translation rule for arbitrary $g$.

It remains to estimate a real change of parameter. Set
\[
   y=\Im z,\quad a_0=|1-z|,\quad a_1=|z|,\quad
   X_i=m_\tau(D_iE),\quad m=m_{\mathbf z}(E),\quad
   D=|Z_\tau(D_1E)-Z_\tau(D_0E)|.
\]
Subtracting each component charge from the total gives $a_1D\le m+X_0$ and $a_0D\le m+X_1$, so
\[
             2a_0a_1D\le (a_0+a_1)m+a_0X_0+a_1X_1 .
\]
Now $y\le a_i$ and $y\le2a_0a_1\cos\phi$ by \eqref{eq:glarea}. Also $\cos\phi\,(a_0X_0+a_1X_1)\le m$. Multiplying by $y/(2a_0a_1)$ gives $yD\le2m$. For a horizontal step of real length $|h|$ the charge change has modulus $|h|D$, so \eqref{eq:gpdelta} holds with $\delta=2|h|/y$.

On any compact horizontal segment, all sufficiently short steps start and end at systems within $1$: otherwise two sequences of points with separations tending to zero would have subsequences converging to a common point, and both systems would eventually be within $1/2$ of the limiting system, contradicting continuity. Proposition~\ref{prop:gprigid} with $b=1$ thus gives a bound $4|h|/y$ on short steps.

Subdivide the segment and add the bounds. The translation rule and successive changes in the coordinates prove \eqref{eq:glturn} and complete Theorem~\ref{thm:glfamily}.

\subsection{Comparison by ordered roots of a binary form}\label{sec:glsheaf}

\sectionopening{In this subsection, we compare the graded complexes of Section~\ref{sec:gplocal} with complexes on products of lines by ordering the roots of a binary form.}

We construct the exact comparison functor and compute the cohomology of its values at the box grades with all multiplicities. The ordered-root method and the use of coinduction are due to \textit{constantterm} \cite{GLN}. We use incidence divisors to obtain the calculation, including the case in which the residue characteristic divides the degree of the cover.

\subsubsection{Polynomial coordinates and sheaves}

\sectionopening{Here we interpret the diagonal degrees of Section~\ref{sec:gplocal} as twists of a complex on $\mathbb P^r$.}

Take $k$ infinite and use $\mathcal B,h,z_0,\ldots,z_r$ of Section~\ref{sec:gplocal}. The polynomial ring
\[
                      S=k[Z_0,\ldots,Z_r],\qquad \deg Z_i=1
\]
acts on the diagonal of $E$ by $Z_i\mapsto z_i$. Denote by $D(E)$ the resulting complex on $\mathbb P^r$ from $\bigoplus_{l\in\Z}E_{lh}$. No algebraic independence of the $z_i$ is required. One has $D(E)[1/Z_i]_l=E[1/z_i]_{lh}$. Hence $D$ is exact on the localizations and
\begin{equation}\label{eq:gldiag}
                         H_l^j(D(E))=H_{lh}^j(E).
\end{equation}
This argument uses the full diagonal, including negative grades.

Here and on $L_r$ we may use quasi-coherent sheaves with commuting coefficient action in place of the graded description, also before restriction to the finite category and for arbitrary coefficient modules. Sheafification takes the degree-zero module after localization on each coordinate chart and glues by the further localizations.

It is exact, and taking a twist before this operation corresponds to tensoring with its line, by using the chosen coordinates as units in their degrees. In the sheaf description we invert maps whose cones have null cohomology of sections on all standard affine charts. The condition is unchanged on a finite covering by principal refinements: in one direction by exactness of localization and the filtered-colimit property; in the other because a module injects into the sum of its localizations on such a cover (an element of the kernel is killed by a power of each covering function, and these powers still generate the unit ideal).

Conversely take the total covering complex of sections in each twist and sum over all twists, with the action by multiplication of sections. This takes inverted arrows to inverted arrows, since on all intersections the cone has null cohomology, hence the new graded cone already has null cohomology grade by grade. When starting from a graded object the composite is its covering replacement.

When starting from a sheaf complex the sheafification of the result is the covering resolution by restrictions pushed forward from the affine intersections. Indeed localizing the graded term for an intersection at a new chart coordinate and taking grade zero gives sections over the smaller intersection with that chart. To see this trivialize the involved twists by the coordinates already inverted.

The forward system along the new coordinate is then multiplication by its ratio to a trivializing section, exactly the corresponding principal localization. On each new chart the augmentation of this resolution is a quasi-isomorphism by insertion of its index. This proves the two descriptions equivalent by natural augmentations.

All these calculations can equivalently be made with modules on affine charts supplied with the identifications on overlaps. On an affine scheme covered by finitely many principal opens, compatible modules are recovered by taking tuples of sections agreeing on pairwise intersections. Localize this kernel at any one of the covering functions. The member indexed by this function now covers the whole localized chart, so the kernel identifies with the given module there.

This proves descent and shows that exactness can be checked after the indicated finite localizations. It also justifies changing finite affine covers on the polynomial spaces. On each affine intersection one may refine by principal opens, or use the two orders of the covering calculation as in Section~\ref{sec:gplocal}. All auxiliary covering directions are finite. In particular the equivalences commute with direct sums.

\subsubsection{The finite map and its right adjoint}

\sectionopening{Here we compute the right adjoint to direct image for the finite map from the product of lines of Section~\ref{sec:glline} to $\mathbb P^r$.}

Identify $\mathbb P^r$ with binary forms of degree $r$ up to scalar. Map $L_r$ to it by multiplying $r$ nonzero linear forms,
\[
                     \pi_r:L_r\longrightarrow\mathbb P^r .
\]
A linear form up to scalar can equally be specified by its root in $\mathbb P^1$, using a fixed basis to make this identification. We have $\pi_r^*\mathcal O(1)=\mathcal O(\mathbf1)$ by the multidegrees of the coefficients and absence of a common zero.

\begin{lemma}\label{lem:glroots}
The map $\pi_r$ is finite locally free of rank $r!$.
\end{lemma}
\begin{proof}
Start with the point at $r=0$. At step $n$ apply $\pi_{n-1}$ to the previous entries and then multiply the resulting form by the last linear factor. The last map identifies its domain $\mathbb P^1\times\mathbb P^{n-1}$ with
\[
    X_n=\{(a,F)\in\mathbb P^1\times\mathbb P^n:F(a)=0\}
\]
over $\mathbb P^n$. Indeed, where one coefficient of the proposed linear factor is a unit we may divide by the monic factor in the corresponding affine variable, and the incidence equation kills the remainder. This produces the inverse over rings. The quotient coefficients generate the unit ideal locally since the original coefficients do. Uniqueness of the quotient, up to the prescribed change of scalar, gives compatibility.

Over the open where $F$ is nonzero at a specified rational point, choose that point as infinity. The root lies on the affine line and after normalization satisfies a monic equation of degree $n$. The powers through $n-1$ are a free basis over this open, by monic division. Since $k$ is infinite there are $n+1$ distinct rational points, and their opens cover, since a nonzero degree $n$ form cannot have all those roots over any extension field. Thus the last map is finite locally free of rank $n$. Base change and composition give the assertion.
\end{proof}

Write $\pi=\pi_r$. Over a base affine chart with ring $A$ and finite locally free algebra $B$ for the inverse image, the direct image $\pi_*$ forgets from $B$ to $A$. It has exact right adjoint
\[
             \pi^!N=\Hom_A(B,N),\qquad
                      (b f)(b')=f(bb').
\]
Evaluation at $1$ gives the adjunction, with inverse $v\mapsto(m\mapsto(b\mapsto v(bm)))$. Both formulas respect the commuting $R$-action, differentials and homotopies. Finite projectivity gives compatibility with restriction and direct sums, so the formulas glue. Both functors preserve the inverted arrows. Locally $\pi^!$ is a finite direct sum on underlying modules, and for $\pi_*$ one checks nullity on affine inverse images refined by principal charts. The unit, counit and triangle identities therefore descend to the localization. Define
\begin{equation}\label{eq:glcoind}
                                 U=\pi^!D .
\end{equation}
If $J$ is an invertible $B$-module there is a natural identification
\begin{equation}\label{eq:gllineadj}
          J\otimes_B\Hom_A(B,N)\simeq\Hom_A(J^{-1},N),
         \qquad v\otimes f\longmapsto(\ell\mapsto f(\ell(v))).
\end{equation}
This follows for a free module of rank one directly, or for arbitrary $J$ by taking a direct summand of a finite free module and applying the formula for its evaluation against its dual. Tensoring by an invertible module from the base also commutes with coinduction, as is seen in a local trivialization.

\subsubsection{Multiplicity of each diagonal grade}

\sectionopening{Here we calculate the multiplicity of each diagonal degree in the box invariants of Section~\ref{sec:glline} after coinduction.}

\begin{proposition}\label{prop:glbasis}
For each $\epsilon\in\{0,1\}^r$ there are integers $a_{\epsilon,d}\ge0$ with
\begin{equation}\label{eq:glsplit}
          \pi_*\mathcal O(-\epsilon)\simeq
               \bigoplus_{d=0}^r\mathcal O(-d)^{a_{\epsilon,d}},
           \qquad \sum_d a_{\epsilon,d}=r! .
\end{equation}
For each $d$ at least one corner has $a_{\epsilon,d}>0$. With these splittings we have the following cohomology calculation on representatives for $l\in\Z$,
\begin{equation}\label{eq:glsplitcoh}
                H_{l\mathbf1+\epsilon}^j(UE)\simeq
                    \bigoplus_{d=0}^r (H_{(l+d)h}^j(E))^{a_{\epsilon,d}} .
\end{equation}
In particular $U$ detects zero, preserves and reflects finiteness, and
\begin{equation}\label{eq:glsizetransfer}
                          n(E)\le B(UE)\le 2^r r!\, n(E).
\end{equation}
The box range on $UE$ and the cohomological range of $E$ at the grades $0,h,\ldots,rh$ agree.
\end{proposition}
\begin{proof}
At step zero there is one copy at index zero. Suppose a summand $\mathcal O(-d)$, $0\le d\le n-1$, has already been obtained on $\mathbb P^{n-1}$. The last factor $\mathcal O(-\epsilon_n)$ changes its contribution on $X_n$ to
\[
              \mathcal O_{X_n}(m,0)\otimes q^*\mathcal O(-d),
           \qquad m=d-\epsilon_n,\qquad q:X_n\to\mathbb P^n .
\]
Indeed the hyperplane line pulls back to bidegree $(1,1)$ on the product of the chosen root with the residual form. The preceding summands pull back through the extra factor since finite direct image on products is ordinary extension of the coefficient ring on affine charts.

We have $-1\le m\le n-1$. The incidence equation has bidegree $(n,1)$ on $\mathbb P^1\times\mathbb P^n$, so multiplication by it gives
\[
  0\to\mathcal O(m-n,-1)\to\mathcal O(m,0)
          \to\mathcal O_{X_n}(m,0)\to0 .
\]
The injection follows locally since the product is integral and the form is nonzero. Calculate on the two charts of the first factor over each base affine chart. The first line bundle has no degree-zero sections in that direction, the second has no first cohomology, and the monomial count of Section~\ref{sec:glline} gives
\[
          0\to\mathcal O^{m+1}\to q_*\mathcal O_{X_n}(m,0)
                          \to\mathcal O(-1)^{n-m-1}\to0 .
\]

This sequence splits. Local splittings exist on the standard charts and their differences are a covering $1$-cocycle in copies of $\mathcal O(1)$. To calculate cohomology of $\mathcal O(t)$ on $\mathbb P^n$, fix a Laurent monomial of total degree $t$. It occurs precisely on intersections indexed by nonempty sets containing all indices of its negative exponents.

With no negative exponents the complex has just one copy of $k$ in degree-zero cohomology, by contracting its augmentation. With a nonempty proper set of negative indices insert an index outside this set to contract the summand. If all exponents are negative there is only the term in degree $n$, and this requires $t\le -n-1$. This proves the needed vanishing of first cohomology, so the splittings may be adjusted by a $0$-cochain to agree. It proves also the vanishing of all cohomology for $-n\le t\le-1$ and of positive cohomology for $t\ge0$.

Thus the index $d$ produces indices $d,d+1$ with multiplicities $m+1,n-m-1$, of sum $n$, and induction proves \eqref{eq:glsplit}. To obtain a final index $d$, take $\epsilon=(1,\ldots,1,0,\ldots,0)$ with $d$ entries equal to one. At each of the first $d$ steps the increasing branch has multiplicity one, since $m=n-2$. Thereafter the stationary branch has multiplicity $d+1$.

By \eqref{eq:gllineadj}, pushing $\mathcal O(\epsilon)\otimes\pi^!D(E)$ down gives the sheaf Hom from $\pi_*\mathcal O(-\epsilon)$ to $D(E)$. A twist by $l\mathbf1$ adds $l$ on the base. Sections on the inverse images of the base opens compute the covering cohomology since these inverse images and their intersections are affine. Now \eqref{eq:glsplit} and \eqref{eq:gldiag} give \eqref{eq:glsplitcoh}, naturally in the chosen complexes.

In the quotient the induced lengths and ranges are independent of representatives as in Section~\ref{sec:gplocal}. At $l=0$ each grade $dh$, $0\le d\le r$, occurs, and there are $2^r r!$ terms in total with multiplicity. This proves \eqref{eq:glsizetransfer}, the range equality and detection by Proposition~\ref{prop:gpsize}.
\end{proof}

Consequently the pullback along $U$ of the charge in \eqref{eq:glcharge} has the finite expression
\begin{equation}\label{eq:glcoeff}
       Z_{\mathbf z}(UE)=\sum_{d=0}^{r}c_d\chi_{dh}(E),
                  \qquad c_d=\sum_{\epsilon\in\{0,1\}^r}
                       a_{\epsilon,d}w_\epsilon(\mathbf z).
\end{equation}
The coefficients are independent of the algebra and the coefficient category for fixed $r,\mathbf z$. We have used no averaging over a permutation group.

\subsection{The left adjoint and its effect on phase bounds}\label{sec:glfree}

\sectionopening{In this subsection, we construct the left adjoint of the comparison functor of Section~\ref{sec:glsheaf} and bound its effect on phases.}

We need the comparison $U$ of \eqref{eq:glcoind} also on objects outside the finite category. In particular the left adjoint used to build cuts may have infinite values of the cohomological sizes. For the rest of this subsection assume, in addition to \eqref{eq:gpaxis}, that
\begin{equation}\label{eq:glregular}
              H^j_l(D(\mathcal B))=0
                    \quad(j>0,\ l\ge m_0)
\end{equation}
for some integer $m_0$. Here $\mathcal B$ is regarded as a complex of $k$-spaces and the vanishing is actual, not modulo null modules.

\begin{theorem}\label{thm:glfree}
On the categories of all complexes localized as in Section~\ref{sec:gplocal}, $U$ admits an exact left adjoint $G$. There is a finite set $\mathcal T\subset\Z^r$, depending only on $r$ and $m_0$, such that for every complex $J$ on $L_r$ the object $UGJ$ can be built by extensions, sums, cohomological shifts $[i]$ for $i\ge0$ and taking summands from
\[
                        (wJ)(t),\qquad
              w\text{ a permutation of the factors},\quad t\in\mathcal T.
\]
\end{theorem}
We follow the free extension and permutation filtration argument of \textit{constantterm} \cite{GLN}. We give a finite calculation with line bundles for the effect of \eqref{eq:glregular} and a calculation by Cartier divisors of the graph terms.

\subsubsection{Derived extension along the central coordinates}

\sectionopening{Here we derive extension of scalars along the central polynomial action of Section~\ref{sec:gplocal} and descend the adjunction to the localization.}

First invert ordinary quasi-isomorphisms of complexes of graded modules, retaining the $R$-action. This is an intermediate localization, since quasi-isomorphisms are local equivalences. The same quotient argument as in Section~\ref{sec:gplocal} applies with ordinary acyclic complexes. Before any localization, extension $P\mapsto\mathcal B\otimes_S P$ is left adjoint to taking the diagonal, with a generator in $S$-degree $l$ placed in $\mathcal B$-degree $lh$.

Indeed the image of $1\otimes v$ under a graded map lies in the diagonal and determines that map, with $S$-linearity exactly the balancing relation. No flatness over $S$ is imposed.

For a complex $N$, possibly unbounded, of graded $S$-modules with coefficient action, choose a map $P\to N$ constructed by successively adding graded free generators over $S\otimes_k R$ as follows. At the first stage send one generator with zero differential to each homogeneous cycle of $N$, using the same internal and cochain degrees.

At each stage, for every homogeneous cycle $x$ mapping to $dy$ in $N$, choose such a homogeneous $y$ and adjoin $e$ of the same internal degree as $x$ and cochain degree one lower, with $de=x$ and $e\mapsto y$. The inclusions split on underlying graded modules. Every cycle in the union $P$ occurs at a finite stage by finite support, so every kernel class dies at the next stage. Since the first stage hits every homogeneous cycle of $N$, $P\to N$ is a quasi-isomorphism.

Any map of complexes $f:P\to K$ with $K$ acyclic is null-homotopic. If a homotopy $h$ is given on the earlier stages and $x$ is a new generator, then $f(x)-h(dx)$ is a cycle by the homotopy equation in those stages. Choose $h(x)$ to be a primitive of this cycle in the given internal degree. This starts with the generators of the first stage and is compatible with all inclusions.

The same proof works for $\mathcal B\otimes_S P$ over $\mathcal B\otimes_k R$, since the extension has the same construction by free generators. In particular maps out of either complex in the derived category are represented uniquely up to homotopy. Indeed a quasi-isomorphism of targets induces a bijection of the homotopy classes of maps from it, by the Hom sequence and the acyclicity of the cone and its shifts.

For a roof one can therefore lift the identity along its backward leg up to homotopy, and equality after refinement implies equality already before refinement.

The ordinary adjunction on these resolutions now gives the derived left adjoint $L$, computed by $\mathcal B\otimes_S P$. Indeed maps to a complex $E$ are identified naturally with homotopy classes $P\to D(E)$, where here $D$ denotes the graded diagonal before sheafification. Thus each chosen object represents the required functor, and maps on $L$ are obtained by applying extension to lifts between the resolutions.

This also proves exactness on triangles. The cone of a lifted map between resolutions admits only null-homotopic maps to acyclic complexes and their shifts, by the Hom sequence, and so does its extension, by the same argument. Hence it computes the adjoint on the cone, and its extension is the corresponding cone.

Tensor property of $P$: $-\otimes_S P$ takes acyclic complexes to acyclic complexes, using direct-sum totalization. On each successive quotient of the generator filtration this follows from freeness over $S$ after choosing a vector space basis of $R$. The assertion passes to the finite steps by the graded splittings and exact cohomology sequences, and to the union by exactness of filtered colimits.

On a coordinate chart the same filtration gives free modules in grade zero by trivializing the shifts, so the property holds there as well.

Consequently we have, before the length quotient, the formula
\begin{equation}\label{eq:gldiagfree}
                    D(LN)\simeq D(\mathcal B)
                                     \otimes_{\mathcal O}^{\mathbf L} \widetilde N
                   \qquad\text{on }\mathbb P^r .
\end{equation}
Here $\widetilde N$ denotes sheafification, and the right side is computed by ordinary tensor with $\widetilde P$. In fact the diagonal of $\mathcal B\otimes_S P$ in grade $l$ uses just the grades $(l-j)h$ of $\mathcal B$ paired with $P_j$. The balancing relations are the same as on the diagonal because $h$ has infinite order. On each chart the degree-zero tensor calculation follows by moving powers of the invertible coordinate between the factors. These descriptions commute with differentials and localize compatibly.

\subsubsection{A finite range of line bundles}\label{sec:glproj}

\sectionopening{Here we use the cohomology vanishing of Section~\ref{sec:glfree} to express the diagonal complex in terms of a finite range of line bundles.}

In the ordinary derived category on $\mathbb P^r$ the complex $D(\mathcal B)$ can be built by finitely many extensions from direct sums of
\begin{equation}\label{eq:glbuilding}
               \mathcal O(-l)[i],\qquad
                  m_0\le l\le m_0+r,\quad i\ge0 .
\end{equation}
Only finitely many cohomological shifts are needed, although the multiplicity at one shift may be infinite.

For a complex $Y$ on $\mathbb P^r$ use the evaluation
\[
        \mathcal O(-l)\otimes_k C_l(Y)\longrightarrow Y
\]
where $C_l(Y)$ is the finite covering total complex of $Y(l)$ computing its cohomology over $k$. It is constructed by multiplication into the covering replacement and inversion of the augmentation, exactly as in Section~\ref{sec:glmono}. Taking sections at twist $l$ of this evaluation gives a quasi-isomorphism. Indeed the constant section of $\mathcal O$ identifies the section complex on the left up to quasi-isomorphism with $C_l(Y)$ by the monomial calculation in Proposition~\ref{prop:glbasis}.

The two augmentations to the doubled covering complex agree after inversion. In the calculation $P$ of the polynomial ring on all $r+1$ coordinates the multiplication
\[
      (a\cdot b)_{i_0\ldots i_{j+k}}=
              a_{i_0\ldots i_j}\, b_{i_j\ldots i_{j+k}}
                           \qquad(a\in P^j,\ b\in P^k)
\]
uses restriction of both sections to the full intersection in that entry. It defines a map of complexes from the tensor product. In the alternating differential the last deletion in the first factor and the first deletion in the second give the same product with opposite signs, leaving precisely the deletions in the displayed formula. This map is a left inverse to both insertions of the unit.

Each insertion is a quasi-isomorphism after tensor with the original graded complex by contraction in the other direction, as in Section~\ref{sec:glmono}. This proves the evaluation assertion.

Start with $Y=D(\mathcal B)$ and process $l=m_0,\ldots,m_0+r$ in increasing order. Replace $Y$ by the cone of the evaluation at each step. The source has zero cohomology at previously treated twists by the vanishing for $\mathcal O(-j)$, $1\le j\le r$. It has no positive cohomology at any of the remaining twists if $C_l(Y)$ has none, by the calculation for nonnegative line twists.

Here tensor over $k$ with an arbitrary complex of vector spaces can be computed by splitting it into its cohomology and contractible summands, using complements to cycles and boundaries. Thus by \eqref{eq:glregular} and the long exact sequences the cohomology at all remaining twists keeps its nonpositive range. Each step clears the cohomology at its own twist. The original complex is bounded, and all $C_l(Y)$ used during the construction have bounded cohomology by the finite coverings and the finitely many steps.

Each source is therefore a sum of the form \eqref{eq:glbuilding}. The final cone vanishes: its cohomology at the $r+1$ consecutive twists vanishes, so the Koszul recurrence for the projective coordinates gives vanishing in all twists, and the covering augmentation detects zero. This is the ordinary zero-module version of Proposition~\ref{prop:gpsize} with a diagonal shift. Reading the triangles backwards proves the assertion.

Apply the construction inside \eqref{eq:gldiagfree}. Tensoring with $\widetilde P$ preserves the triangles by its tensor property and commutes with sums. Thus $D(LN)$ can be built on the same pattern from $\widetilde N(-l)[i]$. If $N$ is locally null, so is this complex by the closure under sums and triangles. Consequently $LN$ is locally null in every grade, since its diagonal covering cohomology is null by \eqref{eq:gldiag} and Proposition~\ref{prop:gpsize} detects zero.

Hence $L$ preserves local equivalences. The diagonal restriction also preserves them, by localization in the individual grades. Both functors descend and their unit and counit descend as well, since each naturality square for an inverted arrow gives the corresponding square for its inverse. We obtain the adjunction after localization. Composing with the finite direct image gives
\begin{equation}\label{eq:glleft}
                 G=L\pi_*,\qquad G\dashv U=\pi^!D.
\end{equation}
The sheaf and graded descriptions are interchanged here by Section~\ref{sec:glsheaf}. The remaining calculation in Theorem~\ref{thm:glfree} is to express $\pi^!\pi_*J$ using finitely many twists and permutations. In fact $\pi^!$ is exact and commutes with sums, and a base twist $-l$ becomes $-l\mathbf1$.

\subsubsection{The dual of the finite algebra}\label{sec:gldual}

\sectionopening{Here we compute the relative dualizing line of the ordered root map of Section~\ref{sec:glsheaf} by adjoining one root at a time.}

For a single incidence step $q:X_n\to\mathbb P^n$ of Lemma~\ref{lem:glroots} we claim
\begin{equation}\label{eq:gldual}
          q^!\mathcal O_{\mathbb P^n}\simeq
                               \mathcal O_{X_n}(n-2,1).
\end{equation}
On $\mathbb P^1\times\mathbb P^n$ use the sequence
\[
   0\longrightarrow\mathcal O(-2,0)
       \longrightarrow\mathcal O(n-2,1)
       \longrightarrow\mathcal O_{X_n}(n-2,1)
       \longrightarrow0 .
\]
The connecting map in the first direction gives a functional on the direct image of the last term with values in $\mathcal O_{\mathbb P^n}$, choosing the generator of $H^1(\mathbb P^1,\mathcal O(-2))$ from the monomial calculation. Multiplying by functions on $X_n$ and applying the functional defines the map to the dual module in \eqref{eq:gldual}. We check perfectness, also in the presence of multiple roots.

Over an affine base open where the defining form is a unit at the chosen infinity, normalize the polynomial to a monic $f(z)$ of degree $n$. The cover by the affine line and the open where $f$ does not vanish computes the same cohomology. Both are affine, and the second contains infinity. Trivialize over the first open. A section on the finite scheme is given by a polynomial $g$ of degree $<n$ over the base ring.

Lift it by $g$ on the affine line and by zero on the second open. The difference gives the class of $g/f$ on the intersection, up to sign and change of trivialization by a base unit. In this trivialization the coefficient of $z^{-1}$ in expansion at infinity vanishes on polynomials and on sections of $\mathcal O(-2)$ over the second open, whose expansions have exponents at most $-2$.

This coefficient defines an isomorphism on first cohomology: it is surjective since $z^{n-1}/f$ has coefficient one, and the module is free of rank one by the two-coordinate calculation.

The functional thus extracts the coefficient of $z^{n-1}$ in $g$ up to a unit. The pairing matrix of the bases $1,z,\ldots,z^{n-1}$ and $z^{n-1},\ldots,z,1$ is lower triangular with units on the diagonal. This proves \eqref{eq:gldual} on a cover, and the original connecting map is global.

For successive finite locally free algebras $A\to B\to C$ the identification
\[
            \Hom_A(C,A)=\Hom_B(C,\Hom_A(B,A))
\]
is the adjunction of Section~\ref{sec:glsheaf}. Since $C$ is finite projective over $B$, the right side is $\Hom_B(C,B)\otimes_B\Hom_A(B,A)$. Thus the successive dual lines multiply after pullback. On $\mathbb P^1\times\mathbb P^{n-1}$ the line of \eqref{eq:gldual} has bidegree $(n-1,1)$, since the total form is the product of the chosen line and the residual form.

Pulled back to the ordered factors it adds one to each previous entry and $n-1$ at the new entry. Induction, starting with the identity in degree one, gives
\begin{equation}\label{eq:glreldual}
               \pi^!\mathcal O_{\mathbb P^r}\simeq
                                  \mathcal O_{L_r}((r-1)\mathbf1).
\end{equation}
In particular $\pi^!N\simeq\pi^*N\otimes\mathcal O_{L_r}((r-1)\mathbf1)$ for every $N$, by the finite projective evaluation isomorphism.

\subsubsection{A filtration by graphs}\label{sec:glgraph}

\sectionopening{Here we filter the structure sheaf of the fibre product associated with the ordered root map of Section~\ref{sec:glsheaf} by the graphs of the permutations of the roots.}

Set $Z=L_r\times_{\mathbb P^r}L_r$ with projections $p_1,p_2$ to the two copies of $L_r$. By \eqref{eq:glreldual},
\[
       \pi^!\pi_*J\simeq p_{2*}
               \left(p_1^*J\otimes p_2^*\mathcal O((r-1)\mathbf1)\right).
\]
Indeed on a base chart with algebra $B/A$ the pullback of the direct image is $B\otimes_A J$, which is restriction along the second factor of $(B\otimes_A B)\otimes_{B,1}J$ up to the order of factors. The line may be moved inside the finite direct image by trivializing it.

For $0\le j\le r$ construct $Z_j$ by choosing the first $j$ roots of the second tuple over the first tuple. Start with $Z_0=L_r$. To pass from $Z_j$ to $Z_{j+1}$ choose a root of the residual binary form of degree $r-j$, after dividing out the $j$ linear factors already chosen. This gives a finite locally free map of rank $r-j$ by base change of the incidence step. We have $Z_r=Z$ as schemes.

Indeed the monic division construction over each chart gives the residual form over arbitrary base rings, and after choosing all roots the residual factor is a unit in degree zero in local trivializations. Conversely equality of the product forms up to a unit allows these successive divisions. The maps are inverse and changing a trivialization only rescales the residual form.

We prove by induction that $\mathcal O_{Z_j}$ has a filtration with one quotient on each graph of a choice of $j$ distinct indices of the first tuple in order. The quotient there is a line bundle $\mathcal O(t)$ on the first tuple for some $t\in\Z^r$. Begin with the trivial line. Pull the filtration through the next finite flat map. On the graph of indices already chosen, the residual form is exactly the product of the remaining factors.

Thus the inverse image of that graph in the new step is, on $L_r\times\mathbb P^1$, the sum of the divisors $D_i$ equating the new root with each remaining coordinate $i$. This is an equality of equations up to multiplication by a unit on the chosen charts. Each $D_i$ is an effective Cartier divisor of bidegree $(1,1)$ in the corresponding pair, by the determinant of the two homogeneous columns.

For a sum of two such effective Cartier divisors use
\[
         0\longrightarrow\mathcal O_{D''}(-D')
               \longrightarrow\mathcal O_{D'+D''}
               \longrightarrow\mathcal O_{D'}\longrightarrow0 .
\]
If the equations are $a,b$ this identifies the kernel with $(a)/(ab)$ by multiplication by $a$ with its line twist. Cancellation is valid since $a$ is a non-zero-divisor. Repeating with $D'$ the first divisor in any fixed ordering filters the sum by its individual graphs, each twisted by the negatives of the earlier divisors restricted to that graph.

This argument remains valid on the full scheme at points of intersection. The original line on the preceding graph pulls back throughout. This proves the induction.

In fact each final twist $t$ on the first tuple satisfies $-(r-1)\le t_i\le0$ for all $i$. At the step choosing index $i$, each preceding divisor in that step's list, say indexed by $l$, subtracts $\mathbf e_i+\mathbf e_l$ on the chosen graph. An unordered pair occurs at most once, since after that step $i$ is removed. This gives the bound.

Every quotient in the filtration is flat over the first projection since that projection on the graph is an isomorphism and the quotient is a line there. Thus tensoring the entire filtration over the first copy with $J$ preserves its short exact sequences term by term. Tensor also with the indicated line from the second copy, then take the finite direct image by $p_2$, an exact operation on these modules.

The quotients become permutations of $J$ twisted by vectors with entries in $[0,r-1]$ by the preceding bound and \eqref{eq:glreldual}. Each short exact sequence of complexes gives a triangle in the localization, since the cone of its injection maps by a quasi-isomorphism to the quotient. Combining with \eqref{eq:glbuilding} proves Theorem~\ref{thm:glfree}. In particular we may take
\begin{equation}\label{eq:glgraphbox}
             \mathcal T=\{t\in\Z^r:-m_0-r\le t_i\le r-1-m_0
                                                  \ \ (1\le i\le r)\}.
\end{equation}
This list works for all coefficient categories and all graded algebras with the same $r,m_0$.

\subsection{Cutting the image of a finite object}\label{sec:gmrough}

\sectionopening{In this subsection, we use the adjunction of Section~\ref{sec:glfree} to construct preliminary cuts for finite objects over the graded algebra.}

Fix $k,\mathcal B,h,r,m_0$ satisfying \eqref{eq:gpaxis} and \eqref{eq:glregular} as in Section~\ref{sec:glfree}. We construct preliminary cuts for the finite objects over $\mathcal B$. On $L_r$ take all parameters equal to $z=x+iy$ with
\begin{equation}\label{eq:gmheight}
           e=1/128,\qquad y>4r(|m_0|+r)/e .
\end{equation}
Denote the resulting cuts, mass and charge by $\tau,m_\tau,Z_\tau$. Write $U,G$ for the adjoint comparison of \eqref{eq:glcoind} and \eqref{eq:glleft}, with $G$ the left adjoint. Our aim is a system $\rho$ such that
\begin{equation}\label{eq:gmfirst}
  \begin{aligned}
         E>_\rho t&\iff UE>_\tau t,\\
         UE\le_\tau t&\ \Longrightarrow\ E\le_\rho t\
                         \Longrightarrow\ UE\le_\tau t+e .
  \end{aligned}
\end{equation}
We give the argument of \textit{constantterm} \cite{GLN} for the finiteness of the cut. The reason for working with arbitrary complexes at this stage is that $G$ on a finite object need not give a finite object.

\subsubsection{Classes on the category of all complexes}

\sectionopening{Here we extend the phase bounds of Section~\ref{sec:glfamily} to arbitrary complexes by means of sums and orthogonality.}

On the localized category on $L_r$ let $\mathcal L_t$ be the smallest class containing the finite objects $\le_\tau t$ and closed under isomorphisms, summands, extensions, coproducts and shifts $[1]$. Write $\mathcal U_t$ for the class of objects $Y$ with $\Hom(X,Y)=0$ for all finite $X\le_\tau t$. This is also the right orthogonal to $\mathcal L_t$: for fixed $Y\in\mathcal U_t$ the objects $X$ with $\Hom(X[j],Y)=0$ ($j\ge0$) are closed under the stated operations and include the generators.

For $s\le t$ one has $\mathcal L_s\subseteq\mathcal L_t$ and $\mathcal U_t\subseteq\mathcal U_s$. Their finite members are precisely the finite objects $\le_\tau t$ and $>_\tau t$ respectively, by the finite orthogonality and the two inclusions just proved. Shifts translate the indices by $-\pi$, $\mathcal L_t[1]=\mathcal L_{t-\pi}$ and $\mathcal U_t[1]=\mathcal U_{t-\pi}$, as one sees on the generators and then by orthogonality. Cones of maps in $\mathcal L_t$ also belong to $\mathcal L_t$ by rotation. Theorem~\ref{thm:glfree}, the bound \eqref{eq:glgraphbox}, permutation invariance and \eqref{eq:glturn} give
\begin{equation}\label{eq:gmadj}
                         UG\mathcal L_t\subseteq\mathcal L_{t+e}.
\end{equation}
Indeed this holds on each finite generator and passes to the closure, since $U,G$ are exact and preserve coproducts ($U$ by construction, $G$ by adjunction). We have used no cut on an arbitrary infinite object.

Fix $t$ for the next arguments. A map on the line category is called admissible if its cone belongs to $\mathcal L_t$. Such maps are closed under composition by the octahedron, and under coproducts by exactness of sums. Call a source $Y$ suitable if every map $Y\to B$ with $B$ finite factors as
\begin{equation}\label{eq:gmfact}
                      Y\xrightarrow{u} J\xrightarrow{j} B
           \quad\text{with }u\text{ admissible and }J\text{ finite}.
\end{equation}
To keep track of the second arrow, consider the property of admitting a triangle
\begin{equation}\label{eq:gmdecomp}
                        L\to X\to Q,\qquad
                     L\in\mathcal L_t,\quad Q\text{ finite},\quad Q>_\tau t .
\end{equation}
All finite objects have this property, and if $X$ has it and $L'\to X'\to X$ is a triangle with $L'\in\mathcal L_t$, then so has $X'$, since the fibre of $X'\to X\to Q$ is an extension of $L$ by $L'$.

\begin{lemma}\label{lem:gmsuitable}
A source $Y$ is suitable if and only if for every $X$ satisfying \eqref{eq:gmdecomp} and every map $Y\to X$ its cone satisfies \eqref{eq:gmdecomp}. For a suitable source the factorization \eqref{eq:gmfact} may be chosen with $\operatorname{cone}j>_\tau t$. Suitable sources are closed under extensions and include all finite objects and all of $\mathcal L_t$.
\end{lemma}
\begin{proof}
Suppose first that $Y$ is suitable. Given $Y\to X$ as in the lemma, factor $Y\to X\to Q$ by \eqref{eq:gmfact}. Its cone $C$ lies in a triangle $\operatorname{cone}u\to C\to\operatorname{cone}j$ with first term in $\mathcal L_t$ and last term finite. Thus $C$ has \eqref{eq:gmdecomp}. The triangle $L\to\operatorname{cone}(Y\to X)\to C$ gives it once more. Both triangles follow from the two factorizations of $Y\to Q$.

Conversely for a map $Y\to B$ with $B$ finite, take \eqref{eq:gmdecomp} for its cone $C$. Put $J=\operatorname{fib}(B\to C\to Q)$. This is finite. The octahedron gives $Y\to J\to L$ and the desired factorization, with $\operatorname{cone}j=Q$. To check extension closure take a triangle $Y_1\to Y\to Y_2$ with both ends suitable. For $Y\to X$ check the property first on the cone of $Y_1\to X$ and then on the map from $Y_2$ to that cone.

Its cone is the cone of $Y\to X$. Finally finite sources use $u=1$ and maps out of $\mathcal L_t$ factor through the finite lower cut of the target, with first cone in $\mathcal L_t$ by closure under cones.
\end{proof}

\subsubsection{A largest factorization}\label{sec:gmmax}

\sectionopening{Here we use the convergence of Section~\ref{sec:gptower} to construct a largest factorization of the prescribed maps to a finite object.}

\begin{lemma}\label{lem:gmmax}
Fix a finite $B$. Consider a class of arrows $y:Y\to B$ with $Y\in\mathcal L_{t+1}$ satisfying two conditions.
\begin{enumerate}
\item Taking any coproduct of sources with the prescribed arrows gives an arrow in the class, including the empty coproduct.
\item If $yu$ belongs to the class and $u$ is admissible, then $y$ belongs to the class.
\end{enumerate}
There is a member $j:J\to B$ with $J$ finite and $\operatorname{cone}j>_\tau t$ through which every member with suitable source factors.
\end{lemma}
\begin{proof}
Call a class member with finite source and cone $>_\tau t$ a candidate. A member with suitable source factors through a candidate by Lemma~\ref{lem:gmsuitable} and condition (2). By the empty sum there is a candidate, and two candidates have a common enlargement through which both arrows factor, using the sum of their two finite sources.

Suppose $j=j'w$ for two candidates with respective sources $J,J'$. Put $K=\operatorname{cone}w$. We have
\[
              J\to J'\to K,\qquad
               K\to\operatorname{cone}j\to\operatorname{cone}j' .
\]
Since the finite sources are $\le_\tau t+1$, the first triangle gives $K\le_\tau t+1$, and the second gives $K>_\tau t$ by rotation. Thus
\begin{equation}\label{eq:gmprojection}
               m_\tau(K)\le 2\big(p_t^\tau(J')-p_t^\tau(J)\big)
\end{equation}
by \eqref{eq:gpintegral}, since $\cos 1>1/2$ in radians. Every $j$ factors through $L^\tau_{t+1}B$, and the same calculation applies to this factorization since only the two bounds on the source and cone are used. In particular the projections are bounded above.

Choose a sequence of candidates with projections approaching the supremum, replacing each successively by a common enlargement with its predecessor. This gives a forward chain of sources with compatible arrows to $B$, still approaching the supremum. The successive cone masses are summable by \eqref{eq:gmprojection}. All sources have a common interval of phases: they are $\le_\tau t+1$, and $(\operatorname{cone}j)[-1]\to J\to B$ gives the common strict lower bound $J>_\tau\min(t+\pi,s)$ whenever $B>_\tau s$. Theorem~\ref{thm:glfamily} therefore gives a common range on the box and a uniform comparison of size with mass. The telescope $J_*$ is finite by Theorem~\ref{thm:gptower}, and admits a compatible map $j_*$ to $B$.

This map belongs to the class, since the map from the sum to the telescope has cone the shifted sum, lying in $\mathcal L_{t+1-\pi}\subseteq\mathcal L_t$, and conditions (1) and (2) apply.

Enlarge $j_*$ to a candidate by the finite-source factorization. All earlier candidates in the chain factor through it, so \eqref{eq:gmprojection} proves attainment of the supremum. Now join this maximizing candidate with any class member having suitable source by summing the two sources and factoring through a candidate. The sum is suitable by extension closure.

The comparison from the maximizing source is an isomorphism by \eqref{eq:gmprojection} and detection by mass. Therefore the given member already factors through the maximizing candidate.
\end{proof}

\begin{proposition}\label{prop:gmsuitable}
Every object of $\mathcal L_{t+1}$ is suitable.
\end{proposition}
\begin{proof}
We verify closure under the operations generating $\mathcal L_{t+1}$. Finite sources and extensions were treated in Lemma~\ref{lem:gmsuitable}, isomorphisms are immediate, and $\mathcal L_{t+1}[1]\subseteq\mathcal L_t$ consists of suitable sources.

Let $Y=\bigoplus_iY_i$ be a coproduct of suitable members and let $y:Y\to B$ have finite target. Apply Lemma~\ref{lem:gmmax} to the class of all $w:W\to B$ with $W\in\mathcal L_{t+1}$ for which there are maps
\[
          X\xrightarrow{u}W,\qquad X\xrightarrow{v}Y,\qquad
       X\in\mathcal L_{t+1},\quad u\text{ admissible},\quad wu=yv.
\]
Coproducts of the pairs of maps give the first closure property. For the second, compose the corresponding admissible map with the given admissible arrow. Its target belongs to $\mathcal L_{t+1}$ by extension closure since its cone belongs to $\mathcal L_t$. The individual summand arrows to $B$ belong to this class by taking $u=1$ and the summand inclusion as $v$. Thus for the maximizing $j:J\to B$ the individual factorizations combine into $p:Y\to J$ with $jp=y$.

Choose $u,v$ as in the defining condition for $j$. Then $j(pv-u)=0$, hence $pv=u$ since $\Hom(X,(\operatorname{cone}j)[-1])=0$ by $t+1<t+\pi$. The octahedron gives a triangle
\[
          \operatorname{cone}u\longrightarrow\operatorname{cone}p
                              \longrightarrow(\operatorname{cone}v)[1].
\]
Both outside terms lie in $\mathcal L_t$ since $\operatorname{cone}v\in\mathcal L_{t+1}$. Thus $p$ is admissible, proving suitability of $Y$.

For a summand $Y'$ of a suitable member $Y'\oplus Y''$ extend the given arrow $Y'\to B$ by zero on $Y''$. In the refined factorization of Lemma~\ref{lem:gmsuitable} the first arrow $u$ must be zero on $Y''$ since this component factors through $(\operatorname{cone}j)[-1]$ and $Y''\in\mathcal L_{t+1}$. Its cone is therefore the direct sum of the cone on $Y'$ and $Y''[1]$, by adding the two triangles. The restriction of $u$ to $Y'$ is admissible by closure under summands. 
\end{proof}

\subsubsection{Realizing the largest map over the graded algebra}\label{sec:gmadmit}

\sectionopening{Here we realize the factorization of Section~\ref{sec:gmmax} over the graded algebra by means of the left adjoint of Section~\ref{sec:glfree}.}

Call a complex $A$ over $\mathcal B$ allowable at $t$ if
\begin{equation}\label{eq:gmallow}
    UA\in\mathcal L_{t+e},\qquad
                \Hom(A,Q)=0\quad\text{whenever }UQ\in\mathcal U_t .
\end{equation}
All maps here and below are in the localizations. Allowability is closed under sums, extensions, summands and $[1]$ (for shifts use $\mathcal U_t[-1]\subseteq\mathcal U_t$), hence under cones. If $Y\in\mathcal L_t$, then $GY$ is allowable by \eqref{eq:gmadj} and the adjunction. In particular for any $E$ every map $Y\to UE$ factors through $U(A\to E)$ for an allowable $A$, by taking the adjoint and preceding its image by the unit.

\begin{proposition}\label{prop:gmreal}
Suppose $E$ is arbitrary and $b:B\to UE$ has finite source with $\operatorname{cone}b\in\mathcal U_{t+e}$. There is a triangle
\[
                         A\longrightarrow E\longrightarrow Q
\]
with $A$ finite and allowable at $t$, and $UQ\in\mathcal U_t$.
\end{proposition}
\begin{proof}
For Lemma~\ref{lem:gmmax} take the class of maps $y:Y\to B$ with $Y\in\mathcal L_{t+e}$ such that $by$ factors through $U(a)$ for an allowable $a:A\to E$, meaning the source $A$ is allowable. Sums give the first closure, since $U$ preserves sums. We verify the second.

If $yu$ is in the class with $u:Y_0\to Y$ admissible, then $Y\in\mathcal L_{t+e}$ by extension closure. Choose an allowable $a:A\to E$ for $byu$, and let $C=\operatorname{cone}a$. The composite $Y\to UE\to UC$ vanishes on $Y_0$, so factors through $\operatorname{cone}u\in\mathcal L_t$, and hence through $U(A'\to C)$ with $A'$ allowable. Put $C'=\operatorname{cone}(A'\to C)$.

The fibre of $E\to C\to C'$ is an extension of $A'$ by $A$ and so is allowable. The composite $Y\to UE\to UC'$ is zero, hence $by$ lifts to the image of that fibre. This is the second closure.

Let $j:J\to B$ be the maximizing candidate and $z_0=bj:J\to UE$. Its cone is in $\mathcal U_t$, since it is an extension of $\operatorname{cone}b$ by $\operatorname{cone}j$. The class property gives an allowable $a_0:A_0\to E$ and $s_0:J\to UA_0$ such that $U(a_0)s_0=z_0$. Conversely for any allowable $a:A\to E$, its image lifts to $B$ by orthogonality to $\operatorname{cone}b$. The lift belongs to the class, and its source is suitable by Proposition~\ref{prop:gmsuitable}, since $e<1$. Consequently
\begin{equation}\label{eq:gmmax}
                   U(a)=z_0 p \quad\text{for some }p:UA\to J .
\end{equation}
In the presence of a map $s:J\to UA$ with $U(a)s=z_0$, we have $ps=1$ since $\Hom(J,(\operatorname{cone}z_0)[-1])=0$ by $J\in\mathcal L_{t+e}$.

It remains to realize $z_0$ with source mapping isomorphically to $J$. Given $a_i,s_i,p_i$ as above, the endomorphism $1-s_ip_i$ of $UA_i$ vanishes upon composing with $U(a_i)$. Lift it to $U\operatorname{fib}(a_i)$ by Hom exactness. Take the adjoint of this lift and compose with the fibre inclusion, obtaining the first arrow of a triangle
\[
                     GUA_i\longrightarrow A_i
                             \xrightarrow{v_i} A_{i+1}.
\]
It is killed by $a_i$, so write $a_i=a_{i+1}v_i$. We have $GUA_i[1]$ allowable since
\[
    (UA_i)[1]\in\mathcal L_{t+e-\pi}\subseteq\mathcal L_t.
\]
Hence $A_{i+1}$ is allowable by rotation. By the unit formula for the adjoint, $U(v_i)(1-s_ip_i)=0$. Put $s_{i+1}=U(v_i)s_i$ and choose $p_{i+1}$ by \eqref{eq:gmmax}. Inductively
\begin{equation}\label{eq:gmkill}
             U(v_i)=s_{i+1}p_i,\qquad p_i s_i=1,\qquad
             U(a_i)=z_0 p_i,\qquad U(a_i)s_i=z_0 .
\end{equation}

Form the telescope $A$ of the $v_i$ in the full localized category, with any compatible map $a:A\to E$ given by Hom exactness as in Section~\ref{sec:gptower}. It is allowable by closure under sums and cones. Its image under $U$ is a telescope of \eqref{eq:gmkill}. Each $UA_i$ splits as $J\oplus J_i'$ using $s_i,p_i$. In these splittings every transition is identity on $J$ and zero on the complementary terms, including all off-diagonal entries.

The latter sequence has zero telescope since its difference is the identity. For the constant system on $J$ the difference on the sum is a split injection with complement the zeroth summand. Indeed, with $\iota_i$ the inclusions, the difference takes $\iota_i$ to $\iota_i-\iota_{i+1}$, and $\iota_n=\iota_0-\sum_{i<n}(\iota_i-\iota_{i+1})$.

The resulting finite formulas on each summand invert the map from the sum and its complement. The projection to the complement is the fold map with all components identity. The cone is thus $J$, with a split epimorphism from the second sum of the triangle. It follows in particular that under this isomorphism $U(a)=z_0$, since its composites from the sum prescribe it uniquely.

Since $J$ is finite, Proposition~\ref{prop:glbasis} proves $A$ finite. For $Q=\operatorname{cone}a$ we have $UQ\simeq\operatorname{cone}z_0\in\mathcal U_t$. 
\end{proof}

\begin{corollary}\label{cor:gmprelim}
On the finite category over $\mathcal B$ the preliminary system \eqref{eq:gmfirst} exists.
\end{corollary}
\begin{proof}
At $t$ define the upper class by $UE>_\tau t$, and the lower class as its left orthogonal on finite objects. For finite $E$ apply Proposition~\ref{prop:gmreal} with $b=1_{UE}$. The resulting $A$ belongs to the lower class by \eqref{eq:gmallow}, and $Q$ is finite in the upper class. Thus the two classes are mutual orthogonals by the retraction argument of Proposition~\ref{prop:gpatcut}.

The upper class is nested with the required shift rule by definition, so the same follows for the lower class by orthogonality. An object in the lower class is a summand of such an $A$, so its image satisfies $\le_\tau t+e$. Conversely if $UE\le_\tau t$, the triangle gives $UQ\le_\tau t$ by rotation, since $(UA)[1]\le_\tau t+e-\pi$. Thus $UQ=0$ and $Q=0$ by detection. This gives \eqref{eq:gmfirst}, and boundedness follows from the finite bounds on $UE$.
\end{proof}

\subsection{One choice of cuts and a finite interval of grades}\label{sec:gmop}

\sectionopening{In this subsection, we refine the preliminary cuts of Section~\ref{sec:gmrough} and determine a common finite interval of degrees for checking phase bounds.}

For the graded algebras of Section~\ref{sec:gplocal} we state the uniformity explicitly, since the eventual arrow diagrams need one choice of a grade interval before choosing the length of a diagram.

\begin{theorem}\label{thm:gmop}
Take a finite list of such algebras over an infinite field $k$ with the same number $r+1$ of central coordinates and with \eqref{eq:glregular} at a common $m_0$. Prescribe finitely many twists for each. For every coefficient realization of Section~\ref{sec:gwlength} there are phase cuts on each finite category with the following properties.
\begin{enumerate}
\item With the notation of \eqref{eq:gpsize}, the charge and mass satisfy
\begin{equation}\label{eq:gmcharge}
       Z(E)=\sum_{j=0}^r c_j\sum_l(-1)^l\lambda H^l_{jh}(E),
           \qquad C^{-1} n(E)\le m(E)\le C'n(E)
\end{equation}
for the same $c_j\in\mathbb C$ and $C,C'\ge1$ for all the algebras and coefficient realizations. Common phase bounds give common cohomology ranges at the grades $0,h,\ldots,rh$.
\item The prescribed twists have angular loss at most $7/128$. For fixed coefficients and a graded homomorphism between two of the listed algebras preserving the grading and the ordered central coordinates, restriction of scalars preserves the charge and has angular loss at most $6/128$ in both directions of comparison of bounds.
\item There is a common integer $b\ge r$ such that
\begin{equation}\label{eq:gmregular}
  \lambda H_{jh}^l(E)=0\quad(0\le j\le b,\ l\ne0)
       \quad\Longrightarrow\quad
                    -\tfrac1{32}<E\le\tfrac1{32}.
\end{equation}
In particular such an object lies in $(-\pi/4,\pi/4]$.
\end{enumerate}
The constants and the interval may be fixed before choosing the coefficient category. Apart from $r,m_0$ they require only a common bound on the diagonal twists in the finite lists \eqref{eq:gptwistlist} for the prescribed twists and their negatives.
\end{theorem}

\begin{proof}
Use the $e$ of \eqref{eq:gmheight}, $d=3e$ and choose an integer $v\ge\max(1,|m_0|+r)$ with $v\ge|m|$ for every $m$ in \eqref{eq:gptwistlist} for the indicated twists. Choose $y,x$ real and $f$ integral with
\begin{equation}\label{eq:gmconstants}
      y>4r(v+1)/e,\qquad x>1+ry/e,\qquad
                        f>x+ry/e,\qquad b=f+r .
\end{equation}
Use the common line parameters $z=x+iy$. In particular \eqref{eq:gmheight} holds, and twisting on $L_r$ by any vector in $\Z^r$ with entries in $[-v,v]$ has loss $<e$ by \eqref{eq:glturn}.

\smallskip
\proofstep{The operator charge}
Use Corollary~\ref{cor:gmprelim} in Theorem~\ref{thm:gpopt} with one target, $U$, unit coefficient and no rotation. The preliminary comparisons are exactly \eqref{eq:gmfirst}. The function $M(E)=m_\tau(UE)$ is equivalent to $n(E)$ by \eqref{eq:glsizetransfer} and \eqref{eq:glmass}. Bounded preliminary intervals give common phase bounds on the images and hence common ranges on their boxes by Theorem~\ref{thm:glfamily}.

Proposition~\ref{prop:glbasis} transfers this range to the cohomology of the original complexes. Thus both convergence requirements follow from Theorem~\ref{thm:gptower}. This verifies the entire list of hypotheses since here $\omega=e$ and $4e<\pi/2$.

The resulting charge has the coefficients of \eqref{eq:glcoeff}. The mass is between $\cos(e)\,m_\tau(UE)$ and $m_\tau(UE)$. Thus for $a^\pm$ and $\phi$ at $z$ as in Section~\ref{sec:glfamily} we may take
\begin{equation}\label{eq:gmmass}
        C=\max\{1,(\cos e)^{-1}(a^-\cos\phi)^{-r}\},
            \qquad C'=\max\{1,2^r r!(a^+)^r\}.
\end{equation}
By \eqref{eq:gpturn}, $U$ has angular loss at most $d$ and reflects both bounds with that loss by Section~\ref{sec:gprigid}. In particular common final bounds give common cohomological ranges, just as for preliminary bounds.

\smallskip
\proofstep{Functorial comparisons}
For a prescribed diagonal twist $mh$ in our lists, $U(E(mh))=(UE)(m\mathbf1)$ by \eqref{eq:glcoind} and the base twisting rule. Thus its angular loss is at most $2d+e$ by comparison in both directions. For a general prescribed $g$, the expression \eqref{eq:gptwistlist} gives
\[
                    E>t\quad\Longrightarrow\quad E(g)>t-2d-e .
\]
Indeed the nonpositive cohomological shifts in that expression only increase phases, and the class on the right is closed under extensions and summands. If $E\le t$ and $Y>t+2d+e$, then $Y(-g)>t$ by the same reasoning. Thus $\Hom(E(g),Y)=0$ for all such $Y$, proving the other bound. For restriction of scalars the underlying diagonal and the comparison $U$ are unchanged because the ordered coordinates agree.

Hence the restriction is defined on the localizations, is exact, preserves finiteness and charge, detects zero and has angular loss at most $2d$ in either direction by the two comparisons with the same $UE$.

\smallskip
\proofstep{The two boxes}
Write $J=UE$. Under the hypothesis of \eqref{eq:gmregular}, $J$ has null cohomology in positive degrees at the grades in the box at zero by \eqref{eq:glsplitcoh}. The second implication of \eqref{eq:glbounds} with $u=0$ gives $J\le_\tau r\arg z<e$ by \eqref{eq:gmconstants} and $\arctan t\le t$ for $t\ge0$. On the box at $f\mathbf1$ the same cohomology formula gives null cohomology in negative degrees.

If a finite object $X$ on $L_r$ satisfies $X\le_\tau -e$, then $X(f\mathbf1)$ has bound $\le -e$ for the parameters $z-f$ by the translation rule of Theorem~\ref{thm:glfamily}. Since $-r\arg(1+f-z)<e$ by \eqref{eq:gmconstants}, the first implication of \eqref{eq:glbounds} makes its box cohomology null in all degrees $\ge0$. Equivalently $X$ has bound $-1$ on cohomological degrees at the far box.

Orthogonality \eqref{eq:glorth} there gives $\Hom(X,J)=0$ for every such $X$. Consequently $J>_\tau-e$. Reflecting both bounds along $U$ gives
\[
                              -e-d<E\le e+d ,
\]
which is \eqref{eq:gmregular}.
\end{proof}

\subsubsection{A truncation for a possibly infinite target}\label{sec:gmlarge}

\sectionopening{Here we use the factorization of Section~\ref{sec:gmadmit} to construct a finite lower truncation of a possibly infinite complex.}

For later comparisons we record the version of the construction that only needs a finite approximation on one side. On the category over $\mathcal B$ write $\mathcal U_t^{\mathcal B}$ for the right orthogonal to the finite objects $\le t$ in Theorem~\ref{thm:gmop}. The classes $\mathcal U_s$ on lines still refer to $\tau$.

\begin{corollary}\label{cor:gmlarge}
If $b:B\to UE$ has finite source and cone in $\mathcal U_{t+d+e}$, where $d=3e$, there is a triangle
\[
            A\to E\to Q,\qquad A\text{ finite},\quad A\le t,\quad
              Q\in\mathcal U_t^{\mathcal B},\quad UQ\in\mathcal U_{t-d}.
\]
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:gmreal} at $t+d$ to get $A'\to E\to Q'$ with $A'$ finite and $UQ'\in\mathcal U_{t+d}$. Every finite $X\le t$ is allowable at $t+d$. Indeed $UX\le_\tau t+d$, so $X$ lies in the preliminary lower class at $t+d$ by \eqref{eq:gmfirst} and is therefore a summand of the allowable term obtained for $1_{UX}$ in the proof of Corollary~\ref{cor:gmprelim}, so satisfies \eqref{eq:gmallow}.

This proves $\Hom(X,Q')=0$. Take $A$ to be the final lower cut of $A'$ at $t$ and compose with $A'\to E$. The cone $Q$ is an extension of $Q'$ by the final upper cut of $A'$, which is finite $>t$ and has image $>_\tau t-d$. Both desired orthogonality properties follow by extension closure.
\end{proof}

\subsubsection{Application to the word algebra}\label{sec:gmfinite}

\sectionopening{Here we verify the hypotheses of Section~\ref{sec:gmop} for the word algebra and its quotient by the parameter equations.}

Let $\mathfrak L$ be a graded $k$-algebra with central polynomial action from $k[y_0,\ldots,y_q]$ in degree one. It will carry additional coefficients when we form a product. Assume that its covering complex on these coordinates has zero positive cohomology in degrees $l\ge m_1$ in the ordinary sense. Consider
\begin{equation}\label{eq:gmalgebras}
       \mathcal A=W\otimes_k\mathfrak L,\qquad
       \mathcal A_* = W_*\otimes_k\mathfrak L,
         \qquad h=(H,1),\qquad r+1=(a+1)(q+1)
\end{equation}
using the notation of Sections~\ref{sec:gwbase}--\ref{sec:gwkoszul} with $a=\dim P$. Take the coordinates $x_i y_j$ in the same order on both. We have \eqref{eq:gpaxis} by Section~\ref{sec:gplocal}. The covering calculation for the product in grade $lh$ is the tensor product over $k$ of the calculations on the two factors in grades $lH,l$. In fact inverting a product of central coordinates inverts both, and the two orders of the rectangular covering calculation in Section~\ref{sec:glline} apply to these two covers of any finite sizes.

The required high vanishing holds on the first factor by Propositions~\ref{prop:gwfrac} and~\ref{prop:gwkoszul}, and on the second by hypothesis. Splitting complexes of $k$-spaces gives \eqref{eq:glregular} for both algebras with a common $m_0$. Also the parameter Koszul resolution on the opens from Proposition~\ref{prop:gwkoszul} remains exact there after tensoring over $k$ and localizing. These checks use the full parameter fibre.

For a family of additional algebras on the same polynomial coordinates, a common $m_1$ suffices to obtain the same constants in Theorem~\ref{thm:gmop}, for one fixed list of twists. All factorizations \eqref{eq:gpaxis} then use the same central expressions. One can also work inside a single algebra if a common category for the family is wanted. For a set of indices $I$, take the graded vector space
\[
              S'\oplus\bigoplus_{i\in I}\mathfrak L_i,
                        \qquad S'=k[y_0,\ldots,y_q]
\]
with product $(s,u)(s',u')=(ss',su'+s'u+uu')$ and componentwise product in the second summand. The projections $(s,u)\mapsto s1_i+u_i$ are algebra maps. Modules can be inflated along them, and the idempotents supported at the units of individual summands separate the images. The covering complexes commute with the direct sum and $\mathcal O(l)$ has zero positive cohomology for $l\ge0$ by the monomial calculation.

Thus the common threshold enlarged to $\max(0,m_1)$ works here too. This does not supply uniform bounds as the required vanishing threshold varies without bound.

\section{Restriction and simultaneous realization}

\subsection{The chart on which the parameter equations act}\label{sec:gfchart}

\sectionopening{In this subsection, we prove that restriction of scalars from the parameter fibre preserves the phase cuts of Section~\ref{sec:gmop}.}

Restriction to the parameter fibre preserves the phase bounds of the simultaneous cuts of Theorem~\ref{thm:gmop} exactly, because the additional terms in a derived restriction occur at least one shift lower. The chart and the use of successive cones to improve an angular estimate are due to \textit{constantterm} \cite{GLN}.

\subsubsection{Central forms}

\sectionopening{Here we show that the locus where the leading forms act invertibly is preserved by the cuts of Section~\ref{sec:gmop}.}

Let $\mathcal A$ be one of the graded algebras with coordinates as in Section~\ref{sec:gplocal}. Give finitely many blocks of central homogeneous forms. In block $j$ they are
\[
                    b_j,\qquad B_v\quad (v\in V_j)
\]
of the same degree $T_j$. Take the $V_j$ disjoint and put $V=\bigcup_jV_j$. Assume that on each coordinate chart the forms of each block generate the unit ideal in the central coordinate ring, and that the Koszul complex of all the $B_v$ resolves
\[
                        \mathcal A_*=\mathcal A/(B_v:v\in V)
\]
as a right module on each chart. The homogeneous multiplications in this complex are central. Suppose $\mathcal A,\mathcal A_*$ satisfy the assumptions of Theorem~\ref{thm:gmop} together, prescribe the twists by the $T_j$ and fix its cuts. This includes \eqref{eq:gmalgebras} with the single block $B_0,B_1,\ldots,B_s$ of Section~\ref{sec:gwkoszul}. Indeed the projective coordinates on the parameter space have no common zero on $P$, hence their localizations generate the unit ideal on the full graded charts of Section~\ref{sec:gwbase}.

The resulting identities persist under the central map, the tensor product and further localizations. The two algebra hypotheses were checked in Section~\ref{sec:gmfinite}.

Let $\mathcal D,\mathcal D_*$ denote the finite categories of $\mathcal A,\mathcal A_*$ and let $F:\mathcal D_*\to\mathcal D$ be restriction of scalars. It preserves charge, detects zero and preserves and reflects phase bounds up to
\begin{equation}\label{eq:gferror}
                       \epsilon=6/128<\pi/16
\end{equation}
by Theorem~\ref{thm:gmop}. Internal twists are exact autoequivalences of the finite categories. Any homogeneous central form $c$ defines a natural map $X\to X(\deg c)$ compatible with all twists and cohomological shifts, by multiplication before localization and naturality on roofs.

Let $\mathcal D_{\rm ch}\subseteq\mathcal D$ be the full subcategory of $X$ with $b_j:X\xrightarrow{\sim}X(T_j)$ for all $j$. It is triangulated (the multiplications form a map of triangles, and isomorphisms at two terms give one at the third by the Hom sequences) and closed under internal twists. On this chart use the commuting natural endomorphisms
\[
                            \tau_v=b_j^{-1}B_v\qquad(v\in V_j).
\]
Each $\tau_v$ commutes with every morphism of $\mathcal D_{\rm ch}$. Call $X\in\mathcal D_{\rm ch}$ killed by the equations if $\tau_v(X)=0$ ($v\in V$).

If $\forall v\in V\ \exists n\ge1$: $B_v^n=0$ on $X$ in the localization, then $X\in\mathcal D_{\rm ch}$. Indeed $X$ becomes zero after further inverting $B_v$, since an invertible multiplication has a power acting by zero; hence so does $\operatorname{cone}(b_j)$ for the block $j$ with $v\in V_j$, and $\operatorname{cone}(b_j)$ also vanishes after inverting $b_j$. This suffices by the finite principal cover of each coordinate chart.

Complex localization at a coordinate and then any central form takes local equivalences to isomorphisms in the quotient by ordinary null cohomology in all grades, by exactness and filtered colimits. An object zero there has null cohomology by the same saturated quotient criterion as in Section~\ref{sec:gplocal}. For the converse on the finite principal cover, inject each full graded cohomology module into the finite sum of its further localizations; the injection respects degrees, so nullity holds in each degree. In particular $FE\in\mathcal D_{\rm ch}$ and $\tau_v(FE)=0$ ($v\in V$) for every $E\in\mathcal D_*$.

\begin{lemma}\label{lem:gfchart}
The chart is closed under every ambient cut, and for $X\in\mathcal D_{\rm ch}$, $t\in\R$, $v\in V$,
\[
   \tau_v(L_tX)=L_t(\tau_v(X)),\qquad \tau_v(H_tX)=H_t(\tau_v(X)).
\]
\end{lemma}
\begin{proof}
For $X$ on the chart put $A=L_tX$, $Q=H_tX$, and write $i:A\to X$ for the cut arrow. For $v\in V_j$, the map
\[
                         \phi=B_v-b_j L_t(\tau_v(X)):A\to A(T_j)
\]
satisfies $i(T_j)\phi=0$ by naturality of $B_v,b_j,i$, so $\phi$ factors through $Q(T_j)[-1]$. As $Q(T_j)>t-7/128$ by the prescribed twist bound, $Q(T_j)[-1]>t$, while $A\le t$, so $\phi=0$. Thus $B_v=b_jL_t(\tau_v(X))$ on $A$, before knowing $A\in\mathcal D_{\rm ch}$.

After further inverting $B_v$, the endomorphism $B_v^{-1}b_j$ of $A$ has right inverse $L_t(\tau_v(X))$; being multiplication by a central degree-zero element, it commutes with it, so is invertible. Thus $b_j$ acts invertibly on $A$ after each such localization and on its own open, and the preceding cover criterion gives $A\in\mathcal D_{\rm ch}$.

The triangle gives $Q\in\mathcal D_{\rm ch}$. Naturality of $\tau_v$ and uniqueness of the induced maps on cut terms give the identities, and by additivity and functoriality the same holds for every polynomial in the $\tau_v$.
\end{proof}

\subsubsection{Derived reduction and the unit}\label{sec:gfpull}

\sectionopening{Here we use the Koszul resolution of Section~\ref{sec:gwkoszul} to describe the unit of derived reduction to the parameter fibre.}

We construct an exact left adjoint $G_*:\mathcal D\to\mathcal D_*$ of $F$ and describe its unit.

Before taking the local quotient, work as in Section~\ref{sec:glfree} with ordinary quasi-isomorphisms and take the free construction $P\to X$ there over $\mathcal A\otimes_k R$, with all internal degrees retained. Use
\[
                        \mathcal A_*\otimes_{\mathcal A}P
\]
as the value of the left adjoint. The proof on generators in that subsection applies without any commutativity of $\mathcal A$, since extension along the quotient takes graded free generators to graded free generators and maps out of those resolutions are computed up to homotopy. It gives the adjunction to restriction, exactness and the unit on $P$ given by reduction. Let $K$ be the Koszul complex of the $B_v$, with $\mathcal A$ in cochain degree zero and the factors
\[
                \mathcal A(-T_j)\xrightarrow{B_v}\mathcal A
                                     \quad(v\in V_j)
\]
in degrees $-1,0$, tensored over $\mathcal A$ in a fixed order. These are bimodule maps by centrality. There are maps of ambient complexes
\begin{equation}\label{eq:gfcompare}
        F(\mathcal A_*\otimes_{\mathcal A}P)
                    \longleftarrow K\otimes_{\mathcal A}P
                    \longrightarrow K\otimes_{\mathcal A}X .
\end{equation}
The right arrow is an ordinary quasi-isomorphism by the finite free direction of $K$. The left arrow is a quasi-isomorphism after each coordinate localization: there the Koszul augmentation has acyclic cone by hypothesis, and tensoring that cone over the localized algebra with the localization of $P$ preserves acyclicity, by its free filtration, using an ordinary $k$-basis of $R$ in the successive quotients and taking the directed union as in Section~\ref{sec:glfree}.

Restriction of scalars detects local nullity, since after each central localization all coefficient modules and cohomology groups used in that criterion are unchanged. The rightmost complex is built by finitely many extensions of shifts of twists of $X$. Hence a locally null complex maps to a locally null one under the derived reduction, and a finite complex gives a finite one by Proposition~\ref{prop:gpsize}.

As in Section~\ref{sec:glproj} the adjunction descends and restricts to the finite categories. The comparisons in \eqref{eq:gfcompare} are natural there, since on maps of resolutions they are compatible with the augmentation of $K$ and with the map of complexes being resolved. Homotopic lifts induce homotopic maps. Under this comparison the unit $\eta_X:X\to FG_*X$ corresponds to inclusion in the unshifted term of the Koszul direction.

Indeed the two composites from $P$ through that term of $K\otimes_{\mathcal A}P$ give reduction and the resolution map followed by inclusion. The counit $\xi_E:G_*FE\to E$ therefore satisfies
\begin{equation}\label{eq:gfcounit}
                             F(\xi_E)\eta_{FE}=1_{FE}.
\end{equation}

\begin{lemma}\label{lem:gflower}
For $X\in\mathcal D_{\rm ch}$ with $X\le b$,
\[
                 FG_*X\le b,\qquad
                             \operatorname{cone}\eta_X\le b-\pi .
\]
If $X$ is killed by the equations, $\eta_X$ has a retraction, and every retraction $p$ satisfies $\operatorname{fib}(p)\le b-\pi$.
\end{lemma}
\begin{proof}
Each additional Koszul factor replaces the preceding complex $Y$ by $Y'=\operatorname{cone}(B_v:Y(-T_j)\to Y)\in\mathcal D_{\rm ch}$ (twist and triangle closure). Using $b_j:Y(-T_j)\simeq Y$ this is a triangle
\[
                    Y\xrightarrow{\tau_v(Y)}Y\longrightarrow Y'
                              \longrightarrow Y[1] .
\]
The unit is the composite of the second arrows, starting at $X$. By rotation $Y\le b\Rightarrow Y'\le b$, and the cone of each second arrow is $Y[1]\le b-\pi$, so the octahedron for successive composites gives $\operatorname{cone}\eta_X\le b-\pi$, also for $V=\varnothing$.

If $\tau_v(X)=0$ for all $v$, any retraction $p_Y:Y\to X$ of the composite so far satisfies $p_Y\tau_v(Y)=\tau_v(X)p_Y=0$, hence extends across $Y\to Y'$ by Hom exactness. Starting with $p_X=1_X$ gives a retraction of $\eta_X$. For any retraction $p$, the split triangle gives $\operatorname{fib}(p)\simeq\operatorname{cone}\eta_X\le b-\pi$.
\end{proof}

\subsubsection{Recovering a narrow interval}\label{sec:gfiso}

\sectionopening{Here we recover objects annihilated by the equations from the upper truncation of the derived reduction of Section~\ref{sec:gfpull}.}

Write $L^*_u,H^*_u$ for the two cuts in $\mathcal D_*$. In the next lemma $0\le\epsilon\le\pi/16$ is any angular loss valid for $F$ and for reflection of both bounds; initially $\epsilon$ is \eqref{eq:gferror}.

\begin{lemma}\label{lem:gfiso}
Suppose $X\in\mathcal D_{\rm ch}$ is killed by the equations, $a<X\le b$ and
\[
                               b-\pi+\epsilon\le u\le a-\epsilon .
\]
The natural composite
\begin{equation}\label{eq:gfunitiso}
               X\xrightarrow{\eta_X} FG_*X
                                    \longrightarrow F H^*_uG_*X
\end{equation}
is an isomorphism. If $E>u$ on the fibre, $FE\le b$ and $b-\pi+\epsilon\le u$, the counit induces a natural isomorphism
\begin{equation}\label{eq:gfcounitiso}
                                   H^*_u G_* F E\simeq E .
\end{equation}
\end{lemma}

\begin{proof}
Let $p:FG_*X\to X$ retract the unit and write $q:FG_*X\to F H^*_uG_*X$ for the second map of \eqref{eq:gfunitiso}. Its fibre $F L^*_uG_*X$ is $\le u+\epsilon\le a$, so $p=i q$ for some $i$ by orthogonality and Hom exactness. Conversely $\operatorname{fib}(p)\le b-\pi\le u-\epsilon$ by Lemma~\ref{lem:gflower} and $F H^*_uG_*X>u-\epsilon$, so $q=j p$ for some $j$. Then $j=q\eta_X$ and $ij=iq\eta_X=p\eta_X=1$. Also $(ji-1)q=0$, so $ji-1$ factors through $(F L^*_u G_*X)[1]\le u+\epsilon-\pi\le u-\epsilon$, whence $ji=1$. As $j=q\eta_X$, it is natural and independent of $p$.

By \eqref{eq:gfcounit}, $F(\operatorname{fib}\xi_E)$ is the fibre of a retraction of $\eta_{FE}$, so $F(\operatorname{fib}\xi_E)\le b-\pi$. By reflection $\operatorname{fib}\xi_E\le b-\pi+\epsilon\le u$. Since $E>u$, uniqueness identifies this triangle with the cut at $u$, proving \eqref{eq:gfcounitiso} and naturality.
\end{proof}

\subsubsection{Exact preservation of the phase bounds}

\sectionopening{Here we use the comparison of Section~\ref{sec:gfiso} to remove the angular error and obtain an equivalence on intervals of width at most $\pi$.}

\begin{theorem}\label{thm:gfrestrict}
Under the hypotheses of Section~\ref{sec:gfchart}, $F$ preserves and reflects both phase bounds exactly and commutes with the cuts. For $0<b-a\le\pi$ it gives an equivalence from the fibre interval $(a,b]$ onto the full subcategory of the ambient interval killed by the equations. An inverse on that subcategory is
\[
                                    H^*_aG_* .
\]
For $b=a+\pi$ the equivalence is exact with the induced short exact sequences.
\end{theorem}
\begin{proof}
Fix $\theta\in\R$ and $E\in\mathcal D_*$ with
\[
                        \theta-\pi/16<E\le\theta+\pi/16 .
\]
Cut $FE$ by the ambient triangle $A\to FE\to B$ at $\theta$. All three objects are killed by the equations by Lemma~\ref{lem:gfchart} and lie in $(\theta-\pi/8,\theta+\pi/8]$ by \eqref{eq:gferror}. Put $u=\theta-\pi/2$, $D_Y=H^*_uG_*Y$. The two bounds of Lemma~\ref{lem:gfiso} hold for this interval since
\[
                \theta-7\pi/8+\epsilon\le u\le\theta-\pi/8-\epsilon .
\]
Thus $FD_Y\simeq Y$ for $Y\in\{A,FE,B\}$, and $D_{FE}\simeq E$.

Since $F$ preserves charge, the fibre charge $Z_*$ satisfies
\[
                      Z_*(D_{FE})=Z_*(D_A)+Z_*(D_B),
\]
so the triangle obtained by applying $G_*$ satisfies \eqref{eq:gpequality} at $u$, and Proposition~\ref{prop:gpmass} gives a triangle
\[
                              D_A\longrightarrow E\longrightarrow D_B .
\]
(A cut need not preserve triangles; here exactness after the upper cut comes from the charge identity.)

Reflection with loss \eqref{eq:gferror} puts both end terms in $(\theta-\pi/4,\theta+\pi/4]$. If $E\le\theta$, then $D_A[1]\le\theta$ and rotation gives $D_B\le\theta$. Thus
\[
    I_\theta(B)=\Im(e^{-i\theta}Z_*(D_B))\le0,
\]
contradicting \eqref{eq:gpsector} for nonzero $B>\theta$. Hence $B=0$ and $FE\le\theta$. If $E>\theta$, then $D_B[-1]>\theta$ gives $D_A>\theta$ by rotation. Since $\Im(e^{-i\theta}Z_*(D_A))=I_\theta(A)\le0$, strict positivity forces $D_A=0$, hence $A=0$ and $FE>\theta$.

For $E\le t$ subdivide an interval bounding $E$ with right endpoint $t$ into pieces of width $\le\pi/16$; by the cuts $E$ is a finite iterated extension of these pieces. The preceding argument at the right endpoint of each piece, exactness of $F$ and extension closure give $FE\le t$. For $E>t$ use an interval with left endpoint $t$ and apply the argument at each left endpoint.

By detection of zero and Section~\ref{sec:gprigid} these bounds are reflected with loss zero. Uniqueness of a cut triangle gives compatibility with cuts.

Finally take $\epsilon=0$ and $u=a$ in Lemma~\ref{lem:gfiso}. For a killed object $Y$ in the ambient interval, the recovered object $H^*_aG_*Y$ belongs to the fibre interval by reflection. The two natural isomorphisms \eqref{eq:gfunitiso} and \eqref{eq:gfcounitiso} give the equivalence. In width $\pi$, the full subcategory killed by the equations in the chart heart is closed under subobjects, quotients and finite sums by naturality, hence abelian with the induced exact sequences. Lemma~\ref{lem:gpheart} and exactness on triangles give exactness on hearts, and the equivalence gives an exact inverse. This argument only gives full faithfulness in the stated intervals.
\end{proof}

\subsection{Extending a signed functional across a nilpotent thickening}\label{sec:gfnil}

\sectionopening{In this subsection, we extend a signed functional from the fibre of Section~\ref{sec:gfchart} to nilpotent objects by varying the abelian heart.}

On the chart of Section~\ref{sec:gfchart} let $I$ denote the ideal generated by the commuting natural endomorphisms $\tau_v$. We write $I^N X=0$ if $\tau_{v_1}\cdots\tau_{v_N}X=0$ for all $v_1,\ldots,v_N\in V$. For a fixed $a$ take
\[
          \mathcal H=(a,a+\pi]\ \text{ in }\mathcal D_{\rm ch},
          \qquad
          \mathcal H_{\rm nil}=\{X\in\mathcal H:I^N X=0
                                              \text{ for some }N\ge1\}.
\]
The chart inherits the cuts by Lemma~\ref{lem:gfchart}. Its heart is abelian by Lemma~\ref{lem:gpheart}. The nilpotent objects form a Serre subcategory: for $0\to X'\to X\to X''\to0$ in the heart, $X\in\mathcal H_{\rm nil}\iff X',X''\in\mathcal H_{\rm nil}$. Indeed subquotients inherit $I^NX=0$; if $I^lX'=0$ and $I^nX''=0$, every monomial of length $n$ maps $X$ into $X'$, so $I^{n+l}X=0$.

Since $V$ is finite, $\tau_v^{N_v}X=0$ ($v\in V$) implies $I^NX=0$ for $N\ge1+\sum_v(N_v-1)$. The subcategory is abelian with exact inclusion (ambient kernels, images and cokernels).

Suppose that $\alpha_*$ is a real isomorphism invariant on $\mathcal D_*$ additive on triangles, satisfying
\begin{equation}\label{eq:gfsigned}
                         |\alpha_*(E)|\le K n(E)
                               \qquad (K\ge0).
\end{equation}
The constant $C$ will be that of \eqref{eq:gmcharge}.

\begin{proposition}\label{prop:gfnil}
There is a unique real isomorphism invariant $\alpha$ on $\mathcal H_{\rm nil}$ additive on short exact sequences with $\alpha(FE)=\alpha_*(E)$ whenever $FE\in\mathcal H$. It has the bound
\begin{equation}\label{eq:gfnil}
                              |\alpha(X)|\le KC\,m(X).
\end{equation}
\end{proposition}
\begin{proof}
On the full subcategory annihilated by $I$ put
\[
                             \beta(X)=\alpha_*(H^*_aG_*X).
\]
By Theorem~\ref{thm:gfrestrict} it is additive on short exact sequences there, $\beta(FE)=\alpha_*(E)$, and
\[
                           |\beta(X)|\le K n(X)\le KC m(X)
\]
since restriction preserves all the cohomology lengths in the size.

For $X\in\mathcal H_{\rm nil}$ let $I^jX=\sum_{v_1,\ldots,v_j\in V}\im(\tau_{v_1}\cdots\tau_{v_j})\subseteq X$ (finite sum in the heart), $I^0X=X$. This is a finite decreasing filtration with factors killed by $I$; put $\alpha(X)=\sum_j\beta(I^jX/I^{j+1}X)$. To prove independence, write any two such filtrations in increasing order as $X_i,Y_j$, beginning with zero.

Refine the step $X_{i-1}\subseteq X_i$ by $X_{i-1}+(X_i\cap Y_j)$ as $j$ increases and likewise with the roles interchanged. The two factors indexed by $(i,j)$ identify with
\[
     (X_i\cap Y_j)\big/
       \big((X_{i-1}\cap Y_j)+(X_i\cap Y_{j-1})\big).
\]
Indeed the image of $X_i\cap Y_j$ in the first factor is the whole factor. Its kernel is the displayed sum by intersecting with $X_{i-1}+(X_i\cap Y_{j-1})$ and using $X_i\cap Y_{j-1}\subseteq X_i\cap Y_j$. The other computation is identical. Each refinement takes place inside a killed factor, where $\beta$ is additive and all subquotients are still killed.

Concatenating a filtration on the subobject with the inverse images of one on the quotient gives additivity. Additivity and the value on killed objects force uniqueness.

For \eqref{eq:gfnil} use a different heart on each short interval. Fix $0<\delta<\pi$, subdivide $(a,a+\pi]$ with mesh $\le\delta$, and for one interval $(u,w]$ let $Y$ be the corresponding piece of $X$. The cuts preserve nilpotence, all pieces lie in the original heart, and $\alpha$ and mass add over the subdivision by the cut triangles.

In the heart $(u,u+\pi]$, form the filtration $I^jY$ anew. In this heart each term is a quotient of a finite sum of copies of $Y$ by the map whose entries are the monomials. Hence every term and every factor lies in $(u,w]$: $\le w$ by Lemma~\ref{lem:gpheart} and $>u$ by membership in this new heart. In particular they lie in the original heart as well.

Each short exact step is a triangle, hence short exact also in the original heart, with factor killed by $I$ in the chart. Thus the new filtration computes the original $\alpha(Y)$, whether or not the two hearts have the same images of the monomials.

Write $v=(u+w)/2$ and let $Q$ range over these factors. By \eqref{eq:gpintegral}, $p_v(Q)\ge\cos(\delta/2)m(Q)$. Therefore
\[
        |\alpha(Y)|
        \le KC\sum_Q m(Q)
        \le \frac{KC}{\cos(\delta/2)}p_v(Y)
        \le \frac{KC}{\cos(\delta/2)}m(Y).
\]
Sum over the subdivision and let $\delta\to0$; no convergence of the filtrations is used.
\end{proof}

\subsection{A positive length on diagrams}\label{sec:gfpos}

\sectionopening{In this subsection, we construct a positive length from the signed functional of Section~\ref{sec:gfnil} and the real part of the charge.}

We use the construction of \textit{constantterm} \cite{GLN} by positive parts and finitely presented functors. We allow the chart heart to vary and give two-sided projection bounds. Take $a=-\sigma$ in Section~\ref{sec:gfnil}, where $0<\sigma<\pi/2$, so our heart interval is $(-\sigma,\pi-\sigma]$. Write $c=KC$ and choose
\begin{equation}\label{eq:gfpos}
 \begin{aligned}
     t&\ge0,\qquad D\cos\sigma\ge c,\qquad
     \nu(X)=t\big(D\Re Z(X)+\alpha(X)\big),\\
     \nu^+(X)&=\sup_{Y\subseteq X}\nu(Y),\qquad \nu^-(X)=\nu^+(X)-\nu(X).
 \end{aligned}
\end{equation}
The same construction will apply to $-\alpha$ and to zero with the same $D$. Suprema are taken over subobjects in the whole chart heart, equivalently in its nilpotent subcategory when $X$ is nilpotent. Write $(s)_+=\max(s,0)$.

\begin{lemma}\label{lem:gfpos}
For $X\in\mathcal H_{\rm nil}$ both parts are finite and nonnegative. For $\epsilon=\pm1$ and $\nu^{\pm1}=\nu^\pm$,
\begin{equation}\label{eq:gfposbound}
  t\int(\epsilon D\cos u-c)_+\,dm_X(u)
      \le\nu^\epsilon(X)\le
                  t\int(\epsilon D\cos u+c)_+\,dm_X(u).
\end{equation}
Thus
\[
      |\nu^+(X)-tD r_0(X)|\le tc\,m(X),\qquad
      |\nu^-(X)-tD r_\pi(X)|\le tc\,m(X).
\]
Call $X$ positive for $\nu$ if $\nu(Q)\ge0$ for all quotients $X\twoheadrightarrow Q$; equivalently $\nu^-(X)=0$. Every $X\in\mathcal H_{\rm nil}$ in $(-\sigma,\sigma]$ is positive. Moreover
\begin{align}
       \nu^+(X)&\le\nu^+(\ker f)+\nu^+(Y) && (f:X\to Y),
                                              \label{eq:gfposkern}\\
       \nu^+(X\oplus Y)&=\nu^+(X)+\nu^+(Y). \label{eq:gfpossum}
\end{align}
\end{lemma}
\begin{proof}
Taking $Y=0$ and $Y=X$ gives $\nu^+(X)\ge0$ and $\nu^-(X)\ge0$. By additivity
$\nu^-(X)=\sup_{X\twoheadrightarrow Q}(-\nu(Q))$, a priori allowing infinity. For $Y\subseteq X$ with quotient $Q$ rotate the triangle to $Q[-1]\to Y\to X$ and $X\to Q\to Y[1]$. Equation \eqref{eq:gpmass} gives
\begin{equation}\label{eq:gfclipped}
       r_v(Y)\le r_v(X)\quad(v\le\pi/2-\sigma),\qquad
       r_v(Q)\le r_v(X)\quad(v\ge\pi/2-\sigma).
\end{equation}
Indeed $Q[-1]>\pi-\sigma$ so contributes zero in the first comparison, and $Y[1]\le-\sigma$ contributes zero in the second.

If $D=0$ then $c=0$ and all the assertions follow at once. Otherwise put
\[
             \rho=\arccos(c/D),\qquad\eta=\pi-\rho,\qquad
                         b=\pi-\sigma .
\]
Thus $0<\sigma\le\rho\le\pi/2\le\eta\le b$. On $[a,b]$, the two kernels in the upper bounds of \eqref{eq:gfposbound} have the following expressions using \eqref{eq:gprank},
\begin{align*}
 (D\cos u+c)_+ &=
 D\sin\eta\,\kappa(u-\eta+\pi/2)+c\int_a^\eta\kappa(u-s+\pi/2)\,ds,\\
 (-D\cos u+c)_+ &=
 D\sin\rho\,\kappa(u-\rho-\pi/2)+c\int_\rho^b\kappa(u-s-\pi/2)\,ds.
\end{align*}
The first expression vanishes on $[\eta,b]$, the second on $[a,\rho]$, and
\begin{align*}
 D\sin\eta\sin(\eta-u)+c(1-\cos(\eta-u))&=D\cos u+c && (u<\eta),\\
 D\sin\rho\sin(u-\rho)+c(1-\cos(u-\rho))&=-D\cos u+c && (u>\rho).
\end{align*}
Here $b-a=\pi$, so the arguments use only the indicated part of the support of the clipped cosine.

All centres in the first expression are $\le\pi/2-\sigma$, and those in the second are $\ge\pi/2-\sigma$. Thus their integrals against $dm_Y$ and $dm_Q$, respectively, are bounded by their integrals against $dm_X$ by \eqref{eq:gfclipped}. The interchange of integrals follows by approximating the integrals in $s$ uniformly in $u$ by Riemann sums on the compact rectangles; for each object the error after integration is at most its finite mass times the uniform error.

By \eqref{eq:gfnil} and \eqref{eq:gpintegral},
\[
   \nu(Y)\le t\int(D\cos u+c)_+\,dm_Y(u),\qquad
  -\nu(Q)\le t\int(-D\cos u+c)_+\,dm_Q(u).
\]
This gives the upper bounds, in particular finiteness. For the lower bounds take the subobject $L_\rho X$ and the quotient $H_\eta X$, whose variations are the restrictions of $m_X$ to the two outside intervals. On $[a,b]$, $D\cos u-c\ge0\iff u\le\rho$ and $-D\cos u-c\ge0\iff u\ge\eta$.

Applying \eqref{eq:gfnil} to the cut terms proves \eqref{eq:gfposbound}. The estimates with $r_0,r_\pi$ follow by the Lipschitz bound for positive parts since $(\cos u)_+=\kappa(u)$ and $(-\cos u)_+=\kappa(u-\pi)$ on this interval.

The quotient formula gives the positivity criterion. Quotients of a sector object remain in the sector by Lemma~\ref{lem:gpheart}, so $\Re Z(Q)\ge\cos(\sigma)m(Q)$ for them and \eqref{eq:gfnil} gives positivity. For $W\subseteq X$,
\[
   \nu(W)=\nu(W\cap\ker f)+\nu(f(W))\le\nu^+(\ker f)+\nu^+(Y);
\]
the supremum over $W$ gives \eqref{eq:gfposkern}. Applied to $X\oplus Y\to Y$ it gives $\le$ in \eqref{eq:gfpossum}; for $\ge$ take direct sums of subobjects approaching both suprema.
\end{proof}

\subsubsection{Removing objects of length zero}\label{sec:gfquot}

\sectionopening{Here we pass to the quotient by objects of length zero to obtain a length detecting zero in the construction of Section~\ref{sec:gfpos}.}

If $\mathcal B$ is a $k$-linear abelian category with an additive length $\ell$ with values in $[0,+\infty]$ and $\ell(0)=0$, then $\mathcal N=\{X:\ell(X)=0\}$ is a Serre subcategory; in particular all subquotients of a null object are null. The quotient
\[
                        Q:\mathcal B\to\mathcal B/\mathcal N
\]
is exact with kernel $\mathcal N$ by \cite[Lemmas~10.2 and~10.6]{Hom32}, taking a larger universe for the categories of modules if necessary.

The denominators are the maps $s$ with $\ker s,\operatorname{coker}s\in\mathcal N$. They are closed under composition by the kernel and cokernel sequence of a composite. Pulling a denominator back gives one since the kernel is unchanged and the cokernel embeds in the old cokernel. Dually they are preserved by pushout. If postcomposition by a denominator kills a difference, that difference has null image and restricting to its kernel is an allowed refinement making the maps equal.

Dually quotient by the image of a difference killed by precomposition. These are the two fraction conditions in the proof of \cite[Lemma~10.6]{Hom32}. Thus every map may be written $Q(g)Q(s)^{-1}$ with denominator $s$, or with the denominator on the other side. The $k$-linear operations are given by refining to a common denominator and using them on the numerators.

By exactness, $\ker Q(f)=Q(\ker f)$ and $\operatorname{coker}Q(f)=Q(\operatorname{coker}f)$ for every arrow $f$ of $\mathcal B$, as in \cite[Lemma~8.4]{Hom32}.

A denominator preserves length by additivity on the two sequences through its image. If $Q(g)Q(s)^{-1}$ is invertible, $Q(g)$ is invertible so $g$ is also a denominator by exactness and the kernel assertion. Thus $\ell(QX)=\ell(X)$ is well defined up to isomorphism and detects zero. For additivity, represent an inclusion in the quotient by such a fraction; its image and cokernel are those of $Q(g)$, and the inclusion identifies its source with this image. The old length equality for $\im g$, its ambient object and $\operatorname{coker}g$ gives additivity, also for infinite lengths and without subtraction.

\subsubsection{Realizing the positive part}\label{sec:gfreal}

\sectionopening{Here we realize the positive part of the functional of Section~\ref{sec:gfpos} by a functor on a small diagram of nilpotent objects.}

Let $\mathcal J$ be a small $k$-linear abelian subcategory of $\mathcal H_{\rm nil}$ with exact inclusion, containing a given small diagram. Size convention: in a larger universe one may take the full subcategory on the given objects enlarged successively by chosen zero, finite sums, kernels and cokernels, taking a countable union. For a result small in the original universe one can instead start with just the given objects and arrows and allow a non-full subcategory.

At each stage adjoin identities, composites and finite $k$-linear combinations. Adjoin zero and finite biproducts with their structure maps, and kernels and cokernels of the arrows with their structure maps. Include the factorizations for all previously given arrows through all previously chosen kernels or cokernels for which the corresponding composite vanishes.

For each arrow include the coimage to image comparison and its inverse for the chosen constructions. All these operations take a set of data to a set of data, using names for the chosen objects and maps if necessary. Iterate countably. Existence in any required universal property holds at some finite stage and uniqueness is inherited. The resulting category is abelian with exact inclusion. We always use $\nu^\pm$ computed before this restriction.

\begin{proposition}\label{prop:gfreal}
There is a small $k$-linear abelian category with a finite additive length $\ell$ detecting zero, and a $k$-linear additive functor $P'$ into it from $\mathcal J$, preserving kernels, such that
\begin{equation}\label{eq:gfreal}
     \ell(P'X)=\nu^+(X),\qquad
     \operatorname{rk}(P'f)=\nu^+(X)-\nu^+(\ker f)
                                \quad(f:X\to Y).
\end{equation}
Here $\operatorname{rk}(g)=\ell(\im g)$. The functor $P'$ takes every short exact sequence whose first object is positive for $\nu$ to a short exact sequence.
\end{proposition}
\begin{proof}
Take the $k$-linear contravariant functors from $\mathcal J$ to $k$-vector spaces with a presentation
\begin{equation}\label{eq:gfpres}
              h_X\xrightarrow{h_f} h_Y\to M\to0,\qquad
                         h_X=\Hom_{\mathcal J}(-,X),
\end{equation}
exact at each object. Finite sums of representables are representable. Up to isomorphism the presentations give a small category, since the map in each is specified by an arrow in $\mathcal J$ and a map out of $M$ is determined by its composite with $h_Y\to M$. We can choose the pointwise presented representatives throughout.

By the Yoneda lemma a map $h_X\to M$ is determined by, and may be prescribed as, its value on $1_X$; thus representables are projective for pointwise surjections. For a map $M\to M'$ lift on generators to $g:Y\to Y'$ using the two presentations with relations $f,f'$. The pointwise cokernel has generators $h_{Y'}$ with relations given by $(g,f'):Y\oplus X'\to Y'$. For the kernel take $W=\ker(g,-f')\subseteq Y\oplus X'$ and use
\[
                     h_{W\times_Y X}\longrightarrow h_W .
\]
Indeed a map $y$ into $Y$ represents an element of the kernel iff $gy$ lifts through $f'$; a choice of lift gives an element of $h_W$, which represents zero iff $y$ lifts through $f$. Thus the displayed map presents the kernel. Consequently the category is abelian with pointwise exactness, since kernels, cokernels and the coimage to image comparison are computed pointwise.

The presentation extends to
\[
       0\longrightarrow h_{\ker f}\longrightarrow h_X
                  \longrightarrow h_Y\longrightarrow M\longrightarrow0.
\]
Give $h_U$ the value $\nu^+(U)$ and $M$ the Euler value of this projective resolution, namely
\begin{equation}\label{eq:gfeuler}
                      \nu^+(Y)-\nu^+(X)+\nu^+(\ker f)\ge0
\end{equation}
by \eqref{eq:gfposkern}. To check independence compare any two finite resolutions by representables. Lift the identity of $M$ on degree zero using projectivity, then lift on successive terms by the surjections onto cycles. The cone of the comparison is exact by the homology sequence. Every bounded exact complex of projectives splits successively from the right, starting by splitting the surjection onto its last term, leaving a projective kernel as a summand.

Every summand of a representable is representable (the idempotent comes from one on the representing object, and idempotents split in $\mathcal J$). Hence by \eqref{eq:gfpossum} the Euler value of the cone, the difference of the two Euler values, is zero, proving independence.

For additivity in a short exact sequence choose such resolutions of the ends. At degree zero, lift the right generators into the middle and adjoin the left generators along the inclusion. This surjects onto the middle object and gives a short exact sequence of kernels. Indeed project the kernel onto the right kernel. A lift of a right relation has value in the left object and can be corrected by the left generators.

The kernel of this projection is the left kernel, all of which may be checked pointwise. Repeat on the resulting short exact sequence until the end resolutions terminate. The middle resolution has terms the direct sums of the end terms and hence gives additivity by \eqref{eq:gfpossum}.

Apply Section~\ref{sec:gfquot} to this nonnegative Euler length. Send $X$ to $h_X$ and then to this quotient. This is $k$-linear and preserves kernels by pointwise computation and exactness of the quotient. The length and rank identities \eqref{eq:gfreal} follow. In a short exact sequence $0\to A\to B\to C_1\to0$ with $A$ positive, \eqref{eq:gfposkern} gives
\[
        \nu^-(B)\le \nu^-(A)+\nu^-(C_1)=\nu^-(C_1).
\]
The reverse bound follows by checking it on the quotients of $C_1$, so $\nu^+(B)=\nu^+(A)+\nu^+(C_1)$. Since $P'$ preserves the kernel, the final cokernel has length zero, proving exactness.
\end{proof}

\begin{corollary}\label{cor:gferror}
For a complex $A\xrightarrow f B\xrightarrow g C_1$ with $A$ positive, write $H=\ker g/\im f$. Then
\[
       \ell\big(\ker(P'g)/\im(P'f)\big)=\nu^+(H)+\nu^-(\ker f).
\]
In particular for any cochain complex $Y^\bullet$ of positive objects in $\mathcal J$,
\begin{equation}\label{eq:gferrorcoh}
       \ell H^j(P'Y^\bullet)
                 =\nu^+(H^j(Y^\bullet))+\nu^-(H^{j-1}(Y^\bullet)).
\end{equation}
\end{corollary}
\begin{proof}
Positivity passes to quotients. Thus $\im f$ is positive and the proof of Proposition~\ref{prop:gfreal}, applied to the inclusion $\im f\subseteq\ker g$, gives $\nu^-(\ker g)=\nu^-(H)$. By \eqref{eq:gfreal} the length in question is
\[
     \nu^+(\ker g)-\nu^+(A)+\nu^+(\ker f)
      =\nu(H)+\nu^-(\ker g)+\nu^-(\ker f)
\]
using additivity of $\nu$ and positivity of $A$. This proves the first formula. For a cochain complex the preceding image in $\ker f$ is positive too, so quotienting by it leaves $\nu^-(\ker f)$ unchanged. This proves \eqref{eq:gferrorcoh}.
\end{proof}

\subsection{Exactness checked on finitely many grades}\label{sec:gfinput}

\sectionopening{In this subsection, we give a finite set of degrees on which exactness implies exactness after applying the functor of Section~\ref{sec:gfreal}.}

Use $\mathcal A,\mathcal A_*$ as in Section~\ref{sec:gfchart} and the axes $z_0,\ldots,z_r$ of degree $h$. An $\mathcal A$-module with coefficients in a small $k$-linear abelian category $\mathcal C$ is a family $M_g$ in that category with compatible $k$-linear actions of the homogeneous parts of the algebra. Thus the action of $s\in\mathcal A_d$ is a map $M_g\to M_{g+d}$, linear in $s$, respecting identity and multiplication.

Arrows are the grade-preserving maps commuting with the actions. We use the length and realization of Theorem~\ref{thm:gwlength} and write $|M_g|$ for the original length.

\subsubsection{Regularity along a ray}

\sectionopening{Here we characterize regularity along the ray $\ell h$ by comparing the Koszul complexes with the covering complex of Section~\ref{sec:gplocal}.}

Call $M$ regular on the ray if, for every $l\ge0$, the following cochain Koszul complex is exact in $\mathcal C$,
\begin{equation}\label{eq:gfreg}
  0\longrightarrow M_{lh}\longrightarrow
      \bigoplus_i M_{(l+1)h}\longrightarrow\cdots
                \longrightarrow M_{(l+r+1)h}\longrightarrow 0 .
\end{equation}
Terms are indexed by subsets of $\{0,\ldots,r\}$, with the alternating multiplications by the added coordinate. Write $\bar M$ for the ordinary graded module after coefficient realization and $J(M)$ for its image as a complex in degree zero in the local category.

\begin{lemma}\label{lem:gfreg}
The module $M$ is regular on the ray if and only if for all $l\ge0$ the map
\[
                 \bar M_{lh}\longrightarrow(\widehat{\bar M})_{lh}
\]
to the covering complex of Section~\ref{sec:gplocal} is a quasi-isomorphism. In particular the finite Koszul complexes \eqref{eq:gfreg} for all $l$ may be used before any exact $k$-linear change of coefficients.
\end{lemma}
\begin{proof}
Suppose first the quasi-isomorphisms are given. In the double complex obtained by using the covering complex in \eqref{eq:gfreg}, on each intersection of the cover the Koszul complex is contractible (one axis is invertible), so the double complex is acyclic. Taking covering cohomology first recovers just the realization of \eqref{eq:gfreg} in a single cohomological degree. Exactness follows in $\mathcal C$ by faithfulness and exactness of the realization.

Conversely these complexes stay exact when each $z_i$ is replaced by an arbitrary positive power $z_i^{a_i}$ and the term for $S$ is placed in internal grade $(l+\sum_{i\in S}a_i)h$. To see this in the realization, fix the other factors and split one exponent into $a+b$ with $a,b>0$. The two-term complexes for $z_i^a,z_i^{a+b},z_i^b$ in degrees zero and one form the triangle of fibres for a composite, with the last starting $ah$ farther along the ray.

The same holds with all other factors included, by using their complex as the source of these multiplications and the appropriate twists as targets. Induction on the sum of exponents, simultaneously for every $l$, proves the assertion.

Now take $a_i=n$ for all $i$ and pass from $n$ to $n+1$ on the subset $S$ by $\prod_{i\in S}z_i$. This is a cochain map. The directed limit is $\bar M_{lh}$ on $S=\varnothing$ and the localization at this product in grade $lh$ on every nonempty $S$. The differentials are the alternating restrictions by the fraction description with denominator $(\prod_{i\in S}z_i)^n$.

Exactness of filtered colimits gives exactness of the augmented covering complex. These Koszul complexes involve only finite sums and exactness, whence the last assertion.
\end{proof}

If $M'\to M\to M''$ has zero composite and is short exact in all grades $lh$, $l\ge0$, then regularity of two of $M',M,M''$ implies that of the third, by the homology sequence of the termwise short exact sequence of Koszul complexes \eqref{eq:gfreg}.

\subsubsection{The functor and its exactness}

\sectionopening{Here we apply the phase bounds of Section~\ref{sec:gmop} to prove exactness through the prescribed term of a complex of regular nilpotent modules.}

Call a module $M$ nilpotent if $\forall v\in V\ \exists N_v\ge1$: $B_v^{N_v}=0$ on all $M_g$. Here $N_v$ may depend on $v$ and $M$; none is fixed for the category.

\begin{theorem}\label{thm:gfinput}
Take the assumptions of Section~\ref{sec:gfchart} and Theorem~\ref{thm:gwlength}. Fix $b,C,c_j$ from Theorem~\ref{thm:gmop}, and suppose $\alpha_*$ satisfies \eqref{eq:gfsigned} and is additive on triangles. For $t\ge0$, $D\cos(1/32)\ge KC$ there is a $k$-linear additive functor $P_t$ from the full category of regular nilpotent modules into a small $k$-linear abelian category with additive finite length detecting zero, such that:
\begin{enumerate}
\item If $J(M)\simeq FE$ with $E\in\mathcal D_*$, then
\begin{equation}\label{eq:gfvalue}
       \ell(P_tM)=t\left(D\sum_{j=0}^r\Re(c_j)|M_{jh}|+\alpha_*(E)\right).
\end{equation}
In particular $D=4KC$ is permitted simultaneously for either sign of the functional and for zero, using a separate functor for each choice.
\item For $m\ge0$ consider a complex
\begin{equation}\label{eq:gfstring}
             0\longrightarrow M_0\xrightarrow{d_0}M_1
                \longrightarrow\cdots\xrightarrow{d_m}M_{m+1}
\end{equation}
of modules with $d_{i+1}d_i=0$ in all grades. If it is exact through $M_m$ in every grade $jh$, $0\le j\le b$, then its image under $P_t$ is exact through $P_tM_m$. In particular a short exact sequence on these grades with zero composite is taken to a short exact sequence.
\end{enumerate}
The same functor works for every length and every choice of arrows in \eqref{eq:gfstring}.
\end{theorem}

\begin{proof}
The category of these modules is small, since the grades, action data, coefficient objects and morphisms are sets. Its image under $J$ lies in the finite category by Lemma~\ref{lem:gfreg} and the finite lengths of the prescribed grades. Set $\sigma=1/32$. Then \eqref{eq:gmregular} puts the image in $(-\sigma,\sigma]$. The leading forms act invertibly by the chart criterion of Section~\ref{sec:gfchart}.

Since $B_v^{N_v}=0$, also $\tau_v^{N_v}=0$, so the whole diagram belongs to $\mathcal H_{\rm nil}$ and all arrows are $k$-linear under the coefficient realization and localization. Take $\mathcal J$ as in Section~\ref{sec:gfreal} for this diagram, and set $P_t=P'J$. On this sector $\nu^+=\nu$ by Lemma~\ref{lem:gfpos}. For a fibre image we have $\alpha(J(M))=\alpha_*(E)$ by Proposition~\ref{prop:gfnil}.

The covering complex at $jh$ has cohomology only in degree zero, of length $|M_{jh}|$, so \eqref{eq:gmcharge} gives \eqref{eq:gfvalue}.

To use the exactness assumptions, take cohomology functors with values in the quotient of $R$-modules by null modules as in Section~\ref{sec:gfquot}. These functors are defined on the localization, since every local equivalence induces an isomorphism on each of them by Section~\ref{sec:gplocal}. For triangles the long sequences remain exact by exactness of the quotient, first on representative cone triangles and then on isomorphic triangles.

For each module $M$ the identifications of these cohomology objects with the coefficient objects $M_{jh}$ are natural by the augmentation in Lemma~\ref{lem:gfreg}.

Set $X_i=J(M_i)$, $Y_0=X_0$. Factor $J(d_i)=f_iq_i$ inductively with $q_i:X_i\twoheadrightarrow Y_i$ in the heart, $q_0=1$, and $f_i:Y_i\to X_{i+1}$. At each prescribed grade $jh$ require $Y_i$ to have cohomology only in degree zero, equal there to $\operatorname{coker}(d_{i-1})_{jh}$ with $d_{-1}=0$, and $q_i$ to induce the quotient map. Exactness at $M_i$ then makes $f_i$ injective on the cohomology in these grades.

Form the triangle
\[
                        Y_i\xrightarrow{f_i} X_{i+1}\longrightarrow Y_{i+1}.
\]
The cone lies in the chart, and by the long sequences its cohomology at each prescribed grade $jh$ is $\operatorname{coker}(d_i)_{jh}$ in degree zero, with the natural quotient map. Hence it belongs to the sector by \eqref{eq:gmregular}. This is a short exact sequence in the chart heart by Lemma~\ref{lem:gpheart}, in particular $Y_{i+1}$ is nilpotent as a quotient.

For $i<m$, $J(d_{i+1})f_iq_i=J(d_{i+1})J(d_i)=0$ and $q_i$ is epic, so $J(d_{i+1})f_i=0$ and $J(d_{i+1})$ factors through $Y_{i+1}$, continuing the induction. The cokernels may be taken in $\mathcal J$ by its exact inclusion and the uniqueness of heart cokernels. This also places all induced factorizations in $\mathcal J$.

Every short exact step stays exact under $P'$ by Proposition~\ref{prop:gfreal}. Consequently $P_t d_i$ is the composite of an epimorphism with a monomorphism, with image the kernel of the next arrow whenever that arrow is present. The first map is monic, and this gives exactly the asserted range. For a short exact sequence append a zero to the right and apply the exactness assertion through the preceding object.
\end{proof}

\subsubsection{What a single grade determines}\label{sec:gfone}

\sectionopening{Here we use the Koszul complexes of Section~\ref{sec:gfinput} to bound the rank of a graded map in terms of its rank in one degree.}

Let $M$ be regular on the ray and $f:M\to N$ any graded arrow. For each $q_0\ge r$,
\begin{equation}\label{eq:gfone}
                          f_{q_0h}=0\quad\Longrightarrow\quad J(f)=0 .
\end{equation}
Indeed for $l\ge r$ the last arrow of \eqref{eq:gfreg} started at $(l-r)h$ is an epimorphism $\bigoplus_{i=0}^rM_{lh}\twoheadrightarrow M_{(l+1)h}$. By naturality $f_{lh}=0$ for all $l\ge q_0$. After realizing the coefficients and inverting $z_i$, every fraction in diagonal degree can be written with numerator in such a grade by multiplying both numerator and denominator by a further power.

The localized map $f$ vanishes in every diagonal degree. For any $g$, write $z_i^N=\sum_\nu b_{i\nu}c_{i\nu}$ as in \eqref{eq:gpaxis}. Each $c_{i\nu}$ takes degree $g$ to a diagonal degree, so $z_i^N f=\sum_\nu b_{i\nu}f c_{i\nu}=0$ there. Invertibility of $z_i$ gives $f=0$ on the chart, so the induced map of covering complexes is zero; as the covering augmentations are local equivalences, \eqref{eq:gfone} follows.

For regular $N$ the converse holds: by regularity the degree-zero cohomology at $q_0h$, in the quotient by null modules, is the realized arrow $f_{q_0h}$, so $J(f)=0$ forces $|\im f_{q_0h}|=0$, i.e.\ $f_{q_0h}=0$. Taking differences gives the same for equality of two arrows.

For regular $M,N$ and $\operatorname{rk}g=|\im g|$ in $\mathcal C$,
\begin{equation}\label{eq:gfonerank}
       \operatorname{rk} f_{lh}
          \le \binom{r+|l-q_0|}{r}\operatorname{rk} f_{q_0h}
                                \qquad(l\ge0,\ q_0\ge r).
\end{equation}
There are $\binom{r+n}{r}$ monomials of degree $n$ in $r+1$ variables. For $l\ge q_0$ iterate the epimorphisms on the source; since the axes commute, repeated columns with the same monomial up to sign may be removed without changing the image, so $\operatorname{rk}f_{lh}$ is at most a sum of $\binom{r+l-q_0}{r}$ ranks at $q_0h$, one per monomial of degree $l-q_0$. For $l<q_0$ iterate the initial monomorphism of \eqref{eq:gfreg} on the target, again removing repeated coordinates: the image at $lh$ embeds in $\binom{r+q_0-l}{r}$ copies of the image at $q_0h$, one per monomial of degree $q_0-l$. This proves \eqref{eq:gfonerank}.

Consequently the exactness assertion of Theorem~\ref{thm:gfinput} remains valid under exactness in the prescribed grades alone, including zero composites only on these grades: by \eqref{eq:gfone} every composite vanishes after $J$, which is all the proof used. This does not reduce the number of grades used for the phase bounds of the successive cones.

Similarly the hypothesis on a module can be relaxed to the vanishing of a power of each $B_v$ on the source grade $rh$. Apply \eqref{eq:gfone} to the map to the corresponding internal twist. It places $J(M)$ in the nilpotent chart heart, so the construction can be made on this entire enlarged diagram.

The threshold $r$ in \eqref{eq:gfone} cannot be lowered: over $S=k[z_0,\ldots,z_r]$ with $\deg z_i=1$ take $S(-r)$, so $S(-r)_l=0$ for $0\le l<r$. It is regular along the ray by the monomial calculation in Lemma~\ref{aph:cech}, since for twists $l-r\ge-r$ the top cohomology vanishes. But its identity survives localization, as seen at degree $r$.

\subsection{The detector on arbitrary finite complexes}\label{sec:gdtest}

\sectionopening{In this subsection, we construct the signed functional required in Section~\ref{sec:gfnil} on all finite complexes over the parameter fibre.}

We construct the functional of \eqref{eq:gfsigned} for \eqref{eq:gmalgebras}. Two uniformity issues arise. A bound for the two modules in Section~\ref{sec:gwthin} would leave the value of the functional on the other objects in the phase cuts uncontrolled. In addition, summing individual estimates over a family of disjoint colours could introduce its cardinality in the coefficient of the real charge.

We use the method of \textit{constantterm} \cite{GLN} of first taking a nonnegative bound additive in the colour variable, and then moving all the varying auxiliary matrices into a fixed finite list of ordinary twists.

\subsubsection{A factorization estimate}

\sectionopening{Here we bound a subadditive function on complexes by factoring powers of the central coordinates as in Section~\ref{sec:gplocal}.}

For use with the first or the product grading consider $r+1$ coordinates $z_0,\ldots,z_r$ of common degree $h$ as in Section~\ref{sec:gplocal}. We may equally well use a cover of a projective scheme by these nonvanishing opens, with twists by the corresponding line in place of internal shifts. In that case use the bounded covering calculation of Section~\ref{sec:gwbase}, taking its total complex on complexes.

We will use nonnegative functions $\mathfrak m$ on complexes, invariant under isomorphism and shifts in the localized category, zero at zero, monotone on summands and subadditive on triangles,
\[
          \mathfrak m(L)\le\mathfrak m(L')+\mathfrak m(L'')
                              \qquad (L'\to L\to L'').
\]
For example $\mathfrak m=n_g$ as in \eqref{eq:gpsize} for a fixed internal grade $g$, possibly $+\infty$.

Suppose, for an integer $N\ge1$, that we have factorizations
\[
                    L\longrightarrow V_i\longrightarrow L(Nh)
                                  \quad\text{of }z_i^N .
\]
Then
\begin{equation}\label{eq:gdfactor}
       \mathfrak m(L)\le
        \sum_{i=0}^r\sum_{l=0}^i\binom{i}{l}
                              \mathfrak m\big(V_i(lNh)\big).
\end{equation}
Indeed apply the proof of Proposition~\ref{prop:gpsize} with the two-term cochain directions $z_i^N$. After the first $i$ directions the current complex is a summand of an extension of the next one and the first $i$ directions applied to $V_i$, by the triangle for a factored map. After all $r+1$ directions the result vanishes, since the complex contracts on each member of the cover.

Filtering the complex on $V_i$ by the number $l$ of twisted terms gives the multiplicity in \eqref{eq:gdfactor}. It also gives a range assertion: if every cohomology object on the right is null outside a bounded range, so is the cohomology on the left (allowing the shifts of the finitely many columns). With identical $V_i=V$ the coefficient of $\mathfrak m(V(lNh))$ is $\sum_{i=l}^r\binom il=\binom{r+1}{l+1}$, by Pascal's rule and induction on $r$.

\subsubsection{Derived restriction to the detector}

\sectionopening{Here we extend the intersection calculation of Section~\ref{sec:gwtor} to finite complexes by deriving restriction to $D$.}

Use the notation $P_*,D,i,j,H,a$ of Section~\ref{sec:gwtor} and \eqref{eq:gmalgebras}. In this subsection $D$ again denotes the closed detector, and the coefficient multiplying the real charge will be written out. Use the $a+1$ axes $x_0,\ldots,x_a$ on $P_*$. For finite $W_*$-complexes $L$ with $R$-coefficients let
\[
        n_1(L)=\sum_{b=0}^{a}\sum_j\lambda H^j_{bH}(L),
        \qquad
        U^j(L)=\mathbb H^j(P_*,\,\widetilde L
                        \otimes_{\OO_{P_*}}^{\mathbf L}i_*\OO_D).
\]
Finiteness for $n_1$ includes the range condition of Section~\ref{sec:gpsize}. In the expression for $U^j$ use the bounded vector bundle resolution of $i_*\OO_D$ in Section~\ref{sec:gwtor}, tensor it with the sheafified complex, and take total cohomology on the affine cover. This computes the derived tensor also for unbounded cochains, since the resolution is bounded with flat terms. When using objects in the localization we will take these cohomology groups modulo null modules.

\begin{proposition}\label{prop:gdtest}
There is a constant $C_D$ independent of the coefficient realization such that
\begin{equation}\label{eq:gdsize}
                    \sum_j\lambda U^j(L)\le C_D n_1(L)
\end{equation}
and these groups are null outside a bounded range. They have natural operators $e_A$ for every measurable colour $A$ on the detector sheet. Local equivalences give isomorphisms modulo null modules respecting the operators, and the long sequences on triangles are equivariant.
\end{proposition}
\begin{proof}
First consider a single vector bundle $V$ in the resolution. Choose a surjection $\OO_{P_*}(-bH)^d\to V$ by high generation and let $K_1$ be the kernel. For sufficiently large $N$,
\[
                    H^1(P_*,V^\vee\otimes K_1(NH))=0
\]
by the high twist calculation for coherent sheaves in Lemma~\ref{aph:cech} and its proof applied after closed immersion. That proof also gives the generating surjection used here. Thus $x_i^N1_V:V\to V(NH)$ lifts to a map $V\to\OO_{P_*}((N-b)H)^d$ for each $i$, by the exact sequence after tensoring with $V^\vee(NH)$. This uses just the usual very ample line $H$, restricted to the closed scheme $P_*$.

Tensor these factorizations with $\widetilde L$ and apply \eqref{eq:gdfactor} to the total cohomology length. The right side uses finitely many fixed twists of $\widetilde L$ alone, each bounded in length and range by Proposition~\ref{prop:gpsize}. Summing over all resolution terms by the finite filtration proves \eqref{eq:gdsize} and the range assertion. A locally null complex is taken to null cohomology by the same argument.

For the operators take the other direction of resolution as in Section~\ref{sec:gwextend}. On each term $M$ of $L$ use the functorial surjection $W_*\otimes_k M\to M$ with $R$ acting on the second factor. Resolve its kernel similarly up to a total of $m-d_D$ surjections, retaining the final kernel. Use $M$ itself for zero steps. In each fixed resolution degree this is an additive exact functor on modules by induction, using exactness of tensor over $k$ and the kernel sequence.

Call the total sheaf complex so obtained $Q(L)$. Its augmentation to $\widetilde L$ is a quasi-isomorphism by the bounded resolution direction.

The terms before the last kernel are flat over $P_*$ along $D$ by Proposition~\ref{prop:gwflat}, since after forgetting the auxiliary action they are sums of twists of $\widetilde{W_*}$. At $D$ the last kernel has vanishing higher tensor homology against $i_*\OO_D$ by $m-d_D$ dimension shifts and the length of the resolution of $i_*\OO_D$. Away from $D$ this vanishing holds for every module.

Tensoring the two resolutions together, the augmentations in the two directions give quasi-isomorphisms to the complex used to define $U^j$ and to
\[
                               Q(L)\otimes i_*\OO_D ,
\]
respectively. The comparison remains valid on the total affine covering complexes by the finite auxiliary directions, as in Section~\ref{sec:gplocal}.

On the latter complex use left multiplication by the actual sections $\psi_A$ of $\widetilde{W_*}|_D$ from Proposition~\ref{prop:gwcolour}. These commute with all the differentials, restriction maps and $R$-actions. Here we use agreement on $D$ before taking cohomology. The functorial resolution and totalization with the usual signs commute with cochain homotopy and cones.

Hence the induced operators $e_A$ on $U^j$ respect the long sequences including the connecting maps. A local equivalence thus gives an equivariant map with null kernel and cokernel, proving the assertion also on roofs.
\end{proof}

\subsubsection{Disjoint colours on the whole category}\label{sec:gdcolour}

\sectionopening{Here we extend the colour projections of Section~\ref{sec:gwextend} to arbitrary finite complexes and prove a uniform bound for disjoint colours.}

We refine the finite list construction \eqref{eq:gwtype} so that the numerical contribution of a colour on an arbitrary complex is defined independently of the other colours used. Work in the abelian category of finite-length objects of the quotient in Section~\ref{sec:gfquot} for $R$-modules. Here finite length means $\lambda<\infty$, not a finite composition series. Use the Boolean algebra of colours, with unit $\Omega$.

Let $U$ have endomorphisms $e_A$ indexed by all the colours. An invariant object or factor means one preserved by all these operators, with their induced action. Call an action Boolean if
\[
          e_\Omega=1,\qquad e_{A\cap B}=e_Ae_B,\qquad
          e_{A\sqcup B}=e_A+e_B
\]
for all colours $A,B$, with $A\cap B=\varnothing$ in the last identity. These conditions are imposed in the quotient and are inherited by invariant subquotients. With a Boolean action the images of complementary projections split the object, and the ranks of the $e_A$ are finitely additive in $A$: for disjoint $A,B$, $e_Ae_B=e_Be_A=0$, so $\im e_A\oplus\im e_B\to\im e_{A\sqcup B}$ is an isomorphism with inverse $(e_A,e_B)$.

In every invariant short exact sequence with Boolean middle term, ranks add for each colour since splitting by an idempotent splits the exact sequence into two exact sequences.

Without imposing these identities on $U$, define
\[
         \beta_U(A)=\sup_{\mathcal L}
            \sum_{\substack{Q\ \text{a factor of }\mathcal L\\
                                \text{with Boolean action}}}
                         \lambda(\im(e_A|_Q)),
\]
over all finite invariant filtrations. Each sum is $\le\lambda(U)$, and refinement does not decrease it for any $A$, by the rank equalities on factors already Boolean. The intersection and sum construction in the proof of Proposition~\ref{prop:gfnil} gives two refinements with isomorphic corresponding factors. All their maps respect the operators by construction.

Thus any finitely many suprema can be approached with one filtration. In particular $\beta_U$ is nonnegative and finitely additive in the colour, and equals the rank function when the original action is Boolean.

Let $0\to U'\to U\to U''\to0$ be invariant and short exact. Concatenating a filtration of $U'$ with the inverse image of one of $U''$ gives $\beta_U\ge\beta_{U'}+\beta_{U''}$. Refining any filtration of $U$ against $U'\subseteq U$ splits its factors between $U'$ and $U''$, giving $\beta_U\le\beta_{U'}+\beta_{U''}$. Thus $\beta_U=\beta_{U'}+\beta_{U''}$. This argument does not require a common exponent for any failure of the Boolean relations on the initial $U$.

For a finite first complex put
\begin{align}
           M_A(L)&=\sum_j\beta_{U^j(L)}(A),\notag\\
           \chi_A(L)&=\sum_j(-1)^j\beta_{U^j(L)}(A).
                                                      \label{eq:gdchi}
\end{align}
Proposition~\ref{prop:gdtest} gives isomorphism invariance. The nonnegative function $M_A$ meets the hypotheses of \eqref{eq:gdfactor} by direct sum additivity, reindexing under shifts and the triangle estimate: each consecutive triple $X\to Y\to Z$ in the long exact sequence gives $0\to\im(X\to Y)\to Y\to\im(Y\to Z)\to0$, so $\beta_Y(A)\le\beta_X(A)+\beta_Z(A)$. Alternating the same identities cancels the images in pairs, proving additivity of $\chi_A$ since the ends vanish in the quotient by the range bound. In particular for disjoint $A_i$,
\begin{equation}\label{eq:gddisjoint}
          |\chi_A(L)|\le M_A(L),\qquad
                         \sum_i M_{A_i}(L)\le C_D n_1(L)
\end{equation}
by \eqref{eq:gdsize} and finite additivity in the colours.

For $L=M_1(g)$ and $M_2(C')(g)$ and every colour $A$, the values in \eqref{eq:gdchi} satisfy
\begin{equation}\label{eq:gdthin}
                          \chi_A(L)=\alpha_{\rm hom}(L,A).
\end{equation}
By Section~\ref{sec:gwextend}, the calculation taking tensor homology first gives a page of finite lengths with the action of the detector on the groups in Theorem~\ref{thm:gwdtor}. On these groups the action is Boolean for all colours by Theorem~\ref{thm:gwcolouraction}. All subsequent pages are invariant subquotients, so their $\beta$ values are the actual ranks.

The final filtration computes $\beta$ on total cohomology by its additivity just proved. Boundary terms cancel as in \eqref{eq:gwdtotal}. This proves \eqref{eq:gdthin}, with no simultaneous splitting on total cohomology, so \eqref{eq:gwdone} and \eqref{eq:gwdtwo} are the values of this extension on the two specified modules.

\subsection{Uniform bounds for the auxiliary matrices}\label{sec:gdpush}

\sectionopening{In this subsection, we bound the signed functional of Section~\ref{sec:gdtest} uniformly over the auxiliary systems of linear equations.}

Use the second factor $\mathfrak L$ of \eqref{eq:gmalgebras}, the spectator algebra, with coordinates $y_0,\ldots,y_q$. Write $J$ for a finite complex over $\mathcal A_*=W_*\otimes_k\mathfrak L$ with the commuting coefficient action. The size $n(J)$ is \eqref{eq:gpsize} for $h=(H,1)$ on the product. We use the same graded cohomology after forgetting the noncentral spectator operators, retaining the action of the polynomial algebra in the $y_j$.

By Proposition~\ref{prop:gpsize} with the central coordinates alone, for each product grade $g$ there is $C_g$ with $\sum_j\lambda H^j_g(J)\le C_g n(J)$.

\subsubsection{Projection onto the first factor}

\sectionopening{Here we estimate the cohomology of the first factor by the cohomology of the product, as in Section~\ref{sec:gmfinite}, in spectator degree zero.}

Let $p_*J$ be the total covering complex on $y_0,\ldots,y_q$ taken in spectator grade zero, retaining all first grades, the $W_*$-action and the coefficient action. On inverting $x_i$, each column used in computing the projection is a sum of localizations inverting $x_i$ and a nonempty set of the $y_j$.

These invert a product axis $x_i y_j$, so for a locally null complex all such columns have null cohomology, also after further localization; the finite filtration then shows that $p_*$ preserves local equivalences. It is exact on triangles by totalization. Moreover
\begin{equation}\label{eq:gdpush}
     H_g^j(p_*J)=H_{(g,0)}^j(J),\qquad
               n_1(p_*J)\le \sum_{b=0}^a C_{(bH,0)} n(J).
\end{equation}
For the first equality compute the left side with the two rectangular directions, adding the cover by all product axes as a third direction. On each intersection in the rectangular calculation some product axis is invertible, so inserting its index contracts the augmented third direction. In the other order each product intersection makes some first and some spectator coordinate invertible, contracting both augmented rectangular directions successively.

The augmentations give the natural identifications; this also proves the range bound and finiteness on the first factor.

\subsubsection{A family of locally split equations}

\sectionopening{Here we apply the factorization estimate of Section~\ref{sec:gdtest} to the solution complexes of locally split systems of equations.}

A bundle is a datum $V$ consisting of integers $a_V,u_V,d_V\ge0$ (width, twist, degree) and $a_V\times a_V$ matrices $D_j$ with entries homogeneous of degree $d_V$ in $\mathfrak L$, satisfying
\begin{equation}\label{eq:gdmat}
                             D_jD_l=y_j^{d_V} D_l
                             \qquad (0\le j,l\le q).
\end{equation}
Use column vectors with entries in a left module. For $u=u_V$, $d=d_V$ set
\begin{equation}\label{eq:gdsol}
          \mathcal T_V J=
             \{s\in J(0,u)^{a_V}: D_j s=y_j^d s\ (0\le j\le q)\}
\end{equation}
termwise, retaining the first action, the polynomial spectator action and the coefficient action. On inverting $y_l$ the solutions form $\operatorname{im}(y_l^{-d}D_l)$, the image of an idempotent: solutions are fixed by it, and $D_j\,y_l^{-d}D_l=y_j^d\,y_l^{-d}D_l$ by \eqref{eq:gdmat}. The formula is functorial in $J$ and additive, hence respects homotopies and cones.

Local equivalences are preserved since on each product chart the construction is a natural direct summand of the copies of the twist.

To check finiteness fix a bound $c\in\Z_{\ge0}$ with $u,d\le c$ and put $c'=\max(c,1)$. For a product axis $z=x_i y_j$, multiplication by $z^{c'}$ on $\mathcal T_VJ$ factors as
\begin{equation}\label{eq:gdsolfac}
       \mathcal T_VJ\hookrightarrow J(0,u)^{a_V}
           \xrightarrow{\,x_i^d z^{c'-d} D_j\,}
                      (\mathcal T_VJ)(c'h).
\end{equation}
The second arrow has degree $(c'H,c')$ and lands in the solution object by \eqref{eq:gdmat}; the composite is $z^{c'}$ by the defining equations on the source. Applying \eqref{eq:gdfactor} to each cohomology group in the size and its range gives finiteness of $\mathcal T_VJ$ by the twist estimates. Thus $p_*\mathcal T_V$ takes finite product complexes to finite first complexes.

\subsubsection{A bound independent of the number of colours}

\sectionopening{Here we use the disjointness estimate of Section~\ref{sec:gdcolour} to bound the sum of the absolute values independently of the number of colours.}

Define the real number
\[
                   \mathcal E(J,V;A)=\chi_A(p_*\mathcal T_VJ)
\]
and extend by real linearity to finite combinations $w=\sum_V w(V)V$. Each value is additive on triangles of $J$. It is also additive in bundles: $\mathcal E(J,V;A)=\mathcal E(J,V';A)+\mathcal E(J,V'';A)$ whenever arrows $V'\to V\to V''$, given by homogeneous matrices of degrees $u_V-u_{V'}$ and $u_{V''}-u_V$, induce a short exact sequence of solution spaces for every left $\mathfrak L$-module on which some $y_j$ acts invertibly.

This condition can be imposed without gradings: after localization, the component of the prescribed degree in any lift gives the assertion on graded parts. On the covering terms used in $p_*\mathcal T$, each of which inverts at least one of the central $y_j$, these maps are actual maps commuting with restrictions, the first action and cochain differentials.

Thus these covering complexes form a termwise short exact sequence, so the cone of the first arrow maps quasi-isomorphically to the third object, proving the assertion; no action of the matrices on solutions before localization is needed.

A combination has weight bounded by $c$ if
\begin{equation}\label{eq:gdcost}
     u_V,d_V\le c\quad(w(V)\ne0),\qquad
                         \sum_V |w(V)|a_V\le c.
\end{equation}
\begin{theorem}\label{thm:gdpush}
There is a positive integer $K$ for the fixed geometric data, product axes and $c$, independent of the coefficient length realization, with the following property. Let $A_1,\ldots,A_l$ be disjoint colours and choose independently a combination $w_i$ of weight bounded by $c$ for each. On the full finite fibre category the functional
\begin{equation}\label{eq:gdfunctional}
        \alpha_*(J)=\sum_{i=1}^l\mathcal E(J,w_i;A_i)
\end{equation}
is additive on triangles and satisfies
\begin{equation}\label{eq:gduniform}
          |\alpha_*(J)|\le\sum_{i=1}^l|\mathcal E(J,w_i;A_i)|
                            \le K n(J).
\end{equation}
\end{theorem}
\begin{proof}
After restriction to the first and central spectator actions apply \eqref{eq:gdfactor} to \eqref{eq:gdsolfac} with $\mathfrak m=M_A\circ p_*$. Indeed $p_*$ commutes with shifts and takes triangles to triangles, and the proof of \eqref{eq:gdfactor} uses only finite objects by the twist and finiteness estimates. Equations \eqref{eq:gdchi} and \eqref{eq:gddisjoint} give
\begin{equation}\label{eq:gdbrick}
 |\mathcal E(J,V;A)|\le
     a_V\sum_{s=0}^r\binom{r+1}{s+1}
                          M_A\big(p_*(J((0,u_V)+sc'h))\big).
\end{equation}
Since $u_V\le c$, the right side of \eqref{eq:gdbrick} is at most
\[
  a_V\sum_{u=0}^c\sum_{s=0}^r\binom{r+1}{s+1}M_A\big(p_*(J((0,u)+sc'h))\big),
\]
independent of the matrices, also for $a_V=0$. Using \eqref{eq:gdcost} and then summing over the colours gives the bound
\[
      c\sum_{u=0}^c\sum_{s=0}^r\binom{r+1}{s+1}
                  \sum_{i=1}^l M_{A_i}\big(p_*(J((0,u)+sc'h))\big).
\]
For each $u,s$ the inner sum concerns the single object $L=p_*(J((0,u)+sc'h))$, so it is $\le C_Dn_1(L)$ by \eqref{eq:gddisjoint}. Hence by \eqref{eq:gdpush} one may take any positive integer
\begin{equation}\label{eq:gdK}
          K\ge c C_D\sum_{u=0}^c\sum_{s=0}^r\binom{r+1}{s+1}
                             \sum_{b=0}^a C_{(bH,u)+sc'h}.
\end{equation}
This proves \eqref{eq:gduniform}. The order of the estimates matters, since the solution object can vary with the colour.
\end{proof}

\subsection{Evaluation on products and the common coefficients}\label{sec:gdbox}

\sectionopening{In this subsection, we compute the length assigned to $M\boxtimes N$ by the functor of Section~\ref{sec:gfinput}.}

We compute the functor of Theorem~\ref{thm:gfinput} on products $M\boxtimes N$ of a graded $W$-module $M$ in the coefficient category $\mathcal C$ and a spectator $N$, a graded left $\mathfrak L$-module with $\dim_kN_j<\infty$ for all $j$. Assume $M$ is regular on the nonnegative $H$-ray and $N$ is regular in nonnegative grades with respect to the $y_j$, in each case by the criterion of Section~\ref{sec:gfinput}.

For $q=0$ the latter condition says $y_0:N_j\xrightarrow{\sim}N_{j+1}$ for all $j\ge0$.

\subsubsection{Products with coefficients}

\sectionopening{Here we define the external product on which we evaluate the complexes of Section~\ref{sec:gdtest}.}

The product $M\boxtimes N$ has pieces
\[
                         (M\boxtimes N)_{(g,j)}=M_g\otimes_k N_j
\]
in the following sense. Choose bases in the spectator pieces and take the corresponding finite sums of $M_g$. The matrices of the spectator actions act on these sums using the structural $k$-action, and $W$ acts on $M$ in each entry. Composition of the matrices gives the module laws and changes of bases are natural isomorphisms. The same rule gives the action on arrows of both factors, linear in each.

Under the faithful realization this gives the ordinary graded tensor product over $k$. In particular applying a $k$-linear additive change of coefficients to the first factor commutes with forming this product.

This product is regular on the $h$-ray. The two directions of the rectangular covering calculation at $jh$ give the tensor product of the two covering complexes at $jH$ and $j$, since localization on one coordinate from each factor gives the tensor of the localizations, also on intersections (inverting a product of central elements inverts each one).

The comparison of \eqref{eq:gdpush} works in each spectator grade. Split the spectator complex into its cohomology and contractible pairs over the field, choosing complements to the boundaries in the cycles and to the cycles in each term. By regularity of both factors, for $j\ge0$ the product augmentation induces an isomorphism on cohomology.

If $M$ is nilpotent, so is $M\boxtimes N$; if $B_vM_g=0$ for all $v\in V$ and all $g$, then $M\boxtimes N$ is an actual $\mathcal A_*$-module.

\subsubsection{The sign in the spectator calculation}

\sectionopening{Here we compute $e(N,V)$ by an alternating sum of dimensions of the solution spaces of Section~\ref{sec:gdtest}.}

Let $\mathcal N$ be the sheaf of $N$ on $\mathbf P^q$ for the central coordinates and $\mathcal S_V(N)$ the solution sheaf of \eqref{eq:gdsol} inside $\mathcal N(u_V)^{a_V}$. No finite generation of $N$ over its central polynomial ring is required.

\begin{lemma}\label{lem:gdbox}
With $d=d_V$, $u=u_V$, the sections of $\mathcal S_V(N)(n)$ for $n\ge0$ are precisely
\[
                 S_V(N,n)=\{s\in N_{n+u}^{a_V}:D_j s=y_j^d s
                                                     \text{ for all }j\}.
\]
Moreover $H^i(\mathcal S_V(N)(n))=0$ for $i>0$, $n\ge qd$. At $n=0$ all the cohomology groups are finite dimensional, and their Euler characteristic $e(N,V)$ satisfies for every integer $n_0\ge\max(1,qd)$
\begin{equation}\label{eq:gdeuler}
     e(N,V)=\sum_{l=1}^{q+1}(-1)^{l-1}\binom{q+1}{l}
                                      \dim_k S_V(N,ln_0).
\end{equation}
\end{lemma}
\begin{proof}
The sections are the kernel of the equations on global sections; the source and target degrees $n+u,n+u+d$ are $\ge0$, so they are given by the stated graded pieces.

Put $S_0=\mathcal S_V(N)$ and $F_0=\mathcal N(u)^{a_V}$. We have an inclusion $\iota_0:S_0\to F_0$ and maps $r_{0,j}:F_0\to S_0(d)$ given by $D_j$ with $r_{0,j}\iota_0=y_j^d$. Suppose these data have been constructed for index $b$. The tuple of the $r_{b,j}(-d)$ gives an epimorphism
\[
                       R_b:F_{b+1}=F_b(-d)^{q+1}\longrightarrow S_b
\]
since some $y_j$ generates the line at each point. Let $\iota_{b+1}:S_{b+1}\to F_{b+1}$ be the kernel. Write $s_j:S_b\to F_{b+1}(d)$ for the map inserting $\iota_b$ into the $j$-th summand. The map $y_j^d1-s_j R_b$ lands in $S_{b+1}(d)$ since $R_b(d)s_j=y_j^d$, and restricts to $y_j^d$ on $S_{b+1}$. This gives the next maps $r_{b+1,j}$.

For $n\ge qd$ all $F_b(n)$ for $0\le b\le q$ are direct sums of $\mathcal N(u+n-bd)$ acyclic in positive degrees. The short exact sequences with middle term $F_{b+1}(n)$ identify $H^i(S_0(n))$ with $H^{i+q}(S_q(n))$ for $i>0$. The latter is zero by the $q+1$ covering opens, which also proves the assertion when $q=0$.

Finally the Koszul complex of the $y_j^{n_0}$ on $S_0$ is exact by local contraction. With the initial term removed, its term in cochain degree $l-1$ is $S_0(ln_0)^{\oplus\binom{q+1}{l}}$ ($1\le l\le q+1$). Applying the covering complex, exactness with the initial term included shows that this deleted complex computes the cohomology of $S_0$.

By the two assertions just proved, the remaining terms have zero positive cohomology and finite-dimensional sections, so their sections form a finite complex computing that cohomology. This gives finiteness and \eqref{eq:gdeuler}. If $S_0$ already has zero positive cohomology, the same formula holds at $n_0=0$, since $\sum_{l=1}^{q+1}(-1)^{l-1}\binom{q+1}{l}=1$.
\end{proof}

For $w$ of weight bounded by $c$ let $e(N,w)=\sum_V w(V)e(N,V)$. Fix $n_0=\max(1,qc)$. For any $b'\ge(q+1)n_0+c$ we have
\begin{equation}\label{eq:gdeulerbound}
           |e(N,w)|\le c(2^{q+1}-1)\sum_{j=0}^{b'}\dim_k N_j .
\end{equation}
Indeed each dimension in \eqref{eq:gdeuler} satisfies $\dim_kS_V(N,ln_0)\le a_V\dim_k N_{ln_0+u_V}$ with $ln_0+u_V\le b'$; use \eqref{eq:gdcost} and $\sum_{l=1}^{q+1}\binom{q+1}{l}=2^{q+1}-1$.

\subsubsection{The product formula}

\sectionopening{Here we separate the two factors in the evaluation of Section~\ref{sec:gfinput} and compute their contributions to the length.}

For a regular $M$ killed by each $B_v$ put $\chi_A(M)=\chi_A(J_1(M))$, where $J_1(M)$ denotes the complex in degree zero over $W_*$ after applying the coefficient realization. It is finite by regularity. For the product, regarded on the fibre, one has
\begin{equation}\label{eq:gdexternal}
                   \mathcal E(M\boxtimes N,V;A)=e(N,V)\chi_A(M).
\end{equation}
Indeed the simultaneous kernel in \eqref{eq:gdsol} is formed on the spectator factor alone by exactness of tensor over $k$. Its spectator covering complex in grade zero is the tensor of the first module with the complex computing the cohomology of $\mathcal S_V(N)$. Split that complex of $k$-spaces by complements as before. This splitting respects both first and coefficient actions on the tensor, and there are just finitely many cohomology pieces of finite dimension by Lemma~\ref{lem:gdbox}.

Additivity of $\chi_A$ then gives
\[
   \sum_i(-1)^i\dim_kH^i(\mathbf P^q,\mathcal S_V(N))\cdot\chi_A(M)=e(N,V)\chi_A(M),
\]
proving \eqref{eq:gdexternal}.

\begin{theorem}\label{thm:gdbox}
With the data of Sections~\ref{sec:gmfinite} and~\ref{sec:gdpush}, for each weight bound $c$ there exist $b_0\ge r$ and real $Z_0,\ldots,Z_{b_0}$ with the following property. Choose any finite disjoint list $(A_i)$, combinations $w_i$ of weight bounded by $c$, a scale $t\ge0$ and a coefficient category as in Theorem~\ref{thm:gwlength}. For these choices there is one $k$-linear additive functor $P_t$ on the regular nilpotent product modules as in Theorem~\ref{thm:gfinput}, satisfying its exactness assertion with $b_0$. For $M,N$ as above with $M$ killed by the equations,
\begin{equation}\label{eq:gdfinal}
 \ell P_t(M\boxtimes N)=
       t\left(\sum_{j=0}^{b_0} Z_j(\dim_k N_j)|M_{jH}|
                     +\sum_i e(N,w_i)\chi_{A_i}(M)\right).
\end{equation}
The same coefficients apply with the second sum replaced by zero or with its sign reversed in a separate application. They are independent of the number of colours, the scale, the coefficient category, the objects and the arrows. The functor on a fixed such category acts on maps in both product factors, including maps between different spectator modules.
\end{theorem}
\begin{proof}
Take $K$ as in \eqref{eq:gdK} and $b,C,c_j$ as in Theorem~\ref{thm:gmop} for \eqref{eq:gmalgebras} with the parameter twists included. Choose $b_0\ge\max(b,(q+1)n_0+c)$ and set
\[
             Z_j=
             \begin{cases}
                      4KC\Re(c_j) & 0\le j\le r,\\
                      0 & r<j\le b_0 .
             \end{cases}
\]
Apply Theorem~\ref{thm:gfinput} with \eqref{eq:gdfunctional} and real charge coefficient $4KC$. Its hypotheses are the triangle additivity and the estimate of Theorem~\ref{thm:gdpush}, together with the chart hypotheses verified in Sections~\ref{sec:gmfinite} and~\ref{sec:gfchart}. The product lengths in the prescribed grades are $(\dim_k N_j)|M_{jH}|$, and by \eqref{eq:gdexternal} the contribution of \eqref{eq:gdfunctional} is the second sum in \eqref{eq:gdfinal}.

This proves \eqref{eq:gdfinal}. The same $K$ is valid for the functionals $0$ and $-\alpha_*$, and enlarging the range of prescribed grades from $b$ to $b_0$ preserves the exactness conclusion.

The construction is on the entire category of regular nilpotent product modules. In particular changes in $N$ act by the matrices at the start of this subsection and commute with all the maps induced by changes in $M$. For a fixed second factor, a complex on the first factor exact in the prescribed grades gives such a complex of products by the finite sums in each prescribed grade. With the first factor fixed, exactness on the prescribed spectator grades suffices by splitting the sequences of vector spaces there and using the matrix formulas. In both cases the composites must vanish in all grades. This proves the assertions on diagrams.
\end{proof}

In \eqref{eq:gdfinal} the $Z_j$ need not be individually positive; positivity concerns the whole value. A general nilpotent module is covered by the functor and its exactness assertions, while the product formula uses the actual fibre. A map of regular nilpotent objects which is an isomorphism on the prescribed grades induces an isomorphism after $P_t$, by following it by zero in the exactness assertion.

Between regular fibre modules such a map is also an isomorphism in the finite fibre category: by regularity its cone has null cohomology in the grades entering the size, so vanishes by Proposition~\ref{prop:gpsize}. Thus such maps may be used to compute the values on representatives.

For the first modules $M_1(g),M_2(C')(g)$ of Section~\ref{sec:gwthin} take $g$ sufficiently high on a fixed translate of the $H$-ray. Proposition~\ref{prop:gwthin} gives regularity, the length of the graded pieces in the prescribed grades by \eqref{eq:gwone} and \eqref{eq:gwtwo}, and the actual fibre condition holds before sheafification. Equations \eqref{eq:gdthin}, \eqref{eq:gwdone} and \eqref{eq:gwdtwo} give the second sum of \eqref{eq:gdfinal}. In particular, when the dimension hypothesis in Theorem~\ref{thm:gwdtor} holds, the second sum for $M_2(C')(g)$ is
\begin{equation}\label{eq:gdoverlap}
       \rho\ell(U)\sum_{b,\gamma}(-1)^b\chi(D,G_{b,\gamma})
                           \sum_i e(N,w_i)\mu(A_i\cap\gamma C').
\end{equation}
For this identity take $d_E\le d_D$ as in that theorem. The corresponding expression for $M_1(g)$ is
\[
       \rho\ell(U)w_P((ji)_*\OO_D(g))\sum_i e(N,w_i)\mu(A_i).
\]

For example if $I=\sum_\gamma I_\gamma[\gamma]$ has finite support, put
\[
    \operatorname{ov}(B,I)(A)=\sum_\gamma I_\gamma\mu(A\cap\gamma B).
\]
For measure-preserving moves,
\begin{equation}\label{eq:gdov}
 \left|\sum_i e(N,w_i)\operatorname{ov}(B,I)(A_i)\right|
 \le c(2^{q+1}-1)
       \left(\sum_{j=0}^{b_0}\dim_k N_j\right)
            \left(\sum_\gamma |I_\gamma|\right)\mu(B).
\end{equation}
Indeed $\sum_i\mu(A_i\cap\gamma B)\le\mu(B)$ for each $\gamma$ by disjointness; apply \eqref{eq:gdeulerbound} and sum over $\gamma$. Thus \eqref{eq:gdoverlap} has a bound proportional to $\mu(C')$, even with different spectator combinations, whereas the bound \eqref{eq:gduniform} on all complexes uses only the full size.

These formulas persist after the exact changes of coefficients of Section~\ref{sec:gwthin}, with $\rho$ their specified scale. The length enlargement can be taken afresh by Theorem~\ref{thm:gwlength}. The regularity conditions are finite in each grade, and the nilpotence identities pass to the new modules grade by grade. The comparisons \eqref{eq:gwecomp} and \eqref{eq:gwthin} in the new realization used the high presentations and finite complexes, so \eqref{eq:gdthin} applies there with the changed lengths.

Hence $Z_j$ and $b_0$ may be kept fixed in these changes. This does not identify the new length functor with an extension of the old one on arbitrary complexes.

\subsubsection{Two scalar actions}\label{sec:gftwo}

\sectionopening{Here we distinguish the two actions of $k$ on the graded objects used in Section~\ref{sec:gxlaurent}.}

Allow graded actions that are only additive in the ring element. For a homogeneous $s\in\mathcal A_d$ suppose the action on $M_g$ is an arrow of $\mathcal C$ to $M_{g+d}$, respecting addition, products and identity. On each $M_g$ there are then two actions of $d\in k$: the coefficient action $d\,1_{M_g}$ in $\mathcal C$ and the geometric action of $d\,1_{\mathcal A}$ on $M$.

They commute, but need not agree: on the $k[U,V]$-module $k[V]$ with $U$ acting by zero, take the usual coefficient action and let $d$ act geometrically by multiplication by $d^p$; over $\overline{\F}_p$ these differ. The module is regular on the nonnegative ray since $V$ acts by isomorphisms along it, and $U$ kills it.

Consider the category $\mathcal C_{\rm g}$ of pairs $(X,\theta)$ with $X\in\mathcal C$ and a unital ring homomorphism $\theta:k\to\End_{\mathcal C}(X)$, with arrows intertwining the actions; kernels and cokernels inherit the actions by their universal properties. Thus $\mathcal C_{\rm g}$ is small abelian with faithful exact forgetful functor and the same lengths on underlying objects.

Give it the $k$-linear structure through $\theta$. An additive graded action as above gives exactly an action in the convention of Section~\ref{sec:gfinput} with coefficients in $\mathcal C_{\rm g}$, taking $\theta$ from the geometric action. Indeed every homogeneous action commutes with that scalar in the corresponding grades and multiplication by $d$ on the algebra element is composition with $\theta(d)$.

The maps in the two descriptions agree, and forgetting $\theta$ preserves and reflects the regularity conditions and nilpotence identities.

Theorem~\ref{thm:gdbox} applies directly to $\mathcal C_{\rm g}$, since Theorem~\ref{thm:gdpush} constructs the detector for its realization with the same bound. In the product $M\boxtimes N$ the matrix entries must then act via $\theta$. The resulting functor on additive modules is additive and linear for the geometric action. For a target linear also for the original coefficient action, attach to each value of the functor the second action obtained by applying the functor to the original coefficient scalar endomorphisms; by naturality these commute with the images of all arrows in the diagram. Use the abelian category of pairs for this second action, with the same underlying lengths; exactness is again checked on the underlying sequences.

In particular let $T:\mathcal C\to\mathcal C'$ be an exact additive functor of scale $\rho$ with no prescribed scalar compatibility. The rule
\[
             X\longmapsto (TX,\ d\longmapsto T(d\,1_X))
\]
is exact $k$-linear of scale $\rho$ into $\mathcal C'_{\rm g}$. Hence the preceding comparisons for coefficient changes apply to the images of the original actions if the geometric scalars are retained in this way. This passage uses the uniform construction of the fibre functional. A signed functional specified only on one particular module realization would require a separate extension.

\subsection{Simultaneous realization of prescribed lengths}\label{sec:gxstatement}

\sectionopening{In this subsection, we pass from the product lengths of Section~\ref{sec:gdbox} to one additive functor with the prescribed lengths.}

The functor of Theorem~\ref{thm:gdbox} has a target with an additive length; iterating it gives several variables with multiplicative lengths. The comparison theorems of Appendix~\ref{apd:means} need a single functor into a rich tensor system. We prove this passage, following the construction of \textit{constantterm} \cite{GLN} using commuting copies of a ring, paired rank conditions, and maximization of kernel dimensions. The targets used during iteration may have nonsplit short exact sequences.

Here $F$ is a rich tensor system over $\F_p$ as in Definition~\ref{apb:rich}. Use the site set $S=\R$. Write $H$ for its underlying space, $\delta$ for dimension and $B$ for the ring of distinguished endomorphisms of $H$, with composition as multiplication. We use the category $\mathcal S(F)$ of Section~\ref{apd:cat}. Recall that a support of a distinguished space is a countable set of sites whose pointwise stabilizer fixes that space.

Supports of operators refer to their graphs. Central field actions in a rich system will have graphs of empty support. In this subsection a length category means a small linear abelian category with an additive nonnegative finite real length detecting zero.

\begin{theorem}\label{thm:gxstatement}
Let $\mathcal L$ be a small additive category linear over a commutative ring $R_0$, and let $\chi:R_0\to K'$ be a unital map to a field of characteristic $p$. Prescribe weights $w(X)\ge0$ for objects of $\mathcal L$ and select any set of complexes $U\to V\to W$ of two arrows with zero composite. Suppose that for arbitrarily large positive integers $r$ there are functors
\begin{equation}\label{eq:gxseveral}
 \mathcal B_r:\mathcal L^r\times\mathcal S(F)\longrightarrow \mathcal D_r,
 \qquad
    \ell\mathcal B_r(X_1,\ldots,X_r,Y)=\delta(Y)\prod_{i=1}^r w(X_i)
\end{equation}
into $K'$-linear length categories. Require additivity in each variable and linearity via $\chi$ in each $\mathcal L$ variable. For every fixed choice of the other variables, a selected complex in one $\mathcal L$ variable must give a short exact sequence.

Then there are an equivariant embedding of $F$ in a rich tensor system $T$ with central $K'$ and one additive functor
\begin{equation}\label{eq:gxone}
                \Phi:\mathcal L\longrightarrow\mathcal S(T)
\end{equation}
linear via $\chi$, with $\delta(\Phi X)=w(X)$ for all $X$, which takes every selected complex to a short exact sequence. Neither symmetry of \eqref{eq:gxseveral} nor compatibility as $r$ varies is required.
\end{theorem}

If every weight is zero, take a central extension to $K'$ over the perfect prime field by Theorem~\ref{apd:extend} and use the zero functor. Suppose some weight is positive. Fixing the other entries of \eqref{eq:gxseveral} at that object and $Y=H$, then dividing lengths by the product of the fixed weights, shows $w(X\oplus X')=w(X)+w(X')$ and $w(V)=w(U)+w(W)$ for every selected complex $U\to V\to W$. In particular $w$ is invariant under isomorphism.

\subsubsection{Rank conditions in a single endomorphism ring}

\sectionopening{Here we express the length conditions of Section~\ref{sec:gxcondition} as rank conditions in $\End_{\mathcal L}(X)$.}

Fix $X$ of weight $x>0$ and put $A=\End_{\mathcal L}(X)$. We specify rank conditions $(a,a',p_a)$ in this ring, where $aa'=a'a=0$, with target normalized ranks $p_a$ and $1-p_a$. For each decomposition $X=X_1\oplus X_2$ use the two projections, with $p_a=w(X_1)/x$. Also, for every decomposition $X=U\oplus V\oplus W\oplus Z$ with a selected complex $U\xrightarrow f V\xrightarrow g W$, use
\begin{align}
      a(u,v,w,z)&=(0,fu,gv,0),\notag\\
      a'(u,v,w,z)&=(0,fu,gv,z),\qquad
                       p_a=(w(U)+w(W))/x .
                                                   \label{eq:gxpair}
\end{align}
These are block matrices in the additive category; $aa'=a'a=0$ since $gf=0$, and $x=2(w(U)+w(W))+w(Z)$. The reversed rank conditions $(a',a,1-p_a)$ are included as well.

For each first entry $a$ of a rank condition there are maps $Y_a\to X\to Z_a$ which become a short exact sequence in any one of the first $r$ variables of \eqref{eq:gxseveral}, with $\operatorname{im}(Y_a\to X)=\operatorname{im}a$, $w(Y_a)=xp_a$ and $w(Z_a)=x(1-p_a)$. This is immediate for a projection. In \eqref{eq:gxpair}, for $a$ take
\[
      U\oplus W\longrightarrow X\longrightarrow U\oplus W\oplus Z,
       \qquad (u,w)\longmapsto(0,fu,w,0),\quad
               (u,v,w,z)\longmapsto(u,gv,z).
\]
For $a'$ put the identity on $Z$ in the first map and omit $Z$ in the quotient. The assertions follow from short exactness on $f,g$. Evaluating the remaining variables at $X$ and $H$ shows that a prescribed rank does not depend on the presentation of a rank condition.

\begin{lemma}\label{lem:gxslots}
Give $\mathcal B_r(X,\ldots,X,H)$ the length normalized by dividing by $x^r$. In distinct positions take one rank condition each and form the images of the corresponding operators $a$ in these positions. Any expression obtained from those images by sums and intersections has normalized length equal to the probability of the same expression with unions and intersections of independent events of probabilities $p_a$ in the respective positions.
\end{lemma}
\begin{proof}
Let $J$ index the chosen positions, with probabilities $p_j$. For $L\subseteq J$ insert $Y_{a_j}\hookrightarrow X$ at each $j\in L$ to obtain $V_L\subseteq V_\varnothing=\mathcal B_r(X,\ldots,X,H)$. Each insertion remains monic with the other arguments fixed, and $V_{\{j\}}$ is the specified image.

For every upward closed family $\mathcal U\subseteq 2^J$ put
\[
    V_{\mathcal U}^{\rm sum}=\sum_{L\in\mathcal U}V_L.
\]
We claim its normalized length is
\begin{equation}\label{eq:gxbern}
                 \sum_{L\in\mathcal U}
                     \prod_{j\in L}p_j\prod_{j\in J\setminus L}(1-p_j).
\end{equation}
Order all subsets so strict supersets come first, beginning with $\mathcal U$. Adding $V_L$ to the preceding sum increases the length by at most the length of
\[
                      V_L\Big/\sum_{j\in J\setminus L}V_{L\cup\{j\}} .
\]
This quotient has $Y_{a_i}$ at $i\in L$ and $Z_{a_j}$ at $j\in J\setminus L$. Indeed, take the quotients successively. In the commuting square for a quotient at $j$ and an inclusion at $k\ne j$, the quotient remains epic after insertion of the inclusion. Hence the image of the $k$th subobject is the same subobject with $Z_{a_j}$ inserted.

Now apply short exactness in the second position and continue. Thus the increment is at most the summand of \eqref{eq:gxbern} indexed by $L$. These bounds sum to $1$ over all $L\subseteq J$, and the final sum is $V_\varnothing$, of normalized length $1$; hence every bound is attained, proving the claim.

For upward closed $\mathcal U,\mathcal U'$ one has $V^{\rm sum}_{\mathcal U}+V^{\rm sum}_{\mathcal U'}=V^{\rm sum}_{\mathcal U\cup\mathcal U'}$, and the inclusion $V^{\rm sum}_{\mathcal U\cap\mathcal U'}\subseteq V^{\rm sum}_{\mathcal U}\cap V^{\rm sum}_{\mathcal U'}$ is equality by modularity and the lengths \eqref{eq:gxbern}. The family of sets containing $j$ gives the specified image at $j$. Thus the claim computes every expression in the lemma.
\end{proof}

\subsubsection{A length-one object with named actions}\label{sec:gxmax}

\sectionopening{Here we construct the commuting actions on an object of length one used in Section~\ref{sec:gxcondition}.}

We use two kinds of limits. First, for an ultrafilter $\mathcal U$ and a family of $K'$-linear length categories, take families of objects of bounded length on some member of $\mathcal U$ depending on the family. Include all componentwise arrows. The resulting category is abelian by the termwise kernel and cokernel calculations. The ultralimit of lengths is a finite nonnegative additive function, zero at zero, by ordinary limits along an ultrafilter in a compact interval.

Use the quotient of Section~\ref{sec:gfquot} by its null objects. This is a $K'$-linear length category. In any fixed finite diagram formed termwise with kernels, images, sums, intersections and quotients, the lengths after passage to this category are the ultralimits of the original lengths by exactness. Equations on a filter member hold in the quotient.

This first construction does not require the categories to be over $F$ in the sense of Appendix~\ref{apd:means}. The stronger limit in Corollary~\ref{apd:limit} will be used only after constructing rich systems.

Let $\mathfrak S_{\rm fin}$ be the group of permutations of the sites moving only finitely many of them. Consider the following data, in any $K'$-linear length category. Take an object $V$ of length one, unital ring maps
\[
                   j:B\longrightarrow\End V,\qquad
                   t_s:A\longrightarrow\End V\quad(s\in S)
\]
and a representation $\pi\mapsto h_\pi$ of $\mathfrak S_{\rm fin}$ by automorphisms of $V$. Impose
\begin{align}
       t_s(c\,1_X)&=\chi(c)\,1_V\quad(c\in R_0),&
       h_\pi t_s(a)h_\pi^{-1}&=t_{\pi s}(a),\notag\\
       [j(B),t_s(A)]&=[j(B),h_\pi]=0,&
                  [t_s(A),t_{s'}(A)]&=0\quad(s\ne s').
                                                       \label{eq:gxlaws}
\end{align}
Require the length rule of Lemma~\ref{lem:gxslots} for the images of the operators $t_s(a)$ from rank conditions at any finite list of distinct sites, with one rank condition per site.

These data exist. First use finitely many sites $I$ and choose $r\ge |I|$ for which \eqref{eq:gxseveral} is available. Identify $I$ with distinct positions. Make a direct sum of copies of the object of Lemma~\ref{lem:gxslots} indexed by permutations $\sigma$ of $I$ and normalize the original lengths by $x^r|I|!$. In summand $\sigma$ use the position $\sigma^{-1}s$ for $s\in I$, and use the action of $B$ on the last argument diagonally.

For $\pi$ supported in $I$, send the summand $\sigma$ to $\pi\sigma$ by the identity between the corresponding copies. This gives \eqref{eq:gxlaws} there. The length requirements hold by summing the normalized lengths of the same expressions on each summand. Now take the first limit over finite $I$, with an ultrafilter containing the upper tails of all finite sets, filling other entries by zero.

Such an ultrafilter exists by the finite intersection property and extension of a proper filter to a maximal one. Every required relation or length uses only finitely many sites, so holds in the limit.

Form a set of formal rectangular matrices of all finite sizes with entries given by sums and products of the operator names $j(z),t_s(a),h_\pi$ and the scalars in $K'$. For a matrix with $m$ columns take the length, in $[0,m]$, of the kernel of the corresponding map from $V^m$. The vectors of all these lengths obtainable under \eqref{eq:gxlaws} and the rank requirements are compact in the product of these intervals.

In fact an ultralimit is obtained by the first construction above. One can choose representatives of any set of attainable vectors in a common universe by taking solutions of least possible set-theoretic rank for each. Closure under ultralimits proves compactness directly by extending a family of closed sets with the finite intersection property to an ultrafilter.

Well order the matrix set and maximize the kernel lengths in that order, always retaining all previous maxima. The successive maximizing sets are nonempty and compact, and at a limit step their intersection is nonempty by compactness. Data realizing all the maxima are called the maximizing choice; the order of the matrices is arbitrary but fixed from now on.

\subsubsection{Subobjects given by equations}\label{sec:gxdesc}

\sectionopening{Here we describe the subobjects used in Section~\ref{sec:gxcondition} by projecting the kernels of finite matrices.}

A description in $a$ coordinates will mean a subobject
\[
                               f(\ker M)\subseteq V^a
\]
where $M$ is a formal matrix as above and $f$ is a coordinate projection, allowing reordering and repetition. This amounts to imposing finitely many equations with named operators on a tuple of variables, some of which are auxiliary. Images, sums, intersections and inverse images by the named matrices again have descriptions. For instance in an intersection one can take the two lists of solutions together with the equations identifying the two projected tuples.

This works also in an abelian category, since pullback of an epimorphism is epic. Indeed, as in Section~\ref{sec:gfquot}, the cokernel of a pullback map embeds in the original cokernel. Thus the joint object of solutions maps onto the claimed intersection. Similar equations express the other operations, using an extra projected variable for a linear combination.

For an indicated support of a description use the union of the chosen countable supports in $F$ of its $z$ in $j(z)$, the sites of its $t_s$, and the moved points of its permutations. Scalar names have empty support. For a permutation $g$ of the sites relabel the operators by
\begin{equation}\label{eq:gxrel}
             j(z)\mapsto j(gz),\quad t_s(a)\mapsto t_{gs}(a),
                     \quad h_\pi\mapsto h_{g\pi g^{-1}} .
\end{equation}
Here the action on an old operator is the action on its graph in $F$.

We check that \eqref{eq:gxrel} preserves dimensions (lengths of all descriptions in the maximizing choice) and the distances
\[
                        d_1(U,W)=\ell U+\ell W-2\ell(U\cap W)
\]
within a fixed power. Fix a finite list of expressions. If $g$ fixes a countable set $C$ pointwise, the following implementation can be made off $C$. Take a finite permutation $\tau$ off $C$ agreeing with $g$ on the sites of all $t_s$ and the moved points of all $\pi$ in the list; it exists by completing the indicated finite partial bijection on the complement of $C$.

By Definition~\ref{apb:rich}(iii), use a distinguished unit $v$ in $B$ supported off $C$ implementing $g$ on the finite list of old operator graphs to arbitrary accuracy. Use their product $h_\tau j(v)$ as a single implementing element, since distances on products add. The $d_1$-distance of the graphs of $b_1,b_2$ is $2r(b_1-b_2)$, by projecting their intersection onto the first coordinate.

By Proposition~\ref{apd:action} for $j$ the resulting rank errors persist with scale one in $\End V$. Thus conjugation by $h_\tau j(v)$ carries the coefficients in \eqref{eq:gxrel} to their prescribed values exactly on the new sites and permutations and up to arbitrarily small rank errors on old operators.

By \eqref{apd:sylv}, the sum of the rank errors bounds the error of a sum and, by telescoping, of a product. For matrices $A,B$ of the same size,
\[
 d_1(\ker A,\ker B)\le 2r(A-B)\le 2\sum_{i,j}r(A_{ij}-B_{ij}).
\]
Indeed, the restrictions of $A-B$ to the two kernels both have kernel $\ker A\cap\ker B$.

A coordinate projection does not increase distances by the same nested-space calculation as for \eqref{apb:d1}. Conjugation acts on subobjects by an isomorphism componentwise, so preserves lengths. These estimates prove the asserted invariance for any expression, including an intersection of two given ones. They also show that the resulting action on subobjects is independent of the choice of expression.

An injection of the sites acts on any finite list by extending its restriction on a common countable support to a permutation, as in Appendix~\ref{apd:means}. For $h_\pi$ this means acting by the transported permutation and fixing everything outside the transported moved set. All relations and lengths are retained since they are each checked on a finite list.

\subsection{Restriction of the rank conditions and independence}\label{sec:gxcondition}

\sectionopening{In this subsection, we prove the independence of the actions required for the realization of Section~\ref{sec:gxstatement}.}

We continue the proof of Theorem~\ref{thm:gxstatement}. Take a description $D\subset V^b$ of indicated support $C$ as in Section~\ref{sec:gxdesc}. Write $d=\ell(D)$ and suppose first $0<d<b$. Use a bijection $\xi:S\to S\setminus C$ to relabel the entire list of named operators. Their componentwise actions on $V^b$ preserve $D$, since each relabelled generator commutes with the entries defining $D$.

For the old operators this uses commutation for disjoint supports in $F$ by the array rule of Definition~\ref{apb:rich}. Recall the argument: for an operator with graph disjointly supported from a distinguished space $Y$, require each column to lie in $Y$ and each pair of corresponding entries to lie in the graph. Projection to the source column is injective of full dimension $\delta Y$, hence onto $Y$.

Thus the operator preserves $Y$ componentwise, and using a graph for $Y$ proves commutation. For the other pairs of generators use \eqref{eq:gxlaws} and the group law. Commutation preserves the kernel of a matrix and hence its projected subobject. This applies also to the inverses of the named units.

We can therefore use the relabelled actions on $D$ and on $Q=V^b/D$, with lengths normalized by $1/d$ and $1/(b-d)$ respectively; both satisfy the action laws. To use maximality we must verify the prescribed lengths on both; below, lengths are taken before normalization. The difficulty is that restriction can change a kernel without the corresponding change of an image: on a plane with basis $e_1,e_2$ the map $n:e_2\mapsto e_1\mapsto0$ has $\im n=\ker n=L$, the line through $e_1$, but $n|_L=0$.

\subsubsection{A one-sided bound}

\sectionopening{Here we bound the length of $D\cap P^b$ for the subobjects $D$ of Section~\ref{sec:gxdesc} (Lemma~\ref{ed:oneside}).}

Let $P\subseteq V$ be any expression by sums and intersections of images $\im t_s(a)$ from rank conditions at distinct sites off $C$, using at most one rank condition per site. Write $p_P=\ell P$ and
\[
                     c(P)=\ell(D\cap P^b)-d p_P .
\]
Here and below $P^b=P\oplus\cdots\oplus P\subseteq V^b$ ($b$ copies), and likewise for other subobjects.

\begin{lemma}\label{ed:oneside}
For every such $P$, one has $c(P)\le0$.
\end{lemma}
\begin{proof}
Move the sites of $P$ to fresh sites off $C$ by a finite permutation $\tau$ off $C$ and denote the new expression by $P'$. The automorphism $h_\tau$ implements this change and preserves $D$ in both directions, so $c(P')=c(P)$. By modularity and the inclusion
\[
    (D\cap P^b)+(D\cap(P')^b)\subseteq D\cap (P+P')^b
\]
one has
\begin{equation}\label{eq:gxpolar}
                    2c(P)\le c(P\cap P')+c(P+P').
\end{equation}
With $p=p_P$, \eqref{eq:gxbern} and disjointness of the two lists of sites give $p_{P\cap P'}=p^2$ and $p_{P+P'}=2p-p^2$.

Iterate this step with fresh copies, using the average over the two branches at every node. For $v(p)=p(1-p)$ the mean of the next two values is
\[
              \tfrac12\big(v(p^2)+v(2p-p^2)\big)=v(p)-v(p)^2.
\]
Thus the mean $v_n$ in generation $n$ satisfies $0\le v_{n+1}\le v_n-v_n^2$ by the inequality of the quadratic and arithmetic means, so $v_n\to0$. On the other hand, $\ell(D\cap P^b)\le\min(d,bp)$, and the cases $d\le bp$, $d\ge bp$ give
\[
                   c(P)\le\min(d,bp)-dp\le bp(1-p).
\]
By \eqref{eq:gxpolar}, $c(P)\le bv_n$ for every $n$, so $c(P)\le0$, i.e.
\begin{equation}\label{eq:gxoneside}
                            \ell(D\cap P^b)\le d p_P .
\end{equation}
\end{proof}

\subsubsection{Equality for the rank conditions}

\sectionopening{Here we use the paired endomorphisms of Section~\ref{sec:gxstatement} to prove equality in the intersection bound.}

Take $P=\im t_s(a)$ and $P'=\im t_s(a')$ now at the same site off $C$, for a rank condition $(a,a',p_a)$. Each satisfies \eqref{eq:gxoneside}. Since $t_s(a)t_s(a')=t_s(a')t_s(a)=0$ and $\ell P+\ell P'=1$, inclusion and length give $\ker t_s(a)=P'$, $\ker t_s(a')=P$. The restriction to $D$ has rank
\[
       r(t_s(a)|_D)=d-\ell(D\cap(P')^b)
              \ \ge\ d p_a\ \ge\ \ell(D\cap P^b).
\]
Since $t_s(a)(D)\subseteq D\cap P^b$, it follows that $t_s(a)(D)=D\cap P^b$, of length $d p_a$, and that the image on $Q$ is the projection of $P^b$ with length $(b-d)p_a$. The same conclusion holds for the other member of the pair. No assertion of independence at a repeated site has been used.

Fix any finite set of sites off $C$ and choose one rank condition at each. Induct on expressions formed from those images by sums and intersections. The two subexpressions may use a common site, with the same chosen rank condition; whereas \eqref{eq:gxpolar} used independence of a fresh copy, modularity alone suffices here. Indeed if $c(P)=c(R)=0$, then
\[
   (D\cap P^b)+(D\cap R^b)\subseteq D\cap(P+R)^b,\qquad
   (D\cap P^b)\cap(D\cap R^b)=D\cap(P\cap R)^b .
\]
Adding the lengths and using $p_P+p_R=p_{P+R}+p_{P\cap R}$ gives
\[
                 0\le c(P\cap R)+c(P+R)\le0
\]
by \eqref{eq:gxoneside} applied to $P\cap R$ and $P+R$. Hence $c(P\cap R)=c(P+R)=0$, and the inclusion displayed above is an equality, both sides having length $d\,p_{P+R}$. On $Q$, projection commutes with sums. The image of the intersection lies in the intersection of the images, and equality follows by modularity and the computed lengths.

Thus for every expression both new realizations have the required normalized lengths, so both are candidates in the maximization of Section~\ref{sec:gxmax}.

\subsubsection{Equality for all systems of equations}

\sectionopening{Here we extend the independence formula to every system of linear equations in Section~\ref{sec:gxdesc}.}

Let $M$ be any of the formal matrices with $n$ columns. Write $L\subseteq V^n$ for the kernel of its relabelling by $\xi$. It has the same length as the original kernel by Section~\ref{sec:gxdesc}. Identify $(V^b)^n$ with $b$ columns of length $n$. In the two new realizations the kernels before normalization satisfy
\[
          L_D=L^b\cap D^n,\qquad
          L_Q\supseteq\im\big(L^b\longrightarrow Q^n\big).
\]
Thus $\ell(L_D)+\ell(L_Q)\ge b\ell(L)$. Proceed by transfinite induction in the fixed well ordering. If both realizations attain the preceding normalized maxima, maximality at $M$ gives
\[
 \ell(L_D)\le d\ell(L),\qquad \ell(L_Q)\le (b-d)\ell(L),
\]
forcing equality in both bounds and hence in the inclusion for $L_Q$.

For a description $Y=f(L)\subseteq V^a$, its length is the difference of the kernel lengths for the relabelled $M$ and the relabelled matrix with $f$ appended underneath. By the preceding paragraph, on $Q$ the kernel is the image of $L^b$. Thus the image of $Y^b$ in $Q^a$ has length $(b-d)\ell Y$. Its kernel is $Y^b\cap D^a$, so, as $\ell D=d$,
\begin{equation}\label{eq:gxind}
                       \ell(Y^b\cap D^a)=\ell Y\,\ell D .
\end{equation}
In an $a\times b$ array, each column must belong to $Y$ and each horizontal vector to $D$. Any description with indicated support disjoint from $C$ is a relabelling of this kind. For each old operator use $\xi^{-1}$ on its chosen support and extend this bijection of countable sets to a permutation of all sites. For each operator $t_s$ and each moved set of a finite permutation simply pull the data back by $\xi^{-1}$.

The cases $d\in\{0,b\}$ follow from faithfulness of length. This proves the array identity \eqref{eq:gxind} for descriptions on disjoint indicated supports.

\subsection{Passing from the equations to one target system}\label{sec:gxrich}

\sectionopening{In this subsection, we complete the construction of the functor of Section~\ref{sec:gxstatement} by realizing all finite sums in one category.}

We finish the proof of Theorem~\ref{thm:gxstatement}. First we construct a rich system for the endomorphism ring of the fixed object $X$.

\subsubsection{Graphs and scalar equations}

\sectionopening{Here we recover the actions of Section~\ref{sec:gxmax} from linear equations for their graphs.}

Name the graphs of all the generators $j(z),t_s(a),h_\pi$ and the scalar actions of $K'$ in $V\oplus V$. Use the linear conditions of Section~\ref{apb:rank} over the countable field $\F_p$ with these names. Each condition is a description as in Section~\ref{sec:gxdesc}, since membership in a graph is a matrix equation. Conversely, for any description introduce auxiliary variables for successive operator values, and use additions and scalar equations. Thus the conditions and descriptions give the same subobjects.

Take as dimension of a condition the length of this subobject. It is additive on products, is zero on zero and satisfies rank-nullity for every prime-field matrix, by the corresponding kernel and image sequences. We justify monotonicity under universal inclusion of conditions, since here the original solutions were in an abstract abelian category. Given such an inclusion, form the finite-dimensional $\F_p$-space on generators for all the variables of the first condition modulo its linear equations.

Interpret each name by the span of the tuples declared in the first condition. Its projected tuple satisfies the second condition there. Choose solutions. They are linear combinations of the generators satisfying the required equations modulo the original equations, and each required membership is expressed as a linear combination of original declarations for its name.

These same matrices now define solutions on the subobject of all solutions of the first condition in the abelian category, before the coordinate projection. Indeed an equation holds by the linear identities, and a map into a named subobject still factors through it after taking linear combinations of the given factorizations. Thus projection gives inclusion of the projected subobjects.

Lemma~\ref{apb:realization} now gives an actual vector space over $\F_p$ on which the realized conditions are distinguished spaces, with precisely the specified dimensions and inclusions. The graph names remain graphs of operators, since projection to the first coordinate has zero kernel and full image. Operator identities are preserved by expressing the graph operations as linear conditions. In particular the actions still satisfy \eqref{eq:gxlaws}. All ranks in the rank conditions are preserved.

\subsubsection{Checking richness}

\sectionopening{Here we use the independence proved in Section~\ref{sec:gxcondition} to verify the product formula after completion (Lemma~\ref{ed:richextension}).}

\begin{lemma}\label{ed:richextension}
The completion of the ranked system just constructed is a rich tensor system. It contains an equivariant copy of $F$ and admits a faithful central action of $K'$.
\end{lemma}
\begin{proof}
Permuting expressions as in \eqref{eq:gxrel} gives an isometric action of all permutations of $S$ on this ranked system, since equality is distance zero. Each indicated support supports the corresponding space. Take the metric completion using Lemma~\ref{apb:ultra}, by taking the closure in each arity in a complete system. The operations extend by continuity from Section~\ref{apb:rank} and the action extends by isometries.

Each limit has a countable support, the union of indicated supports along a convergent approximating sequence. Thus \eqref{eq:gxind} extends by continuity whenever the two sequences have disjoint unions of indicated supports. The intersection calculation on arrays is continuous since it uses just finitely many scalar operations in each arity.

For arbitrary disjoint countable supports of two limits, first move the extra sites used by the first sequence to fresh sites avoiding both prescribed supports and the countable sets used by both sequences, fixing the first prescribed support. This is possible by a permutation and leaves the first limit unchanged. Then move the extra sites of the second sequence in the same way, fixing its own prescribed support and choosing fresh images off the first new list as well. The two unions are now disjoint, giving \eqref{eq:gxind} for the original limits.

The implementation by $h_\tau j(v)$ in Section~\ref{sec:gxdesc} gives the exchange axiom in Definition~\ref{apb:rich}(iii). Its graph is distinguished and supported off the set fixed pointwise in that argument, and its inverse is likewise a named expression. Indeed all the calculated distances between descriptions persist under realization. For a limit first approximate by a description to within a third of the tolerance.

Implement the desired permutation on this description to the same accuracy, using the prescribed fixed set even if the approximating description uses additional sites. The action of the automorphism componentwise is an isometry since its graph is distinguished, as is the given permutation. This proves the assertion by the triangle inequality.

To embed $F$, take the image of a distinguished projection onto each old space by Lemma~\ref{apc:complement}. Explicitly, if $P$ projects onto $Y\subset H^n$, use $\im j(P)$ in the new $n$-th power. Projections $P,P'$ onto the same subspace satisfy $PP'=P'$, $P'P=P$, so $\im j(P)=\im j(P')$, proving well-definedness. The dimension of the sum is the rank of the map $(x,y)\mapsto Px+P'y$ for projections $P,P'$ onto the two subspaces.

These dimensions and the dimensions of single images are preserved by \eqref{apd:uni} and the graph realization. Inclusions are preserved by $PP'=P'$ for a projection onto the smaller space on the right. Hence sums and intersections are preserved by inclusion, the sum dimension and modularity. A prime-field matrix $f$ gives direct image by $\im(fP)$ and inverse image by $\ker((1-P)f)$ with the projection in the appropriate power.

In fact for either rectangular matrix $M=fP$ or $M=(1-P)f$ over $B$, choose $G$ with $MGM=M$ by splitting in $\mathcal S(F)$. Then $MG$ projects onto the image and $1-GM$ onto the kernel. These identities persist under $j$. Thus the construction preserves all scalar operations and is injective on the distinguished spaces by the distance formula. It is equivariant by \eqref{eq:gxrel}.

In particular it preserves the old packing graphs, since their products, domain and bijective projection conditions are expressed by scalar operations. This proves Definition~\ref{apb:rich}(ii) and completes the verification of richness. The scalar graphs of $K'$ are fixed by every permutation, hence have empty support and act centrally by the array argument in Section~\ref{sec:gxcondition}. The field action is unital on a generator of length one and so is faithful. Denote this rich extension of $F$ by $T_X$.
\end{proof}

\subsubsection{Finite direct sums and the last limit}

\sectionopening{Here we pass from the endomorphism rings of finite sums to the functor on $\mathcal L$ asserted in Section~\ref{sec:gxstatement}.}

At one chosen site we now have an action of $\End_{\mathcal L}(X)$ on the generator of $T_X$ satisfying the scalar convention and the normalized prescribed ranks. Apply the $K'$-linear functor of scale $x$ given by Lemma~\ref{apd:scale}. It gives a unital action
\[
                        m_X:\End_{\mathcal L}(X)\to\End Y_X
\]
on an object of length $x$ with rank $x p_a$ for each rank condition, and $m_X(c\,1_X)=\chi(c)1_{Y_X}$.

For a finite set $I$ of objects of $\mathcal L$ take $X$ to be the direct sum with three copies of every member of $I$ and one extra summand of fixed positive weight. Assign to each member the image of its summand projection under $m_X$, using one designated occurrence. An arrow is assigned the map between these images given by applying $m_X$ to its block matrix.

The matrix identities give functoriality, additivity on arrows and the scalar rule on this full subcategory. The assigned lengths are correct by the rank conditions for the projections.

For a selected complex in this finite list, use three distinct occurrences even when some objects coincide. Their assigned images are isomorphic to the ones already chosen by the off-diagonal identifications, which intertwine all the corresponding arrows. The rank prescribed for $a$ in \eqref{eq:gxpair} is now $w(U)+w(W)$; it is the sum of the ranks of the two arrows, which have different source and target summands. These ranks are $\le w(U)$ and $\le w(W)$ respectively, hence equal to them. As the image of the first arrow lies in the kernel of the second and $w(V)=w(U)+w(W)$, faithfulness of length gives short exactness.

Take an ultrafilter on these finite sets containing every upper tail. The categories $\mathcal S(T_X)$ are now over $F$ with common scalar field $K'$. Assign zeros to missing objects or arrows at each index. Every fixed object has length at most its weight at every index. Apply Corollary~\ref{apd:limit} with scales one, taking the target $\mathcal S(T)$ from the construction in its proof.

This gives a rich system $T$ over $F$ with central $K'$. For any particular identity, composite, sum, scalar relation or short exact sequence, the required property holds at every index containing the finite list of objects involved. In the limit the differences of maps in the asserted equations have rank zero, and the individual lengths and ranks in the sequence retain their prescribed values, so the sequence stays short exact. This gives \eqref{eq:gxone} on the entire category, in one split rich target, proving Theorem~\ref{thm:gxstatement}.

\subsection{Lattices of graded functors}\label{sec:gxlattice}

\sectionopening{In this subsection, we construct the graded lattices to which we apply the realization of Section~\ref{sec:gxstatement}.}

We supply the ordered variables of Theorem~\ref{thm:gxstatement}. The construction has to retain the maps of the nilpotent extensions. Keeping only the numerical values on the special fibre would not give the scalar action required later.

Keep $k=\overline{\F}_p$, $\Lambda=k[[u]]$ and write $\mathscr K=k((u))$. Take $\mathcal A=W\otimes_k\mathfrak L$ with $h=(H,1)$ from \eqref{eq:gmalgebras}, subject to the hypotheses of Theorem~\ref{thm:gdbox}. Fix the disjoint list $A_i$, the combinations $w_i$, their weight bound $c$, the sign of the functional and $t\ge0$. We write the formulas for the positive choice of sign. Write
\begin{equation}\label{eq:gxray}
         \Delta=\{lh:l\ge0\},\qquad
         \Box=\{lh:0\le l\le b_0\}.
\end{equation}
Here $l\in\Z$. For a small $k$-linear length category $\mathcal D$ write $P_{\mathcal D}$ for a choice of $P_t$ of Theorem~\ref{thm:gdbox} on this category. Thus it is a single functor on all regular nilpotent modules with coefficients there. All choices will be made before varying an object or an arrow within the category. We can work with categories small in one fixed universe containing the original data, making the choices for these categories in a larger universe.

\subsubsection{The coefficient families}

\sectionopening{Here we choose the coefficient categories for the successive applications of the functor of Section~\ref{sec:gdbox}.}

Use the rich base $F_*$ of Section~\ref{sec:gwscale}. Choose $\mathcal C_0$ there with central $k$ and the scale-one functor on $\mathcal S(F_*)$ given by scalar extension in Theorem~\ref{apd:extend}. Given $\mathcal C_n$, take $\mathcal C_{n+1}$ to be the target $\mathcal C'$ in \eqref{eq:gwfamily}, performing the construction with $\mathcal C_n$ as source, for all $n\ge0$.

They are all split categories over $F_*$ with central $k$. The actions, ideals, shifts and colours are given by the same formulas at every step. Thus the thresholds from the geometric calculations remain unchanged, since the length scaling, identities of maps and finite presentations used there apply for every such source.

Write $\mathcal T_n=\mathcal T(\mathcal C_n)$ as in Section~\ref{sec:gwdeform}. Its objects have a nilpotent $u$ and arbitrary finite real length. The maximal order of nilpotence can vary with the object. A coefficient family consists of one additive $\Lambda$-linear functor
\[
                    \mathcal T_n\longrightarrow\mathcal T_{n+1}
\]
for each $n$, with no exactness required. Arrows are families of natural transformations. This is a small $\Lambda$-linear abelian category. Indeed the kernels and cokernels are formed at each evaluation, with induced additive linear action on arrows of the argument by the kernel inclusions and cokernel projections. Coimages and images then agree pointwise.

The same argument works for graded $\mathcal A$-modules in families by inducing their actions on the kernels and cokernels. We write $M_n(U)$ for the graded module evaluated at $n,U$, and $M_{\delta,n}$ for the functor in grade $\delta$ at $n$.

Use $k$-linear homogeneous actions as in Section~\ref{sec:gfinput}. We can regard this category as a full subcategory of that with merely additive actions, specified by equality of the two scalar actions of Section~\ref{sec:gftwo}. The families of \eqref{eq:gwtestfamily} and their products with spectator modules have this equality. For the first factor it follows from the scalar calculation in \eqref{eq:gwfamily}, which passes to quotients and summands, and for the spectator from the matrix construction of Section~\ref{sec:gdbox}. Kernels, images and cokernels of arrows between such modules inherit the equality.

\begin{definition}\label{def:gxlattice}
A lattice is such a graded module $M$ satisfying the following three conditions.
\begin{enumerate}
\item $M_{\delta,n}$ is exact for all $\delta\in\Delta$ and $n\ge0$.
\item Each $M_n(U)$ is regular by \eqref{eq:gfreg} and nilpotent in the sense of Theorem~\ref{thm:gfinput}. In particular for each parameter index $\nu>0$ there is $e=e(\nu,n,U)\ge1$ with $B_\nu^e=0$ in \emph{all} grades of $M_n(U)$.
\item There is a real number $w(M)$ such that for every $n,U$ and every exact $k$-linear functor $L:\mathcal T_{n+1}\to\mathcal D$ of length scale $\rho$,
\begin{equation}\label{eq:gxweigh}
                   \ell P_{\mathcal D}\big(LM_n(U)\big)
                        =\rho\,w(M)\ell(U).
\end{equation}
Here $L$ is applied in every grade, and $\mathcal D$ ranges over the small $k$-linear length categories.
\end{enumerate}
\end{definition}

The expression on the left is defined since exact change of coefficients preserves the regularity conditions and the nilpotence identities. The choice $n=0$, $L=1$ and $U$ the image of the length-one generator with $u=0$ proves uniqueness and nonnegativity of the weight. We take the full subcategory of lattices, including all arrows between objects of different weights.

It is additive and $\Lambda$-linear: $0$ is a lattice, $w(M\oplus M')=w(M)+w(M')$, and scalar multiples of arrows commute with the actions.

\subsubsection{Reduction to one layer}

\sectionopening{Here we reduce the calculation of the length in Section~\ref{sec:gxoperation} to objects killed by $u$.}

Call an object $U$ thin if $uU=0$. Then $u=0$ in every grade of $M_n(U)$ by $\Lambda$-linearity, so this graded object comes by the exact scale-one insertion $\mathcal C_{n+1}\to\mathcal T_{n+1}$ assigning the zero endomorphism.

\begin{lemma}\label{lem:gxthin}
Assume exactness on $\Delta$ and nilpotence on each evaluation as in Definition~\ref{def:gxlattice}. It suffices to check regularity and the weight identity on thin $U$, allowing all exact $k$-linear changes out of $\mathcal C_{n+1}$ on the underlying thin graded object.

In a complex $M'\to M\to M''$ of graded families short exact at each grade of $\Delta$, if two terms are lattices and the third has nilpotent evaluations, the third is a lattice and $w(M)=w(M')+w(M'')$. Here and below a complex has zero consecutive composites in all grades.
\end{lemma}
\begin{proof}
Fix $n$ and put $U_j=\operatorname{im}(u^j:U\to U)$. Then $U_j=0$ for $j\gg0$ and $U_j/U_{j+1}$ is thin. Each short exact sequence $0\to U_{j+1}\to U_j\to U_j/U_{j+1}\to0$ in $\mathcal T_n$ gives a graded complex short exact at every $\delta\in\Delta$. The homology sequences of \eqref{eq:gfreg} therefore give regularity of the middle term from that of the ends.

After a change $L$, this complex is still short exact on $\Delta$. All three terms are regular and nilpotent, so Theorem~\ref{thm:gfinput} gives a short exact sequence on applying $P_{\mathcal D}$. Use the thin formula with $L$ composed with the insertion above. Since $\sum_j\ell(U_j/U_{j+1})=\ell(U)$, induction proves \eqref{eq:gxweigh}. This argument needs no uniform bound on the number of steps.

For the second assertion fix $\delta\in\Delta$ and a short exact sequence of arguments. The three functors give a short exact sequence of three-term complexes, two of them with zero homology by hypothesis, hence so does the third by the homology sequence. This proves the required exactness as functors. On every fixed evaluation the homology sequences of the Koszul complexes \eqref{eq:gfreg} again give regularity for the remaining term.

Applying $L$ and $P_{\mathcal D}$ as in the first part, the resulting length identity gives $w(M)=w(M')+w(M'')$ and hence the weight of the remaining term. Evaluation at the initial generator ensures that a weight obtained by subtraction is nonnegative.
\end{proof}

In particular a ray isomorphism, meaning a map invertible at all grades of $\Delta$, preserves the lattice condition and weight between objects with nilpotent evaluations (use a zero end term). For a complex of lattices $X\to Y\to Z\to0$ exact at $Y,Z$ on $\Delta$, take first $\ker(Y\to Z)$ and then the kernel of the induced map from $X$ to this kernel.

Both are lattices by the lemma, since the kernels are subobjects in every grade and thus inherit nilpotence. A map onto the kernel on the ray need not be onto in the other grades.

\subsubsection{The two weights}

\sectionopening{Here we apply the product formula of Section~\ref{sec:gdbox} to compute the weights before and after projection.}

Use the ideals, arcs and projections of \eqref{eq:gwtestfamily}. For a spectator $N$ as in Section~\ref{sec:gdbox} put
\begin{align}
 X_{\mathbf a,g}(N)&=M_{\mathbf a}(g)\boxtimes N,\notag\\
 Y_{\mathbf a,J,C',g}(N)&=N_{\mathbf a,J,C'}(g)\boxtimes N.
                                                        \label{eq:gxboxes}
\end{align}
The first factor at level $n$ is constructed using $\mathcal C_n,\mathcal C_{n+1}$ as just specified. The twist acts on the first factor alone. Put
\begin{align}
   \mathcal V_g(N)&=\sum_{l=0}^{b_0}Z_l(\dim_k N_l)\,v_*(g+lH),
                                                       \notag\\
   \mathcal W_{E_0,g}(N)&=\sum_{l=0}^{b_0}Z_l(\dim_k N_l)
                                     w_P((j_*E_0)(g+lH)).
                                                       \label{eq:gxordinary}
\end{align}
Here $j:P_*\hookrightarrow P$ is the inclusion.

\begin{proposition}\label{prop:gxboxes}
On each fixed translate of the $H$-ray and for all sufficiently high $g$, both objects in \eqref{eq:gxboxes} are lattices. Their weights are
\begin{align}
 w(X_{\mathbf a,g}(N))
  &=t\left(\mathcal V_g(N)+
        w_P((ji)_*\OO_D(g))\sum_i e(N,w_i)\mu(A_i)\right),
                                                   \label{eq:gxweightx}\\
 w(Y_{\mathbf a,J,C',g}(N))
  &=t\mu(C')\mathcal W_{E_0,g}(N)\notag\\
  &\quad+t\sum_{b,\gamma}(-1)^b w_P((ji)_*G_{b,\gamma}(g))
                    \sum_i e(N,w_i)\mu(A_i\cap\gamma C').
                                                   \label{eq:gxweighty}
\end{align}
Here $i:D\hookrightarrow P_*$ is the inclusion. Under the dimension hypothesis of Proposition~\ref{prop:gwtor} with $d_E\le d_D$, replace $w_P((ji)_*G_{b,\gamma}(g))$ by $\chi(D,G_{b,\gamma})$ in the sum. For $d_E<d_D$ the entire sum is zero.

The thresholds may be taken as in Proposition~\ref{prop:gwtestfamily} and the thin comparisons of Section~\ref{sec:gdbox}. In particular for fixed geometric data and ideals they do not depend on the spectator, colour, level, length of the nilpotent filtration, change of coefficients or scale.
\end{proposition}
\begin{proof}
The high grades $g+lH$ for $l\ge0$ give exactness by Proposition~\ref{prop:gwtestfamily}, since there are just $\dim_k N_l$ copies in grade $lh$. At an evaluation killed by $u^m$, the identities $B_\nu=a_\nu B_0$ with $a_\nu\in u\Lambda$ imply $B_\nu^m=0$ in every grade on the first factor. This passes to the projected summand and to both products. Thus we may apply Lemma~\ref{lem:gxthin}.

For thin $U$ the first factors are the modules $M_1(g),M_2(C')(g)$ respectively. Regularity follows from Proposition~\ref{prop:gwthin} and the rectangular covering argument of Section~\ref{sec:gdbox}. Both first factors are killed by the parameter equations themselves. After an arbitrary exact $k$-linear change out of $\mathcal C_{n+1}$ of scale $\rho$, formula \eqref{eq:gdfinal} applies.

Its first sum is $\rho\ell(U)$ times the ordinary term inside the corresponding parentheses, by \eqref{eq:gwone} and \eqref{eq:gwtwo}. Its second sum is $\rho\ell(U)$ times the remaining term by \eqref{eq:gdthin}, \eqref{eq:gwdone} and \eqref{eq:gwdtwo}. The thin formula follows without division by $\rho$ or $\ell(U)$. The dimension assertions follow from Theorem~\ref{thm:gwdtor}. This proves both formulas with the stated uniformity.
\end{proof}

\subsection{Iteration and exactness of the operations}\label{sec:gxoperation}

\sectionopening{In this subsection, we iterate the functors associated with the lattices of Section~\ref{sec:gxlattice} and prove exactness in each variable.}

For small $\Lambda$-linear length categories $\mathcal T,Q$, write
$\mathcal E(\mathcal T,Q)$ for the category of exact additive $\Lambda$-linear functors of constant length scale, with all natural transformations; $L$ has scale $\rho$ if $\ell(LU)=\rho\ell(U)$ for all $U$. A sequence $L'\to L\to L''$ is pointwise short exact if $L'U\to LU\to L''U$ is short exact for every object $U$. This convention does not require $\mathcal E(\mathcal T,Q)$ to be abelian.

\subsubsection{One step}

\sectionopening{Here we compute the change of length in one application of the functor of Section~\ref{sec:gdbox}.}

For each $Q$ use its $k$-linear structure by restriction and denote the target of $P_Q$ by $\mathcal D_Q$. Given $M$ a lattice, $L\in\mathcal E(\mathcal T_{n+1},Q)$ and $U\in\mathcal T_n$, put $X=LM_n(U)$ and
\begin{equation}\label{eq:gxoperate}
              o_{M,n,Q}(L)(U)=\big(P_Q(X),\,P_Q(u1_X)\big)
                                     \quad\text{in }\mathcal T(\mathcal D_Q).
\end{equation}
Here $u1_X$ is the graded map given by the scalar on $Q$; it commutes with every homogeneous action. It is nilpotent, as required in $\mathcal T(\mathcal D_Q)$: if $u^m1_U=0$, $m\ge1$, linearity of every grade functor and of $L$ gives $u^m1_X=0$ in all grades, so $P_Q(u1_X)^m=0$. For $a=\sum_{j\ge0}a_ju^j\in\Lambda$ we have
\begin{equation}\label{eq:gxoperatorscalar}
                P_Q(a1_X)=\sum_{j<m}a_jP_Q(u1_X)^j .
\end{equation}
This uses only $k$-linearity and a finite sum, no commutation of $P_Q$ with an infinite series.

All induced maps in $M,L,U$ commute with $u$ before $P_Q$, hence afterwards too. Applying $P_Q$ to the naturality squares gives a functor on the product of the three categories. Before $P_Q$, multiplication of an arrow in any one variable by $a$ is the same as composition with the scalar $a$ on the target. For $M,U$ this uses $\Lambda$-linearity at each application of a coefficient functor, and for a transformation of $L$ it is the definition of its scalar multiple. Thus \eqref{eq:gxoperatorscalar} proves $\Lambda$-linearity in each variable. Additivity in each follows in the same way.

\begin{lemma}\label{lem:gxoperate}
For fixed $M,n,Q$, formula \eqref{eq:gxoperate} defines a functor
\[
    \mathcal E(\mathcal T_{n+1},Q)\longrightarrow
                     \mathcal E(\mathcal T_n,\mathcal T(\mathcal D_Q))
\]
preserving pointwise short exact sequences and multiplying each length scale by $w(M)$. For fixed $n,Q,L,U$, in the $M$ variable it takes a complex of lattices short exact on $\Delta$ to a short exact sequence. It also takes every complex as in \eqref{eq:gfstring} of lattices exact through the specified term on $\Box$ to a complex exact through that term.
\end{lemma}
\begin{proof}
For a short exact sequence of $U$'s the inner complex is short exact on $\Delta$ by Definition~\ref{def:gxlattice} and exactness of $L$. For a pointwise short exact sequence of $L$'s the corresponding complex is short exact on every grade by evaluation at $M_{\delta,n}(U)$. The compositions vanish in all grades in either case. In the lattice variable evaluation at $n,U$ and then application of $L$ preserve the hypotheses on the relevant grades and take every zero composite to zero.

Thus all the conclusions about exactness follow from Theorems~\ref{thm:gfinput} and~\ref{thm:gdbox} since the forgetful functor on nilpotent objects detects exactness. The assertion about scales follows from \eqref{eq:gxweigh}.
\end{proof}

\subsubsection{Closing the short sequences}

\sectionopening{Here we specify the short exact sequences preserved at every step of the iteration in Section~\ref{sec:gxlaurent}.}

Choose for every $n\ge0$
\[
                Q_{0,n}=\mathcal T_n,\qquad
                Q_{r+1,n}=\mathcal T(\mathcal D_{Q_{r,n+1}}).
\]
These choices include one fixed functor $P_{Q_{r,n+1}}$ at each step. An operation $Z$ is a family of additive $\Lambda$-linear functors
\begin{equation}\label{eq:gxopfam}
 Z_{r,n}:\mathcal E(\mathcal T_{n+1},Q_{r,n+1})
                           \longrightarrow\mathcal E(\mathcal T_n,Q_{r+1,n})
                                  \qquad(r,n\ge0)
\end{equation}
preserving pointwise short exact sequences and multiplying the length scale by a common factor $w(Z)$ for all $r,n$. With all families of natural transformations as arrows, this is the category $\mathcal L$. It is small, as the indexing sets and the categories in \eqref{eq:gxopfam} are. It is additive and $\Lambda$-linear by pointwise sums and scalar multiplication, with $w(Z\oplus Z')=w(Z)+w(Z')$.

Evaluation at $r=n=0$, $L=1_{\mathcal T_1}$ and $U$ the thin object of length one shows that the weight is unique and nonnegative. Lemma~\ref{lem:gxoperate} gives an additive $\Lambda$-linear functor $o$ from lattices to $\mathcal L$ preserving weights.

Select in $\mathcal L$ all complexes $Z'\to Z\to Z''$ short exact on each evaluation at $r,n,L,U$. By the next lemma it suffices to realize these selected complexes, also for the longer complexes of Lemma~\ref{lem:gxoperate}.

\begin{lemma}\label{lem:gxopquot}
An arrow in $\mathcal L$ monic at every evaluation has a cokernel in $\mathcal L$ computed at each evaluation. Consequently an additive functor from $\mathcal L$ to an abelian category taking the selected complexes to short exact sequences is exact through the prescribed term on every complex
\[
                    0\to Z_0\to Z_1\to\cdots\to Z_{m+1}
\]
exact through $Z_m$ at all evaluations.
\end{lemma}
\begin{proof}
For $Z'\to Z$ as in the first assertion, form the pointwise cokernel $Z''$. The arrows in all the variables descend to these quotients by naturality. They preserve composition, addition and scalars, as may be checked after precomposition with the quotient maps. For exactness in $U$, a short exact sequence of arguments gives a map of short exact sequences, monic at all three terms; as the vertical kernels vanish, the kernel and cokernel sequence makes the vertical cokernels short exact. Apply the same argument to pointwise short exact sequences of $L$'s at fixed $U$. The length identity obtained by subtraction gives the common weight $w(Z)-w(Z')$, so \eqref{eq:gxopfam} holds. The universal property of this cokernel follows by the corresponding fact at every evaluation, since the induced factorizations are natural by cancellation of the quotient maps.

For the second assertion put $C_0=Z_0$ and $C_{j+1}=\operatorname{coker}(C_j\to Z_{j+1})$ for $0\le j\le m$. Here $C_0\to Z_1$ is the given differential, and the zero composites induce the subsequent maps $C_j\to Z_{j+1}$, each pointwise monic by exactness at $Z_j$ (including $j=0$). Thus each $0\to C_j\to Z_{j+1}\to C_{j+1}\to0$ is selected.

Its image under the given functor is short exact, so the image of the original differential into $Z_{j+1}$ is the realized $C_j$, the preceding quotient map being epic. For $j<m$ this is exactly the kernel of the next differential since the following inclusion is monic. The first inclusion also stays monic, including when $m=0$.
\end{proof}

This construction uses cokernels in the category of operations; it does not require the cokernel of an injection checked only on $\Box$ to be regular on the entire ray.

\subsection{One realization over the Laurent series field}\label{sec:gxlaurent}

\sectionopening{In this subsection, we realize the iterated lengths of Section~\ref{sec:gxoperation} over the field $k((u))$.}

Let $\mathcal M$ be the category of graded families with the homogeneous actions allowed to be merely additive, as in Section~\ref{sec:gftwo}. Write $\mathcal M_{\rm lat}$ for the full subcategory of lattices of Definition~\ref{def:gxlattice}. We prove the following simultaneous assertion for the data fixed in Section~\ref{sec:gxlattice}.

\begin{theorem}\label{thm:gxlaurent}
There is an equivariant embedding of $F_*$ into one rich tensor system $T$ with central $\mathscr K=k((u))$. There is an additive functor
\begin{equation}\label{eq:gxlaurent}
            \Phi:\mathcal M_{\rm lat}\to\mathcal S(T),\qquad
            \delta(\Phi M)=w(M),\qquad
            \Phi(af)=\bar a\,\Phi(f)\quad(a\in\Lambda),
\end{equation}
where $a\mapsto\bar a$ is the inclusion of the power series ring into $\mathscr K$. It takes complexes short exact on $\Delta$ to short exact sequences, and takes each complex \eqref{eq:gfstring} exact through the specified term on $\Box$ to a complex exact through that term.

Let $B_T$ be the operator ring of $T$ and $G_T$ the realization in right $B_T$-modules of Section~\ref{apd:actions}. There is an additive functor $\mathscr P$ on $\mathcal M$ with values in these modules, restricting up to natural isomorphism to $G_T\Phi$ and obeying the same scalar rule everywhere. Its exactness conclusions are asserted on the indicated complexes of lattices.
\end{theorem}

\subsubsection{Ordered iteration}

\sectionopening{Here we compose the operations of Section~\ref{sec:gxoperation} in the order required by the product formula.}

For $r$ operations $Z_1,\ldots,Z_r$ start with $L_r$ the identity of $\mathcal T_r$. Recursively form
\[
                 L_{j-1}=(Z_j)_{r-j,j-1}(L_j)\qquad(j=r,\ldots,1).
\]
Here $L_j\in\mathcal E(\mathcal T_j,Q_{r-j,j})$, as required in \eqref{eq:gxopfam}. The resulting $L_0:\mathcal T_0\to Q_{r,0}$ is exact, $\Lambda$-linear and of scale
\[
                        \eta=\prod_{j=1}^r w(Z_j).
\]
For $r=0$ the identity and the empty product give the same assertion. Evaluation is functorial in the whole tuple: for a transformation of operations and an arrow between their arguments, applying the transformation at the source argument and then the new operation to the arrow equals the opposite order by naturality, which gives composition for pairs and then for tuples by induction.

With the other arguments held fixed, the resulting map is additive and $\Lambda$-linear in each argument by composition of the corresponding additive linear functors. A selected short sequence in one argument gives a pointwise short exact sequence at that step. It stays pointwise short exact at all later applications by the defining property of the operations.

\subsubsection{The passage from nilpotent to invertible}

\sectionopening{Here we pass from the nilpotent actions of Section~\ref{sec:gxlattice} to an invertible action of $u$ in the limit.}

For $Y\in\mathcal S(F_*)$ let $Y_0$ be its image in $\mathcal C_0$ under the scale-one functor of Section~\ref{sec:gxlattice}. For $m\ge1$ take $D_m(Y)$ in $\mathcal T_0$ with underlying object $Y_0^{\oplus m}$ and $u$ the shift sending each summand to the next by the identity and the last to zero. With the diagonal action on maps of $Y$, $D_m$ is an additive functor.

The shift has $\ker\simeq\operatorname{coker}\simeq Y_0$, with zero $u$. Put $\ell_m=m^{-1}\ell$ on $Q_{r,0}$. For $V_m=L_0D_m(Y)$ exactness, the scale formula and linearity now give
\begin{equation}\label{eq:gxshift}
 \ell_m(V_m)=\eta\,\delta(Y),\qquad
 \ell_m(\ker(u1_{V_m}))=\ell_m(\operatorname{coker}(u1_{V_m}))
                               =m^{-1}\eta\,\delta(Y).
\end{equation}

Use the ordinary length quotient of Section~\ref{sec:gxmax} on these categories along a nonprincipal ultrafilter on $m$. The categories are $k$-linear. The action of $\Lambda$ passes to the quotient as well, since its natural scalar arrows commute with the original maps and thus also with inverses of denominators. On the image of every family $(V_m)$, multiplication by $u$ is invertible by \eqref{eq:gxshift}.

In the quotient, objects with invertible $u$ form an abelian subcategory with the inherited length and exactness. It is closed under finite sums, and $fu_X=u_Yf$ gives $fu_X^{-1}=u_Y^{-1}f$, so the inverses descend to kernels and cokernels. The scalar action extends by
\[
                         a/u^b\longmapsto (a1)(u1)^{-b}.
\]
These operators are central, and equality of fractions gives equality of operators by clearing powers of $u$. This makes the category linear over $\Lambda[1/u]=\mathscr K$, since multiplication by a power of $u$ moves the lowest degree of any Laurent series into the nonnegative degrees.

Consequently the tuple $(Z_1,\ldots,Z_r,Y)\mapsto [(V_m)]$ gives \eqref{eq:gxseveral} for $R_0=\Lambda$ with its inclusion into $\mathscr K$ and $F=F_*$. The lengths follow from \eqref{eq:gxshift}, the selected exactness from ordered iteration and exactness of the quotient, and linearity from the scalar rule before the quotient. The depth $m$ varies before $u$ is inverted: a fixed nilpotence exponent on all the $V_m$ would force the resulting object to vanish.

Apply Theorem~\ref{thm:gxstatement} and compose its resulting functor on $\mathcal L$ with $o$. This gives \eqref{eq:gxlaurent}. For short sequences on $\Delta$ apply Lemma~\ref{lem:gxoperate}. For the longer complexes on $\Box$, use Lemma~\ref{lem:gxoperate} followed by Lemma~\ref{lem:gxopquot}. Thus both conclusions hold in the same category. In particular if $e$ splits through a lattice $M'$ by $e=ip$, $pi=1_{M'}$, then
\begin{equation}\label{eq:gxsplit}
                            r(\Phi(e))=w(M').
\end{equation}
Indeed the same splitting holds in the target, identifying its image with $\Phi M'$.

\subsubsection{The additive extension}

\sectionopening{Here we extend the realization from lattices to the graded families needed in Section~\ref{sec:gxfirst}.}

Let $j:\mathcal M_{\rm lat}\to\mathcal M$ be the full inclusion. For an arbitrary graded family $Y$ define $\mathscr P(Y)$ to consist of all systems of additive maps of abelian groups
\[
          \xi_M:\Hom_{\mathcal M}(Y,jM)\longrightarrow G_T\Phi(M)
                            \qquad(M\in\mathcal M_{\rm lat})
\]
satisfying
\[
          \xi_N(j(h)f)=G_T\Phi(h)\xi_M(f)
           \quad\text{for every }h:M\to N,\quad f:Y\to jM .
\]
Pointwise operations give a right $B_T$-module, because all $G_T\Phi(h)$ are module maps. Precomposition on the arguments of $\xi$ defines the covariant functor on arrows, additive by the additivity of $\xi$. These are sets since all the indexing categories are small.

For $Y=jL$ the map $\xi\mapsto\xi_L(1_{jL})$ is an isomorphism to $G_T\Phi(L)$. Its inverse takes $x$ to $j(h)\mapsto G_T\Phi(h)x$, defined on every arrow out of $jL$ into a $jM$ by full faithfulness. Composition verifies the required identity and the two inverse relations directly. Precomposition by $j(h)$ corresponds to $G_T\Phi(h)$ under this identification, proving naturality. Since $G_T$ is exact, all the claimed exactness on lattices follows.

Finally $f(a1_Y)=(a1_{jM})f$ for $a\in\Lambda$ by centrality on the family category. Thus
\[
             \xi_M(f(a1_Y))=G_T\Phi(a1_M)\xi_M(f)=\bar a\,\xi_M(f).
\]
This proves the scalar rule on every object and hence on every arrow. For $d\in k$, let $\sigma_Y(d)$ denote the geometric action in Section~\ref{sec:gftwo}. Even if $\sigma_Y(d)$ differs from the coefficient scalar on $Y$, we have $f\sigma_Y(d)=\sigma_{jM}(d)f=(d1_{jM})f$. Hence $\mathscr P$ identifies the two scalar arrows on $Y$. This proves Theorem~\ref{thm:gxlaurent}.

\section{The first lift and its support}

\subsection{Saturation of the first lift}\label{sec:gxfirst}

\sectionopening{In this subsection, we construct the first lift by saturating the graded modules obtained in Section~\ref{sec:gxlaurent}.}

We return to the incidence $P=\mathcal P$ of Section~\ref{sec:gwbase}. The first lift will be a sheaf for each arc and each spectator, with all its graded section objects in the single category of Theorem~\ref{thm:gxlaurent}. We follow the construction of \textit{constantterm} \cite{GLN} by lifting the maps on the high twists first. We give explicit bounds on the two cohomology ranges in Section~\ref{sec:gxtail}. The bounds concern the sheaf before imposing a further supported ideal.

\subsubsection{The raw and saturated gradings}

\sectionopening{Here we compare the graded pieces given by Section~\ref{sec:gxlaurent} with the sections of the associated sheaf.}

Use the module-valued functor of Theorem~\ref{thm:gxlaurent}. For $\mathbf a\in (u\Lambda)^s$ and a spectator $N$ as in Section~\ref{sec:gdbox}, define
\begin{equation}\label{eq:gxraw}
 \begin{split}
       U_{\mathbf a}(N)_g
         &=\mathscr P\big(M_{\mathbf a}(g)\boxtimes N\big),\\
       \mathcal E_{\mathbf a}(N)&=\widetilde{U_{\mathbf a}(N)},\\
       E_{\mathbf a}(N)_g
         &=H^0\big(P,\mathcal E_{\mathbf a}(N)(g)\big).
 \end{split}
\end{equation}
The first grading uses all $g\in G_P$, even where $M_{\mathbf a}(g)$ need not be a lattice. An element of $A_d$ acts by the central map from the term at $g$ to that at $g+d$, and a spectator arrow $f$ by $1\boxtimes f$; these actions commute. For $c\in k$, the actions of $c\in A$ and of $c1_N$ coincide by Section~\ref{sec:gxlattice}. Thus $U_{\mathbf a}(N)$ is a graded $A$-module with a commuting right $B_T$-action, functorial and $k$-linear in $N$. By the relations of $M_{\mathbf a}$ and the scalar identity of Theorem~\ref{thm:gxlaurent}, on all three objects
\begin{equation}\label{eq:gxarcrel}
                        B_\nu=\bar a_\nu B_0
                            \qquad(1\le\nu\le s).
\end{equation}
On the sheaf these are equalities of maps into the twist by the parameter line. Sheaf and cohomology are computed in modules as in \eqref{eq:gwgood}, retaining the right action.

\begin{proposition}\label{prop:gxsat}
On each ray $g_0+nH$, all sufficiently high grades $g$ are good for $U_{\mathbf a}(N)$; in particular $U_{\mathbf a}(N)_g\to E_{\mathbf a}(N)_g$ is an isomorphism there. Its sheafification is an isomorphism, and $E_{\mathbf a}(N)$ is saturated: $E_{\mathbf a}(N)_g\to H^0\big(P,\widetilde{E_{\mathbf a}(N)}(g)\big)$ is an isomorphism for every $g$. For each grade $g$ and each $j\ge0$, the object
\[
                      H^j(P,\mathcal E_{\mathbf a}(N)(g))
\]
is in the essential image of $G_T$. The action and functorial maps between these objects are realized in $\mathcal S(T)$. In the high range the section length is \eqref{eq:gxweightx}. The high threshold is independent of $\mathbf a,N,t$ and the disjoint list with its combinations for fixed weight.
\end{proposition}
\begin{proof}
Take $g$ on the given ray so high that Proposition~\ref{prop:gwtestfamily} for the first quotient and Proposition~\ref{prop:gxboxes} for $X$ hold at $g+nH$ for all $n\ge0$. The threshold for the first quotient is independent of $\mathbf a$ by Theorem~\ref{thm:gwdeform}; the first module of Proposition~\ref{prop:gwthin} uses only the fixed special fibre, so its threshold and the choice of $b_0$ in Theorem~\ref{thm:gdbox} give the stated uniformity.

Take the axes $x_0,\ldots,x_a$ of Section~\ref{sec:gwbase} and $m\ge1$. The full cochain Koszul complex of their $m$th powers has in degree $j$ the sum indexed by subsets of size $j$ of the lattices
\begin{equation}\label{eq:gxterms}
                         X_{\mathbf a,g+jmH}(N).
\end{equation}
The arrows add one index with its insertion sign; composites vanish in all grades since the central actions commute. In grade $lh$ the complex is $\dim_k N_l$ copies of that of the first module starting in degree $g+lH$, whose evaluated grades are all good by Proposition~\ref{prop:gwtestfamily}. Its complex of sections is exact, the sheaf complex being locally contractible with terms without positive cohomology (checked after a faithful exact realization). Appending a zero on the right, the initial exactness assertion of Theorem~\ref{thm:gxlaurent} gives exactness on the raw grades \eqref{eq:gxraw}. The directed limit over $m$ in right modules, with transition maps on a subset the product of its coordinates as in Lemma~\ref{lem:gfreg}, is \eqref{eq:gwgood} for $U_{\mathbf a}(N)$.

On each covering open $y/x_i^n=x_i^t y/x_i^{n+t}$ ($t\ge0$), so fractions and their equalities can be checked arbitrarily high on the translated ray, where the comparison is an isomorphism. Hence sheafification identifies the two sheaves, and the section grading is saturated.

For arbitrary $g$ choose $m$ with all terms of \eqref{eq:gxterms} for $j\ge1$ high. Deleting the empty-set term and placing the singleton terms in degree zero gives a sheaf complex resolving $\mathcal E_{\mathbf a}(N)(g)$ (local contraction) by terms without positive cohomology. By the two orders of the double complex on the affine cover, the complex on the retained raw grades computes $H^j(P,\mathcal E_{\mathbf a}(N)(g))$. It consists of finitely many objects and arrows in the essential image of $G_T$, so full faithfulness and exactness give the assertion for the cohomology and all maps between these objects. A larger power gives the same identifications (the comparison is the identity on the omitted sheaf), and a finite list of maps uses a common power. Choosing representatives in $\mathcal S(T)$ and lifting maps by full faithfulness gives the graded action and functor with all identities. The high section length follows from \eqref{eq:gxlaurent} and Proposition~\ref{prop:gxboxes}.
\end{proof}

\subsubsection{Exactness and changes of coefficients}

\sectionopening{Here we apply the exactness criterion of Section~\ref{sec:gfinput} to complexes in the second factor after saturation.}

Suppose that
\[
              0\longrightarrow N_0\longrightarrow N_1
                    \longrightarrow\cdots\longrightarrow N_{m+1}
\]
is a complex of allowed spectators with zero consecutive composites in all grades, exact through $N_m$ in grades $0,\ldots,b_0$. Then the induced complex of high sections is exact through the corresponding term, with the threshold of Proposition~\ref{prop:gxsat}. Indeed, in grade $lh$ before realization it is the scalar complex in grade $l$ applied to copies of the first factor in grade $g+lH$; splitting the scalar complex into pairs and a possible final remainder gives exactness through the specified places, and Theorem~\ref{thm:gxlaurent} applies. Localization by the coordinates is exact, and high numerators give the assertion on sheaves. By left exactness of sections, injections and left exact pairs in grades $0,\ldots,b_0$ give injections and left exact pairs of section objects in \emph{every} grade. A short exact sequence in these grades gives short exact sequences of sheaves and of high sections; surjectivity on sections in low twists is not asserted.

Now apply an exact additive functor to the section objects and their maps, using an exact faithful module realization of the target and retaining the images of the central scalar actions; no compatibility with infinite sums is assumed. At high grades every full Koszul complex of the proof stays exact (it is finite), so the high grades remain good by the same limit. In any other grade use the deleted complex at one power with all retained terms high: its degree-zero cohomology is the section object via the augmentation $y\mapsto(x_i^my)_i$. This finite kernel diagram is preserved, so the changed grading is saturated, and the higher groups and maps are given by the same finite calculations. Hence all cohomology vanishings proved by them survive the change.

For any ample datum $H'$ and fixed $v$, all sufficiently high $v+nH'$ are good for the saturated grading. Indeed, by high generation for $-H$ along $H'$ choose $d\ge1$ with $L=dH'-H$ generated, and $b$ generating sections of $L$. For $l\gg0$, positive cohomology vanishes at $v+lH+jL$ ($0\le j<b$) by the result on these finitely many translated rays. The Koszul complex of the generating list ending at $v+lH+bL$ is locally split exact, so successive cohomology sequences give vanishing at $j=b$; repeating gives all $j\ge b$. At $j=l$ the twist is $v+ldH'$; replacing $v$ by $v+j'H'$, $0\le j'<d$, covers all residue classes, and saturation gives goodness.

\subsection{The fibres defined by powers of the equations}\label{sec:gxpower}

\sectionopening{In this subsection, we study the fibres cut out by $B_1^r,\ldots,B_s^r$ for the cohomology estimates of Section~\ref{sec:gxtail}.}

Write $D'=a-s$ as in Section~\ref{sec:gwbase}. For $r=p^e$, set
\[
       P_{*,r}=V(B_1^r,\ldots,B_s^r)\subset P,\qquad
       \mathcal W_r=N_r^0/(B_1,\ldots,B_s)N_r^0 .
\]
In particular $P_{*,1}=P_*$, with its scheme structure. Every $P_{*,r}$ lies set-theoretically in the open where $B_0$ generates the parameter line, so
\[
                         z_\nu=B_\nu/B_0
\]
are functions there, forming a regular sequence along $P_*$ by Section~\ref{sec:ginc}. Hence $\dim P_*\le D'$: a regular element of a noetherian local ring lies in no minimal prime (localized at such a prime, elements of the prime are nilpotent while injectivity persists), so a chain of primes in the quotient extends by one in the ring; apply this to the successive local quotients.

\begin{lemma}\label{lem:gxpower}
The structure sheaf of $P_{*,r}$ admits a filtration as an $\OO_P$-module with $r^s$ successive factors $\OO_{P_*}$. For every $g\in G_P$,
\begin{equation}\label{eq:gxpower}
 \dim_k H^j(P,\mathcal W_r(g))
   = h^j(P_{*,r},L_{rg})
   \le r^s h^j(P_*,L_{rg}).
\end{equation}
The inequality for $j=0$ is an equality if $H^1(P_*,L_{rg})=0$.
\end{lemma}
\begin{proof}
This is the filtration of \eqref{eq:gwfibreleading}, now for cohomology in every degree. Adjacent entries can be interchanged by the exchange argument of Section~\ref{sec:ginc}; moving an entry to the end, its positive powers are regular modulo the preceding entries, and moving it back and repeating shows that modulo the chosen powers of all entries but one, $z$, multiplication by $z$ is injective locally along $P_*$. In this quotient $R$
\[
                       R/(z)\ \xrightarrow{\ z^i\ }\
                          z^iR/z^{i+1}R
\]
is an isomorphism for $0\le i<r$ by cancellation, so $R/(z^r)$ has $r$ successive factors $R/(z)$. Repeat for the remaining entries, with exponent one on those already treated. All maps are defined by the $z_\nu$ on one open containing the support, off which the sheaves vanish, so the filtrations glue on $P$ without line twists.

Since $N_r^0=F^e_*\OO_P$ with functions acting by $r$th powers, in line bundle trivializations $\mathcal W_r(g)$ is the Frobenius direct image of $L_{rg}|_{P_{*,r}}$, regarded on $P$. As Frobenius is the identity on spaces and $k$ is perfect, dimensions are preserved; this is the equality in \eqref{eq:gxpower}. The filtration tensored with $L_{rg}$ and the cohomology sequences give the bound. If $H^1(P_*,L_{rg})=0$, then $H^1$ vanishes on every filtration step, giving equality for $j=0$.
\end{proof}

\subsubsection{Bounds at zero and in both directions}

\sectionopening{Here we estimate the cohomology of the special fibre at the twists needed in Section~\ref{sec:gxtail}.}

Without smoothness of $P_*$, for any coherent $V$ on $P_*$,
\begin{equation}\label{eq:gxnegative}
                 h^j(P_*,V(-lH))=O_{V,j}\big((1+l)^j\big)
                                      \qquad(l\ge0).
\end{equation}
Indeed, $k$ being infinite, the finite prime filtrations of Section~\ref{sec:gwtwist} (valid also for nonreduced schemes) give a section of $H$ injective on $V$; with $V'=\operatorname{coker}(V(-H)\to V)$ the cohomology sequence gives
\[
           h^j(P_*,V(-(l+1)H))\le h^j(P_*,V(-lH))
                              +h^{j-1}(P_*,V'(-lH)).
\]
Initial dimensions are finite (Section~\ref{sec:gwtwist}) and the last term vanishes for $j=0$; summation and induction on $j$ give \eqref{eq:gxnegative}. The same proof works for any ample datum, via a very ample multiple and residue classes.

For fixed integers $v>0$, \eqref{eq:gxpower} gives
\begin{align}
   H^j(P,\mathcal W_r(vH))&=0
                              &&(j>0,\ r\text{ sufficiently large}),\notag\\
   r^{-a}h^j(P,\mathcal W_r(-vH))&=O_{v,j}(r^{j-D'})
                              &&(j\ge0),\label{eq:gxpowersides}\\
   r^{-a}h^j(P,\mathcal W_r)&=O_j(r^{-D'})
                              &&(j\ge0).\notag
\end{align}
The first line is high vanishing for $\OO_{P_*}$ on $P$ at twist $rvH$, as in \eqref{eq:gwpos}; the second is \eqref{eq:gxnegative} with $l=rv$ and $r^{s-a}=r^{-D'}$; the third is the case of twist zero. If $D'=0$, then $\dim P_{*,r}\le0$ and there is no positive cohomology, since a hyperplane avoiding the finite support puts the scheme in an affine chart, where it is closed. Consequently, for every $v\ge0$, as $r\to\infty$,
\[
   r^{-a}h^j(P,\mathcal W_r(vH))\to0\quad(j>0),\qquad
   r^{-a}h^j(P,\mathcal W_r(-vH))\to0\quad(0\le j<D').
\]
For finitely many fixed lines $L_\beta$ before Frobenius direct image the proof is unchanged with $V=L_\beta|_{P_*}$; only the zero residual twist is needed here.

\subsection{Two uniform cohomology bounds}\label{sec:gxtail}

\sectionopening{In this subsection, we prove two uniform vanishing theorems for positive and negative twists of the lift of Section~\ref{sec:gxfirst}.}

The positive bound uses the full ray of exact functors; the negative bound uses only the finite interval of the box $\Box$ of grades in \eqref{eq:gxray}.

\begin{theorem}\label{thm:gxtail}
Under the hypotheses of Proposition~\ref{prop:gxsat}, for all arcs and spectators one has
\begin{align}
        H^j(P,\mathcal E_{\mathbf a}(N)(vH))&=0
                              &&(j>0,\ v\ge0),\label{eq:gxpositive}\\
        H^j(P,\mathcal E_{\mathbf a}(N)(-vH))&=0
                              &&(0\le j<D',\ v\ge b_0).\label{eq:gxdeep}
\end{align}
Here $v\in\Z$ and $b_0$ is as in \eqref{eq:gxray}. The estimates persist under the coefficient changes of Section~\ref{sec:gxfirst}; in particular the saturated grading is good at every $vH$, $v\ge0$.
\end{theorem}

\begin{proof}
\proofstep{Evaluation at thin objects}
For $g\in\{vH,-vH\}$ use the deleted complex $C^0\to\cdots\to C^a$ of lattices (before $\Phi$) from the proof of Proposition~\ref{prop:gxsat}, with $m$ such that $g+m'H$ is high for all $m'\ge m$. Evaluate at a thin object $U$ in grade $lh$ ($l\ge0$) and level $n$, and put $z=g+lH$. The term of degree $j$ is the sum over $(j+1)$-subsets of $\dim_k N_l$ copies of
\[
               \big[ H^0(P,\mathcal W_r(z+(j+1)mH))\otimes_k T_r(U)\big].
\]
This is \eqref{eq:gwtensored} for the first quotient at order one; the arrows are induced by $x_i^m$ with alternating signs, as the comparisons use the central section modules and their quotients. The retained scalar terms have no higher cohomology by Theorem~\ref{thm:gwdeform}, so for each $r$ the scalar deleted complex computes $H^j(P,\mathcal W_r(z))$.

In particular the evaluated cohomology has length
\begin{equation}\label{eq:gxtailtest}
                 (\dim_k N_l)\ell(U)\,
                    \lim_{\mathcal U} r^{-a}h^j(P,\mathcal W_r(z)).
\end{equation}
Indeed, split the complex of vector spaces for each $r$ into its cohomology and contractible pairs and tensor with $T_r(U)$, of length $r^{-a}\ell(U)$; all terms have bounded length for fixed $l,m$ by Theorem~\ref{thm:gwdeform}, so cohomology and maps between the summands are admitted in the brackets, and exactness with the length rule of Corollary~\ref{apd:limit} gives \eqref{eq:gxtailtest}. If this number is zero, the evaluated complex is exact at position $j$, and then so is the complex at arbitrary $U$: as each retained term is exact in $U$ in this grade (lattice condition), the finite filtration of $U$ by the images of powers of $u$ gives short exact sequences of complexes.

\proofstep{The positive direction}
For $g=vH$, $v\ge0$, we have $z=(v+l)H$ with $v+l\ge0$, so \eqref{eq:gxpowersides} gives zero in \eqref{eq:gxtailtest} for all $j>0$. Hence the functor complex is exact at every grade of $\Delta$ in all positions $j>0$: a final segment, with no injectivity assertion for the first map.

If $a=0$ the deleted complex has one term. Otherwise put $K^a=C^a$ and $K^j=\ker(C^j\to C^{j+1})$ for $0\le j<a$. As composites vanish, we get complexes
\[
                        K^j\longrightarrow C^j\longrightarrow K^{j+1}
                                  \qquad (0\le j<a)
\]
short exact on $\Delta$. Each $K^j\subseteq C^j$ has nilpotent evaluations, hence is a lattice by Lemma~\ref{lem:gxthin} and descending induction. The short exactness assertion of Theorem~\ref{thm:gxlaurent} applies to these complexes; factoring each differential through the realized $K^{j+1}$ gives exactness in every positive position, hence \eqref{eq:gxpositive} by the deleted complex calculation of Proposition~\ref{prop:gxsat}.

\proofstep{The negative direction}
Take $g=-vH$, $v\ge b_0$. For $0\le l\le b_0$, $z=-(v-l)H$ with $v-l\ge0$, so \eqref{eq:gxpowersides} (including twist zero) gives vanishing in \eqref{eq:gxtailtest} for all $j<D'$. If $D'=0$ there is nothing to prove; otherwise $D'\le a$ and exactness through $C^{D'-1}$ is an initial segment beginning with injectivity. Theorem~\ref{thm:gxlaurent} on $\Box$, applied to $C^0\to\cdots\to C^{D'}$, gives this exactness after realization, and Proposition~\ref{prop:gxsat} gives \eqref{eq:gxdeep}.

Only the limit for each fixed $l,m$ is used, so the lower bound on $r$ need not be uniform along the ray. Coefficient changes follow from the finite calculations of Section~\ref{sec:gxfirst}.
\end{proof}

\begin{corollary}\label{cor:gxnonneg}
A short sequence of spectators with zero composite, short exact in grades $0,\ldots,b_0$, gives a short exact sequence of the saturated sections at every twist $vH$, $v\ge0$.
\end{corollary}
\begin{proof}
The sheaf sequence is short exact by Section~\ref{sec:gxfirst}, and $H^1$ of its left term vanishes at $vH$ by \eqref{eq:gxpositive}, so the right map on sections is onto. Terms and maps are realized in $\mathcal S(T)$ by Proposition~\ref{prop:gxsat}, and the faithful exact realization reflects exactness.
\end{proof}

No comparison between low raw terms and their saturation is used.

\subsection{The first lift on the generic parameter fibre}\label{sec:gxgeneric}

\sectionopening{In this subsection, we realize the lift of Section~\ref{sec:gxfirst} on the generic parameter fibre and bound its graded lengths.}

Recall $K=k(t_1,\ldots,t_s)$ from Section~\ref{sec:ginc}; it differs from the Laurent series field $\mathscr K$. Let $P_K\subset P\times_k\Spc K$ be the generic fibre of $\sigma$, cut out by $B_\nu=t_\nu B_0$ ($1\le\nu\le s$). Since the $B_i$ generate simultaneously, $B_0$ generates its line on $P_K$. Over $B_0\ne0$ the equations amount to inverting all nonzero polynomials over $k$ in the $B_\nu/B_0$ (impose them over $k[t_1,\ldots,t_s]$, eliminate $t_\nu$, then localize). Dominance and $\dim P_K=D'=a-s$ were proved in Section~\ref{sec:ginc}.

\subsubsection{Realizing the extra scalars}

\sectionopening{Here we use the embedding $K\to\mathscr K$ defined by the arc to realize the extra scalars on the generic fibre of Section~\ref{sec:ginc}.}

If the entries of $\mathbf a$ are algebraically independent over $k$, there is a field embedding
\[
                  \lambda_{\mathbf a}:K\longrightarrow\mathscr K,
                    \qquad t_\nu\longmapsto\bar a_\nu .
\]
Let $K$ act centrally through it. There is a sheaf $\mathcal E_{\mathbf a,K}(N)$ on $P_K$, with the same right $B_T$-action as in Section~\ref{sec:gxfirst}, and canonical identifications
\begin{equation}\label{eq:gxgen}
       H^j(P_K,\mathcal E_{\mathbf a,K}(N)(g))
               =H^j(P,\mathcal E_{\mathbf a}(N)(g))\qquad(j\ge0)
\end{equation}
as right modules, respecting multiplication maps, spectator maps and the extra scalars.

Indeed the inverse image in $P_K$ of an affine trivialization chart $\Spc R$ for the lines in question is affine with ring
\[
         (R\otimes_k K)\big/(B_\nu\otimes1-B_0\otimes t_\nu:
                                                1\le\nu\le s),
\]
writing sections in the chosen trivialization. On the original module of sections let $R$ act as before and $K$ by $\lambda_{\mathbf a}$; the actions commute, agree on $k$, and factor through this quotient by \eqref{eq:gxarcrel} (if the inverse image is empty, the module is zero). The construction commutes with localization at elements of $R$, so by principal refinements of the overlaps the modules define a quasi-coherent sheaf. Modules on the chosen opens and transitions of every indexed line are unchanged, so the affine cochain complexes coincide, proving \eqref{eq:gxgen}; no tensor product of the coefficient objects with a field is taken.

On this sheaf $B_0$ and the homogenization of every nonzero polynomial in the $t_\nu$ are isomorphisms onto the prescribed twists, also on sections. Saturation, the high section comparison and Theorem~\ref{thm:gxtail} hold on $P_K$ with the same thresholds, and the argument of Section~\ref{sec:gxfirst} along other ample directions applies on $P_K$ with the inherited $H$ and high generation of coherent lines. In particular the cohomology assertions with step $mH$, $m>0$, hold in both directions beyond the integer
\[
                      \max\big\{1,\lceil b_0/m\rceil\big\}
\]
in units of that step; the positive one holds from zero. These finite calculations survive coefficient changes retaining the scalar actions.

\subsubsection{A common length bound}

\sectionopening{Here we bound the length in a fixed degree by the dimensions of the graded pieces in the prescribed grades of Section~\ref{sec:gfinput} (Lemma~\ref{ed:gradelength}).}

\begin{lemma}\label{ed:gradelength}
Put $s_b(N)=\sum_{l=0}^b\dim_k N_l$. For each $g$ there is a finite $C(g)$ such that
\begin{equation}\label{eq:gxsize}
          \ell E_{\mathbf a}(N)_g\le t\,C(g)\,s_{b_0}(N).
\end{equation}
This holds without independence of the arc, and $C$ can be fixed before the arc, disjoint list, scale and spectator; the measure is a probability as in the original data.

\end{lemma}
\begin{proof}
In the high range take, for example,
\begin{equation}\label{eq:gxsizehigh}
 C_{\rm hi}(g)=\sum_{l=0}^{b_0}|Z_l v_*(g+lH)|
        +c(2^{q+1}-1)\left|w_P((ji)_*\OO_D(g))\right|
\end{equation}
by \eqref{eq:gxweightx}, \eqref{eq:gdeulerbound} and $\sum_i\mu(A_i)\le1$. For arbitrary $g$ choose $m=m(g)>0$ with $g+m'H$ high for all $m'\ge m$. In the deleted complex the degree-zero kernel $E_{\mathbf a}(N)_g$ embeds in $a+1$ copies of the high section object in grade $g+mH$, so $C(g)=(a+1)C_{\rm hi}(g+mH)$ works. Likewise, for $0\le j\le a$, $\ell H^j(P,\mathcal E_{\mathbf a}(N)(g))$ is at most
\[
          \binom{a+1}{j+1}\,t\,C_{\rm hi}(g+(j+1)mH)\,s_{b_0}(N)
\]
as a subquotient. Only uniformity of the high threshold for the first quotient is used.
\end{proof}

\subsubsection{Simultaneous choices on a grid}

\sectionopening{Here we choose algebraically independent arc coordinates for all the finite means of Section~\ref{sec:gxmean}.}

Choose $\xi_{i,l}\in u\Lambda$ successively in a countable enumeration of the $s$ sequences. At each step the field generated over $k$ by the previous entries is countable, hence has only countably many algebraic elements in $\mathscr K$ (count polynomials and roots), while the series $\sum_{j\ge1}a_ju^j$, $a_j\in\{0,1\}$, are uncountably many (diagonalization); choosing a transcendental element at each step makes the array algebraically independent over $k$. For a vertex $\alpha=(\alpha_1,\ldots,\alpha_s)$ of a finite grid put
\begin{equation}\label{eq:gxgrid}
          \prod_{i=1}^s(1+\xi_{i,\alpha_i}z)
                   =1+\sum_{\nu=1}^s a_\nu(\alpha) z^\nu .
\end{equation}
Then $a_\nu(\alpha)\in u\Lambda$, and the $\xi_{i,\alpha_i}$ are algebraic over $k(a_1(\alpha),\ldots,a_s(\alpha))$ as roots of the monic polynomial \eqref{eq:gxgrid}; hence these $s$ coefficients have transcendence degree $s$ and give the required embedding, in every characteristic.

The target system $T$ of Theorem~\ref{thm:gxlaurent} is chosen for one list of disjoint colours with its bounded combinations and one scale; all lattices and arrows occur in that one application, so the sheaves for all vertices and spectators are realized there, with $K$ acting through $\lambda_{\mathbf a(\alpha)}$ at the vertex $\alpha$. The bounds $b_0,C(g)$ can be fixed before the grid, the combinations and $t$; $t=1/d$ ($d>0$ real) divides bound and weight by $d$. No identification of the functors for different scales or lists is implied.

\subsection{Resolutions over the arc}\label{sec:gxtor}

\sectionopening{In this subsection, we prepare the vanishing of higher $\operatorname{Tor}$ in Section~\ref{sec:gxtorsheaf} by constructing resolutions over the arc.}

The first lift must be tensored with coherent sheaves, including quotients by nonradical ideals, although the coefficient objects need not be finite over the geometric rings. We prove the vanishing of higher Tor against these sheaves directly, in the realization of Section~\ref{sec:gxlaurent} with the original disjoint list, combinations and scale.

Write $P_\Lambda=P\times_k\Spc \Lambda$ and let $\mathcal H$ be its closed subscheme defined by \eqref{eq:gwarc}. For $m\ge1$ put $\mathcal H_m=\mathcal H\times_\Lambda\Spc S_m$, so $\mathcal H_1=P_*$. Set
\[
                         C=A_\Lambda/I_{\mathbf a}.
\]
By extension and quotient of the chart rings, $C$ represents $\mathcal H$ on the full graded charts of Section~\ref{sec:gwbase}. Multiplication by $u$ on $\OO_{\mathcal H}$ is injective: near the special fibre, in local trivializations, $u,B_1-a_1 B_0,\ldots,B_s-a_s B_0$ is regular ($u$ by scalar extension over $k$, the rest modulo $u$ by Section~\ref{sec:ginc}), and interchanging adjacent entries moves $u$ to the last place; away from this fibre $u$ is a unit. No injectivity in low grades of $C$ is claimed.

\subsubsection{The integral model of a coherent sheaf}

\sectionopening{Here we construct an integral model for a coherent sheaf on the support considered in Section~\ref{sec:gxtorsheaf}.}

Let $V$ be coherent with support in $Z_P$, and $V^{\rm gr}$ a finite graded $A$-model: take finite sums of sufficiently negative twists of $H$ surjecting onto $V$ and onto the kernel, the entries lying in $A$ by Section~\ref{sec:gpresentation}; the graded cokernel sheafifies to $V$. Define
\begin{equation}\label{eq:gxlmodel}
              L=\big(C\otimes_A V^{\rm gr}\big)
                         \big/\big(C\otimes_A V^{\rm gr}\big)[u^\infty],
       \qquad W[u^\infty]=\bigcup_{m\ge1}\ker(u^m:W\to W).
\end{equation}
Then $L$ is finite graded with $u$ injective; the torsion stabilizes since $C$ is of finite type over the discrete valuation ring $\Lambda$, hence noetherian. As localization commutes with kernels, quotients and finite tensor presentations and $\deg u=0$, on the projective charts these operations are pullback, removal of $u$-power torsion and, after reduction, the special fibre; the Laurent trivializations identify the degree-zero tensor with the tensor of chart modules. In particular $\operatorname{Supp}\widetilde{L/uL}\subseteq P_*\cap Z_P$.

For the calculation below allow \emph{any} finite graded $C$-module $L$ with injective $u$ and
\[
                    E_0=\widetilde{L/uL}\quad\text{on }P_*,
             \qquad \operatorname{Supp}(j_*E_0)\subseteq Z_P .
\]
Here $j:P_*\hookrightarrow P$. By noetherianity choose a graded free resolution $F_\bullet\to L$ over $C$ with finitely many twists in each term. Its matrices compose to zero over $C$, giving the zero composites in every grade required in the lattice arguments.

\subsubsection{Uniformity for a prescribed finite part of the resolution}

\sectionopening{Here we bound the degrees needed for a finite part of the resolution on the thickenings of Section~\ref{sec:gxpower}.}

On $\mathcal H_m$ let
\[
 \mathcal L_m=\widetilde{L/u^mL},\qquad
 \mathcal N_{r,m}=N_r^0\otimes_{\OO_P}\OO_{\mathcal H_m},\qquad
 \mathcal V_{r,m}=\mathcal N_{r,m}\otimes_{\OO_{\mathcal H_m}}\mathcal L_m .
\]
Here $r=p^e$, tensor products are via the maps to $P$, and, $\mathcal H_m\to P$ being finite, these sheaves are also regarded on $P$ with $S_m$-action.

\begin{lemma}\label{lem:gxtor}
Fix $g_0$ and $b\ge0$. For all sufficiently high $g=g_0+lH$, the augmented complex of sections of
\begin{equation}\label{eq:gxres}
          \mathcal N_{r,m}\otimes_{\OO_{\mathcal H_m}}
                (\widetilde{F_\bullet}|_{\mathcal H_m})(g)
                            \longrightarrow \mathcal V_{r,m}(g)
                                      \longrightarrow0
\end{equation}
is exact at the augmentation and at $F_0,\ldots,F_b$, for all $r,m$. At these twists the section modules through $F_{b+1}$ and at the augmentation are finite free over $S_m$, reduce compatibly to smaller $m$, and the sheaves in those positions have no positive cohomology. The section sequences split through the specified exact positions as sequences of $S_m$-modules.

At each such $g$ their ranks are $O_g(r^a)$, the constant depending on the finite part of the resolution.
\end{lemma}
\begin{proof}
Reduction modulo $u^m$ preserves exactness of the sheaf resolution: $u$ is injective on $\widetilde L$ and on each kernel (a subsheaf of a sum of twists of $\OO_{\mathcal H}$), and for a stalk sequence $0\to A'\to B'\to C'\to0$ with $u$ injective on $C'$, $u^mb\in A'$ implies $b\in A'$, so $A'\cap u^mB'=u^mA'$.

Tensoring with $\mathcal N_{r,m}$ preserves exactness: as $u^m=0$, $\mathcal L_m$ and its reduction modulo $u$ have the same support, where $P$ is smooth and $N_r^0$, hence its pullback, is locally free (proof of Proposition~\ref{prop:gwflat}); off this support the resolution of zero splits on stalks, successively onto the free term of degree zero and the projective kernels. Thus \eqref{eq:gxres} is exact.

Let $\mathcal F_i$ be its term at $F_i$, $\mathcal Z_{-1}=\mathcal V_{r,m}(g)$ and $\mathcal Z_i=\ker(\mathcal F_i\to\mathcal Z_{i-1})$. By Theorem~\ref{thm:gwdeform} for the first quotient and the finitely many twists concerned, above a common threshold $H^d(\mathcal F_i)=0$ for $d>0$, $0\le i\le b+a+3$. For $d>0$ the short sequences give
\[
                     H^d(\mathcal Z_{i-1})\simeq H^{d+1}(\mathcal Z_i).
\]
As there is no cohomology above $a$ (cover by $a+1$ affine coordinate opens), iteration gives $H^d(\mathcal Z_i)=0$ for $d>0$, $-1\le i\le b+1$; in particular $H^0(\mathcal F_i)\to H^0(\mathcal Z_{i-1})$ is onto for $0\le i\le b+1$.

For the resolving terms freeness, bound and compatibility come from Theorem~\ref{thm:gwdeform}. At the augmentation, $\mathcal L_m$ is flat over $S_m$ by lifting a basis modulo $u$ on stalks, as there, since $u$ is injective on $\widetilde L$; so is $\mathcal V_{r,m}$, by local freeness at its support, and its reductions are the sheaves of lower order.

Filtering a finite $S_m$-module $Q$ by copies of $k$, stalkwise flatness, high acyclicity at order one and the cohomology sequence show that $Q\mapsto H^0(\mathcal V_{r,m}(g)\otimes_{S_m}Q)$ is exact; by a finite free presentation it equals $Q\mapsto H^0(\mathcal V_{r,m}(g))\otimes_{S_m}Q$. Hence the section module reduces compatibly, and is free by lifting a basis modulo $u$ through the successive layers.

Finiteness and the rank bound follow from the surjection at $F_0$. Finally the surjection onto the free augmentation term splits, its kernel is projective, so the next surjection splits, and so on. These splittings need no compatibility with the noncentral actions.
\end{proof}

\subsubsection{A lattice for each integral model}

\sectionopening{Here we construct the lattices of Section~\ref{sec:gxlattice} associated with the integral model and its twists.}

The central actions of $A$ and $\Lambda$ on $M_{\mathbf a}$ factor through $C$. Form the graded family
\begin{equation}\label{eq:gxtorbox}
        Y_L=M_{\mathbf a}\otimes_C L,\qquad
        Z_{L,g}(N)=Y_L(g)\boxtimes N.
\end{equation}
Here $M_{\mathbf a}\otimes_C L$ is the graded cokernel of $F_1\to F_0$ with the corresponding sums of twists of $M_{\mathbf a}$ substituted. A map of finite modules lifts to presentations (lift generators, then relations), and two lifts differ by a map into the target relations, so the map on cokernels is well defined; for identities this gives independence of the presentation. These maps commute with $W$ by centrality. The construction is right exact, since a presentation of a quotient adjoins relations to a presentation of the target.

\begin{proposition}\label{prop:gxtorbox}
For each fixed finite part of the augmented resolution, the complex
\begin{equation}\label{eq:gxaug}
    \cdots\longrightarrow M_{\mathbf a}\otimes_C F_1
          \longrightarrow M_{\mathbf a}\otimes_C F_0
          \longrightarrow Y_L\longrightarrow0
\end{equation}
is exact through that part in all sufficiently high grades on any translated $H$-ray. In that range $Y_L$ is exact in $U$. For sufficiently high $g$ the object $Z_{L,g}(N)$ is a lattice. Put
\[
        G_b(E_0)=\operatorname{Tor}^{P_*}_b(\OO_D,E_0),\qquad
        J_g(E_0)=\sum_b(-1)^b w_P\big((ji)_*G_b(E_0)(g)\big).
\]
The weight is
\begin{equation}\label{eq:gxaugweight}
     w(Z_{L,g}(N))=
       t\left(\mathcal W_{E_0,g}(N)+J_g(E_0)
                                \sum_i e(N,w_i)\mu(A_i)\right),
\end{equation}
where $\mathcal W_{E_0,g}$ is given by \eqref{eq:gxordinary}. No earlier sheet on the support of $E_0$ is needed. The threshold can depend on $L$, the resolution and the finite part under consideration, but is common to all levels, objects $U$, nilpotence orders, spectators and allowed changes of coefficients.
\end{proposition}
\begin{proof}
Fix $n,U$ and $m$ with $u^m1_U=0$. Apply \eqref{eq:gwtensored} for the first quotient to the finitely many shifts of free terms in the prescribed range plus one incoming term. The scalar section maps of Lemma~\ref{lem:gxtor} are the presentation matrices on these terms: lift each entry to $A_\Lambda$ and use the central actions of $A$ and $S_m$ on the sections of $N_r^0\otimes\OO_{\mathcal H_m}$, on which $I_{\mathbf a}$ acts by zero. The comparison with \eqref{eq:gwtensored} respects the matrices, being induced by the same section maps before the first quotient.

The $S_m$-splittings of Lemma~\ref{lem:gxtor} remain splittings after $\otimes_{S_m}T_r(U)$ (finite free modules, images of idempotents), and the families stay bounded by the rank estimate and $\ell(T_r(U))=r^{-a}\ell(U)$. Applying the exact brackets, the last cokernel is
\begin{equation}\label{eq:gxaugsections}
                 Y_{L,n}(U)_g
                   = \big[H^0(P,\mathcal V_{r,m}(g))
                                      \otimes_{S_m}T_r(U)\big],
\end{equation}
and \eqref{eq:gxaug} is exact in the desired range. For a short exact sequence of objects $U$ at level $n$ take a common $m$; freeness of the section modules at the augmentation gives exactness in $U$, compatibly with reduction to smaller $m$. Composites vanish in every grade as the matrices compose to zero in $C$.

For thin $U$ on the high ray, the right side of \eqref{eq:gxaugsections} is the section calculation \eqref{eq:gwecomp} on $j_*E_0$, also for the sheaf and its operators. Indeed $L/uL$ has the finite graded $A$-presentation obtained by reducing that over $C$ and adding the equations $B_1,\ldots,B_s$ on the generators; by right exactness the thin evaluation of $Y_L$ is the cokernel of this matrix on twists of $R^0(U)$, as $M_{\mathbf a}$ there is the quotient of $R^0(U)$ by the same parameters. Sheafifying gives
\begin{equation}\label{eq:gxtorthin}
                    \mathcal R^0(U)\otimes_{\OO_P}j_*E_0
\end{equation}
with the action on the first factor. In each high grade the comparison to sections uses the same generators, hence agrees with \eqref{eq:gxaugsections}; these grades are good by Section~\ref{sec:gwtests} (alternatively, use finitely many further free steps of the $A$-presentation). By the finite presentation and deleted complexes there, the comparisons survive exact $k$-linear coefficient changes on the thin category.

We verify the two terms of \eqref{eq:gdfinal}, with a scale $\rho$ on the thin evaluation. At each prescribed twist $g+lH$, \eqref{eq:gwlimit} for the full colour gives the first length
\[
                       \rho\ell(U) w_P\big((j_*E_0)(g+lH)\big).
\]
This holds even if $E_0$ meets several pieces, by \eqref{eq:gwecomp}, vanishing of positive cohomology and the definition of $w_P$ in Section~\ref{sec:gweuler}; with the spectator multiplicities it gives the ordinary term.

For the second term tensor the bounded locally free resolution of $i_*\OO_D$ on $P_*$ (Section~\ref{sec:gwtor}) with $E_0$. All terms and subquotients are supported in $P_*\cap Z_P$, where $\otimes\mathcal R^0(U)|_{P_*}$ is exact by Proposition~\ref{prop:gwhigh}; in homological degree $b$ we obtain, on $P$, $\mathcal R^0(U)\otimes(ji)_*G_b(E_0)$.

The algebra acts on the first factor and the detector on $D$ uses its fixed sheet, as in Theorem~\ref{thm:gwdtor}; the action of $A_i$ on the cohomologies is Boolean by Theorem~\ref{thm:gwcolouraction}, with alternating rank in degree $b$
\[
                  \rho\ell(U)\mu(A_i) w_P((ji)_*G_b(E_0)(g)).
\]
The passage to $\chi_{A_i}$ in \eqref{eq:gdthin} applies: the page given by tensor homology followed by covering cohomology has finite lengths by \eqref{eq:gwecomp} and carries these Boolean actions, both degrees are bounded, and later pages are invariant subquotients. Additivity \eqref{eq:gwtype} cancels boundaries in adjacent degrees, so $\chi_{A_i}$ is the sum of the displayed contributions with signs $(-1)^b$, also after the change of coefficients. By \eqref{eq:gdfinal} the regular thin product has the required weight.

Finally $B_\nu=a_\nu B_0$ on $Y_L$ in all grades gives nilpotence, exactness in $U$ on the high ray gives the condition of Definition~\ref{def:gxlattice}, and Lemma~\ref{lem:gxthin} completes the proof.
\end{proof}

\subsection{Exact tensoring on the prescribed support}\label{sec:gxtorsheaf}

\sectionopening{In this subsection, we prove that tensoring the lift of Section~\ref{sec:gxfirst} with coherent sheaves supported on $Z_P$ is exact.}

The sheaf $\mathcal E_{\mathbf a}(N)$ also defines a sheaf $\mathscr E$ on $\mathcal H$: on an affine trivialization chart let $\Lambda$ act through $\mathscr K$; this commutes with the chart ring and agrees on $k$, so by \eqref{eq:gxarcrel} the module is a module over the inverse image of the chart in $\mathcal H$. As in the proof of \eqref{eq:gxgen} this defines $\mathscr E$, whose sections on these affine inverse images are the original modules; likewise for the graded description via $C$.

\begin{proposition}\label{prop:gxtorsheaf}
For $L$ as in Proposition~\ref{prop:gxtorbox},
\begin{equation}\label{eq:gxtorvanish}
                    \operatorname{Tor}^{\mathcal H}_b
                         (\mathscr E,\widetilde L)=0\qquad(b>0).
\end{equation}
The sheaf $\mathscr E\otimes\widetilde L$ has no positive cohomology in high twists on each translated $H$-ray. Its sections there are naturally the realizations of $Z_{L,g}(N)$, and have length \eqref{eq:gxaugweight}. In every twist its cohomology is realized in $\mathcal S(T)$, functorially in $L,N$.
\end{proposition}
\begin{proof}
Take a finite part of \eqref{eq:gxaug}, twisted by $g$ with $N$ attached, with $g$ so high that all its terms are lattices (Propositions~\ref{prop:gxboxes} and~\ref{prop:gxtorbox}). It is exact at the prescribed places throughout $\Delta$, since grade $lh$ is grade $g+lH$ of \eqref{eq:gxaug} with multiplicity $\dim_k N_l$. Starting from the rightmost surjection, take kernels as graded families and factor each preceding arrow through them (onto, on the ray, by exactness), through the required finite portion. The kernels are nilpotent as subobjects, hence lattices in succession by Lemma~\ref{lem:gxthin}, and the short exactness conclusion of Theorem~\ref{thm:gxlaurent} preserves exactness at the specified places. The leftmost incoming map need only be onto the relevant kernel on the ray.

After realization the free terms are the matching grades of $E_{\mathbf a}(N)\otimes_C F_\bullet$ by Proposition~\ref{prop:gxsat}, with $C$ acting via the central $A$-action and $\Lambda\to\mathscr K$: a matrix entry over $C$ is a finite sum of homogeneous elements of $A$ times coefficients in $\Lambda$, the former acting by the maps of \eqref{eq:gxraw}, the latter compatibly by \eqref{eq:gxlaurent}. This compares the differentials and, the last cokernel being preserved, identifies the augmentation term with the corresponding grade of $E_{\mathbf a}(N)\otimes_C L$. The identification is natural in $L$ (lift finite lists of presentations and cancel the epimorphisms onto cokernels), including central multiplications, with a common threshold for each finite list of comparisons.

If $y/x_i^n$ is a cycle in positive homological degree of the localization at a covering coordinate $x_i$, then $x_i^t dy=0$ for some $t\ge0$, and for larger $t$ exactness gives $x_i^ty=dz$, so $y/x_i^n=d(z/x_i^{n+t})$. On the full graded charts there are local homogeneous units in the basis degrees (Section~\ref{sec:gwbase}), also after extension and imposing the equations, so the localized resolution is locally free. This proves \eqref{eq:gxtorvanish} in each positive degree, with no threshold for the whole infinite resolution; degree zero gives the indicated sheaf.

It remains to compare these high tensor grades with sections. By \eqref{eq:gxtorthin} and the presentation calculation there, high grades of $Y_L$ are good on thin evaluations. In the full cochain complex \eqref{eq:gxterms} with $Z_{L,g+jmH}$ for $X_{\mathbf a,g+jmH}$, the thin complex in each prescribed grade $lh$ is exact by local contraction and goodness, with the usual spectator multiplicities. Each term is exact in $U$ in this range by Proposition~\ref{prop:gxtorbox}, so by the filtration of $U$ the complexes are exact for all $U$, and the initial exactness assertion with zero appended gives exactness after realization. The augmentation identifications hold for these central multiplications throughout the high ray, since a fixed presentation and its twists use one finite list of degree shifts.

The directed limit over $m$ of these complexes on the tensor grades proves goodness on the high ray; the cover may be taken on $\mathcal H$, the inverse images being affine with the same modules. In any other twist the deleted complex of Proposition~\ref{prop:gxsat} computes all cohomology from high terms, and naturality follows with a common power on finite diagrams.
\end{proof}

\subsubsection{Returning to the original and generic schemes}

\sectionopening{Here we transfer the calculation over the arc to $P$ and to the generic fibre of Section~\ref{sec:gxgeneric}.}

\begin{theorem}\label{thm:gxtorsupport}
Suppose the entries of $\mathbf a$ are algebraically independent. For any coherent $V$ with support in $Z_P$ and every $b>0$ one has
\begin{equation}\label{eq:gxtororiginal}
              \operatorname{Tor}^{P}_b(\mathcal E_{\mathbf a}(N),V)=0 .
\end{equation}
For $L$ as in \eqref{eq:gxlmodel}, the cohomology of $\mathcal E_{\mathbf a}(N)\otimes V$ in each twist agrees with that of $\mathscr E\otimes\widetilde L$. The assertions about vanishing of positive Tor and realization of cohomology hold on $P_K$ with $\mathcal E_{\mathbf a,K}(N)$ for every coherent sheaf supported on the inverse image of $Z_P$.
\end{theorem}
\begin{proof}
On $\mathcal H$, $B_0$ generates the parameter line, the other $B_\nu$ being multiples of it. By \eqref{eq:gxarcrel}, multiplication by $B_0$ on $\mathcal E_{\mathbf a}(N)$ is an isomorphism onto its twist: where $B_\nu$ generates so does its action, and $B_\nu=\bar a_\nu B_0$ with $\bar a_\nu\ne0$ for $\nu>0$. Also $u$ acts invertibly on $\mathscr E$. With $P^0=\{B_0\ne0\}\subset P$,
\begin{equation}\label{eq:gxtoropen}
        \mathcal H[1/u]=
          P^0\times_{\Spc k[t_1,\ldots,t_s]}
                              \Spc \mathscr K
                     =P_K\times_{\Spc K}\Spc \mathscr K,
\end{equation}
using the ratios for the first map and $\lambda_{\mathbf a}$ for the second. Since $k[t_1,\ldots,t_s]\to\mathscr K$ is a localization followed by a field extension (free by a basis), it is flat, hence so is its base change; in particular $\mathcal H[1/u]\to P$ is flat.

For a trivialization chart $\Spc R$ of $P$ with inverse image $\Spc R'$ in $\mathcal H[1/u]$, the module $M$ of sections is an $R'$-module ($u$ being invertible, with the chart action defining $\mathscr E$), and the model \eqref{eq:gxlmodel} localizes to $R'\otimes_R V_R$, with $V_R$ the sections of $V$ on the chart. A free resolution of $V_R$ over $R$ gives by flatness a free resolution of $R'\otimes_RV_R$; tensored with $M$ it computes $\operatorname{Tor}^R_b(M,V_R)$. The localized resolution of $\widetilde L$ computes the same groups: locally lift the identity through the augmentations and successive cycles through the differentials on free bases; two lifts of one map are homotopic (lift the difference degree by degree), so the comparisons are mutually inverse on tensor homology, also after a trivializing refinement of the chart.

Positive homology vanishes by Proposition~\ref{prop:gxtorsheaf}, proving \eqref{eq:gxtororiginal}. In degree zero the identities on sections are the canonical associativity and localization isomorphisms ($M\otimes\widetilde L$ is unchanged by inverting $u$, which is invertible on $M$); they commute with restriction, and the affine complexes give the cohomology assertion.

Now let $V_K$ be coherent on $P_K$. As $P_K$ is projective and $H$ very ample, $V_K$ has a presentation by finite sums of twists of $H$ whose entries, for sufficiently negative relations, are homogeneous polynomials over $K$ in the projective coordinates (high vanishing for the projective ideal, Section~\ref{sec:gwtwist}). After homogenization each coefficient in $K$ is a ratio of homogeneous polynomials of equal degree in the $B_\nu$, whose denominator is a unit (with its degree shift) on the fibre. Clearing denominators column by column, adjusting the source twists, extends the presentation to $P$, with cokernel $V'$ restricting to $V_K$.

Let $\mathcal I$ be the ideal of $Z_P$. On each member of a finite affine cover its pullback is $(f_1,\ldots,f_h)$, $h\ge1$; as $(V_K)_{f_i}=0$, finite generation gives $n\ge1$ with $f_i^nV_K=0$ for all $i$, so the pulled-back ideal to the power $h(n-1)+1$ kills $V_K$ there (each monomial of that degree contains some $f_i^n$). With $l$ the maximum over the cover, replace $V'$ by $V'/\mathcal I^lV'$: it still restricts to $V_K$ and is supported in $Z_P$. Since $P_K\to P$ is flat (as in \eqref{eq:gxtoropen}), the resolution comparison on charts with the module of \eqref{eq:gxgen} gives the generic Tor vanishing and the equality of tensor cohomologies.
\end{proof}

Thus on either scheme tensoring is exact on short exact sequences of coherent sheaves with the stated support ($\operatorname{Tor}_1$ of the quotient vanishes). Neither flatness of the first lift nor a bound on the order of a neighbourhood is needed.

\subsection{Transport of the earlier projections}\label{sec:gxearly}

\sectionopening{In this subsection, we extend the earlier projections to the tensor products constructed in Section~\ref{sec:gxtorsheaf}.}

In Section~\ref{sec:gxtor}, $V$ could meet several pieces of $Z_P$; now $V$ is supported on a specified piece with an earlier sheet, and the detector sheet on $D$ is fixed. Write
\[
                      \mathcal E=\mathcal E_{\mathbf a}(N)
\]
with the entries of the arc algebraically independent. We construct Boolean operators on $\mathcal E\otimes V$ and compute their ranks in high grades; \emph{earlier} refers to the order of the two sheets in \eqref{eq:gwmove}.

\subsubsection{Annihilators and presentations}

\sectionopening{Here we choose an annihilator and a presentation compatible with the integral model of Section~\ref{sec:gxtor}.}

Choose a graded model $V^{\rm gr}$ as before and a homogeneous ideal $J$ with $JV^{\rm gr}=0$ and projective vanishing set in the piece: a power of the ideal of the piece (Section~\ref{sec:gwlocal}) kills $V$ on the opens by the finite support argument in Theorem~\ref{thm:gxtorsupport}, and quotienting $V^{\rm gr}$ by that power times $V^{\rm gr}$ does not change its sheaf. A common power serves a finite diagram of graded modules and maps on one piece.

Define $L$ by \eqref{eq:gxlmodel}; then $I_{\mathbf a,J}L=0$, as $J$ and $I_{\mathbf a}$ kill $L$ and $u$ is injective on $L$. With $N_{\mathbf a,J}$ of \eqref{eq:gwtestfamily} as a graded family at all levels, set
\begin{equation}\label{eq:gxcolY}
             Y'_L=N_{\mathbf a,J}\otimes_C L,\qquad
             Y'_{L,C'}=(p_{C'}\otimes 1)Y'_L
\end{equation}
for each colour $C'$ on the earlier sheet, the tensor being by finite presentation as in Section~\ref{sec:gxtor}. Since $p_{C'}$ commutes with the central maps it acts on the cokernel, so the Boolean laws hold on $Y'_L$ in all grades, with the images \eqref{eq:gxcolY} split by inclusion and projection; all these maps respect $W$.

The natural arrow $Y_L\to Y'_L$ is an isomorphism in high grades on each translated ray. Indeed
\[
           M_{\mathbf a}/I_{\mathbf a,J} M_{\mathbf a}
                                    \longrightarrow N_{\mathbf a,J}
\]
is an isomorphism there by the comparison with $R^0/I_{\mathbf a,J}R^0$ in Proposition~\ref{prop:gwtestfamily}, applied at the finitely many shifts in $F_1,F_0$; pass to cokernels, using
\[
                 M_{\mathbf a}\otimes_C L
                   \simeq (M_{\mathbf a}/I_{\mathbf a,J}M_{\mathbf a})
                                                           \otimes_C L.
\]
This holds since $I_{\mathbf a,J}$ acts by zero on the left, its action being realized on $L$; equivalently, adding these relations on each generator does not change the cokernel. No comparison in every raw grade is needed.

\subsubsection{The projected weight}

\sectionopening{Here we compute the contribution of each relative translation to the projected weight of Section~\ref{sec:gxlattice}.}

For $E_0=\widetilde{L/uL}$ partition $\operatorname{Supp}E_0\cap D$ by the relative move $\gamma$ of \eqref{eq:gwmove}, let $G_{b,\gamma}(E_0)$ be the corresponding parts of $G_b(E_0)$ (Proposition~\ref{prop:gxtorbox}), and define
\[
            J_{g,\gamma}(E_0)=
                  \sum_b(-1)^b w_P\big((ji)_*G_{b,\gamma}(E_0)(g)\big).
\]

\begin{proposition}\label{prop:gxcol}
For all sufficiently high $g$ on the translated ray, $Y'_L(g)\boxtimes N$ and $Y'_{L,C'}(g)\boxtimes N$ are lattices. The second has weight
\begin{equation}\label{eq:gxcolhigh}
 \begin{split}
             &t\mu(C')\mathcal W_{E_0,g}(N)\\
             &\quad +t\sum_\gamma J_{g,\gamma}(E_0)
                                        \sum_i e(N,w_i)\mu(A_i\cap\gamma C').
 \end{split}
\end{equation}
The threshold may depend on the arc, sheaf and presentation. It is independent of $C'$ and $N$.
\end{proposition}
\begin{proof}
Parameter actions are nilpotent on all evaluations by \eqref{eq:gwarc}, and for high $g$ the comparison from $Y_L(g)$ is invertible in every degree $lH$, $l\ge0$; so Lemma~\ref{lem:gxthin} applied to its product with $N$ gives the unprojected assertion. The earlier images are summands of these exact functors, hence exact, since complexes on a short exact sequence of objects $U$ split along the idempotent and its complement.

For the projection on the thin comparison \eqref{eq:gxtorthin}: each homogeneous generator of $L$ reduces to a map from a twist of $\OO_{V(J)}$ to $j_*E_0$; on a thin object $U$ take the induced map on sections after tensoring with $\mathcal R^0(U)$, starting from the appropriate shift of $R_J$. These maps kill the reductions of $I_{\mathbf a,J}$, and their sum kills the relations of the presentation, as the generator maps do. This gives a map from the thin evaluation of $Y'_L$ to the sections of \eqref{eq:gxtorthin} whose composite with $Y_L\to Y'_L$ is the high section comparison (by construction on generators), so it is an isomorphism in high grades. The generator maps commute with the earlier projections by Theorem~\ref{thm:gwcolouraction} on the common sheet, hence so do the factored maps. They are defined on full graded modules and commute with central forms, so localization gives the sheaf identification compatibly with the covering maps.

Hence the thin projected object is good in the same range (split summand of the augmented covering complexes), with section length \eqref{eq:gwlimit} for colour $C'$ on $j_*E_0$. For the detector term use the resolution in the proof of Proposition~\ref{prop:gxtorbox}; after tensoring with $E_0$, all terms, kernels, images and homologies are supported on the piece. By Theorem~\ref{thm:gwcolouraction} and exactness of $\otimes\mathcal R^0(U)|_{P_*}$ there, the earlier projection acts on the tensor homologies through these coherent tensor products; on the $\gamma$ part it is the detector projection for $\gamma C'$, and its product with the detector for $A_i$ is the projection for $A_i\cap\gamma C'$.

Taking the cohomological alternating rank and then the tensor signs gives the marked term of \eqref{eq:gxcolhigh}, as in \eqref{eq:gwdtwo}. The passage to $\chi_{A_i}$ is the bounded filtration calculation proved in Proposition~\ref{prop:gxtorbox}.

The comparisons survive exact coefficient changes of scale $\rho$ on thin objects (same finite generator maps, cokernels, images and deleted complexes as for \eqref{eq:gxtorthin}), so the two contributions in \eqref{eq:gdfinal} give $\rho\ell(U)$ times \eqref{eq:gxcolhigh}, and Lemma~\ref{lem:gxthin} concludes.
\end{proof}

\subsubsection{The operators after lifting}

\sectionopening{Here we construct the projections on $\mathcal E\otimes V$ whose ranks enter the formula of Section~\ref{sec:gxspecial}.}

\begin{theorem}\label{thm:gxtransport}
For each earlier colour $C'$ there is a projection
\[
                 K_{C'}:\mathcal E\otimes V\longrightarrow\mathcal E\otimes V
\]
commuting with the right coefficient action. These projections satisfy the Boolean laws and are natural in spectator maps and in maps of sheaves with the same sheet. On each part of the support of the image of a sheaf map $f$ where the target sheet is the $\gamma$-translate of the source sheet, the induced arrow satisfies
\begin{equation}\label{eq:gxtransport}
                   (1\otimes f)K_{C'}=K_{\gamma C'}(1\otimes f),
\end{equation}
with the factorization through that part understood. In all twists the induced maps on cohomology are maps in the column realization. At high twists $g$ the rank on sections is \eqref{eq:gxcolhigh}.
\end{theorem}
\begin{proof}
Fix $V^{\rm gr},J$ for now, and $g$ in the ranges of Proposition~\ref{prop:gxcol} and of the high identification of Proposition~\ref{prop:gxtorsheaf}. Twisted and with $N$ attached, $Y_L\to Y'_L$ is a ray isomorphism of lattices, so its image under $\Phi$ is an isomorphism (short exactness assertion with zero appended). By Theorem~\ref{thm:gxtorsupport} the idempotent on the realization of $Y'_L(g)\boxtimes N$ thus induces one on the sections of $\mathcal E\otimes V$ in this twist.

This is the projection on the cokernel of the ordinary tensor presentation. Before realization the last three terms are obtained from
\[
      N_{\mathbf a,J}\otimes_C F_1
          \longrightarrow N_{\mathbf a,J}\otimes_C F_0
          \longrightarrow Y'_L\longrightarrow0
\]
by high twisting and $\boxtimes N$. The free terms are sums of lattices by Proposition~\ref{prop:gxboxes} with the full colour; the complex is exact in the last two positions in every grade by definition of the cokernel (spectator pieces give finite copies); all three terms are lattices, so the two kernel calculations after Lemma~\ref{lem:gxthin} preserve the cokernel under realization. The matrices commute with $p_{C'}$ on every free summand, and the induced operator on the cokernel agrees, after precomposition with the epimorphism, with the operator constructed above; so they coincide. Its split image is the realization of $Y'_{L,C'}(g)\boxtimes N$, giving \eqref{eq:gxcolhigh} by \eqref{eq:gxsplit}.

The projections on high sections commute with homogeneous multiplications between these twists, as the unprojected comparisons, tensor maps and projections before realization do. Define $K_{C'}$ by localization, $K_{C'}(y/x_i^n)=K_{C'}(y)/x_i^n$ for $y$ of high degree: by this commutation the result is independent of the representative (pass to a common denominator) and compatible on intersections, giving a sheaf operator that restricts to the given one on high sections. The Boolean laws and naturality for spectator maps pass from high sections to the sheaf. On every cohomology group in every twist its action is computed by a deleted complex of high twists, hence realized, compatibly with exact coefficient changes retaining the scalar actions.

\proofstep{Choices of annihilator}
If $J\subset J'$ both annihilate the model, $N_{\mathbf a,J}\to N_{\mathbf a,J'}$ commutes with the projections for a common sheet by \eqref{eq:gwtestfamily}; after $\otimes_CL$ it is compatible with the two maps from $Y_L$, both isomorphisms in high grades, so both give the same projection on the sheaf. Incomparable choices compare via their sum. A constant change $\gamma$ of sheet on the common support replaces $C'$ by $\gamma C'$ (Theorem~\ref{thm:gwcolouraction}). For a sheaf with smaller support one may quotient its model by a power of the ideal of that support; this change of model is justified next.

\proofstep{Maps and changes of model}
For a graded map between modules on one piece choose a common annihilating ideal (for instance a product of annihilating ideals with vanishing sets on the piece). The map descends through \eqref{eq:gxlmodel}, preserving $u$-power torsion, and its maps on \eqref{eq:gxcolY} commute with the projections via the common first factor; hence so do the realized maps.

The comparison of Proposition~\ref{prop:gxtorsheaf} is natural on high grades. Its localization on the original scheme is the given sheaf tensor map, by the canonical identifications of Theorem~\ref{thm:gxtorsupport}.

Given a sheaf map and models of source and target, we construct a third model of the source mapping to both, inducing the identity and the given map. Cover the source by finitely many sufficiently negative twists of $H$ and lift the two composites to the free covers of the two presentations (high vanishing for the kernels, Section~\ref{sec:gwtests}). Then cover the kernel of the new cover by sufficiently negative twists so that the induced maps to the old relations lift to the old free relation terms; the obstructions are again first cohomology of fixed coherent kernels after high twists. For twists negative enough the entries of these four matrices lie in $A$ (high comparison on a fixed translated ray). Since $A$ embeds in the sections in each degree, commutation as sheaf maps gives equality of the lifted composites as graded matrices, so the new cokernel maps to both models. Quotienting it by a common annihilating ideal of those models supported in the piece does not change its sheaf, its map to the source inducing the identity. The graded result above applies to both comparisons; the identity comparison gives independence of the model, including the quotients used above.

\proofstep{Different pieces}
Factor a map between pieces through its coherent image, using the source sheet for the surjection onto it and the target sheet for its inclusion, so each factor has same-sheet naturality. By Section~\ref{sec:gwtor} the image is the direct sum of its parts on the finitely many clopen subsets of its support with constant relative move; on each, the two sheets compare on a common thickening by the preceding choice of annihilator and model, giving the shift by $\gamma$. By Theorem~\ref{thm:gxtorsupport} the tensor of the image is the image of the tensor map, and composition proves \eqref{eq:gxtransport}, with the specified decomposition when several moves occur.
\end{proof}

\subsection{The class of a projected lift}\label{sec:gxspecial}

\sectionopening{In this subsection, we compute the class of the lift of Section~\ref{sec:gxearly} after removing the $u$-power torsion.}

The sheaf $E_0$ in \eqref{eq:gxcolhigh} involves removal of $u$-power torsion before reduction, which the class computation must account for. Classes are coherent classes on the stated support modulo short exact sequences, and $D\xrightarrow{i}P_*\xrightarrow{j}P$.

\begin{lemma}\label{lem:gxspecial}
For a coherent $V$ supported in $Z_P$ let $L$ be given by \eqref{eq:gxlmodel} for a tuple $\mathbf a$ algebraically independent over $k$, and $E_0=\widetilde{L/uL}$. Then
\begin{align}
     [E_0]
       &=\sum_b(-1)^b[\operatorname{Tor}^P_b(\OO_{P_*},V)],
                                                   \label{eq:gxspecbase}\\
     \sum_b(-1)^b[\operatorname{Tor}^{P_*}_b(\OO_D,E_0)_\gamma]
       &=\sum_b(-1)^b[\operatorname{Tor}^P_b(\OO_D,V)_\gamma].
                                                   \label{eq:gxspecdet}
\end{align}
Classes in \eqref{eq:gxspecbase} are on $P_*\cap\operatorname{Supp}V$, those in \eqref{eq:gxspecdet} on the clopen part of $D\cap\operatorname{Supp}V$ indexed by $\gamma$ when an earlier sheet is specified (otherwise on all of $D\cap\operatorname{Supp}V$, omitting $\gamma$). Both hold after any common line twist.
\end{lemma}
\begin{proof}
Sheafify a (possibly infinite) graded free resolution of $V^{\rm gr}$ over $A$ by finite-rank terms and pull it back to $\mathcal H$, obtaining $R_\bullet$ ($b\ge0$) with $u$ injective on each term (Section~\ref{sec:gxtor}). Then $H_b(R_\bullet)=0$ for $b>s$. Near the special fibre, pull the resolution to $P_\Lambda$ (exact, by extension over $k$); there the equations of $\mathcal H$ form a regular sequence (move $u$ to the end as in Section~\ref{sec:gxtor}), and the double complex of the extended resolution with their Koszul resolution computes, in the two orders, $H_\bullet(R_\bullet)$ and the homology of the length-$s$ Koszul complex with coefficients in the extended sheaf. Away from the special fibre $\mathcal H\to P$ is flat by \eqref{eq:gxtoropen}, so each coherent $H_b(R_\bullet)$, $b>0$, is killed by a power of $u$ (check on a finite affine cover). The sheaf $H_0(R_\bullet)$ is the pullback of $V$, and all $H_b(R_\bullet)$ are supported over $\operatorname{Supp}V$, off which the resolution splits locally.

For a coherent sheaf $A'$ on $\mathcal H$ supported over $\operatorname{Supp}V$, write
\[
                  \partial_u(A')=[A'/uA']-[A'[u]],\qquad
                     A'[u]=\ker(u:A'\to A').
\]
Both terms are classes on the special support of the lemma. The map $\partial_u$ is additive (snake lemma for $u$ on a short exact sequence) and vanishes on sheaves killed by $u$, hence, filtering by the images of the powers of $u$, on sheaves killed by a power of $u$. The homology sequence of $0\to R_\bullet\xrightarrow{u}R_\bullet\to R_\bullet/uR_\bullet\to0$ gives
\[
    0\to H_b(R_\bullet)/uH_b(R_\bullet)
     \to H_b(R_\bullet/uR_\bullet)
     \to H_{b-1}(R_\bullet)[u]\to0 .
\]
Here $H_{-1}=0$, so
\[
   \sum_b(-1)^b[H_b(R_\bullet/uR_\bullet)]
     =\sum_b(-1)^b\partial_u(H_b(R_\bullet))=\partial_u(H_0(R_\bullet)).
\]
Removing $u$-power torsion from $H_0(R_\bullet)$ does not change $\partial_u$ and leaves $\widetilde L$, with $u$ injective and reduction $E_0$; so $\partial_u(H_0(R_\bullet))=[E_0]$. On the other hand $R_\bullet/uR_\bullet$ is the resolution restricted to $P_*$, with homology the Tor terms of \eqref{eq:gxspecbase}. The sums are finite by the bound above and regularity of the $s$ equations on $P$; this proves \eqref{eq:gxspecbase} without assigning classes on the smaller support to the free terms.

Tensor $R_\bullet/uR_\bullet$ over $P_*$ with the bounded locally free resolution of $i_*\OO_D$ (Section~\ref{sec:gwtor}). Homology in the detector direction first leaves the resolution restricted to $D$, the terms of $R_\bullet/uR_\bullet$ being locally free; in the other order we reach the page
\[
       \operatorname{Tor}^{P_*}_l
                  \big(\OO_D,\operatorname{Tor}^P_b(\OO_{P_*},V)\big).
\]
The double complex lies in the first quadrant with finite diagonals; this page has finitely many nonzero terms, supported in $D\cap\operatorname{Supp}V$, and in later pages boundaries cancel with opposite total signs, the final filtrations giving the alternating class of the total homology. These are classes on $D$: the page, its subquotients and the homologies of the restricted complex (reached by the augmentation of the double complex on $P_*$ in the detector direction) are killed by the ideal of $D$, so the filtrations are on $D$ and the maps are $\OO_D$-linear. Alternating Tor restriction to $D$ is additive by its bounded homology sequence; applying it to \eqref{eq:gxspecbase} and using the exact clopen decomposition gives \eqref{eq:gxspecdet}. Line twists commute with everything by local freeness.
\end{proof}

\subsubsection{The formula at every twist}

\sectionopening{Here we express the projected Euler characteristic of Section~\ref{sec:gxearly} in terms of alternating $\operatorname{Tor}$ classes.}

For a supported coherent sheaf $V$ on a piece with the specified sheet put
\begin{align}
 A_l(V)&=\sum_b(-1)^b
       w_P\!\left(\big(j_*\operatorname{Tor}^P_b(\OO_{P_*},V)\big)(lH)\right),
                                                \label{eq:gxal}\\
 I_\gamma(V)&=\sum_b(-1)^b
       w_P\!\left((ji)_*\operatorname{Tor}^{P}_b(\OO_D,V)_\gamma\right),
                                                \label{eq:gximove}\\
 S(N,V)&=\sum_{l=0}^{b_0} Z_l(\dim_k N_l)\,A_l(V).
                                                \label{eq:gxstd}
\end{align}
The sums are finite by Lemma~\ref{lem:gxspecial} (with finitely many moves); the clopen parts of $D\cap\operatorname{Supp}V$ are determined by the two sheets, and $S(N,V)$ does not depend on the sheets.

Define the projected class by the alternating rank on the \emph{actual} cohomology,
\begin{equation}\label{eq:gxcls}
       c_{\mathbf a}(N,V,C')=\sum_{j=0}^{a}(-1)^j
                 r\big(K_{C'}\mid H^j(P,\mathcal E_{\mathbf a}(N)\otimes V)\big).
\end{equation}
The ranks are defined by Theorems~\ref{thm:gxtorsupport} and~\ref{thm:gxtransport}, and $H^j=0$ for $j>a$ by the affine cover with $a+1$ opens.

\begin{theorem}\label{thm:gxclass}
With the choices above and $\mathbf a$ algebraically independent over $k$,
\begin{equation}\label{eq:gxclass}
  c_{\mathbf a}(N,V,C')=
   t\left(\mu(C')S(N,V)
         +\sum_i e(N,w_i)\sum_\gamma I_\gamma(V)
                                         \mu(A_i\cap\gamma C')\right).
\end{equation}
In particular it applies to every $V(g)$. The same formula without a designated earlier sheet holds for the unprojected class of any coherent $V$ supported in $Z_P$, with $\mu(C')=1$ and the marked sum replaced by
\[
       \left(\sum_i e(N,w_i)\mu(A_i)\right)
          \sum_b(-1)^b w_P\!\left((ji)_*\operatorname{Tor}^{P}_b(\OO_D,V)\right).
\]
In both formulas the right side is independent of the arc, with the same scale $t$ on both terms.
\end{theorem}
\begin{proof}
First let $g$ be high on a translated $H$-ray. Then the tensor has no positive cohomology (Proposition~\ref{prop:gxtorsheaf}, Theorem~\ref{thm:gxtorsupport}), and its projected section rank is \eqref{eq:gxcolhigh}. Applying to Lemma~\ref{lem:gxspecial} the additive operations of direct image, twisting and $w_P$ (Section~\ref{sec:gweuler}), the first identity gives
\[
                   w_P((j_*E_0)(g+lH))=A_l(V(g))
\]
and the second gives $J_{g,\gamma}(E_0)=I_\gamma(V(g))$. Substitution proves \eqref{eq:gxclass} there. The unprojected argument uses \eqref{eq:gxaugweight} with the same identities and no partition.

Both sides are additive on short exact sequences on the piece. On the right this follows from the finite Tor sequences and the partition by moves (taken on the support of the middle term and restricted). On the left, tensoring is exact (Theorem~\ref{thm:gxtorsupport}) and intertwines the projections (Theorem~\ref{thm:gxtransport}); the images of the commuting projections form exact sequences, being direct summands, and the finite cohomology sequence of the image sheaves computes the projected groups, with connecting maps (lift a cycle in the affine complexes and apply the differential) commuting with the coefficient ring, in the full exact column category. Thus alternating lengths add. Without projections the same argument gives additivity on the whole supported category.

For arbitrary $g$ choose $m$ with $g+lmH$ high for $1\le l\le a+1$. The full cochain Koszul complex of the $m$th powers of the $a+1$ coordinates on $V(g)$ is locally contractible, with terms and images on the prescribed support, so either additive function $f$ satisfies
\begin{equation}\label{eq:gxclasscont}
                  f(V(g))=\sum_{l=1}^{a+1}(-1)^{l-1}\binom{a+1}{l}
                                                   f(V(g+lmH)).
\end{equation}
The right sides for the two functions agree, proving the theorem in every twist.
\end{proof}

\subsubsection{Twists, dimension and individual ranks}

\sectionopening{Here we use the dimension of the intersection with $D$ to bound the individual ranks considered in Section~\ref{sec:gxfinite}.}

If $\dim\operatorname{Supp}V\le d_V$ near $D$, then in \eqref{eq:gximove} the alternating Tor class on each part lies in the dimension filtration $\mathcal F_{d_V+d_D-a}$ of the class group of $D$. Indeed the proof of Proposition~\ref{prop:gwtor} works on the smooth $a$-dimensional neighbourhood of $D$ in $P$: there $D$ is cut out by the regular parameter equations followed by the regular immersion into the special fibre, whose concatenation is regular (by definition in the successive quotients), giving a finite local Tor bound; and where the dimension bound holds, finite free comparisons and Frobenius pullback give the commutation of alternating restriction with Frobenius as in Proposition~\ref{prop:gwtor}. The Frobenius factor is $p^{a-b}$ in dimension $b$ on the source and $p^{d_D-l}$ in dimension $l$ on $D$, so the product of the source annihilators for $0\le b\le d_V$ is invertible on each target filtration quotient with $l>d_V+d_D-a$; descend through those quotients.

In particular $I_\gamma(V(g))=0$ when $d_V<a-d_D$. At $d_V=a-d_D$ it equals
\[
                 \sum_b(-1)^b\chi\big(D,\operatorname{Tor}^P_b(\OO_D,V)_\gamma\big)
\]
for all $g$, since twisting fixes zero-dimensional classes and both $\chi$ and $w_P$ of the direct image give a point weight one. This concerns the alternating class; the individual tensor homologies may have larger support.

Write $K_{\rm eu}=c(2^{q+1}-1)$, and define
\[
     D(V)=\sum_{l=0}^{b_0}|Z_l|\,|A_l(V)|
                            +K_{\rm eu}\sum_\gamma |I_\gamma(V)|.
\]
Then
\begin{equation}\label{eq:gxclsbnd}
       |c_{\mathbf a}(N,V,C')|\le
                            t\,s_{b_0}(N)D(V)\,\mu(C').
\end{equation}
This follows from \eqref{eq:gdeulerbound} and $\sum_i\mu(A_i\cap\gamma C')\le\mu(C')$ for each $\gamma$ (disjointness and invariance of $\mu$); there is no factor for the number of colours. The number $D(V)$ may depend on the earlier sheet but, for fixed geometry, algebra and weight, not on the arc, grid, list of combinations, $t$ or spectator.

For the rank in degree $j$ choose $m$ as in \eqref{eq:gxclasscont}, also high for goodness of the unprojected tensor; this is independent of $C'$ by the unprojected calculation and the projection comparison. The projected $H^j$ is computed on a summand of the deleted complex, hence is a subquotient of its projected degree-$j$ term, namely $\binom{a+1}{j+1}$ copies of the projected sections in twist $g+(j+1)mH$, where projected higher cohomology vanishes and \eqref{eq:gxclsbnd} bounds the section rank. Hence, for $0\le j\le a$,
\begin{equation}\label{eq:gxrankbnd}
\begin{split}
    &r\big(K_{C'}\mid H^j(P,\mathcal E_{\mathbf a}(N)\otimes V(g))\big)\\
    &\qquad\le \binom{a+1}{j+1}\,t\,s_{b_0}(N)
                               D\big(V(g+(j+1)mH)\big)\,\mu(C').
\end{split}
\end{equation}
Thus $\mu(C')=0$ implies $K_{C'}=0$ on cohomology in every grade. Here $m$ may depend on $V,g$ and the arc.

\subsubsection{Polynomial continuation and a finite check}

\sectionopening{Here we show that finitely many twists suffice to determine the projected Euler characteristics of Section~\ref{sec:gxearly}.}

For $V$ supported on a piece of dimension at most $l$ the function
\[
                    g\longmapsto c_{\mathbf a}(N,V(g),C')
\]
is a polynomial of degree at most $l$ on $G_P$ in the finite-difference sense. Indeed, for generated degrees $t_1,\ldots,t_{l+1}$ choose successively a section of degree $t_i$ avoiding the generic points of the components of $\operatorname{Supp}V$ intersected with the preceding zero sets (possible over the infinite field: avoid finitely many proper linear subspaces). Each step lowers the dimension of nonempty zero sets, so the sections have no common zero on the support, and their Koszul complex on $V(g)$ is locally split exact. Additivity gives
\[
                  \Delta_{t_1}\cdots\Delta_{t_{l+1}}c=0,\qquad
                       \Delta_t c(g)=c(g+t)-c(g).
\]
For arbitrary $t$ write $t=x-y$ with $x,y$ generated (add a large multiple of $H$); then $\Delta_t=\tau_{-y}(\Delta_x-\Delta_y)$, $\tau$ denoting translation, and all operators commute, giving the assertion for all directions. The same holds for the unprojected class; for $V\ne0$ one may take $l=\dim\operatorname{Supp}V$.

The polynomial is determined by the high section ranks, which equal the class on high translated rays: for fixed $g$ and $m>0$ with $g+jmH$ high for all $j\ge1$, $\Delta_{mH}^{l+1}c(g)=0$ gives
\[
   c(g)=\sum_{j=1}^{l+1}(-1)^{j-1}\binom{l+1}{j}\,c(g+jmH).
\]
This also gives uniqueness of the polynomial continuation from those ranks.

There is a related continuation for the original untensored first lift. Put
\[
                v_H=\lim_{n\to\infty} n^{-D'}h^0(P_*,L_{nH}).
\]
The limit exists by the polynomial calculation for \eqref{eq:gwfibreleading}. Hence $v_*(nH)=v_H n^{D'}$ for sufficiently high $n$. For every integer $v\ge0$ the \emph{saturated} length is
\begin{equation}\label{eq:gxwhole}
 \begin{split}
     \ell E_{\mathbf a}(N)_{vH}
          &= t\,v_H\sum_{l=0}^{b_0} Z_l(\dim_k N_l)(v+l)^{D'}\\
          &\quad +t\,w_P((ji)_*\OO_D(vH))\sum_i e(N,w_i)\mu(A_i).
 \end{split}
\end{equation}
Here $(v+l)^0=1$. For high $v$ this is \eqref{eq:gxweightx}. The alternating length
\[
 \varepsilon(v)=\sum_j(-1)^j\ell H^j(P,\mathcal E_{\mathbf a}(N)(vH))
\]
is a polynomial of degree at most $a$ in $v\in\Z$: the affine double complex of the full Koszul resolution on the $a+1$ axes has zero total cohomology by local contraction, while in the other order its first page consists of the finite-length cohomology objects already computed, with the powers of the coordinate maps; all later maps are right module maps in the full column category, and boundaries cancel with opposite total signs, so the alternating sum of the first page vanishes. The factor $w_P((ji)_*\OO_D(vH))$ is polynomial by the same finite-difference argument on $D$ and additivity of $w_P$. Hence $\varepsilon(v)$ equals the right side of \eqref{eq:gxwhole} for all $v\in\Z$ by the recurrence, and $\varepsilon(v)=\ell E_{\mathbf a}(N)_{vH}$ for $v\ge0$ by Theorem~\ref{thm:gxtail}. The proof needs neither independence of the arc nor any property of the raw-to-saturated map in grade zero.

\section{Formal sections and ordered roots}

\subsection{Free modules along a multiple of the polarization}\label{sec:gxfree}

\sectionopening{In this subsection, we use the vanishing theorems of Section~\ref{sec:gxtail} to obtain free modules over a polynomial subring.}

From the two bounds of Theorem~\ref{thm:gxtail} we derive factorizations of multiplications on the generic fibre through sums of line bundles, the maps back being given by sections on the whole fibre; pointwise generation would not suffice, and coefficient dimensions may be infinite.

Put $J=P_K$, $D'=\dim J=a-s$ and $Z_J=Z_P\times_P J$. In Sections~\ref{sec:gxfree}--\ref{sec:gxreturn} the letter $J$ denotes this scheme. Take
\[
                   m\ge\max(1,b_0),\qquad H_1=mH,\qquad d=D'+1.
\]
Embed $P$ by ordinary sections of $H_1$ (for instance all degree-$m$ monomials in the original coordinates), and let $C$ now denote the homogeneous coordinate ring over $K$ of the induced embedding of $J$, generated by the coordinates in degree one; it is a domain by Section~\ref{sec:ginc}. No generation statement for the full section ring of $J$ is needed.

Let $\mathcal F$ be any quasi-coherent sheaf on $J$ satisfying
\begin{align}
  H^i(J,\mathcal F(nH_1))&=0  &&(i>0,\ n\ge0),\notag\\
  H^i(J,\mathcal F(nH_1))&=0  &&(0\le i<D',\ n<0).
                                                  \label{eq:gxfreecond}
\end{align}
They hold for $\mathcal E_{\mathbf a,K}(N)$, also after the coefficient changes there, by \eqref{eq:gxgen} and Theorem~\ref{thm:gxtail}. We work with $K$-spaces, forgetting further operators. Write
\begin{equation}\label{eq:gxfreeM}
           M=\bigoplus_{n\ge0}H^0(J,\mathcal F(nH_1)).
\end{equation}
This is a graded $C$-module, set equal to zero in negative degrees.

\begin{proposition}\label{prop:gxfree}
There exist $d$ ordinary linear combinations $x_1,\ldots,x_d$ of the embedding coordinates, with coefficients in $k$, such that
\[
 S=K[x_1,\ldots,x_d]\subset C
\]
is a polynomial ring over which $C$ is finite. For every $\mathcal F$ satisfying \eqref{eq:gxfreecond} there are $K$-spaces $V_l$ and a graded $S$-module isomorphism
\begin{equation}\label{eq:gxfree}
                 M\simeq\bigoplus_{l=0}^{D'} S(-l)\otimes_K V_l .
\end{equation}
The $x_i$ are chosen using the embedding alone.
\end{proposition}
\begin{proof}
While the coordinate generators satisfy a nonzero polynomial relation, take a homogeneous one of positive degree. Since a nonzero polynomial over $K$ does not vanish on all tuples over the infinite field $k$ (induction on the variables), an invertible linear change over $k$ (extending a suitable vector to a basis) makes the coefficient of the pure power of the last variable nonzero, and then the last form is integral over the others. Repeat until the list is algebraically independent. It has $d$ elements, since inverting a nonzero embedding coordinate gives the Laurent ring in it over the corresponding chart of $J$, whose function field has transcendence degree $D'$ over $K$. The opens $x_i\ne0$ cover $J$, as $\dim_K C/(x_1,\ldots,x_d)<\infty$ forces its high degrees to vanish.

The sheaf of $M$ on these opens is $\mathcal F$: a section on $\{x_i\ne0\}$ times a power of $x_i$ extends globally (write it as fractions on a finite affine trivialization cover, clear denominators by a common power, and kill discrepancies on overlaps by a further power), and a global section vanishing on $\{x_i\ne0\}$ is killed by a power of $x_i$. This works section by section, without finite generation.

In the augmented covering complex of $M$ ($M$ in degree $0$, the full localization in degree $d$) the augmentation is injective, degree $1$ has cohomology $H^0(J,\mathcal F(nH_1))/M_n$ and degree $i\ge2$ has $H^{i-1}(J,\mathcal F(nH_1))$. By \eqref{eq:gxfreecond} (and $M_n=0$ for $n<0$) the cohomology is concentrated in degree $d$ and vanishes there for $n\ge0$.

Apply this complex termwise to the Koszul complex of $x_1,\ldots,x_d$ on $M$, with $M(-j)^{\binom dj}$ in degree $-j$. In each nonempty localization the Koszul direction is contractible (some $x_i$ is invertible), so Koszul homology first leaves $H_\bullet(x;M)$ in total degrees $\le0$. In the other order only covering degree $d$ survives, so total degrees are $\ge0$, and in total degree $0$ the only term has shift $-d$ and vanishes in internal degrees $n\ge d$. As both complexes are bounded,
\begin{equation}\label{eq:gxkoszulfree}
      H_j(x;M)=0\quad(j>0),\qquad (M/(x_1,\ldots,x_d)M)_n=0\quad(n\ge d).
\end{equation}

Put $\mathfrak b=(x_1,\ldots,x_d)$ and lift $(M/\mathfrak bM)_l$ to a subspace $V_l\subset M_l$ for $0\le l<d$. The map from the right side of \eqref{eq:gxfree} to $M$ is surjective by induction on degree. It induces an isomorphism on zeroth Koszul homology, so its kernel $A'$ satisfies $A'/\mathfrak b A'=0$ by the homology sequence and \eqref{eq:gxkoszulfree}. Since $A'_l=0$ for $l<0$, induction gives $A'=0$.
\end{proof}

The passage from $H$ to $H_1$ precedes the choice of $S$ and may depend on the weight through $b_0$; no assertion is made for arbitrarily increasing intervals in a fixed small embedding.

\subsubsection{Two local resolutions}\label{sec:gxchart}

\sectionopening{Here we construct the two local resolutions used to bound the $\operatorname{Ext}$ groups in Section~\ref{sec:gxext}.}

Let the embedding just used have ambient dimension $w$, and let
\[
         R=K[X_0,\ldots,X_w]\longrightarrow C
\]
be its polynomial presentation, with the linear change of Proposition~\ref{prop:gxfree} extended to all variables, so $R=S[Y_1,\ldots,Y_c]$, $c=w+1-d=w-a+s$ (locally the letter $c$ denotes this codimension). Fix a homogeneous prime $\mathfrak q$ of $C$ defining a point of $Z_J$, and write $\mathfrak p$ for its inverse image in $R$. Put
\[
          B=C\otimes_k C,\qquad \mu:B\longrightarrow C,\qquad
              \mathfrak Q=\mu^{-1}(\mathfrak q),\qquad h_0=a+1
\]
where $\mu$ is multiplication and the tensor product is over the perfect field $k$. The ring $B$ is noetherian, since $C$ is a localization of the finitely generated $k$-algebra generated by the parameters and the coordinates (invert the nonzero polynomials in the parameters).

\begin{lemma}\label{lem:gxchart}
The quotient $C_{\mathfrak q}$ has a Koszul resolution over $R_{\mathfrak p}$ on $c$ equations. As a module over $B_{\mathfrak Q}$ via $\mu$ it has a Koszul resolution on $h_0$ equations.
\end{lemma}
\begin{proof}
Inverting a coordinate nonvanishing at the point, the cone presentation becomes the affine embedding chart with one Laurent variable. First work on $P$ in the corresponding embedding over $k$; it is smooth of dimension $a$ near $Z_P$ by Section~\ref{sec:ginc}.

At a closed point of this smooth locus choose $w-a$ equations with independent linear parts (the kernel on cotangent spaces has dimension $w-a$ and is spanned by classes of equations), and complete the linear parts to a basis by $a$ of the coordinates. In the completed local ring of the ambient space the equations and the remaining centred coordinates form a power series system of parameters, as a substitution with invertible linear part is invertible degree by degree. So the quotient by the equations is a power series ring in $a$ variables, mapping to the completed local ring of $P$, also such a ring (Section~\ref{sec:gscalar}), by a map invertible on cotangent spaces, hence an isomorphism. Thus the equations generate the ideal locally and their Koszul complex resolves the quotient. To descend from completions, use exactness of completion on finite modules (Section~\ref{sec:dformal}) for the ideal quotient and the Koszul homologies: a finite local module with zero completion is zero by Nakayama.

The assertions spread to open neighbourhoods (the discrepancy modules are finite), which cover the smooth locus since a nonempty closed subset of an affine chart over $k$ has a closed point; they persist on adjoining the Laurent variable. Shrink to $B_0\ne0$ and adjoin the indeterminates $t_\nu$. On the quotient the $s$ equations
\[
                           t_\nu-B_\nu/B_0
\]
form a regular sequence (eliminate the independent indeterminates successively). Lifting the regular ratios locally to the ambient chart and adding their Koszul factors to the preceding resolution (successive cones) gives a resolution on $w-a+s$ entries. Inverting the nonzero polynomials in the $t_\nu$ and localizing at $\mathfrak p$ gives the first assertion by the chart description of Section~\ref{sec:gxgeneric}, also at points of $J$ over nonclosed points of $P$.

For the second assertion, the localized cone chart of $C$ over $k$ is a localization of the cone chart of $P$ (eliminate the indeterminates before localizing), on which the diagonal has, at each smooth closed point considered, a Koszul resolution on $a+1$ equations. Indeed let $y_1,\ldots,y_{a+1}$ be the $a$ coordinates complementary to the chosen equations and the Laurent variable, and take the differences of the $y_i$ in the two copies. At a closed diagonal point the completed local ring of the product is the power series ring in the two sets of centred $y$'s (independent substitutions in the two copies), and the completed diagonal identifies the two sets, so its kernel is generated by the differences, a regular sequence after a linear change of variables. By completion and Nakayama as above, the differences generate the diagonal ideal and their Koszul complex resolves the diagonal quotient on an open about the point; these opens cover the diagonal over the smooth locus. Localizing both copies at the parameter denominators and at $\mathfrak Q$ preserves exactness and turns the diagonal quotient into $C_{\mathfrak q}$, proving the second assertion without smoothness over $K$.
\end{proof}

Working over $k$ for the diagonal matters: for $K=k(t)$, $K'=K[z]/(z^p-t)$ is a field ($t$ has order one at zero, so is not a $p$th power; equivalently $k(z)$ has basis $1,z,\ldots,z^{p-1}$ over $k(z^p)$), but $K'\otimes_K K'\simeq K'[v]/(v^p)$ with $v=z\otimes1-1\otimes z$, whose diagonal ideal is generated by a zero divisor. A relative diagonal argument needs care even for regular local rings.

\subsection{A common scalar for lifting through a free module}\label{sec:gxext}

\sectionopening{In this subsection, we find one homogeneous multiplier that lifts through a free module for all the modules of Section~\ref{sec:gxfree}.}

Keep $S,C,R,B,\mathfrak q,\mathfrak Q,c,h_0$ from Section~\ref{sec:gxchart}. The following scalar annihilator statement applies to the modules of Proposition~\ref{prop:gxfree}, with no bound on their numbers of generators.

\begin{theorem}\label{thm:gxext}
There is a homogeneous $f\in C\setminus\mathfrak q$, depending only on the rings, their maps and the point, with the following property. For every graded $C$-module $M$ free on a homogeneous basis over $S$, there is a homogeneous $C$-linear map $b_M$ of degree $\deg f$ such that
\begin{equation}\label{eq:gxextlift}
 M\xrightarrow{\ b_M\ } C\otimes_S M
           \xrightarrow{\ e_M\ } M,\qquad
          e_M(c'\otimes m)=c'm,\qquad e_M b_M=f1_M.
\end{equation}
\end{theorem}

We compute $\operatorname{Ext}$ with ungraded modules and restore the grading at the end. For a commutative ring $A$, $\operatorname{Ext}^i_A(X,Y)=H^i\Hom_A(P_\bullet,Y)$ for a free resolution $P_\bullet\to X$; lifting maps on generators and homotopies between two lifts, as in Theorem~\ref{thm:gxtorsupport}, gives independence of $P_\bullet$ and naturality. In particular multiplication by a scalar on either argument induces the same map (lift it by multiplication on $P_\bullet$). A short exact sequence in $Y$ gives, by freeness, a short exact sequence of complexes and the long exact sequence. For one in $X$, take resolutions of the end terms and the sum of their free covers in the middle (lifting the cover on the right); the kernels form a short exact sequence, and iterating gives a termwise split short exact sequence of resolutions, hence the other long exact sequence and the dimension shifts used below. If a larger commutative ring acts on the first argument, the groups carry its action by precomposition, respected by the connecting maps of compatible sequences.

\subsubsection{The finite dual}

\sectionopening{Here we identify the local dual $\Hom_S(C,S)_{\mathfrak q}$ using the resolutions of Section~\ref{sec:gxchart}.}

Let $\omega=\Hom_S(C,S)$, with $C$ acting by precomposition with multiplication. We claim that
\begin{equation}\label{eq:gxextdual}
           \omega_{\mathfrak q}\simeq C_{\mathfrak q},\qquad
           \operatorname{Ext}^j_S(C,S)_{\mathfrak q}=0\quad(j>0).
\end{equation}
Change of polynomial ring: for a noetherian ring $A$ and a finite $A$-module $X$ with an action of $A[y]$, write $\varphi$ for the action of $y$. There is a sequence
\[
  0\longrightarrow A[y]\otimes_A X
       \xrightarrow{\,y-\varphi\,} A[y]\otimes_A X
                    \longrightarrow X\longrightarrow0.
\]
The first arrow is injective (compare highest powers of $y$), and exactness in the middle follows by successively replacing $y\otimes x$ by $1\otimes\varphi x$. Base-changing a resolution of $X$ by finite free $A$-modules to $A[y]$, the groups $\operatorname{Ext}^j_{A[y]}(A[y]\otimes_AX,A[y])$ identify with
\[
                       A[y]\otimes_A\operatorname{Ext}^j_A(X,A),
\]
(finite terms, $A[y]$ free over $A$), on which the induced map is $y-\varphi^*$ (lift $\varphi$ to the resolution): injective, with cokernel $\operatorname{Ext}^j_A(X,A)$, $y$ acting by $\varphi^*$. So the long sequence gives $\operatorname{Ext}^{j+1}_{A[y]}(X,A[y])\simeq\operatorname{Ext}^j_A(X,A)$, compatibly with commuting endomorphisms. Applied successively to $R=S[Y_1,\ldots,Y_c]$ this gives
\begin{equation}\label{eq:gxextchange}
             \operatorname{Ext}^{j+c}_R(C,R)
                          \simeq\operatorname{Ext}^j_S(C,S)\quad(j\ge0)
\end{equation}
as $C$-modules ($C$ is finite over every intermediate ring). The resolution over $R$ having finite free terms, localizing the left side at $\mathfrak p$ computes the local group, and since the action factors through $C$ this is the localization at $\mathfrak q$ of the right side. Dualizing the first Koszul resolution of Lemma~\ref{lem:gxchart} by pairing complementary exterior powers, the local group vanishes except at index $c$, where it is the quotient $C_{\mathfrak q}$. This proves \eqref{eq:gxextdual}.

The $\operatorname{Ext}^j_S(C,S)$ are finite graded $C$-modules: use a graded resolution by finite sums of shifts over $S$, so that maps of a term to $S$ are finite sums of homogeneous ones, and lift homogeneous multiplications on $C$ homogeneously.

By the first isomorphism in \eqref{eq:gxextdual} and locality, some member $\theta$ of a finite homogeneous generating list of $\omega$ generates $\omega_{\mathfrak q}$. The map
\[
                        C\longrightarrow\omega,\qquad 1\mapsto\theta
\]
is injective, being an isomorphism after localization with $C$ a domain. By \eqref{eq:gxextdual} there is a homogeneous $v\notin\mathfrak q$ killing its cokernel and all $\operatorname{Ext}^j_S(C,S)$, $1\le j\le h_0$: multiply annihilators outside $\mathfrak q$ of finitely many homogeneous generators and take a homogeneous component outside $\mathfrak q$ (the annihilators being homogeneous).

\subsubsection{Low Ext indices with a free target}

\sectionopening{Here we bound the lower $\operatorname{Ext}$ groups of the modules of Section~\ref{sec:gxfree} with a free target.}

For every $S$-free $C$-module $M$ and free $C$-module $F$,
\begin{equation}\label{eq:gxextlow}
                   v^j\operatorname{Ext}^j_C(M,F)=0
                                      \qquad(1\le j\le h_0).
\end{equation}
Take a free $C$-resolution $P_\bullet\to M$ with $L_0=M$, $L_{i+1}=\ker(P_i\to L_i)$, and write $F=C\otimes_K V$ for a $K$-space $V$ and $T_V=S\otimes_K V$. Then
\[
       \Hom_C(P_i,\omega\otimes_K V)=\Hom_S(P_i,T_V),
\]
since $\omega\otimes_K V=\Hom_S(C,T_V)$ ($C$ finitely presented over $S$), the adjunction being evaluation at one, with inverse $h\mapsto\big(p\mapsto(c'\mapsto h(c'p))\big)$, compatible with the $C$-actions by precomposition.

For $j>0$ cocycles on the right factor through $L_j$ and coboundaries are restrictions of maps on $P_{j-1}$; by $0\to L_j\to P_{j-1}\to L_{j-1}\to0$ this embeds $\operatorname{Ext}^j_C(M,\omega\otimes_K V)$ in $\operatorname{Ext}^1_S(L_{j-1},T_V)$, which is killed by $v^{j-1}$ for $j\le h_0$. Indeed consider the connecting maps
\[
    \operatorname{Ext}^i_S(L_{j-i},T_V)
         \longrightarrow \operatorname{Ext}^{i+1}_S(L_{j-i-1},T_V)
                                  \qquad(1\le i<j).
\]
The last group $\operatorname{Ext}^j_S(M,T_V)$ vanishes by $S$-freeness (this settles $j=1$), and each kernel is an image of $\operatorname{Ext}^i_S(P_{j-i-1},T_V)$, killed by $v$: for one copy of $C$ tensor the finite computation over $S$ with $V$ over $K$; for a direct sum of copies, maps out of a direct sum of resolutions form a product of complexes, and cohomology commutes with products. Going back along the chain gives the claim.

Finally $\theta$ induces an injection $F\to\omega\otimes_K V$ with cokernel killed by $v$, so in the long sequence of $\operatorname{Ext}_C(M,-)$ the kernel of the comparison in index $j$ is killed by $v$, and its target by $v^{j-1}$. This proves \eqref{eq:gxextlow}.

\subsubsection{The diagonal bound in the last index}

\sectionopening{Here we use the diagonal to annihilate the last $\operatorname{Ext}$ group needed for the factorization in Section~\ref{sec:gxreturn}.}

There is an element $z_*\in C\setminus\mathfrak q$ such that
\begin{equation}\label{eq:gxextlast}
           z_*\,\operatorname{Ext}^{h_0+1}_C(X,Y)=0
                       \qquad\text{for all }C\text{-modules }X,Y .
\end{equation}
No finiteness or grading of $X,Y$ is assumed.

Resolve $C$ over $B=C\otimes_k C$ via $\mu$ by finite free $Q_j$, with kernels $A_{j+1}$, $A_0=C$, and short exact sequences
\[
                   0\to A_{j+1}\to Q_j\to A_j\to0.
\]
All $A_j$ are finitely presented over $B$, and after localization at $\mathfrak Q$ the surjection $Q_{h_0}\to A_{h_0}$ splits: by dimension shift its first Ext into any module is the $(h_0+1)$-st Ext from the diagonal quotient, which vanishes by the second Koszul resolution of Lemma~\ref{lem:gxchart}. Clearing denominators (lift finitely many generators after a common denominator outside $\mathfrak Q$; the finitely many discrepancies in the relations and in the composite vanish at $\mathfrak Q$ and are killed by a further factor outside $\mathfrak Q$) gives $A_{h_0}\to Q_{h_0}$ with composite $t1_{A_{h_0}}$, $t\in B\setminus\mathfrak Q$.

The short exact sequences split as right $C$-modules (second factor): $A_0$ and all $Q_j$ are free on the right (via a $k$-basis of the first factor), so all kernels are projective on the right. Hence tensoring on the right with $X$ keeps the resolution exact, with terms free over the first copy of $C$ since $B\otimes_C X=C\otimes_k X$. Multiplication by $t$ is a chain map lifting multiplication by $z_*=\mu(t)\notin\mathfrak q$ on $X$; on $A_{h_0}\otimes_C X$ it factors through the free left module $Q_{h_0}\otimes_C X$, hence acts by zero on first Ext from this kernel, and dimension shifting back gives \eqref{eq:gxextlast}.

\begin{proof}[Proof of Theorem~\ref{thm:gxext}]
Start a free $C$-resolution of $M$ with $e_M:P_0=C\otimes_S M\to M$ (free as $M$ is $S$-free), let $L_j$ be the kernels as before, and consider
\[
       \operatorname{Ext}^j_C(M,L_j)
                  \longrightarrow \operatorname{Ext}^{j+1}_C(M,L_{j+1})
                                         \qquad(1\le j\le h_0).
\]
The kernel at step $j$ is an image of $\operatorname{Ext}^j_C(M,P_j)$, killed by $v^j$ by \eqref{eq:gxextlow}, and the final group is killed by $z_*$ by \eqref{eq:gxextlast}; hence
\[
             z_*v^{h_0(h_0+1)/2}\operatorname{Ext}^1_C(M,L_1)=0 .
\]
By the connecting map from $\Hom_C(M,M)$, multiplication by this product lifts through $e_M$.

Let $z$ be a homogeneous component of $z_*$ outside $\mathfrak q$ and $f=zv^{h_0(h_0+1)/2}$. Define $b_M$ on homogeneous $m$ of degree $n$ as the degree-$(n+\deg f)$ component of the lift of $m$, extended additively; this commutes with homogeneous multiplications, so $b_M$ is $C$-linear with $e_Mb_M=f1_M$. It works elementwise, even if the lift has no decomposition into homogeneous maps, and $f$ depends only on the rings, not on $M$.
\end{proof}

\subsection{Factorization by sections of one degree}\label{sec:gxreturn}

\sectionopening{In this subsection, we convert the lifting theorem of Section~\ref{sec:gxext} into a factorization through global sections of one twist.}

We convert \eqref{eq:gxextlift} into ordinary forms on $P$ and sheaf maps on $J=P_K$, with a finite list of forms independent of the ranks of the coefficient objects.

\begin{theorem}\label{thm:gxreturn}
Use the geometry and choice of $H_1$ of Section~\ref{sec:gxfree}. There is a finite list of ordinary forms $f_\nu$ of degrees $\beta_\nu$, and of ordinary forms $x_\nu$ of degree $H_1$, such that the opens of $f_\nu x_\nu$ cover $Z_J$. For any integer $L\ge\max(1,D')$ put
\[
                 d_*=LH_1,\quad
                 \gamma_\nu=d_*+\beta_\nu,\quad
                 c_\nu=f_\nu x_\nu^L\in A_{\gamma_\nu}.
\]
For every quasi-coherent $\mathcal F$ on $J$ satisfying \eqref{eq:gxfreecond} there are $\OO_J$-linear maps with the following composites,
\begin{equation}\label{eq:gxreturn}
 \begin{split}
    \mathcal F\xrightarrow{\ \lambda_\nu\ }&
       \OO_J(\beta_\nu)\otimes_K H^0(J,\mathcal F(d_*))
                    \xrightarrow{\ \mathrm{ev}\ }\mathcal F(\gamma_\nu),\\
       &\mathrm{ev}\,\lambda_\nu=c_\nu 1_{\mathcal F}.
 \end{split}
\end{equation}
The second map is evaluation twisted by $\beta_\nu$. The sections $f_\nu$ belong to the graded ring $A$ and one may take $\beta_\nu=j_\nu H_1+l_\nu T$ for nonnegative integers $j_\nu,l_\nu$, where $T$ is the degree of the parameter line. The integer $L$ may be increased after fixing this list.
\end{theorem}
\begin{proof}
Fix a point of $Z_J$ with homogeneous prime $\mathfrak q\subset C$, $f$ as in Theorem~\ref{thm:gxext}, a normalization coordinate $x\notin\mathfrak q$ (Proposition~\ref{prop:gxfree}) and $j=\deg f$ in the integer grading of $C$. With the chosen vector-space lifts $V_l\subset M_l$ of \eqref{eq:gxfree} there is a homogeneous map of degree $L$
\[
   C\otimes_S M=\bigoplus_{l=0}^{D'} C(-l)\otimes_K V_l
             \longrightarrow C(-L)\otimes_K M_L,\qquad
            c'\otimes w_l\longmapsto c'x^l\otimes(x^{L-l}w_l).
\]
Here the image has degree $\deg c'+l+L$ and $L-l\ge0$; its composite with evaluation is $x^L e_M$. Precomposing with $b_M$ of \eqref{eq:gxextlift} factors $fx^L$ through $C(-L)\otimes_K M_L$, by a map of degree $L+j$ followed by evaluation of degree zero. Sheafifying, with $\widetilde M=\mathcal F$, gives the factorization with $jH_1,(L+j)H_1$ in place of $\beta_\nu,\gamma_\nu$.

Write $f$ as a homogeneous polynomial over $K$ in the original embedding coordinates, clear denominators by a common nonzero polynomial in the parameter ratios, and homogenize with $B_0$ to one degree $l'$ in the $B_i$, at least their maximum total degree; this gives $f'\in A_{jH_1+l'T}$. On $J$ the extra multiplier, $B_0^{l'}$ times the common denominator (a nonzero element of $K$), is an isomorphism onto its twist, so $f'$ is nonzero at the point; multiplying $\lambda_\nu$ by it (and twisting the evaluation) gives the composite $f'x^L$, hence \eqref{eq:gxreturn} on all of $J$. The choices of $f',x$ involve neither $L$ nor $\mathcal F$, and finitely many of these opens cover the noetherian space $Z_J$.
\end{proof}

At a point of $Z_J$, trivializing the lines and dividing by a nonvanishing $c_\nu$ exhibits the stalk of $\mathcal F$ as a direct summand of a free module (possibly of infinite rank), hence flat. Tensoring \eqref{eq:gxreturn} with a quotient of $\OO_J$ preserves the factorization.

\subsubsection{Ordinary germs in all degrees}

\sectionopening{Here we define the graded germs along $Z_J$ whose restrictions we study in Section~\ref{sec:gxjets}.}

For a sheaf $\mathcal F$ define the graded module of germs
\begin{equation}\label{eq:gxgerms}
             \mathcal M(\mathcal F)_g=
                \varinjlim_{U\supset Z_J}H^0(U,\mathcal F(g)),
         \qquad \mathcal A_{\rm germ}=\mathcal M(\OO_J),
\end{equation}
where $U$ ranges over open neighbourhoods of $Z_J$ in $J$; products come from multiplication on a common neighbourhood. The grading is by all of $G_P$, not only the ray of Section~\ref{sec:gxfree}.

Twist \eqref{eq:gxreturn} by each degree $g$ and take germs. For a $K$-basis $(e_\alpha)$ of $H^0(J,\mathcal F(d_*))$ the middle germ module is $\bigoplus_\alpha\mathcal A_{\rm germ}(\beta_\nu)e_\alpha$, since each neighbourhood is quasi-compact and separated, so that sections commute with direct sums by the finite affine equalizer. Hence for each $\nu$ there are homogeneous $\mathcal A_{\rm germ}$-linear maps $\lambda_{\nu,\alpha}$ of degree shift $\beta_\nu$ to scalar germs with
\begin{equation}\label{eq:gxgermreturn}
                   c_\nu z=\sum_\alpha \lambda_{\nu,\alpha}(z)e_\alpha
                                 \qquad(z\in\mathcal M(\mathcal F)).
\end{equation}
The sum is finite for each $z$. The $e_\alpha$ are sections on the whole generic fibre in the single degree $d_*$, and the scalar forms are the same for all first lifts of Section~\ref{sec:gxgeneric}; $L$ may first be enlarged so that $d_*$ is in the high range of Proposition~\ref{prop:gxsat}. The $\lambda_{\nu,\alpha}$ are linear over the geometric ring only; neither commutation with extra coefficient endomorphisms nor naturality in $\mathcal F$ is used.

\subsection{Finite determination of the first germs}\label{sec:gxjets}

\sectionopening{In this subsection, we use the factorizations of Section~\ref{sec:gxreturn} to determine a germ from a finite order of vanishing.}

Let $J=P_K$, with support $Z_J$. Fix the weight and $H_1,d_*,c_\nu,\beta_\nu,\gamma_\nu$ as in Theorem~\ref{thm:gxreturn}, with $L$ so large that $d_*$ is in the common high range of Section~\ref{sec:gxfirst}. The first part is purely geometric. For any $\mathcal F$ satisfying \eqref{eq:gxfreecond} set
\[
       H_n(\mathcal F)_g
         =H^0\big(J,\mathcal F(g)/\mathcal I^n\mathcal F(g)\big),
       \qquad
       j_n:\mathcal M(\mathcal F)_g\longrightarrow H_n(\mathcal F)_g ,
\]
where $\mathcal I$ is the ideal of the reduced $Z_J$, restricted from $P$; $j_n$ is defined since each neighbourhood of $Z_J$ contains the subscheme defined by $\mathcal I^n$. For $z\in Z_J$ the single-point restriction $j_{z,n}$ is restriction to the stalk at $z$ modulo $\mathfrak m_z^n$, whereas $H_n$ uses all of $Z_J$.

\begin{theorem}\label{thm:gxjets}
There are positive integers $d(g),l(g,m)$, for $g\in G_P$, $m\ge1$, with
\begin{equation}\label{eq:gxjetcost}
             d(g)\le C(1+\|g\|_1),\qquad
             l(g,m)\le C(1+\|g\|_1+m),
\end{equation}
where $C$ is independent of $\mathcal F$. For $n\ge d(g)$ both $j_n$ and every $j_{z,n}$ are injective. For $l\ge l(g,m)$ reduction admits a factorization
\begin{equation}\label{eq:gxjetimage}
       H_l(\mathcal F)_g\xrightarrow{\ \pi_{l,m}\ }
           \mathcal M(\mathcal F)_g\xrightarrow{\ j_m\ }H_m(\mathcal F)_g,
                  \qquad \pi_{l,m}j_l=1 .
\end{equation}
The first arrow can be taken natural for sheaf maps. These assertions hold also with full orders $\mathcal I^{[R]}$, the ideal generated by $R$th powers, $R=p^e$, in place of ordinary powers, increasing $C$ if needed.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:gquant} on $J=P^\circ$. If its defining ideal $I^\circ$ differs from $\mathcal I$, then $\mathcal I^b\subseteq I^\circ\subseteq\mathcal I$ for some $b$ (finite generation, as in the proof of Theorem~\ref{thm:gxtorsupport}), and the image assertion holds with a changed constant: pass from source order $bn$ for $\mathcal I$ to order $n$ for $I^\circ$, and from target order $v$ for $I^\circ$ to order $v$ for $\mathcal I$. The reverse inclusion of images follows by reducing germs.

Let $D(g)$ be the scalar single-point detecting order and $L(g,v)\ge v$ a scalar source order giving exactly the germ image at full order $v$, with the linear bounds of that theorem. Point detection implies full detection ($\mathcal I_z\subseteq\mathfrak m_z$, $Z_J\ne\emptyset$). Both hold with coefficients in a constant $K$-vector space, since $\otimes_K$ is exact and commutes with the finite affine equalizers on neighbourhoods and thickenings, with germs and with localization; only images at fixed orders are used.

One can take the orders (rounded up to integers where necessary)
\begin{equation}\label{eq:gxjetorders}
 \begin{split}
       d(g)&=\max_\nu D(g+\beta_\nu),\\
       v&=\max\big\{m,d(g),\max_{\mu,\nu}d(g+\gamma_\mu+\gamma_\nu)\big\},\\
       l(g,m)&=\max\big\{v,\max_\nu L(g+\beta_\nu,v)\big\}.
 \end{split}
\end{equation}
All shifts are fixed. If $j_{z,n}y=0$ ($n\ge d(g)$), each $\lambda_\nu y$ has zero scalar jet, hence vanishes as a germ, and evaluation in \eqref{eq:gxreturn} gives $c_\nu y=0$ for all $\nu$; so $y=0$ on $U\cap\bigcup_\nu D(c_\nu)$ for a common neighbourhood $U$, still a neighbourhood of $Z_J$. This proves both detection assertions.

Let $x\in H_l(\mathcal F)_g$, $l\ge l(g,m)$. By the scalar image assertion at order $v$, the reduction of $\lambda_\nu x$ lifts to a vector-valued germ in degree $g+\beta_\nu$, whose evaluation by the second arrow of \eqref{eq:gxreturn} is some $y_\nu\in\mathcal M(\mathcal F)_{g+\gamma_\nu}$ reducing to $c_\nu x$ at order $v$. Hence the germs
\[
                          c_\mu y_\nu-c_\nu y_\mu
\]
reduce to zero at order $v$ and so vanish by detection in the grades of the second line of \eqref{eq:gxjetorders}. So the quotients $y_\nu/c_\nu$ on the opens $D(c_\nu)$, which cover $Z_J$, glue on a common neighbourhood to a germ $y$ of grade $g$, and the same division on the thickening gives $j_v y=x|_v$. By detection $y$ is unique, so $x\mapsto y$ is linear, natural in $\mathcal F$ and a left inverse of $j_l$; reducing to order $m$ gives \eqref{eq:gxjetimage}.

Let $h\ge1$ bound the number of generators of $\mathcal I$ on a finite affine cover. For $R=p^e$,
\begin{equation}\label{eq:gxjetbracket}
             \mathcal I^{h(R-1)+1}\subseteq
                          \mathcal I^{[R]}\subseteq\mathcal I^R ,
\end{equation}
since a monomial of degree $h(R-1)+1$ in $h$ generators contains an $R$th power. For the source pass from Frobenius order $R'$ to ordinary order $R'$; for the target use ordinary order $h(R-1)+1$ and restrict to Frobenius order $R$. As the least $p$-power above a positive threshold is at most $p$ times it, this gives the stated bounds and the same retraction.
\end{proof}

\subsubsection{The realization and injectivity at one point}

\sectionopening{Here we realize the restrictions of the lift of Section~\ref{sec:gxgeneric} and check injectivity at a single point.}

Now take the sheaf $\mathcal F=\mathcal E_{\mathbf a,K}(N)$ with independent entries as in Section~\ref{sec:gxgeneric}. For a coherent sheaf $V$ on $P$ supported in $Z_P$ put
\[
      \mathcal N_V(\mathcal F)_g
        =H^0(J,\mathcal F(g)\otimes V|_J)
        =H^0(P,\mathcal E_{\mathbf a}(N)(g)\otimes V).
\]
The equality is the localization calculation of Theorem~\ref{thm:gxtorsupport}; it realizes every $H_n(\mathcal F)_g$ and its maps in the column category $\mathcal S(T)$ of Section~\ref{sec:gxlaurent}. It also realizes the single-point restrictions at closed $z\in Z_J$: the ideal on $P$ of the reduced closure of $z$, which lies in $Z_P$, restricts to the ideal of $z$ on $J$ (localize at the parameter polynomials on $B_0\ne0$), and its powers give the stalk quotients, whose sections on $J$ are the whole quotients as they are supported at $z$. No rationality of $z$ over $K$ is needed.

For $m\ge d(g)$, $j_m$ identifies $\mathcal M(\mathcal F)_g$ with the image of $H_l\to H_m$ in \eqref{eq:gxjetimage} as right $B_T$-modules; as all reductions are right linear, uniqueness makes the first arrow of \eqref{eq:gxjetimage} right linear, also for $m<d(g)$ via the intermediate detecting order $v$. Thus the germ object lies in the same full exact realization as the finite restrictions, and multiplications by homogeneous scalar germs and right linear section maps to and from it lift by full faithfulness. For finitely many grades use a common detecting order and then a common source order; the identifications commute with the maps by uniqueness at a detecting order. In particular the finite image, kernel and retraction assertions persist under any exact additive functor.

For example, at a closed point $z$ and $m\ge d(g)$ write $H_{z,m}$ for its stalk restriction. Then for sufficiently large $l$,
\begin{equation}\label{eq:gxonejet}
     \operatorname{im}\big(H_l(\mathcal F)_g\to H_{z,m}\big)
              =j_{z,m}\mathcal M(\mathcal F)_g,\qquad
                     \ker j_{z,m}=0.
\end{equation}
Indeed reduce first to full order $m$, as $\mathcal I_z^m\subseteq\mathfrak m_z^m$; likewise from a high full Frobenius order. The source on the left of \eqref{eq:gxonejet} involves the \emph{whole} support; deeper jets at $z$ alone as sources would need a different image theorem.

Ordinary germs are thus recovered from compatible families of full reductions in a module realization, also after the exact functors above: the entry at a detecting order lies in the germ image by \eqref{eq:gxjetimage}, its unique preimage agrees with those at higher orders by injectivity, and lower entries are its reductions. No preservation of inverse limits is used.

\subsubsection{Spectator exactness and the fixed multipliers}

\sectionopening{Here we prove left exactness on germs and determine the effect of the multipliers of Section~\ref{sec:gxreturn}.}

For a spectator complex as in Section~\ref{sec:gxfirst}, with exactness assumed in grades $0,\ldots,b_0$, the initial left exact sequence stays left exact on germs: the sheaf sequence and sections on each neighbourhood are left exact, and passing to smaller neighbourhoods preserves the finite equations.

Let $N'\to N$ be a map of allowed spectators, surjective in grades $0,\ldots,b_0$. It extends on the left to a sequence short exact in these grades. Indeed $b_0\ge q$ (proof of Theorem~\ref{thm:gdbox}), and for $j\ge q+1$ the last arrow of the exact Koszul complex \eqref{eq:gfreg} on the $q+1$ spectator coordinates starting at $j-q-1$ gives
\[
                            N_j=\sum_{i=0}^q y_iN_{j-1},
\]
so surjectivity holds in all grades $\ge0$ by induction; the graded kernel has finite pieces and is regular in the same range (short exact sequence of the Koszul complexes of the kernel, $N'$ and $N$), supplying the initial injection. Hence for all $g,\nu$,
\begin{equation}\label{eq:gxgermonto}
     c_\nu\mathcal M(\mathcal E_{\mathbf a,K}(N))_g
     \ \subseteq\
     \operatorname{im}\big(
      \mathcal M(\mathcal E_{\mathbf a,K}(N'))_{g+\gamma_\nu}
        \longrightarrow\mathcal M(\mathcal E_{\mathbf a,K}(N))_{g+\gamma_\nu}\big).
\end{equation}
Indeed write $c_\nu z=\sum_\alpha\lambda_{\nu,\alpha}(z)e_\alpha$ by \eqref{eq:gxgermreturn}; the finitely many $e_\alpha$ in degree $d_*$ lift to $N'$ by exactness in high degrees, and the same combination of the lifts is a preimage. This inclusion of right submodules passes to the column category and through exact coefficient changes; no right-linear choice of lifts is made.

\subsection{An arc-independent bound on projected sections}\label{sec:gxfinite}

\sectionopening{In this subsection, we bound the projected sections of Section~\ref{sec:gxspecial} uniformly in the choice of the arc.}

We need constants fixed before the grid \eqref{eq:gxgrid}, whereas the auxiliary twist in \eqref{eq:gxrankbnd} depends on the arc. In index zero we replace it by finitely many restrictions to zero-dimensional schemes. Throughout, the arc entries are algebraically independent and $V$ is coherent on $P$, supported on a piece with a chosen earlier sheet.

\subsubsection{The formula on finite supports}

\sectionopening{Here we evaluate the formula of Section~\ref{sec:gxspecial} on sheaves of finite support over $K$.}

Suppose first that $V|_J$ has finite support over $K$, and put
\[
                   b(V)=\dim_K H^0(J,V|_J),\qquad
                   z(N)=\sum_{l=0}^{b_0} Z_l\dim_k N_l .
\]
The integer $b(V)$ counts residue degrees and all lengths. In every grade one has
\begin{equation}\label{eq:gxfinitest}
       r\big(K_{C'}\mid\mathcal N_V(\mathcal F)_g\big)
            \le t\,s_{b_0}(N) D(V(g))\,\mu(C'),
\end{equation}
with $D$ from \eqref{eq:gxclsbnd}. If $d_D>0$ there is the identity
\begin{equation}\label{eq:gxfinite}
       r\big(K_{C'}\mid\mathcal N_V(\mathcal F)_g\big)
                    =t\,\mu(C')\, b(V) z(N).
\end{equation}
The unprojected versions hold with measure one even without the earlier sheet, using in the bound the absolute value of the total detector coefficient in place of the sum over moves.

Indeed the tensor lives on the closed subscheme of $J$ defined by the annihilator of $V|_J$, supported at finitely many closed points; a hyperplane over the infinite field $K$ avoids them, so this scheme is affine, and it is finite over $K$ (its reduction is a finite product of finite extensions of $K$, and the nilradical filtration has finite layers; the zero ring if the support is empty). Hence there is no positive cohomology, even after tensoring with the possibly infinite $\mathcal F$, so the class \eqref{eq:gxcls} is the section rank, proving \eqref{eq:gxfinitest}.

To compute the class take $L$ as in \eqref{eq:gxlmodel}. Each $L_{nH}$ is finite over $\Lambda$ (finite graded presentation, graded pieces of $A$ finite over $k$) with $u$ injective, hence free: a lift of a basis modulo $u$ generates by Nakayama, and a nonzero relation, divided by its common power of $u$, would reduce to a nonzero relation modulo $u$. So the two fibre grades have equal dimensions over $\mathscr K$ and $k$, and for large $n$ these are section dimensions of the fibre sheaves. Indeed over either field the pure $H$-ray of the model is a finite graded module over the polynomial ring in the $a+1$ axes (\eqref{eq:gwfinite} for each shifted generator after field extension), whose localized covering complexes are those of \eqref{eq:gwgood} in the pure degrees; for a finite graded free module the augmented complex is exact in high degrees by the Laurent monomial calculation of Proposition~\ref{prop:gwfrac}, and for a finite module take successive finite graded free surjections onto it and the kernels, through more steps than the length of the complex, so that the cohomology sequences push any nonvanishing in the common high range past the last position. On the generic arc fibre the model gives $V|_J$ extended via $\lambda_{\mathbf a}$ by \eqref{eq:gxtoropen}; sections commute with this field extension (affine equalizer), and every line on a finite scheme is free of rank one on each local factor, so the eventual dimension is $b(V)$.

Hence $E_0=\widetilde{L/uL}$ has finite support, with sections of dimension $b(V)$ in every twist. Indeed, given $b(V)+1$ distinct closed points of the support, the sum of the fibres there is a quotient of $E_0$ with nonzero summands (Nakayama), onto which sections in high twists surject (the first cohomology of the coherent kernel vanishes), contradicting the dimension count. As closed points are dense in closed subsets of a variety over $k$ (Nullstellensatz), the support is finite, and the annihilator argument applies.

Now \eqref{eq:gxspecbase} and the value of $w_P$ on points give $A_l(V(g))=b(V)$ for every $l,g$. For $d_D>0$, Proposition~\ref{prop:gwtor} with $d_E=0$ and \eqref{eq:gxspecdet} give $I_\gamma(V(g))=0$ for each move. This proves \eqref{eq:gxfinite} by Theorem~\ref{thm:gxclass}, also for nonreduced finite supports. For $d_D=0$ the detector term in that theorem has to be retained.

\subsubsection{Arbitrary supported coherent sheaves}

\sectionopening{Here we extend the rank bound to coherent sheaves on the support of Section~\ref{sec:gxtorsheaf}.}

\begin{proposition}\label{prop:gxfinite}
For every $V,g$ as above there is a constant $C(V,g)$ such that
\begin{equation}\label{eq:gxfiniteall}
         r\big(K_{C'}\mid\mathcal N_V(\mathcal F)_g\big)
                  \le C(V,g)t\,s_{b_0}(N)\mu(C').
\end{equation}
It can be chosen before the grid, the arc, the disjoint list, the scale, the colour and the spectator. Without any choice of sheet the unprojected length has the corresponding bound with measure one.
\end{proposition}
\begin{proof}
For each $\nu$ consider the finite dimensional space
\[
                         H^0(J,V|_J(g+\beta_\nu)).
\]
It is detected by finitely many intrinsic point jets: a nonzero section is nonzero in some closed stalk (its coherent image has nonempty closed support, which has a closed point), and there nonzero modulo some power of the maximal ideal by separation of finite modules over a noetherian local ring \cite[Lemma~51.4, p.~121]{ComAlg32}; intersecting kernels of such jets lowers the dimension until it is zero. For the combined list over all $\nu$, each jet comes, before twisting, from a quotient
\[
                         V_i=V/\mathfrak p_i^{n_i} V
\]
on $P$, where $\mathfrak p_i$ is the ideal of the closure of the selected point. These sheaves have finite support on $J$ and inherit the given sheet when present.

We claim that the induced map is injective,
\begin{equation}\label{eq:gxfinitedetect}
                \mathcal N_V(\mathcal F)_g
                          \longrightarrow\bigoplus_i\mathcal N_{V_i}(\mathcal F)_g .
\end{equation}
For $y$ in the kernel, the image of $y$ under $\lambda_\nu$ (tensored with $V$ and twisted) lies in the displayed space tensored with $H^0(J,\mathcal F(d_*))$ (sections commute with this constant tensor by the finite affine equalizer) and has zero image under these jets, hence vanishes; evaluating, $c_\nu y=0$ for all $\nu$, so $y=0$ as the nonvanishing opens of the $c_\nu$ cover its support. Only the auxiliary maps of Theorem~\ref{thm:gxreturn} are used.

The maps \eqref{eq:gxfinitedetect} are right linear and respect the projections (Theorem~\ref{thm:gxtransport}), so the injection restricts to projected summands and \eqref{eq:gxfinitest} gives \eqref{eq:gxfiniteall} with $C(V,g)=\sum_i D(V_i(g))$, or $(\max_l|Z_l|)\sum_i b(V_i)$ if $d_D>0$. These jets depend only on $J$ over $K$ and the degrees of the fixed factorizations. Without projections the same proof gives the last assertion.
\end{proof}

\subsubsection{Growth with the germ degree}

\sectionopening{Here we use the one-point restriction of Section~\ref{sec:gxjets} to bound the length of the germs as the degree varies.}

For $d_D>0$ the preceding argument gives in addition
\begin{equation}\label{eq:gxgermcost}
              \ell\mathcal M(\mathcal F)_g
                  \le C t\,s_{b_0}(N)(1+\|g\|_1)^{D'} .
\end{equation}
Indeed fix a closed point $z\in Z_J$ (it exists as $Z_J\ne\emptyset$ is of finite type over $K$), use detection at $n=d(g)$ and \eqref{eq:gxfinite} for the thickening at $z$ with full measure, and note
\[
                 \dim_K\OO_{J,z}/\mathfrak m_z^n\le C_z n^{D'} .
\]
For a normalization coordinate $x_i$ (Proposition~\ref{prop:gxfree}) nonzero at $z$, the affine chart ring is finite over $K[y_j:j\ne i]$, $y_j=x_j/x_i$ (divide homogeneous generators over $S$ by powers of $x_i$). With monic $h_j$ over $K$ killing the image of $y_j$ in $\kappa(z)$, the quotient by the $h_j(y_j)^n$ has $K$-dimension at most the number of generators times $\prod_{j\ne i}(n\deg h_j)$; its localization at $z$ is a quotient (a finite dimensional commutative algebra is the product of its local factors) and surjects onto $\OO_{J,z}/\mathfrak m_z^n$. Substitution gives \eqref{eq:gxgermcost}. In any dimension \eqref{eq:gxfinitest} gives a finite bound for each fixed $g$.

\subsection{Gluing a full order by finitely many coloured equations}\label{sec:gxglue}

\sectionopening{In this subsection, we present each Frobenius thickening by finitely many equations compatible with the projections of Section~\ref{sec:gxearly}.}

We present each full Frobenius order exactly in terms of pieces with sheets, with a finite list of relative moves independent of the order; this implements the compatible restrictions of \textit{constantterm} \cite{GLN}. Coherent targets for the equations allow us to work separately on irreducible components, without assuming that a local sheet through a point extends over all components through it.

Reduced pairwise intersections do not suffice. On the lines $x=0$, $y=0$, $x=y$, the sections $0,0,x$ agree pairwise at the origin. A common lift would lie in $(x)\cap(y)=(xy)$ and hence restrict to an element of $(x^2)$ on the diagonal, impossible even locally at the origin. We therefore use the cokernel of simultaneous restriction with its nonreduced structure.

\subsubsection{A finite family detecting a coherent cokernel}

\sectionopening{Here we choose finitely many quotients that detect the cokernel of restriction to the components used in Section~\ref{sec:gxpatch}.}

Write $\mathcal I_0$ for the ideal of the reduced $Z_P$, with irreducible components $Z_i$ of ideals $\mathcal P_i$. Choose once a sheet on each $Z_i$ by specializing a choice at its generic point, as in Section~\ref{sec:gwlocal}. Define
\begin{equation}\label{eq:gxglue0}
     0\longrightarrow\OO_P/\mathcal I_0
       \xrightarrow{\ u\ }\bigoplus_i\OO_P/\mathcal P_i
       \xrightarrow{\ v\ }\mathcal Q\longrightarrow0
\end{equation}
by restriction and its cokernel. Injectivity uses $\mathcal I_0=\bigcap_i\mathcal P_i$.

For a coherent sheaf $\mathcal Q$ on a noetherian scheme with a finite affine cover, there are only finitely many points $x$ at which its localized socle
\[
             S_x=\{w\in\mathcal Q_x:\mathfrak m_x w=0\}
\]
is nonzero. Indeed, on an affine open choose $v\ne0$ in the nonzero finite module with maximal annihilator $\mathfrak p$; for $a\notin\mathfrak p$ maximality gives $\operatorname{Ann}(av)=\mathfrak p$, so $\mathfrak p$ is prime. Repeating in the quotient by the submodule generated by $v$ gives, by the ascending chain condition, a finite filtration with quotients by primes. By left exactness of taking elements killed by the maximal ideal, a nonzero localized socle at $x$ forces a nonzero localized socle of some successive quotient, which for a quotient by a prime occurs only at that prime (domain). This proves finiteness. Moreover every nonzero coherent subsheaf has nonzero localized socle at one of these points: on a chart where it is nonzero, localize at the prime given by the maximal annihilator argument; the element survives and lies in the socle of the ambient stalk.

Take this finite list for the cokernel in \eqref{eq:gxglue0}. For each $x$ let $\mathfrak p_x$ be the ideal sheaf of its reduced closure $Y_x$, and choose $n_x$ with $S_x\cap\mathfrak m_x^{n_x}\mathcal Q_x=0$ (separation of the finite stalk, and stabilization of descending subspaces of the finite dimensional $\kappa(x)$-space $S_x$). With $v_i$ the components of $v$, set
\begin{equation}\label{eq:gxglueq}
       \mathcal Q(x)=\mathcal Q\Big/
          \left(\mathfrak p_x^{n_x}\mathcal Q+
                   \sum_{i:\,x\notin Z_i}\operatorname{im}v_i\right).
\end{equation}
It is supported on $Y_x$, and the extra summands vanish at $x$, so $\mathcal Q\to\mathcal Q(x)$ is injective on $S_x$. Consequently
\[
                            \mathcal Q\ \longrightarrow\
                                  \bigoplus_x\mathcal Q(x)
\]
is injective, as otherwise its coherent kernel would have nonzero localized socle at a listed point. The block from component $i$ to $\mathcal Q(x)$ is nonzero only if $x\in Z_i$, so $Y_x\subseteq Z_i$. Choose a sheet on $Y_x$; by specialization from $x$ it differs from the restricted $i$-sheet by one move $\gamma_{xi}$ on all of $Y_x$. If $\mathcal Q=0$ the list is empty.

\subsubsection{Exactness at every order}

\sectionopening{Here we prove exactness of the restriction diagram after the Frobenius pullbacks used in Section~\ref{sec:gxpatch} (Lemma~\ref{ed:orderglue}).}

\begin{lemma}\label{ed:orderglue}
For $R=p^e$ denote pullback by the $e$-fold absolute Frobenius on $P$ by $F_R^*$. We obtain an exact diagram through its middle term,
\begin{equation}\label{eq:gxglue}
   0\longrightarrow\OO_P/\mathcal I_0^{[R]}
       \longrightarrow\bigoplus_i\OO_P/\mathcal P_i^{[R]}
       \xrightarrow{\ \partial_R\ }\bigoplus_x F_R^*\mathcal Q(x).
\end{equation}
The diagrams for different $R$ admit compatible reduction maps on all three terms.

\end{lemma}
\begin{proof}
The Frobenius is flat at points of $Z_P$ (local bases of Section~\ref{sec:gfrobframes}, iterated), all sheaves vanish elsewhere (the absolute Frobenius is the identity on spaces), and pullback replaces each ideal by its Frobenius power; so exactness follows from \eqref{eq:gxglue0} and the injection above.

For increasing $R$ there are reductions on the left and on the component terms. On the right use the presentation \eqref{eq:gxglueq} after pullback: the cokernel of the order-$R$ restriction maps onto that for a smaller order, carrying omitted columns to the corresponding columns and respecting the ideals $(\mathfrak p_x^{n_x})^{[R]}$. This gives compatible reductions on these targets without a natural map between arbitrary Frobenius pullbacks.
\end{proof}

The functor $V\mapsto\mathcal N_V(\mathcal F)_g$ preserves exactness through the middle (Theorem~\ref{thm:gxtorsupport} and left exactness of sections). Write $H_{[R]}$ for the full Frobenius restriction and put
\[
     X_{i,R}=\mathcal N_{\OO_P/\mathcal P_i^{[R]}}(\mathcal F),
       \qquad Y_{x,R}=\mathcal N_{F_R^*\mathcal Q(x)}(\mathcal F).
\]
Hence
\begin{equation}\label{eq:gxglueker}
 0\longrightarrow H_{[R]}(\mathcal F)_g
       \longrightarrow\bigoplus_i(X_{i,R})_g
       \xrightarrow{\ (\partial_{xi,R})\ }\bigoplus_x(Y_{x,R})_g .
\end{equation}
This holds in $\mathcal S(T)$ and after all exact additive coefficient changes, compatibly with scalar multiplication, spectator arrows and reductions. On the two sums take the projections of Theorem~\ref{thm:gxtransport} separately on each summand (vertex). Blocks with $x\notin Z_i$ vanish, and for the others
\begin{equation}\label{eq:gxgluemove}
                   \partial_{xi,R}K_{C'}
                        =K_{\gamma_{xi}C'}\partial_{xi,R}.
\end{equation}
Reductions within one vertex involve the trivial move, and no sheet on the whole kernel is chosen. For fixed $R,g$ the ranks on the individual vertices satisfy \eqref{eq:gxfiniteall} with constants independent of the arc data, and \eqref{eq:gxglueker} holds in all grades at once with the same graded maps.

\subsubsection{Extra restrictions on the same finite diagram}

\sectionopening{Here we include restriction to a prescribed quotient in the finite equations used in Section~\ref{sec:gxpatch}.}

Let $\OO_P/\mathcal J$ be a prescribed quotient supported in $Z_P$, possibly meeting several components, with a specified sheet on its support. For all sufficiently large $R$,
\begin{align}
   \mathcal I_0^{[R]}&\subseteq\mathcal J,\label{eq:gxglueincl}\\
   \OO_P/\mathcal J&\lhook\joinrel\longrightarrow
        \bigoplus_i\OO_P/(\mathcal J+\mathcal P_i^{[R]}).
                                                   \label{eq:gxglueextra}
\end{align}
The first holds as a fixed power of $\mathcal I_0$ lies in $\mathcal J$ (finite generation) and $\mathcal I_0^{[R]}\subseteq\mathcal I_0^R$. The second is the case $V=\OO_P/\mathcal J$ of the following, for coherent $V$ supported on $Z_P$:
\[
                V\ \lhook\joinrel\longrightarrow\
                         \bigoplus_i V/\mathcal P_i^{[R]} V
                        \qquad(R\text{ sufficiently large}).
\]
For each of the finitely many points $x$ with nonzero localized socle of $V$ (as in the proof of \eqref{eq:gxglueq}) choose a component $Z_i\ni x$; then $(\mathcal P_i^{[R]} V)_x\subseteq\mathfrak m_x^R V_x$ meets the socle trivially for large $R$ (separation and finite dimensionality of the socle). For $R$ above a common bound, a nonzero coherent kernel would have nonzero localized socle at a listed point, which is impossible by the chosen component there. This proves the assertion, hence \eqref{eq:gxglueextra}.

Adjoin the extra restriction as a variable and, for each $i$, the equation that the new entry and the $i$-th entry have equal restrictions to the $i$-th term on the right of \eqref{eq:gxglueextra}, split into clopen parts with fixed relative move as in Theorem~\ref{thm:gxtransport}, using the sheet of the extra restriction; this list is finite and independent of the order, the underlying closed sets being fixed. By \eqref{eq:gxglueincl} every old solution extends by restriction, uniquely by \eqref{eq:gxglueextra}, tensor exactness and left exactness of sections; so the enlarged kernel is canonically the old one, with new entry the required restriction. Finitely many extra restrictions are treated separately at a common order, with no relations between pairs of extra entries.

For instance the extra variable may be a single-point jet at a closed $z\in Z_J$ (via its closure, with a sheet there), which for large $R$ can also be read from a component containing that closure. If the jet order is detecting, \eqref{eq:gxonejet} identifies its image on the solution space with the germ object in that grade. By \eqref{eq:gxjetcost} both orders can be fixed before the arc and spectator. Only images on a finite kernel are involved, not surjectivity onto tuples of point jets.

\subsection{Compatibility of all the restrictions}\label{sec:gxpatch}

\sectionopening{In this subsection, we use the diagrams of Section~\ref{sec:gxglue} to recover a germ from its compatible restrictions.}

We express a prescribed map on germs by finite equations of controlled rank, and prove existence and uniqueness for compatible systems indexed by the pieces; the latter needs an argument since a block of \eqref{eq:gxglue} may map into a noncyclic coherent sheaf.

A \emph{patch} is a quotient $\OO_P/\mathcal J$ with support in $Z_P$ and a chosen sheet on its support. Restrictions are the quotient maps for inclusions of ideals; if the sheets differ by a constant move on the smaller support, the restriction intertwines the projections by this move. Restrictions remain ordinary maps, the move entering only the action on colours; so patches with equal quotient and sheets differing by a constant move compare by the identity.

\subsubsection{A prescribed map on germs}

\sectionopening{Here we express a prescribed map on germs by the finite equations of Section~\ref{sec:gxglue}.}

Let $V$ be coherent on a piece with a chosen sheet (possibly twisted) and $j:\OO_P\to V$ any map. Define
\[
               j_g:\mathcal M(\mathcal F)_g\longrightarrow
                                      \mathcal N_V(\mathcal F)_g
\]
by $1\otimes j$ on germs, extended uniquely by zero off $Z_J$, where the target is supported. For finitely many such maps and grades the construction below uses one order, set before the arc, scale and spectator.

In a fixed grade let $U,U'$ be the sums of variables and equations in \eqref{eq:gxglueker}, enlarged for each $j$ by the patch of $\mathcal J=\ker j$ with the sheet of $V$ and its equations from Section~\ref{sec:gxglue}, with the diagonal projections. There exist a finite set of moves $\Delta$, a map $d:U\to U'$ and maps
\begin{equation}\label{eq:gxpatchdef}
 \begin{gathered}
      d=\sum_{\gamma\in\Delta} d_\gamma,\qquad
            d_\gamma K_{C'}=K_{\gamma C'}d_\gamma,\\
      q:\ker d\longrightarrow\mathcal M(\mathcal F)_g,\qquad
      r_j:U\longrightarrow\mathcal N_V(\mathcal F)_g,\qquad
            r_jK_{C'}=K_{C'}r_j,\\
                  q\text{ is split onto},\qquad
                  r_j|_{\ker d}=j_g q .
 \end{gathered}
\end{equation}
Moreover
\begin{equation}\label{eq:gxpatchcost}
      r(K_{C'}\mid U)+r(K_{C'}\mid U')
                      \le C t\,s_{b_0}(N)\,\mu(C')
\end{equation}
with $C,\Delta$ fixed before the same choices; no projection on the germ object is assumed.

Indeed $d$ is the matrix of the enlarged equations, its blocks (with signs) grouped by the moves of \eqref{eq:gxgluemove} and of the extra restrictions; $r_j$ is the projection to the extra entry followed by the same-sheet map $\OO_P/\mathcal J\to V$. Choose a full order $m$ detecting the given grades with $\mathcal I_0^m$ killing all $j$, and $R$ so large that the enlarged system of Section~\ref{sec:gxglue} works for each map $j$ and reduction of its kernel $H_{[R]}(\mathcal F)_g$ to order $m$ factors through the germ as in \eqref{eq:gxjetimage}. This factorization is $q$, split by the full restriction to order $[R]$ followed by inclusion of the extra entries. The entries on $\OO_P/\mathcal J$ are taken after restriction to order $m$, giving the last identity in \eqref{eq:gxpatchdef}, and the sum of the finitely many bounds of Proposition~\ref{prop:gxfinite} gives \eqref{eq:gxpatchcost}. Thus the move required for $r_j$ in \eqref{eq:gxpatchdef} is imposed independently of the component sheets.

\subsubsection{Gluing a family indexed by all patches}

\sectionopening{Here we combine the finite determination of Section~\ref{sec:gxjets} with compatibility on all the pieces to prove existence and uniqueness.}

\begin{theorem}\label{thm:gxpatch}
Fix a grade $g$. In the right module realization let an element $y_{\mathcal J}$ be given on every patch, with the chosen sheet understood in the index. Suppose the elements agree under every restriction for which the change of sheet on the smaller support is one constant move. There is a unique element of $\mathcal M(\mathcal F)_g$ inducing the prescribed family.

The assertion holds also in any module realization obtained by applying an exact additive functor to the coefficient objects and their maps, with the germ object changed by that functor.
\end{theorem}
\begin{proof}
The entries on the components at order $[R]$, with the sheets of \eqref{eq:gxglue0}, satisfy \eqref{eq:gxglueker}. For the equation indexed by $x$ put
\[
             \mathcal L=(\mathfrak p_x^{n_x})^{[R]},\qquad
                           W=F_R^*\mathcal Q(x).
\]
Then $\operatorname{Supp}\OO_P/\mathcal L=Y_x$, $\mathcal LW=0$, and for $x\in Z_i$ the sheaf map in that equation factors as
\[
   \OO_P/\mathcal P_i^{[R]}\longrightarrow
       \OO_P/(\mathcal P_i^{[R]}+\mathcal L)
                               \xrightarrow{\ a_i\ } W .
\]
The middle term is a patch on $Y_x$; restriction to it from $\OO_P/\mathcal L$ keeps the sheet and from component $i$ involves the move $\gamma_{xi}$, so the two entries agree there by hypothesis. The sum of the composites
\[
         \OO_P/\mathcal L\longrightarrow
               \OO_P/(\mathcal P_i^{[R]}+\mathcal L)
                                  \xrightarrow{\ a_i\ } W
                          \qquad (i\text{ with } x\in Z_i)
\]
is zero: precomposed with the sheaf epimorphism $\OO_P\to\OO_P/\mathcal L$ it becomes simultaneous restriction followed by the $x$-component of the map in \eqref{eq:gxglue} (the other blocks being zero), which vanishes. Applying the additive section construction to this identity of maps and evaluating on the common entry gives exactly the required equation on the component entries, with no cancellation of an epimorphism on global sections.

By \eqref{eq:gxglueker} there is a unique full entry $w_R$ at each order $[R]$, and the $w_R$ are compatible since their component entries are and the map to these is injective. By \eqref{eq:gxjetimage}, each $w_R$ at a detecting order is the reduction of $w_{R'}$ for sufficiently high $R'$, hence the restriction of a germ; injectivity at a common detecting order identifies these germs, and reduction gives all remaining entries. For any other patch with its prescribed sheet apply \eqref{eq:gxglueextra} at sufficiently high $R$: the restrictions of its entry to the summands agree with those of the component entries (on a clopen summand use as patch the quotient of $\OO_P$ onto that direct factor, with the restricted sheet, where both changes of sheet are constant), so injectivity in \eqref{eq:gxglueextra} after tensor and sections gives equality with the entry of the germ. This proves existence; uniqueness follows from the component entries.

Each use of compatibility, zero sums of maps, kernels and detecting restrictions is finite, so the proof after an exact additive change is identical on the images of these diagrams; no coefficient object for the product over all patches is needed.
\end{proof}

For data at finitely many vertices and a direct sum of exact additive functors on them, the assertion holds coordinatewise, hence in the sum (add the unique preimages). In \eqref{eq:gxpatchdef} a common order and common moves serve for the sum, as orders, pieces and relative sheets depend only on the fixed grades and maps $j:\OO_P\to V$ on the original geometry.

\subsection{The ordered cover and the additional projective factor}\label{sec:gxordered}

\sectionopening{In this subsection, we order the roots of the binary form defining the parameters of Section~\ref{sec:gxgeneric} and adjoin a projective factor.}

We realize the parameter construction on the incidence $P$ of \eqref{eq:gincidence} using one binary form of degree $s\ge1$ (unrelated to the number of factors of a spectator). Its ordered splitting is the construction used for phase comparison in Section~\ref{sec:glsheaf}; here we also track the old homogeneous ring and the lifts at the vertices of a grid.

\subsubsection{The cover with its grading}

\sectionopening{Here we describe the grading on the ordered cover needed for the change of degrees in Section~\ref{sec:gxspread}.}

The morphism $(\mathbb P^1)^s\to\mathbb P^s$ sends the ordered pairs $[X_i:Y_i]$ to the coefficients of $\prod_i(X_i+vY_i)$ in increasing powers of $v$; it is everywhere defined, as a product of nonzero polynomials over a field is nonzero. Let
\[
                Q=P\times_{\mathbb P^s}(\mathbb P^1)^s,
             \qquad \mathscr X=Q\times_k\mathbb P^n,\qquad
                f:\mathscr X\longrightarrow P,
\]
using $\sigma$ on $P$, with $n\ge0$ and coordinates $U_0,\ldots,U_n$ on $\mathbb P^n$. In degrees, $T$ is the degree of $\mathcal T=\sigma^*\OO(1)$. With $e_i$ the degrees of the $s$ pairs and $e_U$ the extra degree, use
\begin{equation}\label{eq:gxordered}
 \begin{split}
   G_{\mathscr X}&=
     (G_P\oplus\textstyle\bigoplus_i\Z e_i)/
                \langle\textstyle\sum_i e_i-T\rangle\ \oplus\ \Z e_U,\\
   A_{\mathscr X}&=A[X_i,Y_i,U_j]/
        \left(\prod_{i=1}^s(X_i+vY_i)=\sum_{\nu=0}^s B_\nu v^\nu\right).
 \end{split}
\end{equation}
The ideal is generated by the coefficients in $v$; the relation $\sum_ie_i=T$ uses the canonical identification of lines pulled back from $\mathbb P^s$. Eliminating $e_1$ shows that $f_G:G_P\to G_{\mathscr X}$ is injective with free cokernel. Let $f^\#$ be the map on homogeneous rings.

\begin{proposition}\label{prop:gxordered}
The projection $Q\to P$ is finite locally free of rank $s!$. The morphism $f$ is flat. The presentation \eqref{eq:gxordered} on the opens of the base with trivializations and with nonvanishing coordinates in each projective factor gives the full graded chart rings of $\mathscr X$. The maps of the corresponding full chart rings are flat over the base charts.
\end{proposition}
\begin{proof}
For $c\in k$ work over the open where $\sum_\nu B_\nu c^\nu$ generates $\mathcal T$; these cover, as a polynomial of degree $\le s$ vanishing at $s+1$ points is zero. Substituting $c+v$ for $v$, the new leading entries $X_i'=X_i+cY_i$ are nonvanishing on the inverse image, with product the new constant coefficient $B'_0$. Trivialize the line by $B'_0$ and put $w_i=Y_i/X_i'$, $b_\nu=B'_\nu/B'_0$; over an affine ring $R$ of the base the chart algebra is
\[
         R[w_1,\ldots,w_s]\big/
               (E_\nu(w)-b_\nu:1\le\nu\le s),
\]
with $E_\nu$ the elementary symmetric polynomials; in the affine coordinates $[1:w_i]$ these are the fibre product equations.

This algebra is obtained by adjoining a root of the monic polynomial
\[
                 t^s-b_1t^{s-1}+b_2t^{s-2}-\cdots+(-1)^s b_s,
\]
then a root of the quotient by the monic linear factor, and so on until the degree is exhausted: the iterated construction satisfies the coefficient equations, and conversely the equations give the factorization of this polynomial into the $t-w_i$, whence the intermediate relations by monic division; both homomorphisms fix the generators. By division with remainder the successive extensions are free of ranks $s,s-1,\ldots,1$, also where roots coincide; this proves the assertion on $Q\to P$. Affine charts of $\mathbb P^n$ add polynomial variables, so $f$ is flat.

On the full graded base chart ring $\prod_iX_i'$ is a unit; keep $X_2',\ldots,X_s'$ as independent Laurent variables and solve for $X_1'$, the remaining equations being those of the ratios above. On a chart of $\mathbb P^n$ use the ratios to the chosen coordinate and keep it as a Laurent variable. With the old trivializations these trivialize the line bundles in all independent degrees of \eqref{eq:gxordered}, proving the statement on full rings, with flatness by the same monic calculation; further restrictions of the chart are localizations. No assertion on irrelevant torsion in each graded piece is made.
\end{proof}

In particular $f_G H+\sum_i e_i+e_U$ is very ample on $\mathscr X$: $\mathscr X$ is closed in $P\times(\mathbb P^1)^s\times\mathbb P^n$ (equality of the two coefficient points), and the products of one coordinate from each factor, including the embedding coordinates of $P$, give a closed immersion, since on a product chart division by the product recovers the individual affine ratios and the image is projective, hence closed. This gives finite affine covers for cohomology.

\subsubsection{The ordered generic point}

\sectionopening{Here we identify the field of the ordered generic point over the parameter field of Section~\ref{sec:gxgeneric}.}

Over $J$ the cover is
\begin{equation}\label{eq:gxordfield}
      p:J^{\rm ord}=J\times_{\Spc K}\Spc K^{\rm ord}\longrightarrow J,
 \qquad
 K^{\rm ord}=K[w_1,\ldots,w_s]/(E_\nu(w)-t_\nu)_\nu .
\end{equation}
Here $B_0\ne0$ and the original ratios are used. The ring $K^{\rm ord}$ is a field: over $k[t_1,\ldots,t_s]$ the quotient is $k[w_1,\ldots,w_s]$ (eliminate the $t_\nu$), free of rank $s!$ by the monic calculation, so $k[t_1,\ldots,t_s]$ embeds, and inverting its nonzero elements gives a finite dimensional domain over $K$. Thus $K^{\rm ord}=k(w_1,\ldots,w_s)$ with $t_\nu=E_\nu(w)$; no averaging idempotent for the symmetric group is used.

A point of $Q$ lies over $J$ if and only if all $X_i\ne0$ and the $Y_i/X_i$ are algebraically independent over $k$: as $\prod_iX_i=B_0$, the $B_\nu/B_0$ are the elementary symmetric functions of the $Y_i/X_i$, which are integral over them, so both lists of $s$ elements have the same transcendence degree when $B_0\ne0$. The same criterion holds on $\mathscr X$, residue field extensions preserving polynomial identities and their failures.

\subsection{Reindexing the germs on the ordered cover}\label{sec:gxspread}

\sectionopening{In this subsection, we transport the graded germs of Section~\ref{sec:gxreturn} to the ordered cover by a change of degrees.}

Graph data are scalar germs
\[
              \zeta_0,\ldots,\zeta_n\in(\mathcal A_{\rm germ})_{L}
\]
of a common degree $L\in G_P$ without common zero along $Z_J$, represented on one neighbourhood where they generate the line of degree $L$. They define a graph over that neighbourhood of the generic fibre, unrelated to the birational projection graph of Section~\ref{sec:glifted}.

There are finitely many systems $(b;a_0,\ldots,a_n)$ with $b\in A$ homogeneous, $a_j\in A_{\deg b+L}$ and $b\zeta_j=a_j$, whose $b$ have no common zero on $Z_J$: at each point take from Theorem~\ref{thm:gquant} a denominator for degree $L$ nonzero there, whose products with the germs, and itself, lie in $A^\circ$; clear their finitely many homogeneous denominators in \eqref{eq:ggenring}, units on $J$ in these degrees; and take a finite covering sublist. In each system some $a_j$ is nonzero at every support point where $b\ne0$. For a fixed nonzero system the graph ideal in $A[U_0,\ldots,U_n]$ consists of the relations, homogeneous for the original degree and the $U$-degree, vanishing under $U_j=a_j$. It is independent of the system, as the tuples are proportional in the rational line and $A$ embeds in the homogeneous rational sections on $J$ by \eqref{eq:ggenring}.

\subsubsection{The action in the new grades}

\sectionopening{Here we define the homogeneous actions on the cover of Section~\ref{sec:gxordered} using a retraction of degree groups.}

Define a degree retraction
\begin{equation}\label{eq:gxretractdeg}
       \Delta f_G=1,\qquad \Delta e_1=T,\qquad
       \Delta e_i=0\ (i>1),\qquad \Delta e_U=L .
\end{equation}
Fix a vertex $\alpha$ of \eqref{eq:gxgrid} and abbreviate its ordered entries by $\xi_i=\xi_{i,\alpha_i}$. Take $\mathcal F=\mathcal E_{\mathbf a(\alpha),K}(N)$. Let $Y$ be $\mathcal M(\mathcal F)$ or any of the graded modules $\mathcal N_V(\mathcal F)$ for supported sheaves, including full orders. We write $\operatorname{Sp}_\alpha Y$ for the module with separate copies
\begin{equation}\label{eq:gxspread}
       (\operatorname{Sp}_\alpha Y)_b=Y_{\Delta b},\qquad
       X_1=B_0,\quad X_i=1\ (i>1),\quad
       Y_i=\xi_i X_i,\quad U_j=\zeta_j .
\end{equation}
On the right $Y_i$ is the second variable of pair $i$; old forms act by the original multiplication, and scalar germs act on a supported sheaf by restriction to a neighbourhood and zero off the support, with the stated degree shifts. By \eqref{eq:gxgrid} and the scalar action through $\lambda_{\mathbf a(\alpha)}$,
\[
                    B_0\prod_i(1+v\xi_i)
                                   =\sum_{\nu=0}^s B_\nu v^\nu .
\]
This gives all relations of \eqref{eq:gxordered}. The graph ideal kills the module: a homogeneous relation of $U$-degree $m$ evaluated at the $\zeta_j$ vanishes rationally after multiplication by $b^m$, hence as a scalar germ by integrality, with no cancellation of $b$ on the coefficient module.

The action commutes with the right $B_T$-action, is realized in the column category, and commutes with the graded maps of supported sheaves, spectator arrows and germ restrictions of Sections~\ref{sec:gxjets}--\ref{sec:gxpatch}: for each multiplication this is a finite comparison, checked at source and target orders large for both grades, by uniqueness at a common detecting order. On a supported sheaf with a sheet the projections commute with the new operations: on $P$ they commute with $\mathscr K$ (right linearity and centrality), hence with $K$, and on $J$ they are sheaf maps by the affine description in \eqref{eq:gxgen}, hence commute with the $\zeta_j$ locally and on sections (equivalently, divide by the denominators of the finite list where they are units). The move laws \eqref{eq:gxgluemove} persist. Shifts by $\ker\Delta$ identify the corresponding copies compatibly with the action: a graded periodicity, with no invertibility assertion for all homogeneous forms.

\subsubsection{Saturation by generating lists}

\sectionopening{Here we prove saturation of the reindexed germs by restriction to the neighbourhoods of Section~\ref{sec:gxreturn}.}

For a subset $T'$ of a scheme with the given homogeneous coordinates, call a graded module $W$ \emph{saturated along $T'$} if for each grade $b$ and each finite homogeneous list $r_i$ with no common zero on $T'$ the sequence
\begin{equation}\label{eq:gxspreadsat}
   0\longrightarrow W_b
    \xrightarrow{\ (r_i)\ }\bigoplus_i W_{b+d_i}
    \xrightarrow{\ \partial\ }\bigoplus_{i<j}W_{b+d_i+d_j},
       \quad d_i=\deg r_i,\quad
       (\partial x)_{ij}=r_jx_i-r_ix_j
\end{equation}
is exact through the middle (repetitions allowed). The germs on $J$ are saturated along $Z_J$: on a common neighbourhood divide by the $r_i$ on their nonvanishing opens and glue; likewise for supported sheaves on their support, with zero elsewhere.

\begin{proposition}\label{prop:gxspread}
Every module \eqref{eq:gxspread} is saturated along $f^{-1}Z_J$ in $\mathscr X$, where $Z_J$ is viewed in $P$ by the generic localization. In particular it is saturated along $f^{-1}Z_P$ and for lists covering the whole scheme.
\end{proposition}
\begin{proof}
By independence, $w_i\mapsto\xi_i$ extends the embedding of $K$ to $\lambda_\alpha^{\rm ord}:K^{\rm ord}\to\mathscr K$. Through it the sheaf on $J$ giving $Y$ ($\mathcal F$ or $\mathcal F\otimes V|_J$) is the direct image of a quasi-coherent $\mathcal B$ on $J^{\rm ord}$: over an affine ring $R$ let $R\otimes_K K^{\rm ord}$ act on the same module through its two commuting factors; this commutes with localization, and sections on inverse opens are the original sections, also for old twists with pulled-back lines.

Germs may be computed on neighbourhoods of $p^{-1}Z_J$, since inverse images of neighbourhoods of $Z_J$ are cofinal: $p$ is finite, hence closed (on an affine the image of a closed subscheme is the support of its finite direct image algebra, by Nakayama), so one removes the image of the complement of a given neighbourhood. For a supported sheaf, $\mathcal B$ is supported over $Z_J$.

On an open of $J^{\rm ord}$ containing $p^{-1}Z_J$, the ordered pairs and $[\zeta_0:\cdots:\zeta_n]$ (pulled back) define a morphism to $\mathscr X$ on which all $X_i$ are nonvanishing. Trivialize the line of pair $i>1$ by $X_i$, identify the first line with the parameter line by $X_1\mapsto B_0$ (compatibly with the product relation), and $\OO(1)$ of $\mathbb P^n$ with the line of degree $L$ by $U_j\mapsto\zeta_j$. Then the pulled-back lines and sections have the degrees and actions of \eqref{eq:gxretractdeg}--\eqref{eq:gxspread}; in particular $w_i$ acts on $\mathcal B$ by $\xi_i$. A list covering $f^{-1}Z_J$ pulls back to one covering $p^{-1}Z_J$, and division and gluing for $\mathcal B$ upstairs, whose sections and germs are those of \eqref{eq:gxspread} by the direct image and cofinality, give \eqref{eq:gxspreadsat} for every such list and grade.
\end{proof}

\subsection{Finite means of the reindexed modules}\label{sec:gxmean}

\sectionopening{In this subsection, we form finite weighted means of the modules constructed in Section~\ref{sec:gxspread}.}

We treat means in an arbitrary common target; additional conditions on means in a matching problem do not follow from the existence assertion below.

Let $\mathcal C$ be the column category of the first realization, over $\mathscr K$, and let $\mathcal D$ be an abelian category over $\mathscr K$ with additive nonnegative real length detecting zero. Ranks are lengths of images. Use a finite nonempty vertex set $A_0$ and numbers $\omega_\alpha\ge0$ with sum one. A mean here uses exact $\mathscr K$-linear functors $L_\alpha:\mathcal C\to\mathcal D$ of length scales $\omega_\alpha$, giving
\begin{equation}\label{eq:gxmean}
        \overline Y=\bigoplus_{\alpha\in A_0}
                              L_\alpha(\operatorname{Sp}_\alpha Y_\alpha)
\end{equation}
in each grade, with the induced actions and maps, the first realization being viewed in its split category $\mathcal S(T)$ of columns. For each weight list such functors exist with $\mathcal D=\mathcal C$ by Lemma~\ref{apd:scale}; \eqref{eq:gxmean} also applies to functors into larger targets. One family of functors serves all grades, data, patches and arrows of a given comparison.

\subsubsection{Characterization by ranks}

\sectionopening{Here we characterize the means used in Section~\ref{sec:gxrootfun} by their effect on ranks (Lemma~\ref{ed:meanrank}).}

\begin{lemma}\label{ed:meanrank}
An equivalent description is by one $\mathscr K$-linear additive functor $L:\prod_{\alpha\in A_0}\mathcal C\to\mathcal D$ with
\begin{equation}\label{eq:gxmeanrank}
              r\big(L((h_\alpha)_\alpha)\big)
                        =\sum_\alpha\omega_\alpha r(h_\alpha)
\end{equation}
for every tuple of arrows.
\end{lemma}
\begin{proof}
Exact functors preserve images and ranks add on direct sums, giving \eqref{eq:gxmeanrank}. Conversely, on identities \eqref{eq:gxmeanrank} gives the length formula. On a short exact sequence the two ranks are the lengths of the source and of the final target, also after $L$, so (length detecting zero) the images are injective and surjective, and for the resulting $A\xrightarrow f B\xrightarrow g C$, $gf=0$ and $\ell(\ker g/\operatorname{im}f)=\ell B-r(f)-r(g)=0$. Let $L_\alpha$ be $L$ on tuples zero outside coordinate $\alpha$; the coordinate inclusions and projections give $L\simeq\bigoplus_\alpha L_\alpha$, naturally in tuples of maps. A zero weight contributes only zero objects.
\end{proof}

Means with weights $\omega_{\eta,\alpha}$ into a common category, for $\eta$ in a second finite set, followed by a mean with weights $\lambda_\eta$, form by \eqref{eq:gxmeanrank} a mean with weights $\sum_\eta\lambda_\eta\omega_{\eta,\alpha}$, whose $\alpha$-coordinate is the sum over $\eta$ of the composites. By \eqref{eq:gxmeanrank}, a bound on the rank of the difference of two composites valid at all coordinates of positive weight persists, and so does a bound on $\ell\ker h+\ell\operatorname{coker}h=\ell X+\ell Y-2r(h)$ for $h:X\to Y$.

\subsubsection{The surviving finite equations}

\sectionopening{Here we show that the finite equations of Section~\ref{sec:gxjets} remain exact after taking means.}

Let $\overline{\mathcal M},\overline H_{[R]},\overline{\mathcal N}_V$ be \eqref{eq:gxmean} for germs, full orders and supported sheaves. For finitely many grades $b$ apply \eqref{eq:gxjetorders} in the degrees $\Delta b$ at a common pair of orders. Then:
\begin{enumerate}
\item In these grades the germ object is detected by a single closed-point jet and by a full order, \eqref{eq:gxjetimage} holds, the full-order objects are kernels as in \eqref{eq:gxglueker} (with extra entries when required), and compatible families on all patches in an exact module realization come from exactly one germ.
\item The modules are saturated along $f^{-1}Z_J$, the graph ideal kills them and the homogeneous annihilators of a coherent sheaf kill its corresponding module after pullback. Multiplication by $B_0$ and by each homogenization of a nonzero polynomial in $B_\nu/B_0$ is an isomorphism with its specified shift.
\item On a piece with sheet the projections on $\overline{\mathcal N}_V$ obey the same Boolean and move equations, and
\begin{equation}\label{eq:gxmeandensity}
       r\big(\overline K_{C'}\mid(\overline{\mathcal N}_V)_b\big)
         \le C(V,\Delta b)t\,s_{b_0}(N)\mu(C').
\end{equation}
The unprojected bounds and \eqref{eq:gxpatchdef}--\eqref{eq:gxpatchcost} persist with the same constants at the retracted grades.
\end{enumerate}
Indeed finite equations, exact diagrams and image comparisons pass through exact functors and finite sums; for all patches use Theorem~\ref{thm:gxpatch} coordinatewise, and for saturation Proposition~\ref{prop:gxspread}; the isomorphisms in the second assertion hold on $J$ by the defining localization; and the third follows from Proposition~\ref{prop:gxfinite} and \eqref{eq:gxmeanrank}, the bounds being uniform in the vertex with weights summing to one. This uses a common $N$, scale and disjoint list (Section~\ref{sec:gxgeneric}); for varying such data in a common source take the weighted sum of the bounds.

\subsubsection{Inversion and the root polynomials}

\sectionopening{Here we invert the nonzero multihomogeneous forms over $k$ on the cover of Section~\ref{sec:gxordered} and determine the polynomials annihilating $X_i^{-1}Y_i$.}

Let $D$ be a nonzero polynomial over $k$ in the ordered pairs, homogeneous in each pair. Then $D$, with its shift, is an isomorphism on the mean: on a summand the $X_i$ are invertible, and division by their powers leaves
\[
                         D(1,\xi_{1,\alpha_1},\ldots,1,\xi_{s,\alpha_s}),
\]
which is nonzero, as dehomogenization is injective in a fixed multidegree and the entries are independent over $k$ (here the coefficients of $D$ lie in $k$). Over $\mathscr K$, for a direction $i$ let $I_i$ be a finite set containing all $\alpha_i$ occurring with positive weight. Then
\begin{equation}\label{eq:gxrootkill}
                  \prod_{a\in I_i}(Y_i-\xi_{i,a} X_i)=0
\end{equation}
on the mean, as one factor vanishes on each contributing summand (both the plus sign in the splitting of the binary form and the minus sign here follow from $Y_i=\xi_{i,\alpha_i} X_i$). Thus $T_i=X_i^{-1}Y_i$, of degree zero, satisfies $\prod_{a\in I_i}(T_i-\xi_{i,a})=0$, with distinct roots as the grid entries are independent; the $T_i$ commute with each other and with every homogeneous action, identifying the appropriate grades. The operators
\begin{equation}\label{eq:gxrootproj}
               P_{i,a}=\prod_{\substack{c\in I_i\\c\ne a}}
                    \frac{T_i-\xi_{i,c}}{\xi_{i,a}-\xi_{i,c}}
\end{equation}
are orthogonal idempotents with sum $1$, since these polynomial identities hold at each listed root, hence modulo the product (monic division and the root bound for the remainder). The image of $P_{i,a}$ is the sum of the summands with $\alpha_i=a$, and all these operators commute with the projections on the patches, which commute with $X_i,Y_i$ and the scalars.

In particular, for two means with disjoint index sets in direction $i$, every map intertwining $T_i$ and the scalars is zero: the annihilating polynomial of the first kills the source but, by \eqref{eq:gxrootproj}, is invertible on every summand of the second. The same holds for any two objects with such annihilators and invertible $X_i$. Hence a comparison between such means must specify which ratios are intertwined; this gives no comparison in the other directions.

\section{The second lift and its Euler characteristic}

\subsection{The second Frobenius construction}\label{sec:gxrootfun}

\sectionopening{In this subsection, we construct the second Frobenius action on the means of Section~\ref{sec:gxmean} by solving homogeneous linear equations.}

The first lift (Section~\ref{sec:gwscale}) used ordinary sections and a quotient by length; the second applies words to solutions of linear equations. We construct these solutions as sheaf maps and bound division by fixed denominators. The construction by additive maps with a Frobenius law and the use of two shifts in the estimates are due to \textit{constantterm} \cite{GLN}.

\subsubsection{One coefficient functor for every order}

\sectionopening{Here we choose a common coefficient functor for all the modules of Section~\ref{sec:gxmean} at each order $r=p^e$.}

Keep the hypotheses of Section~\ref{sec:glifted} on the scalar and operator data. Assume the common target $\mathcal D$ in Section~\ref{sec:gxmean} is over $F_*$ in the sense of Section~\ref{apd:common}, with scalars $\mathscr K$. For $r=p^e$ apply Theorem~\ref{aph:labels} to $\mathcal D$ with the embedding $k\to\mathscr K$, $c\mapsto c^{1/r}$, followed by inclusion of constants, and compose the resulting scale-one functor with the change of scale in Lemma~\ref{apd:scale}. This gives exact $\mathscr K$-linear functors
\begin{equation}\label{eq:gxrootfun}
                    T_r:\mathcal D\to\mathcal D_r,\qquad
                     \ell(T_r U)=r^{-a}\ell U ,
\end{equation}
where $\mathcal D_r$ is a split system over $F_*$ and $a=\dim P$ (the total incidence). For each coloured object $U$ satisfying \eqref{apg:ac} there is a unital action $\rho_{U,r}$ of $V'$ on $T_rU$ with
\begin{equation}\label{eq:gxrootcolour}
 \begin{split}
       \rho_{U,r}(c)&=c^{1/r}1,\qquad
       \rho_{U,r}(d'_{C'})=T_r(K_{C'}),\\
       T_r(u)\rho_{U,r}(v)
                &=\rho_{U',r}(m_\gamma v)T_r(u)
                            \qquad(u:U\to U'\text{ of move }\gamma).
 \end{split}
\end{equation}
These survive the last change of scale (apply the functor to the endomorphisms). The scalar rule on $V'$ differs from $T_r(c1)=c1$ on the original category: all original $\mathscr K$-actions and their linear identities are retained, and only $c\in k$ ($k$ perfect) needs an $r$th root.

Use a fixed nonprincipal ultrafilter on $e\ge0$ and one functor $[\,\cdot\,]$ of Corollary~\ref{apd:limit} for these $\mathcal D_r$, with coefficient field $\mathscr K$ and scales one. It applies to every family below whose lengths are bounded on a member of the filter (checked before each use). Each $\mathcal D_r$ and the final target have the full exact column realization of Section~\ref{apd:actions}.

\subsubsection{The sheaf of the solutions}

\sectionopening{Here we realize the homogeneous solutions as sections of a sheaf on the space of Section~\ref{sec:gxordered}.}

Use $\mathscr X,f$ and $G_{\mathscr X}$ from Section~\ref{sec:gxordered}. Let $M$ be a graded $A_{\mathscr X}$-module with grades in $\mathcal D$, the original $k$-scalar operations agreeing with the inclusion in $\mathscr K$. Assume saturation \eqref{eq:gxspreadsat} along $f^{-1}Z_J$ (for instance, $M$ a mean of Section~\ref{sec:gxmean}). Spectator degrees are held fixed. Sheafify $T_rM$ on $\mathscr X$ grade by grade via its column realization. Then for each grade $b$
\begin{equation}\label{eq:gxrootsec}
                  (T_r M)_b
                         =H^0(\mathscr X,\widetilde{T_r M}(b)).
\end{equation}
Indeed, exactness preserves the finite saturation diagrams. The product coordinates of the embedding after Proposition~\ref{prop:gxordered} give affine charts trivializing all line bundles (alternatively, use the Laurent refinements of Section~\ref{sec:gwbase}); sections over such a chart are obtained by inverting that coordinate and taking the indicated grade. The full ring on that open inverts each factor of the product; its old part is the full graded chart of Section~\ref{sec:gpresentation}, and the other factors are presented as in Proposition~\ref{prop:gxordered}. On a refinement, homogeneous units in all basis degrees identify each homogeneous piece of a module with its degree-zero part; the affine equalizer gives the same on the whole product chart.

Thus a global section is $(m_i/z_i^N)_i$ on the finitely many charts, with product coordinates $z_i$ and a common $N$. On overlaps $(z_iz_j)^{N'}(z_j^N m_i-z_i^N m_j)=0$; replacing $(N,m_i)$ by $(N+N',z_i^{N'}m_i)$ gives the equations of \eqref{eq:gxspreadsat} for the list $(z_i^N)$, hence a global element in the original grade. If it vanishes on all charts, enlarging $N$ once more and injectivity in \eqref{eq:gxspreadsat} show that it is zero. This proves \eqref{eq:gxrootsec}.

For a residual degree $\rho\in G_P$ put
\begin{equation}\label{eq:gxroothom}
     \mathcal B_{\rho,r}=F_*^e L_{-\rho}\quad\text{on }P,\qquad
     \mathcal R_{\rho,r}(M)_b=
         \Hom_{\mathscr X}\big(f^*\mathcal B_{\rho,r},
                                      \widetilde{T_r M}(b)\big).
\end{equation}
Here $F$ is absolute Frobenius on $P$, and $\Hom_{\mathscr X}$ denotes $\OO_{\mathscr X}$-linear sheaf maps, with the right coefficient action on values. The sheaf $\mathcal B_{\rho,r}$ is coherent since $F$ is finite (Section~\ref{sec:gfrobframes}); in line bundle trivializations its sections are the original ones with $x\cdot y=x^r y$. Consequently
\begin{equation}\label{eq:gxrootval}
        H^0(P,\mathcal B_{\rho,r}(g))
                         = H^0(P,L_{rg-\rho})
                   \quad\text{with } c\cdot y=c^r y\quad(c\in k).
\end{equation}
The same holds for $H^j$ ($j>0$) by the affine complex; as $k$ is perfect, all $\dim_k$ are unchanged.

\subsubsection{A presentation in two consecutive degrees}

\sectionopening{Here we present the solutions in two consecutive degrees using the saturation proved in Section~\ref{sec:gxspread}.}

Choose $h$ homogeneous coordinates $z_1,\ldots,z_h$ for the very ample embedding by $H$ on $P$. Let $S=k[Z_1,\ldots,Z_h]$ be the free polynomial ring (no relations imposed), with $Z_i\mapsto z_i$. Fix $m\ge h$, and for a coherent sheaf $E$ on $P$ write
\[
                      B(E,r)=\bigoplus_{l\ge m}
                           H^0(P,F_*^e E(lH)).
\]
Here the twist is taken \emph{after} Frobenius direct image, so $Z_i$ acts by $z_i^r$ on the original sections, with scalars as in \eqref{eq:gxrootval}.

\begin{lemma}\label{lem:gxrootpres}
Fix $E$. For all sufficiently large $r$, $B(E,r)$ is generated over $S$ in degree $m$, and the relations on any basis of $B(E,r)_m$ are generated in degree $m+1$ by at most $hb_r$ elements, where $b_r=\dim_k B(E,r)_m$. For fixed $r$ the same holds after enlarging $m$.
\end{lemma}
\begin{proof}
By \cite[Lemma~16.1(4), pp.~42--43]{Coh}, $H^i(P,E(rlH))=0$ for $i>0$ and $rl$ large: for $r$ large this holds for all $l\ge1$, and for fixed $r$, after enlarging $m$, for all $l\ge m+1-h$. Since $z_1,\ldots,z_h$ generate $H$, their Koszul complex with coefficients in $F_*^eE$, ending in twist $lH$, is locally split exact.

For $l>m$ all its terms have no higher cohomology, so its section complex is exact (compute the double complex with an affine cover in both orders). Its last arrow gives generation in degree $m$ by induction on $l$. For $l>m+1$ its three rightmost terms are unchanged by truncation at $m$, so every relation $\sum_i Z_i u_i=0$ in $B(E,r)_l$ is a sum of pair relations on elements of degree $l-2$.

Put $P_0=S(-m)\otimes_k B(E,r)_m$ and $R_1=\ker(P_0\to B(E,r))$. For $l>m+1$ write $v\in(R_1)_l$ as $\sum_i Z_i v_i$ in $P_0$. By Koszul exactness and generation, lift the coefficients of the pair relations to $w_{ij}\in(P_0)_{l-2}$ with $w_{ii}=0$, $w_{ij}=-w_{ji}$ and $\bar v_i=\sum_j Z_j\bar w_{ij}$ in $B(E,r)$. Replace $v_i$ by $v_i-\sum_j Z_j w_{ij}$.

Then $\sum_i Z_i v_i$ is unchanged and $v_i\in R_1$ for all $i$. Since $(R_1)_m=0$, induction gives $R_1=S\cdot(R_1)_{m+1}$, and $\dim_k(R_1)_{m+1}\le\dim_k(P_0)_{m+1}=hb_r$.
\end{proof}

\begin{proposition}\label{prop:gxrootpres}
For each fixed $\rho,b$ and large $r$, \eqref{eq:gxroothom} is the kernel in the column category of a map
\begin{equation}\label{eq:gxrootpres}
             Y_m^{\,b_r}\longrightarrow Y_{m+1}^{\,l_r},
       \qquad Y_l=T_r(M_{b+l f_G H}),\qquad l_r\le h b_r,
\end{equation}
with $b_r$ as in Lemma~\ref{lem:gxrootpres} for $E=L_{-\rho}$. In particular, in \eqref{eq:gxroothom}, $\ell\,\mathcal R_{\rho,r}(M)_b=O(1)$ in $r$ for fixed $\rho,b,M$.
\end{proposition}
\begin{proof}
First compute degree-zero $S$-linear maps
\[
                    B(L_{-\rho},r)\longrightarrow
                                         \bigoplus_{l\ge m}Y_l
\]
in modules, with $Z_i$ acting on the target by $f^\# z_i$. By Lemma~\ref{lem:gxrootpres} such a map is a tuple of images of the basis vectors subject exactly to the relations, which gives \eqref{eq:gxrootpres}. These maps correspond to the sheaf maps in \eqref{eq:gxroothom}: on the open of $z_i$ a local section of $\mathcal B_{\rho,r}$ is $x/z_i^l$ with $l\ge m$ and $x$ a global section of the $lH$-twist (clear denominators on an affine cover as in Proposition~\ref{prop:gxfree}).

Send it on the inverse open to $(\text{image of }x)/(f^\#z_i)^l$, using \eqref{eq:gxrootsec}. This is well defined (two expressions agree after multiplying the numerators by a power of $z_i$) and linear over the chart ring, which is generated by the coordinate ratios since the $z_i$ give a closed embedding. On overlaps the two maps agree (use the product of the denominators), and they extend to the pullback by $a\otimes x\mapsto a\phi(x)$ in local trivializations. Conversely, pulling back global sections of each twist and evaluating the sheaf map gives the graded map. The two constructions are inverse by the fraction rule on every open; the verification uses sheaf maps on the whole inverse open, affine or not.

The identification respects the right action on the images of the generators, so the kernel, and its maps induced by graded arrows of $M$ and by multiplication in $A_{\mathscr X}$, lie in the full exact realization. For the finitely many exceptional $r$ enlarge $m$ by the lemma. Finally $b_r=O(r^a)$ by \eqref{eq:gwsize} (for $L_{-\rho}$ and $mH$), so the source of \eqref{eq:gxrootpres} has length $b_r r^{-a}\ell M_{b+m f_G H}=O(1)$.
\end{proof}

\subsubsection{The full additive law}

\sectionopening{Here we recover the additive law $\phi(x^r y)=f^\#x\,\phi(y)$ used to define the operators of Section~\ref{sec:gxword}.}

An element of \eqref{eq:gxroothom} equivalently gives an additive map $\phi:A\to T_rM$ with
\begin{equation}\label{eq:gxrootlaw}
 \begin{split}
     \phi(x^r y)&=f^\# x\,\phi(y),\\
     \phi(A_{rg-\rho})&\subseteq (T_r M)_{b+f_G g},\\
     \phi(A_l)&=0\qquad(l\notin rG_P-\rho).
 \end{split}
\end{equation}
To construct $\phi$, evaluate the sheaf map via \eqref{eq:gxrootval} on homogeneous elements of $A_{rg-\rho}$ ($g$ is unique since the lattice is free), and put $\phi=0$ on the other grades. For homogeneous $x,y$ the first equation is linearity of the sheaf map for the Frobenius module structure, as $\deg(x^ry)\equiv\deg y\bmod rG_P$; additivity of the $r$th power gives the general case.

Conversely, restrict $\phi$ to the degrees $rlH-\rho$ with $l$ so large that these pieces are all the sections (\eqref{eq:gwfill}). Since $\phi(c^ry)=c\phi(y)$, this is the graded $S$-linear map of \eqref{eq:gxrootpres}, with the lemma applied from this higher degree. For agreement on homogeneous $y\in A_{rg-\rho}$, take a generating list of forms $x\in A_{lH-g}$, $l$ large (Section~\ref{sec:gpresentation}): the values on all $x^ry$ agree, so the two values on $y$ agree after multiplication by every $f^\#x$; these cover, so \eqref{eq:gxspreadsat} gives equality. In particular maps in all degrees are determined on a single ray.

\subsection{Division by an unpowered denominator}\label{sec:gxresidual}

\sectionopening{In this subsection, we prove that division by a fixed homogeneous element on the solutions of Section~\ref{sec:gxrootfun} has defect $O(r^{-1})$.}

Fix a nonzero homogeneous $t\in A_\tau$. We have the maps
\begin{equation}\label{eq:gxrootdenom}
        R^t_{\rho,r}:\mathcal R_{\rho,r}(M)_b
                    \longrightarrow\mathcal R_{\rho+\tau,r}(M)_b
\end{equation}
given by precomposition with $f^*(t:\mathcal B_{\rho+\tau,r}\to\mathcal B_{\rho,r})$, with no shift of $b$. The defect of an arrow $u$ is
\[
                        D(u)=\ell\ker u+\ell\operatorname{coker}u .
\]

\begin{theorem}\label{thm:gxres}
For fixed $\rho,t,b,M$ one has $D(R^t_{\rho,r})=O(r^{-1})$. In particular the family gives an isomorphism
\begin{equation}\label{eq:gxreslimit}
    R^t_\rho:\mathcal R_\rho(M)\xrightarrow{\ \sim\ }\mathcal R_{\rho+\tau}(M),
             \qquad
     \mathcal R_\rho(M)_b=\big[\mathcal R_{\rho,r}(M)_b\big].
\end{equation}
These maps are graded, natural in $M$, and satisfy $R^{t'}_{\rho+\tau}R^t_\rho=R^{tt'}_\rho$ for homogeneous $t'\ne0$.
\end{theorem}
\begin{proof}
Since $P$ is integral we have an exact sequence of coherent sheaves on $P$,
\[
      0\longrightarrow L_{-\rho-\tau}\xrightarrow{\ t\ }L_{-\rho}
                           \longrightarrow E_t\longrightarrow0,
\]
where $E_t=0$ or $\dim\operatorname{Supp}E_t\le a-1$. For $r$ large, \eqref{eq:gxrootval} and high vanishing for the first sheaf give an exact sequence of graded $S$-modules in degrees $\ge m$,
\begin{equation}\label{eq:gxresmodules}
              0\longrightarrow B_1\longrightarrow B_0
                             \longrightarrow B_t\longrightarrow0 .
\end{equation}
Here $(B_1,B_0,B_t)=(B(L_{-\rho-\tau},r),B(L_{-\rho},r),B(E_t,r))$ (not the parameter coordinates), and Lemma~\ref{lem:gxrootpres} applies to all three with the same $m$. Put $d_r=\dim_k(B_t)_m=O(r^{a-1})$ (\eqref{eq:gwsize}). With $Y_\bullet$ as in \eqref{eq:gxrootpres}, $R^t_{\rho,r}$ is restriction of degree-zero maps $B_0\to Y_\bullet$ to $B_1$. Its kernel consists of maps from $B_t$, determined by the images of $d_r$ generators, so $\ker R^t_{\rho,r}\hookrightarrow Y_m^{d_r}$.

For the cokernel (values on lifts are not canonical) take $d_r$ generators of $B_t$ in degree $m$, $l_r'\le hd_r$ generating relations in degree $m+1$, and lifts of the generators to $B_0$. The relations evaluated on the lifts give $v_j\in(B_1)_{m+1}$. For a degree-zero map $u:B_1\to Y_\bullet$ form
\begin{equation}\label{eq:gxresobstruction}
    (u(v_j))_j\bmod\operatorname{im}
           \left(Y_m^{d_r}\longrightarrow Y_{m+1}^{\,l_r'}\right),
\end{equation}
where the arrow evaluates the relations on proposed values for the lifts. If $u$ extends, the class vanishes (use the values of the extension). Conversely, if it vanishes, choose values on the lifts with these entries; with $u$ they define a map on $B_1\oplus(\text{free module on the lifts})$. The kernel of this presentation of $B_0$ is generated by the lifted relations corrected by $-v_j\in B_1$: a relation projects to one on $B_t$, and subtracting the corresponding combination of corrected relations leaves a relation in $B_1$ alone, which is zero since $B_1\hookrightarrow B_0$. Hence $u$ extends.

The obstruction is right linear and embeds $\operatorname{coker}R^t_{\rho,r}$ into the quotient in \eqref{eq:gxresobstruction}. As the column realization is full and exact, both bounds hold for lengths in $\mathcal D_r$; by \eqref{eq:gxrootfun},
\begin{equation}\label{eq:gxrescost}
        D(R^t_{\rho,r})\le
        d_r r^{-a}
        \big(\ell M_{b+m f_G H}+h\ell M_{b+(m+1)f_G H}\big).
\end{equation}
Since $d_rr^{-a}=O(r^{-1})$, $D(R^t_{\rho,r})=O(r^{-1})$. Both families are bounded (Proposition~\ref{prop:gxrootpres}), so \eqref{apd:limitformula} and exactness give \eqref{eq:gxreslimit}. Naturality and composition hold before the limit, by precomposition.
\end{proof}

The isomorphism \eqref{eq:gxreslimit} shifts the residual degree $\rho$ by $\tau$. Central multiplication by $f^\#t$ is instead $t^r$ on the arguments of \eqref{eq:gxrootlaw} and shifts $b$ by $f_G\tau$. For example, on $k[z]/(z^r)$ one has $\dim\ker z=\dim\operatorname{coker}z=1$ while $z^r=0$: division by a residual denominator does not invert a central equation on its own zero locus.

\subsection{Two fixed shifts for the comparison}\label{sec:gxrootframe}

\sectionopening{In this subsection, we compare the functor of Section~\ref{sec:gxrootfun} with the original module using two fixed shifts.}

We give a second presentation of $\Theta=\mathcal R_0$, with two shifts independent of the denominators of words, and comparison maps in both directions with the original module after a change of coefficients.

\subsubsection{A fixed number of trivializations}

\sectionopening{Here we give a presentation of the solutions of Section~\ref{sec:gxrootfun} with a fixed number of local trivializations.}

Use the $h_f$ forms $t_i\in A_H$ of Section~\ref{sec:gfrobframes} (zero forms discarded), so that $Z_P\subseteq\bigcup_i\{t_i\ne0\}$. Put
\[
                 A_f=f_G(2H),\qquad d_i=t_i^4,\qquad a=\dim P.
\]
In this subsection take $\mathcal B=\mathcal B_{0,r}$. For each $i$, \eqref{eq:gframeq} gives $r^a$ pairs of maps
\[
        v_{i\beta}: L_{-2H}\longrightarrow\mathcal B,\qquad
        \theta_{i\beta}:\mathcal B\longrightarrow L_{2H}.
\]
Here the $v_{i\beta}$ correspond via \eqref{eq:gxrootval} to the sections $V_{\beta,r}$ of degree $2rH$, and, with the indicated line shifts,
\begin{equation}\label{eq:gxrootframe}
     \sum_\beta v_{i\beta}\theta_{i\beta}=d_i 1_{\mathcal B},
       \qquad
     \theta_{i\beta}v_{i\lambda}=\delta_{\beta\lambda}d_i .
\end{equation}
The first identity is \eqref{eq:gframeq} as a map to $\mathcal B(4H)$ (the scalar action on $\mathcal B$ uses $r$th powers). At the generic point $\operatorname{rank}\mathcal B=r^a$ by the bases of Section~\ref{sec:gfrobframes}, so both matrices are square there and, as $d_i\ne0$, the first identity implies the second. The entries of the second identity are sections of $L_{4H}$, so it holds everywhere by integrality. By fullness of the pure degrees, $\theta_{i\beta}v_{j\lambda}\in A_{4H}$ for all $i,j$.

\begin{proposition}\label{prop:gxrootframe}
The space $\mathcal R_{0,r}(M)_b$ is identified by evaluation on the $v_{i\beta}$ with the solutions of
\begin{equation}\label{eq:gxrootmatrix}
 \begin{split}
       &m_{i\beta}\in T_r M_{b+A_f},\\
       &(f^\#d_i)m_{j\lambda}
          =\sum_{\beta} f^\#(\theta_{i\beta}v_{j\lambda}) m_{i\beta}
                         \quad\text{in }T_r M_{b+3A_f},
                         \quad i,j,\lambda .
 \end{split}
\end{equation}
This is a kernel presentation in $\mathcal D_r$, natural in graded central arrows of $M$.
\end{proposition}
\begin{proof}
Let $W=T_rM$; pullbacks of scalar maps are suppressed. A sheaf map $\phi:f^*\mathcal B\to\widetilde W(b)$ satisfies the equations by \eqref{eq:gxrootframe} and \eqref{eq:gxrootsec}. Conversely, for a solution put
\[
             U_i=\sum_\beta m_{i\beta}\theta_{i\beta}:
                     f^*\mathcal B\to\widetilde W(b+2A_f).
\]
Then $U_i v_{j\lambda}=d_i m_{j\lambda}$, hence
\[
          d_j U_i=\sum_\lambda U_i v_{j\lambda}\theta_{j\lambda}
                                      =d_i U_j.
\]
(The $d_i$ need to cover only along $f^{-1}Z_J$.) For $l\ge m$ as in Proposition~\ref{prop:gxrootpres} and $x\in B(\OO_P,r)_l$, the values $U_i(x)\in W_{b+l f_G H+2A_f}$ satisfy $d_jU_i(x)=d_iU_j(x)$, so by \eqref{eq:gxspreadsat} $U_i(x)=d_iy_x$ for a unique $y_x\in W_{b+l f_G H}$.

The map $x\mapsto y_x$ is additive and $S$-linear, as both hold after multiplication by each $d_i$. For $m$ large (given $r$), the sheaf comparison of Proposition~\ref{prop:gxrootpres} gives $\phi$ with $d_i\phi=U_i$ for all $i$; then $\phi(v_{j\lambda})=m_{j\lambda}$ by the equations and joint injectivity of the $d_i$ in grade $b+A_f$. Conversely, any such $\phi$ has $d_i\phi=U_i$ by \eqref{eq:gxrootframe}, so it is unique by the same injectivity. All operations are right linear, and full faithfulness concludes.
\end{proof}

\subsubsection{Quantitative bounds}

\sectionopening{Here we bound the length and the defect of the functor of Section~\ref{sec:gxrootfun} at the shifts $A_f$ and $3A_f$.}

For an arrow $u:M\to N$ of graded modules as above,
\begin{align}
            \ell(\Theta M)_b
                   &\le h_f\ell M_{b+A_f},\label{eq:gxrootlen}\\
            D((\Theta u)_b)
                   &\le h_f D(u_{b+A_f})+
                            h_f^2\ell\ker(u_{b+3A_f}).
                                                   \label{eq:gxrootdef}
\end{align}
Indeed a kernel of a matrix on $(T_rM_{b+A_f})^{h_fr^a}$ has length $\le h_fr^a\,\ell(T_rM_{b+A_f})$. For the second, consider a commutative square $d'v=wd$ with $d:X\to Y$, $d':X'\to Y'$, $v:X\to X'$, $w:Y\to Y'$, and let $\bar v:\ker d\to\ker d'$. Then $\ker\bar v\subseteq\ker v$, and $\operatorname{coker}\bar v\to\operatorname{coker}v$ has kernel
\[
                 (\ker d'\cap\operatorname{im}v)/v(\ker d),
\]
a subquotient of $\ker w$: for $L=v^{-1}(\ker d')$, $d$ embeds $L/\ker d$ into $\ker w$ and $v$ maps $L/\ker d$ onto it. Hence $D(\bar v)\le D(v)+\ell\ker w$. Apply this to \eqref{eq:gxrootmatrix} with $h_f r^a$ variable copies and $h_f^2 r^a$ equation copies, then \eqref{eq:gxrootfun} and the exact limit \eqref{apd:limitformula}. The auxiliary degrees of \eqref{eq:gxrescost} do not enter.

The functor $\Theta$ is additive, $\mathscr K$-linear and preserves kernels: before the limit by \eqref{eq:gxrootmatrix}, as a kernel of kernels is cut out by both sets of equations, and exactness of finite systems passes to the limit. A graded kernel of maps between modules saturated along a set is saturated along it: a compatible tuple lifts uniquely in the source, and its image in the target is killed by the covering list, hence zero. Applied to the matrix between sums of shifted modules, this shows that the solutions are saturated. The matrix description defines the same kernel functor, with these length and defect bounds, on arbitrary graded modules; there the identification with \eqref{eq:gxroothom} would require the preceding saturation arguments.

\subsubsection{Maps in both directions}

\sectionopening{Here we use the coefficient functors of Section~\ref{sec:gxrootfun} to construct maps between $\Theta M$ and $\mathcal U M$ in both directions after twisting.}

Define one further functor on the coefficient category,
\[
                    \mathcal U(V)=\big[(T_rV)^{\oplus r^a}\big].
\]
It is exact and $\mathscr K$-linear of scale one by \eqref{eq:gxrootfun} and \eqref{apd:limitformula}; it is applied gradewise to graded modules. For every $i$ there are natural graded arrows
\begin{equation}\label{eq:gxrootboth}
 \begin{split}
    &P_i:\Theta M\longrightarrow(\mathcal U M)(A_f),\qquad
     Q_i:\mathcal U M\longrightarrow(\Theta M)(A_f),\\
    &Q_i(A_f)P_i=f^\# d_i\,1_{\Theta M},\qquad
     P_i(A_f)Q_i=f^\# d_i\,1_{\mathcal U M}.
 \end{split}
\end{equation}
Before the limit, $P_i(\phi)=(\phi(v_{i\beta}))_\beta$ and $Q_i((y_\beta)_\beta)=\sum_\beta y_\beta\theta_{i\beta}$; the two composites are the two identities of \eqref{eq:gxrootframe}. On matrices, $Q_i(y)$ has entries $\sum_\beta f^\#(\theta_{i\beta}v_{j\lambda})y_\beta$ at $(j,\lambda)$; these solve \eqref{eq:gxrootmatrix} by the same expansion, also for unsaturated $M$. This gives \eqref{eq:gxrootboth} in either description.

Thus $P_i$ is an isomorphism, with the indicated shift, on the open of $f^\#d_i$, while globally the composites keep the factor $f^\#d_i$. For instance, if $M'\to M\to M''$ is exact at $M$, then $f^\#d_i$ kills the middle homology of $\Theta M'\to\Theta M\to\Theta M''$: it factors through the (zero) shifted homology of the $\mathcal U$-sequence. The same holds at every position of a complex exact there. By the block formulas all maps are natural for central module arrows, including spectator operations; no right exactness of $\Theta$ is used.

\subsection{Word operators on a chosen piece}\label{sec:gxword}

\sectionopening{In this subsection, we define the action of the algebra of Section~\ref{sec:gwfrac} on a piece with a chosen sheet.}

We construct an action on $\Theta M$ of the algebra $W$ of Section~\ref{sec:gwfrac}, with all its homogeneous fractions: first on a piece with a sheet, then on the germ by compatibility (Section~\ref{sec:gxwordgerm}).

\subsubsection{The symbol for the second action}

\sectionopening{Here we express the symbol of the second action in terms of the transported family of Section~\ref{sec:glifted}.}

Recall $V,V'$, the coordinates $E'_C$ and the transported linear family $\Sigma'$ of Section~\ref{sec:glifted}. Put
\begin{equation}\label{eq:gxwordsym}
  \mathfrak s(v)=s'_X (b')^2\Sigma'(v),\qquad
  S_\gamma\mathfrak s(v)=m_\gamma\mathfrak s(v),\qquad
  \mathfrak s[E'_C]=c_* d'_C .
\end{equation}
With the notation of Section~\ref{sec:gwfrac},
\[
   \deg\mathfrak s=\delta=\widetilde{L_0}+6\widetilde{B_{\rm op}},\qquad
   c_*=s'_X(b')^8,\qquad \deg c_*=g_*+\delta .
\]
These follow from \eqref{aph:symb} by \eqref{eq:gsubstitution} and \eqref{eq:gthesection}, the scalar multiplier being independent of the sheet. Thus $\eta\mapsto\gamma\eta$ multiplies the value of a symbol by $m_\gamma$, and $S_\gamma$ takes at $\eta$ the value on $\gamma\eta$. Whereas the first action used the algebraic family $\mathcal A'$ of \eqref{eq:gwletter}, here we use the formal family $\mathfrak s$ and the action \eqref{eq:gxrootcolour} of $V'$.

Let $\mathfrak a$ be a coherent ideal on $P$ with $V(\mathfrak a)$ contained in a piece with a chosen sheet. For a graded module $M$ on $\mathscr X$ suppose
\begin{enumerate}
 \item $M$ has the scalar convention of Section~\ref{sec:gxrootfun}, and is saturated for lists covering the whole scheme,
 \item the pulled ideal of $\mathfrak a$ kills it, in the sense that a homogeneous ideal presenting $\mathfrak a$ as in Section~\ref{sec:gwlocal} acts by zero through $f^\#$,
 \item the grades have colourings $K_C$ as in \eqref{apg:ac}, with all central homogeneous actions of move one.
\end{enumerate}
Such $M$ is a coloured module on the patch; examples are \eqref{eq:gxmean} for the corresponding patch and any sheaf killed by $\mathfrak a$ with the same sheet (\eqref{eq:gxmeandensity} gives finite bounds in each grade). For the second condition it suffices that the ideal kill the sheaf and that the grades be its sections, since then each homogeneous generator kills every section.

These conditions suffice for Sections~\ref{sec:gxrootfun}--\ref{sec:gxrootframe}. The proof of \eqref{eq:gxrootsec} uses only lists covering the whole scheme; by the second condition on the chart rings, $\widetilde{T_rM}$ is killed by the pulled ideal, hence supported on $f^{-1}Z_P$, and by division and extension by zero its sections satisfy \eqref{eq:gxspreadsat} for every list covering $f^{-1}Z_P$, in particular for the $f^\#d_i$ of Section~\ref{sec:gxrootframe}. Saturation along $f^{-1}Z_J$, used there for the original means, is not needed on these extra pieces.

\subsubsection{Numerators at a single order}

\sectionopening{Here we define the action of a numerator on the solutions of Section~\ref{sec:gxrootfun} at a fixed order.}

Fix $r=p^e$. By the move-one condition, the degree-zero action $\rho_r$ of $V'$ on $T_rM$ from \eqref{eq:gxrootcolour} commutes with the stage algebra, hence acts on the sheaf and its twists. For $g,\tau\in G_P$ and a finite sum of words
\[
       F_r=\sum_w a_{r,w} w,\qquad
                  a_{r,w}\in A_{rg+\tau-|w|\delta},
\]
substitute \eqref{eq:gxwordsym} for the letters of $w$, in order, on the chosen sheet, and restrict to $V(\mathfrak a^{[r]})$. This gives a finite tensor sum
\begin{equation}\label{eq:gxwordrow}
       \sum_j h_j\otimes v_j\in
           H^0\big(V(\mathfrak a^{[r]}),L_{rg+\tau}\big)\otimes_k V'.
\end{equation}
Indeed a fixed power of the original support ideal lies in $\mathfrak a$, so by the monomial argument before \eqref{eq:gwcolour} a large ordinary power lies in $\mathfrak a^{[r]}$; restriction on a sheet at that order gives ordinary sections with finitely many coefficient entries (finite affine equalizer, Section~\ref{aph:formal}), multiplied in $V'$. No global lift of the $h_j$ is needed.

On $V(\mathfrak a)$ multiplication by $h_j$ gives a linear map
\begin{equation}\label{eq:gxwordmul}
        m(h_j):\mathcal B_{\rho+\tau,r}|_{V(\mathfrak a)}
                       \longrightarrow
                     \mathcal B_{\rho,r}(g)|_{V(\mathfrak a)} .
\end{equation}
Indeed, for every degree $u$, locally
\[
        \mathcal B_{u,r}/\mathfrak a\mathcal B_{u,r}
                    =F_*^e\big(L_{-u}/\mathfrak a^{[r]}L_{-u}\big),
\]
since $x\in\mathfrak a$ acts by $x^r$. Before direct image the product maps degree $-\rho-\tau$ to $rg-\rho$, and $rg$ becomes the twist $g$ after direct image, compatibly with all line transitions. Since the target is killed by the pulled ideal, a map $\phi$ of \eqref{eq:gxroothom} factors through the pullback of $\mathcal B_{\rho,r}/\mathfrak a\mathcal B_{\rho,r}$; twist it by $f_Gg$ and precompose with the pullback of \eqref{eq:gxwordmul}. Define
\begin{equation}\label{eq:gxwordop}
 \begin{split}
   U_{\rho,r}(F_r):\mathcal R_{\rho,r}(M)_b
                &\longrightarrow \mathcal R_{\rho+\tau,r}(M)_{b+f_Gg},\\
         \phi&\longmapsto
          \sum_j \rho_r(v_j)\circ\phi(f_Gg)\circ f^*m(h_j).
 \end{split}
\end{equation}
Quotient arrows are implicit. For $c\in k$, $m(ch_j)=c^{1/r}m(h_j)$ in \eqref{eq:gxwordmul} and $\rho_r(cv_j)=c^{1/r}\rho_r(v_j)$ by \eqref{eq:gxrootcolour}, so \eqref{eq:gxwordop} is balanced on \eqref{eq:gxwordrow}. Being right linear on values, it is an arrow of $\mathcal D_r$ by Proposition~\ref{prop:gxrootpres} and full faithfulness.

\subsubsection{Products and changes of sheet}

\sectionopening{Here we prove the product formula and the change of sheet identity needed for gluing in Section~\ref{sec:gxwordgerm} (Lemma~\ref{ed:sheetrestriction}).}

With $g,\tau$ and $g',\tau'$ the two pairs of degrees, one has
\begin{equation}\label{eq:gxwordcompose}
           U_{\rho+\tau',r}(F_r)\,
           U_{\rho,r}(G_r')= U_{\rho,r}(F_rG_r').
\end{equation}
Here the target grade of the right arrow is the source of the left one. For terms $h\otimes v$ of $F_r$ and $h'\otimes v'$ of $G_r'$, precomposition gives multiplication by $h'h=hh'$ (scalar sections), postcomposition gives $\rho_r(v)\rho_r(v')=\rho_r(vv')$, and the twists add; this proves \eqref{eq:gxwordcompose} termwise. Moreover $U_{\rho,r}$ is additive, $U_{\rho,r}(cF_r)=c^{1/r}U_{\rho,r}(F_r)$ for $c\in k$ (so $c^r$ acts by $c$), $U_{\rho,r}(1)=1$, $U_{\rho,r}(t)=R^t_{\rho,r}$ for $t\in A_\tau$ and $g=0$, and $U_{\rho,r}(x^r)=f^\#x$ for $x\in A_g$ and $\tau=0$ by \eqref{eq:gxrootlaw}. The residual multiplications commute with all these operators, with the indicated degree changes.

\begin{lemma}\label{ed:sheetrestriction}
Let $u:M\to M'$ be an arrow of coloured modules with target patch contained in the source patch as a closed subscheme. Suppose the target sheet is $\gamma$ times the source sheet there and that $u$ intertwines all the projections by move $\gamma$. Then
\begin{equation}\label{eq:gxwordnatural}
       \mathcal R_{\rho+\tau,r}(u)\,U_{\rho,r}^M(F_r)
                  =U_{\rho,r}^{M'}(F_r)\,\mathcal R_{\rho,r}(u).
\end{equation}

\end{lemma}
\begin{proof}
The restricted scalar entries are compatible with the quotient and its Frobenius thickening. By \eqref{eq:gxwordsym} and the automorphism law the new tensor sum is $\sum_j h_j\otimes m_\gamma v_j$, and by \eqref{eq:gxrootcolour} $T_r(u)\rho_r(v)=\rho_r(m_\gamma v)T_r(u)$. A map into the target module factors through the target patch, so precomposition with \eqref{eq:gxwordmul} commutes with restriction. This proves \eqref{eq:gxwordnatural}; twisting the target gives the same for homogeneous arrows, in particular central shifts.
\end{proof}

By \eqref{eq:gxwordnatural} for $u=1$, enlarging a patch with the same sheet and module does not change the operators. If $V(\mathcal J_t)\subseteq V(\mathcal J_s)$ set-theoretically ($\mathcal J_s,\mathcal J_t$ the source and target ideals), replace $\mathcal J_s$ by $\mathcal J_s\cap\mathcal J_t$; it still kills the source and has the same zero set and sheet, so the lemma applies. More generally a map of supported coherent sheaves factors through its coherent image as in Theorem~\ref{thm:gxtransport}, which splits into portions of constant move, each with the source sheet by restriction. For a map from a smaller support into a larger one we verify this directly.

Suppose $u$ factors through an intermediate module, with projections, carried on the intersection with the target; for its arrow to the larger target use the target sheet on the smaller piece. Enlarge the \emph{target} patch to the union of the two subschemes (intersect the ideals); the target sheet extends, as the underlying set is unchanged. Compute both tensor sums on this common patch: if the target sheet restricts to $\gamma$ times the smaller source sheet, use for the smaller module, which is also killed by the new ideal, the $\gamma^{-1}$-translate of the enlarged target sheet; the comparison for $u=1$ with its old patch justifies this. Now both evaluations use the same ideal and \eqref{eq:gxwordnatural} applies. Factoring each portion and summing gives naturality for the induced section maps of arbitrary maps of supported sheaves with chosen sheets; only a factorization through the sections of the image sheaf is used, not surjectivity onto them.

\subsection{From patches to the full germ}\label{sec:gxwordgerm}

\sectionopening{In this subsection, we extend the operators of Section~\ref{sec:gxword} from individual pieces to the full module of germs.}

The germ need not have a chosen sheet. The argument works before the length quotient, so no infinite intersection need commute with it.

For a patch with ideal $\mathfrak a$ abbreviate the data with its sheet by $\overline{\mathcal N}_{\mathfrak a}$ and write
\[
    j_{\mathfrak a}:\overline{\mathcal M}
                                   \longrightarrow\overline{\mathcal N}_{\mathfrak a}
\]
for restriction. The coefficient functors are those of Section~\ref{sec:gxmean}; in particular $T_r$ is the same in all comparisons at order $r$.

\begin{proposition}\label{prop:gxwordgerm}
In every grade and at each order $r$ there is a unique operation \eqref{eq:gxwordop} for $\overline{\mathcal M}$ commuting with all the $j_{\mathfrak a}$ after applying $\mathcal R_{\rho,r}$ and $\mathcal R_{\rho+\tau,r}$. It is a graded arrow with shift $f_Gg$ over $A_{\mathscr X}$. It satisfies the product, addition, central and residual identities of Section~\ref{sec:gxword}.

It commutes in the same sense with the maps to supported sheaves obtained from $j:\OO_P\to V$ with chosen sheet, and with spectator maps.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{thm:gxpatch}, in the full column realization after $T_r$, to the means of Section~\ref{sec:gxmean} (stage grade $l$ uses the original grade $\Delta l$ at each vertex): every compatible family of patch entries lifts uniquely to $(T_r\overline{\mathcal M})_l$; in particular the $j_{\mathfrak a}$ jointly detect elements. This uses only the exact functors and the finite sum in the mean, with no change of geometric support.

Let $\phi\in\mathcal R_{\rho,r}(\overline{\mathcal M})_b$. Form
\[
       \psi_{\mathfrak a}
              =U_{\rho,r}^{\overline{\mathcal N}_{\mathfrak a}}(F_r)
                       \big(\mathcal R_{\rho,r}(j_{\mathfrak a})\phi\big).
\]
By \eqref{eq:gxwordnatural} these are compatible under every patch restriction of constant relative move. Viewed as maps \eqref{eq:gxrootlaw}, for homogeneous $x\in A_{rl-(\rho+\tau)}$, $l\in G_P$, the values $\psi_{\mathfrak a}(x)$ form a compatible family in stage grade $b+f_G(g+l)$; let $\psi(x)$ be its unique lift. Put $\psi=0$ on the other grades and extend additively; $\psi$ is additive on each component by uniqueness of lifts. For homogeneous $x,y$ the two sides of
\[
                    \psi(y^r x)=f^\# y\,\psi(x)
\]
agree in every patch, hence on the germ, and for all $x,y$ by additivity. Thus $\psi$ is a map of \eqref{eq:gxroothom} with the stated degrees, and any map with the prescribed values on the patches equals $\psi$.

The operator $\phi\mapsto\psi$ is right linear by uniqueness, as restriction and the patch operators are; Proposition~\ref{prop:gxrootpres} and full faithfulness make it an arrow. All relations, including commutation with stage forms, may be checked patchwise after mapping to the final target, by joint detection on homogeneous arguments of \eqref{eq:gxrootlaw}.

For $j:\OO_P\to V$ as in Section~\ref{sec:gxpatch}, factor through the cyclic quotient $\OO_P/\ker j$ on the chosen sheet; the map to $V$ commutes with the operators by the last paragraph of Section~\ref{sec:gxword}, and changes of degree are handled by twisting. A spectator arrow is compatible with the restrictions on both sides and acts with move one on patch entries; joint detection on the target gives equality on the germ.
\end{proof}

\subsubsection{Finite kernels and changes of order}

\sectionopening{Here we compare the operators on the finite kernels of Section~\ref{sec:gxglue} under changes of Frobenius order.}

For the full thickening $H_{[R]}$ consider a finite diagram
\[
                       E\longrightarrow B\xrightarrow{\ d\ } C
\]
with $E=\ker d$, $B,C$ finite sums of coloured modules, and $d$ a sum of arrows intertwining the substitutions as in \eqref{eq:gxwordnatural}. Assume the modules are saturated for lists covering the whole stage and for the list $(f^\#d_i)$ of Section~\ref{sec:gxrootframe}; these hypotheses pass to $E$ by the argument after \eqref{eq:gxrootdef}. Then
\begin{equation}\label{eq:gxwordker}
       \mathcal R_{\rho,r}(E)
             =\ker\big(\mathcal R_{\rho,r}(B)
                                      \longrightarrow\mathcal R_{\rho,r}(C)\big).
\end{equation}
Indeed, by \eqref{eq:gxrootlaw} after $T_r$, a map into $T_rB$ killed by $T_rd$ takes its values uniquely in $T_rE$ in every degree, satisfying the same equations (equivalently, compare the finite kernels \eqref{eq:gxrootpres} with a common starting degree). The operators on the middle sums restrict to \eqref{eq:gxwordker}, with all identities inherited by inclusion; likewise for maps between two such kernels induced by intertwining maps of the middle terms.

Apply this to the equations \eqref{eq:gxglueker} for $\overline H_{[R]}$: each nonzero block has constant relative move on its image. Restriction from a higher to a lower order intertwines (check on component entries, with the same sheet at each order on a given component), and so does the germ map to the kernel, by the same check and Proposition~\ref{prop:gxwordgerm}. Adding a prescribed patch as in \eqref{eq:gxpatchdef} does not change the operators on the kernel, since projection to the old component entries stays injective; so extra entries are compared without a colouring on the full order.

Finally fix a grade $b$ and $\rho=0$; the subscript $[R]$ denotes a full Frobenius order, independent of $r$. For all sufficiently large $R$,
\begin{equation}\label{eq:gxwordstable}
 \begin{gathered}
     (\Theta\overline{\mathcal M})_b
                    \lhook\joinrel\longrightarrow(\Theta\overline H_{[R]})_b,\\
     \operatorname{im}\big((\Theta\overline H_{[R']})_b
                   \to(\Theta\overline H_{[R]})_b\big)
         =\operatorname{im}\big((\Theta\overline{\mathcal M})_b
                   \to(\Theta\overline H_{[R]})_b\big)
                    \quad(R'\text{ sufficiently large in terms of }R).
 \end{gathered}
\end{equation}
Choose $R$ detecting the germ in the grades $b+A_f$ and $b+3A_f$, and $R'$ giving the image \eqref{eq:gxjetimage} in grade $b+A_f$; by the finite comparison of Section~\ref{sec:gxmean} these choices precede $r$. Before the limit, the entries of \eqref{eq:gxrootmatrix} are detected by the first injection, and each entry coming from $R'$ has a unique preimage in the germ in this grade. These preimages satisfy the equations, since their errors vanish in the detecting grade $b+3A_f$; this gives the required containment of images, and the reverse one follows by reduction through $R'$. Exactness of the length quotient proves \eqref{eq:gxwordstable}. No right exactness of $\Theta$ is used.

\subsection{Fractions and the action of the formal colours}\label{sec:gxwordcolour}

\sectionopening{In this subsection, we use the isomorphisms of Section~\ref{sec:gxresidual} to define the action of homogeneous fractions and formal colours.}

We divide all sums of words simultaneously, with the same $T_r$ and $[\,\cdot\,]$ throughout. Put
\[
       W_{\mathscr X}=A_{\mathscr X}\otimes_A W
\]
with the degree of $W_g$ changed to $f_Gg$; the tensor product is extension of central scalars along $f^\#$ and the central map of Section~\ref{sec:gwfrac}.

\begin{theorem}\label{thm:gxword}
For a coloured patch module as in Section~\ref{sec:gxword}, for the full orders and for the germ of Section~\ref{sec:gxwordgerm}, $\Theta M$ is a graded left $W_{\mathscr X}$-module. Its action is natural for the arrows proved to intertwine in those subsections. On a coloured module killed by the ideal $J$ with the indicated sheet, the action of the representative of \eqref{eq:gwcolour} in every grade is
\begin{equation}\label{eq:gxwordcolour}
             z_{t,C}\mid\Theta M=(f^\# t)\,\Theta(K_C).
\end{equation}
Consequently the restriction $\psi_{J,C}$ acts on its sheaf by the indicated projection. These assertions hold in every spectator degree.
\end{theorem}
\begin{proof}
Let $w=(F_r)_r/c$ be of degree $g$ as in \eqref{eq:gwfrac}, with $c$ of degree $\tau$. For every residual degree $\rho$ define
\begin{equation}\label{eq:gxwordfrac}
     \mathcal R_\rho(M)_b
        \xrightarrow{\ [U_{\rho,r}(F_r)]\ }
                 \mathcal R_{\rho+\tau}(M)_{b+f_G g}
        \xrightarrow{\ (R^c_\rho)^{-1}\ }
                 \mathcal R_\rho(M)_{b+f_G g}.
\end{equation}
The family $(U_{\rho,r}(F_r))_r$ lies in the domain of $[\,\cdot\,]$, its endpoint lengths being bounded by Proposition~\ref{prop:gxrootpres}; each $F_r$ involves finitely many entries, and no common finite set of letters is needed. The second map exists by Theorem~\ref{thm:gxres} at the target grade.

Replacing $(c,F_r)$ by $(tc,tF_r)$ leaves \eqref{eq:gxwordfrac} unchanged: by \eqref{eq:gxwordcompose} and Theorem~\ref{thm:gxres},
\[
   (R^{tc}_\rho)^{-1}[U_{\rho,r}(tF_r)]
     =(R^c_\rho)^{-1}(R^t_{\rho+\tau})^{-1}R^t_{\rho+\tau}[U_{\rho,r}(F_r)]
     =(R^c_\rho)^{-1}[U_{\rho,r}(F_r)].
\]
After a common expansion, equivalent fractions have equal numerators for all but finitely many orders, and cofinite sets lie in the chosen (nonprincipal) ultrafilter; so the actions agree. Addition is computed at a common denominator. For products, with denominators $c,c'$ of degrees $\tau,\tau'$, use the residual identity, with the target degree accounted for:
\[
   R_{\rho+\tau}^{c'}[U_{\rho,r}(F_r)]
               =[U_{\rho+\tau',r}(F_r)]R_\rho^{c'}.
\]
Inverting the residual isomorphisms moves the inverse from the right factor past the numerator of the left one; then \eqref{eq:gxwordcompose} gives the product numerator and composition gives the inverse for $cc'$. The unit acts by $1$, and $(x^r)_r/1$ by $f^\#x$, which includes the prescribed scalar law on $k$. All maps commute with stage scalars and intertwining arrows, also after division by the natural isomorphisms; $\rho=0$ gives the module assertion.

For $z_{t,C}$, substitute \eqref{eq:gxwordsym} into the length-one numerator on $V(J^{[r]})$; the lift of \eqref{eq:gwcolour} gives
\[
                   t^r\mathfrak s[E'_C]=t^r c_* d'_C .
\]
The $K_C$ commute with the central action, hence act on the solutions, and postcomposition with $\rho_r(d'_C)$ is $\mathcal R_{\rho,r}(K_C)$ by \eqref{eq:gxrootcolour}. Multiplication of the arguments by $t^rc_*$ is $f^\#t$ on the values composed with the residual map for $c_*$; thus, with $\tau_*=\deg c_*$,
\[
      U_{0,r}\big(\mathsf L(U_{r,t,C})\big)
       = R^{c_*}_{0,r}\,(f^\#t)\,\mathcal R_{0,r}(K_C)
          :\mathcal R_{0,r}(M)_b\longrightarrow
             \mathcal R_{\tau_*,r}(M)_{b+f_G(nH)} .
\]
After the limit, \eqref{eq:gxwordfrac} cancels the first map on the right, giving \eqref{eq:gxwordcolour}. On the open of $f^\#t$ one may divide by it in line bundle trivializations; as the forms of degree $nH$ cover $P$, this gives the action of the sheaf section on all of $V(J)$. This division is local; no central $f^\#c_*$ is inverted.
\end{proof}

By Proposition~\ref{prop:gwcolour} the same rule holds for a strict datum on a smaller subscheme with the restricted sheet. On one coloured module the projections $\Theta(K_C)$ are Boolean by functoriality; for an arrow $u$ of move $\gamma$ between sheets, $\Theta(u)\Theta(K_C)=\Theta(K_{\gamma C})\Theta(u)$ by applying $\Theta$ to $uK_C=K_{\gamma C}u$. No Boolean relations are asserted in the abstract free word algebra.

\begin{corollary}\label{cor:gxwordextra}
Suppose $M$ is a coloured patch module killed by $J$. Let $z\in W_g$, $s\in A_g$, and suppose the image of $z$ as a sheaf section modulo $J\widetilde W$ equals $s\psi_{J,C}$ on the chosen sheet. Then in all grades
\[
                 z\mid\Theta M=(f^\#s)\,\Theta(K_C).
\]
If the image of $z$ is zero there, then $z$ acts by zero on $\Theta M$.
\end{corollary}
\begin{proof}
By \eqref{eq:gxrootmatrix} with its central maps, the pulled ideal kills $\Theta M$; pulling back the given equality and applying Theorem~\ref{thm:gxword} on the covering opens gives the sheaf assertion. For the equality in grades: the kernel of \eqref{eq:gxrootmatrix} is saturated for lists covering the whole stage, also after the limit (for a fixed list and grades, by \eqref{eq:gxspreadsat}, finite kernels and exactness, as after \eqref{eq:gxrootdef}). In the column realization the difference of the two sides vanishes on every product chart, hence is killed by a common power of the product coordinates (maximum over the finite cover), hence is zero by injectivity for that list. For zero image take $s=0$.
\end{proof}

\subsubsection{Ranks after the substitution}

\sectionopening{Here we apply the evaluation map for the solutions of Section~\ref{sec:gxrootfun} to prove $r((\Theta u)_b)\le h_f r(u_{b+A_f})$.}

For any homogeneous central arrow $u:M\to M'$ of degree zero after a target twist, the evaluation embedding \eqref{eq:gxrootmatrix} gives
\begin{equation}\label{eq:gxwordrank}
                  r((\Theta u)_b)\le h_f r(u_{b+A_f}).
\end{equation}
Here $r(\,\cdot\,)$ denotes rank, not the Frobenius order. Indeed, before the limit the image embeds in $(\operatorname{im}T_r(u_{b+A_f}))^{h_fr^a}$, of length $h_fr^a\cdot r^{-a}r(u_{b+A_f})=h_f r(u_{b+A_f})$ by \eqref{eq:gxrootfun}, and the limit is exact with the stated length formula. For a fixed indexed patch in \eqref{eq:gxmean}, \eqref{eq:gxmeandensity} gives
\begin{equation}\label{eq:gxworddensity}
    r\big(\Theta(\overline K_{C'})\mid
                         (\Theta\overline{\mathcal N}_V)_b\big)
        \le h_f C(V,\Delta(b+A_f))\,t\,s_{b_0}(N)\,\mu(C').
\end{equation}
The constants are uniform in the colour and the weights of the mean; finite sums add the bounds. The same bound holds for the rank of a map with image in a projected summand; if its source is an uncoloured kernel, only a projection on the target is needed.

\subsection{Tensoring the germ with a supported sheaf}\label{sec:gxtensorstage}

\sectionopening{In this subsection, we compare tensoring the germs of Section~\ref{sec:gxwordgerm} by a coherent sheaf supported on $Z_P$ with tensoring after the second lift.}

Since a localization may have infinite length although all grades have finite length, we first justify the localizations needed.

\subsubsection{Transport of vanishing on an open}

\sectionopening{Here we show that the exact changes of coefficients in Section~\ref{sec:gxwordcolour} preserve vanishing on a principal open by means of powers of its defining equation.}

Let $C_\bullet$ be a complex, with differentials of degree zero, of graded modules over a homogeneous ring, with grades in $\mathcal S(T)$ realized as right $B_T$-modules, and let $x$ be homogeneous of degree $d$. If $H_j(C_\bullet)[1/x]=0$ then for each grade $g$ there exists $n=n(g,j)$ with
\begin{equation}\label{eq:gxtensorzero}
         x^n:H_j(C_\bullet)_g\longrightarrow H_j(C_\bullet)_{g+nd}
                                  \quad\text{zero}.
\end{equation}
Indeed $H_j(C_\bullet)_g$, computed from three consecutive terms, lies in the column category, so it has finitely many right $B_T$-generators $v_i$ (Section~\ref{apd:actions}); if $x^{n_i}v_i=0$, right linearity gives \eqref{eq:gxtensorzero} for $n=\max(\{0\}\cup\{n_i\})$. An exact additive change of coefficients followed by an exact module realization preserves \eqref{eq:gxtensorzero} (a finite diagram), so the transferred homology vanishes after inverting $x$, each element having finitely many homogeneous components. This allows one-sided unbounded complexes, finite direct sums with different coefficient changes, and $n$ depending on $(g,j)$.

\subsubsection{The augmentation before the second solution functor}

\sectionopening{Here we use the local projectivity supplied by the splitting in Section~\ref{sec:gxreturn} to prove exactness of the augmented tensor complex on the original charts.}

Let $V^{\rm gr}$ be a finite graded $A$-module with associated coherent sheaf $V$ supported in $Z_P$. As $A$ is noetherian, $V^{\rm gr}$ has a graded free resolution $P_\bullet\to V^{\rm gr}$ by finite sums of shifts. Work first at one vertex, writing $\mathcal F=\mathcal E_{\mathbf a,K}(N)$ and $J=P_K$ as in Section~\ref{sec:gxjets}. Augment
\begin{equation}\label{eq:gxtensororig}
       \cdots\to\mathcal M(\mathcal F)\otimes_A P_1
       \to\mathcal M(\mathcal F)\otimes_A P_0
         \longrightarrow \mathcal N_V(\mathcal F)\to0 .
\end{equation}
Here $v\in V^{\rm gr}_g$ acts on germs by the sheaf map $\OO_P\to V(g)$ of Section~\ref{sec:gxpatch}, balanced over $A$ on every neighbourhood; composing with $P_0\to V^{\rm gr}$ gives the last map. Its entries lie in $\mathcal S(T)$ in every grade by Section~\ref{sec:gxjets} and full faithfulness. Neither an extension of the germ to the whole fibre nor a lift of a global section to $P_\bullet$ is used.

\begin{lemma}\label{lem:gxtensororig}
The augmented complex \eqref{eq:gxtensororig} is exact after inverting any axis $x$ of the $H$-embedding of $P$. The assertion persists under exact changes of coefficients as above.
\end{lemma}
\begin{proof}
On all terms $B_0$ and the homogeneous parameter denominators of Section~\ref{sec:gxgeneric} act invertibly, so inverting them changes nothing; on the full chart of $x$ this is the calculation on $J$, since after inverting $B_0$ the remaining denominators are units times polynomials in the ratios $B_\nu/B_0$.

On a refinement by line bundle trivializations the localized ring is a Laurent polynomial ring over the affine ring of $J$ (Section~\ref{sec:gwbase}), and a graded module is determined by its degree-zero part, as units realize every degree shift. Hence it suffices to check the stalks over $J$ of the sheafified complex: an element of a degree-zero module surviving on a chart survives at a maximal ideal containing its annihilator, and the refinements cover. (Vanishing at a prime is not inferred from invertibility of one parameter.)

At $z\in Z_J$ the natural map from the localized germs (in line bundle trivializations) to $\mathcal F_z$ is an isomorphism, for any quasi-coherent $\mathcal F$. The opens of sections $y\in A$ of positive multiples of $H$ form a basis on $J$ (restrict the homogeneous opens of the embedding and localize in the parameter ratios). Represent a stalk element by a section on such an open containing $z$. Then $y^N$ times it extends to a global section of the corresponding twist on $J$: clear denominators on a finite affine trivializing cover, and kill the differences on the finitely many overlaps, which vanish on the open of $y$, by a further common power. This gives surjectivity. Conversely, if a germ represented on $U\supset Z_J$ vanishes near $z$, choose such $y$ with $y(z)\ne0$ and open inside the vanishing region; a finite affine cover of $U$ shows that $y^N$ kills the representative. This gives injectivity, also for all twists. The same fraction calculation on $J$ recovers the stalks of $\mathcal F\otimes V|_J$ from $\mathcal N_V(\mathcal F)$.

Hence at $z\in Z_J$ the augmented complex is the free resolution, in line bundle trivializations, tensored with $\mathcal F_z$, with the ordinary tensor map last; it is exact since $\mathcal F_z$ is a summand of a free module (Theorem~\ref{thm:gxreturn}). At $z\notin Z_J$ the last term of \eqref{eq:gxtensororig} vanishes near $z$ and the localized free terms resolve zero; this resolution splits successively (onto the degree-zero term, then onto the projective kernels), so it stays exact after any tensor product. The assertion on coefficient changes follows from \eqref{eq:gxtensorzero}.
\end{proof}

\subsubsection{The comparison on the ordered stage}

\sectionopening{Here we pass the augmented resolution through the second action of Section~\ref{sec:gxword} and identify the module it resolves on the ordered cover.}

Fix a finite mean and put
\[
                M^\Theta=\Theta\overline{\mathcal M},\qquad
                Y_V=\Theta\overline{\mathcal N}_V .
\]
We use the same symbols for all spectator degrees. In an expression with $\otimes_A$ a degree of $P_\bullet$ or $V^{\rm gr}$ is shifted by $f_G$.

\begin{theorem}\label{thm:gxtensorstage}
On the stage opens the augmented complex
\begin{equation}\label{eq:gxtensorstage}
          \cdots\longrightarrow M^\Theta\otimes_A P_1
           \longrightarrow M^\Theta\otimes_A P_0
           \xrightarrow{\ \epsilon\ }Y_V\longrightarrow 0
\end{equation}
is exact. In particular $\operatorname{Tor}_j^{\OO_{\mathscr X}}(\widetilde{M^\Theta},f^*V)=0$ for $j>0$ and
\begin{equation}\label{eq:gxtensorsheaf}
       \widetilde{M^\Theta}\otimes_{\OO_{\mathscr X}} f^*V
                              \xrightarrow{\ \sim\ }\widetilde Y_V .
\end{equation}
If $V$ is carried on a piece with a chosen sheet, this is an isomorphism for the action of the sheaf of $W_{\mathscr X}$, acting on the first factor on the left. On that tensor the formal colours act by the projections $\Theta(\overline K_C)$ on the right. The statements are natural for spectator maps. The exactness and the identities of the indicated maps survive a further exact additive change of coefficients followed by an exact module realization.
\end{theorem}
\begin{proof}
Spreading \eqref{eq:gxtensororig} at each vertex and taking the mean gives the complex with $\overline{\mathcal M},\overline{\mathcal N}_V$ in place of $M^\Theta,Y_V$: for a free summand with shift $l$, $\Delta(b+f_G l)=\Delta b+l$ identifies the terms, the differentials have old homogeneous entries, and the generator maps of the augmentation commute with the new actions (Section~\ref{sec:gxspread}).

On each coset of $f_G G_P$ in $G_{\mathscr X}$, restriction to the old ring gives the old complex reindexed by $\Delta$. Hence, by Lemma~\ref{lem:gxtensororig} for the composite of each mean functor with the functor $\mathcal U$ of Section~\ref{sec:gxrootframe}, summed, the complex after $\mathcal U$ is exact on the pulled old axes, also with the further exact change in the theorem.

Applying $\Theta$ instead gives \eqref{eq:gxtensorstage} (additivity, shifted grades, old scalars). The maps $P_i,Q_i$ of \eqref{eq:gxrootboth} are maps of complexes with the fixed shifts, by naturality, including at the augmentation. Hence on the pulled old axis opens each $f^\#d_i$ kills every homology, as it factors through the zero homology of the $\mathcal U$-complex.

The homology sheaves are supported over $Z_P$: off $Z_P$ the resolution splits on stalks (Lemma~\ref{lem:gxtensororig}), and if $\mathcal I_{Z_P}^m V=0$, the homogeneous generators of $\mathcal I_{Z_P}^m$ kill the compact sections in every degree and commute with the trivialization matrices, so their pullbacks annihilate $Y_V$. Thus on the full old charts, which cover the stage opens, the homology in every degree is supported over $Z_P\cap\bigcap_i V(d_i)=\varnothing$; likewise after the further exact change, which preserves the zero maps above.

By Proposition~\ref{prop:gxordered}, flat pullback of $P_\bullet$ is a locally free resolution of $f^*V$; tensored with $\widetilde{M^\Theta}$ it is locally \eqref{eq:gxtensorstage} without the augmentation, so exactness gives the Tor assertion and \eqref{eq:gxtensorsheaf}. Flatness is needed only for the ambient ordered stage with its projective factor, not for the graph equations.

On a piece with sheet each entry of $\epsilon$ is the image of a generator map as in Proposition~\ref{prop:gxwordgerm}, hence $W_{\mathscr X}$-linear by Theorem~\ref{thm:gxword}; surjectivity on the opens identifies the actions. For an ideal annihilating $V$ with this sheet, \eqref{eq:gxwordcolour} on the right gives the stated projections.

The comparison is independent of $P_\bullet$, the map on the tensor being defined by all homogeneous elements of $V^{\rm gr}$. Naturality for spectator arrows holds for the original maps, hence for all induced maps.
\end{proof}

\subsection{Cohomology on the old and new spaces}\label{sec:gxtensorcoh}

\sectionopening{In this subsection, we compute the cohomology of the tensor product of Section~\ref{sec:gxtensorstage} in degree $b$ by restricting to degree $\Delta b$ on $P$.}

The tensor of Theorem~\ref{thm:gxtensorstage} lives on $\mathscr X$, the class calculation of Theorem~\ref{thm:gxclass} on $P$; we compare their cohomologies in the required degrees, with the projections.

For a graded module $Y$ over $A_{\mathscr X}$ write
\[
               (\operatorname{res}Y)_g=Y_{f_G g}
\]
with $A$ acting through $f^\#$ (restriction of grades; no pushforward theorem is involved). We take $Y=Y_V$ of Section~\ref{sec:gxtensorstage}, in the full module realization or after the exact change there.

\begin{proposition}\label{prop:gxtensorcoh}
For every $b\in G_{\mathscr X}$ and every $j$ one has an isomorphism
\begin{equation}\label{eq:gxtensorcoh}
        H^j(\mathscr X,\widetilde Y(b))
                \simeq H^j(P,\widetilde{\operatorname{res}Y}(\Delta b))
\end{equation}
as right modules. It is natural in the maps of the construction, including the projections when the sheaf has a specified sheet.
\end{proposition}
\begin{proof}
In the reindexed modules, shifts by $\ker\Delta$ identify copies of the same grade compatibly with all actions; these identifications, and the parameter isomorphisms of Section~\ref{sec:gxmean}, persist in $Y$, since they commute with both sides of the trivialization equations and pass through the exact changes and the limit. Each $X_i$ acts invertibly, with its degree shift, as the product acts by $B_0$. For each denominator system $b'\zeta_j=a_j$ of Section~\ref{sec:gxspread}, $b'U_j=a_j$ after identifying the target grades by the period $e_U-f_G L$; this holds on the original compact terms by restriction of the germs, hence on $Y$.

Let $x_l$ be embedding coordinates for $H$ on $P$. On the stage use two lists: (i) the pulled $x_l$; (ii) the products of one $x_l$, one member of each pair $(X_i,Y_i)$ and one $U_j$. Form the double complex of their nonaugmented alternating localization complexes. On any intersection for (ii) some $x_l$ is invertible, so the augmented complex for (i) there is exact (insert this index). As (ii) gives the product affine charts of Proposition~\ref{prop:gxordered}, this computes the cohomology on $\mathscr X$ in each degree.

Conversely, on an intersection for (i) all parameter denominators act invertibly, also on further localizations and their homologies (as in Lemma~\ref{lem:gxtensororig}), so exactness of the augmented complex for (ii) may be checked on the full old charts of $J$ and then at their points, in line bundle trivializations, separately in each coset of the old grading. At a point off $Z_J$ the pulled annihilator of $V$ kills $Y$ and all its localizations. At a point of $Z_J$ choose a system with $b'$ and some $a_j$ nonvanishing there (generating condition on the graph germs); then $U_j$ is an isomorphism of the localized module, with its degree shift, so with an already inverted $x_l$ the element
\[
                       x_l X_1\cdots X_s U_j
\]
of (ii) acts invertibly. Inverting it changes neither this module nor its further localizations (the inverse of a bijective multiplication commutes with the others), and inserting its index contracts the augmented complex. By the localization criterion this proves the second comparison, also over the pulled intersections.

The two finite filtrations of the double complex identify the stage calculation with that of (i), whose degree-$b$ terms involve only grades $b+f_G g$ (its denominators are pulled back); the period $b-f_G\Delta b$ identifies them with the degree-$\Delta b$ terms for $\operatorname{res}Y$ on $P$, giving \eqref{eq:gxtensorcoh}. Both augmentations are natural, and the period identifications commute with the projections by their definition on the individual copies.
\end{proof}

The terms of the double complex need not have bounded length; we next give a finite computation producing such objects for the cohomology.

\subsection{The dual bundle in the compact calculation}\label{sec:gxdualtest}

\sectionopening{In this subsection, we identify the dual Frobenius bundle in the cohomology calculation of Section~\ref{sec:gxtensorcoh} and compute the resulting Euler characteristic.}

The first lift used the Frobenius modules themselves; the second uses maps \emph{from} them.

\subsubsection{Evaluation before passage to the limit}

\sectionopening{Here we evaluate the solution functor of Section~\ref{sec:gxrootfun} at finite order $r=p^e$ by tensoring with $(F_*^e\OO_P)^\vee$.}

Write
\[
           G_r=(F_*^e\OO_P)^\vee,\qquad r=p^e ,
\]
the dual being the sheaf of $\OO_P$-linear maps to $\OO_P$. We tensor by $G_r$ only sheaves supported in $Z_P$; near $Z_P$, $G_r$ is locally free of rank $r^a$ by \eqref{eq:gxrootframe} on each open of $d_i$, so this tensor is exact, and it is unchanged if $G_r$ is defined only near $Z_P$ (glue with zero off the support).

At vertex $\alpha$ abbreviate $\mathcal E_{\mathbf a(\alpha)}(N)$ by $\mathcal E_\alpha$ and its version on $J$ by $\mathcal F_\alpha$. On $P$ put
\[
             E_{\alpha,r}=\mathcal E_\alpha\otimes V\otimes G_r .
\]
A chosen sheet of $V$ is used also on $V\otimes G_r$; in the unprojected calculation $K_{C'}=1$.

\begin{lemma}\label{lem:gxdualtest}
For every $g\in G_P$ the grade $f_G g$ of $\mathcal R_{0,r}(\overline{\mathcal N}_V)$ is naturally the object
\begin{equation}\label{eq:gxdualtest}
              T_r\left(\bigoplus_{\alpha\in A_0}
                     L_\alpha H^0(P,E_{\alpha,r}(g))\right).
\end{equation}
Under this identification the projection from the compact term is obtained by the same functors on the projections for $V\otimes G_r$. The identifications commute with old homogeneous multiplication.
\end{lemma}
\begin{proof}
On $G_r$, evaluation at $v_{i\beta}$ and insertion of $\theta_{i\beta}$ from $\OO_P$ have degree $2H$ and satisfy the two identities dual to \eqref{eq:gxrootframe}. Thus a section of $E_{\alpha,r}(g)$ has entries
\[
             m_{i\beta}\in H^0(P,\mathcal E_\alpha\otimes V(g+2H))
\]
satisfying \eqref{eq:gxrootmatrix} in the old degrees, with no coefficient change. Conversely, for such entries
\[
                         \frac{\sum_\beta m_{i\beta}\theta_{i\beta}}{d_i}
\]
on the open of $d_i$ has the prescribed evaluations, by the equations; these expressions agree on overlaps, since the evaluations for any $i$ with $d_i$ invertible determine a section, and glue with zero off the support. This proves the kernel identity. Evaluation and insertion are induced by ordinary sheaf maps on the same sheet, so they intertwine the earlier projections by Theorem~\ref{thm:gxtransport}; all section calculations lie in the original column category, so full faithfulness and exactness give the kernel identity there.

On pulled grades \eqref{eq:gxspread} uses the same original grades, including $g+2H$ and $g+6H$. Applying $L_\alpha$, summing and applying $T_r$ preserve this kernel, and the resulting equations are those of Proposition~\ref{prop:gxrootframe}. All evaluations commute with multiplication by old forms.
\end{proof}

\subsubsection{A uniform acyclicity range}

\sectionopening{Here we use the fixed twists of Section~\ref{sec:gxrootframe} to find a single twist killing higher cohomology for all Frobenius orders.}

\begin{lemma}\label{lem:gxdualhigh}
Fix $V$ and $g$. For all sufficiently large $n$ one has
\begin{equation}\label{eq:gxdualhigh}
        H^j(P,E_{\alpha,r}(g+nH))=0\qquad(j>0)
\end{equation}
simultaneously for every $r$ and all the vertices and spectators, with a bound fixed before the arc, list of colours and scale for fixed weight.
\end{lemma}
\begin{proof}
First omit $G_r$. By high generation and coherence of the successive kernels, $V$ has a resolution through at least $a+2$ steps by finite sums of negative powers of $H$. Tensored with $\mathcal E_\alpha$ it stays exact in the needed positions, since its positive homologies are the Tor sheaves against $V$ (Theorem~\ref{thm:gxtorsupport}); the intermediate kernels need no support hypothesis. For $n$ large, uniformly by Proposition~\ref{prop:gxsat} for the finitely many shifts, the twisted free terms have no higher cohomology; each successive short exact sequence $0\to K'\to F'\to Q'\to0$ gives $H^j(Q')\hookrightarrow H^{j+1}(K')$ ($j>0$), and $H^j=0$ for $j>a$ (cover by $a+1$ affine opens). This gives the uniform vanishing without $G_r$.

Now descend on $j$, starting from $j>a$. The homological Koszul complex on the $d_i$ tensored with $E_{\alpha,r}$, ending in twist $g+nH$, is exact since the $d_i$ cover the support. For $n$ large the multiplication map
\begin{equation}\label{eq:gxdualonto}
       \bigoplus_i H^j(P,E_{\alpha,r}(g+(n-4)H))
            \xrightarrow{\ \sum d_i\ } H^j(P,E_{\alpha,r}(g+nH))
\end{equation}
is surjective: in the short exact sequences of successive images the obstructions embed successively into higher cohomology of images, provided $H^{j+l-1}$ of the terms in positions $l\ge2$, at twists $g+(n-4l)H$, vanishes, which holds uniformly by induction; at the left end the next image is zero.

For each $i$, multiplication by $d_i$ in \eqref{eq:gxdualonto} factors by the dual trivialization identities through $r^a$ copies of
\[
                   H^j(P,\mathcal E_\alpha\otimes V(g+(n-2)H)).
\]
This group vanishes by the first step, so \eqref{eq:gxdualonto} is a surjective zero map and \eqref{eq:gxdualhigh} follows.
\end{proof}

In particular $m$ in \eqref{eq:gxrankbnd} can be chosen uniformly in the arc for fixed $V,g$, by the first step of the proof and the deleted complex argument there.

\subsubsection{The projected Euler value}

\sectionopening{Here we apply the projections of Section~\ref{sec:gxtensorcoh} to express the alternating sum of ranks as a limit of Euler characteristics.}

Let $\mathfrak u$ be the ultrafilter in Section~\ref{sec:gxrootfun}. For a sheaf $V$ on a piece with a chosen sheet define
\begin{equation}\label{eq:gxdualeuler}
      c^\Theta(N,V,C';b)=\sum_j(-1)^j r\big(\Theta(\overline K_{C'})
                          \mid H^j(\mathscr X,\widetilde Y_V(b))\big).
\end{equation}
Here we use the full column realization of the final category. By Theorem~\ref{thm:gxtensorstage} these are the projected cohomology groups of $\widetilde{M^\Theta}\otimes f^*V$.

\begin{theorem}\label{thm:gxdualeuler}
All the groups in \eqref{eq:gxdualeuler} are represented by objects of the final coefficient category, with zero groups for $j>a$. For $g=\Delta b$ the value is
\begin{equation}\label{eq:gxduallimit}
  c^\Theta(N,V,C';b)=
       \lim_{e\to\mathfrak u} r^{-a}\sum_{\alpha\in A_0}\omega_\alpha\,
            c_{\mathbf a(\alpha)}(N,V(g)\otimes G_r,C'),\qquad r=p^e .
\end{equation}
The summands before applying the weights are independent of the vertex. The same conclusions hold for the unprojected value of a sheaf supported in $Z_P$ without a sheet. A further exact additive change gives the corresponding changed cohomology objects, and preserves the formula for lengths if it preserves lengths on these objects and their projected summands.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:gxtensorcoh} it suffices to compute $\operatorname{res}Y_V$ in old degrees. In each such degree the lengths of \eqref{eq:gxdualtest} are bounded in $r$ by \eqref{eq:gxrootmatrix} and \eqref{eq:gxrootfun}, the finitely many original grades involved having finite length; projection only decreases length.

Let $g+nH$ be a translate as in Lemma~\ref{lem:gxdualhigh} with all further translates in range, let $x_0,\ldots,x_a$ be the axes, and for $m\ge1$ take the full cochain Koszul complex on $x_0^m,\ldots,x_a^m$, starting with the section objects in this translate. For every $\alpha,r$ this complex of sections of twists of $E_{\alpha,r}$ is exact: its sheaf complex is locally contractible with terms acyclic for sections (uniform range); compute the double complex with an affine cover in both orders. For fixed $n,m$ the diagram is finite, with terms bounded as above after the scaled functors and sums, so \eqref{eq:gxdualtest} and exactness give exactness of this Koszul complex on $\operatorname{res}Y_V$ for each $m$, also after a further exact change.

In ordinary modules pass to the filtered colimit in $m$, the transition $m\to m+1$ multiplying the term indexed by $I$ by $\prod_{i\in I}x_i$ (by $1$ for $I=\varnothing$). These are maps of complexes, with colimit the augmented covering complex \eqref{eq:gwgood} in the starting grade, which is exact: a cycle is represented at a finite step, becomes a cycle at a later step, and has a primitive there. This proves goodness of the high translates \emph{after} the coefficient limit.

Finally fix $g$ and choose $m$ with $g+lmH$ in this high range for $1\le l\le a+1$. Deleting the term $I=\varnothing$ of the Koszul complex at $g$ (singletons in degree zero) gives, by contraction, a resolution of the twist in degree $g$ by the terms with $I\ne\varnothing$. These have no higher cohomology and their section objects are the indicated grades, before the change by Lemma~\ref{lem:gxdualhigh} and after it by goodness; so the deleted section complex computes cohomology in both calculations. It has finitely many terms in the bounded family, the projections commute with its maps, and its cohomology and projected images are finite kernels, images and quotients.

Hence, by \eqref{apd:limitformula}, \eqref{eq:gxrootfun} and \eqref{eq:gxmeanrank}, each projected length is the ultralimit of the scaled weighted sum of the original projected lengths, and the alternating sum gives \eqref{eq:gxduallimit}; for fixed $r$, Theorem~\ref{thm:gxclass} gives independence of the vertex. The unprojected case is identical, and the assertion on a further exact change follows since coefficients are changed only on finite section calculations.
\end{proof}

\subsection{Ordinary convergence of the compact class}\label{sec:gxdualordinary}

\sectionopening{In this subsection, we prove ordinary convergence in Section~\ref{sec:gxdualtest} by expressing the normalized tensor operation as a polynomial in $r^{-1}$.}

We strengthen \eqref{eq:gxduallimit}: on rational coherent classes the normalized dual bundles act by a polynomial in $r^{-1}$, so the alternating ranks have an ordinary limit, determined finitely. The proof uses no formula for a dualizing line.

\subsubsection{Two exact operations on the supported group}

\sectionopening{Here we factor the tensor operation of Section~\ref{sec:gxdualtest} into iterates of Frobenius direct image and its right adjoint.}

Fix $Y\subseteq Z_P$ closed. Use the rational group $K_Y$ of coherent classes on $P$ with support in $Y$, as in Section~\ref{sec:gweuler}. On the smooth neighbourhood of $Y$, absolute Frobenius $F$ is finite locally free of rank $p^a$, and sheaves there supported in $Y$ extend uniquely by zero to $P$. Consider the endomorphisms of $K_Y$
\[
                    \mathsf D=F_*,\qquad \mathsf B=F^\flat .
\]
Here, for a finite locally free ring map $R\to S$ and an $R$-module $M$, the second operation is
\[
           M\longmapsto \Hom_R(S,M),\qquad
                   (s\phi)(u)=\phi(su).
\]
We apply this with $R\to S$ Frobenius. As $S$ is finite projective over $R$, $\Hom_R(S,-)$ is exact and commutes with localization; since inverting a function on the target inverts its $p$th power on the source, the construction glues and preserves the support filtration, and $\Hom_R(S,M)$ is finite over $R$, hence over $S$, for finite $M$. Restriction of scalars is exact and preserves coherence and support.

For composable finite locally free maps $R\to S\to T$, evaluation at $1$ in the inner Hom identifies
\[
         \Hom_S(T,\Hom_R(S,M))\simeq\Hom_R(T,M).
\]
Its inverse, $\lambda\mapsto\big(t\mapsto(s\mapsto\lambda(st))\big)$, is $T$-linear. As $\Hom_R(T,R)\otimes_R M\to\Hom_R(T,M)$ is an isomorphism (local free basis), we obtain on classes
\begin{equation}\label{eq:gxdualDB}
                \mathsf D^e \mathsf B^e[V]=[G_r\otimes V],\qquad r=p^e .
\end{equation}
Here $G_r=(F_*^e\OO_P)^\vee$ is formed on the total space $P$.

On $\mathcal F_j/\mathcal F_{j-1}$, counting simple factors at the generic points gives $\mathsf D=[\kappa:\kappa^p]\,1=p^j1$ by Lemma~\ref{lem:gwweight}. Since $\mathsf D\mathsf B$ acts by $\operatorname{rank}G_p=p^a$ by \eqref{eq:gxdualDB}, $\mathsf B$ acts by $p^{a-j}$. This uses no commutation on $K_Y$.

\subsubsection{Two splittings of the support filtration}

\sectionopening{Here we split the dimension filtration of Section~\ref{sec:gweuler} separately for the two Frobenius operations and compare their eigenspaces.}

For $0\le i\le a$ let
\begin{equation}\label{eq:gxdualprojs}
   P_i=\prod_{h\ne i}\frac{\mathsf D-p^h}{p^i-p^h},\qquad
   Q_i=\prod_{h\ne i}\frac{\mathsf B-p^{a-h}}{p^{a-i}-p^{a-h}},
\end{equation}
with $0\le h\le a$. In general $P_i\ne Q_i$.

\begin{theorem}\label{thm:gxdualordinary}
On $K_Y$ there is a polynomial of endomorphisms over $\Q$
\begin{equation}\label{eq:gxdualpoly}
            \mathscr T(z)=\sum_{0\le i\le j\le a} z^{j-i}P_i Q_j
\end{equation}
such that for every $r=p^e$
\[
             \mathscr T(r^{-1})[V]=r^{-a}[V\otimes G_r].
\]
Its constant term $\mathscr T(0)$ is invertible, is the identity on every quotient $\mathcal F_j/\mathcal F_{j-1}$ and fixes the class of each closed point; on $\mathcal F_d$, $\deg\mathscr T\le d$. The polynomial and its inverse preserve the support filtration and commute with tensor by any fixed vector bundle near $Y$.
\end{theorem}
\begin{proof}
Take $(U,\lambda_i)=(\mathsf D,p^i)$ or $(\mathsf B,p^{a-i})$. Since
\[
    (U-\lambda_i)\mathcal F_i\subseteq\mathcal F_{i-1},
\]
applying the factors in descending order gives $\prod_{i=0}^a(U-\lambda_i)=0$, so Lagrange interpolation gives orthogonal projections summing to $1$. In the $j$th one the factors with $i>j$ map into $\mathcal F_j$, those with $i<j$ kill $\mathcal F_{j-1}$, and evaluation at $\lambda_j$ shows it is the identity on $\mathcal F_j/\mathcal F_{j-1}$.

Thus $P_i Q_j=0$ for $i>j$. Without interchanging any operators, \eqref{eq:gxdualDB} gives
\[
             r^{-a}\mathsf D^e \mathsf B^e
                =\left(\sum_i r^i P_i\right)
                     \left(\sum_j r^{-j} Q_j\right)
                =\mathscr T(r^{-1}) .
\]
On $\mathcal F_d$ only $j\le d$ occurs. Inverting both factors and reversing their order gives the polynomial inverse
\begin{equation}\label{eq:gxdualinv}
                  \sum_{0\le i\le j\le a} z^{j-i}Q_i P_j .
\end{equation}
The two inverse identities hold at all $z=p^{-e}$, hence identically by Vandermonde inversion over $\Q$ (valid for operator coefficients, also on an infinite-dimensional space); in particular $\mathscr T(0)$ is invertible. On each filtration quotient only the corresponding diagonal term survives, acting as $1$. At each $z=p^{-e}$ the operator commutes with tensor by a vector bundle by definition, so by interpolation the polynomial and its inverse do.
\end{proof}

For closed $Y'\subseteq Y$, $K_{Y'}\to K_Y$ commutes with the polynomial by the same argument at each $r$. More generally, let $R$ be a bounded alternating restriction (a finite Tor calculation, a clopen part of the resulting support, then direct image to $P$). For source and target supports in $Z_P$,
\begin{equation}\label{eq:gxdualrestr}
                    R\mathscr T(z)=\mathscr T(z)R .
\end{equation}
Indeed a locally free tensor on $P$ commutes with the homology of the resolution, with restriction to each clopen part, and (local free basis) with direct image; apply this to $G_r$ near the source support and interpolate. Here the bundle on the closed locus is the restriction of the total-space bundle; recomputing the Frobenius operation on the closed locus itself could change the answer.

\subsubsection{The factor from the first lift}

\sectionopening{Here we combine Frobenius pullback from Section~\ref{sec:gweuler} with direct image to recover the first normalized tensor factor.}

Keep $P_i$ from \eqref{eq:gxdualprojs}, and let $\Pi_j$ ($0\le j\le a$) be the projections for Frobenius pullback $\mathcal F=F^*$ of Section~\ref{sec:gweuler}; on $\mathcal F_d$ they agree with those from the shorter list in \eqref{eq:gwpower}, by the annihilator in \eqref{eq:gweigen}. Put
\[
              \mathscr R(z)=\sum_{i\le j} z^{j-i}P_i\Pi_j .
\]
The proof of Theorem~\ref{thm:gxdualordinary} with $\mathcal F$ in place of $\mathsf B$ gives
\begin{equation}\label{eq:gxdualfirst}
  \mathscr R(r^{-1})[V]= r^{-a}[(F_*^e\OO_P)\otimes V],
                  \qquad w_P(V)=\chi(P,\mathscr R(0)[V]).
\end{equation}
The finite identity uses $F_*^e(F^e)^*V=(F_*^e\OO_P)\otimes V$ (restriction of scalars on affines), and $\chi(P,F_*^e\,\cdot\,)=\chi(P,\,\cdot\,)$, the affine complexes agreeing up to an automorphism of $k$; the second formula is the constant term together with \eqref{eq:gwweight}. The commutation and invertibility assertions hold for $\mathscr R$ as well. Moreover $\mathscr R$ and $\mathscr T$ commute: at fixed orders both are tensor products with locally free sheaves near $Y$; interpolate in each variable.

In what follows set
\begin{equation}\label{eq:gxdualJ}
       \mathscr J=\mathscr R(0)\mathscr T(0),\qquad
       w_P^{(2)}(E)=\chi(P,\mathscr J[E]).
\end{equation}
This is an additive weight on the supported group with $w_P^{(2)}(k(x))=1$ for every closed point $x$ of the support, and the same proof gives, for every coherent $E$ there,
\begin{equation}\label{eq:gxdualerror}
            r^{-a}w_P(E\otimes G_r)
                      = w_P^{(2)}(E)+O_E(r^{-1}) .
\end{equation}
Indeed the left side is $w_P(\mathscr T(r^{-1})[E])$. Its value at $z=0$ is not claimed to be $w_P$ on positive dimensional classes.

\begin{example}\label{ex:gxdualplane}
On $P=\mathbb P^2_k$ take $Y=P$. For $r=p^e$ put $m_j=\#\{\nu\in\{0,\ldots,r-1\}^3:\ \nu_0+\nu_1+\nu_2=rj\}$. Then
\[
       F_*^e\OO_P=\bigoplus_{j=0}^2\OO_P(-j)^{m_j},\quad
       m_0=1,\quad m_1=\binom{r+2}{2}-3,\quad m_2=r^2-1-m_1 .
\]
Indeed $F_*^e\OO_P$ is the sheaf of $\bigoplus_n k[x_0,x_1,x_2]_{rn}$ (in degree $n$), with the original ring acting by $r$th powers (fraction rule as in \eqref{eq:gxrootval}); sorting monomials by their exponents modulo $r$ gives the free summands, as coefficients have unique $r$th roots. Here $\binom{r+2}{2}$ counts all $\nu\in\Z_{\ge0}^3$ with $\nu_0+\nu_1+\nu_2=r$, three of which have an entry $r$, the others being those counted by $m_1$; and $m_0+m_1+m_2=r^2$ since $(\nu_0,\nu_1)$ determines $\nu_2$. As $w_P(\OO_P(l))=l^2/2$ (Section~\ref{sec:gweuler}),
\[
          w_P^{(2)}(\OO_P)=
               \lim_{e\to\infty}\frac{m_1+4m_2}{2r^2}
                   =\frac54 ,
\]
whereas $w_P(\OO_P)=0$ and $\chi(P,\OO_P)=1$: the normalization on points does not determine these three functions.
\end{example}

\subsection{The formula for the second projected class}\label{sec:gxdualvalue}

\sectionopening{In this subsection, we apply the two constant terms of Section~\ref{sec:gxdualordinary} to separate the contribution of $P_*$ from the marked intersection with $D$.}

For a supported sheaf $V$ as in Theorem~\ref{thm:gxdualeuler} write
\[
     \partial_\gamma[V]=
           \sum_m(-1)^m\big[(ji)_*
                     \operatorname{Tor}_m^P(\OO_D,V)_\gamma\big].
\]
Here $ji:D\to P$ is the composite inclusion, Tor is indexed homologically, and the clopen portions are those of \eqref{eq:gximove}, selected before forgetting the support or taking the weight; the unprojected $\partial$ uses the entire support. Let $T^{-1}$ be tensoring by $\mathcal T^{-1}$, $\mathcal T=\sigma^*\OO(1)$. Put
\begin{equation}\label{eq:gxdualcoeff}
 \begin{split}
      S^{(2)}(N,V)&=\sum_{l=0}^{b_0} Z_l(\dim_k N_l)\,
                          w_P^{(2)}\big((1-T^{-1})^s[V(lH)]\big),\\
      I^{(2)}_\gamma(V)&=w_P^{(2)}(\partial_\gamma[V]).
 \end{split}
\end{equation}
These expressions are additive on the supported group with its sheet, by the finite Tor bound, the clopen partition and the additivity of \eqref{eq:gxdualJ}.

\begin{theorem}\label{thm:gxdualvalue}
With $g=\Delta b$ one has
\begin{equation}\label{eq:gxdualvalue}
 \begin{split}
    c^\Theta(N,V,C';b)=t\bigg(&\mu(C')\,S^{(2)}(N,V(g))\\
           &+\sum_i e(N,w_i)\sum_\gamma
                      I^{(2)}_\gamma(V(g))\,\mu(A_i\cap\gamma C')\bigg).
 \end{split}
\end{equation}
In particular the alternating value is independent of the mean, the choice of nonprincipal ultrafilter in the second lift and the order of the roots at each vertex. For an unprojected class, replace $\mu(C')$ by $1$, use $\partial$ and use $\mu(A_i)$ in the marked term. The convergence in \eqref{eq:gxduallimit} is ordinary for these alternating sums.
\end{theorem}
\begin{proof}
By the regular sequence calculation of Section~\ref{sec:gxpower}, $B_1,\ldots,B_s$ give a Koszul resolution of $\OO_{P_*}$ on $P$ (off $P_*$ some $B_i$ generates the line and contracts it). Tensored with $V$, its terms and homology are supported in $\operatorname{Supp}V$, so in that group
\[
        \sum_m(-1)^m [j_*
                      \operatorname{Tor}^P_m(\OO_{P_*},V)]
                       =(1-T^{-1})^s[V],
\]
with $j:P_*\hookrightarrow P$ the inclusion; the $s$ equations are applied only once. By \eqref{eq:gxspecdet} the marked term is already a direct restriction from $P$ to $D$.

At each $r$ apply Theorem~\ref{thm:gxclass} to $V(g)\otimes G_r$: its ordinary and marked expressions divided by $r^a$ are those of \eqref{eq:gxdualcoeff} with $w_P^{(2)}$ replaced by
\[
                        E\longmapsto w_P(\mathscr T(r^{-1})E).
\]
Indeed tensor with the locally free $G_r$ on the support commutes with the twisted Koszul calculation and with every clopen part of the alternating restriction, as in \eqref{eq:gxdualrestr}. As $\sum_\alpha\omega_\alpha=1$, \eqref{eq:gxdualerror} gives convergence to the stated value. Without parts or projections the same calculation gives the unprojected case.
\end{proof}

Each Koszul equation contributes $T^{-1}$, and $(1-T^{-1})^s=(-1)^sT^{-s}(1-T)^s$: the kernels agree, but the factor $(-1)^sT^{-s}$ matters on a nonzero class.

\subsubsection{The dimension boundary and a uniform estimate}

\sectionopening{Here we show that the weight of Section~\ref{sec:gxdualordinary} gives the ordinary intersection number when $\dim\operatorname{Supp}V\le a-d_D$ near $D$.}

If $\dim\operatorname{Supp}V\le a-d_D$ near $D$, then for every $g$
\begin{equation}\label{eq:gxdualpoint}
       I^{(2)}_\gamma(V(g))=I_\gamma(V)=
                       \sum_j(-1)^j\chi\big(D,\operatorname{Tor}^P_j
                                                (\OO_D,V)_\gamma\big).
\end{equation}
Indeed, by Section~\ref{sec:gxspecial} the alternating class and its direct image lie in $\mathcal F_0$ (and vanish under strict inequality); on point classes both weights are $1$ and twists act trivially. The same holds at each finite order, as $r^{-a}\operatorname{rank}G_r=1$.

For fixed $V,g$ define $D^{(2)}(V(g))$ as before \eqref{eq:gxclsbnd}, with $w_P^{(2)}$ in both parts. Then
\begin{equation}\label{eq:gxdualbnd}
          |c^\Theta(N,V,C';b)|\le
               t\,s_{b_0}(N)D^{(2)}(V(g))\mu(C').
\end{equation}
Indeed $\sum_i\mu(A_i\cap\gamma C')\le\mu(C')$ by disjointness, with the same bounds on $e(N,w_i)$; for uniformity at finite orders replace $|a_0|$, for a polynomial $\sum_j a_j r^{-j}$, by $\sum_j|a_j|$ ($r\ge1$). Each cohomology group satisfies a bound of the same type with its own constant: in the complex of Theorem~\ref{thm:gxdualeuler} the term of index $j$ is $\binom{a+1}{j+1}$ copies of the sections at twist $g+(j+1)mH$, the projected cohomology is a subquotient of the projected term, bounded by \eqref{eq:gxworddensity} at that degree, and $m$ is uniform by Lemma~\ref{lem:gxdualhigh}. Ordinary convergence is proved only for alternating values.

\subsection{Removing the two Frobenius factors}\label{sec:gxdualremove}

\sectionopening{In this subsection, we invert the two Frobenius factors of Section~\ref{sec:gxdualordinary} on classes with coefficients and compare the resulting functionals on $\ker(1-T)^s$.}

The scalar calculation can be used on the class with chamber coefficients. The removal of two normalized tensors in the geometric vanishing argument is due to \textit{constantterm} \cite{GLN}. We give a finite inversion on the supported groups and also a direct comparison for the incidence class of Theorem~\ref{thm:gincdegree}.

\subsubsection{Transport on the intersection}

\sectionopening{Here we check that restriction to $D$ respects the transport of coefficients in Section~\ref{sec:cycleswithcoeff}.}

Use a complex representation $\rho$ of $\Gamma$ on a space $\mathcal H$. Write $\mathcal M_P(\rho)$ for the anchored group of Section~\ref{sec:cycleswithcoeff} on $P$ with support in $Z_P$. A symbol $[x,V,v]$ has $x\in Z_P$, $V$ coherent with $\operatorname{Supp}V\subseteq\overline{\{x\}}$, and $v\in\mathcal H$; the relations are linearity in $v$, additivity on short exact sequences, and
\begin{equation}\label{eq:gxdualtransport}
            [x,V,\rho(m_P(x,x'))v]=[x',V,v]
\end{equation}
for $x'\in\overline{\{x\}}$ and $\operatorname{Supp}V\subseteq\overline{\{x'\}}$. Thus we may work with rational coherent classes at a fixed anchor, with the sheet starting at the identity at $x$.

Fix the detector sheet on $D$ by the site trivialization of Theorem~\ref{thm:gincdegree}, with starting index $\delta$ at the generic point $z$ of $D$ (local notation of \eqref{eq:gwmove}). For $y\in D\cap\overline{\{x\}}$ put
\[
             \gamma_x(y)=\delta m_P(z,y)m_P(x,y)^{-1}.
\]
It takes the earlier sheet to the detector sheet, so these are the moves of \eqref{eq:gxdualvalue}. Let $\partial_\gamma^D[V]$ be the corresponding alternating Tor class on $D$, so that $(ji)_*\partial_\gamma^D[V]=\partial_\gamma[V]$. Define
\begin{equation}\label{eq:gxdualagainst}
 \begin{split}
       \mathcal I_D[x,V,v]&=
                \sum_\gamma \partial_\gamma^D[V]\otimes\rho(\gamma)v,\\
       L_w[x,V,v]&=
                \sum_\gamma w(\partial_\gamma[V])\,\rho(\gamma)v ,
 \end{split}
\end{equation}
for any additive $\Q$-linear complex-valued weight $w$ on $K_{Z_P}$; $\mathcal I_D$ takes values in $G_0(D)_{\Q}\otimes_{\Q}\mathcal H$. Both maps are well defined: for \eqref{eq:gxdualtransport}, on the smaller support
\[
               \gamma_x(y)m_P(x,x')=\gamma_{x'}(y),
\]
which gives compatibility term by term, and the Tor sequences and restriction to the clopen parts give additivity. The inverse in $\gamma_x$ is on the earlier index; inverting the move on the vector as well would in general violate \eqref{eq:gxdualtransport}.

For $w=\chi(P,-)$, $L_w=(\chi(D,-)\otimes1)\circ\mathcal I_D$ (affine calculation of cohomology under a closed immersion). In the site trivialization the first formula of \eqref{eq:gxdualagainst} is derived restriction with the coefficients transported to that trivialization: at $y\in D\cap\overline{\{x\}}$,
\[
   v\mapsto\rho(m_P(x,y)^{-1})v\mapsto\rho(\delta m_P(z,y))\rho(m_P(x,y)^{-1})v=\rho(\gamma_x(y))v .
\]
Hence on classes restricting to filtration zero this $L_w$ is the degree of Section~\ref{sec:ginc}.

\subsubsection{Inversion and the point calculation}

\sectionopening{Here we apply the inverse of $\mathscr J$ from Section~\ref{sec:gxdualordinary} and compute the marked pairing when the restricted class has filtration degree zero.}

The operators $\mathscr R,\mathscr T$ and their inverses act at each anchor through the formulas on its closed support, hence on $\mathcal M_P(\rho)$, as they commute with the maps for inclusions of supports. They commute with every twist, so $\mathscr J^{\pm1}$ preserves $\ker(1-T)^s$.

\begin{proposition}\label{prop:gxdualremove}
The two maps of \eqref{eq:gxdualagainst} with weights $\chi=\chi(P,-)$ and $w_P^{(2)}$ satisfy
\begin{equation}\label{eq:gxdualremove}
                  L_{w_P^{(2)}}=L_\chi\,\mathscr J .
\end{equation}
Consequently $L_{w_P^{(2)}}|_{\ker(1-T)^s}=0\iff L_\chi|_{\ker(1-T)^s}=0$. For any $\eta$ with $\mathcal I_D\eta$ in filtration zero one has the stronger individual equality $L_{w_P^{(2)}}\eta=L_\chi\eta$. In particular the class $\zeta$ of Theorem~\ref{thm:gincdegree} satisfies
\begin{equation}\label{eq:gxdualtarget}
      (1-T)^s\zeta=0,\qquad
      L_{w_P^{(2)}}\zeta=
       \delta_1 b'_0\Big(\sum_d\mu_{0,d}-r'_0\Big)
                             (-1)^{|\Phi^+|+L}f_c .
\end{equation}
\end{proposition}
\begin{proof}
At a fixed anchor, $\partial_\gamma\mathscr J=\mathscr J\partial_\gamma$ by \eqref{eq:gxdualrestr} and its analogue for $\mathscr R$ (using the partition of the whole intersection with the anchor closure, restricted when necessary); with \eqref{eq:gxdualJ} this gives \eqref{eq:gxdualremove}. If $L_{w_P^{(2)}}=0$ on $\ker(1-T)^s\ni\eta$, then $L_\chi\eta=L_{w_P^{(2)}}\mathscr J^{-1}\eta=0$; the converse follows by applying $\mathscr J$.

For the individual equality, the direct image of $\mathcal I_D\eta$ (coefficients unchanged) lies in filtration zero, where $\mathscr J=1$; apply $\chi$ and \eqref{eq:gxdualagainst}. Only the \emph{sum with its transported coefficients} need lie in filtration zero, not individual presentations of the symbol. Now apply Theorem~\ref{thm:gincdegree}.
\end{proof}

A vanishing argument for $L_{w_P^{(2)}}$ on this single $\zeta$ suffices directly for the contradiction when $r'_0\ne\sum_d\mu_{0,d}$; the proposition gives the exact value to be excluded, not the vanishing.

\section{The averaging inequality}

\subsection{The precise averaging inequality on the incidence}\label{sec:gxmarkedav}

\sectionopening{In this subsection, we specialize the averaging inequality of Section~\ref{sec:av} to the incidence pairing and deduce a sufficient condition for vanishing on $\ker(1-T)^s$.}

We identify the terms of (V9) for the incidence of Section~\ref{sec:ginc}. The uniform estimates in the next two subsections are hypotheses.

Use the measurable sets, $\mu$, the $\Gamma$-action and the symmetry and norm hypotheses of Section~\ref{sec:av}, and coefficients $\mathcal H,\rho$ in $\mathcal M_P(\rho)$ satisfying them. An index is a pair $t=(x,V)$ as in Section~\ref{sec:gxdualremove}, with the earlier sheet starting at $1$ at $x$. Set
\begin{equation}\label{eq:gxmarkedI}
                I(t)=\sum_\gamma I_\gamma^{(2)}(V)\,\gamma
                                    \quad\in\R[\Gamma].
\end{equation}
Here the partition depends on the sheet chosen with the pair, and $I(t)$ has finite support. For $x\leadsto x'$ and coherent $V$ supported on the smaller closure,
\begin{equation}\label{eq:gxmarkedmove}
           I(x',V)=I(x,V)\,m_P(x,x').
\end{equation}
Indeed on the smaller closure $\gamma_{x'}(y)=\gamma_x(y)\,m_P(x,x')$ (multiplication on the \emph{right}). The Tor formula gives additivity on exact sequences with one anchor, so the operator on the coefficient presentation of Section~\ref{sec:av} is $L_{w_P^{(2)}}$.

Use the difference
\begin{equation}\label{eq:gxmarkedDelta}
        \Delta_{\mathcal T}=(1-T)^s,\qquad
        (\Delta_{\mathcal T}S)(x,V,A)=
          \sum_{\nu=0}^s(-1)^\nu\binom{s}{\nu}
                             S(x,V\otimes\mathcal T^\nu,A).
\end{equation}
(The subscript distinguishes it from the retraction of degrees in \eqref{eq:gxretractdeg}.) For $b(t)\in[0,\infty)$ and a finite-dimensional real Euclidean space $E$, let $\mathcal V_b(E)$ be the set of $E$-valued $S(t,A)$, additive on short exact sequences at one anchor, isomorphism invariant and finitely additive in $A$, with
\begin{equation}\label{eq:gxmarkedtest}
 \begin{split}
        S(x',V,A)&=S(x,V,m_P(x,x')A),\\
        \sum_j\|S(t,A_j)\|&\le b(t)
                                 \quad(A_j\text{ pairwise disjoint}).
 \end{split}
\end{equation}
The first relation is imposed only for $x\leadsto x'$ and $V$ supported on the smaller closure, as in \eqref{eq:gxmarkedmove}. This is the class of Section~\ref{sec:av} for the given presentation.

For finitely many disjoint $C_i$ and $u_i\in E$ with $\|u_i\|\le1$ put
\begin{equation}\label{eq:gxmarkedH}
       H(t,A)=\sum_{i,\gamma} I(t)_\gamma\,\mu(C_i\cap\gamma A)\,u_i .
\end{equation}
By \eqref{eq:gxmarkedmove}, $H$ obeys the two additivities and the transport law of \eqref{eq:gxmarkedtest}. For fixed $\gamma$ the sets $C_i\cap\gamma A_j$ are pairwise disjoint in $(i,j)$, so the variation of $H$ at $t$ is at most $\sum_\gamma |I(t)_\gamma|$, and $\|H(t,A)\|\le\mu(A)\sum_\gamma |I(t)_\gamma|$. These bounds supply no small factor.

\begin{proposition}\label{prop:gxmarkedav}
Suppose there is $b$ as above such that for every $\epsilon>0$ there is $W_\epsilon<\infty$ such that, for all $E,C_i,u_i$, every finite set of evaluations of \eqref{eq:gxmarkedH} is approximated arbitrarily well there by
\begin{equation}\label{eq:gxmarkednear}
             \epsilon S+W_\epsilon\,\Delta_{\mathcal T} S',
                      \qquad S,S'\in\mathcal V_b(E).
\end{equation}
Then $L_\chi|_{\ker(1-T)^s}=0$; in particular \eqref{eq:gxdualtarget} cannot be nonzero.
\end{proposition}
\begin{proof}
Apply a real functional of the finite evaluations to the approximations: the two terms are bounded in absolute value by $\epsilon a_0$ and $|W_\epsilon|a_1$ (notation preceding (V9)). Letting the approximation error tend to $0$ gives (V9) with \eqref{eq:gxmarkedI} for the anchored presentation.

In the real version the isomorphism and exact sequence relations have integer coefficients and the transports are single group elements; complex linearity is handled via the underlying real space (Section~\ref{sec:av}). Proposition~\ref{prop:deg} gives vanishing of $L_{w_P^{(2)}}$; apply Proposition~\ref{prop:gxdualremove}.
\end{proof}

\subsubsection{A version using only finitely many pairs}

\sectionopening{Here we reduce the averaging argument of Section~\ref{sec:av} for a fixed class to the finitely many sheaves and relations in a presentation of its annihilating equation.}

We weaken the hypothesis for a single class; the constants in the estimates on a cut may then depend on the geometric data presenting the class. Choose
\[
             \zeta=\sum_{j=1}^J[t_j,v_j]\in\ker\Delta_{\mathcal T}.
\]
Lift as in Proposition~\ref{prop:deg}: there are a free real group module $M$, a module map $q:M\to\mathcal H$ and $m_j,r_l\in M$ with
\begin{equation}\label{eq:gxmarkedlift}
    qm_j=v_j,\qquad qr_l=0,\qquad
    \sum_j\Delta_{\mathcal T}[t_j,m_j]=\sum_{l=1}^L[s_l,r_l].
\end{equation}
Write the last equality, after imposing linearity in $M$, as a finite sum of pair relations with coefficients in $M$, and restrict $M$ to the finite free submodule spanned by the basis elements occurring on either side or in these relations (the restricted $q$ need not be surjective). Let $\mathscr R$ be the set of relations used and $\mathscr F$ the set of pairs occurring in them or on either side, including the indicated twists of each $t_j$; both may be enlarged by finite sets.

An invariant on this list need be finitely additive in $A$ only at pairs in $\mathscr F$, and obey \eqref{eq:gxmarkedtest} and the exact sequence and isomorphism rules only for relations in $\mathscr R$; variation bounds are imposed separately. For an $\R$-linear equivariant map $\Phi$ from the finite free module to $E$-valued step functions define
\[
 \langle t,m;S\rangle_\Phi=
  \sum_{w\in{\rm im}\,\Phi(m)}
        \big\langle w,S(t,\{\Phi(m)=w\})\big\rangle,\qquad
 \ell_\Phi(S)=\sum_j\langle t_j,m_j;S\rangle_\Phi .
\]
Here $\ell_\Phi$ uses only the unshifted $t_j$. By finite additivity on common refinements $\langle t,m;S\rangle_\Phi$ is linear in $m$, and transport across each relation holds since the level sets of $\sigma(\gamma)\Phi(m)$ are the $\gamma$-translates of those of $\Phi(m)$. Hence
\begin{equation}\label{eq:gxmarkedexact}
        \ell_\Phi(\Delta_{\mathcal T} S)
                          =\sum_l\langle s_l,r_l;S\rangle_\Phi
\end{equation}
for every invariant on the list. Only the left side involves the line twists.

\begin{lemma}\label{lem:gxmarkedfinite}
Fix finite coefficients $b_j,d_l\ge0$. Write
\[
     B_\Phi=\sum_j b_j\|\Phi(m_j)\|_\infty,\qquad
     D_\Phi=\sum_l d_l\|\Phi(r_l)\|_\infty.
\]
Suppose that for each $\epsilon>0$ there is $W_\epsilon\in[0,\infty)$ such that for all $E,C_i,u_i,\Phi$ as above
\begin{equation}\label{eq:gxmarkedsmall}
             |\ell_\Phi(H)|\le\epsilon B_\Phi+W_\epsilon D_\Phi .
\end{equation}
Then $L_{w_P^{(2)}}\zeta=0$. It suffices to approximate $H$ arbitrarily well on every prescribed finite list of evaluations at the $t_j$ by $P'+\Delta_{\mathcal T} Q'$, where $P'$ has variation at most $\epsilon b_j$ at $t_j$ and $Q'$ is an invariant on the list with variation at most $W_\epsilon d_l$ at $s_l$.
\end{lemma}
\begin{proof}
Sufficiency: prescribe the finite evaluations defining $\ell_\Phi$. Disjointness of the level sets gives $|\ell_\Phi(P')|\le\epsilon B_\Phi$, and \eqref{eq:gxmarkedexact} with the same argument at each $l$ gives $|\ell_\Phi(\Delta_{\mathcal T}Q')|\le W_\epsilon D_\Phi$. Letting the approximation error tend to $0$ gives \eqref{eq:gxmarkedsmall}.

Put $a=\sum_j I(t_j)m_j$, let $\Phi$ take arbitrary step-function values on the generators, let $C_i$ be the level sets of $\Phi(a)$, and let $u_i$ be the unit direction of the value of $\Phi(a)$ on $C_i$ ($u_i=0$ for the value $0$). By \eqref{eq:gxmarkedH},
\[
   \ell_\Phi(H)=
     \sum_i\int_{C_i}\Big\langle u_i,\sum_j\sigma(I(t_j))\Phi(m_j)
                                  \Big\rangle\,d\mu
                 =\int\|\Phi(a)\|\,d\mu .
\]
Thus (V7) holds with constants $\epsilon\sum_j b_j$ and $W_\epsilon\sum_l d_l$. By Lemma~\ref{lem:mean}, evaluated on the $q$-images of the free generators, all residual terms in (V8) vanish and
\[
   \|L_{w_P^{(2)}}\zeta\|^2
       \le 2\epsilon^2\Big(\sum_j b_j\Big)^2\sum_j\|v_j\|^2 .
\]
The coefficients and the presentation are fixed before $\epsilon$; let $\epsilon\to0$.
\end{proof}

If the right side of \eqref{eq:gxdualtarget} is nonzero, \eqref{eq:gxmarkedsmall} for the single incidence vector gives a contradiction. The finite list bounds neither $\dim E$ nor the number of level sets; both may grow, even for a fixed free module, in the averaging proof of Lemma~\ref{lem:mean}.

\subsection{Estimating the two retained objects}\label{sec:gxmarkedpair}

\sectionopening{In this subsection, we reduce the finite averaging inequality of Section~\ref{sec:gxmarkedav} to separate estimates for the marked and unmarked objects and an identity for their difference.}

The two applications, with and without the marked combinations, and the use of round families are due to \textit{constantterm} \cite{GLN}.

Take
\[
            \mathscr Y=\mathscr X\times_k\mathbf P^q ,
        \qquad G_{\mathscr Y}=G_{\mathscr X}\oplus\Z ,
\]
with old degrees $b$ pulled back as $\bar b=(f_G b,0)$. Use the ordinary pairs $(X_i,Y_i)$ of \eqref{eq:gxordered} and write $e_i$ also for $(e_i,0)$. Thus
\[
                     \bar T=\sum_{i=1}^s e_i.
\]
Use the category of finite complexes of Section~\ref{sec:gplocal} on the product (graded operators on the first factor, spectator operators on the second), the size $n$ of \eqref{eq:gpsize} for a fixed list of product axes (with the realization and length of that category), and fixed twists preserving finite objects. For real $z$ additive on triangles put $(\tau_g z)(J)=z(J(g))$ and
\[
               \nabla=\prod_{i=1}^s(1-\tau_{e_i}).
\]
These are \emph{positive} internal twists; they commute with cohomological translation.

\begin{lemma}\label{lem:gxmarkedfactorial}
For every such $z$,
\begin{equation}\label{eq:gxmarkedfactorial}
                   (1-\tau_{\bar T})^s z=s!\,\nabla z .
\end{equation}
\end{lemma}
\begin{proof}
The Koszul complex of $(X_i,Y_i)$ is locally contractible, since on each chart of their cover one of them is an invertible map of line bundles. In degrees $0,e_i,2e_i$ on translates of $J$ its zero class gives $z(J)-2z(J(e_i))+z(J(2e_i))=0$ for all translates, i.e.\ the commuting operators $u_i=1-\tau_{e_i}$ satisfy $u_i^2=0$ on the span of translates of $z$. As $1-\tau_{\bar T}=1-\prod_i(1-u_i)=\sum_iu_i+(\text{degree}\ge2)$ and monomials of degree $>s$ in the $u_i$ vanish by $u_i^2=0$,
\[
      (1-\tau_{\bar T})^s=\Big(\sum_iu_i\Big)^s=s!\prod_iu_i=s!\,\nabla
\]
(also for $s=0$). Division by $s!$ concerns real values, even if the characteristic of $k$ divides $s!$.
\end{proof}

\subsubsection{The precise hypothesis on the cut}

\sectionopening{Here we derive the approximation in Section~\ref{sec:gxmarkedav} from bounds on additive functions and their differences under twisting.}

For a finite object $K$, $\delta>0$ and $W\ge0$ consider the condition: for every real $z$ additive on triangles of finite objects and all $a,a'\ge0$,
\begin{equation}\label{eq:gxmarkedcut}
 \left.
   \begin{aligned}
       |z(J)|&\le a\,n(J)\\
       |(\nabla z)(J)|&\le a'\,n(J)
   \end{aligned}
      \right\}\quad\text{for all finite }J
   \quad\Longrightarrow\quad
                |z(K)|\le\delta a+W a'.
\end{equation}
This is a separate assertion on the retained object; comparing $K$ with an uncut object on a chosen support need not supply the small coefficient $\delta$.

For the finite presentation \eqref{eq:gxmarkedlift} consider vector functions $p(J;t,A)$ ($J$ finite, $t$ a prescribed pair, $A$ a prescribed set) such that:
\begin{enumerate}
\item $p$ is additive on triangles in $J$, and for every $J$ it is an invariant for $\mathscr F,\mathscr R$ as in Section~\ref{sec:gxmarkedav};
\item for $t_j=(x_j,V_j)$ and $0\le h\le s$,
\begin{equation}\label{eq:gxmarkedchange}
   p(J(h\bar T);t_j,A)=p(J;(x_j,V_j\otimes\mathcal T^h),A);
\end{equation}
\item the variations in $A$ at $t_j,s_l$ are at most $b_j n(J)$ and $d_l n(J)$ respectively.
\end{enumerate}
We write $p(J)=p(J;\cdot,\cdot)$.

\begin{proposition}\label{prop:gxmarkedpair}
Fix $b_j,d_l$. Suppose that for each $\delta>0$ there is $W\in[0,\infty)$ such that for all $E,C_i,u_i$ there are finite objects $K^+,K^0$ satisfying \eqref{eq:gxmarkedcut} and functions $p^+,p^0$ as above with
\begin{equation}\label{eq:gxmarkedpair}
             p^+(K^+;t_j,A)-p^0(K^0;t_j,A)=H(t_j,A)
\end{equation}
for all $j,A$. The two categories and coefficient lengths may differ. Then $L_{w_P^{(2)}}\zeta=0$.
\end{proposition}
\begin{proof}
Fix $\Phi$ for both terms; suppressing the superscript, put $z(J)=\ell_\Phi(p(J))$. By the variation bound $|z(J)|\le B_\Phi n(J)$, and
\[
 \begin{split}
      s!\,(\nabla z)(J)
           &=\ell_\Phi(\Delta_{\mathcal T}p(J))\\
           &=\sum_l\langle s_l,r_l;p(J)\rangle_\Phi
 \end{split}
\]
by Lemma~\ref{lem:gxmarkedfactorial} with \eqref{eq:gxmarkedchange}, and by \eqref{eq:gxmarkedexact}. Hence $|(\nabla z)(J)|\le D_\Phi n(J)/s!$; all summands are evaluated at the same $J$, so no estimate of $n(J(g))$ with constant one is needed. Applying \eqref{eq:gxmarkedcut} to both functions and subtracting via \eqref{eq:gxmarkedpair},
\[
              |\ell_\Phi(H)|\le 2\delta B_\Phi+2 W D_\Phi/s! .
\]
Take $\delta=\epsilon/2$ and apply Lemma~\ref{lem:gxmarkedfinite}.
\end{proof}

The proof uses only the functionals $z$. It applies equally if the two objects depend on the evaluations used by $\Phi$, with arbitrarily small error there in \eqref{eq:gxmarkedpair} and the same constants (take a limit at this fixed finite evaluation). In neither form may $W$ be chosen after $\dim E$.

\subsubsection{Vector bounds from a round family}

\sectionopening{Here we use roundness for the exact triples of Section~\ref{sec:gdpush} to deduce a vector estimate from scalar bounds on disjoint sets.}

Use the bundle convention of \eqref{eq:gdmat}--\eqref{eq:gdsol} with a second algebra $\mathfrak R$ over $k[y_0,\ldots,y_q]$. Write $p_W(J;t,A)$ for scalar invariants with a right bundle $W$, additive in the exact triples defined in Section~\ref{sec:gdpush}, and extend by finite real linearity in $W$.

Assume requirements 1 and 2 for $p$, and that at the required pairs $t$, for disjoint $A_\nu$ and individually chosen combinations $\omega_\nu$ of weight $\le c$ as in \eqref{eq:gdcost},
\begin{equation}\label{eq:gxmarkedbill}
       \sum_\nu |p_{\omega_\nu}(J;t,A_\nu)|
                                    \le b(t)n(J).
\end{equation}
Let the right combinations $\theta_1,\ldots,\theta_d$ be \emph{round} with bound $c$: for each $v\in\R^d$ with $\|v\|\le1$ there is a combination $\omega$ of weight $\le c$ with
\[
                     L(\omega)=\sum_{\nu=1}^d v_\nu L(\theta_\nu)
\]
for every real function $L$ on bundles additive in exact triples, in particular for the scalar invariants. With $d=\dim E$ and an orthonormal basis of $E$ put
\[
               p_\theta(J;t,A)=(p_{\theta_\nu}(J;t,A))_{\nu=1}^d .
\]
For disjoint $A_\nu$ apply roundness with $v$ the unit direction of $p_\theta(J;t,A_\nu)$ ($v=0$ if it vanishes); then $\|p_\theta(J;t,A_\nu)\|=p_{\omega_\nu}(J;t,A_\nu)$. Thus \eqref{eq:gxmarkedbill} gives the variation bound with $b_j=b(t_j)$, $d_l=b(s_l)$, also when $n(J)=0$. The other requirements follow by linearity.

The coefficients of the individual $\theta_\nu$ need no prior bound. A variation bound for one \emph{fixed} cheap combination, even uniform in it, would not suffice, since different sets require different directions.

\subsubsection{Fixing the two algebras}

\sectionopening{Here we apply the regularity argument of Section~\ref{sec:gmfinite} to choose both algebras independently of the dimension of the space of test vectors.}

We recall the construction of Section~\ref{sec:gmfinite} and check its effect on exact triples and roundness. Suppose that in each dimension $d$ the algebras for either side are nonnegatively graded over $R_0=k[y_0,\ldots,y_q]$ with central structural map, and as graded $R_0$-modules have the section identity and positive cohomology vanishing at all twists at least a common $c_0$. For one side write the algebras as $B_d$. Form the graded algebra $B$ whose homogeneous elements are
\[
       (a,(b_d)_d),\qquad a\in R_0,\quad b_d\in B_d,\quad
                      b_d=a1_d\text{ for all but finitely many }d ,
\]
all in the same degree, with componentwise operations; each projection $B\to B_d$ is unital. Subtracting $(a1_d)_d$ gives $B\cong R_0\oplus\bigoplus_d B_d$ as $R_0$-modules. Finite covering complexes commute with direct sums, so it remains to check $R_0$ in nonnegative degrees, where each Laurent monomial has a nonnegative exponent; inserting its index contracts the corresponding complex (including the augmentation for polynomial monomials).

Include bundle matrices from $B_d$ in the $d$ component of $B$ with scalar part $0$. This inclusion is multiplicative and $R_0$-linear, hence preserves \eqref{eq:gdmat}. On a $B$-module with some $y_i$ invertible every solution $z$ satisfies $z=1_dz$, since $y_i^{d_W}z$ lies in the summand of $1_d$ and $y_i^{-1}$ commutes with $1_d$.

On this summand the action is a unital $B_d$-action, so exact triples remain exact under inclusion (applied also to their arrow matrices). Hence an additive scalar invariant on $B$ restricts to one on the original bundles, and roundness is preserved with the same coefficients. Pull back the module on which numerical duality is computed along the projections on the two sides.

The coordinates still agree, the actions commute and the equation systems are unchanged; likewise for diagrams with equivariant maps. If $k$ and the original algebras are countable, so is $B$, the exceptional sets being finite.

This concerns only the algebras; it does not construct the round families or the numerical duality used next.

\subsection{Two bundle invariants and cancellation of the unmarked term}\label{sec:gxmarkedeta}

\sectionopening{In this subsection, we compute the difference required in Section~\ref{sec:gxmarkedpair} by evaluating the same right bundles on the two objects.}

Keep $R_0=k[y_0,\ldots,y_q]$. Let $N$ be graded with $\dim_kN_j<\infty$ for all $j$, with commuting graded actions of $\mathfrak L,\mathfrak R$ inducing the same $R_0$-action, and regular in nonnegative grades as in Section~\ref{sec:gdbox}. For bundles $U$ over $\mathfrak L$ and $W$ over $\mathfrak R$ use $a_U,u_U,d_U$ and $a_W,u_W,d_W$ as in \eqref{eq:gdmat}, with left actions on both lists of columns.

For $j\in\Z$ let $h_j(U,W)$ be the $k$-dimension of the space of arrays
\[
            z_{\alpha b}\in N_{j+u_U+u_W},
           \qquad 1\le\alpha\le a_U,\quad 1\le b\le a_W ,
\]
subject to
\begin{equation}\label{eq:gxmarkedjoint}
 \begin{split}
       \sum_{\alpha'}(D_i^U)_{\alpha\alpha'}z_{\alpha'b}
                             &=y_i^{d_U}z_{\alpha b},\\
       \sum_{b'}(D_i^W)_{bb'}z_{\alpha b'}
                             &=y_i^{d_W}z_{\alpha b}
             \qquad (0\le i\le q).
 \end{split}
\end{equation}
Extend $h_j$ bilinearly to finite real combinations. The two equations may have different target degrees; no tensor product of the separate solution spaces is meant.

Let $J_W(N)\subset N(u_W)^{a_W}$ be the graded module of solutions of the second system, and
\[
                       S_{W,b}=J_W(N)(b).
\]
It retains the first action by commutation and centrality. For $b\ge qd_W$, $S_{W,b}$ is regular in nonnegative grades by Lemma~\ref{lem:gdbox} and the local idempotent description: by exactness of localization on the finite equations its sheaf is the twisted solution sheaf, and all further nonnegative twists satisfy the section identity and the high acyclicity proved there. For $m\ge0$,
\begin{equation}\label{eq:gxmarkediter}
             \dim_k S_U(S_{W,b},m)= h_{m+b}(U,W)
\end{equation}
in the notation for sections in Lemma~\ref{lem:gdbox}: an element of the left kernel is an array $(z_{\alpha b})$ satisfying both systems of \eqref{eq:gxmarkedjoint}, and conversely, the first equations being checked via $J_W(N)\hookrightarrow N(u_W)^{a_W}$ also in the target degree. Both internal shifts enter exactly once.

Put
\[
   \lambda_l=(-1)^{l-1}\binom{q+1}{l}\quad(1\le l\le q+1),
                 \qquad \sum_l\lambda_l=1 .
\]
Fix left combinations $w_i$ of weight at most $c$ for $u_i$ and right combinations $\theta_\nu$ for the basis of $E$. Assume there is $\kappa>0$ such that
\begin{equation}\label{eq:gxmarkeddual}
              h_j(w_i,\theta_\nu)=\kappa(u_i)_\nu
                       \qquad\text{for all sufficiently large }j .
\end{equation}
Only this eventual identity is needed; it is a hypothesis on the spectator data.

\begin{lemma}\label{lem:gxmarkedeta}
For every sufficiently large positive integer $n_R$,
\begin{equation}\label{eq:gxmarkedeta}
        \sum_W\theta_\nu(W)\sum_{l=1}^{q+1}\lambda_l\,
                    e(S_{W,ln_R},w_i)=\kappa(u_i)_\nu
\end{equation}
for all the given $i,\nu$.
\end{lemma}
\begin{proof}
Fix $n_L=\max(1,qc)$ as in \eqref{eq:gdeulerbound}, and choose $n_R\ge\max(1,qd_W)$ for every $W$ in the right supports, with $n_R$ in the common tail of \eqref{eq:gxmarkeddual}; this finite choice may depend on the combinations, and only bundles in the supports are summed. By \eqref{eq:gdeuler} and \eqref{eq:gxmarkediter} the left side is
\[
           \sum_{l,m=1}^{q+1}\lambda_l\lambda_m
                                  h_{ln_R+mn_L}(w_i,\theta_\nu).
\]
Each index lies in the common tail, so by \eqref{eq:gxmarkeddual} this equals $\kappa(u_i)_\nu\big(\sum_l\lambda_l\big)^2=\kappa(u_i)_\nu$. No single $h_j(U,W)$ is asserted to stabilize.
\end{proof}

\subsubsection{The common charge}

\sectionopening{Here we use the same scale and coefficients in both applications of Section~\ref{sec:gxdualvalue} so that the unmarked Euler characteristics cancel term by term.}

Use $A_i=C_i$ in \eqref{eq:gxdualvalue}, the combinations $w_i$ in the first construction and zero combinations in the second, and the same
\[
                  \text{scale }t=\kappa^{-1},\qquad
                        b_0,\ Z_0,\ldots,Z_{b_0}
\]
in both (available by Theorem~\ref{thm:gdbox}; here $t$ denotes the scale only in the common charge formula). Write $c^{\Theta,+}$ and $c^{\Theta,0}$ for the resulting numerical functions of Theorem~\ref{thm:gxdualvalue}. At an index $\xi=(x,V)$ with sheet, set
\begin{equation}\label{eq:gxmarkedzero}
        P_W^\sigma(\xi,A;n_R)
          =\sum_{l=1}^{q+1}\lambda_l\,
                  c^{\Theta,\sigma}(S_{W,ln_R},V,A;0),
\end{equation}
where $\sigma\in\{+,0\}$, the last argument is stage degree $0$, and line twists of the pair are included in $V$.

\begin{theorem}\label{thm:gxmarkedcancel}
Under \eqref{eq:gxmarkeddual}, for every $n_R$ as in Lemma~\ref{lem:gxmarkedeta} and every such pair one has
\begin{equation}\label{eq:gxmarkedcancel}
   \sum_W\theta_\nu(W)
        \big(P_W^+(\xi,A;n_R)-P_W^0(\xi,A;n_R)\big)
                                           =H(\xi,A)_\nu .
\end{equation}
\end{theorem}
\begin{proof}
At fixed $W,l$ the two unmarked terms are both
\[
                  \kappa^{-1}\mu(A)S^{(2)}(S_{W,ln_R},V),
\]
since the sheaf, graded dimensions, coefficients and both normalized weight operations are common (no isomorphism between the two coefficient categories is chosen). By \eqref{eq:gxdualvalue} the difference is
\[
  \kappa^{-1}\sum_i e(S_{W,ln_R},w_i)
                       \sum_\gamma I(\xi)_\gamma\,\mu(C_i\cap\gamma A).
\]
Multiply by $\theta_\nu(W)\lambda_l$ and sum over $W,l$: by Lemma~\ref{lem:gxmarkedeta} the coefficient of the inner sum becomes $(u_i)_\nu$, giving \eqref{eq:gxmarkedH}, with $\gamma$ acting on $A$ in the order fixed by \eqref{eq:gxmarkedmove}.
\end{proof}

Thus to apply Proposition~\ref{prop:gxmarkedpair} with these scalar invariants it suffices, besides its estimates and roundness, to identify for each of the two choices
\begin{equation}\label{eq:gxmarkedidentify}
                  p_W^\sigma(K^\sigma;t_j,A)=
                              P_W^\sigma(t_j,A;n_R)
             \qquad(\sigma\in\{+,0\})
\end{equation}
for the required right bundles and all large $n_R$ (or after applying the right combinations). A common $n_R$ serves any finite set of eventual comparisons and may be chosen after the data: it only computes the value at twist $0$, changing neither object nor the constants in \eqref{eq:gxmarkedcut}.

Charges chosen separately on the two sides could leave a multiple of $\mu(A)S^{(2)}$ in the difference; the cancellation uses the same scale and the same background coefficients.

\subsection{The word algebra on the ordered product}\label{sec:gxmarkedstage}

\sectionopening{In this subsection, we extend the word operators of Section~\ref{sec:gxword} to the ordered product and verify the hypotheses for the scalar bundle invariants.}

We check the scalar hypotheses needed to construct the finite invariants in Section~\ref{sec:gxmarkedpair}. Recall the graded ring $A_{\mathscr X}$ of \eqref{eq:gxordered}, the central extension $W_{\mathscr X}=A_{\mathscr X}\otimes_A W$ and the right spectator algebra $\mathfrak R$. Use
\[
 \mathcal B_{\mathscr Y}=W_{\mathscr X}\otimes_k\mathfrak R,\qquad
 H_{\mathscr X}=f_GH+\sum_i e_i+e_U,\qquad
        h_{\mathscr X}=m H_{\mathscr X},\qquad
        h_{\mathscr Y}=(h_{\mathscr X},1)
\]
for a fixed $m\ge1$. For the first axes $z_\alpha$ take the $m$-th powers of all products
\[
                  x_l\,P_1\cdots P_s U_j,\qquad P_i\in\{X_i,Y_i\},
\]
where the $x_l$ are the old generating coordinates of $H$; on the product use $z_\alpha y_j$. The opens are affine by Proposition~\ref{prop:gxordered} (refining the base by the trivializations if necessary): over the affine open of $x_l$ the selected charts of the copies of $\mathbf P^1$ and of the last projective space are affine spaces, in which the coefficient point equalities define a closed subscheme.

Inverting the selected product inverts all its factors, and the trivializations of the old lines, the chosen coordinates of the pairs and the extra coordinate give the full graded description; for the pairs the single relation determines one trivialization from the others, the product of the selected entries trivializing the pullback of $\mathcal T$.

In particular $\widetilde{W_{\mathscr X}}=f^*\widetilde W$ with its algebra action: on trivializations a homogeneous old section is a degree-zero section times a monomial in the local generators, which in the scalar extension is a unit of the pulled degree and moves to the first tensor factor; so degree zero gives ordinary scalar extension, with inverse given by tensoring degree-zero elements.

\begin{proposition}\label{prop:gxmarkedstage}
The two lists of axes satisfy \eqref{eq:gpaxis}. The first algebra has zero positive covering cohomology on every sufficiently high fixed translate of the $h_{\mathscr X}$-ray. If the second algebra has zero positive covering cohomology for all sufficiently large degrees, then $\mathcal B_{\mathscr Y}$ satisfies \eqref{eq:glregular}. All thresholds on the product ray can be taken uniformly for a fixed threshold on the second algebra.
\end{proposition}
\begin{proof}
Write a first degree as $g=f_G b+\sum l_i e_i+l_U e_U$ (any expression). On the displayed axis choose $M$ with $mM\ge\max(l_1,\ldots,l_s,l_U)$ such that a generating family $t_\nu$ of degree $mMH-b$ in the old ring exists. By \eqref{eq:gwaxis}, $x_l^{mN}\in(t_\nu)_\nu$ with homogeneous coefficients for $N\gg0$. Multiply the generators by
\[
                     \prod_i P_i^{mM-l_i}\, U_j^{mM-l_U}
\]
and the coefficients by the complementary monomials: this writes $z_\alpha^N$ ($N\gg0$) in the ideal of generators of degree $Mh_{\mathscr X}-g$, as required. For a second degree $v$ include $y_j^{M-v}$ on the generator side and $y_j^{N-M+v}$ on the other, with $M\gg0$, then $N\gg0$. The argument is in the central ring, so it persists after extension to the word algebra and to any spectator algebra.

Let $\pi_Q:Q\to P$ be the finite map. A line of fixed degree on $\mathscr X$ is the product of the pullbacks of a line $\mathcal L$ on $Q$ and of $\OO(v)$ on $\mathbf P^n$. Then $\mathcal V=(\pi_Q)_*\mathcal L$ is a vector bundle on $P$: over an affine base open the invertible module is a summand of a finite sum of copies of the finite locally free algebra, so its direct image is finite projective.

Using $\sum e_i=f_G T$ in the twist by $u H_{\mathscr X}$, the finite affine calculation on $Q$ of the cohomology of the twisted factor reduces to that on $P$ of
\begin{equation}\label{eq:gxmarkedreg}
              \widetilde W\otimes\mathcal V(uH+uT).
\end{equation}
Indeed sections over the inverse image of an affine open are given by scalar extension followed by tensor with the invertible module, which by associativity is the tensor on $P$ displayed; finite affine covers and intersections give the comparison also for the possibly infinite $\widetilde W$.

First let $0\le j\le s$ and consider $\widetilde W\otimes\mathcal V(uH+jT)$. Resolve $\mathcal V(jT)$ for $a+1$ steps by sums of negative twists of $H$ (high generation, Section~\ref{sec:gpresentation}). The kernels are locally free by local splitting from the right, so the sequences stay exact after $\otimes\widetilde W(uH)$, and the free terms have zero positive cohomology for $u\gg0$ by Proposition~\ref{prop:gwfrac}. Since the old cover has $a+1$ members, the injections $H^i(Q')\hookrightarrow H^{i+1}(K')$ ($i>0$) for each successive quotient $Q'$ and next kernel $K'$ give vanishing, for the finitely many $j$ with one threshold.

Fix such $u$. For $j>s$ tensor the homological Koszul complex of $B_0,\ldots,B_s$, ending in degree $uH+jT$, with $\widetilde W\otimes\mathcal V$. It is locally contractible, and its earlier terms have $T$-index in $[j-s-1,j-1]$, hence zero positive cohomology by induction. The deleted complex resolves the last sheaf by terms in nonpositive cochain degrees, so its positive cohomology vanishes too. Hence the vanishing holds for all $j\ge0$ at the same $u$, in particular for \eqref{eq:gxmarkedreg}, without letting the threshold of Proposition~\ref{prop:gwfrac} vary with $uT$.

The second factor of $\mathscr X$ contributes $\OO(v+u)$, with no positive cohomology for $u\gg0$. The tensor calculation of Section~\ref{sec:gdbox} applies to the two covering complexes (rectangular cover, then both orders of comparison with the product axes). Taking $u\in m\Z$ gives the first vanishing; the same calculation for $\mathcal B_{\mathscr Y}$ and the spectator algebra gives the uniform vanishing of ordinary cohomology.
\end{proof}

Write $\alpha=0,\ldots,r_X$ (repeating the lists if necessary so that $r_X\ge1$) and index the product axes by $0,\ldots,r$, $r+1=(r_X+1)(q+1)$. Let $n_X,n_Y$ be the sizes and $C^X_g,C^Y_b$ the twist constants of Proposition~\ref{prop:gpsize}; they depend only on the fixed scalar data. Theorem~\ref{thm:gmop} applies to the product algebra with any fixed finite list of twists, including the pencil twists and their negatives; it does not by itself give \eqref{eq:gxmarkedcut}.

\subsubsection{A polarization using pure old degrees}\label{sec:gxcutpolar}

\sectionopening{Here we use the generating forms of Section~\ref{sec:gpresentation} to choose a very ample degree $f_Gh_0+e_U$ with $h_0$ a multiple of $H$.}

Alternatively, choose $c_H\in4\Z$, $c_H>0$, so large that $(c_H-1)H-T$ is generated on $P$ by forms in $A$ (Section~\ref{sec:gpresentation}), and put
\[
  h_0=c_H H,\qquad
  H'_{\mathscr X}=f_G h_0+e_U,\qquad
  h_{\mathscr X}=m H'_{\mathscr X},\qquad
  h_{\mathscr Y}=(h_{\mathscr X},1),\quad m\ge1.
\]
Then $H'_{\mathscr X}=H_{\mathscr X}+f_G((c_H-1)H-T)$ is very ample: products of sections of the embedding system and of a generating system give a closed immersion, via the graph of the second morphism and the projective product embedding. For axes one can use
\begin{equation}\label{eq:gxcutpolar}
                      z_{\lambda j}=(f^\#a_\lambda U_j)^m ,
\end{equation}
where the $a_\lambda$ span $A_{h_0}$. This list need only give an affine cover, not an embedding; its opens are affine since $Q\to P$ is finite over the affine opens of the $a_\lambda$, times the affine chart of $U_j$. One may also take $a_\lambda=x_\lambda^{c_H}$ for the $a+1$ old generators of Section~\ref{sec:gwbase}, giving $(a+1)(n+1)$ first coordinates independent of $c_H,m$; these opens cover for the same reason.

We verify Proposition~\ref{prop:gxmarkedstage} for this choice. In $A[a_\lambda^{-1}]$ we have $(B_0,\ldots,B_s)=(1)$: for $N\gg0$, $a_\lambda^N\in(B_0,\ldots,B_s)$ by twisting the generating surjection onto $\mathcal T$ and using high generation of the shifted section spaces in $A$ and high vanishing for its kernel, as in \eqref{eq:gwaxis}. Hence, by the coefficient identity of \eqref{eq:gxordered}, every pair generates $(1)$ in the stage ring localized at $z_{\lambda j}$; by refinement the chart calculation on these opens agrees with the preceding one. The old axes generate $(1)$ there by the same power argument.

For $g=f_G b+\sum l_i e_i+l_U e_U$ take $L\ge\max(0,\max_i l_i)$ and, for $M\gg0$, the products of generators of old degree $Mm h_0-b-LT$, arbitrary monomials of degree $L-l_i$ in the $i$th pair, and $U_j^{Mm-l_U}$; these have degree $M h_{\mathscr X}-g$. On the chart the old list generates $(1)$ by the power argument, the monomials in each pair by the preceding paragraph, and $U_j$ is a unit; hence these products generate $(1)$ there. Clearing denominators and taking homogeneous components gives \eqref{eq:gpaxis}; for the product include powers of the right coordinate as before.

In the high vanishing calculation \eqref{eq:gxmarkedreg} becomes $\widetilde W\otimes\mathcal V(uc_H H)$, so the calculation with the fixed vector bundle suffices. This proves the proposition for either choice of axes in \eqref{eq:gxcutpolar}, and all later uses of the size, twist and compact bounds on the ordered product hold for this choice.

In particular the choice of graph germs, which changes the map of degrees $\Delta$ in \eqref{eq:gxretractdeg}, need not change any of these axes.

\subsection{Colour operators for coherent sheaves with a chosen anchor on the ordered cover}\label{sec:gxmarkedlabel}

\sectionopening{In this subsection, we construct the colour projections for the cohomology of a complex on the ordered cover of Section~\ref{sec:gxmarkedstage} tensored with a supported sheaf.}

Fix the module realization with length $\lambda$ of Section~\ref{sec:gplocal}. Let $L$ be a complex over $W_{\mathscr X}$ with the commuting coefficient action, and take an index $\xi=(x,V)$ as in Section~\ref{sec:gxmarkedav}. We need a cohomology functor
\begin{equation}\label{eq:gxmarkedlabel}
       U^j_\xi(L)=
       \mathbb H^j\!\left(\mathscr X,
              \widetilde L\otimes_{\OO_{\mathscr X}}^{\mathbf L} f^*V\right)
\end{equation}
with the action of the \emph{earlier} sheet. As in Section~\ref{sec:gdtest}, values after local equivalence lie in the quotient by null modules, cohomology on representatives is computed with the finite affine cover, and the tensor is over the scalar sheaf, keeping the coefficient action.

\subsubsection{The two resolutions}

\sectionopening{Here we use flatness from Section~\ref{sec:gwkoszul} to compare a resolution of $V$ with a resolution of the complex carrying the operators.}

Resolve $V$ on $P$ by successive surjections from finite sums of negative twists of $H$; the resolution splits locally off the support. At a closed point $x$ of the support the local ring $R$ is smooth of dimension $a=\dim P$ by construction, and in $\widehat R$ the power series parameters of Section~\ref{sec:gfrobframes} give a Koszul resolution of length $a$ of the residue field $\kappa$.

Lifts to $R$ of a cotangent basis are parameters in $\widehat R$ (invert their linear part successively); completion is exact and detects zero on finite modules (Section~\ref{sec:dformal}), so their Koszul complex resolves $\kappa$ over $R$. For the $a$th syzygy $K$ of the stalk $V_x$ (with $K=V_x$ if $a=0$), dimension shifting gives $\operatorname{Tor}_1^R(K,\kappa)=\operatorname{Tor}_{a+1}^R(V_x,\kappa)=0$.

For a minimal surjection $R^m\to K$ with kernel $L'$ this gives $L'\otimes_R\kappa\hookrightarrow\kappa^m$, with zero image by minimality, so $L'=0$ by Nakayama and $K$ is free. By finite presentation the syzygy sheaf is locally free near $x$; these neighbourhoods and the complement of the support cover $P$, since every nonempty closed subset contains a closed point.

Pulling back by the flat $f$ of Proposition~\ref{prop:gxordered} gives a resolution $D_\bullet$ of $f^*V$ of length $\le a$; being bounded and locally free, it computes the tensor in \eqref{eq:gxmarkedlabel} for any $L$. In the other variable resolve each term $M$ of $L$ by the functorial graded surjection
\[
                 W_{\mathscr X}\otimes_k M\longrightarrow M
\]
with left word action on the first factor and coefficient action on the second; iterate on the kernels for up to $a$ surjections, keep the final kernel, and sheafify. Let $Q(L)$ be the total complex (cochain degree $=-$homological resolution degree, usual signs). By induction on the kernel sequences each fixed resolution position is an exact additive functor of $M$, and the augmentation is a quasi-isomorphism since the auxiliary direction is finite.

After forgetting coefficients, all terms before the last kernel are sums of twists of $f^*\widetilde W$, hence flat over $\mathscr X$ along $f^{-1}Z_P$ by Proposition~\ref{prop:gwflat} and extension of scalars (which preserves flatness by associativity of tensor). By $a$ dimension shifts against $D_\bullet$ the last kernel has zero positive Tor with $f^*V$ at such points; elsewhere $f^*V=0$. The same $Q(L)$ serves every supported pair, and tensoring the two resolutions gives the natural comparison
\begin{equation}\label{eq:gxmarkedbridge}
    \widetilde L\otimes D_\bullet
           \ \longleftarrow\ Q(L)\otimes D_\bullet
           \ \longrightarrow\ Q(L)\otimes f^*V .
\end{equation}
Both arrows are quasi-isomorphisms: on each affine chart use the augmented finite direction of one resolution or the other, and for unbounded $L$ the bounded-direction argument of Section~\ref{sec:gplocal}; likewise on the finite covering total complexes. Hence the numerical invariant may be computed on the right.

\begin{proposition}\label{prop:gxmarkedlabel}
If $L$ is finite, $U^j_\xi(L)$ is null outside a bounded range of $j$, and with $C_\xi$ depending only on the pair and the fixed geometry
\begin{equation}\label{eq:gxmarkedsize}
                  \sum_j\lambda U^j_\xi(L)\le C_\xi n_X(L).
\end{equation}
Here $C_\xi$ is independent of the coefficient realization. Local equivalences induce isomorphisms of the cohomology functors modulo null modules. These functors carry natural colour operators making equivariant the long sequences of triangles in $L$ and of short exact sequences of sheaves at one anchor, and obeying under specialization the change of colour in \eqref{eq:gxmarkedtest}.
\end{proposition}
\begin{proof}
For each vector bundle $\mathcal D$ of $D_\bullet$ choose a surjection
$\OO_{\mathscr X}(-b h_{\mathscr X})^d\to\mathcal D$ with kernel $\mathcal K$ ($h_{\mathscr X}$ is very ample by Section~\ref{sec:gxordered}). By high generation and vanishing on $\mathscr X$, as in Proposition~\ref{prop:gdtest}, take $N$ with
\[
                 H^1(\mathscr X,\mathcal D^\vee\otimes
                                    \mathcal K(N h_{\mathscr X}))=0 .
\]
Hence $z_\alpha^N1_{\mathcal D}$ lifts to a map $\mathcal D\to\OO_{\mathscr X}((N-b)h_{\mathscr X})^d$, factoring each power of a covering coordinate through a fixed sum of line bundles. Tensor with $\widetilde L$ and apply \eqref{eq:gdfactor} to total cohomology length on the cover; only fixed diagonal twists of $L$ occur on the right.

Proposition~\ref{prop:gpsize} bounds each by a constant times $n_X(L)$ and, via the same finite triangles, gives the range bound; the finite filtration by positions of $D_\bullet$ gives \eqref{eq:gxmarkedsize}. For locally null $L$ all covering cohomology of its twists is null, and the same argument gives nullity of the cohomology, hence the assertion on local equivalences.

Choose an ideal $\mathcal J$ annihilating $V$ whose closed subscheme lies on the piece with the indicated sheet (e.g.\ the annihilator of $V$). The pulled ideal kills every term on the right of \eqref{eq:gxmarkedbridge}, so the restrictions of the sections $\psi_{\mathcal J,A}$ of Proposition~\ref{prop:gwcolour} act by left multiplication on the first factor.

These are coefficient endomorphisms of the tensor on the charts, gluing on overlaps by agreement modulo $\mathcal J$ and commuting with the operator-linear differentials. Independence of the lift is termwise since the section is used modulo $\mathcal J$, and two ideals are compared via their sum, which again annihilates $V$. This defines the operators on \eqref{eq:gxmarkedlabel} without requiring central representatives.

Being additive, $Q$ preserves homotopies and cones, so the operators respect the long sequences including connecting maps; they act on the cohomology of the localized category since local equivalences give equivariant isomorphisms in the null quotient. For a short exact sequence of sheaves at one anchor use the annihilator of the middle term for all three. The right side of \eqref{eq:gxmarkedbridge} is termwise exact in this sequence by flat pullback and the simultaneous Tor vanishing for $Q$, so the operators respect this long sequence too. The annihilator of a direct sum gives compatibility with a map at one anchor in the same way.

For $x\leadsto x'$ and $y$ in the smaller closure one has
\[
             m_P(x,y)=m_P(x,x')m_P(x',y).
\]
Hence the sheet starting at $1$ at $x$ restricts to the $m_P(x,x')$-translate of the one starting at $1$ at $x'$, and by Proposition~\ref{prop:gwcolour} the operator for $A$ with anchor $x'$ equals, on that cohomology, the operator for $m_P(x,x')A$ with anchor $x$. This holds also for nonreduced annihilator subschemes, the agreement being on the entire complex.
\end{proof}

\subsubsection{The two values of an invariant}

\sectionopening{Here we use the length function of Section~\ref{sec:gplocal} to bound the alternating sum of the projected lengths by their sum without signs.}

When the cohomology defining the invariant has finite total length and bounded non-null range, define
\begin{equation}\label{eq:gxmarkedcount}
   M_{\xi,A}(L)=\sum_j\beta_{U^j_\xi(L)}(A),\qquad
   \chi_{\xi,A}(L)=\sum_j(-1)^j\beta_{U^j_\xi(L)}(A)
\end{equation}
using the invariant filtration of Section~\ref{sec:gdcolour}, which applies since the operators are defined for every colour, whether or not the Boolean identities hold before taking factors. For finite $L$, Proposition~\ref{prop:gxmarkedlabel} gives the finiteness and, for disjoint $A_i$,
\begin{equation}\label{eq:gxmarkedsum}
     |\chi_{\xi,A}(L)|\le M_{\xi,A}(L),\qquad
                 \sum_i M_{\xi,A_i}(L)\le C_\xi n_X(L).
\end{equation}
By the long sequences and additivity of $\beta$ on invariant exact sequences, in \eqref{eq:gxmarkedcount} $M_{\xi,A}$ is subadditive on triangles in every rotation and monotone on summands, while $\chi_{\xi,A}$ is additive on triangles, additive in $V$ at one anchor, and obeys the transport relation. Both are charges in $A$ by the finite additivity of Section~\ref{sec:gdcolour}. Transport holds for these counts since relabelling by a group element permutes the full family of operators, preserves admissible filtrations and maps Boolean factors to Boolean factors.

For a line twist $b$ on $P$ the two invariants at $(L(f_G b);x,V)$ agree, with operators, with those at $(L;x,V(b))$: on the right of \eqref{eq:gxmarkedbridge}, shifting the argument shifts every term of the graded operator resolution, and the pulled line moves between the two sheaf factors, both preserving the action of the same sections.

For complexes not necessarily finite, these additivity identities hold whenever the relevant invariants have the stated finiteness; in a triangle, finiteness for two terms implies it for the third by the long sequence.

\begin{corollary}\label{cor:gxmarkedcompact}
For $L=M^\Theta(N)$ of Theorem~\ref{thm:gxtensorstage} at first twist $b\in G_{\mathscr X}$, even after the further length-preserving changes in Theorem~\ref{thm:gxdualeuler},
\[
               \chi_{\xi,A}(L(b))=c^\Theta(N,V,A;b).
\]
\end{corollary}
\begin{proof}
The augmentation of $Q(L)\otimes f^*V$ to the ordinary tensor is operator equivariant, and a quasi-isomorphism by \eqref{eq:gxmarkedbridge} and Theorem~\ref{thm:gxtensorstage}: the two augmentations to the ordinary tensor from the common complex agree, and the left one computes the Tor sheaves. On the ordinary tensor the earlier operators are the compact projections by \eqref{eq:gxwordcolour}.

Theorem~\ref{thm:gxdualeuler} gives finiteness, also for the full unprojected invariant. The actions on these groups are Boolean, so the values of $\beta$ are the projected lengths, whose alternating sum is \eqref{eq:gxdualeuler}.
\end{proof}

\subsection{The uniform estimate with the right matrices}\label{sec:gxmarkedright}

\sectionopening{In this subsection, we establish a uniform bound for the invariants of Section~\ref{sec:gxmarkedlabel} after solving the right bundle equations and taking cohomology in the second variable.}

For a complex $J$ over $\mathcal B_{\mathscr Y}$ and a bundle $W$ over $\mathfrak R$, write $\mathcal T_W J$ for \eqref{eq:gdsol} on the right, and $\pi_*^{\rm C}$ for the covering complex in the $y_i$ in second grade zero, totalized with the given complex and retaining the full first grading. Thus the result is a complex over $W_{\mathscr X}$ with the coefficient action. Use
\begin{equation}\label{eq:gxmarkedright}
       p_W(J;\xi,A)=
                    \chi_{\xi,A}(\pi_*^{\rm C}\mathcal T_W J)
\end{equation}
extended linearly in $W$; as in Section~\ref{sec:gxmarkedlabel} it is defined whenever the cohomology defining the invariant has finite total length and bounded non-null range.

\begin{theorem}\label{thm:gxmarkedright}
For finite $J$ these invariants are defined and satisfy the first two requirements preceding Proposition~\ref{prop:gxmarkedpair}. They are additive on exact triples of bundles. For every weight bound $c$ they satisfy \eqref{eq:gxmarkedbill} with $n=n_Y$ and with
\begin{equation}\label{eq:gxmarkedcost}
       b(\xi)=c C_\xi\sum_{u=0}^c\sum_{l=0}^r
                   \binom{r+1}{l+1}\sum_{b=0}^{r_X}
                     C^Y_{(b h_{\mathscr X},u)+lc'h_{\mathscr Y}},
                   \qquad c'=\max(1,c).
\end{equation}
Here $C_\xi$ is as in \eqref{eq:gxmarkedsize}; the coefficients are independent of the coefficient realization and of the number of disjoint sets.
\end{theorem}
\begin{proof}
We work on the full product. On a second chart with $y_i$ invertible, $D_j^W D_i^W=y_j^{d_W}D_i^W$ shows that the solutions are the image of the idempotent $y_i^{-d_W}D_i^W$; hence $\mathcal T_W$ preserves local equivalences (retaining the first and central second actions). It is additive and commutes with cones and homotopies, acting termwise on the direct sums of a cone.

On each second covering intersection an exact triple of bundles gives a short exact sequence of solutions commuting with the other actions; taking homogeneous components as in Section~\ref{sec:gdpush} and applying $\pi_*^{\rm C}$ gives the cone triangle, with arrows defined by the matrices on the local solutions.

The double covering argument of \eqref{eq:gdpush} gives
\[
             H^j_g(\pi_*^{\rm C}J)=H^j_{(g,0)}(J).
\]
It uses only the two families of central coordinates, hence holds retaining just the central action on the second factor. So $\pi_*^{\rm C}$ preserves finiteness and local equivalences and commutes with first twists. The twist bounds of Proposition~\ref{prop:gpsize} in the product use the central equations of Proposition~\ref{prop:gxmarkedstage}, so the same $C^Y$ serve after forgetting the other second operators.

For a bundle with $u_W,d_W\le c$, let $z=z_\alpha y_j$. The composite
\[
 \mathcal T_W J\ \lhook\joinrel\longrightarrow\
     J(0,u_W)^{a_W}
   \ \xrightarrow{\ z_\alpha^{d_W} z^{c'-d_W}D_j^W\ }\ 
                   (\mathcal T_W J)(c'h_{\mathscr Y})
\]
is $z^{c'}$ by the defining equations, and the second map has the stated target by \eqref{eq:gdmat}. The bound \eqref{eq:gdfactor} and its range proof on the central product give finiteness of $\mathcal T_WJ$ (for an arbitrary bundle use its own finite bound in place of $c$), so \eqref{eq:gxmarkedright} is defined for every finite $J$. The additivities follow from the cone and triple comparisons and Section~\ref{sec:gxmarkedlabel}; transferring the first twist to $V$ there gives \eqref{eq:gxmarkedchange}.

For the joint estimate apply \eqref{eq:gdfactor} with $\mathfrak m=M_{\xi,A}\circ\pi_*^{\rm C}$ to the displayed factorizations; since $\sum_{i=l}^r\binom{i}{l}=\binom{r+1}{l+1}$,
\[
  |p_W(J;\xi,A)|\le a_W\sum_{l=0}^r\binom{r+1}{l+1}
        M_{\xi,A}\!\left(\pi_*^{\rm C}
                   \big(J((0,u_W)+lc'h_{\mathscr Y})\big)\right).
\]
Replace the single $u_W$ by $\sum_{0\le u\le c}$; the coefficient of $a_W$ becomes independent of $W$. For each $A_i$ sum over $W$ with weights $|\omega_i(W)|$, using $\sum_W a_W|\omega_i(W)|\le c$. At each $u,l$ the argument of $M_{\xi,A_i}$ is then independent of $i$, so by \eqref{eq:gxmarkedsum} the sum over $i$ is at most $C_\xi$ times $n_X$ of that argument, which is bounded by
\[
          \sum_{b=0}^{r_X}C^Y_{(b h_{\mathscr X},u)+lc'h_{\mathscr Y}}\,n_Y(J)
\]
by the double covering identity. This proves \eqref{eq:gxmarkedcost}.
\end{proof}

With Section~\ref{sec:gxmarkedpair} this proves the vector requirements at all finite objects for a round family, in particular on any finite auxiliary objects used in verifying \eqref{eq:gxmarkedcut}, whatever their relation to the positive family.

\subsection{Positive slices and the uncut product}\label{sec:gxuncut}

\sectionopening{In this subsection, we compute the invariants of Section~\ref{sec:gxmarkedright} on the uncut product in positive degrees by means of the graded pieces of the commuting module.}

Use one mean and the construction of Theorem~\ref{thm:gxtensorstage} simultaneously for all spectator arrows in question, with a common exact change of coefficients as in Theorem~\ref{thm:gxdualeuler} and a length-preserving module realization (the identity change allowed), retaining the geometric scalar actions as in Section~\ref{sec:gftwo}. In this subsection a graded $\mathfrak L$-module is \emph{good} if its pieces are finite dimensional over $k$ and it has the section identity and vanishing positive cohomology in all nonnegative degrees on the $y_i$-cover; nonnegative twists of good modules are good. Write
\[
      \mathcal F(S)=M^\Theta(S),\qquad
      \mathcal F_V(S)=Y_V(S)
\]
for the full and compact objects attached to a good module $S$, including the changes of coefficients.

These constructions are $k$-linear and additive in $S$, with $W_{\mathscr X}$-linear arrows: the spectator action on the first lift is linear for the central copy of $k$ (Section~\ref{sec:gxfirst}), which survives sections, germs and reindexing, and the means and the second solution functor (matrix construction preceding \eqref{eq:gxrootboth}) are $\mathscr K$-linear on the original actions.

A spectator scalar acts on the \emph{target} in the Hom description, i.e.\ by postcomposition with that scalar; the different scalar convention for raw entries of a word does not apply. Theorem~\ref{thm:gxword} gives commutation with the word action, and the same arguments give commutation with the projections on supported cohomology functors.

For $S$ good set
\begin{equation}\label{eq:gxuncut}
  E(S)_{b,l}=
   \begin{cases}
      \mathcal F(S(l))_b & l\ge0,\\
      0 & l<0 .
   \end{cases}
\end{equation}
The second coordinates act via multiplication in $S$; $\mathcal F$ is applied one slice at a time, without infinite sums in the length category. Take $N$ as in Section~\ref{sec:gxmarkedeta}, with both algebras nonnegatively graded. On $E=E(N)$, for $l\ge0$, homogeneous $v\in\mathfrak R_d$ acts by $\mathcal F$ of the left-module map $v:N(l)\to N(l+d)$.

By functoriality (trivially for zero sources) this respects composition and unit, and the two scalar actions agree by the preceding paragraph; so $E$ is a $\mathcal B_{\mathscr Y}$-module, with no finiteness assumption on $n_Y(E)$.

\subsubsection{The compact sequence on the stage}

\sectionopening{Here we use the tensor comparison of Section~\ref{sec:gxtensorstage} to preserve exactness on the ordered cover when the original sequence is exact in degrees $0,\ldots,b_0$.}

\begin{lemma}\label{lem:gxuncutrow}
Let $0\to S'\to S\to S''\to0$ be a complex of good modules, exact in grades $0,\ldots,b_0$. For $V$ supported in $Z_P$ the corresponding sequence of $\mathcal F_V$ is exact on the stage opens. Hence after the derived tensor product with $f^*V$ the corresponding augmented sequence of $\mathcal F$ is locally acyclic. For a sheaf with a chosen sheet the compact comparison commutes with the colour operations throughout.
\end{lemma}
\begin{proof}
At an original vertex $\alpha$ the sequence of sheaves $\mathcal E_\alpha$ on $P$ is short exact (Section~\ref{sec:gxfirst}), and remains so after $\otimes V$ by Theorem~\ref{thm:gxtorsupport} for the last term. After any fixed twist $g$ followed by $nH$ with $n\gg0$ the sequence of sections is exact, by the first part of the proof of Lemma~\ref{lem:gxdualhigh}. These are the original compact terms with the same maps, so exactness holds in the original column category as well.

Hence, after spreading and taking a mean (over finitely many vertices), the compact sequence before the second Frobenius functor has the property: in each grade $b$ its cohomology is killed by a high power of each pulled $H$-coordinate, since $\Delta(b+n f_G H)=\Delta b+nH$. Being a statement on maps of homology in individual grades, the property persists under the exact functor $\mathcal U$ of \eqref{eq:gxrootboth}.

For the second Frobenius functor, \eqref{eq:gxrootboth} at every term shows that in each grade a high power of the pulled coordinate followed by $f^\#d_i$ kills the homology: factor through the $\mathcal U$-sequence with shift $A_f$ by the first map of that formula and return by the second; the intermediate map vanishes by the property at $b+A_f$.

These identities persist under the stated exact changes of coefficients. On the stage charts one $H$-coordinate is invertible, along $f^{-1}Z_P$ also some $f^\#d_i$, and off this support the compact sheaves vanish by \eqref{eq:gxtensorsheaf}. This gives exactness everywhere, with no assertion on low section grades.

By Theorem~\ref{thm:gxtensorstage} the derived compact tensor products on the three terms augment naturally to their ordinary compact tensors, isomorphic to $\widetilde{\mathcal F_V}$ on the opens. Apply \eqref{eq:gxmarkedbridge} to the three columns: the comparison maps commute with the given arrows, and the augmentation from the operator replacement respects the colours as in Corollary~\ref{cor:gxmarkedcompact}. The finite filtration by columns gives the remaining assertions.
\end{proof}

\subsubsection{The positive right calculation}

\sectionopening{Here we apply the regularity hypothesis of Section~\ref{sec:gdbox} to the augmented Koszul complex for $y_0^n,\ldots,y_q^n$ in nonnegative degrees.}

For $j\ge0$ and $n\ge1$ write $K^\bullet(S,j,n)$ for the augmented cochain complex
\begin{equation}\label{eq:gxuncutrow}
       S(j)\longrightarrow\bigoplus_{i=0}^q S(j+n)
            \longrightarrow\cdots\longrightarrow S(j+(q+1)n)
\end{equation}
on the powers $y_i^n$, with signs in the fixed order. All terms are good, the complex of sheaves is locally contractible, and its successive graded images are good: in any nonnegative further twist the first term gives the first image on sheaves, and each short sequence (image) $\to$ (next term) $\to$ (following image) gives vanishing of the positive cohomology of the following image and surjectivity onto its sections. Inductively the complex of sections is exact, with images the given graded images in these degrees by goodness of the terms; by exactness of localization these are the sections of the sheafified graded images, which have finite pieces and inherit the $\mathfrak L$-action by centrality of the $y_i$.

Thus \eqref{eq:gxuncutrow} splits into short sequences to which Lemma~\ref{lem:gxuncutrow} applies (the given terms at both ends, the images only at the intervening breaks); exactness in negative grades is not needed.

For the \emph{unrestricted} positive family, also useful in comparing sizes: at each stage grade $b$ there is an exact sequence at the first two nonzero positions
\begin{equation}\label{eq:gxuncutequal}
    0\to E(S)_{b,j}\longrightarrow
              \bigoplus_i E(S)_{b,j+n}
              \longrightarrow\bigoplus_{i<l}E(S)_{b,j+2n}.
\end{equation}
This follows from left exactness on germs (Section~\ref{sec:gxjets}), reindexing, exactness of the means and preservation of kernels by $\Theta$, since the complex of good spectators is exact through its first two positions in the required interval, as just proved. For $q=0$ the last sum in \eqref{eq:gxuncutequal} is $0$.

These assertions survive exact changes and the realization, so the initial section map on the right is bijective after the directed limit in $n$. No vanishing in later positions follows for the unrestricted family.

\begin{proposition}\label{prop:gxuncutpositive}
The canonical augmentation
\begin{equation}\label{eq:gxuncutaug}
         \mathcal F(S(j))\longrightarrow
                            \pi_*^{\rm C}(E(S)(0,j))
\end{equation}
induces, for $j\ge0$, a quasi-isomorphism after the supported tensor product of \eqref{eq:gxmarkedlabel}; it is equivariant and natural for spectator maps and central multiplications among these degrees. The same holds for the finite total complexes of bounded diagrams of such terms with cochain differentials induced by those maps.
\end{proposition}
\begin{proof}
The map sends a section to its restrictions to the singleton charts; it is a cochain map compatible with the word and coefficient actions. For each $n$ apply $\mathcal F$ to \eqref{eq:gxuncutrow}; after the derived tensor product the result is acyclic by Lemma~\ref{lem:gxuncutrow} on its short pieces (the compact images on the opens give exactness of the compact complex via the factorizations through the intermediate images, and natural augmentations compare it with the full terms).

On the summand of $I$ let the transition $n\to n+1$ be multiplication by $\prod_{i\in I}y_i$ (the identity for $I=\varnothing$); it commutes with the differential since adjoining $i$ multiplies the ratio of the transition factors by $y_i$. In the module realization the limit at $I\ne\varnothing$ is the module of fractions of second degree $j$ with denominator a power of $\prod_{i\in I}y_i$. So the limit of the augmented complexes is the augmented complex of \eqref{eq:gxuncutaug}.

Exactness after the supported tensor product may be checked on the underlying complexes on the left of \eqref{eq:gxmarkedbridge}, where on each affine chart sheafification in a given twist (localize and take the degree), tensor with the bounded resolution of $f^*V$ and finite totalization commute with filtered colimits. Exactness of filtered colimits in ordinary modules, after the coefficient realization, gives acyclicity.

For the operators apply the right side of \eqref{eq:gxmarkedbridge} directly to \eqref{eq:gxuncutaug}: the map is equivariant since \eqref{eq:gxuncutaug} is word linear, and a quasi-isomorphism by the comparison just proved; no infinite colimit has to pass through a change of coefficient category.

Spectator arrows and central multiplications among the slices commute with the augmentation on the fractions, and all comparisons use the same operator replacement, giving natural maps of complexes; filtering the finite totals by their positions gives the last assertion.
\end{proof}

\subsection{The right bundle calculation at zero}\label{sec:gxuncutsamp}

\sectionopening{In this subsection, we recover the right bundle invariant in degree zero from the positive twists of Section~\ref{sec:gxuncut} by an alternating sum.}

Let $W$ be a bundle for $\mathfrak R$. Write $S_{W,b}=J_W(N)(b)$ as in Section~\ref{sec:gxmarkedeta}.

\begin{lemma}\label{lem:gxuncutsamp}
For $b\ge qd_W$, the supported tensor product of $\pi_*^{\rm C}(\mathcal T_W E(0,b))$ at an index $\xi=(x,V)$ is equivariantly quasi-isomorphic to that of $\mathcal F(S_{W,b})$. In particular
\begin{equation}\label{eq:gxuncutsamp}
                     p_W(E(0,b);\xi,A)
                       = c^\Theta(S_{W,b},V,A;0).
\end{equation}
The comparisons hold as natural maps or zigzags on finite diagrams in these twists with arrows given by the $y_i$ and their monomials.
\end{lemma}
\begin{proof}
The bundle operator commutes with twists. For $j\ge0$ use the injection and the return maps
\[
  S_{W,b}(j)\xrightarrow{I}N(j+b+u_W)^{a_W},\qquad
  N(j+b+u_W)^{a_W}\xrightarrow{D_i^W} S_{W,b}(j+d_W).
\]
(target of the second by the order in \eqref{eq:gdmat}). Then $D_i^W\circ I=y_i^{d_W}$ on solutions and, with the shifted injection, $I\circ D_i^W=D_i^W$ on ambient columns. These are maps of good spectators (Section~\ref{sec:gxmarkedeta}), so $\mathcal F$ preserves these composites; it acts entrywise on arrows between direct sums, and the images of the $D_i^W$ on ambient columns are the matrices of the second action in \eqref{eq:gxuncut}.

The inclusions give a map from $E(S_{W,b})$ to the solutions of $\mathcal T_W E(0,b)$, zero on the negative grades of the source, commuting with central second multiplication and linear for the first and coefficient actions. After inverting $y_i$ its inverse on solutions is $y_i^{-d_W}$ times the return map, since all fractions there have representatives of arbitrarily high nonnegative numerator grade and raising the numerator commutes with both maps; the two composite identities give this without requiring $\mathcal F$ to preserve kernels in every grade.

The inclusion is the same on all second intersections and commutes with the central arrows changing $b$, so the covering complexes are naturally isomorphic. Proposition~\ref{prop:gxuncutpositive} at $j=0$ and Corollary~\ref{cor:gxmarkedcompact} give the assertion, including finiteness and the operators.
\end{proof}

\begin{theorem}\label{thm:gxuncutsamp}
At every pair the cohomology functor defining $p_W(E;\xi,A)$ has finite total length and bounded non-null range. The colour operators on this cohomology obey the Boolean identities, and for any integer $n_R\ge\max(1,qd_W)$
\begin{equation}\label{eq:gxuncutvalue}
                p_W(E;\xi,A)=\sum_{l=1}^{q+1}\lambda_l
                         c^\Theta(S_{W,ln_R},V,A;0).
\end{equation}
This concerns the cohomology groups defining the invariant; $E$ itself need not belong to the finite category.
\end{theorem}
\begin{proof}
On $\mathcal T_W E$ take the full augmented cochain Koszul complex of the $y_i^{n_R}$ from second degree $0$. After $\pi_*^{\rm C}$ its total is acyclic: on each nonempty intersection some $y_i^{n_R}$ is invertible with its shift, and division by it with the usual deletion sign contracts the complex there (also on the solution module, the scalar coordinates acting centrally); then use the finite covering filtration. Hence the word linear augmentation from $\pi_*^{\rm C}\mathcal T_W E$ to the total of the complex with the initial term omitted (singleton terms in cochain degree $0$) is a quasi-isomorphism, also after the derived tensor product of \eqref{eq:gxmarkedbridge}, respecting the operators.

Lemma~\ref{lem:gxuncutsamp} applies to the terms of the truncated complex: the $l$-element subsets contribute $\binom{q+1}{l}$ copies at $b=ln_R$ with sign $(-1)^{l-1}$, i.e.\ total weight $\lambda_l$. Finiteness in both senses and \eqref{eq:gxuncutvalue} follow by the finite filtration and \eqref{eq:gxmarkedcount}, independently of the Boolean assertion.

For the Boolean assertion apply the natural comparisons of Lemma~\ref{lem:gxuncutsamp} (inclusions of solution spaces and \eqref{eq:gxuncutaug}) to the whole truncated complex, followed, after the derived tensor product, by the natural augmentation to the sheaf of $\mathcal F_V(S_{W,ln_R})$ of Corollary~\ref{cor:gxmarkedcompact}. By the finite filtration every arrow of this zigzag on finite totals is a quasi-isomorphism. The last complex is a total of compact complexes carrying the earlier projections, which obey the Boolean identities and commute with the covering differential and the maps induced by the $y_i^{n_R}$; so the identities hold on total cohomology and transfer by the equivariant comparisons to the cohomology at zero.

The diagram of arrows is needed: Boolean identities on the successive factors of an arbitrary filtration would not suffice.
\end{proof}

\begin{corollary}\label{cor:gxuncutpair}
Use the common data of Theorem~\ref{thm:gxmarkedcancel}, with one construction for each choice of left combinations and a common module $N$ on the two spectator algebras. Then the uncut objects satisfy
\[
                p_\theta^+(E^+;\xi,A)
                       -p_\theta^0(E^0;\xi,A)= H(\xi,A)
\]
at every supported pair.
\end{corollary}
\begin{proof}
For each coordinate take the finite right support and a common $n_R$ large enough for Lemma~\ref{lem:gxmarkedeta} and Theorem~\ref{thm:gxuncutsamp}. The latter identifies each invariant with \eqref{eq:gxmarkedzero} for the appropriate choice; apply \eqref{eq:gxmarkedcancel} in that coordinate.
\end{proof}

This is the required identity before the phase cut. The two realizations may have different means, but the eventual joint pairing \eqref{eq:gxmarkeddual} of the numerical spectator data is still assumed.

\subsection{When a discarded complex gives zero on every pair}\label{sec:gxdiscard}

\sectionopening{In this subsection, we give conditions under which replacing the uncut object of Section~\ref{sec:gxuncut} by a finite object leaves every supported cohomology functor unchanged.}

Write $\mathscr S$ for the homogeneous multiplicative system of values of all nonzero homogeneous polynomials over $k$ in the parameter coordinates $B_0,\ldots,B_s$, and use the same notation after pulling back to the ordered stage or the product. Thus $B_0\in\mathscr S$, and a point of $\mathscr X$ above $Z_P$ avoids $\mathscr S$ if and only if it lies above $Z_J$, where $J$ is the generic parameter fibre of Section~\ref{sec:gxgeneric}. Indeed, on the open of $B_0$ the condition is algebraic independence over $k$ of $B_1/B_0,\ldots,B_s/B_0$, equivalently (Section~\ref{sec:gxordered}) $X_i\ne0$ for all $i$ and the $Y_i/X_i$ algebraically independent over $k$. The larger coefficient fields of the individual realizations do not enter.

Use the localization of Section~\ref{sec:gplocal}, allowing complexes with no size bound. For a stage form $y$, a product complex $D$ is \emph{locally null over} its open if on the product charts with $y$ also inverted every cohomology module is null in every internal grade. Multiplication by a form of degree $g$ is regarded as a map $D\to D(g)$ (with the pulled degree on the product where necessary).

\begin{proposition}\label{prop:gxdiscard}
Suppose that multiplication by every member of $\mathscr S$ is a local equivalence on $D$, and that each point of $f^{-1}Z_J$ has a stage form nonvanishing there over whose open $D$ is locally null. Then for all $W,\xi$ the groups
\[
                 U^i_\xi(\pi_*^{\rm C}\mathcal T_W D)
\]
are null for all $i$, also after any fixed twist.
\end{proposition}
\begin{proof}
Since subspaces of noetherian spaces are quasi-compact, finitely many of these stage forms $y_1',\ldots,y_u'$ cover $f^{-1}Z_J$. Refine the stage cover by finitely many affine opens trivializing the line bundles defining the grading; on each let $I$ be the pulled ideal of $Z_P$ and write the forms in these trivializations. We claim that for one $a_0\in\mathscr S$
\begin{equation}\label{eq:gxdiscardden}
                    a_0\in (I,y_1',\ldots,y_u')
\end{equation}
on every such chart. Put $J=(I,y_1',\ldots,y_u')$. If $\mathscr S^{-1}J\ne(1)$, a prime containing it contracts to a point above $Z_P$ avoiding $\mathscr S$ and all chosen opens, which is impossible. So $1\in\mathscr S^{-1}J$, and $J\cap\mathscr S\ne\varnothing$ after clearing denominators and any localization torsion. Let $a_0$ be the product of the finitely many chartwise choices (also if $u=0$).

On each such affine chart consider the cohomology modules of the scalar calculation
\[
                \widetilde{\pi_*^{\rm C}\mathcal T_W D}
                                   \otimes D_\bullet
\]
of Section~\ref{sec:gxmarkedlabel}, where $D_\bullet$ resolves $f^*V$. On these modules $a_0$ has null kernel and cokernel, and their localizations at the $y_\nu'$ are null: on a nonempty right intersection the bundle construction is a summand of copies of a shift, the finite right covering total preserves both properties, and the first localization commutes with the right covering operations by exactness of central localization and of taking the indicated second grade.

The bounded locally free scalar resolution preserves them too (termwise via finite projective summands, then the finite filtration of a cone); as this is the underlying scalar calculation, no scalar has to move through the two factors of a free operator resolution. Restriction to principal refinements preserves nullity by exactness of localization and closure of null modules under filtered colimits.

Off the pulled support $D_\bullet$ is locally split exact. After inverting $a_0$, the opens of the $y_\nu'$ and of generators of $I$ form a finite cover by \eqref{eq:gxdiscardden}. For a finite cover by $D(f_i)$, $M\to\bigoplus_i M[1/f_i]$ is injective, since an element of the kernel is killed by powers $f_i^{n_i}$, which generate $(1)$. Hence each cohomology module is null after inverting $a_0$.

For each such module $M$, $\ker(M\to M[1/a_0])=\bigcup_{l\ge1}\ker(a_0^l:M\to M)$ in the chosen trivializations. Each kernel is null by local equivalence, hence so is their filtered union; as $M[1/a_0]$ is null, so is $M$. The finite stage cover gives the assertion; fixed twists preserve both hypotheses.
\end{proof}

The denominator argument is needed even with an exact inverse in every grade: $t$ acts invertibly on the $k[t]$-module $k(t)$, whose stalk at $(t)$ is nonzero. Nullity is first proved after inversion, on a cover of the remaining support, and then passes back by the kernel calculation.

\subsubsection{Propagation of invertibility through a phase cut}

\sectionopening{Here we prove that the phase cuts of Section~\ref{sec:gmop} preserve invertibility of the homogeneous parameter denominators.}

Use the cuts of Theorem~\ref{thm:gmop} on $\mathcal B_{\mathscr Y}$ with the inverse pencil twists prescribed. As in Corollary~\ref{cor:gmlarge}, $D\in\mathcal U_t^{\mathcal B}$ means $\Hom(B,D)=0$ (in the localization) for every finite $B$ of phase at most $t$.

\begin{lemma}\label{lem:gxdiscardinv}
Let $E$ be the uncut object of Section~\ref{sec:gxuncut}, with the roots at each vertex independent over $k$ as in Section~\ref{sec:gxmean}. Suppose we have a triangle
\begin{equation}\label{eq:gxdiscardcut}
            K\longrightarrow E\longrightarrow D\longrightarrow K[1],
         \qquad K\text{ finite},\quad K\le t,\quad
                                 D\in\mathcal U_t^{\mathcal B}.
\end{equation}
Every member of $\mathscr S$ acts invertibly with its shift on $K$ and on $D$ in the localization.
\end{lemma}
\begin{proof}
On $E$ every $X_i$ and every member of $\mathscr S$ acts invertibly with its shift: on each slice before $\Theta$ by Section~\ref{sec:gxmean} (for the parameter polynomials also by dividing by a power of $B_0$ on each summand and using algebraic independence of the elementary symmetric functions), and $\Theta$ commutes with the shifts and, by its matrix description, takes these homogeneous scalar multiplications to the same multiplications. Functors preserve inverses; this agrees with the central action of Theorem~\ref{thm:gxword}, and the inverses commute with the operators since the original maps do.

Fix $i$, put $g=e_i$, and let $C_X(V)$ be the cone of $X_i:V\to V(g)$, formed functorially with the two-term complex of central multiplications; by finite totalization it preserves triangles in the localization. Multiplication by $Y_i$ with its shift is an isomorphism on $C_X(V)$, since on the chart of $X_i$ the cone contracts, on the chart of $Y_i$ the multiplication is invertible, and these charts cover. Hence $C_X(K)\cong C_X(K)(-g)$, an extension with ends $K$ and $K(-g)[1]$; as the inverse twist raises the phase bound by at most $7/128$ and $[1]$ lowers it by $\pi$, $C_X(K)$ is finite of phase at most $t$.

For finite $B$ of phase at most $t-\pi$, $\Hom(B,D(g))=\Hom(B(-g),D)$ and $\Hom(B,D[1])=\Hom(B[-1],D)$ with sources of phase at most $t$, so $D(g),D[1]\in\mathcal U_{t-\pi}^{\mathcal B}$. The orthogonal is closed under extensions by Hom exactness, so $C_X(D)\in\mathcal U_{t-\pi}^{\mathcal B}$. Since $C_X(E)=0$ the triangle gives
\[
                           C_X(K)[1]\simeq C_X(D).
\]
Its left side is finite of phase at most $t-\pi$, hence has zero identity. Thus each $X_i$, and so $B_0=\prod_iX_i$, is invertible on $K$ and $D$.

Let $a_0\in\mathscr S$ have parameter degree $l$. The degree-zero endomorphisms $B_0^{-l}a_0$ of $K$ and $E$ are compatible along $j:K\to E$ by naturality. Postcomposition with $j$ gives a bijection
\[
                        \Hom(K,K)\ \longrightarrow\ \Hom(K,E)
\]
since $\Hom(K,D)=\Hom(K,D[-1])=0$, the latter as $K[1]\le t$. Hence the inverse on $E$ precomposed with $j$ comes from a unique endomorphism of $K$, and both composites with $B_0^{-l}a_0$ on $K$ are the identity by the same uniqueness; so $a_0$ is invertible on $K$. The morphism of triangles given by $a_0$, with these two isomorphisms, gives the same on $D$. Only the inverse twists of the pencils are used, irrespective of $l$.
\end{proof}

A multiplication invertible in the localization is a local equivalence on representatives: localizing on a product axis, taking cohomology in any grade and passing to the quotient by null modules are functors inverting local equivalences, so they send it to an isomorphism, and its cone is locally null by the cohomology sequence.

\begin{corollary}\label{cor:gxdiscardtransfer}
In \eqref{eq:gxdiscardcut}, if $D$ is locally null over opens of stage forms covering $f^{-1}Z_J$, then for all desired $W,\xi,A$ and all sufficiently large $n_R$
\begin{equation}\label{eq:gxdiscardtransfer}
              p_W(K;\xi,A)=p_W(E;\xi,A)
                  =\sum_{l=1}^{q+1}\lambda_l
                           c^\Theta(S_{W,ln_R},V,A;0).
\end{equation}
Thus the comparison \eqref{eq:gxmarkedidentify} holds for each of the two constructions under these local hypotheses.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:gxdiscardinv}, Proposition~\ref{prop:gxdiscard} applies to $D$. Applying the right bundle construction, covering complex and supported calculation to the triangle, with the operators of Proposition~\ref{prop:gxmarkedlabel}, gives an equivariant isomorphism modulo null groups between the cohomology groups defining the invariants of $K$ and $E$. Hence the counts agree (and the Boolean identities hold in the quotient, by Theorem~\ref{thm:gxuncutsamp}); apply \eqref{eq:gxuncutvalue}.
\end{proof}

\subsubsection{The remaining estimate at the incidence}

\sectionopening{Here we combine local vanishing with the cancellation of Section~\ref{sec:gxmarkedeta} to isolate the numerical estimate still needed for the incidence pairing.}

Use the hypotheses on $\rho$, the measure and the symmetries of Section~\ref{sec:gxmarkedav}, assume the geometric and coefficient data of the constructions through Section~\ref{sec:gxuncut}, and fix the stage, axes, algebras, their regularity thresholds and the weight bound $c$.

\begin{theorem}\label{thm:gxdiscardvanish}
Assume for every Euclidean dimension the existence of the commuting module and a round family of Section~\ref{sec:gxmarkedeta}, with the numerical duality \eqref{eq:gxmarkeddual} available for each finite list of unit ball vectors, using left combinations with bound at most $c$. Suppose that for every $\delta>0$ there is $W_{\rm out}<\infty$, chosen before the dimension and the list of disjoint sets and vectors, with the following property.

For each such choice of data form the two uncut objects with the common data of Section~\ref{sec:gxmarkedeta}, using means on generic ordered roots, and suppose both have triangles \eqref{eq:gxdiscardcut} in which
\begin{enumerate}
\item the retained object satisfies \eqref{eq:gxmarkedcut} with $\delta,W_{\rm out}$,
\item the discarded object is locally null over opens of stage forms covering $f^{-1}Z_J$.
\end{enumerate}
Then $L_{w_P^{(2)}}$ and $L_\chi$ vanish on $\ker(1-T)^s$; in particular \eqref{eq:gxdualtarget} cannot be nonzero under these hypotheses.
\end{theorem}
\begin{proof}
Corollaries~\ref{cor:gxdiscardtransfer} and~\ref{cor:gxuncutpair} give \eqref{eq:gxmarkedpair}, and Theorem~\ref{thm:gxmarkedright} with the roundness argument gives the bounds of Proposition~\ref{prop:gxmarkedpair}, with constants \eqref{eq:gxmarkedcost} fixed before $\delta$. So that proposition applies to any chosen class in the kernel.

Proposition~\ref{prop:gxdualremove} gives the second vanishing. For the incidence class itself, only a single finite list of pairs from \eqref{eq:gxmarkedlift} is needed.
\end{proof}

In the two requirements on the triangle, local nullity computes the signed value, and the estimate with $\delta$ enters the Hilbert space argument forcing that value to vanish on the indicated kernel.

\section{Finite decompositions and projective graphs}

\subsection{A finite cut of the positive object}\label{sec:gxcutexist}

\sectionopening{In this subsection, we construct the finite object required in Section~\ref{sec:gxdiscard} by comparing phase truncations at two translates of the unit cube.}

We construct triangles of the form \eqref{eq:gxdiscardcut} and obtain the extra phase bounds needed to prove local nullity. We follow the use of two translated boxes of \textit{constantterm} \cite{GLN}. The numerical estimate \eqref{eq:gxmarkedcut} will still be separate.

\subsubsection{Sections of the uncut module}

\sectionopening{Here we identify the nonnegative second degrees of the module in Section~\ref{sec:gxuncut} with the corresponding spaces of global sections.}

Use the product coordinates of Section~\ref{sec:gxmarkedstage}. For $E$ as in \eqref{eq:gxuncut},
\begin{equation}\label{eq:gxcutraw}
                  E_{b,j}\ \xrightarrow{\ \sim\ }\ H^0_{(b,j)}(E)
                 \qquad(b\in G_{\mathscr X},\quad j\ge0).
\end{equation}
Each such module has finite length (see the last sentence of this argument), and every nonnegative right slice is saturated on the stage cover: the reindexed modules satisfy \eqref{eq:gxspreadsat} for the lists of powers of the stage axes by Proposition~\ref{prop:gxspread}, and this passes through the means and the second kernel by Section~\ref{sec:gxmean} and the kernel argument preceding \eqref{eq:gxrootboth}, and through the final exact change.

Passing to fractions proves the section identity, since a tuple agreeing on intersections can be represented by numerators with common exponents satisfying the finite equalizer equations after a further common increase of powers.

On a right intersection these identities persist, since fractions in second degree $j$ are a filtered colimit from the nonnegative slices and the first section kernel is a finite calculation with localizations. Take the rectangular covering complex and first compute the kernel in the stage direction. At the resulting first grade $b$ the second section kernel is precisely $\mathcal F(N(j))_b$ by \eqref{eq:gxuncutequal} and passage to fractions.

The only contribution to total degree zero is this joint kernel, since both covering directions start in degree zero. Comparison with the product axes as in \eqref{eq:gdpush} proves \eqref{eq:gxcutraw}. Finiteness holds since the original grade is the realization of a single object in the coefficient category.

\subsubsection{A factorization criterion on large line objects}

\sectionopening{Here we give a criterion for maps in the category of Section~\ref{sec:glline} to factor through a cohomological truncation on a translated cube.}

Recall the line category on $L_r=(\mathbf P^1)^r$ in Section~\ref{sec:glline}, allowing arbitrary complexes. Write $\le^l j$ and $\ge^l j$ for cohomology bounds at the box $l\mathbf1+\{0,1\}^r$, using nullity to express vanishing. We use the following facts also for objects which need not be finite.
\begin{enumerate}
\item Each $B$ fits into a triangle $B_{\le j}\to B\to B_{\ge j+1}$ with these bounds on one fixed box. On the box the first map is an isomorphism in degrees through $j$ and the second in degrees above $j$, all modulo null groups.
\item If $A\le^l j$, $B\ge^l j$ and $u:A\to B$ induces zero in degree $j$ at all corners of that box modulo null groups, then $u=0$. For $B$ arbitrary the same condition on the map implies factorization through $B_{\le j-1}$ on this box.
\end{enumerate}
For the first assertion repeat the evaluations of Section~\ref{sec:glbox} in increasing coordinate sum, using at each corner $a$ the lower ordinary truncation of the current $D_a$ through $j$ and the functor $I_a$. This construction uses only finitely many cones, and the coefficient truncations exist also for unbounded complexes. By \eqref{eq:glcorner} the evaluation source is zero at earlier corners, agrees with the indicated truncation at the chosen corner and is bounded above by $j$ at every corner.

By extension closure at each corner, the final cone and the fibre of the composite have the asserted bounds; the cohomology statements follow from the triangle.

For the second assertion let $F$ be the fibre of $u$. By the cohomology sequence, $H^j(F_{\le j})\to H^j(A)$ is surjective at every corner of the box modulo null modules, so $C=\operatorname{cone}(F_{\le j}\to A)\le^l j-1$. As $u$ factors through $C$, $u=0$ by \eqref{eq:glorth}. For the last assertion, the composite $A\xrightarrow{u}B\to B_{\ge j}$ vanishes by the case just proved, so $u$ factors through $B_{\le j-1}$ by the triangle at $j-1$.

\subsubsection{The phase parameters}

\sectionopening{Here we choose the phase parameters so that comparison with the truncations of Section~\ref{sec:gmrough} requires a range of degrees bounded linearly in the translation.}

Use either polarization of Sections~\ref{sec:gxmarkedstage} and~\ref{sec:gxcutpolar}, fixed throughout the comparison. Take the finite list of prescribed twists in Theorem~\ref{thm:gmop} to include the $e_i$ and their negatives. Take $v_0\ge1$ integral and large enough for all the initial lower bounds on $v$ in that proof, including $|m_0|+r$ and the diagonal expressions for the prescribed twists. Write $e=1/128$, $d_{\rm ph}=3e$. For $v\ge v_0$ integral put
\begin{equation}\label{eq:gxcutconstants}
 \begin{split}
  y&=8r(v+1)/e,\qquad x=2+ry/e,\qquad z=x+\mathrm i y,\\
  F&=3+2ry/e,\qquad b_1=F+r,\qquad
                   \varrho=3+r+16r^2/e^2 .
 \end{split}
\end{equation}
Then $F\in\Z$, \eqref{eq:gmconstants} holds with $f=F$, and
\[
               v+r\le b_1\le\varrho(v+1).
\]
Let $U$ be the line comparison of \eqref{eq:glcoind}, and use $\tau$ for the cuts on the lines at the common parameter $z$. Denote by $\mathcal U_t$ the right orthogonal there as in Section~\ref{sec:gmrough}. Write $(l)$ for translation by $l\mathbf1$ on the lines and by $l h_{\mathscr Y}$ on the product algebra; these are compatible under $U$. For all complexes the chosen splittings of \eqref{eq:glsplitcoh} give
\begin{equation}\label{eq:gxcutbox}
       H^j_{l\mathbf1+\epsilon}(UB)=
             \bigoplus_{i=0}^r
                 (H^j_{(l+i)h_{\mathscr Y}}(B))^{a_{\epsilon,i}}.
\end{equation}
The comparison can be taken on the underlying central action alone, since $U$ uses only the diagonal and the same axes, with coinduction on the lines. In particular the same splittings work for the scalar modules in the next subsection.

Since $\arctan u\le u$ for $u\ge0$, \eqref{eq:gxcutconstants} gives
\begin{equation}\label{eq:gxcutangles}
       r\arg z<e,\qquad -r\arg(1+F-z)<e .
\end{equation}
By \eqref{eq:glbounds}, every finite line object $B\le^0 0$ has phase at most $e$. Every finite line object $B$ of phase at most $3+d_{\rm ph}+e$ satisfies $B\le^F0$: translate to the box at zero and parameters $z-F$ by Theorem~\ref{thm:glfamily}. Apply the first implication of \eqref{eq:glbounds}, using
\[
              3+d_{\rm ph}+e-r\arg(1+F-z)
                       <3+d_{\rm ph}+2e<\pi.
\]
Thus, by \eqref{eq:glorth}, $B\ge^F1\Rightarrow B\in\mathcal U_{3+d_{\rm ph}+e}$ for every line object $B$. Finally by \eqref{eq:glturn} changing a diagonal twist by $l$ with $|l|\le v$ contributes less than $e$ on the finite line category.

\begin{proposition}\label{prop:gxcutexist}
Let $E'$ be any object of the localized product category whose cohomology in each grade
\[
                    (F+l)h_{\mathscr Y},\qquad 0\le l\le r ,
\]
is null in negative degrees and of finite length in degree zero. There is a triangle
\begin{equation}\label{eq:gxcutfirst}
       A\longrightarrow E'\longrightarrow D_3\longrightarrow A[1],
 \quad A\text{ finite},\quad A\le3,\quad
 D_3\in\mathcal U_3^{\mathcal B},\quad UD_3\in\mathcal U_{3-d_{\rm ph}} .
\end{equation}
Moreover for every $2/5\le t\le3/5$, taking the lower finite cut $K$ of $A$ at $t$ gives a triangle \eqref{eq:gxdiscardcut} with $E'$ in place of $E$, satisfying
\begin{equation}\label{eq:gxcutline}
    UK\le_\tau t+d_{\rm ph},\qquad UK\le^F0,\qquad
       (UD)(l)\in\mathcal U_{t-d_{\rm ph}-e}\quad (|l|\le v).
\end{equation}
The choices of lower arrows are functorial up to unique isomorphism over $E'$. The hypotheses hold for $E$ by \eqref{eq:gxcutraw}.
\end{proposition}

\begin{proof}
Take the box truncation on the lines
\begin{equation}\label{eq:gxcutB}
                B\longrightarrow UE'\longrightarrow V_F,
                     \qquad B\le^F0,\quad V_F\ge^F1 .
\end{equation}
By \eqref{eq:gxcutbox}, modulo null groups the cohomology of $B$ on this box is concentrated in degree zero and of finite length; hence $B$ is finite by the equivalence of the cohomological conditions on translated boxes in Section~\ref{sec:glline}. By the preceding angle calculation $V_F\in\mathcal U_{3+d_{\rm ph}+e}$. Apply Corollary~\ref{cor:gmlarge} at $3$ to get \eqref{eq:gxcutfirst}.

Write $K\to A\to H_t A$ for the finite cut. The cone of $K\to A\to E'$ is in a triangle
\[
                         H_t A\to D\to D_3 .
\]
Thus $D\in\mathcal U_t^{\mathcal B}$. On applying $U$, the two phase comparisons in the proof of Theorem~\ref{thm:gmop} give $UK\le_\tau t+d_{\rm ph}$ and $U H_t A>_\tau t-d_{\rm ph}$. Hence $UD\in\mathcal U_{t-d_{\rm ph}}$, and we may move any twist $l$ in the indicated range to a finite source, with loss at most $e$. The assertion at the box at $F$ follows from \eqref{eq:gxcutangles} as above.

For a map $E'_1\to E'_2$, an induced map $A_1\to A_2$ over it exists and is unique, since $\Hom(A_1,D_{3,2})=\Hom(A_1,D_{3,2}[-1])=0$ as $A_1,A_1[1]$ are finite of phase $\le3$. Use the same argument with $K_1,D_2$ at $t$, and use box orthogonality for $B$ in \eqref{eq:gxcutB}. In particular the maps respect composition, including those induced by identity maps between two choices.
\end{proof}

\subsection{Local nullity from a finite list of multiplication conditions}\label{sec:gxcutpole}

\sectionopening{In this subsection, we reduce local vanishing of the cone in Section~\ref{sec:gxcutexist} to three conditions on multiplication by powers of a homogeneous form.}

We give a sufficient criterion for the second requirement of Theorem~\ref{thm:gxdiscardvanish}, using the two boxes of the cut and passage to an auxiliary module by two maps whose composite is a central multiplier; this permits calculations on a generated submodule before applying the second solution functor.

Apply Proposition~\ref{prop:gxcutexist} to the positive object and fix $2/5\le t\le3/5$. Write the resulting triangle as
\[
                    K\xrightarrow{i} E\xrightarrow{u}D\to K[1].
\]
When computing on lines we use the central actions and the coefficient realization. Put $h=h_{\mathscr Y}$. Choose a central element $\xi$ of the product coordinate ring of degree $nh$ with $n\ge1$. In this subsection $\xi$ is a form, unrelated to the pair $(x,V)$ in the preceding calculations. Let $j\ge1$, $g\ge0$ be integers with
\begin{equation}\label{eq:gxcutbudget}
               J_*=jn,\qquad L_*=(j+g)n\le v .
\end{equation}
The shift $(l)$ is as in Section~\ref{sec:gxcutexist}.

Take a graded module $V$ with the central and coefficient actions, a submodule $P_0$ for these actions and maps
\begin{equation}\label{eq:gxcutreturn}
                 T:E\to V(J_*),\qquad R:V\to E,\qquad
                         R(J_*)T=\xi^j1_E .
\end{equation}
These are graded maps for the coefficient action and the entire central coordinate algebra with the shifts indicated. In particular they commute with $\xi$; the other operators are forgotten for these arrows. Commutation only with the chosen powers of the coordinates would not suffice: in $k[u,v]$ the projection onto the free summand $k[u^m,v^m]\cdot1$ ($m>1$) preserves grades and commutes with $u^m,v^m$, but not with $u^{m-1}v$ (evaluate at $1$). Write $C_0=V/P_0$. Consider the following assumptions.
\begin{enumerate}
\item At each $F\le b\le F+r$ one has $T(E_{bh})\subset(P_0)_{(b+J_*)h}$.
\item At the initial translate the groups $H^i_{(J_*+b)h}(P_0)$ are null for $i>g$, $0\le b\le r$. For $1\le i\le g$ and $0\le b\le r$ the maps
\begin{equation}\label{eq:gxcutsteps}
  H^i_{(J_*+(g-i)n+b)h}(P_0)\xrightarrow{\ \xi\ }
                      H^i_{(J_*+(g-i+1)n+b)h}(P_0)
\end{equation}
have null image. Also $H^0_{(L_*+b)h}(V)$ has finite length for $0\le b\le r$.
\item Inverting $\xi$ kills $C_0$ on every product chart. For instance it suffices that $\forall l\ge0\ \forall c\in(C_0)_{lh}\ \exists N=N(c):\ \xi^Nc=0$. Indeed, for diagonal degrees this condition propagates to the covering terms by raising the power of a product axis in the denominator until the numerator has nonnegative diagonal degree. Other degrees follow on each chart by the factorization \eqref{eq:gpaxis}, as at the end of the proof below.
\end{enumerate}

\begin{theorem}\label{thm:gxcutpole}
Under these assumptions $D$ is locally null on the product open of $\xi$. The same conditions serve for every $t$ in the indicated interval.
\end{theorem}
\begin{proof}
\smallskip
\proofstep{The first factorization}
In this subsection suppress $U$ on objects and maps. We write $\xi_B$ for the image of the multiplication on a product object $B$. For an object or arrow with diagonal twist we use the fixed compatibility with this twist. We only use naturality of multiplication on the original category, where the operators are retained, or on complexes with just the central and coefficient actions, not with respect to every new arrow on the lines.

Let $p:V\to C_0$ be the projection and $p'=p(J_*)T$. Then $H^0(p')=0$ on the box at $F$: by \eqref{eq:gxcutbox} it suffices to check $H^0_{bh}$ for $F\le b\le F+r$, where every section of $E$ comes from a raw grade by \eqref{eq:gxcutraw} and is mapped by $T$ into $P_0$ by the first assumption. (Only the vanishing of this map is used, not that of the sections of $C_0$.)

Now $K\le^F0$ by \eqref{eq:gxcutline}, and $C_0(J_*)\ge^F0$ since the quotient is an ordinary module. The factorization criterion on the box at $F$ gives $p'i=0$. There is a unique
\begin{equation}\label{eq:gxcutalpha}
                    \alpha:D\longrightarrow C_0(J_*),
                         \qquad \alpha u=p' .
\end{equation}
Indeed $\Hom(K[1],C_0(J_*))=0$ by box orthogonality. The same vanishing with an additional translate $n$ of the target shows that
\begin{equation}\label{eq:gxcutcomm}
                  \xi_{C_0}(J_*)\alpha=\alpha(n)\xi_D .
\end{equation}
Indeed, both sides agree after precomposition with $u$, by naturality of $p'$ on the underlying scalar modules and of $u$ in the operator category.

\smallskip
\proofstep{The second factorization}
Consider now the box at zero. By \eqref{eq:gxcutbox} and the second assumption the object $P_0(J_*)$ has cohomology in degrees $0,\ldots,g$ on this box modulo null groups. By descending induction on $i$, $\xi_{P_0}^{g-i}(J_*)$ factors through the box truncation through $i$ of $P_0(J_*+(g-i)n)$. For $i=g$ this is the bound just proved. For $i\ge1$ the next multiplication, restricted to this truncation, is zero on $H^i$ modulo null groups by \eqref{eq:gxcutsteps} and \eqref{eq:gxcutbox}, hence factors through the box truncation through $i-1$ of the new target by the criterion in Section~\ref{sec:gxcutexist}. Thus
\[
              \xi_{P_0}^g(J_*):P_0(J_*)\longrightarrow P_0(L_*)
\]
factors through the box truncation through zero of $P_0(L_*)$. For $g=0$ this is the initial assertion.

This last truncation is finite: its box groups are null outside degree zero and of finite length in degree zero by the injection of sections into those of $V$ and \eqref{eq:gxcutbox}. Its phase is at most $e$ by \eqref{eq:gxcutangles}. Therefore it has no maps to $D(L_*)$, using \eqref{eq:gxcutline}, \eqref{eq:gxcutbudget} and $e<t-d_{\rm ph}-e$. Consequently the composite
\[
      V(J_*)\xrightarrow{\ \xi_V^g(J_*)\ }V(L_*)
                     \xrightarrow{\ R(L_*)\ } E(L_*)
                     \xrightarrow{\ u(L_*)\ } D(L_*)
\]
vanishes on $P_0(J_*)$, by commutation of multiplication with the inclusion. The triangle for the submodule and quotient supplies
\[
               \beta:C_0(J_*)\to D(L_*),\qquad
          \beta p(J_*)=u(L_*) R(L_*)\xi_V^g(J_*).
\]
By \eqref{eq:gxcutreturn} and \eqref{eq:gxcutalpha},
\[
               \beta\alpha u=u(L_*)\xi_E^{j+g}=\xi_D^{j+g}u .
\]
Since $K[1]$ is finite of phase at most $t+d_{\rm ph}-\pi<t-d_{\rm ph}-e$ on the lines, $\Hom(K[1],D(L_*))=0$. We obtain
\begin{equation}\label{eq:gxcutbeta}
                             \beta\alpha=\xi_D^{j+g}.
\end{equation}
Here $jn+gn=L_*\le v$ by \eqref{eq:gxcutbudget}.

\smallskip
\proofstep{From the quotient to localization}
Restore $U$. Fix a line degree $l\mathbf1+\epsilon$ with $l\in\Z$ and $\epsilon\in\{0,1\}^r$, and a cohomological index. At this translated corner form the two sequences of ordinary modules
\[
        D_b'\ \text{ from } (UD)(bn),\qquad
        G_b\ \text{ from } (UC_0)(J_*+bn),\qquad b\ge0 ,
\]
using the images of multiplication by $\xi$ as transitions. Use actual complex representatives, and for $D$ the central maps on the representative. The second sequence has zero colimit by \eqref{eq:gxcutbox}, since on the product covering terms the colimit gives fractions with $\xi$ inverted, which vanish by the third assumption. Cohomology commutes with this filtered colimit. The same conclusion holds for each direct summand in the fixed comparison.

The maps $\alpha(bn)$ give commuting arrows $D_b'\to G_b$ in the quotient by null modules by \eqref{eq:gxcutcomm}. The $(j+g)$-step transition on $D_b'$ factors through this arrow there by \eqref{eq:gxcutbeta}. No commuting lift of the whole diagram to ordinary modules is given. Represent one of these arrows by a map
\[
                 D_b''\longrightarrow G_b/G_b',
          \qquad D_b''\subset D_b',\qquad
                  D_b'/D_b'',\ G_b'\ \text{null}.
\]
Indeed, for a roof whose backward arrow has null kernel and cokernel, take the image of that arrow and quotient the target by the forward image of its kernel. The inverse images in $D_b''$ of
\[
                \big(\ker(G_b\to G_{b+l})+G_b'\big)/G_b'
\]
increase to $D_b''$ as $l$ increases. On each inverse image the composite from $D_b'$ to $G_{b+l}$ vanishes in the quotient. By commutation and then factorization at $b+l$, the image of this inverse image in $D_{b+l+j+g}'$, hence also in the colimit of the first sequence, is null.

Directed unions, followed by extensions by null modules, show that the entire image of $D_b'$ in the colimit is null. Another directed union over $b$ gives
\[
                             \varinjlim_b D_b'\ \text{null}.
\]
This proves the assertion using the length on all coefficient modules, without a uniform exponent in the third assumption.

In \eqref{eq:gxcutbox} some corner has $a_{\epsilon,0}>0$. Taking it at each diagonal translate gives nullity of the localized product covering cohomology in every diagonal degree. Localize further at one product axis $z_0'$ of degree $h$. The covering augmentation contracts there, so the cohomology of $D[1/\xi,1/z_0']$ in every diagonal grade is null.

Here localization at $z_0'$ uses a filtered colimit over diagonal twists. In any other grade $w$, use \eqref{eq:gpaxis} for that axis,
\[
            (z_0')^M=\sum_\nu b_\nu c_\nu,\qquad
                        \deg c_\nu=m_\nu h-w.
\]
The identity on the cohomology in grade $w$ factors through a sum of the diagonal grades $m_\nu h$, by multiplying first by the $c_\nu$ and returning by the $b_\nu/(z_0')^M$. This proves nullity in every grade. Doing this on each axis proves local nullity over the required open.
\end{proof}

For the application take a family of stage forms $\sigma$ of degree $nh_{\mathscr X}$ covering $f^{-1}Z_J$. If the theorem applies on each with
\[
                       \xi=\sigma y_l^n\qquad(0\le l\le q),
\]
the second condition of Theorem~\ref{thm:gxdiscardvanish} follows. Indeed on each product chart some $y_l$ is already invertible, so inverting that $\xi$ suffices over the open of $\sigma$.

\subsubsection{The comparison maps from the second Frobenius construction}

\sectionopening{Here we use the maps of Section~\ref{sec:gxrootframe} to factor multiplication by a central form through a module with only the scalar and coefficient actions.}

To reduce the checks to a scalar submodule, put
\begin{equation}\label{eq:gxcutV}
       V_{\bullet,l}=\begin{cases}
               (\mathcal U\overline{\mathcal M}(N(l)))(-A_f)&l\ge0,\\
                  0&l<0 .
                \end{cases}
\end{equation}
The first functor is the exact one in \eqref{eq:gxrootboth}, with the further coefficient changes used on $E$. Use the central and coefficient actions. The maps $P_\iota,Q_\iota$ of that formula give
\[
          P_\iota:E\to V(2A_f,0),\qquad
          R_\iota:V\to E,\qquad
                         R_\iota(2A_f,0)P_\iota=f^\#d_\iota .
\]
Indeed a first coordinate $b+A_f$ of the unshifted exact functor occurs at $b+2A_f$ in $V$. The reverse map is obtained by shifting $Q_\iota$ by $-A_f$. Before taking the limit $P_\iota$ is projection to a block and $Q_\iota$ is a matrix with homogeneous central entries by \eqref{eq:gxrootboth}. Thus they commute, with the indicated shifts, with the full first central action and the coefficient arrows.

These equations persist in the limit. The maps commute with the second actions by functoriality, including the transition across the zero slices. Every $H^0_{(L_*+b)h}(V)$ appearing in the theorem has finite length, by the proof of \eqref{eq:gxcutraw} with the exact $\mathcal U$ and shifted first degree in place of $\Theta$.

In particular when $\sigma=f^\#d_\iota\,w$ one may use
\begin{equation}\label{eq:gxcutT}
                T=\xi^{j-1}w\,y_l^n P_\iota,\qquad R=R_\iota .
\end{equation}
Indeed $w$ has first degree $n h_{\mathscr X}-2A_f$, and its multiplication commutes with the full central action, as do the other factors. Composing with the shifted $R$ gives
\[
          \xi^{j-1}w\,y_l^n f^\#d_\iota
               =\xi^{j-1}\sigma y_l^n=\xi^j .
\]
This is \eqref{eq:gxcutreturn}; no compatibility of the return maps with the word operators is used. The proposed submodule for a fixed integer $D_0$ is
\begin{equation}\label{eq:gxcutgenerated}
          P_0=(A_{\mathscr X}\otimes_k k[y_0,\ldots,y_q])\,
                      \bigoplus_{l\ge0} V_{D_0 h_{\mathscr X},l}.
\end{equation}
It has the coefficient action since the generators do and it commutes with the scalar actions. Neither $P_\iota$ nor $R_\iota$ need be a map of modules for the word algebra. The three conditions of Theorem~\ref{thm:gxcutpole} for this $P_0$ remain to be established.

For the later order of choices suppose $g$ is fixed before a slope $\epsilon>0$ is specified. Take $\epsilon\le1/(4(\varrho+1)(g+2))$. One may impose $j=1$ and $v=(1+g)n$ as long as $n$ can be taken sufficiently large after all the fixed lower bounds on $v$. For example, for fixed $m\ge1$ and $C_*\le1+\epsilon mn$,
\[
             \epsilon m b_1+C_*
                 \le mn/4+1+\epsilon mn\le mn
\]
for $n$ large, since $v+1\le(g+2)n$ and \eqref{eq:gxcutconstants} give $\epsilon m b_1\le\epsilon m\varrho(g+2)n\le mn/4$. Thus such an entry estimate is compatible with the phase choice, provided the estimates for the forms hold with these constants.

\subsection{Mass estimates for a diagram of cuts}\label{sec:gxqbox}

\sectionopening{In this subsection, we bound the masses of the finite objects of Section~\ref{sec:gxcutexist} and of the cones of maps between them at a common phase.}

We turn to \eqref{eq:gxmarkedcut}: the numerical descent from a diagram with prescribed small errors. The use of a common cut on such diagrams and of two disjoint sets of roots in each direction is due to \textit{constantterm} \cite{GLN}. We will keep the estimate localized to the degrees actually used to construct the cut.

Use the phase system of Section~\ref{sec:gxcutexist} and denote its mass by $m$, the line mass by $m_\tau$. In this and the next subsections $m$ without an argument in a degree expression for the polarization retains its earlier meaning. For $a\in\R$ let $L_aJ$ and $H_aJ$ be the lower and upper cuts of a finite object $J$, so $L_aJ\le a$ and $H_aJ>a$. For a map $f$ between finite objects put
\[
                  d(f)=m(\operatorname{cone} f).
\]
It is independent of the choice of cone, and $d(f'f)\le d(f')+d(f)$ by the octahedron and the triangle inequality for mass.

\subsubsection{The comparison at \texorpdfstring{$3$}{3}}

\sectionopening{Here we compare the truncation at phase $3$ in Section~\ref{sec:gxcutexist} with the translated cube to bound mass by lengths in consecutive degrees.}

For an object $E_v$ meeting the hypotheses of Proposition~\ref{prop:gxcutexist}, write $B_v,A_v$ for \eqref{eq:gxcutB} and \eqref{eq:gxcutfirst}. The map $UA_v\to UE_v$ factors uniquely through $B_v$, since $UA_v\le_\tau 3+d_{\rm ph}$ and the cone $V_{F,v}$ of the box truncation belongs to $\mathcal U_{3+d_{\rm ph}+e}$. This gives natural arrows
\[
                   k_v:UA_v\longrightarrow B_v .
\]
Their cones $C_v$ are finite with $C_v>_\tau3-d_{\rm ph}$: in the composition triangle
\[
                V_{F,v}[-1]\longrightarrow C_v
                              \longrightarrow UD_{3,v}
\]
both outer terms lie in $\mathcal U_{3-d_{\rm ph}}$, and we use the characterization of finite members of this orthogonal in Section~\ref{sec:gmrough}.

Let $b_-=2/5$ and $b_+=3/5$. For a line object $B$ let
\[
     B_F(B)=\sum_{\epsilon\in\{0,1\}^r}\sum_j\ell\big(H^j_{F\mathbf1+\epsilon}(B)\big)
\]
be its total box size at $F$, and put
\[
              L_F=\max\{|z-F|,|1+F-z|\}^{r},\qquad
                           L=2^{r+1}r!\, L_F .
\]
The twist rule of Theorem~\ref{thm:glfamily} and \eqref{eq:glmass} give $m_\tau(B)\le L_F B_F(B)$. Indeed, translating by $F\mathbf1$ and passing to the parameter $z-F$ leaves the charges unchanged: in each variable the Euler characteristic is affine on integer translates by the two-coordinate Koszul identity, and the corner formula evaluates its affine extension at the parameter. The same holds for the cuts, hence for the variations.

\begin{proposition}\label{prop:gxqbox}
Suppose $\ell H^0_{(F+i)h_{\mathscr Y}}(E_v)\le M_0$ for $0\le i\le r$. Then $m(A_v)\le L M_0$. If a map $E_v\to E_{v'}$ induces maps $u_i$ on these groups with $\ell\ker u_i+\ell\operatorname{coker}u_i\le\epsilon$ ($0\le i\le r$), then for the induced arrow $f:A_v\to A_{v'}$,
\begin{equation}\label{eq:gxqbox}
                         m(L_{b_+}\operatorname{cone} f)
                                     \le L\epsilon .
\end{equation}
The second assertion needs only the separate finiteness assumptions of Proposition~\ref{prop:gxcutexist} on the two vertices.
\end{proposition}
\begin{proof}
By \eqref{eq:gxcutbox}, $B_F(B_v)\le2^r r! M_0$, and the cone $B$ of $B_v\to B_{v'}$ has $B_F(B)\le 2^r r!\epsilon$: at each corner the truncated objects have only degree-zero cohomology modulo null modules, so on their cone only the kernel and cokernel contribute, and the splittings are natural.

Use the integral \eqref{eq:gprank} on lines, writing $r_\xi^\tau$ for its value. For a finite line object $X$, integrating the kernel as in Section~\ref{sec:gpclose} gives
\[
  X\le_\tau b\ \Rightarrow\ \int_{-\infty}^b r_\xi^\tau(X)\,d\xi\ge m_\tau(X),\qquad
  X>_\tau b+\pi/2\ \Rightarrow\ r_\xi^\tau(X)=0\ \ (\xi\le b).
\]
Rotate the triangle of $k_v$ to put $UA_v$ in the middle. Then
\[
                 r_\xi^\tau(UA_v)\le r_\xi^\tau(B_v)
                         \qquad(\xi\le3+d_{\rm ph})
\]
by \eqref{eq:gpmass}, since $C_v[-1]>_\tau3-d_{\rm ph}+\pi$. As $UA_v\le_\tau3+d_{\rm ph}$, we get
\[
                   m(A_v)\le m_\tau(UA_v)
                         \le 2m_\tau(B_v)\le LM_0
\]
using the mass comparison in the proof of Theorem~\ref{thm:gmop}.

Write $J=\operatorname{cone} f$, $J'=L_{b_+}J$. A cone $P$ of the common composite $UA_v\to B_{v'}$ sits in triangles
\[
                       C_{v'}[-1]\to UJ\to P,\qquad
                                        C_v\to P\to B
\]
by the two compositions. The lower cut of $J$ gives also
\[
                         U(H_{b_+}J)[-1]\to UJ'\to UJ .
\]
For $\xi\le b_++d_{\rm ph}$ all three first terms have zero $r_\xi^\tau$. Indeed
\[
  b_++d_{\rm ph}+\pi/2<3-d_{\rm ph},\qquad
        U(H_{b_+}J)[-1]>_\tau b_+-d_{\rm ph}+\pi .
\]
Hence $r_\xi^\tau(UJ')\le r_\xi^\tau(B)$ on this half-line. Since $UJ'\le_\tau b_++d_{\rm ph}$, integration gives $m(J')\le 2m_\tau(B)\le L\epsilon$. No estimate is claimed for the entire cone of $f$ from its degree-zero data alone.
\end{proof}

\subsubsection{An integrated estimate for cutting a map}

\sectionopening{Here we average over the phase of the cut in Section~\ref{sec:gmop} to control the cone of a truncated map by the mass of its original cone.}

Let $f:A\to B$ be any map of finite objects and put
\[
 J=\operatorname{cone} f,\quad D_t=\operatorname{cone}(L_t f),
 \quad E_t=\operatorname{cone}(H_t f),\quad J_t'=H_{t-\pi}D_t .
\]
Write $m_t(X)=m(L_t X)$. Use the projections $p_t$ and ranks $r_t$ of \eqref{eq:gprank}. Define
\begin{equation}\label{eq:gxqdef}
 q_f(t)=m_t(J)-m_{t-\pi}(J)+
           p_t(L_tB)-p_t(L_tA)-p_t(L_tJ).
\end{equation}

\begin{lemma}\label{lem:gxqdef}
One has
\begin{align}
       0\le m(J_t')&\le q_f(t),\notag\\
       m(D_t)&=m_{t-\pi}(J)+m(J_t'),\notag\\
       m(E_t)&\le m(H_{t-\pi}J)+m(J_t'),\label{eq:gxqcones}\\
       \int_{-\infty}^b q_f(t)\,dt&\le\pi m_b(J)
                             \qquad(b\in\R).\label{eq:gxqint}
\end{align}
For $a<b$ one also has
\begin{equation}\label{eq:gxqslice}
       d(H_a L_b f)\le
               m_{b-\pi}(J)-m_{a-\pi}(J)+q_f(a)+q_f(b).
\end{equation}
\end{lemma}
\begin{proof}
As in \eqref{eq:gpdef} choose the cones in a triangle $D_t\to J\to E_t$, with $D_t\le t$ and $E_t>t-\pi$. Applying maps from the lower class at $t-\pi$ gives $L_{t-\pi}D_t\simeq L_{t-\pi}J$, since the maps to $E_t$ and $E_t[-1]$ vanish. Removing this common term gives a triangle
\[
                    J_t'\longrightarrow H_{t-\pi}J
                                      \longrightarrow E_t
\]
by the octahedron. The mass assertions for $D_t,E_t$ follow by additivity across cuts and the triangle inequality. Since $E_t[-1]>t$, rotation of this triangle gives
\[
         r_\xi(J_t')\le r_\xi(H_{t-\pi}J)\qquad(\xi\le t-\pi/2).
\]
For a phase $u\in[t-\pi,t]$ the integral of the rank kernel on this half-line is $1-\cos(t-u)$, and phases above $t$ contribute zero (integrate the cosine in \eqref{eq:gprank} between $u-\pi/2$ and $t-\pi/2$). Applying the variation calculation of Section~\ref{sec:gpmass} to the two sides yields
\[
  m(J_t')-p_t(J_t')
    \le m_t(J)-m_{t-\pi}(J)-p_t(L_tJ)+p_t(L_{t-\pi}J).
\]
Substitute $p_t(J_t')=p_t(L_tB)-p_t(L_tA)-p_t(L_{t-\pi}J)$ to obtain the first bound.

The function $q_f$ has bounded support by additivity of charge on the full triangle. It is Riemann integrable, since the lower masses are monotone and the lower charges have bounded variation. For every finite $X$,
\[
             \int_{-\infty}^b p_t(L_tX)\,dt
                        =p_{b-\pi/2}(L_bX).
\]
Indeed start below the phases of $X$ and take a partition ending at $b$ of mesh at most $h<\pi/2$. Replace the charge at $t$ by its value at the last partition point at most $t$. The integrated error is at most $h m_b(X)$ by variation. An increment $\Delta$ ending at a point $u$ contributes
\[
                     \Re\big(i(e^{-ib}-e^{-iu})\Delta\big).
\]
The absolute value of the real part from the second exponential is at most $h|\Delta|$ by the sector bound \eqref{eq:gpsector}. Summing and letting $h\to0$ proves the identity, including possible endpoint jumps.

Consequently the last three terms of \eqref{eq:gxqdef} integrate up to $b$ to $-p_{b-\pi/2}(I_b)$ where $I_b=\operatorname{cone}(D_b\to L_bJ)$. As in the proof of Proposition~\ref{prop:gpmass}, $I_b$ lies in $(b-\pi,b]$, so this contribution is $\le0$. The first difference integrates to $\int_{b-\pi}^b m_t(J)\,dt\le\pi m_b(J)$. This proves \eqref{eq:gxqint}.

Apply the third bound of \eqref{eq:gxqcones} at $a$ to $L_b f$. By nesting the error object $J'_a$ is unchanged. The other term has mass
\[
       m(H_{a-\pi}D_b)=m(D_b)-m_{a-\pi}(J)
\]
by the lower-cut identification at $b-\pi$. Substitution of the formula for $m(D_b)$ proves \eqref{eq:gxqslice}.
\end{proof}

\begin{corollary}\label{cor:gxqaverage}
Let $\mathcal F$ be a finite list of arrows with nonnegative real weights $\gamma_f$. Each of the following selections can be made with one parameter for the whole list.
\begin{enumerate}
\item There is a $t\in[b_-,b_+]$ with
\[
              \sum_f\gamma_f d(L_t f)
                   \le (1+5\pi)\sum_f\gamma_f m_{b_+}(\operatorname{cone} f).
\]
\item In any closed interval of length $\pi/6$ there is a $\theta$ with
\[
                  \sum_f\gamma_f d(H_\theta f)\le 7\sum_f\gamma_f d(f).
\]
\item For $w>0$ there is an offset $a\in[0,w]$ such that, writing
$S_\phi=H_{\phi-w}L_\phi$, one has
\[
       \sum_{\phi\in a+w\Z}\sum_f\gamma_f d(S_\phi f)
                    \le (1+2\pi/w)\sum_f\gamma_f d(f).
\]
\end{enumerate}
\end{corollary}
\begin{proof}
Average the scalar upper bounds in Lemma~\ref{lem:gxqdef} with the indicated weights. In the first case $b_+-b_-=1/5$ and $m_{t-\pi}(J)\le m_{b_+}(J)$. In the second use $m(H_{\theta-\pi}J)\le m(J)$. In the third the mass differences telescope and each boundary term occurs twice. Averaging the translated boundary sums gives $2w^{-1}\int_{\R}q_f(t)\,dt$ for each arrow.

As the offset varies over a period only finitely many summands contribute. In each case the scalar bound has bounded variation, hence at most countably many discontinuities, so it is Riemann integrable and takes a value at most its average: strict excess everywhere would give strict excess on an interval around an interior continuity point. No measurability of a family of cones is used.
\end{proof}

\subsection{Pencils on a diagram with signs}\label{sec:gxqpencil}

\sectionopening{In this subsection, we impose two disjoint sets of roots on each pencil of Section~\ref{sec:gxordered} and study the resulting equations under phase truncation.}

Number the pencils of \eqref{eq:gxordered} from $0$ through $s-1$ in their given order. Write $V_i$ for twisting by $e_i$ and $x_i,y_i$ for the central multiplications by the two coordinates, viewed as natural maps from the identity to $V_i$. We use the phase parameters in Section~\ref{sec:gxcutexist}, with both signs of these twists included. Fix constants $C_n,c\ge1$ with
\begin{equation}\label{eq:gxqcost}
      n(J)\le C_n m(J),\qquad m(V_iJ)\le c\,m(J),\qquad C=1+c .
\end{equation}
Here $n$ is the size from \eqref{eq:gpsize}. Such constants follow from \eqref{eq:gmcharge} and Proposition~\ref{prop:gpsize} and can be chosen uniformly in the coefficient realization. The angular loss for each twist and its inverse is at most $7/128<\pi/6$.

\subsubsection{The equations}

\sectionopening{Here we show that the cuts of Section~\ref{sec:gxqbox} preserve the polynomial equations in $x_i^{-1}y_i$ and bound the mass of successive twists.}

Let $K'$ be a field acting centrally on the category, compatibly with the twists. For instance for coefficient categories linear over $\mathscr K$ containing $k$ one may perform Theorem~\ref{thm:gwlength} over $\mathscr K$ and then restrict the scalars of the resulting coefficient algebra to $k$. Its central $\mathscr K$-action commutes with the algebra operators and survives localization. This allows $K'$ to be a subfield of $\mathscr K$ containing $k$ even when some of the values below are outside $k$.

For each pencil take disjoint finite subsets $T_i^+,T_i^-$ of $K'$. Put
\begin{equation}\label{eq:gxqpoly}
       p_i^\pm(t)=\prod_{\lambda\in T_i^\pm}(t-\lambda),
       \qquad R_i=|T_i^+|+|T_i^-|,\qquad D_i=\max(1,R_i-1).
\end{equation}
Use the partially ordered set of words $v$ in $\{*,+,-\}^s$, with $v\to v'$ when $v'$ is obtained by fixing any number of stars of $v$ to signs. Write $o$ for the all-positive word. Call a functor $E$ on this category a diagram with the given signs if at every vertex with $v_i=\pm$ one has in the localized category
\begin{equation}\label{eq:gxqsigned}
       x_i:E_v\xrightarrow{\sim} V_iE_v,\qquad
                        p_i^\pm(x_i^{-1}y_i)=0 .
\end{equation}
Subsets of the directions give the analogous notion. No relation in direction $i$ is required where $v_i=*$.

Fix one direction and suppress its index, writing $V,x,y$. Put $C_x(J)=\operatorname{cone}(x:J\to VJ)$ as in Lemma~\ref{lem:gxdiscardinv}. The two-column complex gives an exact functor, and $y:C_x(J)\xrightarrow{\sim}VC_x(J)$; hence $C_x(V^jJ)\simeq C_x(J)$ for all $j\in\Z$.

\begin{lemma}\label{lem:gxqpencil}
For every finite $J\le b$ one has $C_x(J)\le b$ and $V^jJ\le b$ for all $j\ge0$. For every finite $J$,
\begin{equation}\label{eq:gxqlinear}
                  m(V^jJ)\le(1+Cj)m(J)\qquad(j\ge0).
\end{equation}
Suppose $A\to E\to Q$ is a triangle with $A$ finite, $A\le b$ and $Q\in\mathcal U_b^{\mathcal B}$. If $E$ satisfies one of \eqref{eq:gxqsigned}, then $A,Q$ satisfy it. In particular every finite cut and slice preserves the sign equations.
\end{lemma}
\begin{proof}
The triangle $J\to C_x(V^{-1}J)\to V^{-1}J[1]$ gives the first assertion, since $V^{-1}J[1]\le b+\pi/6-\pi$. Then iterate $J\to VJ\to C_x(J)$; by \eqref{eq:gpmass} and \eqref{eq:gxqcost} each step adds at most $m(C_x(J))\le(1+c)m(J)$, proving \eqref{eq:gxqlinear}.

When $C_x(E)=0$ one has $C_x(A)\simeq C_x(Q)[-1]$. The latter object lies in the upper orthogonal by the triangle
\[
                   VQ[-1]\longrightarrow C_x(Q)[-1]\longrightarrow Q .
\]
Indeed, for finite $J\le b$ every map $J\to VQ[-1]$ vanishes since $V^{-1}J[1]\le b$. Thus $C_x(A)$, finite and $\le b$, has zero identity, and $x$ is invertible on $A$ and $Q$. The endomorphism $x^{-1}y$ is natural on all three objects; its polynomial at $A$ vanishes after composition with $A\to E$, which suffices as $\Hom(A,Q[-1])=0$, and at $Q$ after precomposition with $E\to Q$, which suffices as $\Hom(A[1],Q)=0$. The same proof applies to a finite cut triangle, so also to successive cuts.
\end{proof}

If a map $h:J\to B$ factors through an object of each of the two signs in direction $i$, then
\begin{equation}\label{eq:gxqkill}
                    x_i^{D_i} h=0 \qquad\text{in }\Hom(J,V_i^{D_i}B).
\end{equation}
Indeed, the homogeneous polynomials $\prod_{\lambda\in T_i^\pm}(y_i-\lambda x_i)$, evaluated on the target, kill $h$ by naturality. If $a_\pm=\deg p_i^\pm>0$, there are $u,u'\in K'[t]$ with
\[
  u\,p_i^++u'p_i^-=1,\qquad \deg u<a_-,\quad \deg u'<a_+ ,
\]
and homogenizing to degree $a_++a_--1$ proves \eqref{eq:gxqkill}. If $T_i^\pm=\emptyset$ the corresponding object vanishes since $p_i^\pm=1$. This argument neither divides by a positive integer nor uses invertibility of $x_i$ on the source or the target of $h$.

\subsubsection{Recovering diagrams after taking cones}

\sectionopening{Here we use the phase estimates of Section~\ref{sec:gxqbox} to recover maps in the remaining directions after forming cones in one direction.}

Consider three faces $O,P,N$ in the current direction $i$, with respective letters $*,+,-$. They are diagrams in the remaining directions with natural arrows $p:O\to P$ and $n_-:O\to N$. Suppose every vertex lies in $(\phi-w,\phi]$, where $0<w\le1/3$. At each remaining word take a triangle
\begin{equation}\label{eq:gxqcone}
           O\xrightarrow{g=(p,-n_-)} P\oplus N
                                      \longrightarrow Q'\longrightarrow O[1].
\end{equation}
We do not posit functorial cones. For a remaining arrow let $a,b$ be the arrows on $O,P\oplus N$ and $\widetilde g$ the map at its target. Form a cone $D'$ of $b g=\widetilde g a$. With the chosen end triangles the octahedra give
\[
          Q'\longrightarrow D'\longrightarrow\operatorname{cone} b,\qquad
          \operatorname{cone} a\longrightarrow D'\longrightarrow\widetilde Q'.
\]
The composite $q:Q'\to\widetilde Q'$ is compatible on $P\oplus N$ with $b$, since both octahedra compare the projection from the target of the common diagonal. Its cone has outer terms $\operatorname{cone} b$ and $(\operatorname{cone} a)[1]$ in a triangle by composition. Thus, writing $\alpha$ for the remaining arrow,
\begin{equation}\label{eq:gxqconeerror}
               d(q)\le d(O(\alpha))+d(P(\alpha))+d(N(\alpha)).
\end{equation}

For $j\ge0$ and $\phi-\pi/2\le\theta\le\phi-\pi/3$ put
\begin{equation}\label{eq:gxqupper}
                            B_j=H_\theta V^j Q'.
\end{equation}
These objects and the maps $H_\theta V^j q$ form a diagram with all the remaining sign equations. Indeed, for finite $T>\theta$ the restriction
\[
                  \Hom(B_j,T)\longrightarrow\Hom(V^j(P\oplus N),T)
\]
is injective. Maps to $T$ factor uniquely through the upper projection on $V^j Q'$. The next restriction is injective since $V^jO[1]\le\phi-\pi$ by Lemma~\ref{lem:gxqpencil}. Hence identities and composites agree after restriction to $V^j(P\oplus N)$. In a fixed remaining sign the corresponding $x_{i'}$ is invertible on $Q'$ by the triangle and on $B_j$ by the cut argument.

The same injection detects the sign polynomial in $x_{i'}^{-1}y_{i'}$ on $B_j$, since its restriction to $V^j(P\oplus N)$ vanishes. (Annihilation on successive quotients would not suffice: $t$ annihilates both factors of the $(t)$-filtration of $K'[t]/(t^2)$, but $t\cdot1\ne0$.)

The projections are compatible with positive twists:
\begin{equation}\label{eq:gxqrec}
                    B_{j+1}\simeq H_\theta V B_j .
\end{equation}
By Lemma~\ref{lem:gxqpencil} applied before shifting, the cone $C$ of $V^{j+1}Q'\to VB_j$ satisfies $C\le\theta-\pi$. For finite $T>\theta$ both $\Hom(C,T)$ and $\Hom(C[-1],T)$ vanish. Thus precomposition induces a bijection on maps to $T$, identifying the two upper projections compatibly with the projection maps.

\subsection{Eliminating a single direction}\label{sec:gxqstep}

\sectionopening{In this subsection, we use the disjoint roots of Section~\ref{sec:gxqpencil} to deduce an estimate on the positive face from an estimate for a single twist difference.}

For a finite diagram $Y$ with the remaining directions let $G(Y)$ be a fixed nonnegative weighted sum of $d(Y(\alpha))$ over arrows $\alpha$. Put
\begin{equation}\label{eq:gxqpolybound}
       P_*(D)=7\left(D+C\frac{D(D-1)}2\right),
                 \qquad k(w)=1+2\pi/w.
\end{equation}
Use the three faces and arrows of Section~\ref{sec:gxqpencil}, now with all vertices finite but with no phase restriction. Write $o$ for the positive corner of the remaining directions. The positive corner of the full diagram is $P_o$.

\begin{proposition}\label{prop:gxqstep}
Let $z_*$ be a real function additive on triangles of finite objects such that $|z_*(J)|\le A m(J)$, with $A\ge0$. Suppose for all finite diagrams $Y$ with the remaining signs,
\begin{equation}\label{eq:gxqdiff}
       z_*(Y_o)-z_*(VY_o)\le l\,m(Y_o)+G(Y)\qquad(l\ge0).
\end{equation}
Then for every diagram with the additional current signs and every $0<w\le1/3$, writing $D=D_i$ and $e_*=d(p_o)+d((n_-)_o)$,
\begin{equation}\label{eq:gxqstep}
 \begin{split}
 z_*(P_o)\le {}&(3Aw+Dl)m(P_o)\\
     &+ k(w)\big\{10A e_*+P_*(D)[G(O)+G(P)+G(N)]\big\}.
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
If $Dl\ge A$ the absolute bound suffices. Assume $Dl<A$. We first prove the estimate without $k(w)$ when every vertex lies in one interval $(\phi-w,\phi]$.

For each remaining arrow form one comparison $q$ of \eqref{eq:gxqconeerror}. Apply the upper selection in Corollary~\ref{cor:gxqaverage} to all the $V^j q$ with $0\le j<D$, repeating the weights of $G$ for each $j$. There is one $\theta\in[\phi-\pi/2,\phi-\pi/3]$ for which the diagrams \eqref{eq:gxqupper} satisfy
\begin{equation}\label{eq:gxqface}
           \sum_{j<D}G(B_j)\le P_*(D)\big[G(O)+G(P)+G(N)\big].
\end{equation}
Indeed apply \eqref{eq:gxqlinear} to each cone and use $\sum_{j<D}7(1+Cj)=P_*(D)$. Use the same threshold to form $B_D$.

\smallskip\noindent
\proofstep{The last upper object}
At the remaining positive corner suppress $o$. Write $h_*=m(P)$ and $e_-=d(n_-)$. The cone of $P\to Q'$ in \eqref{eq:gxqcone} is isomorphic to the cone of $-n_-$, by the octahedron for $g$ and the projection $P\oplus N\to N$, after rotation. Thus
\[
                    m(Q')\le h_*+e_- .
\]
The map $h:O\to P\to Q'$ agrees with $O\to N\to Q'$ by the minus sign and has $d(h)\le e_*$. Since $x$ is invertible on $P\oplus N$, exactness gives $C_x(Q')\simeq C_x(O)[1]\le\phi-\pi$. The cone of $V^jQ'\to B_j$ is a shifted lower object of phase at most $\theta-\pi$. Apply $C_x$ to this projection and use Lemma~\ref{lem:gxqpencil} on that cone. As $Q'\le\phi$ we obtain
\begin{equation}\label{eq:gxqzone}
         \phi-\pi/2<B_j\le\phi,\qquad C_x(B_j)\le\phi-\pi .
\end{equation}

Follow $h$ by $Q'\to B_0$ and by the $D$ consecutive maps
\[
                B_j\xrightarrow{x}VB_j\longrightarrow B_{j+1}
\]
of \eqref{eq:gxqrec}. The resulting $O\to B_D$ is the composite of $x^D h$ with the projection from $V^D Q'$, hence is zero by \eqref{eq:gxqkill}. Every map after $h$ has cone of phase at most $\phi-\pi$ by \eqref{eq:gxqzone} and the cut triangles. Such cones have zero rank at $\xi=\phi-\pi/4$. By composition triangles and \eqref{eq:gpmass}, the rank of the cone of the full composite at $\xi$ is at most $r_\xi(\operatorname{cone} h)\le e_*$.

This cone contains $B_D$ as a summand, and the rank kernel at $\xi$ is at least $1/\sqrt2$ on the interval in \eqref{eq:gxqzone}, so
\begin{equation}\label{eq:gxqend}
                            m(B_D)\le\sqrt2\,e_* .
\end{equation}

\smallskip\noindent
\proofstep{Bounds between the endpoints}
Set
\[
   J_j=L_\theta VB_j,\qquad
   S_j=p_{\phi-\pi/2}(B_j),\qquad H_j^*=p_\phi(B_j)+S_j .
\]
For classes with the triangle relations the two triangles give
\begin{equation}\label{eq:gxqrel}
              [B_j]=[C_x(B_j)[-1]]+[J_j]+[B_{j+1}].
\end{equation}
Here $VB_j>\phi-2\pi/3$ by the twist bound. Thus
\[
   C_x(B_j)[-1]\in(\phi-\pi/2,\phi],\qquad
                  J_j\in(\phi-2\pi/3,\phi-\pi/3].
\]
The upper bound on the first term is \eqref{eq:gxqzone}, and the lower one uses the triangle with outside terms $VB_j[-1]$ and $B_j$. At distance $v$ below $\phi$ the projections defining $S_j,H_j^*$ have kernels $\sin v$ and $\cos v+\sin v$; both are $\ge0$ on the two displayed intervals, and
\[
   \cos v+\sin v\ge1\ \ (0\le v<\pi/2),\qquad \sin v\ge\sqrt3/2\ \ (\pi/3\le v<2\pi/3).
\]
Apply \eqref{eq:gpintegral} and additivity of the projections in \eqref{eq:gxqrel} to get
\[
                  m(B_j)\le H_j^*\le H_0^*,\qquad
                  \sum_{j<D}m(J_j)\le 2S_0/\sqrt3.
\]
At $\xi=\phi-\pi/2$ the projection on $B_0$ equals its rank. Along $P\to Q'\to B_0$ the first cone has mass $e_-$ and the second zero rank there, so
\[
            S_0\le w h_*+e_-,\qquad H_0^*\le(1+w)h_*+2e_- .
\]
Indeed $\sin v\le w$ on $P$ and $p_\phi(B_0)\le m(B_0)\le m(Q')$.

For the mass removed at the first projection: by \eqref{eq:gxqcone}, $Q'\in(\phi-\pi-w,\phi]$. On $L_\theta Q'$ the distance lies between $\pi/3$ and $\pi+w$, with cosine at most $1/2$. Thus
\[
   (1-w^2/2)h_*-e_-\le p_\phi(Q')
                     \le m(Q')-\tfrac12m(L_\theta Q').
\]
The first inequality uses the triangle of $P\to Q'$. Therefore
\begin{equation}\label{eq:gxqstart}
                      m(L_\theta Q')\le w^2 h_*+4e_- .
\end{equation}

\smallskip\noindent
\proofstep{The sum of differences}
Using $[VB_j]=[J_j]+[B_{j+1}]$, the first cut and the comparison from $P$, we have
\[
 [P]=(1-V)\sum_{j<D}[B_j]+[B_D]+\sum_{j<D}[J_j]
               +[L_\theta Q']-[\operatorname{cone}(P\to Q')] .
\]
Here $V$ acts on classes by twisting. Evaluate $z_*$, using \eqref{eq:gxqdiff} on the diagrams $B_j$ and the absolute bound on the last four terms. By \eqref{eq:gxqface}, \eqref{eq:gxqend} and \eqref{eq:gxqstart} we get
\begin{align*}
 z_*(P)\le{}& Dl\big((1+w)h_*+2e_-\big)\\
     &+A\big((w^2+2w/\sqrt3)h_*+(5+2/\sqrt3)e_-+\sqrt2\,e_*\big)\\
     &+P_*(D)\big[G(O)+G(P)+G(N)\big] .
\end{align*}
As $Dl<A$, $e_-\le e_*$, $1+1/3+2/\sqrt3<3$ and $7+2/\sqrt3+\sqrt2<10$, this is the required bound on one slice.

Apply Corollary~\ref{cor:gxqaverage} with weight $10A$ on each current arrow at the remaining positive corner and $P_*(D)$ times the weights of $G$ on each of the three faces. Lemma~\ref{lem:gxqpencil} preserves the equations on every slice. The cut triangles sum the corner masses and $z_*$-values exactly, so only the sum of the arrow errors acquires the factor $k(w)$. This gives \eqref{eq:gxqstep}.
\end{proof}

\subsection{A simultaneous numerical estimate at the positive corner}\label{sec:gxqiter}

\sectionopening{In this subsection, we iterate the one-direction estimate of Section~\ref{sec:gxqstep} with a common phase to bound the additive function at the all-positive corner.}

We prescribe the tolerances for the whole diagram; the error allowed in a direction must be fixed before the number of parameter values in that direction is known.

Use the hypotheses and constants of Sections~\ref{sec:gxqbox} and~\ref{sec:gxqpencil}. For $i=0,\ldots,s-1$ let $\mathcal E_i$ consist of the arrows fixing a single star at $i$ to either sign, with all later signs already positive and the earlier letters arbitrary. Thus $N_i=|\mathcal E_i|=2\cdot3^i$. Take a bound $M_0\ge0$ for the length at the positive corner, per grade in the box. For $\delta>0$ put
\[
             M=LM_0,\qquad u=\min\{1,\delta/(C_n(M+1))\}.
\]
Given a choice of the integers $D_i$ as in \eqref{eq:gxqpoly} define
\begin{equation}\label{eq:gxqweights}
 \begin{aligned}
   T(i)&=\prod_{j<i}D_j,\qquad
   w_i=\frac{u}{3s C^i T(i)},\qquad k_i=k(w_i),\\
   \omega_i&=10 C^i\prod_{j\le i}k_j\prod_{j<i}P_*(D_j) ,
 \end{aligned}
\end{equation}
where $T(s)$ is included. The weight $\omega_i$ uses only $D_j$ with $j<i$. For $k\in\mathbb N$ let $\bar\omega_i(k)$ denote the same expression with each earlier $D_j$ replaced by $1+k$. Define two functions before the sets $T_i^\pm$ are known,
\begin{equation}\label{eq:gxqtolerance}
   \eta(k)=\frac{u}{(1+5\pi)Ls\max_{i<s}N_i\bar\omega_i(k)},\qquad
                  W(k)=C_nM\max(1,k-1)^s .
\end{equation}
Here $\eta(k)>0$, and $1/\eta(k)$ is bounded by a polynomial in $k$ of degree at most $(s-1)(s+4)/2$, since the degrees coming from the two products in \eqref{eq:gxqweights} are at most $i(i+1)/2$ and $2i$.

\begin{theorem}\label{thm:gxqiter}
Let $\rho:\{0,\ldots,s\}\to\mathbb N$ and let $E$ be a diagram with the signs \eqref{eq:gxqsigned}. Suppose
\begin{equation}\label{eq:gxqcount}
                       R_j\le\rho(i)\qquad(0\le j<i\le s).
\end{equation}
In every grade $(F+l)h_{\mathscr Y}$, $0\le l\le r$, impose the following hypotheses.
\begin{enumerate}
\item Every vertex has null cohomology in negative degrees and finite length in degree zero, at most $M_0$ at $o$.
\item For $\alpha\in\mathcal E_i$ one has
\[
  \ell\ker H^0_{(F+l)h_{\mathscr Y}}(E(\alpha))
    +\ell\operatorname{coker}H^0_{(F+l)h_{\mathscr Y}}(E(\alpha))\le\eta(\rho(i)).
\]
\end{enumerate}
Then there is a single $t\in[2/5,3/5]$ for which the triangles of Proposition~\ref{prop:gxcutexist} give a finite diagram $K$ of lower objects with the given signs and with
\begin{equation}\label{eq:gxqresult}
            m(K_o)\le M,\qquad
            K_o\ \text{satisfying \eqref{eq:gxmarkedcut} with }
                                \delta,\ W(\rho(s)).
\end{equation}
The choice of $t$ works for all the additive invariants simultaneously.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{prop:gxcutexist} to form the diagram of $A_v$ at threshold $3$. Select $t$ for its arrows in the lists $\mathcal E_i$ by the first assertion of Corollary~\ref{cor:gxqaverage}, with weight $\omega_i$ for every arrow in $\mathcal E_i$. Take $K_v=L_tA_v$. Lemma~\ref{lem:gxqpencil} applies twice and proves the sign equations. By Proposition~\ref{prop:gxqbox}, $m(K_o)\le m(A_o)\le M$ and
\begin{equation}\label{eq:gxqsmall}
 \begin{aligned}
 \sum_{i<s}\omega_i\sum_{\alpha\in\mathcal E_i} d(K(\alpha))
     &\le(1+5\pi)L\sum_{i<s}N_i\omega_i\eta(\rho(i))\le u .
 \end{aligned}
\end{equation}
Indeed, for $j<i$ \eqref{eq:gxqcount} gives $D_j\le1+\rho(i)$, and $\omega_i$ is increasing in these $D_j$; hence $\omega_i\le\bar\omega_i(\rho(i))$, which gives the last inequality termwise.

Consider an additive invariant $z_*$ with the bounds on the left in \eqref{eq:gxmarkedcut}. Define $z_0=z_*$ and
\[
                z_{i+1}(J)=z_i(J)-z_i(V_iJ).
\]
They are additive, the twists being exact. By \eqref{eq:gxqcost} and commutation of twists,
\[
      |z_i(J)|\le C_n C^i a\,m(J),\qquad
      |z_s(J)|=|(\nabla z_*)(J)|\le C_n a'\,m(J).
\]
The first estimate follows by induction from $1+c=C$.

For every finite diagram $Y$ with the signs in directions $i,\ldots,s-1$ we claim
\[
                        z_i(Y_o)\le l_i m(Y_o)+G_i(Y).
\]
Start with $l_s=C_n a'$ and $G_s=0$ on diagrams consisting of one object. At $i$ apply Proposition~\ref{prop:gxqstep} with $A=C_n C^i a$, $l=l_{i+1}$, $G=G_{i+1}$, $w=w_i$. Here $w_i\le1/3$, and \eqref{eq:gxqdiff} is the induction hypothesis, valid on all diagrams, in particular on the upper diagrams in the proof of that proposition. Thus
\[
         l_i=3 C_n C^i a\,w_i+D_i l_{i+1},\qquad
         l_0=C_n\big(a u+a'T(s)\big).
\]
The last equality holds since $3C_nC^ia\,w_iT(i)=C_nau/s$.

For the error function a step in direction $i$ first contributes weight $10 C_n C^i a k_i$ on the two arrows with all later letters positive. Each earlier application in direction $j<i$ introduces a factor $k_j P_*(D_j)$ and sums over the three choices of the letter at $j$. A particular arrow with the earlier letters prescribed occurs once in this sum, since at each stage it belongs to exactly one of the three faces. Hence
\[
             G_0(Y)=C_n a\sum_{i<s}\omega_i
                                   \sum_{\alpha\in\mathcal E_i}d(Y(\alpha)).
\]
Applying this to $K$ for both $z_*$ and $-z_*$ and using \eqref{eq:gxqsmall} gives
\[
       |z_*(K_o)|\le C_n\big((a u+a'T(s))M+a u\big)
                       \le\delta a+W(\rho(s))a' .
\]
Here $D_i\le\max(1,\rho(s)-1)$ for $i<s$. The cut $K$ was made before the choice of the invariant, and the selections inside Proposition~\ref{prop:gxqstep} enter only the proof of an inequality valid on every finite diagram, so they impose no further condition on $K$.
\end{proof}

\subsubsection{Combination with the local criterion}

\sectionopening{Here we combine the corner estimate with the local vanishing criterion of Section~\ref{sec:gxcutpole} to obtain a sufficient condition for vanishing of the incidence pairing.}

\begin{corollary}\label{cor:gxqiter}
Retain the commuting module, roundness and numerical duality assumptions of Theorem~\ref{thm:gxdiscardvanish}. Suppose that the following choices are possible.
\begin{enumerate}
\item Fix the geometric data and twists, $v$ as in \eqref{eq:gxcutconstants}, and a finite bound $M_0$ independent of the Euclidean dimension, sets and vectors.
\item Given $\delta>0$ use \eqref{eq:gxqtolerance} and obtain a bound $\rho(s)$ still independent of those choices. For each such choice, realize each of the two uncut objects as the positive corner of a diagram as in Theorem~\ref{thm:gxqiter} with these bounds, including \eqref{eq:gxqcount} for the earlier counts.
\item For each positive object verify the three conditions of Theorem~\ref{thm:gxcutpole} for forms $\xi$ whose opens cover the required product over $f^{-1}Z_J$, with \eqref{eq:gxcutbudget} for the chosen $v$.
\end{enumerate}
Then $L_{w_P^{(2)}}$ and $L_\chi$ vanish on $\ker(1-T)^s$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:gxqiter} on the two diagrams. For $W_{\rm out}$ use $W(\rho(s))$, or the larger of the two constants if the data for the two diagrams differ. This gives the first requirement in Theorem~\ref{thm:gxdiscardvanish}. Each application yields a threshold in $[2/5,3/5]$, at which the third hypothesis gives local nullity by Theorem~\ref{thm:gxcutpole}; thus the second requirement holds for the same two triangles. Apply Theorem~\ref{thm:gxdiscardvanish}.
\end{proof}

The earlier counts in \eqref{eq:gxqcount} may be supplied successively. For example, if $|T_j^\pm|\le b_j$ for all $j$, one can use $\rho(i)=2\sum_{j<i} b_j$. The size $b_i$ can then be chosen after imposing the accuracy $\eta(\rho(i))$. This order uses a bound on the corner before any accuracy is imposed. In particular if the lengths in a construction are renormalized by a dimension-dependent factor, one needs the bound for the lengths after that renormalization.

Similarly a comparison with two error terms bounded by $c_1\epsilon_i$ and $c_2\epsilon_i$ on the same arrows suffices with $\epsilon_i=\eta(\rho(i))/(1+c_1+c_2)$. Existence of the diagrams with the indicated estimates and verification of the local conditions on the generated module require additional arguments.

\subsection{A graph in fixed projective dimension}\label{sec:gxgraph}

\sectionopening{In this subsection, we construct the graph used in Section~\ref{sec:gxspread} with a fixed number of projective coordinates as their degrees increase.}

Toward the three conditions of Section~\ref{sec:gxcutpole}, we construct the graph needed in Section~\ref{sec:gxspread}, with extra projective dimension and axes fixed while the degrees of the graph functions grow. The use of functions on the generic fibre together with the absolute Frobenius trivializations for this purpose follows the strategy of \textit{constantterm} \cite{GLN}.

Use $k=\overline{\mathbb F}_p$, $P=\mathcal P$, $a=\dim P$, $K=k(t_1,\ldots,t_s)$, $J=P_K$ the generic parameter fibre, and $A=A_{\rm inc}$ from Section~\ref{sec:gpresentation}. Thus $B_i=t_iB_0$ on $J$. We work near $Z_J$, using the scalar germs $\mathcal A_{\rm germ}$ of \eqref{eq:gxgerms}. By Section~\ref{sec:ginc} the incidence is integral, dominant over the parameters, and $J$ is geometrically integral.

In particular $K(J)=k(P)$ with this inclusion of $K$, and germs of a line on a neighbourhood of $Z_J$ are the rational sections regular there; in each degree they form a finite dimensional $K$-space by Theorem~\ref{thm:gscalar} for a line.

Use the pure polarization of Section~\ref{sec:gxcutpolar} with
\begin{equation}\label{eq:gxgraphpol}
      h_0=4M_H H,\quad
      \widehat h=H'_{\mathscr X}=f_G h_0+e_U,\quad
      h_{\mathscr X}=m\widehat h,\quad
      h_{\mathscr Y}=(h_{\mathscr X},1).
\end{equation}
Thus $c_H=4M_H$. Use $\mathbb P^a$ for the extra factor of the stage, with coordinates $U_0,\ldots,U_a$. Choose a $k$-basis $a_\lambda$ of $A_{h_0}$. Put $z_{\lambda j}^0=f^\#a_\lambda U_j$, of degree $\widehat h$. The first axes are $(z_{\lambda j}^0)^m$ and the product axes are $(z_{\lambda j}^0)^m y_\nu$, with $y_0,\ldots,y_q$ the right coordinates.

Thus $r+1=(\dim_k A_{h_0})(a+1)(q+1)$ before repetitions. These choices, the uniform regularity assumptions on the two factors and the list of twists in Section~\ref{sec:gxcutexist} determine a lower bound $v_0$ there, independently of the graph.

\subsubsection{Clearing and taking powers}

\sectionopening{Here we clear denominators in the scalar germs of Section~\ref{sec:gxwordgerm} and compare products of sections in degrees divisible by $4H$.}

In the following formulas products of subspaces denote spans of products. We distinguish $k$-spans and $K$-spans. For $b\ge0$ let
\[
                    \mathcal U_b=(\mathcal A_{\rm germ})_{4bH}.
\]
In this subsection $\mathcal U_b$ denotes a space of functions, with no phase convention. For finitely many $u_j\in\mathcal U_{M_H n_j}$ and any point $z\in Z_J$, there exist $\mu\ge1$ and $b_0\in A_{\mu h_0}$ nonzero at $z$ with
\begin{equation}\label{eq:gxgraphclear}
                 b_0 u_j\in A_{(\mu+n_j)h_0}\qquad\text{for every }j .
\end{equation}
These are identities of rational sections. Indeed, $J$ is obtained over $B_0\ne0$ by inverting all nonzero polynomials in the parameter ratios, so the local ring at $z$ is the local ring at its image in $P$. Choose an embedding coordinate $x$ of $H$ nonzero there. Each $u_j/x^{4M_H n_j}$ is a ratio of polynomials in the affine embedding coordinates with denominator nonzero there.

This also applies to expressions with coefficients in $K$, viewed as rational functions on $P$. Take the product $Q$ of the denominators and homogenize $Q$ and the resulting numerators with $x$, in degrees $4M_H\mu$ and $4M_H(\mu+n_j)$ respectively, with $\mu$ sufficiently large. This proves \eqref{eq:gxgraphclear}. Finitely many such choices cover $Z_J$.

Fix a covering form $t_\iota$ of Section~\ref{sec:gfrobframes} and put $d_\iota=t_\iota^4$. For every characteristic power $R=p^e$ and $b\ge0$,
\begin{equation}\label{eq:gxgraphpower}
                   d_\iota^R\mathcal U_{Rb}
                                   \subseteq\mathcal U_{b+1}^{\,R}
                   \quad\text{over }K.
\end{equation}
Indeed, apply \eqref{eq:gframeq} with the twist $4bH$, so its argument has degree $4RbH$ and each value of $\theta_{\beta,R}$ has degree $4bH+2H$. The formula is valid on the generic localization, since a fraction $u/c$ with Frobenius module structure is $(1/c)\cdot(c^{R-1}u)$. The coefficient $V_{\beta,R}$ of degree $2RH$ is a sum of products of $R$ sections in $A_{2H}$ by fullness in pure degrees.

Pairing each of these $R$ factors with a copy of a value of $\theta_{\beta,R}$ proves the inclusion; this uses the absolute basis with $R^a$ entries and takes no roots of coefficients in the imperfect field $K$.

\subsubsection{A fixed number of functions}

\sectionopening{Here we apply linear normalization to the section spaces of Section~\ref{sec:gpresentation} to obtain $a+1$ functions with no common zero on $Z_J$.}

Take an integer $L\ge2$ and put $\mathcal U=\mathcal U_{M_H L}$. The graph degree called $L$ in \eqref{eq:gxretractdeg} will now be $Lh_0$. Choose a finite dimensional $k$-subspace $V_0\subset\mathcal U$ containing a $K$-basis of $\mathcal U$ and the image of $A_{Lh_0}$. In particular $d_\iota^{M_H L}\in V_0$ for all $\iota$.

\begin{lemma}\label{lem:gxgraph}
One can choose $\zeta_0,\ldots,\zeta_a$ in $V_0$ with no common zero along $Z_J$ such that, writing $W_k$ for their $k$-span and $W_\zeta$ for their $K$-span, for some integer $e_0$ and all $e\ge e_0$, $n\ge0$ one has
\begin{equation}\label{eq:gxgraphfinite}
 \begin{aligned}
           V_0^{e+n}&=V_0^e W_k^n &&\text{over }k,\\
    \mathcal U^{e+n}&=\mathcal U^e W_\zeta^n &&\text{over }K .
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
In a rational trivialization consider the graded domain generated by $V_0 u$ in $k(P)[u]$ with $u$ indeterminate. Ratios of elements from $A_{Lh_0}$ generate $k(P)$ over $k$, by the embedding and its Veronese. One nonzero element of $V_0 u$ then gives the extra transcendental, so this domain has transcendence degree $a+1$ over $k$.

If the linear generators satisfy a nonzero homogeneous relation, change basis so that the last direction is a vector at which this polynomial is nonzero (possible as $k$ is infinite); then the pure power of the last generator has nonzero coefficient. After division the relation is monic and the ring is finite over the subalgebra generated by the other directions.

Iterate with those generators until they are independent. Finiteness preserves transcendence degree, so we obtain exactly $a+1$ functions $\zeta_j$ after dropping $u$. Take $e_0$ to bound the degrees of a finite homogeneous system of module generators over this polynomial algebra. In degree $e+n$ split off $n$ factors from each polynomial coefficient.

This proves the first equality of \eqref{eq:gxgraphfinite}; taking $K$-spans gives the second, with no independence over $K$ required.

At $z\in Z_J$ with $d_\iota(z)\ne0$, the element $d_\iota^{M_H L(e_0+1)}\in V_0^{e_0+1}=V_0^{e_0}W_k$ is nonzero at $z$, so $\zeta_j(z)\ne0$ for some $j$. The opens $\{d_\iota\ne0\}$ cover $Z_J$.
\end{proof}

Represent these functions on a common neighbourhood where they generate the line of degree $Lh_0$. Their graph gives \eqref{eq:gxspread} and
\begin{equation}\label{eq:gxgraphdeg}
                   \Delta e_U=Lh_0,\qquad
                   \Delta\widehat h=(L+1)h_0 .
\end{equation}
In particular \eqref{eq:gxgraphclear} gives finitely many systems
\begin{equation}\label{eq:gxgraphcross}
          b'\zeta_j=a'_j,\qquad b'\in A_{\mu' h_0},\quad
                               a'_j\in A_{(\mu'+L)h_0}
\end{equation}
with the $b'$ covering $Z_J$. The cross expressions $f^\#a'_i U_j-f^\#a'_j U_i$ vanish on substitution. On the open of $b'$ over the support some $a'_i$ is nonzero, so vanishing of all these expressions forces $[U_0:\cdots:U_a]=[f^\#a'_0:\cdots:f^\#a'_a]$, the graph point. The expressions act as zero on every reindexed germ module because the scalar relation holds before it is applied to a module; no cancellation on modules with torsion is needed.

\subsubsection{One denominator for arbitrarily high products}

\sectionopening{Here we choose a common denominator for products of arbitrary length in the graph construction of Section~\ref{sec:gxspread}.}

For each form $d=d_\iota$ there is a finite family of choices of $t\in A_{\tau h_0}$ with nonvanishing opens covering $Z_J\cap\{d\ne0\}$, such that for every $n\ge0$
\begin{equation}\label{eq:gxgraphboth}
 \begin{split}
    &\Pi_n(\zeta)=t\,d^{M_H L n},
                \qquad \Pi_n\in A_{\tau h_0}[U_0,\ldots,U_a]_n,\\
    &t\,\mathcal U^n\subseteq(K A_{\tau h_0}) W_\zeta^n .
 \end{split}
\end{equation}
In the second line $K A_{\tau h_0}$ denotes the $K$-span in scalar germs.

Indeed fix $e\ge e_0$ and clear a finite $k$-basis of $V_0^e$ by \eqref{eq:gxgraphclear}. For each resulting $b_0$ one has $b_0 V_0^e\subset A_{(\mu+Le)h_0}$. Set
\[
                     t=b_0 d^{M_H Le},\qquad \tau=\mu+Le .
\]
Expanding $d^{M_H L(e+n)}$ by the first equality of \eqref{eq:gxgraphfinite} and multiplying by $b_0$ gives $\Pi_n$, with coefficients over the original field. For the second assertion use $d^{M_H Le}\mathcal U^n\subset\mathcal U^{e+n}$ and the second equality in \eqref{eq:gxgraphfinite}, now with $b_0\mathcal U^e\subset K A_{(\mu+Le)h_0}$. Only the clearing of degree $e$ enters either denominator.

\subsection{A uniform product estimate for the graph}\label{sec:gxgraphslope}

\sectionopening{In this subsection, we bound the degrees needed to express products of scalar germs in the graded algebra of the graph of Section~\ref{sec:gxgraph}.}

Write
\begin{equation}\label{eq:gxgraphring}
         R_b=(K A_{b h_0})W_\zeta^b\quad(b\ge0),\qquad
                       R_b=0\quad(b<0).
\end{equation}
These are scalar germs, with $R_b$ in degree $b(L+1)h_0$. Use an external grading by $b$, so $R_\bullet$ is a standard graded $K$-algebra, generated by the evaluations of the $z_{\lambda j}^0$. Here $A_{b h_0}=A_{h_0}^b$ by the pure-degree calculation in Section~\ref{sec:gpresentation}. This $R_b$ is unrelated to the earlier cardinalities of root sets.

\subsubsection{Grouping the factors of an absolute basis}

\sectionopening{Here we group the factors of a power of $d$ to express products of bounded relative degree in the graph coordinates of Section~\ref{sec:gxgraph}.}

\begin{lemma}\label{lem:gxgraphpack}
Let $0<\delta_0<1$, $c\ge2/\delta_0$ an integer and $L\ge4pc/\delta_0$. For any $N\ge1$ and any integer $0\le B\le(1-\delta_0)M_H L N$, one has
\begin{equation}\label{eq:gxgraphpack}
       d^{M_H L N-B}\mathcal U_B\ \subseteq\
                                  \mathcal U^N,\qquad d=d_\iota .
\end{equation}
\end{lemma}
\begin{proof}
Take the least power $R$ of $p$ at least $cN$ and put
\[
                     h=\lceil R/N\rceil,\qquad
                     l=\lfloor M_H L/h\rfloor .
\]
Then $R<pcN$ and $R/h\ge N/(1+1/c)$. In particular
\[
 \begin{aligned}
      (l-1)R
        &\ge M_H L N(1-1/c)-2pcN\\
        &\ge(1-\delta_0)M_H L N\ge B .
 \end{aligned}
\]
Thus $l\ge1$. For $u\in\mathcal U_B$ apply \eqref{eq:gxgraphpower} with $b=l-1$ to $d^{(l-1)R-B}u$. This gives
\[
                       d^{lR-B}u\in\mathcal U_l^{\,R}.
\]
In each product on the right distribute the $R$ factors into $N$ groups of at most $h$ factors. A group of size $h'$ has degree $4lh'H$, and $d^{M_H L-lh'}$ times it lies in $\mathcal U$, where $M_HL-lh'\ge0$ as $lh\le M_H L$. The additional exponents sum to $NM_H L-lR$, proving \eqref{eq:gxgraphpack}.
\end{proof}

Fix $0<\epsilon\le1$, and choose
\begin{equation}\label{eq:gxgraphslope}
       \delta_0=\frac{\epsilon}{2(1+\epsilon)},\qquad
       c=\lceil2/\delta_0\rceil,\qquad L\ge4pc/\delta_0 .
\end{equation}
These choices precede the graph construction with this $L$. For a fixed $d_1\ge1$ and a choice $t,\tau$ in \eqref{eq:gxgraphboth} take an integer $n_0$ with
\begin{equation}\label{eq:gxgraphdegree}
                           n_0\ge\tau+d_1(L+1)+1 .
\end{equation}
For $b\ge0$, $j\ge1$ with $jn_0\ge\epsilon b$ put
\begin{equation}\label{eq:gxgraphAB}
 \begin{split}
    N&=b+jn_0-d_1,\\
    B'&=(b-d_1)(L+1)+n_0-\tau,\qquad A'=LN-B'.
 \end{split}
\end{equation}
Then $N>0$, $B'\ge0$, and
\begin{equation}\label{eq:gxgraphinc}
                 t\,d^{M_H A'}\mathcal U_{M_H B'}
                                   \subseteq(K A_{\tau h_0}) W_\zeta^N .
\end{equation}
Indeed $\epsilon((1-\delta_0)L-1)\ge1+\delta_0 L$, since $L\ge1/\delta_0$. Therefore
\[
   (1-\delta_0)L N-B'
    = (1-\delta_0)L jn_0-n_0+\tau
                         -(1+\delta_0 L)(b-d_1)\ge0 .
\]
In particular $A'\ge0$. Apply Lemma~\ref{lem:gxgraphpack} with $B=M_H B'$ and then the second assertion of \eqref{eq:gxgraphboth}. This proves \eqref{eq:gxgraphinc} for every sufficiently large $n_0$ with the same $L$, including when $n_0$ has to be a multiple of a previously chosen $m$.

\subsubsection{All powers of the left coordinates}

\sectionopening{Here we choose one regularity bound for all powers of the left coordinates of Section~\ref{sec:gxcutpolar} acting on the graph algebra.}

Let $z_1,\ldots,z_\nu$ denote the evaluations of the full list $z_{\lambda j}^0$ in $R_1$. There exists $\lambda_0\ge0$ such that for every $b\ge\lambda_0$ and $w\ge1$ the full complex
\begin{equation}\label{eq:gxgraphkoszul}
        R_b\longrightarrow \bigoplus_i R_{b+w}
            \longrightarrow\bigoplus_{i<j} R_{b+2w}
            \longrightarrow\cdots\longrightarrow R_{b+\nu w}
\end{equation}
with the alternating multiplications by $z_i^w$ is exact, including its initial term.

Indeed present the ring as a graded quotient of the polynomial ring $S=K[Z_1,\ldots,Z_\nu]$. On $S$ the assertion holds for $b\ge0$. The cochain complex on the variables to power $w$ is the tensor over $K$ of the single-variable complexes of multiplication by $Z_i^w$, with the indicated internal shifts. Each has cohomology only at the last position.

The remaining cokernel in the indicated degree is zero, since $b+\nu w>\nu(w-1)$ and each monomial in the quotient has exponents below $w$. Take the first $\nu+1$ free terms of a graded resolution of $R_\bullet$ by choosing finite homogeneous generators of successive kernels over the noetherian polynomial ring. Increase $\lambda_0$ to dominate all the degrees of their free generators.

For $b\ge\lambda_0$ each free term gives an exact complex by the polynomial case, and the cohomology sequences from the resolution move any group in \eqref{eq:gxgraphkoszul} up $\nu+1$ steps into a zero group. No regular sequence assumption on the evaluations is used.

In particular this applies to $w\in m\Z$, which computes all powers of the axes used here. The constant $\lambda_0$ is fixed after the graph and before $n_0$, independently of the coefficient objects.

\subsection{Compatible returns on an entire complex}\label{sec:gxgraphrow}

\sectionopening{In this subsection, we extend the factorizations of Section~\ref{sec:gxreturn} to maps of complexes before taking means or applying the second solution functor.}

Fix an original vertex $\alpha$ from Section~\ref{sec:gxspread} and work in the ordinary realization at $\alpha$, before taking means or applying the second solution functor. The individual factorizations of Theorem~\ref{thm:gxreturn} need not be natural in the sheaf; we show that two applications of the same scalar give maps commuting with all differentials of one finite complex.

\subsubsection{The first lift at the required degrees}

\sectionopening{Here we apply the first lift to the Koszul complex of Section~\ref{sec:gxuncut} and compare germs with sections in a fixed degree $d_*$.}

For $S$ good in the sense of Section~\ref{sec:gxuncut} write
\[
    \mathcal F_\alpha(S)=\mathcal E_{\mathbf a(\alpha),K}(S),\qquad
    G(S)=\mathcal M(\mathcal F_\alpha(S)),\qquad
    E_*(S)=H^0(J,\mathcal F_\alpha(S)(d_*)).
\]
Choose $H_1=mH$ as in Section~\ref{sec:gxfree} and $d_*=L_{\rm ret}H_1$ as in Theorem~\ref{thm:gxreturn}, with $m\ge\max(1,b_0)$ and $L_{\rm ret}\ge\max(1,D')$. Equations \eqref{eq:gxgen}, \eqref{eq:gxpositive} and \eqref{eq:gxdeep} imply \eqref{eq:gxfreecond} uniformly over the vertices and good spectators with the given bounds, independently of the dimensions of their section spaces.

Consider a complex of good spectators
\[
                     0\longrightarrow S'\longrightarrow S
                          \longrightarrow S''\longrightarrow0
\]
which is exact in the grades $0,\ldots,b_0$. Its first sheaf sequence is exact by Section~\ref{sec:gxfirst}. Indeed the complexes at those grades are exact over $k$ and hence split there. Tensoring with the fixed first factors preserves exactness. The simultaneous realization on the high lattice grades gives exactness there, using also the terminal zero for surjectivity.

On each embedding chart every numerator can be moved to these high grades, proving sheaf exactness. This persists on $J$ by \eqref{eq:gxgen}. Since $H^1(J,\mathcal F_\alpha(S')(d_*))=0$ by \eqref{eq:gxpositive}, $E_*$ gives a short exact sequence. For $G$ we use only left exactness in each degree, obtained by taking the filtered colimit of sections over neighbourhoods.

Take $S=N$ from \eqref{eq:gxuncut}, and for $v'\ge0$, $w\ge1$ let
\[
         C^i=N(v'+iw)^{\binom{q+1}{i}},\qquad 0\le i\le q+1,
\]
be the terms of \eqref{eq:gxuncutrow} with the alternating multiplications $\partial_i$ by $y_\nu^w$. Write $I^i$ for the graded image of $\partial_{i-1}$, with $I^0=I^{q+2}=0$. The triples
\begin{equation}\label{eq:gxgraphtriple}
           I^i\xrightarrow{a_i}C^i\xrightarrow{b_i}I^{i+1},
                         \qquad \partial_i=a_{i+1}b_i
\end{equation}
satisfy the preceding assumptions. Indeed the sheaf complex contracts where any $y_\nu$ is invertible. In every nonnegative further degree the terms have zero positive cohomology and agree with their sections. Starting with the zero image, the short sequences on sheaves give the same two assertions for each subsequent graded image and surjectivity onto its sections.

In the last step the cokernel is zero. There is no assertion of exactness of all negative graded components. In particular $E_*(C^\bullet)$ is exact including both ends, and $G(a_i):G(I^i)\xrightarrow{\sim}\ker G(b_i)$.

\subsubsection{The return on the complex}

\sectionopening{Here we modify the individual splittings of Section~\ref{sec:gxreturn} to make them commute with the differentials.}

Fix $c\in A_\gamma$ from the common list in Theorem~\ref{thm:gxreturn}. Put $\mathfrak A=\mathcal A_{\rm germ}$. For $S$ as above the theorem gives a graded map
\begin{equation}\label{eq:gxgraphret}
          \lambda_S:G(S)\longrightarrow
             \mathfrak A(\gamma-d_*)\otimes_K E_*(S),\qquad
                     \operatorname{ev}\lambda_S=c1 .
\end{equation}
The evaluation in grade $b$ multiplies scalar germs of degree $b+\gamma-d_*$ by the sections in degree $d_*$. The map is $\mathfrak A$-linear since the sheaf map is linear on each neighbourhood; in particular it may be used with scalar functions on the graph. Each value is given by a finite sum of tensors by the direct sum assertion in \eqref{eq:gxgermreturn}.

\begin{lemma}\label{lem:gxgraphrow}
There are $\mathfrak A$-linear maps of graded modules
\begin{equation}\label{eq:gxgraphlambda}
   \Lambda_i:G(C^i)\longrightarrow
              \mathfrak A(2\gamma-d_*)\otimes_K E_*(C^i)
\end{equation}
such that
\[
        \operatorname{ev}\Lambda_i=c^2 1,\qquad
               (1\otimes E_*(\partial_i))\Lambda_i
                             =\Lambda_{i+1} G(\partial_i) .
\]
\end{lemma}
\begin{proof}
Suppress $G$ on the arrows, and indicate by a subscript $*$ their maps on $E_*$. For $I^i$ take the returns $\lambda_i$ in \eqref{eq:gxgraphret}. Choose $K$-linear sections $l_i$ of $b_{i,*}$ by lifting bases. Define maps of degree $\gamma$ on the germ modules by
\[
                 s_i=\operatorname{ev}(1\otimes l_i)\lambda_{i+1},
                \qquad a_i r_i=c1-s_i b_i .
\]
Indeed $s_i$ takes $G(I^{i+1})$ to $G(C^i)$ with $b_i s_i=c1$. The expression defining $r_i$ then lies in $\ker b_i$, and injectivity of $a_i$ gives a unique $r_i$ to $G(I^i)$. It is $\mathfrak A$-linear, and $r_i a_i=c1$ by the same injectivity. These constructions also apply at the zero endpoints.

Put
\[
        \Lambda_i=(1\otimes a_{i,*})\lambda_i r_i
                        +c(1\otimes l_i)\lambda_{i+1} b_i .
\]
Evaluation gives $c a_i r_i+c s_i b_i=c^2 1$. Composing on the left with $1\otimes\partial_{i,*}$ gives
$c(1\otimes a_{i+1,*})\lambda_{i+1}b_i$ by $b_{i,*}a_{i,*}=0$ and $b_{i,*}l_i=1$. Composing $\Lambda_{i+1}$ with $\partial_i$ gives the same result by $r_{i+1}a_{i+1}=c1$ and $b_{i+1}a_{i+1}=0$.
\end{proof}

The $l_i$ may depend on $\alpha,v',w$ and need not respect the ordered roots or the coefficient algebra. In the proof below we use these maps before the exact changes of coefficients and use left coordinates whose evaluations belong to $\mathfrak A$. We will transport the vanishing of a map on cohomology computed by finite diagrams.

\subsection{The generated part and the covering forms}\label{sec:gxgraphpieces}

\sectionopening{In this subsection, we construct a submodule generated in one degree on the graph of Section~\ref{sec:gxgraph} and choose forms covering its support.}

Use $B=A_{\mathscr X}$ of \eqref{eq:gxordered}, $a_f=2H$ and $A_f=f_Ga_f$. With the graph of Section~\ref{sec:gxgraph} set
\begin{equation}\label{eq:gxgraphZ}
     Z(S)=(\operatorname{Sp}_\alpha G(S))(-A_f),\qquad
     Z_*(S)=Z(S)_{D_0h_{\mathscr X}},\qquad d_1=mD_0 .
\end{equation}
The index $D_0\ge1$ is fixed below. The original degree at the generating piece is $d_1(L+1)h_0-a_f$, the shift of the auxiliary object $V$ in \eqref{eq:gxcutV}.

\subsubsection{Finite images}

\sectionopening{Here we prove finiteness of the homogeneous pieces of the ordered ring in Section~\ref{sec:gxmarkedstage} and describe the images generating the submodule.}

One has $\dim_kB_g<\infty$ for every degree $g$, signed degrees included. Indeed write a degree as
\[
               f_G\beta+\sum_i n_i e_i+t_U e_U,\qquad
                              \min_i n_i=0 ,
\]
using the relation $\sum_i e_i=f_GT$. If $t_U<0$ the piece vanishes. Otherwise the monomials before taking the quotient have extra degree $t_U$, pair degrees $n_i+j$ for a common $j\ge0$, and old coefficient in $A_{\beta-jT}$. Each old piece has $\dim_kA_\omega<\infty$: multiplication by a nonzero form of degree $uH-\omega$, $u\gg0$, gives $A_\omega\hookrightarrow A_{uH}$, and $\dim_kA_{uH}<\infty$.

Only finitely many $j$ occur, by generation and integrality: if $0\ne x\in A_{\beta-jT}$, the products of $x$ with the monomials of degree $j$ in $B_0,\ldots,B_s$ are linearly independent in $A_\beta$ (dominance over the parameter projective space and integrality), so $\binom{j+s}{s}\le\dim_k A_\beta$, and $s\ge1$. The assertion follows by counting the monomials at each $j$ and passing to the quotient.

Consequently each piece of $BZ_*(S)$ is an image of a finite direct sum of copies of $Z_*(S)$; explicitly, in the degrees used for the pole estimate,
\begin{equation}\label{eq:gxgraphpieces}
   (BZ_*(S))_{b\widehat h}
        =R_{b-d_1}Z_*(S)
        =\sum_{|\mathbf l|=b-d_1}(z^0)^{\mathbf l} Z_*(S) .
\end{equation}
Here $\mathbf l$ runs over nonnegative exponents of the degree-$\widehat h$ coordinates. For $b<d_1$ all three terms vanish. Otherwise a homogeneous monomial in $B$ contributing to the left side has exactly $b-d_1$ extra variables and pair degrees all equal to $j$, as above. Under \eqref{eq:gxspread} the pairs contribute $B_0^j$ times a scalar in the ordered entries $\xi_i$.

This scalar acts on the generator piece through its original coefficient action, the product of the old coefficient with $B_0^j$ lies in $A_{(b-d_1)h_0}$, and every extra variable contributes a $\zeta_i$; this proves $\subseteq$ in the first equality. Conversely $R_{b-d_1}$ is spanned over $K$ by the evaluations of the monomials on the right, the $K$-scalars are absorbed into $Z_*(S)$, and these monomials are multiplications in $B$.

These images are computed before the changes of coefficients. In the grading of \eqref{eq:gxcutgenerated} the generated piece at $(g,l)$, $l\ge0$, is exactly
\begin{equation}\label{eq:gxgraphimage}
                     B_{g-D_0h_{\mathscr X}} V_{D_0h_{\mathscr X},l}.
\end{equation}
Indeed a right multiplication from a lower slice lands in the stated generating piece in slice $l$ and commutes with $B$, giving $\subseteq$; the generators in slice $l$ give $\supseteq$. Hence we may compute \eqref{eq:gxgraphimage} using finite images of the analogous maps on \eqref{eq:gxgraphZ} with $S=N(l)$, followed by the mean \eqref{eq:gxmean}, the exact $\mathcal U$ of \eqref{eq:gxrootboth} and the last exact changes and realization.

All arrows here lie in the original coefficient category and the generating lists are finite, so the images, their inclusions and the resulting quotient pieces commute with those changes; no preservation of arbitrary unions is needed.

\subsubsection{Forms nonzero over the support}

\sectionopening{Here we combine the graph coordinates of Section~\ref{sec:gxgraph} with old sections to obtain a finite family of forms nonvanishing on a cover of the support.}

Take $D_0$ so large that
\[
                       d_1(L+1)h_0-a_f-d_*
\]
has a generating list of old forms (Section~\ref{sec:gpresentation}). Fix a point over $Z_J$. Choose members of the following finite lists nonzero at its image,
\begin{itemize}
\item $d=d_\iota$ of degree $4H$ and $t$ of degree $\tau h_0$ from \eqref{eq:gxgraphboth},
\item $c$ of degree $\gamma$ from \eqref{eq:gxgraphret} and $p_0$ from the generating list just chosen.
\end{itemize}
Write
\begin{equation}\label{eq:gxgraphc}
      c'=p_0c^2,\qquad
               \gamma'=d_1(L+1)h_0-a_f-d_*+2\gamma .
\end{equation}
Then $\deg c'=\gamma'$ and $p_0E_*(S)\subseteq Z_*(S)$.

Put $n_0=mn$ with $n\ge1$ sufficiently large for \eqref{eq:gxgraphdegree} throughout the lists. Also impose
\begin{equation}\label{eq:gxgraphthreshold}
                      n_0-d_1\ge\lambda_0,\qquad n_0\ge d_1 .
\end{equation}
On the graph take an old form $v_0'\in A_{(n_0-2\tau)h_0-\gamma'}$ with $d\mid v_0'$ and $v_0'\ne0$ at the chosen point: $d$ times a member of a generating list in the remaining degree, which exists for all $n_0\gg0$ simultaneously since the previous choices are finite. Using $\Pi_{n_0}$ of \eqref{eq:gxgraphboth} with its coefficients pulled back, define
\begin{equation}\label{eq:gxgraphsig}
        \sigma=f^\#(c'tv_0')\Pi_{n_0},\qquad
        \operatorname{ev}\sigma=c't^2v_0' d^{M_H L n_0}.
\end{equation}
Here $\operatorname{ev}$ substitutes the graph coordinates into a stage form. Every old coefficient of $\sigma$ has degree $n_0 h_0$ and extra degree $n_0$, so $\deg\sigma=n h_{\mathscr X}$; by the second formula in \eqref{eq:gxgraphsig}, $\sigma\ne0$ at the chosen point of the graph.

For a point outside the graph choose a system in \eqref{eq:gxgraphcross} with $b'\ne0$ at the base point; some cross expression from that system is nonzero at the given point. Multiply it by a monomial of degree $n_0-1$ in the $U_j$ nonzero there and a pulled old form of degree $(n_0-\mu'-L)h_0$ divisible by $dc$ and nonzero there (a generating list in the remaining degree, after a common increase of the lower bound on $n_0$). The resulting $\sigma$ has degree $n h_{\mathscr X}$, and even after removal of the specified factor $f^\#d$ it acts by zero on the reindexed germs by the graph relation.

Thus for each $n\gg0$ we have a finite list of forms $\sigma$, each with a specified factorization
\begin{equation}\label{eq:gxgraphfactor}
                           \sigma=f^\#d\,w,
\end{equation}
whose opens cover $f^{-1}Z_J$. Each form is a polynomial of degree $n_0$ in the $z_{\lambda j}^0$, since each pure old coefficient is a sum of products of $n_0$ elements of $A_{h_0}$. Thus, taking powers of the individual coordinates, it lies in the radical of the ideal of the first axes in the presented ring itself. Likewise $\sigma y_\nu^n$ lies in the radical of the product axes, since these include $(z_{\lambda j}^0)^m y_\nu$ for every $\lambda,j$.

\subsubsection{Entry in the two degrees}

\sectionopening{Here we apply the product estimate of Section~\ref{sec:gxgraphslope} to put the required multiples in the generated submodule for both shifts $0$ and $2a_f$.}

For an on-graph choice \eqref{eq:gxgraphsig}, take
\[
               (\eta,d')=(0,1)\qquad\text{or}\qquad
               (\eta,d')=(2a_f,d).
\]
If $b\ge0$, $j\ge1$ and $jn_0\ge\epsilon b$, put $N'=b+jn_0-d_1$. For every scalar germ $u'$ of degree $\gamma'+(b-d_1)(L+1)h_0+\eta$ we have
\begin{equation}\label{eq:gxgraphscalar}
                   \frac{(\operatorname{ev}\sigma)^j}{c'd'}u'
                                                \ \in R_{N'} .
\end{equation}
Here and below indicated removals of factors are performed on the explicit expressions of the forms. Indeed $t(v_0'/d')u'\in\mathcal U_{M_H B'}$ with $B'$ of \eqref{eq:gxgraphAB}, since its degree is
\[
         \big(\tau+n_0-2\tau+(b-d_1)(L+1)\big)h_0=B'h_0.
\]
With $A'$ from the same formula the left side of \eqref{eq:gxgraphscalar} equals
\[
       (c't^2v_0')^{j-1}d^{M_H(b-d_1+n_0-\tau)}
                    \left[t\, d^{M_H A'}\,t(v_0'/d')u'\right].
\]
The power of $d$ outside the brackets is nonnegative by \eqref{eq:gxgraphdegree}, the bracket lies in $(K A_{\tau h_0})W_\zeta^{N'}$ by \eqref{eq:gxgraphinc}, and the old multiplier outside has degree $(N'-\tau)h_0$; this proves \eqref{eq:gxgraphscalar}.

\begin{proposition}\label{prop:gxgraphentry}
For each choice of \eqref{eq:gxgraphfactor} and all $b\ge0$, $j\ge1$ with $jn_0\ge\epsilon b$,
\begin{align}
         \sigma^j Z(S)_{b\widehat h}
                &\subseteq(BZ_*(S))_{(b+jn_0)\widehat h},\notag\\
         \sigma^{j-1}w Z(S)_{b\widehat h+2A_f}
                &\subseteq(BZ_*(S))_{(b+jn_0)\widehat h}.
                                                  \label{eq:gxgraphentry}
\end{align}
The same assertions hold with $Z(S)$ replaced by $V_{\bullet,l}$ and the generated part by $(P_0)_{\bullet,l}$ for $l\ge0$.
\end{proposition}
\begin{proof}
For $u\in Z(S)_{b\widehat h+f_G\eta}$, the scalar entries of $c\lambda_S(u)$ in \eqref{eq:gxgraphret} have degree
\[
                  b(L+1)h_0-a_f+\eta+2\gamma-d_*
                           =\gamma'+(b-d_1)(L+1)h_0+\eta .
\]
Apply \eqref{eq:gxgraphscalar} to them, multiply each resulting coefficient by $p_0$ times the corresponding returning section in $E_*(S)$ and sum; by the degree of $p_0$ the sums lie in $R_{N'}Z_*(S)$. Before the scalar multiplier the evaluated return is $p_0c^2u=c'u$, so after the specified removal of factors the result is $\sigma^j u$, resp.\ $\sigma^{j-1}w u$.

The scalar identity used is
\[
    c'((\operatorname{ev}\sigma)^j/(c'd'))=(\operatorname{ev}\sigma)^j/d',
\]
applied to $u$; no cancellation of $c'$ on a module occurs. By \eqref{eq:gxgraphpieces} this proves both inclusions. For an off-graph choice both maps are zero.

For $S=N(l)$ the composites with the quotient by the finite images in \eqref{eq:gxgraphpieces} vanish in the faithful original realization, so the corresponding coefficient arrows are zero, also after the exact changes computing \eqref{eq:gxgraphimage}; this gives the assertion about $V$.
\end{proof}

\subsection{Local comparison for the positive object}\label{sec:gxgraphproduct}

\sectionopening{In this subsection, we verify the three multiplication conditions of Section~\ref{sec:gxcutpole} for the positive object using the submodule generated on the graph.}

The inclusions \eqref{eq:gxgraphentry} give the first and third conditions of Section~\ref{sec:gxcutpole}. The middle one needs a uniform bound for multiplication on positive cohomology; we prove vanishing on the whole product by factoring one map of double complexes.

\subsubsection{A finite calculation before the change of coefficients}

\sectionopening{Here we use the compatible maps of Section~\ref{sec:gxgraphrow} to factor multiplication on a finite double complex before changing coefficients.}

Fix $b\ge0$, $v'\ge0$ and arbitrary powers $u,w'\ge1$. On the left use the coordinates $z_{\lambda j}^0$ of degree $\widehat h$ to power $u$. On the right take $C^\bullet$ of \eqref{eq:gxgraphtriple} with start $v'$ and power $w'$. For a left subset of size $l$ and right cochain index $i$ the entry of the augmented double complex of generated pieces at the vertex $\alpha$ is
\[
               (BZ_*(C^i))_{b'\widehat h},\qquad b'=b+lu .
\]
The right multiplicity is included in $C^i$. The differentials use alternating multiplication on the left and the spectator arrows on the right, the latter with the sign for totalization. Delete the empty subset terms in each direction and place singleton terms in degree zero in that direction, with the signs for the new indexing.

For an on-graph choice of \eqref{eq:gxgraphfactor} we have a factorization on each term
\begin{equation}\label{eq:gxgraphdouble}
 \begin{split}
      (BZ_*(C^i))_{b'\widehat h}
         &\xrightarrow{\quad ((\operatorname{ev}\sigma)/c')\Lambda_i\quad}
              R_{b'+n_0-d_1}\otimes_K E_*(C^i)\\
         &\xrightarrow{\qquad p_0\operatorname{ev}\qquad}
                          (BZ_*(C^i))_{(b'+n_0)\widehat h}.
 \end{split}
\end{equation}
For the first arrow it suffices by \eqref{eq:gxgraphpieces} and $\mathfrak A$-linearity to treat $Z_*(C^i)$ at $b'=d_1$. The entries of $\Lambda_i$ there have degree
\[
                         d_1(L+1)h_0-a_f+2\gamma-d_*=\gamma'.
\]
Apply \eqref{eq:gxgraphscalar} at $b=d_1$, $j=1$, $\eta=0$, which is allowed by \eqref{eq:gxgraphthreshold} and $\epsilon\le1$. This gives $R_{n_0}$, and multiplication by $R_{b'-d_1}$ gives the indicated range for $b'\ge d_1$; for $b'<d_1$ the source is zero. No slope inequality involving $lu$ is needed. For the second arrow use $p_0 E_*(C^i)\subset Z_*(C^i)$ and \eqref{eq:gxgraphpieces}. The composite is multiplication by $\sigma$ since $\operatorname{ev}\Lambda_i=c^2 1$ and $c'=p_0c^2$.

Both arrows commute with the left differential by scalar linearity (the chosen axes evaluate in $\mathfrak A$) and with the right differential by Lemma~\ref{lem:gxgraphrow} and naturality of evaluation. Hence \eqref{eq:gxgraphdouble} is still a factorization of maps of total complexes after deleting the two empty subset positions. The middle complex after deletion is the tensor product over $K$ of
\begin{itemize}
\item the complex \eqref{eq:gxgraphkoszul} at $b+n_0-d_1$ with power $u$, after removal of its first term,
\item the complex $E_*(C^\bullet)$ after removal of its first term.
\end{itemize}
Both have zero positive cohomology by \eqref{eq:gxgraphthreshold} and Section~\ref{sec:gxgraphrow}, hence so does their tensor product: over $K$ each complex is the sum of its cohomology and contractible two-term pieces (choose complements to the boundaries in the cycles and to the cycles), and these pieces stay contractible in the tensor product, with the usual total signs, in arbitrary dimension.

Hence $\sigma$ induces $0$ on $H^i$ of the deleted total complex for every $i>0$; for an off-graph choice $\sigma$ is already zero on the terms. Factoring the map of the whole complex avoids an extension problem in passing from a filtration to cohomology.

\subsubsection{Cohomology of the actual generated module}

\sectionopening{Here we pass to the covering complexes to control higher cohomology of the generated submodule of Section~\ref{sec:gxgraphpieces} in the final coefficient category.}

\begin{proposition}\label{prop:gxgraphcoh}
Let $r_X+1$ be the number of first axes as in Section~\ref{sec:gxmarkedstage}. In the final module realization, for $b,v'\ge0$,
\begin{align}
     H^i_{(b\widehat h,v')}(P_0)&=0
                                         &&(i>r_X+q),\notag\\
     H^i_{(b\widehat h,v')}(P_0)
          &\xrightarrow{\ \sigma\ }
             H^i_{((b+n_0)\widehat h,v')}(P_0)
                          \quad\text{is zero} &&(i>0).
                                         \label{eq:gxgraphcoh}
\end{align}
\end{proposition}
\begin{proof}
Before applying the exact functors, the terms in the source and target complexes just considered are finite images as in Section~\ref{sec:gxgraphpieces}. Their differentials and the multiplications by $\sigma$ are coefficient arrows. Thus the map induced by $\sigma$ on each positive cohomology object is a coefficient arrow, and it is zero by faithfulness of the original exact realization and \eqref{eq:gxgraphdouble}; the $K$-linear sections $l_i$ need not be coefficient arrows.

The exact functors and finite sums of \eqref{eq:gxgraphimage} preserve the cohomology of these finite complexes and the zero maps on it. Section~\ref{sec:gxuncut} identifies the scalar and spectator actions, so the resulting complexes are the finite deleted complexes for $P_0$ itself. In particular the right differentials are induced by multiplication on $N$ using the same changes at all terms. This uses the exact comparison $\mathcal U$ of the second Frobenius construction, not right exactness of the solution kernel.

Now let $u\in m\mathbb Z_{\ge1}$ and $w'\in\mathbb Z_{\ge1}$ vary. At a left subset the transition $u\mapsto u+m$ multiplies by the product of the corresponding first axes, and at a right subset $w'\mapsto w'+1$ multiplies by the product of its right coordinates. The direct limit has the graded localizations at all nonempty rectangular intersections, with the alternating restrictions.

These limits are taken in the final module realization. Filtered colimits preserve cohomology, since each finite system of equations giving a cycle or boundary holds at a common later index, and the multiplications by $\sigma$ commute with the transitions; so they are zero on positive cohomology in the limit.

The rectangular total complex computes the cohomology on the cover by product axes. For a direct comparison adjoin the covering direction for the product axes. After localization at a nonempty left and a nonempty right subset, some product axis is invertible, so the augmented product direction contracts by inserting that index. On an intersection of product charts some left and some right coordinate are invertible, so the two separate augmented directions contract in turn.

These contractions respect the grading by the interpretation as restriction maps. The finite filtrations of the comparison complex give the claimed identification. Since the rectangular complex after deletion is supported in degrees $0,\ldots,r_X+q$, this proves both assertions. The bound $r_X+q$ is fixed by the covers; no dimension estimate on a scheme-theoretic support after the change of coefficients is needed.
\end{proof}

\subsubsection{One choice of parameters for the cut}

\sectionopening{Here we choose the graph and translation parameters so that the local criterion of Section~\ref{sec:gxcutpole} holds for every $2/5\le t\le3/5$.}

\begin{theorem}\label{thm:gxgraphvanish}
Use the positive object $E$ of Section~\ref{sec:gxuncut} with the first lift, means and changes of coefficients there and with the pure axes \eqref{eq:gxgraphpol}. Assume the hypotheses of that construction, including the common bounds for the good spectators and the algebra regularity required in Section~\ref{sec:gxcutexist}. One can fix the graph, $D_0$ and $v$ uniformly for those bounds, before choosing the independent arc entries and the individual means.

For every $t\in[2/5,3/5]$ in Proposition~\ref{prop:gxcutexist} the resulting $D$ is locally null over a family of stage opens covering $f^{-1}Z_J$.
\end{theorem}
\begin{proof}
Order of choices: set
\[
           g=r_X+q,\qquad
           0<\epsilon\le \frac{1}{4(\varrho+1)(g+2)}
\]
with $\varrho$ from \eqref{eq:gxcutconstants}. Both $r_X$ and the number of product axes are fixed before the graph. Take $L$ by \eqref{eq:gxgraphslope} and construct the graph of Section~\ref{sec:gxgraph}. Choose the common $d_*$ and return lists, $D_0$ and $\lambda_0$ as above. Fix $n$ large enough for the finite lists, \eqref{eq:gxgraphdegree}, \eqref{eq:gxgraphthreshold} and the required lower bound on $v$ with
\[
              n_0=mn,\qquad v=(g+1)n,\qquad j=1
                        \quad\text{in \eqref{eq:gxcutbudget}} .
\]
This gives $J_*=n$ and $L_*=v$. For $F\le b\le F+r$ one has
\[
          \epsilon mb\le\epsilon m\varrho(v+1)
               \le \epsilon m\varrho(g+2)n\le n_0 .
\]
Thus the first power is allowed in Proposition~\ref{prop:gxgraphentry} at the raw degree $mb$.

For each $\sigma=f^\#d_\iota\,w$ of \eqref{eq:gxgraphfactor} and each right coordinate $y_\nu$ set
\[
               \xi=\sigma y_\nu^n,\qquad
                  T=w y_\nu^n P_\iota,\qquad R=R_\iota
\]
as in \eqref{eq:gxcutT}. In particular $R(n)T=\xi 1_E$. We verify the conditions of Theorem~\ref{thm:gxcutpole}.

\begin{enumerate}
\item On $E_{b h_{\mathscr Y}}$ in the far box, $P_\iota$ gives values in $V$ at first degree $mb\widehat h+2A_f$ and second degree $b$. The second inclusion of \eqref{eq:gxgraphentry} with exponent one, followed by multiplication by $y_\nu^n$, puts the image in $(P_0)_{(b+n)h_{\mathscr Y}}$.
\item The required vanishing above $g$ and all the positive-degree zero maps of \eqref{eq:gxcutsteps} follow from Proposition~\ref{prop:gxgraphcoh}, since all source grades on the two rays are nonnegative and each of the latter maps is $y_\nu^n\circ\sigma$. The finiteness at $H^0$ on $V$ was proved after \eqref{eq:gxcutV}.
\item For each $b\ge0$ choose an exponent $j'\ge1$ with $j'n_0\ge\epsilon mb$. The first inclusion of \eqref{eq:gxgraphentry} at $mb$ with exponent $j'$ shows that $\xi^{j'}$ kills $(V/P_0)_{b h_{\mathscr Y}}$, since the right multiplication preserves the generated part. This suffices by the third condition of Section~\ref{sec:gxcutpole}.
\end{enumerate}
Therefore $D$ is locally null over each such product open. For each stage form the right opens cover the second factor, and the stage opens cover $f^{-1}Z_J$ by \eqref{eq:gxgraphfactor}. None of these choices uses the threshold $t$ or the dimensions of the individual sections in \eqref{eq:gxgraphret}.
\end{proof}

In particular, under these construction hypotheses one may omit the third assumption of Corollary~\ref{cor:gxqiter} when using the graph, polarization and line parameters just specified. The finite bounds needed for the two diagrams may be chosen in common (union of the fixed twist lists, maximum of their thresholds). The sign diagrams still have to contain these particular positive objects with the prescribed accuracy. The argument proving local nullity uses no estimates on the other vertices.

\section{Simultaneous comparison of the operators}

\subsection{The data for a simultaneous matching}\label{sec:gxmnetwork}

\sectionopening{In this subsection, we specify the finite data needed to construct the diagrams of Section~\ref{sec:gxqiter} from a presentation of the commuting module.}

We construct the diagrams for Theorem~\ref{thm:gxqiter} from a finite presentation of the spectator. The method of matching disjoint means on an ordered array and replacing comparisons at one grade by graded modules on edges is due to \textit{constantterm} \cite{GLN}. The presentation may have many summands; neither the required grid size nor the coefficient at the last difference in \eqref{eq:gxmarkedcut} may grow with their number.

\subsubsection{Fixed data and the spectator presentation}

\sectionopening{Here we fix the geometric data of Section~\ref{sec:gxgraphproduct} and state the uniform conditions on the presentation in the second variable.}

Use the fixed incidence and ordered stage of Sections~\ref{sec:gxordered} and~\ref{sec:gxgraph}, and the hypotheses of the first and second lifts, including one coefficient category over $F_*$ as in Section~\ref{apd:common} for each first realization. Use the cell hypothesis \eqref{apd:cells} for the colour action and the wide-flag hypothesis of Section~\ref{apd:arrows}.

We write $\mathscr K=k((u))$ for the common scalar field of the coefficient categories. Index the pairs from $0$ to $s-1$ as in Section~\ref{sec:gxqpencil}, so $X_0$ acts by $B_0$ and $X_i$ for $i>0$ by the identity with the indicated change of degree. Use the good spectators of Section~\ref{sec:gxuncut} and the nonnegatively graded common algebras $\mathfrak L,\mathfrak R$ there. Fix the first grade bound $b_0$.

Let $\mathcal S\subset G_{\mathscr X}$ be a nonempty finite list of first degrees, and $j_0\ge0$ an integer. Set
\[
                     B_*=b_0+j_0,\qquad
               s_b(S)=\sum_{i=0}^b \dim_k S_i .
\]
In Theorem~\ref{thm:gxqiter} we will take $(F+l)h_{\mathscr X}\in\mathcal S$ ($0\le l\le r$) and $j_0=F+r$; for now $\mathcal S$ and $j_0$ are arbitrary.

Let $N$ have the two commuting left actions of Section~\ref{sec:gxmarkedeta}, with the same action of the central coordinates. Write $R_b:N(j)\to N(j+d)$, a map of spectators, for the second action of $b\in\mathfrak R_d$. Take a scale parameter $\kappa>0$ and use $t=\kappa^{-1}$ for the first lift. The other spectators below carry the first action.

All spectators in the following presentation are good, and all its arrows are homogeneous maps of the indicated graded left $\mathfrak L$-modules.

Fix integers $l_0\ge0$, $m_*\ge1$ and a size bound $s_*\ge0$. The presentation uses a nonempty finite index set $\Sigma$ with $|\Sigma|=D_\Sigma$ and permutations $\pi_\lambda$ of $\Sigma$ ($1\le\lambda\le l_0$); these indices are independent of the geometric sheets used to distinguish the compact restrictions. We require:
\begin{enumerate}
\item There is a complex $L'\to P'\xrightarrow{\pi}N$, short exact including the two ends in grades $0,\ldots,B_*$. There are arrows $a_\sigma:P'\to U_\sigma$ and $k_{\lambda,\sigma}:U_{\pi_\lambda\sigma}\to V_\sigma$ such that $(a_\sigma)_\sigma$ identifies $P'$ in those grades with the solutions of
\begin{equation}\label{eq:gxmnetwork}
               \sum_{\lambda=1}^{l_0} k_{\lambda,\sigma}
                                   u_{\pi_\lambda\sigma}=0
                                \qquad(\sigma\in\Sigma)
\end{equation}
in $\bigoplus_\sigma U_\sigma$. In every grade, $u_\sigma=a_\sigma$ solves \eqref{eq:gxmnetwork} and $L'\to P'\to N$ is zero.
\item For $j\ge0$, $1\le\mu\le m_*$ there are arrows
\[
        q_{j\mu\sigma}:N(j)\to J_\sigma,\qquad
        h_{j\mu\sigma}:U_\sigma(j)\to J_\sigma,\qquad
      q_{j\mu\sigma}\pi(j)=h_{j\mu\sigma}a_\sigma(j).
\]
For each $j$, $(q_{j\mu\sigma})_{\mu,\sigma}$ is injective in grades $0\le a'\le B_*-j$.
\item For each $\sigma$ a unital algebra representation
$\varrho_\sigma:\mathfrak R\to\operatorname{Mat}_{m_*}(k)$ has $\varrho_\sigma(y_0)=1$ and
\begin{equation}\label{eq:gxmsecond}
              q_{j+d,\mu,\sigma} R_b
                    =\sum_{\nu=1}^{m_*}
                       \varrho_\sigma(b)_{\mu\nu}q_{j,\nu,\sigma}
                   \qquad (b\in\mathfrak R_d,\ d\ge0,\ j\ge0).
\end{equation}
This is a relation of arrows in every grade.
\item The sizes satisfy
\begin{equation}\label{eq:gxmsize}
 \begin{aligned}
          \kappa^{-1}s_{B_*}(N)&\le s_*,\\
          \kappa^{-1}\dim_k S_b&\le s_*/D_\Sigma
              &&(S=U_\sigma,V_\sigma,J_\sigma,\ 0\le b\le B_*).
 \end{aligned}
\end{equation}
\end{enumerate}
Since $b_0+j\le B_*$, \eqref{eq:gxmsize} gives, for $0\le j\le j_0$,
\[
 \kappa^{-1}s_{b_0}(N(j))\le s_*,\qquad
 \kappa^{-1}s_{b_0}(S(j))\le (b_0+1)s_*/D_\Sigma
\]
for $S=U_\sigma,V_\sigma,J_\sigma$. No such estimate on $P'$ or $L'$ is used.

\subsubsection{The finite data to be matched}

\sectionopening{Here we use the degree retraction of Section~\ref{sec:gxspread} to determine which graded pieces and point restrictions must be compared simultaneously.}

Let $A_f=f_G(2H)$ as in Section~\ref{sec:gxrootframe}. Write $c_\nu\in A_{\gamma_\nu}$ for the return list in \eqref{eq:gxgermonto}. Use the degree retraction $\Delta$ in \eqref{eq:gxretractdeg} with \eqref{eq:gxgraphdeg}. Define
\begin{equation}\label{eq:gxmgrades}
 \begin{split}
     \mathcal S'&=(\mathcal S+A_f)\cup(\mathcal S+3A_f),\qquad
              D_0'=\Delta\mathcal S',\\
     D_1'&=\{0\}\cup D_0'\cup\bigcup_\nu(D_0'+\gamma_\nu)
                \cup\bigcup_{\nu,\nu'}(D_0'+\gamma_\nu+\gamma_{\nu'}).
 \end{split}
\end{equation}
Both shifts are required by \eqref{eq:gxrootdef}; the sums of return degrees serve to compare local lifts before gluing.

Fix a closed point $z\in Z_J$. Choose $N_*$ high enough in \eqref{eq:gxonejet} to detect the germ at all degrees in $D_1'$ for every good spectator. Let $Q_*$ be the coherent quotient of $\OO_P$ by the $N_*$th power of the ideal of the closure of $z$, using a sheet on that closure. It is an allowed piece (the closure is irreducible and lies in a component of $Z_P$), and localization to $J$ gives the point restriction with local algebra
\[
                     R_z=\OO_{J,z}/\mathfrak m_z^{N_*}.
\]
Use $G(S)_d$ as in Section~\ref{sec:gxgraphrow}, suppressing the original vertex $\alpha$. Write $P_z(S)_d=\mathcal N_{Q_*}(\mathcal F_\alpha(S))_d$ for the compact restriction. Thus the restriction $j_*:G(S)_d\to P_z(S)_d$ is monic in the listed degrees. On the point entries we have the projections $K_A$ with
\begin{equation}\label{eq:gxmpoint}
        r(K_A\mid P_z(S)_d)\le
                       C(Q_*,d)\kappa^{-1}s_{b_0}(S)\mu(A)
\end{equation}
by \eqref{eq:gxfiniteall}. Here $r$ on arrows is the rank of \eqref{apd:rank}. A return $c_\star$ from the list nonzero at $z$ acts invertibly, with its shift, on the point entries: its local coefficient in trivializations is a unit of $R_z$, and a faithful exact realization reflects vanishing of the kernel and cokernel. Its inverse commutes with the colour projections since the multiplication does.

For each required $S,d$ take the finite system of \eqref{eq:gxpatchdef} with $j_*$ as the only prescribed map. Write its data as
\begin{equation}\label{eq:gxmpatch}
 \begin{gathered}
       d^0:U^0\to V^0,\qquad d^0=\sum_{\gamma\in\Delta_0}d^0_\gamma,
             \qquad d^0_\gamma K_A=K_{\gamma A}d^0_\gamma,\\
       q^0:\ker d^0\twoheadrightarrow G(S)_d,\qquad
       r^0:U^0\to P_z(S)_d,\qquad
            r^0|_{\ker d^0}=j_*q^0,\qquad r^0K_A=K_A r^0 .
 \end{gathered}
\end{equation}
We use this for $d\in\bigcup_\nu(D_0'+\gamma_\nu)$; by \eqref{eq:gxpatchcost} the two objects together have rank $\le C^0(d)\kappa^{-1}s_{b_0}(S)\mu(A)$. The constants and the finite set of moves $\Delta_0$ can be fixed on the finite lists of degrees before the grid or the individual spectators are chosen. Neither \eqref{eq:gxmpoint} nor \eqref{eq:gxmpatch} calls for a colour projection directly on $G(S)_d$.

For $0\le j\le j_0$, taking germs in any one old degree preserves the kernel description \eqref{eq:gxmnetwork} twisted by $j$ and the joint injectivity of the $q_{j\mu\sigma}$: apply the initial left exactness of Section~\ref{sec:gxjets} to the two complexes in question in grades $0,\ldots,b_0$ after twisting. For the map $\pi(j)$, \eqref{eq:gxgermonto} gives
\begin{equation}\label{eq:gxmlift}
       c_\nu G(N(j))_d\subseteq
                \operatorname{im}G(\pi(j))_{d+\gamma_\nu}
                                \qquad\text{for every }\nu .
\end{equation}
All of these assertions concern finite diagrams in the first realization.

\subsubsection{The estimate to be proved}

\sectionopening{Here we formulate the bounds on lengths and on kernels and cokernels required by the mass estimate of Section~\ref{sec:gxqbox} (Lemma~\ref{ed:positive-mean-bound}).}

Let $h_f$ be the number of covering forms in Section~\ref{sec:gxrootframe}, and put
\begin{equation}\label{eq:gxmM}
               M_0=1+h_f s_*\max_{g\in\mathcal S}
                                    C(Q_*,\Delta(g+A_f)).
\end{equation}
\begin{lemma}\label{ed:positive-mean-bound}
For every positive mean and every $(g,j)\in\mathcal S\times\{0,\ldots,j_0\}$, the degree-zero cohomology of the second object in degree $(g,j)$ has length $\le M_0$. This bound is independent of $\Sigma$, $\kappa$, the arcs and the disjoint events in the marked construction.
\end{lemma}
\begin{proof}
On any positive mean the second object at $g+A_f$ and right index $j\le j_0$ is detected by $P_z(N(j))$ in degree $\Delta(g+A_f)$. Take $A=\Omega$ in \eqref{eq:gxmpoint}, apply \eqref{eq:gxmsize} and use that the weights of a mean sum to one. The bound on the resulting second object in grade $g$ follows from \eqref{eq:gxrootlen}. These are the raw entries, identified with the cohomology of degree zero by \eqref{eq:gxcutraw}.
\end{proof}

We shall prove: given any $\eta:\mathbb N\to\mathbb R_{>0}$, one can fix $\rho$ as in \eqref{eq:gxqcount} and a finite grid width using only the data fixed before \eqref{eq:gxmM} and $\eta$. For each presentation meeting the hypotheses, one can then choose the sign sets and make a diagram of graded product modules as in \eqref{eq:gxqsigned}.

Its positive corner is the actual \eqref{eq:gxuncut} on one mean of the independent array \eqref{eq:gxgrid}. In each grade $(g,j)\in\mathcal S\times\{0,\ldots,j_0\}$ the following conditions will hold.
\begin{enumerate}
\item The cohomology is null in negative degrees and the raw entries give the sections in degree zero, with finite lengths there and bound $M_0$ at the positive corner.
\item Each step of $\mathcal E_i$ has sum of kernel and cokernel lengths on these sections at most $\eta(\rho(i))$.
\end{enumerate}
The order of choices is: $l_0,m_*,s_*$ (which may depend on the fixed interval $B_*$) and \eqref{eq:gxmM}; then $\eta$, $\rho$ and the grid width; finally the individual $\Sigma$, permutations, modules, scale, dimension, marks and means, which may vary as the presentation hypotheses allow.

\subsection{A finite list of fractions at the chosen point}\label{sec:gxmcurve}

\sectionopening{In this subsection, we construct finitely many fractions for the comparisons of Section~\ref{sec:gxmnetwork} by allowing one ordered root to vary at a time.}

We need maps between point entries of different grades that see just one varying root. Their number must be fixed before choosing the size of the independent array. We first work with formal ordered roots.

\subsubsection{The algebra at the thickened point}

\sectionopening{Here we extend the parameter field of Section~\ref{sec:gxordered} by the ordered roots and describe the graded algebra at the thickened point.}

Put
\[
     F'=k(Z_0,\ldots,Z_{s-1}),\qquad F_i=k(Z_j:j\ne i)
\]
with the $Z_j$ independent. Embed $K$ in $F'$ by $t_\nu\mapsto$ the $\nu$th elementary symmetric function. This is an embedding: $F'$ is algebraic over the field generated by these $s$ functions (the $Z_j$ are the roots of the monic polynomial they define), so they have transcendence degree $s$. Thus $Z_j\mapsto\xi_{j,\alpha_j}$ with $\xi_{j,\alpha_j}$ of \eqref{eq:gxgrid} gives an embedding $F'\hookrightarrow\mathscr K$ extending the arc embedding at $\alpha$.

Use the finite algebra and graded ring
\[
            R'=R_z\otimes_K F',\qquad
                   \mathcal Q=R'[G_{\mathscr X}].
\]
Here $\mathcal Q$ is a group algebra with one monomial of each degree. For finiteness of $R_z$ over $K$: the residue field at the closed point is a finitely generated $K$-algebra. Select a maximal algebraically independent subset of those generators and clear denominators in the monic equations for the others over its rational function field; after inverting one nonzero polynomial the residue field is integral over the localized polynomial ring. A domain over which a field is integral is a field (apply a monic equation to the inverse of each nonzero element), whereas a polynomial ring in $\ge1$ variables over the infinite field $K$ localized at one polynomial is not (choose a linear factor not dividing that polynomial). So the subset is empty and the residue extension is finite. Each quotient $\mathfrak m_z^i/\mathfrak m_z^{i+1}$, $i<N_*$, is finite dimensional over it by noetherianity. We allow nilpotents in $R'$.

Choose local trivializations at $z$ of the old basis lines, using products and inverses for all old degrees. We get a homogeneous map
\begin{equation}\label{eq:gxmchart}
             B=A_{\mathscr X}\longrightarrow\mathcal Q .
\end{equation}
For an old section use its coefficient in the trivialization modulo $\mathfrak m_z^{N_*}$. Send $X_0\mapsto B_0$, $X_j\mapsto1$ ($j\ne0$), $Y_j\mapsto Z_jX_j$ and $U_l\mapsto\zeta_l$, restoring each full stage degree by the corresponding group monomial. The coefficient equations are satisfied since $B_\nu=t_\nu B_0$ on $J$, also on its thickened point. The old homogeneous ideal presenting the point restriction acts by zero under \eqref{eq:gxmchart}.

At a given $\alpha$ write
\[
             T_\alpha(S)=\operatorname{Sp}_\alpha P_z(S).
\]
It carries an action of $\mathcal Q$ via the specialization $F'\to\mathscr K$: in the ordinary realization the compact sections are the module on the finite local scheme at $z$ in these trivializations, and its scalar $K$-action is that of the vertex, giving the tensor relation for $R'$. The maps exist in the coefficient category and preserve colours.

Explicitly, ratios of old homogeneous sections with denominator nonzero at $z$ act by multiplication and inversion of isomorphisms. They give every element of $R_z$ by using an old embedding chart and its local ring, as in \eqref{eq:gxgraphclear}. For each basis line take as trivialization the ratio of a section of a high translate and a section of the translating ample degree both nonzero at $z$.

These exist by Section~\ref{sec:gpresentation}; with the identifications of grades differing by $\ker\Delta$ in \eqref{eq:gxspread} they give all group monomial maps. The actions commute with the colour projections by the same-sheet property and preserve the maps of spectators. The construction uses the field action on the given point module, with no tensor extension of that module. Any mean of these modules inherits the actions by applying the mean to their arrows.

\subsubsection{Two homogeneous elements}

\sectionopening{Here we choose two linear combinations of the coordinates of Section~\ref{sec:gxcutpolar} that are units at the thickened point and generate all sufficiently high translates.}

Let $\mathcal D_i$ be the image of $F_i\otimes_k B$ in $\mathcal Q$; only the roots $Z_j$, $j\ne i$, are adjoined as scalars. In $\mathcal D_i$,
\begin{equation}\label{eq:gxmcomplete}
  Y_j=Z_j X_j\ (j\ne i),\qquad
     \prod_j X_j=f^\#B_0,\qquad
      Y_i\prod_{j\ne i}X_j=f^\#B_1-
                        \left(\sum_{j\ne i} Z_j\right)f^\#B_0 .
\end{equation}
Thus any selection of one entry from every pair can be replaced by an $F_i$-linear combination of old forms (also for $s=1$).

\begin{lemma}\label{lem:gxmpair}
For each $i$ one can choose $a_1,a_2\in B_{\widehat h}$, $k$-linear combinations of the $z_{\lambda j}^0$, with the following properties.
\begin{enumerate}
\item Their images are units in $\mathcal Q$ and, for every $d\in G_{\mathscr X}$,
\begin{equation}\label{eq:gxmpair}
 (\mathcal D_i)_{d+(n+1)\widehat h}
       =a_1(\mathcal D_i)_{d+n\widehat h}
                     +a_2(\mathcal D_i)_{d+n\widehat h}
                         \qquad(n\gg_d0).
\end{equation}
For $n\gg_d0$ some element of $B_{n\widehat h-d}$ maps to a unit of $\mathcal Q$.
\item In $B$, $a_1,a_2\in\sqrt I$ for $I=(X_j,Y_j)$ (every $j$) and for every homogeneous ideal $I$ given by a stage covering list.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $E$ be the standard graded $F_i$-algebra generated inside $\mathcal Q$ by the images of $z_{\lambda j}^0$, using multiples of $\widehat h$. By the finiteness of the graded pieces of $B$ in Section~\ref{sec:gxgraphpieces}, $\dim_{F_i}(\mathcal D_i)_d<\infty$ for all $d$. Normalize a degree $d=f_G\beta+\sum_j b_j e_j+t_U e_U$ with $\min_j b_j=0$.

A monomial contributing in degree $d+n\widehat h$ has pair counts $b_j+l$ for some $l\ge0$. Use \eqref{eq:gxmcomplete} to remove $l$ complete selections. What remain are products of pair monomials of the fixed counts $b_j$, old coefficients of degree $\beta+n h_0$ and monomials of extra degree $t_U+n$; they lie in and span the given piece.

For $n\gg0$, $A_{\beta+(n+1)h_0}=A_{h_0}A_{\beta+nh_0}$. Indeed, by the proof of high generation in Section~\ref{sec:gpresentation}, a generating list in one degree $\beta+n'h_0$, multiplied by pure-degree sections (spanned by products in $A_{h_0}$), gives all sufficiently high translates.

The extra variables likewise generate the piece at $n+1$ from that at $n$ for $t_U+n\ge0$. Hence $\bigoplus_{n\ge0}(\mathcal D_i)_{d+n\widehat h}$ is a finite graded $E$-module. Applying the description to $-d$, take the remaining pair entries to be powers of $X_j$, an old form nonvanishing at $z$ and a power of a graph coordinate nonvanishing there. This proves the assertion about a unit of degree $n\widehat h-d$.

Modulo each maximal ideal of $R'$, the image of $E$ lies in a polynomial ring in one grading monomial over a finite extension of $F_i(Z_i)$. Its transcendence degree over $F_i$ is at most two, so any three linear generators satisfy a nonzero homogeneous relation there. The Chinese remainder surjection for each finite set of maximal ideals bounds their number by $\dim_{F'}R'$.

Let $J$ be the intersection of the maximal ideals of $R'$. Finite dimensionality gives $J^n=JJ^n$ for some $n\ge1$. Writing generators of $J^n$ as a column $v=Av$ with entries of $A$ in $J$ gives $\det(1-A)v=0$, and $\det(1-A)\in1+J$ is a unit, so $J^n=0$. The $n$th power of the product of the residue field relations is therefore a nonzero homogeneous polynomial vanishing on the chosen generators in $E$.

By linear normalization over the infinite field $F_i$ as in Lemma~\ref{lem:gxgraph}, $E$ is finite over the algebra generated by at most two linear forms. Allowing repetition, we get $E_N=a_1E_{N-1}+a_2E_{N-1}$ for some $N\ge1$. A nonzero maximal minor certifies this equality. After removing the grading monomial, each unit condition is the nonvanishing of the determinant of multiplication on $R'$ over $F'$.

Each determinant polynomial is nonzero since some $z_{\lambda j}^0$ evaluates to a unit. Their product with the minor is nonzero over $F'$ and hence, by induction on the number of variables, nonzero at some point over the infinite subfield $k$. Choose $a_1,a_2$ accordingly. Standard grading propagates the spanning equality to all higher degrees. Applying it to the coefficients of homogeneous generators of each finite translated module gives \eqref{eq:gxmpair}.

Finally work in the original ring $B$. On inverting a $z_{\lambda j}^0$ the chart calculation in Section~\ref{sec:gxcutpolar} gives the full graded chart and every pair generates the unit ideal. A homogeneous covering list also generates the unit ideal there: on the affine chart the map from the sum of the inversely twisted lines to the structure sheaf defined by the list is surjective on stalks, hence on sections, and these sections belong to the full localized ring. Thus a power of every $z_{\lambda j}^0$ lies in each indicated ideal, so their $k$-linear combinations lie in its radical.
\end{proof}

\subsubsection{Intersections of two spaces of fractions}

\sectionopening{Here we prove finite dimensionality of the intersections of the two localized spaces needed for the degree comparisons of Section~\ref{sec:gxmnetwork}.}

For a fixed direction $i$ put $A_d'=(\mathcal D_i[a_1^{-1}])_d$, $B_d'=(\mathcal D_i[a_2^{-1}])_d$, $C_d'=(\mathcal D_i[(a_1a_2)^{-1}])_d$, subspaces of $\mathcal Q$ since $a_1,a_2$ are units there. Put
\begin{equation}\label{eq:gxmchartspaces}
        H_d=A_d'\cap B_d',\qquad L_d=C_d'/(A_d'+B_d').
\end{equation}
Then $\dim_{F_i}H_d,\dim_{F_i}L_d<\infty$ and $L_{d+n\widehat h}=0$ for $n\gg0$. Indeed, take $N\ge0$ from which \eqref{eq:gxmpair} holds, set $V=a_1^{-N}(\mathcal D_i)_{d+N\widehat h}$ and $u'=a_2/a_1$. Then
\[
 a_1^{-N-l}(\mathcal D_i)_{d+(N+l)\widehat h}=\sum_{j=0}^l (u')^j V\qquad(l\ge0),
\]
so
\[
 A_d'=\sum_{j\ge0}(u')^j V,\qquad
 B_d'=\sum_{j\le-N}(u')^j V,\qquad
 C_d'=\sum_{j\in\Z}(u')^j V .
\]
For the third identity divide by $(a_1a_2)^t$ with $2t\ge N$, obtaining exponents $-t,\ldots,t-N$. Hence $L_d$ is spanned by the images of the $(u')^jV$ with $-N<j<0$, and $\dim_{F_i}L_d\le\max(0,N-1)\dim_{F_i}V$. For high translates take $N=0$ to obtain vanishing.

Choose $r_0\ge1$ with
\[
         V\cap\sum_{j<0}(u')^j V\subseteq\sum_{-r_0\le j<0}(u')^j V .
\]
($r_0$ exists since $\dim_{F_i}V<\infty$.) For $x\in H_d$ write $x=\sum_{j=0}^l(u')^jv_j$ with $v_j\in V$. If $l>0$, then $x\in B_d'$ gives
\[
 v_l=(u')^{-l}\bigl(x-\textstyle\sum_{j<l}(u')^jv_j\bigr)\in V\cap\sum_{j<0}(u')^jV .
\]
Substitution from the right lowers the largest exponent without introducing powers below $-r_0$. Iteration gives $H_d\subseteq\sum_{j=-r_0}^0(u')^jV$, proving finiteness.

For the finite list $\mathcal S'$ of \eqref{eq:gxmgrades}, take $e_*=n\widehat h$ so large that, for all $d\in\mathcal S'$, $L_{e_*-d}=0$ and some element of $B_{e_*-d}$ maps to a unit of $\mathcal Q$; its image lies in $H_{e_*-d}$. Choose a finite spanning list $(v_{i,d,t})_{1\le t\le L_*}$ of $H_{e_*-d}$ with $v_{i,d,1}$ this image and $L_*\ge1$ independent of $i,d$ (repeat entries). Put
\begin{equation}\label{eq:gxmfraction}
          f_{i,d,t}=a_1^{-n}v_{i,d,t}
                   \quad (d\in\mathcal S',\ 1\le t\le L_*).
\end{equation}
The pair of forms and $e_*$ may depend on $i$; $L_*$ counts maps, independently of the phase translations of Section~\ref{sec:gxcutpole}. Each $f_{i,d,t}$ has degree $-d$, mapping grade $d$ to grade $0$ on the point modules, and $f_{i,d,1}$ is invertible. The lists depend only on the fixed algebra, the point and its order, the graph and the finite choice of grades.

\subsection{A graded module for each edge}\label{sec:gxmedge}

\sectionopening{In this subsection, we use the fractions of Section~\ref{sec:gxmcurve} to extend a comparison in degree zero to a graded module mapping to both endpoints of an edge.}

Fix a direction $i$ and two means $T^+,T^-$ of the point modules $T_\alpha(S)$ in one coefficient category over $\mathscr K$, with their graded $\mathcal Q$-actions as above. Suppose given a comparison
\begin{equation}\label{eq:gxmlink}
                          \phi:T^+_0\longrightarrow T^-_0
\end{equation}
which preserves all colour projections and intertwines the actions of $F_i$ (the specialized scalar actions from the two means, which may differ on $T^+_0$ and $T^-_0$). Intertwining in direction $i$ is not assumed, so $\phi$ is not yet a map of graded modules to which the second solution construction can be applied.

\begin{proposition}\label{prop:gxmedge}
There is a graded $B$-module $W_\phi$ in this category with two graded projections to $T^+,T^-$. It is saturated for the stage covering lists, killed by the pulled point ideal, and coloured in every grade, with the scalar actions and the two projections preserving colours. It has the following additional properties.
\begin{enumerate}
\item For every $d\in\mathcal S'$ the two projections identify $(W_\phi)_d$ with the subobject of pairs $(x,y)\in T^+_d\oplus T^-_d$ satisfying
\begin{equation}\label{eq:gxmedgetest}
                  \phi(f_{i,d,t}x)=f_{i,d,t}y
                         \qquad(1\le t\le L_*).
\end{equation}
\item For $j\ne i$, the map $X_j$ is invertible with shift on $W_\phi$. Every polynomial over $\mathscr K$ in $X_j^{-1}Y_j$ that vanishes on both endpoint modules vanishes on $W_\phi$.
\end{enumerate}
\end{proposition}
\begin{proof}
\proofstep{The missing grades}
Use the notation of \eqref{eq:gxmchartspaces} and \eqref{eq:gxmfraction}. Put $v_*=a_1^{-n}$, of degree $-e_*$. For $r'\in C'_{e_*-d}$ let
\[
        \lambda_d(r')(x,y)=
                   \phi\big((v_*r')x\big)-(v_*r')y .
\]
Both products use the endpoint actions and have degree $0$, and by the intertwining hypothesis $\lambda_d(r')$ is $F_i$-linear in $r'$ for the target action.

Describe a map from any coefficient object $D$ into $(W_\phi)_d$ by the following data,
\begin{equation}\label{eq:gxmedge}
 \begin{split}
      &p:D\longrightarrow T^+_d\oplus T^-_d,\qquad
       L:C'_{e_*-d}\longrightarrow\Hom(D,T^-_0)
                               \quad\text{$F_i$-linear},\\
      &L(r')=\lambda_d(r')p\quad(r'\in A'_{e_*-d}),\qquad
                           L(r')=0\quad(r'\in B'_{e_*-d}).
 \end{split}
\end{equation}
This rule is represented in the coefficient category: the prescriptions agree on $H_{e_*-d}$ if and only if $\lambda_d(r')p=0$ for $r'$ in a basis of $H_{e_*-d}$, a finite kernel condition on $p$; under it $L$ is determined on $A'_{e_*-d}+B'_{e_*-d}$, and its values on representatives of a basis of $L_{e_*-d}$ are arbitrary in $\Hom(D,T^-_0)$.

Thus, naturally in $D$, $(W_\phi)_d$ is the direct sum of the kernel of that condition and $\dim_{F_i}L_{e_*-d}<\infty$ copies of $T^-_0$. For $d\in\mathcal S'$ we have $L_{e_*-d}=0$, so these are precisely \eqref{eq:gxmedgetest}; the extra copies in other grades are needed for saturation.

The defining arrows preserve colours. Give the kernel the restricted projections and the extra copies the projections of $T^-_0$. In the description \eqref{eq:gxmedge} this acts on $p$ by the endpoint projections and on every $L(r')$ by the target projection, since the prescriptions commute with those actions. Each grade has a finite colour density bound by \eqref{eq:gxmpoint}, restriction and finite sums. The constants here can depend on the individual grade and the module.

\smallskip\noindent
\proofstep{Graded action}
For $b\in B_\lambda$ use
\begin{equation}\label{eq:gxmedgeact}
                       b(p,L)=\big(bp,\ r'\mapsto L(br')\big).
\end{equation}
Here $r'\in C'_{e_*-d-\lambda}$. Multiplication by $b$ preserves both localized subspaces, and $\lambda_{d+\lambda}(r')b=\lambda_d(br')$ by multiplication on the endpoints; this proves both prescriptions without moving $b$ through $\phi$. The formula is natural on maps from $D$, so defines an arrow, and addition, multiplication and the unit law hold by evaluation.

A scalar of $k$ acts by that scalar on both components, since $k\subset F_i$ and its specialized action on $T^-_0$ is the original one. The maps preserve colours and the projections to the endpoints are graded. The pulled point ideal maps to zero in $\mathcal Q$ and acts by zero on the endpoints, so it kills $W_\phi$.

\smallskip\noindent
\proofstep{Saturation}
Work on maps from any $D$. Multiplication by $a_1$ is injective on these data, since it is invertible on the endpoints and maps the corresponding spaces $C'$ bijectively onto one another. If $a_2w_1=a_1w_2$ for two maps $w_j=(p_j,L_j)$ in degree $d+\widehat h$, define
\[
              p=a_1^{-1}p_1=a_2^{-1}p_2,\qquad
              L(r')=L_1(r'/a_1)=L_2(r'/a_2).
\]
The last two expressions agree by evaluating $a_2w_1=a_1w_2$ at $r'/(a_1a_2)$. The formula with $L_1$ verifies the prescription on $A'$ (division by $a_1$ stays in that localization), the one with $L_2$ that on $B'$. Hence there is a unique $w$ with $a_1w=w_1$ and $a_2w=w_2$.

Consequently, for integers $u,v\ge1$,
\[
              a_1^u\mid a_2^v x\ \Longrightarrow\ a_1^u\mid x .
\]
First iterate the preceding assertion to decrease $v$ when $u=1$. For higher $u$, write $x=a_1x'$ by the case $u=1$, cancel $a_1$ and use induction on $u$. Take any homogeneous stage covering list $(b_\lambda)_\lambda$. By Lemma~\ref{lem:gxmpair} we can write
\[
                      a_1^u=\sum_\lambda d_\lambda b_\lambda,\qquad
                      a_2^v=\sum_\lambda d'_\lambda b_\lambda
\]
with homogeneous coefficients of the complementary degrees. For a compatible tuple $(x_\lambda)_\lambda$ in \eqref{eq:gxspreadsat} one has
\[
             a_2^v\sum_\lambda d_\lambda x_\lambda
                      =a_1^u\sum_\lambda d'_\lambda x_\lambda .
\]
By the divisibility just proved, $\sum_\lambda d_\lambda x_\lambda=a_1^u x$ for some $x$. Multiplying by $b_\lambda$ and using compatibility gives $a_1^u b_\lambda x=a_1^u x_\lambda$, hence $b_\lambda x=x_\lambda$; injectivity gives uniqueness. Evaluating on maps from every object proves \eqref{eq:gxspreadsat}.

\smallskip\noindent
\proofstep{Other ratios}
Formula \eqref{eq:gxmedgeact} works for every homogeneous element common to the two single-form localizations, since multiplication by such an element preserves both spaces in the prescriptions. For $j\ne i$ and $l=1,2$, $a_l^m\in(X_j,Y_j)$ for some $m\ge1$. As $Y_j=Z_jX_j$ with $Z_j\in F_i$ in $\mathcal D_i$, dividing such a relation by $a_l^m$ gives $X_j^{-1}\in\mathcal D_i[a_l^{-1}]$ for $l=1,2$.

Thus $X_j^{-1}Y_j$ acts as $Z_j$ on $p$ (endpoint actions) and as postcomposition with $Z_j$ on each $L(r')$ ($F_i$-linearity), so the asserted polynomial identity holds on $W_\phi$. 
\end{proof}

In particular $W_\phi$ is a coloured module on the point patch with exactly the hypotheses of Section~\ref{sec:gxword}. Saturation here was proved for whole-stage covering lists. For a list covering only the pulled patch one can adjoin generators of its pulled ideal and use zero additional entries, since the ideal kills the module. All these finite kernel identities persist on applying an exact functor.

\subsection{One finite diagram of coloured objects}\label{sec:gxmfinite}

\sectionopening{In this subsection, we present the simultaneous comparisons of Section~\ref{sec:gxmnetwork} by a single finite diagram of objects with colour projections.}

Use the data of Section~\ref{sec:gxmnetwork} at a grid entry $\alpha$. For $\sigma\in\Sigma$ and $\beta=(j,d)\in\mathcal B_*=\{0,\ldots,j_0\}\times\mathcal S'$ put
\[
     T_{\alpha,\sigma}=T_\alpha(J_\sigma),\qquad
      J_\alpha=\bigoplus_{\sigma\in\Sigma}(T_{\alpha,\sigma})_0,\qquad
      M_{\alpha,\beta}=G(N(j))_{\Delta d}.
\]
Write $p_{\mu\sigma}:M_{\alpha,\beta}\to(T_{\alpha,\sigma})_d$ for the arrow given by $q_{j\mu\sigma}$ followed by point restriction. For each direction $i$ use the tuple of evaluations
\begin{equation}\label{eq:gxmobserve}
           j_{\beta,i,\mu t}(x)=
                         (f_{i,d,t}\,p_{\mu\sigma} x)_\sigma
                                     \quad\text{in }J_\alpha .
\end{equation}
For each $\beta,i$ the tuple $(j_{\beta,i,\mu t})_{\mu,t}$ is monic: the tuple of $p_{\mu\sigma}$ is monic by the germ injectivity at the end of Section~\ref{sec:gxmnetwork} and detection at $\Delta d$ on the $J_\sigma$, and $f_{i,d,1}$ is invertible. Write $n_*=m_*L_*$ for the size of a tuple.

\subsubsection{A system presenting all evaluations}

\sectionopening{Here we combine the equations for germs in Section~\ref{sec:gxwordgerm} with the fraction maps to present all the required point restrictions at once.}

For the rest of this construction suppress $\alpha$. Let $u_0=\Delta d$. For each $\sigma,\nu$ take the system \eqref{eq:gxmpatch} for $U_\sigma(j)$ at $u_0+\gamma_\nu$ and write $w_{\sigma\nu}$ for its variable in $U^0$. Write
\[
           y_{\sigma\nu}=r^0 w_{\sigma\nu},\qquad
                 t_{\mu\sigma\nu}=\bar h_{j\mu\sigma}y_{\sigma\nu},
\]
where bars indicate the arrows on the point restriction, with the required twist. Take the sum $\mathcal U_\beta$ of the variable objects. The following three families of equations, for all indicated indices, define one arrow $d_\beta:\mathcal U_\beta\to\mathcal V_\beta$ to the sum of their targets,
\begin{equation}\label{eq:gxmequations}
     \begin{aligned}
           d^0 w_{\sigma\nu}&=0,\\
           c_{\nu'} t_{\mu\sigma\nu}-c_\nu t_{\mu\sigma\nu'}&=0,\\
           \sum_{\lambda=1}^{l_0}\bar k_{\lambda,\sigma}
                                  y_{\pi_\lambda\sigma,\nu}&=0 .
     \end{aligned}
\end{equation}
The second and third equations lie in the point restrictions for $J_\sigma$ at $u_0+\gamma_\nu+\gamma_{\nu'}$ and for $V_\sigma(j)$ at $u_0+\gamma_\nu$. Define additional arrows on the whole variable object by
\begin{equation}\label{eq:gxmout}
     r_{\beta,i,\mu t}w=
              \big(f_{i,d,t}\, c_\star^{-1} t_{\mu\sigma\star}\big)_\sigma
                                         \quad\text{in }J_\alpha.
\end{equation}
Here $c_\star$ is the fixed return nonzero at $z$.

\begin{lemma}\label{lem:gxmout}
There is an epimorphism $q_\beta:\ker d_\beta\to M_{\alpha,\beta}$ with
\begin{equation}\label{eq:gxmpresents}
          r_{\beta,i,\mu t}|_{\ker d_\beta}
                              = j_{\beta,i,\mu t} q_\beta
                       \qquad\text{for all }i,\mu,t .
\end{equation}
\end{lemma}
\begin{proof}
Compute the images of the two full tuples of arrows in the faithful exact realization of the first category. Given $x\in M_{\alpha,\beta}$, lift each $c_\nu x$ through the map of germs of $P'(j)$ by \eqref{eq:gxmlift}. Apply $a_\sigma(j)$ to those lifts and represent the resulting germs by variables in $\ker d^0$ using \eqref{eq:gxmpatch}. The third equation holds by \eqref{eq:gxmnetwork}.

Since $h_{j\mu\sigma}a_\sigma(j)=q_{j\mu\sigma}\pi(j)$, we get $t_{\mu\sigma\nu}=c_\nu p_{\mu\sigma}x$, which gives the second equation and all the values prescribed in \eqref{eq:gxmpresents}.

Conversely, a solution of the first family of equations yields germs of the $U_\sigma(j)$ whose point restrictions are $y_{\sigma\nu}$. For each $\nu$ they satisfy the equations of \eqref{eq:gxmnetwork} as germs by the last equation and detection on $V_\sigma(j)$ at $u_0+\gamma_\nu$. Therefore they come from one germ of $P'(j)$ for that $\nu$. Project by $\pi(j)$ to $x_\nu$ for $N(j)$.

The middle equation asserts the point equalities on applying $q_{j\mu\sigma}$ to $c_{\nu'}x_\nu$ and $c_\nu x_{\nu'}$. Detection on $J_\sigma$ at $u_0+\gamma_\nu+\gamma_{\nu'}$ and joint injectivity on germs prove
\[
                         c_{\nu'}x_\nu=c_\nu x_{\nu'} .
\]
Represent the germs and the finitely many equalities on one neighbourhood of $Z_J$ and put $x=x_\nu/c_\nu$ on $\{c_\nu\ne0\}$. By the last display these sections agree on overlaps, and $\bigcup_\nu\{c_\nu\ne0\}\supseteq Z_J$, so they glue to a germ $x$ of degree $u_0$. The tuple \eqref{eq:gxmout} is exactly the evaluation of this $x$.

Both inclusions of images descend, since faithful exact realization detects vanishing of the composites to the respective cokernels. Equality of images and monicity of the evaluation tuple give the epimorphism $q_\beta$. Neither lifting nor division of sections requires a linear choice of preimages in the coefficient category.
\end{proof}

\subsubsection{Bounds independent of the number of summands}

\sectionopening{Here we bound the size of the diagram and the lengths of its objects uniformly in the number of summands in the presentation of Section~\ref{sec:gxmnetwork}.}

Use as vertices only $J_\alpha$ and $\mathcal U_\beta,\mathcal V_\beta$ ($\beta\in\mathcal B_*$), and as arrows only $d_\beta$ and \eqref{eq:gxmout}. The numbers of vertices and arrows are
\begin{equation}\label{eq:gxmshape}
             v_0=1+2|\mathcal B_*|,\qquad
             x_0=|\mathcal B_*|(1+s n_*).
\end{equation}
The $M_{\alpha,\beta}$ need no colouring; their maps appear only in \eqref{eq:gxmpresents}.

Give $\Omega\times\Sigma$ the Boolean algebra of sets with slices $A_\sigma$ in the original algebra and measure
\[
                     \mu_\Sigma(A)=D_\Sigma^{-1}
                                          \sum_\sigma\mu(A_\sigma).
\]
At each of the displayed vertices take the direct sum of the colour projections for the respective slices. Let $\Gamma$ be the original group of moves, and use the action of $\Gamma\times\operatorname{Free}(l_0)$, with $\operatorname{Free}(l_0)$ the free group on $l_0$ generators, the $\lambda$th acting on $\Sigma$ by $\pi_\lambda^{-1}$.

Then the slice at $\sigma$ of the translated set is $A_{\pi_\lambda\sigma}$, as required by the last equation of \eqref{eq:gxmequations}. A compact spectator arrow has identity move on the original space. The other equations, and by Section~\ref{sec:gxmcurve} the fraction evaluations, use moves $(\gamma,1)$ from the fixed finite set in \eqref{eq:gxmpatch} or the identity.

By grouping the signed blocks of each move, every arrow is a sum indexed by a fixed finite list of moves independent of $\Sigma$ and the permutations.

The cell hypothesis \eqref{apd:cells} holds uniformly for these actions. Apply it on $\Omega$ to all slices of the finitely many measurable sets in question, using the projection of the given finite list of moves and their inverses. Cross the cells with individual elements of $\Sigma$. Averaging the bounds on the missed and approximating masses gives the required bounds on the product. The translate of a cell can meet only cells in a single image slice, so the degree bound is unchanged.

Let $k_c$ be the number of returns $c_\nu$. Choose $C_{\rm loc}\ge1$ dominating the finite lists $C(Q_*,d)$ for $d\in D_1'$ and $C^0(d)$ used in \eqref{eq:gxmpatch}. Put
\[
          c_0=(b_0+1)s_* C_{\rm loc},\qquad
          c_{\rm col}=(1+2k_c+m_* k_c^2)c_0 .
\]
On each slice the rank bound on a single point object, or on the two objects of \eqref{eq:gxmpatch} together, is $c_0\mu(A_\sigma)/D_\Sigma$ by \eqref{eq:gxmsize}. Per slice there are $k_c$ contributions in $\mathcal U_\beta$; at most $k_c$, $m_* k_c^2$, $k_c$ in $\mathcal V_\beta$ from the three families of \eqref{eq:gxmequations} (the last sum uses only one target for each $\sigma,\nu$); and one in $J_\alpha$. Summing gives for every such vertex $B'$
\begin{equation}\label{eq:gxmdensity}
                              r(K_A\mid B')\le c_{\rm col}\mu_\Sigma(A).
\end{equation}
Thus $c_{\rm col}$ is independent of the individual presentation.

\subsection{Successive means with a bound for each initial segment}\label{sec:gxmmeans}

\sectionopening{In this subsection, we take successive disjoint means of the diagram of Section~\ref{sec:gxmfinite} and control the errors on edges and squares at each step.}

We use one comparison for all the equations in Section~\ref{sec:gxmfinite}, so the error estimate in one direction includes all its squares with the earlier directions.

\subsubsection{One comparison}

\sectionopening{Here we estimate the kernels and cokernels of a single comparison between means of the objects in Section~\ref{sec:gxmfinite}.}

Put $D(f)=\ell(\ker f)+\ell(\operatorname{coker} f)$. Each mean in \eqref{apd:mean} sums exact $\mathscr K$-linear functors on the entries with scales $\lambda_i\ge0$, $\sum_i\lambda_i=1$. Disjointness means $\lambda_i^+\lambda_i^-=0$ for every $i$. For a diagram with $v$ vertices and $x$ arrows let $\phi_b$ compare the positive mean to the negative mean at vertex $b$. Use the total error
\begin{equation}\label{eq:gxmerror}
       \mathcal E(\phi)=\sum_b D(\phi_b)+
          \sum_{f:b\to b'} r\big(\phi_{b'} M^+f-M^-f\,\phi_b\big).
\end{equation}
This is \eqref{apd:error} in the present notation.

For diagrams with the colour bound \eqref{eq:gxmdensity}, moves in the fixed list including the identity, and $b_*$ complete orthogonal idempotents at each vertex commuting with the colours, Corollary~\ref{apd:local} gives a uniform integer threshold
\[
                           \mathfrak A(v,x,b_*,h),\qquad h>0 .
\]
Whenever the number of entries is at least this threshold there are disjoint means and comparisons with $\mathcal E(\phi)\le h$ preserving the colours and intertwining the idempotents exactly. Both means act on the entire tuples of objects and arrows in the category. The source and target categories are over the same wide system $F_*$. The threshold works uniformly for the varying sets $\Sigma$ by the cell calculation just given.

In detail, write $\mathcal D$ for the finite list of moves and take
\[
       V=v b_*,\qquad X=x|\mathcal D| b_*^2,\qquad
       \epsilon=\min\left(1,\frac{h}{2(1+(2V+4X)c_{\rm col})}\right).
\]
These are bounds for the expanded shape after splitting along the idempotents and taking all blocks and moves. If $D_\epsilon$ bounds the cell degrees at these moves and their inverses, use \eqref{apd:threshold} with $d=X D_\epsilon$, $c=V c_{\rm col}$ and tolerance $h/2$. This gives one threshold for the expanded shape, since extension by zero from the good cells contributes at most $(2V+4X)c_{\rm col}\epsilon$.

As in Theorem~\ref{apd:colours} the final exact intertwining of colours uses the limit over finer approximations, with no change in this threshold. Direct sums respect the idempotents and only decrease the total upper bound on the errors. We take $\mathfrak A\ge2$.

\subsubsection{Fixing the numbers of roots}

\sectionopening{Here we choose the number of roots in each direction recursively so that the errors meet the tolerances of Section~\ref{sec:gxqiter}.}

Given $\eta$ from Section~\ref{sec:gxmnetwork}, recursively choose positive integers $b_i$ for $0\le i<s$ as follows. Empty sums are zero and empty products one. Use the numbers $v_0,x_0$ from \eqref{eq:gxmshape} and set
\begin{equation}\label{eq:gxmcount}
 \begin{aligned}
    \rho(i)&=2\sum_{a<i}b_a,&
    B_i^*&=\max\{1,(i+1)n_*\},\\
    h_i&=\frac{\eta(\rho(i))}{(1+h_f+h_f^2) B_i^*},&
    p_i&=\prod_{a<i}b_a,\\
    v(i)&=2^i v_0,&
    x(i)&=2^i x_0+i2^{i-1}v_0,\\
    b_i&=2^{\sum_{a<i} b_a}\mathfrak A(v(i),x(i),p_i,h_i).
 \end{aligned}
\end{equation}
Finally set $\rho(s)=2\sum_{a<s}b_a$ and $n_{\rm grid}=\max_i b_i$. In particular $h_i$ is chosen before $b_i$. The factor two in $\rho$ allows separate bounds for the two sign sets even though they will be disjoint subsets of one set of roots.

With the individual choices now made, use the independent array of \eqref{eq:gxgrid} of width $n_{\rm grid}$ and restrict its letters to
\[
                    \alpha\in\prod_{i=0}^{s-1}[b_i],\qquad
                         [b]=\{1,\ldots,b\}.
\]
At each $\alpha$ take the diagram of Section~\ref{sec:gxmfinite}. The first realization uses one category over $F_*$ for the whole array, with its fixed event list and scale, by Section~\ref{sec:gxgeneric}.

\begin{proposition}\label{prop:gxmmeans}
For each sign tuple $c\in\{+,-\}^s$ there is a mean $M_c$ on the array with all means taking values in one category over $F_*$. There are disjoint subsets $A_i^+,A_i^-\subseteq[b_i]$ for each direction with $M_c$ supported on $\prod_i A_i^{c_i}$. For each directed edge $e$ changing one $+$ to $-$ in direction $i$ there are comparisons $\phi_{e,b}$ at every diagram vertex $b$, preserving the colours and intertwining all diagonal scalar functions of the array entry independent of $\alpha_i$. For any fixed suffix of signs after $i$ one has
\begin{equation}\label{eq:gxmsquare}
    \sum_{e\parallel i}\mathcal E(\phi_e)+
     \sum_{\substack{\text{squares in }a,i\\a<i}}
               \sum_b r\big(\text{difference of the two composites at }b\big)
                                      \le h_i .
\end{equation}
Both sums use that suffix and include all earlier sign choices. The composites go from the corner with two positive signs in the indicated directions to the one with two negative signs.
\end{proposition}

\begin{proof}
Process the directions in increasing order. After processing the first $i$ directions use a diagram of $2^i$ corners over each fixed suffix of \emph{letters} from $i$ onward. The induction assertions are the stated properties in the first $i$ directions, for each such array with suffix fixed. In a bound for direction $a<i$, the later signs up to $i-1$ are fixed.

At $i=0$ each corner is evaluation at the given array entry; that the categories can be kept in one target is verified at the end.

Fix the suffix of letters strictly after $i$. For each candidate $y=\alpha_i$ and each $a<i$, extend the earlier signs on its two disjoint supports in $[b_a]$ to a function $[b_a]\to\{+,-\}$ by choosing signs on unused letters. There are at most $2^{\sum_{a<i}b_a}$ patterns of these functions, so by the choice of $b_i$ in \eqref{eq:gxmcount} at least $\mathfrak A(v(i),x(i),p_i,h_i)$ candidates have the same pattern. Use just those candidates for the next comparison.

For each candidate include the $2^i$ diagrams of the earlier corners and all the earlier comparison maps as arrows at the corresponding vertices. The earlier comparisons have identity move because they preserve every colour. The shape now has $v(i)$ vertices and $x(i)$ arrows since the earlier cube has $i2^{i-1}$ edges. Means preserve the density bound by the rank formula \eqref{apd:mean}.

At every vertex use also the complete orthogonal projections onto summands indexed by the earlier tuple of letters $(\alpha_a)_{a<i}$. There are $p_i$ projections, allowing zero entries. They commute with the colours by the direct sums in the earlier means. Apply the comparison of the preceding subsubsection with error $h_i$.

Each new sign gives a mean of the older means on the selected candidates, which is a mean on the original entries: with inner weights $p_{y,\alpha}$ and outer weights $\lambda_y$, the new scale at $\alpha$ is $\sum_y\lambda_y p_{y,\alpha}$, by summing the composite functors at that entry. The new sign supports in direction $i$ are disjoint, and the common pattern contains the supports of the indicated earlier signs.

A scale-zero functor gives zero objects, so unused letters impose no further conditions. Intertwining of the $p_i$ projections gives intertwining of every scalar function independent of $\alpha_i$, by taking the corresponding linear combination of the projections for the fixed later letters. For an earlier comparison the previous intertwining persists after taking either outer mean, by applying the functors entry by entry.

Keep the older comparison arrows on each of the two new faces by those same outer means. For each earlier $a$, the bounds with the new sign fixed are weighted averages of the old bounds, since all the maps in the squares use the same functors and ranks average. For the new edges, the vertex errors and defects of all original arrows give the first sum of \eqref{eq:gxmsquare}.

The defect on an earlier comparison included as an arrow is exactly the difference of the two composites around the corresponding square, which gives the second sum within the same bound $h_i$.

For different fixed suffixes at this step perform the selections successively. When a comparison gives a new target, carry all data still needed in the old target to the new one by the positive mean on constant tuples. This is an exact functor of scale one and preserves every rank, colour identity and relation already obtained. The target is over $F_*$, so the threshold applies unchanged at the next selection. As there are finitely many suffixes at each step, this proves the induction and the common target assertion.
\end{proof}

Write $\phi_e$ for the comparison on $J_\alpha$. The projections to individual $\sigma$ are colours of the product space, so $\phi_e=\bigoplus_\sigma\phi_{e,\sigma}$ along those summands. For an $i$-edge these satisfy \eqref{eq:gxmlink} for $S=J_\sigma$. Indeed, a rational function in $F_i$ evaluates to defined scalars on the independent array, depending only on the other letters, so the proposition intertwines the two actions on every summand. We will use the errors on the whole $J_\alpha$, including the ranks of the square differences there.

All the means obtained in the proposition act on the full tuple categories, including grades not used in their choice. Set
\begin{equation}\label{eq:gxmroots}
                 T_i^\pm=\{\xi_{i,y}:y\in A_i^\pm\}.
\end{equation}
Then $T_i^+\cap T_i^-=\emptyset$, and \eqref{eq:gxqcount} holds by \eqref{eq:gxmcount}. The ratio $X_i^{-1}Y_i$ on any corresponding corner mean of point modules or germs satisfies \eqref{eq:gxqsigned} with its indicated sign, since it acts on each original summand by the appropriate scalar of \eqref{eq:gxmroots}. The full scalar actions and the invertibility of the $X_j$ are preserved by all the means.

\subsection{All faces and their restriction maps}\label{sec:gxmfaces}

\sectionopening{In this subsection, we assemble the comparisons of Section~\ref{sec:gxmmeans} into modules on all faces and estimate their restriction maps.}

\subsubsection{The full grading before the second action}

\sectionopening{Here we combine the edge modules of Section~\ref{sec:gxmedge} with the corner modules in every degree and verify compatibility with the commuting algebra.}

For a corner $c$ take $M_c$ of Proposition~\ref{prop:gxmmeans} and set
\[
       D_{c,\bullet,j}=
          \begin{cases}
            M_c\big((\operatorname{Sp}_\alpha G(N(j)))_\alpha\big)
                                                        &j\ge0,\\
            0 & j<0 .
          \end{cases}
\]
The second action is induced by $R_b$ for homogeneous $b\in\mathfrak R$ in every nonnegative second degree; this is consistent with the zero sources since $\mathfrak R$ has no negative degrees. Write $T_{c,\sigma}$ for the mean of $(T_{\alpha,\sigma})_\alpha$. For an $i$-edge $e:c\to c'$ take $W_{e,\sigma}$ of Proposition~\ref{prop:gxmedge} on these two point modules, with comparison $\phi_{e,\sigma}$.

For a family of modules $(T_\sigma)_\sigma$, either these point modules or the edge modules, write $\mathscr T(T)$ for the object with $\mathscr T(T)_j=\bigoplus_{\sigma,\mu}T_\sigma$ in \emph{every} second degree $j\in\Z$. On the copies of fixed $\sigma$, a homogeneous $b\in\mathfrak R$ acts with the corresponding shift by $\varrho_\sigma(b)$ on the column indexed by $\mu$.

This is a left action of $\mathfrak R$ since $\varrho_\sigma(ba)=\varrho_\sigma(b)\varrho_\sigma(a)$; each central coordinate acts by its indicated matrix, and $y_0$ acts invertibly with shift.

There is an arrow
\[
               p_c:D_c\longrightarrow\mathscr T(T_c)
\]
with components in degree $j\ge0$ given by the means of the $q_{j\mu\sigma}$ followed by the point restrictions, and zero in negative degrees. The point restrictions in every grade are taken with \eqref{eq:gxspread}. By \eqref{eq:gxmsecond} this arrow commutes with the second action in the full grading. The two projections from $\mathscr T(W_e)$ to the corresponding $\mathscr T(T_c)$ and $\mathscr T(T_{c'})$ also commute with that action since they act entrywise.

For a word $v$ in $\{*,+,-\}^s$ take the corners obtained by fixing its stars and all the directed edges between these corners. Define $F_v$ as the kernel given by the following variables and equations,
\begin{equation}\label{eq:gxmfaces}
 \begin{gathered}
        x_c\in D_c,\qquad w_e\in\mathscr T(W_e),\\
        {\rm pr}_+ w_e=p_c x_c,\qquad
        {\rm pr}_- w_e=p_{c'}x_{c'}\qquad(e:c\to c').
 \end{gathered}
\end{equation}
The two graded actions of $B$ and $\mathfrak R$ on the terms commute and act on this kernel. Face restrictions forget variables, so the restriction squares commute exactly, independently of the errors in the comparison squares. If $v_i$ is fixed, each corner has its indicated sign and every edge in the face has direction $\ne i$. Consequently $X_i$ is invertible on all terms of the kernel presentation and the polynomial for that sign kills the ratio there, by Proposition~\ref{prop:gxmedge}. The maps are graded, so the same two statements hold on $F_v$.

At $\beta=(j,d)\in\mathcal B_*$ one can omit the edge variables in this kernel, since by \eqref{eq:gxmedgetest} they are uniquely determined when they exist. Write $M_{c,\beta}=M_c((M_{\alpha,\beta})_\alpha)$ and $J_c=M_c((J_\alpha)_\alpha)$. Use $j_{c,i,\xi}$ for the mean of the evaluations \eqref{eq:gxmobserve} at $\beta$, indexed by $\xi=(\mu,t)$. The kernel in this grade is identified with tuples $x_c\in M_{c,\beta}$ subject to
\begin{equation}\label{eq:gxmrelation}
               \phi_e j_{c,i,\xi}x_c=j_{c',i,\xi}x_{c'}
                   \qquad(e:c\to c'\text{ in direction }i,\ \text{all }\xi).
\end{equation}
Indeed $\phi_e=\bigoplus_\sigma\phi_{e,\sigma}$, and equality on these summands is precisely the criterion for the corresponding edge variable in every copy. This description commutes with the face restrictions by uniqueness.

\subsubsection{The kernel and cokernel of a face restriction}

\sectionopening{Here we bound the kernel and cokernel of restriction at the largest free index to either sign by the edge and square errors of Section~\ref{sec:gxmmeans}.}

\begin{proposition}\label{prop:gxmface}
Suppose $i$ is the largest free index in $v$ and $v'$ fixes that star to either sign. For every $\beta=(j,d)\in\mathcal B_*$,
\begin{equation}\label{eq:gxmface}
                   D\big((F_v\to F_{v'})_{d,j}\big)\le B_i^* h_i .
\end{equation}
\end{proposition}
\begin{proof}
For $A\subset B$ put $\operatorname{codim}_B A=\ell(B/A)$. For a map $\psi:B_1\to B$ and an epimorphism $\psi':B\twoheadrightarrow B_1$,
\[
  \operatorname{codim}_{B_1}\psi^{-1}A\le\operatorname{codim}_BA,\qquad
  \operatorname{codim}_{B_1}\psi'(A)\le\operatorname{codim}_BA,
\]
since $B_1/\psi^{-1}A\hookrightarrow B/A$ and $B/A\twoheadrightarrow B_1/\psi'(A)$. Moreover $\operatorname{codim}_B(B\cap\ker f)=\ell(f(B))$, and $\operatorname{codim}_{B'}A=\operatorname{codim}_{B'}B+\operatorname{codim}_BA$ for $A\subset B\subset B'$ by exactness of the quotient sequences.

Fix $\beta$. Regard the face as having two sides given by the sign at $i$, joined by crossing edges in that direction. Let $k'\le i$ be the number of other free indices. On a crossing edge write $a,b,\phi$ for the maps comparing $\mathcal U_\beta,\mathcal V_\beta,J_\alpha$ after their respective means. Use primes for the negative side, and suppress the symbols for the means. Define
\[
  E_e=r(d'_\beta a-b d_\beta)
              +\sum_{l\le i,\xi}
                   r(r'_{\beta,l,\xi}a-\phi r_{\beta,l,\xi}).
\]
For this edge impose temporarily the stronger relation
\begin{equation}\label{eq:gxmstrong}
                     \phi j_{l,\xi}x=j'_{l,\xi}x'
                         \qquad(l\le i,\ \text{all }\xi).
\end{equation}
The image of its solution object under projection to either entry has codimension at most
\begin{equation}\label{eq:gxmpaircost}
                       E_e+\ell\operatorname{coker}a+\ell\ker b .
\end{equation}

Indeed for projection to the positive entry, start with $\ker d_\beta$ and impose all defect equations counted in $E_e$. The map $a$ now lands in $\ker d'_\beta$, and $q_\beta,q'_\beta a$ give a pair satisfying \eqref{eq:gxmstrong} by \eqref{eq:gxmpresents}. Here $q_\beta$ is epic, since Lemma~\ref{lem:gxmout} persists under means. For projection to the negative entry start on $a^{-1}(\ker d'_\beta)$.

Its image in $\ker d'_\beta$ has codimension at most $\ell\operatorname{coker}a$ by intersection with $\im a$. Impose the same defects. Now $d_\beta$ takes values in $\ker b$, so imposing $d_\beta=0$ contributes at most $\ell\ker b$. Apply $q'_\beta$ to the image under $a$ and use \eqref{eq:gxmpresents} again. This proves \eqref{eq:gxmpaircost}.

For the kernel of restriction to the positive side, all the negative entries vanish by \eqref{eq:gxmrelation} and joint injectivity of the $i$-evaluations there. For restriction to the negative side the positive entries have those evaluations in $\ker\phi_e$. Thus for either side the kernel length is at most
\[
                         n_*\sum_{e\parallel i}\ell\ker\phi_e ,
\]
summing over the crossing edges in this face.

For the cokernel, start with the solution object on the prescribed side. Pull it back along the product of the projections from the stronger relations, one for each crossing edge. The codimension in its image is at most the sum of \eqref{eq:gxmpaircost}. On this pullback the entries on both sides exist, and it remains to impose the horizontal equations on the other side.

Consider one square in a free direction $l<i$ and direction $i$, and a fixed evaluation $\xi$. Write $u_0,u_1$ for the $j_{l,\xi}$-values on the two positive-side corners in the direction of the horizontal edge and $v_0,v_1$ for the corresponding negative-side values. Denote the horizontal comparisons on the point objects by $H_+,H_-$ and the crossing comparisons by $V_0,V_1$. Then $v_j=V_j u_j$ by \eqref{eq:gxmstrong}. Hence
\begin{equation}\label{eq:gxmsquarecost}
        (H_-v_0-v_1)-V_1(H_+u_0-u_1)=(H_-V_0-V_1H_+)u_0 .
\end{equation}
If the positive side was prescribed, the missing equation has rank $\le r(H_-V_0-V_1H_+)$. If the negative side was prescribed, this bounds its rank after composition with $V_1$, so by \eqref{apd:sylv} its rank is $\le r(H_-V_0-V_1H_+)+\ell\ker V_1$.

Each crossing edge is the target crossing edge of at most $k'$ such squares. After imposing these equations the restricted object maps to the full face by \eqref{eq:gxmrelation}, so the codimension of its projected image bounds the length of the cokernel. Including the kernel estimate we get
\begin{align*}
 D\big((F_v\to F_{v'})_{d,j}\big)
       \le{}&\sum_{e\parallel i}
              (E_e+\ell\operatorname{coker}a_e+\ell\ker b_e)\\
             &+(k'+1)n_*\sum_{e\parallel i}\ell\ker\phi_e
              +n_*\sum_{\rm squares}r(H_-V_0-V_1H_+).
\end{align*}
Before the multipliers, the three sums use disjoint portions of \eqref{eq:gxmsquare} for the fixed later signs. Indeed the $E_e$ are defects of distinct original arrows for the given $\beta$, the three kernel and cokernel terms concern distinct vertices, and the last sum is on the comparison squares. The comparison on the whole point object suffices irrespective of $D_\Sigma$.

Every multiplier is at most $B_i^*$ of \eqref{eq:gxmcount}, which proves \eqref{eq:gxmface}. The earlier directions enter only via their square differences, with no factor counting earlier corners.
\end{proof}

\subsection{Matching with the full operator action}\label{sec:gxmgoal}

\sectionopening{In this subsection, we restore the full operator action on the faces of Section~\ref{sec:gxmfaces} and prove the simultaneous matching estimate.}

\begin{theorem}\label{thm:gxmgoal}
Under the hypotheses of Section~\ref{sec:gxmnetwork} the assertion at the end of that subsection holds. One may use \eqref{eq:gxmM}, \eqref{eq:gxmcount} and \eqref{eq:gxmroots}. In particular there is a diagram $Y_v$ of $\mathcal B_{\mathscr Y}$-modules with the specified sign equations and an identification of its all-positive corner with \eqref{eq:gxuncut} as a graded module with both actions. At every $g\in\mathcal S$, $0\le j\le j_0$ one has section identities and
\begin{equation}\label{eq:gxmgoal}
 \begin{split}
                  \ell (Y_o)_{g,j}&\le M_0,\\
     D\big((Y_v\to Y_{v'})_{g,j}\big)&\le\eta(\rho(i))
                   \qquad(v\to v'\in\mathcal E_i).
 \end{split}
\end{equation}
The bounds on the grid size and root counts are uniform in the actual presentations and the scale as specified there.
\end{theorem}
\begin{proof}
Apply the second construction $\Theta$ to \eqref{eq:gxmfaces} in every second degree, using the same functors \eqref{eq:gxrootfun} and the same limit for all terms. This is possible since the target of Proposition~\ref{prop:gxmmeans} is over $F_*$. Each object used at a fixed grade has finite length. The matrix \eqref{eq:gxrootmatrix} at power $R=p^e$ uses $h_f R^a$ variable copies of the exact image in grade $g+A_f$ and $h_f^2 R^a$ equation copies in grade $g+3A_f$.

With the scale $R^{-a}$ their lengths are bounded in $R$ at each fixed grade. By the kernel statement preceding \eqref{eq:gxrootboth}, the solutions on \eqref{eq:gxmfaces} are exactly the kernel of the corresponding maps on the solutions of the individual terms. This assertion uses only finite kernels, even in grades outside $\mathcal S'$.

\smallskip\noindent
\proofstep{Actions}
On the corner terms $D_c$ the word action after $\Theta$ is the one on full germs of Sections~\ref{sec:gxwordgerm} and~\ref{sec:gxwordcolour}. Every point module and every $W_{e,\sigma}$ has the required patch structure with the fixed point ideal, by Section~\ref{sec:gxmean} and Proposition~\ref{prop:gxmedge}. In particular its scalar maps have identity move, its colours have finite density separately in each grade, and it is saturated for lists covering the stage.

Thus Theorem~\ref{thm:gxword} applies to these modules. The endpoint projections with their common ideal and sheet preserve the projections and induce word intertwiners. Each component of $p_c$ uses a spectator arrow followed by an actual point restriction. These also induce intertwiners by Proposition~\ref{prop:gxwordgerm} and Theorem~\ref{thm:gxword}. This applies to $p_c$ in all grades and does not require $\phi_e$ alone to commute with the action.

The matrix arrows of the second algebra on $\mathscr T$ act entrywise on the copies after applying $\Theta$. Indeed its action on arrows is additive and linear for the original scalars, and an entry from $k$ acts on solution values by the same scalar as in Section~\ref{sec:gxuncut}. This is compatible with the geometric $k$-action because a central old section is represented by its $R$th power in the corresponding component of the word algebra, giving the original central multiplication after the Frobenius scalar rule.

Thus both actions are balanced over $k$. On $D_c$ the second maps are again spectator arrows. All the second maps commute with the word action, and \eqref{eq:gxmsecond} gives the same commuting squares with $p_c$ after $\Theta$. Restrict the componentwise actions to the kernel. This defines $Y_v$ after the common exact changes and module realization, with restriction maps commuting with both actions by the joint injections in \eqref{eq:gxmfaces}.

The equations and invertibilities in each fixed sign survive since the functor respects central multiplications, shifts, compositions and the scalar actions of $\mathscr K$. We take the realization in Section~\ref{sec:gxqpencil} over $\mathscr K$, so the roots act centrally.

At the positive corner only $D_o$ occurs. Its value in second degree $j\ge0$ is exactly
\[
              \Theta M_o\big((\operatorname{Sp}_\alpha G(N(j)))_\alpha\big),
\]
with the specified final changes, and the negative entries are zero. The same mean is defined on all left spectators and their arrows, so this is the graded module \eqref{eq:gxuncut} with its entire comparison on the supported data.

\smallskip\noindent
\proofstep{Sections}
For any second degree the stage section equalizers on all powers of the axes hold on each term of the presentation after $\Theta$, by the saturation assertions for the individual terms and the matrix kernel argument. They hold also on $Y_v$: lift a compatible tuple to the source of the kernel presentation; its image in the target is killed by every member of the list, hence vanishes by uniqueness there.

The same argument applies to the second coordinates starting at $j\ge0$. On the corner terms use \eqref{eq:gxuncutequal} on each mean. On the copies in $\mathscr T$ the first coordinate $y_0$ is invertible with shift, so dividing by its power solves the equalizer and all other entries agree by compatibility. All these finite statements persist under the final exact changes.

Pass to fractions as in \eqref{eq:gxcutraw}: for a fixed stage degree and a nonnegative second degree, a compatible tuple of fractions is represented after a common increase in the denominator powers by a compatible tuple for the corresponding homogeneous list. The stage assertion remains true on right intersections by filtered colimits and commutation with finite kernels. The rectangular calculation in degree zero now identifies
\[
                       (Y_v)_{g,j}\ \simeq\ H^0_{(g,j)}(Y_v)
                                    \qquad(j\ge0).
\]
These isomorphisms are natural on all restriction arrows. The raw entries are images of individual coefficient objects and thus have finite length. There is no negative covering cohomology for these modules in cohomological degree zero.

\smallskip\noindent
\proofstep{Estimates}
The length bound at $o$ is \eqref{eq:gxmM}. For a restriction step in direction $i$ use Proposition~\ref{prop:gxmface} on the two grades $d=g+A_f,g+3A_f$ in $\mathcal S'$, with the same $j$. By \eqref{eq:gxrootdef} we obtain
\[
            D\big((Y_v\to Y_{v'})_{g,j}\big)
                \le(h_f+h_f^2)B_i^* h_i\le\eta(\rho(i)).
\]
This gives \eqref{eq:gxmgoal} also on the sections, with no uniform estimate on all other right grades. Every bound in \eqref{eq:gxmcount} is determined before the individual choices. 
\end{proof}

\subsubsection{A conditional vanishing theorem}

\sectionopening{Here we apply the matching estimate to the two objects of Section~\ref{sec:gxmarkedpair} and deduce vanishing on $\ker(1-T)^s$ under the stated presentation and duality hypotheses.}

\begin{theorem}\label{thm:gxmmarked}
Assume the incidence, operator, coefficient and colour hypotheses of Sections~\ref{sec:gxgraphproduct} and~\ref{sec:gxmnetwork}. Suppose there are common spectator algebras with the required regularity, a round family, and the numerical duality of \eqref{eq:gxmarkeddual} with a uniform bound on the left combinations as in Theorem~\ref{thm:gxdiscardvanish}. Assume that in every Euclidean dimension the commuting module $N$ for the duality has the presentation of Section~\ref{sec:gxmnetwork} for each required finite interval $[0,B_*]$, with parameters $l_0,m_*,s_*$ depending only on the interval and the fixed data. The scale in the duality is the same $\kappa$ as in \eqref{eq:gxmsize}. Then
\[
                  L_{w_P^{(2)}}=L_\chi=0
                         \qquad\text{on }\ker(1-T)^s .
\]
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:gxgraphvanish} to choose the common graph and line parameters. This gives $F,r$ and the interval $[0,j_0]$ with $j_0=F+r$ for Theorem~\ref{thm:gxqiter}. Set $B_*=b_0+j_0$ and take $\mathcal S$ as in Section~\ref{sec:gxmnetwork}. Obtain $l_0,m_*,s_*$ and use \eqref{eq:gxmM}. For the marked and unmarked realizations use common upper bounds on the size and colour constants, and finite unions of the move lists. This step precedes any choice of $\delta$.

For $\delta>0$ take the tolerance function in \eqref{eq:gxqtolerance}. Formula \eqref{eq:gxmcount} now supplies the root bounds and a grid width, including the terminal bound $\rho(s)$. In particular $W(\rho(s))$ from \eqref{eq:gxqtolerance} is fixed before the dimension, disjoint list and vectors. For each such choice use Theorem~\ref{thm:gxmgoal} separately on the marked and unmarked realizations.

Both diagrams use the same $N$ and scale, possibly with different means and coefficient systems. Their positive corners are the uncut objects on generic ordered entries. The section and arrow assertions of Theorem~\ref{thm:gxmgoal} give the hypotheses of Theorem~\ref{thm:gxqiter} for both diagrams. Apply Theorem~\ref{thm:gxgraphvanish} at each resulting threshold and conclude by Corollary~\ref{cor:gxqiter}.
\end{proof}

This separates the existence of the spectator and the arithmetic and coefficient hypotheses from the comparison of the two positive objects. The proof of \eqref{eq:gxmgoal} uses neither a vanishing of a signed pairing, nor an omission of a spectral interval, nor the nonzero target value \eqref{eq:gxdualtarget}.

\section{Plane sections and the Hermitian construction}

\subsection{A family of sheets on a plane and on its lines}\label{sec:gxhsheets}

\sectionopening{In this subsection, we construct a finite family of solutions of additive equations to realize the two commuting actions required in Section~\ref{sec:gxmgoal}.}

We turn to the spectator in Theorem~\ref{thm:gxmmarked}. We use the construction of \textit{constantterm} \cite{GLN} by additive equations and maps to a Hermitian curve. There are three points to establish: (i) a finite presentation of a commuting module must satisfy \eqref{eq:gxmnetwork}--\eqref{eq:gxmsize} uniformly in the number of coordinates of a real vector; (ii) the right bundles must give a round family for the relations of exact triples; (iii) the two invariants on the \emph{same} module must give \eqref{eq:gxmarkeddual} with the scale of the finite presentation. We start with the affine calculation determining this scale; its cut retains a nilpotent direction.

\subsubsection{Conventions and local equations}

\sectionopening{Here we specify the equations in the plane and on the lines that enter the construction of Section~\ref{sec:gxmgoal}.}

Let $k$ be algebraically closed of characteristic $p>0$, let $R_0=k[y_0,\ldots,y_q]$ with $q=5$, and put
\[
 Q=p^3,\qquad h=Q+1,\qquad \ell=Q^2,\qquad
 \Lambda=\{c\in k:c^\ell=c\},\qquad Z=\{z\in k:z^h=1\}.
\]
Then $Q>2p$; $|\Lambda|=\ell$ and $|Z|=h$ (the defining polynomials are separable); $\Lambda$ is an additive group; and $z^Q=z^{-1}$ for $z\in Z$. Put
\[
 \mathcal T=k[t][[x]]\times\prod_{z\in Z} k[x][[X]],
 \qquad t=z+X\quad\text{on the factor at }z .
\]
The subscripts $*$ and $z$ denote the central chart and the chart on the line $t=z$; both maps into the intersection ring $k[[x,X]]$ are injective. Put
\begin{equation}\label{eq:gxhab}
       b=x-x^\ell,\qquad a=tb,\qquad
       w=a^h-b^h=b^h(t^h-1),\qquad A=k[a,b].
\end{equation}
The ring $A$ is polynomial in $a,b$: writing $F(a,b)=\sum_i b^i F_i(t)$ by homogeneous degrees, the first $F_i\ne0$ is the initial $x$-coefficient of $F$. The same argument and the inclusion into the intersection ring show that $A$ injects into every chart.

Fix $d\ge0$ and put
\[
      r=5^d,\quad n=2p^{r+1},\quad n'=2p^r,\qquad
      I=\mathbb Z/n\mathbb Z\ \sqcup\ \{o_0,o_1,o_2\}.
\]
Define $s,\pi:I\to I$ and $c:I\to k$ by
\[
 \begin{gathered}
  s i=i-1,\qquad \pi i=i-2,\qquad c_i=-1\qquad(i\in\mathbb Z/n\mathbb Z),\\
  s o_\nu=o_\nu,\qquad (\pi o_0,\pi o_1,\pi o_2)=(o_0,o_0,o_1),\qquad (c_{o_0},c_{o_1},c_{o_2})=(0,1,1).
 \end{gathered}
\]
Then $s\pi=\pi s$ and $c_{s i}=c_i$. For $\epsilon\in\{0,1\}$ and $i\in I$ consider
\begin{equation}\label{eq:gxhsheet}
 W_{\epsilon i}= W_{1-\epsilon,s i}^{Q}
      -c_i b^p t^\epsilon
             \bigl(tW_{1,\pi i}^{Q}-W_{0,\pi i}^{Q}\bigr).
\end{equation}
The coefficients lie in $A$ since $b^p t^j=a^j b^{p-j}$ ($0\le j\le2$). The right side $\mathcal D(W)$ is additive, and for an ideal of definition $\mathfrak a$,
\[
 W-W'\in\mathfrak a^m\ \Longrightarrow\ \mathcal D(W)-\mathcal D(W')\in\mathfrak a^{Qm}.
\]
Hence an initial value solving \eqref{eq:gxhsheet} modulo $\mathfrak a$ lifts uniquely to the $\mathfrak a$-adic completion: the iterates converge, and two solutions with the same reduction differ by an element of $\bigcap_m\mathfrak a^m$.

For our sheet set $G$ take the solutions $g$ in $k$ at $x=0$ subject to
\[
 g_{\epsilon i}=g_{1-\epsilon,s i}^{Q},\qquad
 g_{0,o_0}=1,\qquad
 \bigl(g_{\epsilon,s^{n'} i}\bigr)_{\epsilon,i}
                                  \ne(g_{\epsilon i})_{\epsilon,i}.
\]
The set $G$ is finite: by the first relation each entry satisfies $Y^{Q^m}=Y$, $m$ a cycle length of the index permutation. Moreover $G\ne\emptyset$: choose $\eta$ with $\eta^{Q^n}=\eta\ne\eta^{Q^{n'}}$ (count roots) and put $g_{\epsilon i}=\eta^{Q^i}$ for $i\in\{0,\ldots,n-1\}$, $g_{\epsilon o_\nu}=1$. No group law on $G$ is used.

\subsubsection{Lifting at the intersections}

\sectionopening{Here we lift the solutions at the intersections of the lines and obtain the coefficient bounds needed for reconstruction in Section~\ref{sec:gxhscalar} (Proposition~\ref{ed:sheet-solutions}).}

\begin{proposition}\label{ed:sheet-solutions}
For each $g\in G$, equation~\eqref{eq:gxhsheet} has a unique solution on the central chart and the line charts with value $g$ at $(x,X)=(0,0)$ and equal images on each intersection. Its entries satisfy
\[
        \deg_t[x^i] f_*\le i,\qquad
        \deg_x[X^m] f_z\le\ell(p+Qm)
                    \quad(i,m\ge0,\ z\in Z).
\]
\end{proposition}
\begin{proof}
The central solution $W(g)$ lifting $g$ exists by iteration in $(x)$, and every iterate satisfies
\begin{equation}\label{eq:gxhcentral}
                     \deg_t[x^i] f_*\le i .
\end{equation}
This holds for $g$, is preserved by $Q$-th powers, and the factors $t^\epsilon,t^{\epsilon+1}$ (of degree $\le2$) in \eqref{eq:gxhsheet} come with $b^p\in x^pk[x]$.

On the line $t=z$ put
\[
     U=x^p,\qquad D_z=z^{-2}U^Q-U,\qquad
     L_i=z g_{1,\pi i}^Q-g_{0,\pi i}^Q .
\]
Then
\begin{equation}\label{eq:gxhorigin}
            W^0_{\epsilon i}=g_{\epsilon i}+c_i z^\epsilon L_iD_z
\end{equation}
is an exact polynomial solution at $t=z$. Indeed $s\pi=\pi s$ gives $L_{s i}^Q=-z^{-1}L_i$, and $z^Q=z^{-1}$ gives $D_z=-z^{-2}D_z^Q-b^p$. The terms in $D_z^Q$ cancel, so $z(W^0_{1,\pi i})^Q-(W^0_{0,\pi i})^Q=L_i$, and the correction in the first term of \eqref{eq:gxhsheet} is $-c_i z^{\epsilon-2}L_iD_z^Q$, which combines with the second term to give \eqref{eq:gxhorigin}.

Iterate in $(X)$ starting at $W^0$, with weight $i/\ell-Qm$ for $x^iX^m$; it is additive on products and multiplied by $Q$ under $Q$-th powers. The entries of $(W^0)^Q$ have weight $\le p$. In the first difference every term surviving the subtraction of the value at $X=0$ contains a factor $X$, and $b^p$ contributes weight $\le p$.

Hence the first difference has weight $\le2p-Q\le-1$, and by additivity of $\mathcal D$ all later differences have weight $\le p-Q\le-1$. Thus the line solution satisfies
\begin{equation}\label{eq:gxhline}
                       \deg_x[X^m] f_z\le\ell(j+Qm)
                              \qquad\text{with }j=p.
\end{equation}
By uniqueness for the ideal $(x,X)$ with initial value $g$, the central and line solutions coincide in $k[[x,X]]$; in particular the common solution is constant in $X$ at $x=0$.
\end{proof}

For $c\in\Lambda$ the substitution $x\mapsto x+c$ acts coefficientwise on $k[x][[X]]$ and fixes $b$. Let $\sigma_{zc}g$ be the value at $(x,X)=(0,0)$ of the translated line solution. It satisfies the first relation defining $G$ and the condition at $o_0$, both $o_0$-entries being $\equiv1$ by \eqref{eq:gxhsheet} and uniqueness.

If $\sigma_{zc}g$ had period $n'$, so would the translated solution in the node ring (commutation with $s^{n'}$ and uniqueness), hence, by injectivity of the line chart and translating back, so would $g$. Thus $\sigma_{zc}g\in G$, and uniqueness at the node and the same injection give
\begin{equation}\label{eq:gxhshift}
               f_{\sigma_{zc}g,z}(X,x)=f_{g,z}(X,x+c)
\end{equation}
for each entry $f=W_{\epsilon i}$. Hence $\sigma_{z,-c}\sigma_{zc}=1$, so the $\sigma_{zc}$ permute $G$. Only translations on line charts are used; translating a formal central series by a nonzero constant need not make sense.

\subsubsection{The filtered ring}

\sectionopening{Here we define the filtered ring $S=\bigcup_{j\geq0}D_j$ and the truncations used in Section~\ref{sec:gxhscalar}.}

For $j\ge0$ let $D_j\subset\mathcal T^G$ consist of the arrays satisfying \eqref{eq:gxhcentral} and \eqref{eq:gxhline} at level $j$, equality of the two series at every intersection, and \eqref{eq:gxhshift}. Put $D_j=0$ for $j<0$ and $S=\bigcup_{j\ge0}D_j$. Since $D_jD_{j'}\subset D_{j+j'}$, $S$ is a reduced ring with a multiplicative increasing filtration.

The solutions $W(g)$ lie in $D_p$, and the diagonal elements $1,a,b,w$ lie in $D_1$: the top $x$-degree $\ell h$ of $w$ occurs only at $X$-orders $\ge1$, and the shift condition holds since $b(x+c)=b(x)$.

At order $M\ge1$ retain central entries modulo $x^{hM}$ and line entries modulo $X^M$. Impose the two degree bounds on retained coefficients, the shift at this precision on each line, and equality at the intersection modulo
\begin{equation}\label{eq:gxhbox}
                              (x^{hM},X^M).
\end{equation}
These finite vectors are the arrays of order $M$ at level $j$ (no lifting is assumed); products add levels.

\subsection{Reconstruction from the retained coefficients}\label{sec:gxhscalar}

\sectionopening{In this subsection, we recover the elements of $D_j$ from finitely many coefficients of the expansions in Section~\ref{sec:gxhsheets}.}

\subsubsection{Invariant polynomials}

\sectionopening{Here we identify the invariant arrays of Section~\ref{sec:gxhsheets} at levels $j<M$ with truncations of polynomials in $a,b,w$.}

Let $A_j$ be the span in $A$ of words of length at most $j$ in $1,a,b,w$.
\begin{lemma}\label{lem:gxhscalar}
For a single sheet fixed by all $\sigma_{zc}$ and $j<M$, the arrays of order $M$ at level $j$ are exactly the truncations of $A_j$. The representing polynomial $F\in A$ is unique and determined by the central coefficients $[x^i]$, $i\le hj$; if these are all divisible by $t^v$ ($v\ge0$), then $F\in a^vA$.
\end{lemma}
\begin{proof}
We construct the polynomial by increasing central order. Suppose the central coefficients below $x^i$ vanish, $i<hM$. By agreement modulo \eqref{eq:gxhbox}, $x^i\mid[X^m]f_z$ for $m<M$; by translation invariance $(x-c)^i\mid[X^m]f_z$ for all $c\in\Lambda$, hence $\prod_{c\in\Lambda}(x-c)^i$, of degree $\ell i$, divides it.

By \eqref{eq:gxhline}, $[X^m]f_z=0$ if $j+Qm<i$. Hence the coefficient $F_i(t)$ of $x^i$ vanishes at every $z\in Z$ to order at least
\[
         \min(M,s_i),\qquad
          s_i=\max\bigl(0,\lceil(i-j)/Q\rceil\bigr),
\]
since its Taylor coefficients at $z$ below this order are the coefficients just shown to vanish. Thus $(t^h-1)^{\min(M,s_i)}\mid F_i$. If $i>hj$, then $hs_i\ge h(i-j)/Q>i$ and $hM>i$, so $F_i=0$ by \eqref{eq:gxhcentral}.

For $i\le hj$ we have $s_i\le j<M$. Take $v=0$ if no divisibility is specified; otherwise we maintain divisibility by $t^v$ of the remaining coefficients through order $hj$. If $F_i\ne0$, write
\[
                 F_i=t^v(t^h-1)^{s_i}g(t),\qquad
                 \deg g\le m=i-v-hs_i ,
\]
the removed factors being coprime. The correction
\begin{equation}\label{eq:gxhcorrect}
                    b^i F_i(t)=a^v w^{s_i} b^m g(t)
\end{equation}
lies in $A$ since $b^m t^\nu=a^\nu b^{m-\nu}$ ($\nu\le m$), and has word length $\le v+s_i+m=i-Qs_i\le j$. Since $b\in x+x^2k[x]$, subtracting its truncation kills $F_i$ and preserves the divisibility and the order $M$ conditions. Once the central truncation is zero, the line argument with $i=hM$ kills the remaining line coefficients, since $j+Q(M-1)<hM$.

A nonzero element of $A_j$ has degree $\le hj$ in $a,b$, hence central order $\le hj$ by \eqref{eq:gxhab}; this gives uniqueness and the precision $x^{hj}$. Conversely $1,a,b,w\in D_1$, so their words of length $\le j$ satisfy all conditions at level $j$.
\end{proof}

For $f\in D_j$ put $\operatorname{tr}(f)=\sum_{g\in G} f_g\in\mathcal T$. It satisfies the single-sheet conditions since the $\sigma_{zc}$ permute $G$, and Lemma~\ref{lem:gxhscalar} for all $M>j$ gives one polynomial, determined by the low central coefficients. Consequently
\begin{equation}\label{eq:gxhtr}
                          \operatorname{tr}(D_j)\subset A_j .
\end{equation}
No division by $|G|$ occurs.

\subsubsection{Separating the sheet indices}

\sectionopening{Here we construct functions on the sheets of Section~\ref{sec:gxhsheets} whose products sum to $\delta_{gg'}$.}

\begin{lemma}\label{lem:gxhdelta}
There are finitely many pairs $u_i,v_i\in D_{C_0}$, for some $C_0\ge1$, with
\begin{equation}\label{eq:gxhdelta}
             \sum_i (u_i)_g(v_i)_{g'}=\delta_{gg'}
                    \qquad(g,g'\in G)
\end{equation}
in $\mathcal T$. In particular $f=\sum_i\operatorname{tr}(f u_i)v_i$ for $f\in S$.
\end{lemma}
\begin{proof}
Let $T_2\subset\mathcal T^{G\times G}$ be the image of $S\otimes_k S$ under $u\otimes v\mapsto (u_g v_{g'})_{g,g'}$, and $I_\Delta\subset T_2$ the ideal generated by the entries of the column $Y=(W_{\epsilon i}(g)-W_{\epsilon i}(g'))_{\epsilon,i}$. By \eqref{eq:gxhab} the two copies of each coefficient of \eqref{eq:gxhsheet} agree in $T_2$, so subtraction gives $Y=M_\Delta Y$ with all entries of $M_\Delta$ in $I_\Delta$, each difference on the right occurring to the power $Q\ge2$.

By the adjugate identity $d_\Delta=\det(1-M_\Delta)$ satisfies $d_\Delta I_\Delta=0$ and $d_\Delta\equiv1\bmod I_\Delta$. Hence $(d_\Delta)_{gg}=1$; for $g\ne g'$ some entry of $Y$ is nonzero at the origin, hence on every chart domain, so $(d_\Delta)_{gg'}=0$.

Writing a preimage of $d_\Delta$ as $\sum_iu_i\otimes v_i$ gives \eqref{eq:gxhdelta} for some $C_0$. Multiplying by $f_g$ and summing over $g$ gives the last assertion.
\end{proof}

\begin{proposition}\label{prop:gxhprecision}
Each $D_j$ is finite dimensional. Truncation to arrays of order $M$ and level $j$ is injective for $M>j+C_0$ and bijective for $M>j+3C_0$. If $f\in D_j$ satisfies
\begin{equation}\label{eq:gxhpadded}
           t^v\mid [x^i] f_{g,*}
              \qquad(g\in G,\ 0\le i\le h(j+C_0)),
\end{equation}
then $f\in a^v S$.
\end{proposition}
\begin{proof}
By \eqref{eq:gxhtr} and \eqref{eq:gxhdelta}, $f\mapsto(\operatorname{tr}(fu_i))_i$ injects $D_j$ into $\bigoplus_iA_{j+C_0}$, and by Lemma~\ref{lem:gxhscalar} the image is determined by the central coefficients $[x^i]$, $i\le h(j+C_0)$. Under \eqref{eq:gxhpadded} these are divisible by $t^v$, so $\operatorname{tr}(fu_i)\in a^vA$. This proves all but surjectivity.

Given an array $\bar f$ of order $M>j+3C_0$, the sheet sums of $\bar f$ times the truncated $u_i$ are single-sheet arrays of level $j+C_0$; by Lemma~\ref{lem:gxhscalar} they are truncations of $F_i\in A_{j+C_0}$, and $f=\sum_iF_iv_i\in D_{j+2C_0}$. It lifts $\bar f$ since \eqref{eq:gxhdelta} holds for arbitrary vectors, also after truncation.

To lower the level take $P'=p^e>2\ell C_0$. Then $\bar f^{P'}$ is a well-defined array of order $P'M$ at level $P'j$: the ideal \eqref{eq:gxhbox} maps into $(x^{hP'M},X^{P'M})$ under $P'$-th powers, and the degree bounds and translations are preserved.

The lift at order $P'M$ gives $f'\in D_{P'j+2C_0}$ with the truncation of $f^{P'}$. Both lie in $D_{P'(j+2C_0)}$ and $P'M>P'(j+2C_0)+C_0$, so $f'=f^{P'}$ by injectivity. At $X^{P'm}$ on each line this gives
\[
     \deg_x[X^m] f_{g,z}
        \le\ell(j+Qm)+2\ell C_0/P'<\ell(j+Qm)+1 .
\]
By integrality $\deg_x[X^m]f_{g,z}\le\ell(j+Qm)$; the central bound does not depend on the level.
\end{proof}

\subsection{The rank of the thickened cut}\label{sec:gxhtrace}

\sectionopening{In this subsection, we use the separation identity of Section~\ref{sec:gxhscalar} to compute the rank of $S$ over $A$ and describe reduction modulo powers of $a$.}

\subsubsection{Two powers of the thickening parameter}

\sectionopening{Here we apply the identity of Section~\ref{sec:gxhscalar} before and after Frobenius to compare $A\otimes_{A^P}S^P$ with $S$.}

\begin{proposition}\label{prop:gxhpowers}
The $A$-module $S$ is finite projective of constant rank $|G|$. For every power $P=p^e$, multiplication gives an isomorphism
\begin{equation}\label{eq:gxhpowers}
               A\otimes_{A^P} S^P \ \longrightarrow\ S .
\end{equation}
In particular $S$ is free over $S^P$ on the basis $a^i b^j$, $0\le i,j<P$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:gxhdelta} the $A$-linear maps $f\mapsto(\operatorname{tr}(f u_i))_{i\le m}$ and $(t_i)\mapsto\sum_i t_i v_i$ split $S$ off $A^m$. Over the fraction field of the central chart the idempotent $(\operatorname{tr}(u_iv_j))_{i,j}$ factors as $UV$ with $U=((u_i)_g)_{i,g}$, $V=((v_j)_g)_{g,j}$.

By \eqref{eq:gxhdelta}, $VU=1$ on the $|G|$ sheet coordinates, so the characteristic polynomial of $UV$ is
\[
                         Y^{m-|G|}(Y-1)^{|G|}.
\]
This identity holds over $A$ by injectivity. At every residue field the specialized idempotent has image of dimension $|G|$, the multiplicity of the root $1\ne0$, even if $p\mid|G|$.

Raising \eqref{eq:gxhdelta} to the power $P$ gives $f=\sum_i\operatorname{tr}(fu_i^P)v_i^P$, so \eqref{eq:gxhpowers} is surjective. As $S$ is reduced, $f\mapsto f^P$ is an isomorphism $S\to S^P$ carrying $A$ to $A^P$, so both sides of \eqref{eq:gxhpowers} are projective of rank $|G|$ over $A$.

The kernel is torsion free and vanishes over the fraction field, hence is zero. Since $k$ is perfect, $A$ is free over $A^P$ on $a^ib^j$ ($0\le i,j<P$), which gives the stated basis.
\end{proof}

Put $O=S/aS$. It is reduced: in the basis $a^ib^j$ over $S^p$, the coefficient of $1$ of an element of $aS$ lies in $a^pS^p$, since it comes only from $a\cdot a^{p-1}b^0$. Thus
\[
                        aS\cap S^p=a^p S^p ,
\]
and $f^p\in aS\Rightarrow f^p=a^pg^p\Rightarrow f=ag$ ($S$ reduced), i.e.\ Frobenius is injective on $O$.

For a given $P$ put $N_0=S/a^P S$. When mapping $O$ to $N_0$ we give $O$ the twisted scalars $\lambda\cdot[f]=[\lambda^{1/P} f]$; such twists preserve the dimensions of all filtered spaces. There are an injective $k$-algebra map and a free decomposition
\begin{equation}\label{eq:gxhaffinefree}
 \begin{split}
       \varphi:O&\longrightarrow N_0,\qquad [f]\longmapsto[f^P],\\
                 N_0&=\bigoplus_{0\le i,j<P}
                                    a^i b^j\,\varphi(O).
 \end{split}
\end{equation}
Indeed $f\mapsto f^P$ maps $O$ isomorphically onto $S^P/a^PS^P$; reducing the basis of Proposition~\ref{prop:gxhpowers} modulo $a^P\in A^P$ gives the decomposition, and the basis vector $1$ gives the injection. This is affine: no compatibility of the basis with degree bounds at infinity is claimed.

Specializing the idempotent at $a=0$ gives $\operatorname{rank}_{k[b]}O=|G|$. On this cut $w=-b^h$, so $\operatorname{rank}_{k[w]}k[b]=h$. Hence for $w_0=\varphi(w)$
\begin{equation}\label{eq:gxhrank}
            \operatorname{rank}_{k[w_0]}N_0=h\kappa,\qquad
                      \kappa=|G|P^2.
\end{equation}
The factor $P^2$ counts the exponents $i<P$ of $a$ and the residues modulo $P$ of the exponents of $b$; reducing the thick side at the outset would lose the first factor $P$.

\subsubsection{Exact divisibility at a prescribed level}

\sectionopening{Here we use the separation identity of Section~\ref{sec:gxhscalar} to detect divisibility by $a^v$ from the coefficients of degree at most $hj$.}

\begin{lemma}\label{lem:gxhcancellation}
For all $j,v\ge0$ we have
\[
                 D_j\cap a^v S=a^v D_{j-v}.
\]
In particular, for $f\in D_j$ membership in $a^vS$ is equivalent to $t^v\mid[x^i]f_{g,*}$ for all $g\in G$ and $0\le i\le hj$.
\end{lemma}
\begin{proof}
Since $a\ne0$ on every chart domain, $a$ is regular on $S$. If $f\in S$ and $af\in D_j$, then $[X^m](af)_{g,z}$ equals
\[
              z b [X^m]f_{g,z}+ b [X^{m-1}]f_{g,z}
\]
(the second term being $0$ for $m=0$). As $z\ne0$ and $\deg b=\ell$, induction on $m$ gives $\deg_x[X^m]f_{g,z}\le\ell(j-1+Qm)$, so $f\in D_{j-1}$ if $j\ge1$. If $j=0$, $f$ satisfies the line bounds of index $-1$; for $n>C_0$, $\operatorname{tr}(f^nu_i)$ satisfies the single-sheet bounds of index $0$ and the line bounds of index $C_0-n<0$, so its $X$-constant term vanishes on every line.

By Lemma~\ref{lem:gxhscalar} at all large orders it is a constant, hence $0$. Thus $f^n=0$ by \eqref{eq:gxhdelta}, so $f=0$. Iteration gives $D_j\cap a^vS=a^vD_{j-v}$.

The divisibility condition is necessary since $a=tb$. Conversely take a power $P'>h C_0$ of $p$. The central coefficients of $f^{P'}$ of orders $i\le h(P'j+C_0)$ are divisible by $t^{P'v}$, because only multiples of $P'$ occur and $h(P'j+C_0)<P'(hj+1)$. Proposition~\ref{prop:gxhprecision} yields $f^{P'}\in a^{P'v}S$. In the basis of Proposition~\ref{prop:gxhpowers} this membership on the $1$ coordinate gives $f^{P'}\in a^{P'v} S^{P'}$. Taking $P'$-th roots in $S$ gives $f\in a^v S$.
\end{proof}

\subsection{The exact dimension on the cut}\label{sec:gxhcount}

\sectionopening{In this subsection, we compute the eventual dimension of the filtered quotient in Section~\ref{sec:gxhtrace} by counting the independent conditions on the lines.}

The constants below may depend on $G$; they are absorbed into the choice of $P$ before any interval of the presentation is fixed.

\subsubsection{A choice of the separation bound}

\sectionopening{Here we bound the degree needed to separate the sheets in Section~\ref{sec:gxhscalar} in terms of the cyclic permutations.}

To make $C_0$ of Lemma~\ref{lem:gxhdelta} explicit, put
\[
          n_*=2|I|-2,\qquad n_*'=2(n'+3)-2,\qquad
          g_*=|G|=Q^{n_*}-Q^{n_*'} .
\]
Indeed the two $o_0$-entries equal $1$, each cycle of length $m$ of the index permutation on the remaining entries contributes $Q^m$ choices at the origin, and the solutions of period $n'$ are counted in the same way modulo $n'$. Moreover $W_{\epsilon i}\in D_1$ by \eqref{eq:gxhorigin}, since $pQ\le\ell$ and all later line corrections have negative weight.

To bound the tensor factors, put $Z_{\epsilon i}'=W_{1-\epsilon,s i}^Q$. In two-entry columns the equation is $W=(1-\mathcal N)Z'$ with
\[
  (\mathcal N Z')_i
       =c_i b^p\binom{1}{t}
                  \begin{pmatrix}t&-1\end{pmatrix}
                       Z'_{s^{-1}\pi i}.
\]
The entries of $\mathcal N$ lie in $A$ and have degree $\le p$, and $\mathcal N^2=0$ since $\begin{pmatrix}t&-1\end{pmatrix}\binom{1}{t}=0$. Thus $Z'=(1+\mathcal N)W$, and undoing the permutation expresses the coordinatewise $Q$-th power $W^{[Q]}$ $A$-linearly in $W$. The two $o_0$-coordinates of $W^{[Q]}$ depend only on the two $o_0$-coordinates of $W$, through an invertible $2\times2$ block; setting them equal to $1$, the remaining column $V$ satisfies
\[
                    V^{[Q]}=L V+c
\]
with $\det L\in k^\times$ and $\deg L_{ij}\le p$. For the difference $Y$ of these columns on two sheets,
\[
           \big(\operatorname{diag}(Y_i^{Q-1})-L\big)Y=0 .
\]
By the domain argument of Lemma~\ref{lem:gxhdelta}, $\det\bigl(\operatorname{diag}(Y_i^{Q-1})-L\bigr)/\det(-L)$ is the indicator of equal sheets. Expanding it with the entries of $A$ on the first factor gives tensor factors of level at most
\begin{equation}\label{eq:gxhC}
                            C_0=n_*(Q-1)
\end{equation}
on each side, since $p\le Q-1$ and each matrix entry, including its polynomial terms, is a sum of products of at most $Q-1$ elements of level one.

\subsubsection{Counting the independent restrictions}

\sectionopening{Here we count the restrictions modulo $a$ and use the divisibility result of Section~\ref{sec:gxhtrace} to pass to higher powers.}

For $r'\ge1$ let $D_{r',j}$ be the image of $D_j$ in $S/a^{r'}S$ ($D_{r',j}=0$ for $j<0$), and $B_j$ the space of arrays of order one at level $j$. By \eqref{eq:gxhshift} and uniqueness of the origins, $c\mapsto\sigma_{zc}$ is an action of $\Lambda$ on $G$ for each $z$. Put
\[
    T_*=\sum_{z\in Z}\#(G/\Lambda_z),\qquad
    \alpha_0=h g_*,\qquad \beta=T_*-\frac{Q\alpha_0}{2},
\]
where $G/\Lambda_z$ denotes the orbit set for this action on the line at $z$.

Explicitly,
\begin{equation}\label{eq:gxhorbit}
       T_*=\frac{hg_*}{Q}+
             (1-1/Q)\,Q^3\bigl(Q^n-Q^{n'}\bigr).
\end{equation}
Indeed, by \eqref{eq:gxhorigin}, $\sigma_{zc}$ adds $c_i z^\epsilon L_i D_z(c)$ to the $(\epsilon,i)$-entry. The additive map $\Lambda\to k$, $c\mapsto D_z(c)$, has kernel of size $Q$: its nonzero zeros satisfy $(c^p)^{Q-1}=z^2$, whose $Q-1$ roots $c^p$ satisfy $(c^p)^{Q^2-1}=z^{2(Q+1)}=1$, and $c\mapsto c^p$ permutes $\Lambda$.

Hence an orbit has size $\ell/Q=Q$ unless $c_iL_i=0$ for all $i$. In that exceptional case the index $o_1$ forces $z=1$, and at $z=1$ the condition is equality of the two entries at each cyclic index and at $o_1$, with no condition at $o_2$ beyond the recursion. This leaves $Q^n-Q^{n'}$ cyclic assignments (excluding shorter periods), $Q$ choices at $o_1$ and $Q^2$ at $o_2$, giving the fixed sheets in \eqref{eq:gxhorbit}.

\begin{lemma}\label{lem:gxhboxes}
For $j\ge h$ we have $\dim B_j=\alpha_0 j+\beta$. The kernel of the order one restriction on $D_j$ is $wD_{j-1}$ for $j\ge1$. If $M>j+3C_0$, then
\begin{equation}\label{eq:gxhboxlower}
       \dim D_j\ \ge\
          \alpha_0\left(Mj-\frac{M^2}{2}
                            +\frac{(1-Q)M}{2}\right)+T_* M .
\end{equation}
\end{lemma}
\begin{proof}
Fix an orbit of size $e$ on the line at $z$ and let $H\subset\Lambda$ be the stabilizer of a representative; the coefficient at $X^m$ on the orbit is determined by an $H$-invariant polynomial at the representative. Put $b_H(x)=\prod_{c\in H}(x-c)$, which is $H$-invariant. For $H$-invariant $F$, $b_H\mid F-F(0)$ with $H$-invariant quotient (translation and cancellation); by induction $k[x]^H=k[b_H]$. As $\deg b_H=\ell/e$, the coefficient has $e(j+Qm)+1$ parameters.

At order one the central parameters on each sheet are the coefficients $[x^i]$, $0\le i<h$, of degrees $\le i$ in $t$; at each origin they prescribe $h$ Taylor coefficients in $x$. On our orbit these are conditions at $e$ translates $c$ for a polynomial in $b_H$, and the values $b_H(c)$ are distinct since $b_H(x)-b_H(c)$ has degree $|H|$ and the $|H|$ distinct roots $c+H$.

The roots being simple, $b_H(x)-b_H(c)$ is a power series parameter at $x=c$. By the Chinese remainder theorem modulo $\prod_c(b_H-b_H(c))^h$, the $e$ lists of $h$ coefficients are arbitrary already for polynomials of degree $\le eh-1$ in $b_H$, which are allowed for $j\ge h$. Hence all $g_*h^2$ intersection equations are independent, and the dimension is
\[
               g_* h(h+1)/2+\alpha_0 j+T_*-g_*h^2
                        =\alpha_0 j+\beta .
\]

For general $M$ there are $g_* hM(hM+1)/2$ central parameters, $\sum_{m=0}^{M-1}(\alpha_0(j+Qm)+T_*)$ line parameters and $g_*h^2 M^2$ intersection equations; subtracting gives \eqref{eq:gxhboxlower} by Proposition~\ref{prop:gxhprecision}, without independence.

Let $f\in D_j$ have vanishing first restriction. Centrally $[x^i]f_*=0$ for $i<h$ and $(t^h-1)\mid[x^i]f_*$ for all $i$ (vanishing at the lines); dividing by $t^h-1$ and by $b^h=x^h(1-x^{\ell-1})^h$ preserves \eqref{eq:gxhcentral}. On each line $X\mid f_z$, and $x^h$ divides every coefficient by the vanishing central orders.

By \eqref{eq:gxhshift} on all sheets $b^h$ divides them, and after dividing by $b^h X$ the coefficient at $X^m$ has degree at most
\[
                  \ell(j+Q(m+1)-h)=\ell(j-1+Qm).
\]
Division by the unit $((z+X)^h-1)/X$ preserves this bound, and the agreements and shifts hold by cancellation in the chart domains and their intersection rings. Hence $f\in wD_{j-1}$. Conversely $wD_{j-1}\subset D_j$ has vanishing first restriction, and $w$ is injective on the chart domains.
\end{proof}

\subsubsection{An effective threshold}

\sectionopening{Here we derive an explicit threshold for the dimension formula from the separation bound of Section~\ref{sec:gxhscalar}.}

Put
\begin{equation}\label{eq:gxhc0}
 C=3C_0+1,\qquad
 L_*=\alpha_0(1+Qh+QC+C^2),\qquad
 c_0=h+L_*+2 .
\end{equation}
This bound is used only before rescaling.
\begin{proposition}\label{prop:gxhthreshold}
For $j\ge c_0-1$,
\begin{equation}\label{eq:gxhdimone}
                       \dim D_{1,j}=\alpha_0 j+\beta .
\end{equation}
For $j\ge c_0$, multiplication by $w$ induces an isomorphism
\begin{equation}\label{eq:gxhwbij}
            D_{1,j}/D_{1,j-1}\ \longrightarrow\
                            D_{1,j+1}/D_{1,j}.
\end{equation}
\end{proposition}
\begin{proof}
By Lemmas~\ref{lem:gxhcancellation} and~\ref{lem:gxhboxes}, for $j\ge1$
\[
 \dim D_j-\dim D_{j-1}=\dim D_{1,j}=\dim\operatorname{im}(D_j\to B_j),
\]
so $\epsilon_j=\alpha_0 j+\beta-\dim D_{1,j}\ge0$ for $j\ge h$. By Lemma~\ref{lem:gxhcancellation} the central coefficients at $t=0$ through $x^{hj}$ detect $D_{1,j}$, so $\dim D_{1,j}\le g_*(hj+1)$. Summing over $0\le j\le h-1$,
\[
                  \dim D_{h-1}\le \alpha_0 h(h-1)/2+g_* h.
\]
With $M=J+C$, \eqref{eq:gxhboxlower} bounds $\dim D_J$ below by
\[
     \alpha_0 J(J+1)/2+\beta J
                    +(\beta+\alpha_0/2)C-\alpha_0 C^2/2 .
\]
Consequently for every $J\ge h$,
\[
 \sum_{j=h}^J\epsilon_j
    \le g_* h-\beta(h-1)-(\beta+\alpha_0/2)C+\alpha_0 C^2/2
    \le L_* ,
\]
using $\beta\ge-Q\alpha_0/2$. Hence $\epsilon_j=0$ for some $j\in[h+1,h+L_*+1]$.

For $j\ge h+1$, $B_{j+1}=B_j+aB_j$: on the lines of an order one array $a$ acts as $zb$, raising the degree of every nonzero polynomial by $\ell$, so $a:B_j/B_{j-1}\to B_{j+1}/B_j$ is injective, and both sides have dimension $\alpha_0$ by Lemma~\ref{lem:gxhboxes}. Hence surjectivity of $D_j\to B_j$ implies that of $D_{j+1}\to B_{j+1}$ (lift both terms), and iteration proves \eqref{eq:gxhdimone}.

For $j\ge c_0$ let $f\in D_j$ and suppose $wf=e+ag$ with $e\in D_j$, $g\in S$. By cancellation $g\in D_j$. On restriction to order one we have $a\bar g=-\bar e$, and the same line degree argument gives $\bar g\in B_{j-1}$. Choose $g'\in D_{j-1}$ with this restriction. Write $g-g'=wu$ with $u\in D_{j-1}$ by Lemma~\ref{lem:gxhboxes}. Then $w(f-au)=e+ag'\in D_j$ has zero first restriction, so $f-au\in D_{j-1}$ by that lemma and cancellation of $w$. This proves injectivity in \eqref{eq:gxhwbij}, and the dimensions agree by \eqref{eq:gxhdimone}.
\end{proof}

\subsection{The two filtered cuts}\label{sec:gxhfiltered}

\sectionopening{In this subsection, we rescale the filtration of Section~\ref{sec:gxhcount} and compare the cuts defined by $a$ and $a^P$.}

\subsubsection{Rescaling the thick cut}

\sectionopening{Here we choose a power $P$ above the threshold in Section~\ref{sec:gxhcount} and group $P$ consecutive degrees into one step (Lemma~\ref{ed:rescaled-quotients}).}

Let $r'\ge2$. Lemma~\ref{lem:gxhcancellation} gives short exact sequences
\begin{equation}\label{eq:gxhcuts}
  0\longrightarrow D_{r'-1,j-1}\xrightarrow{a}
             D_{r',j}\longrightarrow D_{1,j}\longrightarrow0 .
\end{equation}
Indeed a representative of an element of the kernel lies in $D_j\cap aS=aD_{j-1}$, and injectivity is cancellation in $S$. The maps from the sequence at $j-1$ being injective, the induced sequences of successive quotients are exact, and comparing them via $w$ gives by induction on $r'$
\[
       w:D_{r',j}/D_{r',j-1}\ \longrightarrow\
                D_{r',j+1}/D_{r',j}
       \quad\text{is bijective for }j\ge c_0+r'-1 .
\]
The base case is \eqref{eq:gxhwbij}, and on the left of \eqref{eq:gxhcuts} one uses $j-1\ge c_0+(r'-1)-1$.

For this $d$ fix
\begin{equation}\label{eq:gxhpchoice}
              P=p^e>c_0+3C_0+3 .
\end{equation}
Take $O,N_0,\varphi$ as in \eqref{eq:gxhaffinefree} for this $P$, write $a_0=a^P$, $w_0=w^P$ (also for their images), and put
\[
         S^0_j=D_{Pj}\subset S,\qquad E_j=D_{P,Pj}\subset N_0 .
\]
\begin{lemma}\label{ed:rescaled-quotients}
For $j\ge3$, multiplication induces an isomorphism $w_0:E_j/E_{j-1}\xrightarrow{\sim}E_{j+1}/E_j$.
\end{lemma}
\begin{proof}
Filter $E_j/E_{j-1}$ by the steps $D_{P,i}/D_{P,i-1}$, $P(j-1)<i\le Pj$, and $E_{j+1}/E_j$ by the steps shifted by $P$. Since $P(j-1)+1\ge2P+1>c_0+P-1$, on each step $w^P$ is a composite of $P$ isomorphisms; induction on the steps gives the assertion.
\end{proof}

For $j\ge0$ saturate by setting
\begin{equation}\label{eq:gxhsat}
 \begin{split}
    N^0_j&=\{f\in N_0:\ w_0^n f\in E_{j+n}
                                     \text{ for some }n\ge0\},\\
    F_j&=\{f\in O:\ w^n f\in D_{1,j+n}
                                     \text{ for some }n\ge0\}.
 \end{split}
\end{equation}
Put $N^0_j=F_j=0$ for $j<0$. Both filtrations are increasing, exhaustive and multiplicative (take a common exponent for sums, add exponents for products), and
\[
      N^0_j=E_j\quad(j\ge3),\qquad
      F_j=D_{1,j}\quad(j\ge c_0).
\]
Indeed, if $f$ has least level $l>j$ in either range, injectivity on successive quotients shows that $w_0^nf$, resp.\ $w^nf$, has least level $l+n>j+n$; so saturation adds nothing. Moreover $\dim_kN^0_j,\dim_kF_j<\infty$ for all $j$ (for small $j$ by inclusion), and raising the defining inclusion of $F_j$ to the $P$-th power gives $\varphi(F_j)\subset N^0_j$.

In particular $S^0_j\to N^0_j$ is surjective for $j\ge3$, with kernel $a_0S^0_{j-1}$ for all $j\ge0$ by Lemma~\ref{lem:gxhcancellation}, and \eqref{eq:gxhcuts}, \eqref{eq:gxhdimone} give
\begin{equation}\label{eq:gxhthickdim}
 \begin{split}
    \dim N^0_j&=\sum_{i=0}^{P-1}\dim D_{1,Pj-i}\\
              &=h\kappa j+P\beta-\alpha_0 P(P-1)/2
                                      \qquad(j\ge3),
 \end{split}
\end{equation}
using $Pj-(P-1)>c_0$. The slope agrees with \eqref{eq:gxhrank}.

\subsubsection{Strict multiplication at low levels}

\sectionopening{Here we use the divisibility criterion of Section~\ref{sec:gxhtrace} to show that $wf\in F_{j+1}$ implies $f\in F_j$.}

Evaluation at $t=0$ on the central charts gives ring maps
\[
                  \rho_g:O\longrightarrow k[[x]]\qquad(g\in G).
\]
They are jointly injective by Lemma~\ref{lem:gxhcancellation} with $v=1$, and $\rho_g(w)=-b^h\in x^hk[[x]]\setminus\{0\}$, so $w$ is regular on $O$. Each $\rho_g(F_0)$ is a finite-dimensional $k$-algebra in a domain, hence equals $k$; so $wf\in F_0\Rightarrow f=0$. With \eqref{eq:gxhsat} this gives
\begin{equation}\label{eq:gxhstrict}
               wf\in F_{j+1}\ \Longrightarrow\ f\in F_j
                                          \qquad(j\in\mathbb Z).
\end{equation}

Reduction $N_0\to O$ modulo $a$ maps $N^0_0$ into $F_0$ (an exponent $n$ for $N^0_0$ gives the exponent $Pn$ for $F_0$), and this ring map is injective: otherwise a nonzero element of the kernel is $a^if\bmod a^P$ with $1\le i<P$ and $\bar f\ne0$ in $O$; choose $n\ge1$ as in \eqref{eq:gxhsat}.

A representative in $D_{Pn}$ of $w^{Pn}a^i f$ modulo $a^P$ lies in $a^i S$, hence by cancellation its quotient by $a^i$ lies in $D_{Pn-i}$. Modulo $a$ this gives
\[
                w^{Pn}\bar f\in D_{1,Pn-i}\subset F_{Pn-1},
\]
contradicting \eqref{eq:gxhstrict} applied $Pn$ times. The image is all of $F_0$: $\varphi(F_0)$ reduces to $\{f^P:f\in F_0\}$, and $f\mapsto f^P$ is bijective on the finite-dimensional reduced algebra $F_0$ ($k$ perfect).

By \eqref{eq:gxhaffinefree}, $w_0$ is regular on $N_0$. If $w_0f\in N^0_0$, its reduction lies in $F_0$ and has zero constant term on every branch, hence is $0$, and the injection gives $w_0f=0$. Thus also
\begin{equation}\label{eq:gxhstrictthick}
              w_0 f\in N^0_{j+1}\ \Longrightarrow\ f\in N^0_j
                                      \qquad(j\in\mathbb Z).
\end{equation}
For $j\ge0$ this follows by increasing an admissible exponent by one.

\subsection{Extraction of two coefficients under Frobenius}\label{sec:gxhsplit}

\sectionopening{In this subsection, we extract the first and last coefficients in a Frobenius expansion to bound the degrees of generators for the filtrations of Section~\ref{sec:gxhfiltered}.}

We bound the generator degrees of $F$ independently of $d$ using the last coefficient in a power basis; the first coefficient controls integral functions at infinity.

\subsubsection{Components and root coefficients}

\sectionopening{Here we reduce the power basis of Section~\ref{sec:gxhtrace} modulo $a$ and describe the expansion $f=\sum_{i=0}^{p-1}b^iH_i^p$ on the components.}

For the power $p$, quotienting the basis in Proposition~\ref{prop:gxhpowers} by $a$ gives
\begin{equation}\label{eq:gxhoneexp}
       f=\sum_{i=0}^{p-1}b^i H_i^p\quad(f\in O),\qquad H_i\in O
                                      \quad\text{unique}.
\end{equation}
Indeed terms with positive $a$-exponent vanish, and the coefficients in $S^p$ are determined modulo $a^pS^p$ since $a\cdot a^{p-1}=a^p\cdot1$. The scalar convention of \eqref{eq:gxhaffinefree} plays no role.

Put $I_g=\ker\rho_g$. Since $b=x-x^\ell$ is a parameter of $k[[x]]$ (solve for $x$ recursively), the images of the terms of \eqref{eq:gxhoneexp}, as series in $b$, have exponents in distinct classes modulo $p$. Thus $f\in I_g\Rightarrow H_i\in I_g$ for all $i$, so $I_g=I_g^2$. As $O$ is finite projective over $k[b]$, $I_g$ is a finite module (for a submodule of $k[b]^r$ lift a generator of its first coordinate ideal and induct on $r$). The determinant argument of Lemma~\ref{lem:gxhdelta} for generators of $I_g$ gives $e_g$ with $e_g\equiv1\bmod I_g$ and $e_gI_g=0$; hence $e_g^2=e_g$ and $e_gO\simeq O/I_g$ is a domain.

If $e_ge_{g'}\ne0$, then $e_ge_{g'}=e_g=e_{g'}$ (compute in the domains $e_gO$, $e_{g'}O$). So the distinct $e_g$ are orthogonal idempotents, with sum $1$ by joint detection. Write
\begin{equation}\label{eq:gxhbranches}
                       O=\prod_\lambda O_\lambda
\end{equation}
for the resulting finite product of domains (several $g$ may detect the same factor). Each $O_\lambda$ is finite over $k[w]$, and $b$ is transcendental in $O_\lambda$ via $O_\lambda\hookrightarrow k[[x]]$.

\subsubsection{Degree estimates without intermediate rounding}

\sectionopening{Here we estimate the degrees of the iterated coefficient maps on the filtered spaces of Section~\ref{sec:gxhfiltered} before rounding to integers.}

Define additive maps $\tau(f)=H_0$, $\sigma(f)=H_{p-1}$ by \eqref{eq:gxhoneexp}. Both satisfy $\psi(v^p f)=v\psi(f)$, and for $P'=p^e$ iteration gives
\begin{equation}\label{eq:gxhrootmaps}
     \tau^e(v^{P'})=v,\qquad
     \sigma^e(b^{P'-1}v^{P'})=v ,
\end{equation}
since all base-$p$ digits of $P'-1$ equal $p-1$. Put
\[
                     B_\tau=h-1/\ell,\qquad B_\sigma=Q-1/\ell .
\]
\begin{lemma}\label{lem:gxhrootloss}
For $\psi=\tau,\sigma$, any $n\ge0$ and $e\ge1$,
\begin{equation}\label{eq:gxhrootloss}
       \psi^e(F_n)\subset
             F_{\left\lceil(n+(P'-1)B_\psi)/P'\right\rceil}.
\end{equation}
\end{lemma}
\begin{proof}
First take a lift in $D_n$. On $S$ let $\tau,\sigma$ be the $p$-th root of the coefficient of $a^0b^0$, resp.\ $a^0b^{p-1}$, in the basis over $S^p$; these reduce to the given maps on $O$. On a line set
\[
                 \Delta=(z+X)\partial_X,\qquad \nabla=b\partial_x .
\]
Since $\partial_x b=1$, $\Delta$ and $\nabla$ act on $a^i b^m H^p$ by $i$ and $i+m$. Thus $1-\Delta^{p-1}$ removes the terms with $i\ne0$. To obtain the $p$-th power of the desired coefficient apply next
\[
                  1-\nabla^{p-1}\quad\text{for }\tau,\qquad
                  \partial_x^{p-1}/(p-1)!\quad\text{for }\sigma .
\]
For $\sigma$: $\partial_x^{p-1}b^m$ equals $(p-1)!$ for $m=p-1$ and $0$ for $m<p-1$, and the other factors are $p$-th powers. All these operations act on line entries of an already defined global coefficient.

Allow real levels $\lambda$ in \eqref{eq:gxhline}. Then $\Delta$ raises the level by at most $Q$ (order $m+1$ contributes to order $m$), $\nabla$ by at most $1-1/\ell$, and $\partial_x$ lowers it by $1/\ell$ on surviving terms. Hence the final $p$-th power has level $\le\lambda+(p-1)B_\psi$.

Reading the coefficient at $X^{pm}$, the root has real level $\le(\lambda+(p-1)B_\psi)/p$; the central bound holds since the root lies in $S$. Iterating before rounding gives \eqref{eq:gxhrootloss} with $D_{1,n}$ in place of $F_n$.

If $w^m f\in D_{1,n+m}$, then $w^{P'm} f\in D_{1,n+P'm}$, and $\psi^e(w^{P'm}f)=w^m\psi^e(f)$ shifts the target index by exactly $m$; saturation gives \eqref{eq:gxhrootloss}.
\end{proof}

\subsubsection{Filtered bases of bounded degrees}

\sectionopening{Here we construct bases over $k[w]$ and $k[w_0]$ adapted to the two filtrations of Section~\ref{sec:gxhfiltered}.}

\begin{proposition}\label{prop:gxhfree}
There are $k[w]$-basis elements $f_i$ of $O$ of levels $0\le e_i\le h$ and $k[w_0]$-basis elements $n_i$ of $N_0$ of levels $0\le e_i'\le3$ with
\begin{equation}\label{eq:gxhfree}
 \begin{split}
       F_j&=\bigoplus_{i,\ 0\le m\le j-e_i} k w^m f_i ,\\
       N^0_j&=\bigoplus_{i,\ 0\le m\le j-e_i'} k w_0^m n_i
                         \qquad(j\in\mathbb Z).
 \end{split}
\end{equation}
The numbers of basis elements are respectively $\alpha_0$ and $h\kappa$.
\end{proposition}
\begin{proof}
Choose finite $k[w]$-generators of $O$ in some $F_E$, and $P'=p^e$ with $E\le h+(P'-1)/\ell$. For $v\in O$ expand $b^{P'-1}v^{P'}$ as a combination of the generators with coefficients monomials $w^m$, and apply $\sigma^e$; the result is $v$ by \eqref{eq:gxhrootmaps}. Terms with $m\ge P'$ map into $wO$, and the others have level $\le E+P'-1$, where
\[
           E+P'-1+(P'-1)(Q-1/\ell)\le P'h .
\]
So $O=F_h+wO$ by \eqref{eq:gxhrootloss}. For $j\ge h$ and $f\in F_{j+1}$ write $f=f_0+wf_1$ with $f_0\in F_h$; then $wf_1\in F_{j+1}$, so $f_1\in F_j$ by \eqref{eq:gxhstrict}. Hence $F_{j+1}=F_j+wF_j$ for $j\ge h$.

For $j\ge3$, surjectivity on successive quotients of $E$ and $N^0_i=E_i$ ($i=j,j+1$) give $N^0_{j+1}=N^0_j+w_0N^0_j$. By \eqref{eq:gxhstrict} and \eqref{eq:gxhstrictthick}, $w$ and $w_0$ act injectively on successive quotients. In each successive quotient lift a basis of a complement of the image of the preceding one.

These complements vanish in degrees $>h$, resp.\ $>3$. By induction the lifts and their images under powers of $w$, resp.\ $w_0$, give bases of all successive quotients; this gives \eqref{eq:gxhfree}, and exhaustion gives the free bases. The counts follow from \eqref{eq:gxhrank} and its proof.
\end{proof}

\subsubsection{A uniform denominator at infinity}

\sectionopening{Here we use the saturated filtration of Section~\ref{sec:gxhfiltered} to bound the denominators of integral functions at $w=\infty$.}

Put $z_\infty=1/w$ and consider
\[
  A_\infty=\bigcup_{m\ge0} z_\infty^m F_m
      =\bigoplus_i k[z_\infty]\,z_\infty^{e_i} f_i
                         \subset O[1/w].
\]
The union is increasing and is a ring since $F$ is multiplicative; the direct sum follows from \eqref{eq:gxhfree}, and $A_\infty[1/z_\infty]=O[1/w]$ by exhaustion. For $f\in O$, $m\ge0$,
\begin{equation}\label{eq:gxhinfty}
                    z_\infty^m f\in A_\infty
                           \quad\Longleftrightarrow\quad f\in F_m .
\end{equation}
For $\Rightarrow$, write $z_\infty^mf=z_\infty^{m+n}f'$ with $f'\in F_{m+n}$; then $w^nf=f'$, so $f\in F_m$ by \eqref{eq:gxhstrict}.

\begin{lemma}\label{lem:gxhdenom}
Every element $v\in A_\infty[1/z_\infty]$ integral over $A_\infty$ satisfies $z_\infty^h v\in A_\infty$. This remains true after localizing both rings by polynomials in $z_\infty$ nonvanishing at zero.
\end{lemma}
\begin{proof}
Choose $D\ge0$ with $z_\infty^D A_\infty[v]\subset A_\infty$ by clearing denominators on the powers below the degree of a monic relation. Write $v=z_\infty^m f$, $f\in O$, $m\ge0$. By \eqref{eq:gxhinfty}, $f^{P'}\in F_{mP'+D}$ for every $P'=p^e$. With $P'>\ell D$ use $\tau^e$ in \eqref{eq:gxhrootloss}. Since $D+(P'-1)(h-1/\ell)\le hP'$, we obtain $f\in F_{m+h}$.

Hence $z_\infty^hv=z_\infty^{m+h}f\in A_\infty$ by \eqref{eq:gxhinfty}. For the localized version multiply $v$ by a polynomial unit $s$ of the localization so that $sv$ and its monic equation (whose $i$-th lower coefficient is multiplied by $s^i$) have denominators in $z_\infty$ only.

A further polynomial factor makes the equation hold before localization; apply the first part and divide by the unit.
\end{proof}

\subsection{Distinct Hermitian points on every component}\label{sec:gxhpoints}

\sectionopening{In this subsection, we use the cyclic permutations of Section~\ref{sec:gxhsheets} to construct distinct points of the Hermitian curve over each component of the cut.}

We use the cyclic indices in \eqref{eq:gxhsheet}; the number of points they provide allows a common finite choice of directions in dimension $d$. Write
\[
               \mathcal X(v)=v-v^{Q^2},\qquad
               \mathcal D_v(z)=z^{Q^2}-\mathcal X(v)z^Q-z .
\]
The map $\mathcal D_v$ is additive, and its powers are compositions.
\begin{proposition}\label{prop:gxhpoints}
On every domain $O_\lambda$ in \eqref{eq:gxhbranches} there are $r=5^d$ pairs $(v_i,\eta_i)$ such that
\begin{equation}\label{eq:gxhpoints}
       \eta_i^Q+\eta_i=v_i^h,\qquad
       \mathcal X(v_i)\in b^p O_\lambda^\times,\qquad
                 w\text{ is integral over } k[v_i].
\end{equation}
The elements $\mathcal X(v_i)$ are pairwise distinct. In particular all $v_i$ and $\eta_i$ are nonconstant.
\end{proposition}
\begin{proof}
Work in $O_\lambda$ with a detecting central branch. Put $\xi=b^p$ and let $A_i$ be the image of $W_{0i}$. Writing $b^pt^j=a^jb^{p-j}$ and setting $a=0$, \eqref{eq:gxhsheet} becomes
\[
             W_{1i}=A_{s i}^Q,\qquad
             A_i=A_{s^2 i}^{Q^2}+c_i\xi A_{\pi i}^Q .
\]
In particular for $u=A_{o_1}$ and $\eta'=A_{o_2}$,
\[
                \mathcal X(u)=\xi,\qquad
                \mathcal X(\eta')=\xi u^Q .
\]
Hence $\eta'^Q+\eta'-u^h$ is fixed by $Q$-th powers, its difference with its $Q$-th power being $\mathcal X(\eta')-u^Q\mathcal X(u)=0$; in the domain it therefore lies in $k$ (factor $Z^Q-Z$). Subtracting from $\eta'$ some $c\in k$ with $c^Q+c$ equal to this constant gives $\eta$ with $\eta^Q+\eta=u^h$.

On the cyclic indices $A_i=(1+\mathcal D_u)A_{i-2}$; since $1$ commutes with $\mathcal D_u$ and $p=0$ in $O_\lambda$,
\[
              A_i-A_{i-2p^j}
                    =\mathcal D_u^{p^j} A_{i-2p^j}.
\]
The left side vanishes for $j=r+1$ (as $2p^{r+1}=n$), but not identically for $j=r$, since otherwise $W_{1i}=A_{si}^Q$ would give period $n'$ on both lists, contrary to the primitive origin on our branch. Choose an entry on which $\mathcal D_u^{p^r}$ is nonzero and let $Y$ be its last nonzero iterate under $\mathcal D_u$. Since $p^r\ge r$,
\begin{equation}\label{eq:gxhtorsion}
           Y=\mathcal D_u^r Z\ne0,\qquad \mathcal D_u Y=0
\end{equation}
for some $Z$ in the domain.

One step: let $Y=\mathcal D_v^m Z\ne0$, $\mathcal D_v Y=0$, $m\ge1$. For $t=Y^{Q-1}$, dividing $\mathcal D_vY=0$ by $Y$ gives
\[
                         t(t^Q-\mathcal X(v))=1 .
\]
Thus $t$ is a unit; put $a'=1/t$, $v'=v^Q+t$. Then
\begin{equation}\label{eq:gxhstep}
 \begin{split}
          (v'-v^Q)((v')^Q-v)&=1,\\
           \mathcal X(v')&=t-(a')^Q=t^{1-Q}\mathcal X(v).
 \end{split}
\end{equation}
Indeed $(v')^Q=v+a'$. If $\eta^Q+\eta=v^h$ and $c^Q+c=1$ in $k$, then $vv'-\eta+c$ solves the Hermitian equation over $v'$, by the first equality of \eqref{eq:gxhstep}. Also $v$ satisfies the monic equation
\[
                   (Z^Q-v')(Z-(v')^Q)-1=0 .
\]
Hence integrality of $w$ passes from $k[v]$ to $k[v']$: $k[v',v]$ is finite over $k[v']$, $k[v',v,w]$ over $k[v',v]$, and the determinant of multiplication by $w$ on finitely many generators gives a monic equation. Initially $w=-b^h$ with $b^p=\mathcal X(u)$.

To pass the torsion relation to $v'$, put
\[
                  F(Z)=Z^Q-tZ,\qquad G'(Z)=Z^Q+a'Z .
\]
Expanding gives $\mathcal D_v=G'F$ and $\mathcal D_{v'}=FG'$. Set $Y'=\mathcal D_{v'}^{m-1} F(Z)$. Then $G'(Y')=Y\ne0$ and $\mathcal D_{v'}Y'=F(Y)=0$. In particular $t'=(Y')^{Q-1}$ is a unit, and
\begin{equation}\label{eq:gxhtunit}
                          t'(t'+1/t)^{Q-1}=t
\end{equation}
follows from $G'(Y')=Y$. Starting at \eqref{eq:gxhtorsion} we obtain $v_0=u,v_1,\ldots,v_r$ and units $t_0,\ldots,t_r$, with all the assertions of \eqref{eq:gxhpoints} for these points.

Distinctness: $t_0$ is transcendental since $t_0^Q-1/t_0=\xi$. In an extension of the fraction field take $T_0^{Q^r}=1/t_0$. Put
\[
           l_i=Q^{r-i},\qquad \mathscr R_i=T_0^{l_i}t_i .
\]
Here $\mathscr R_0=1$, and \eqref{eq:gxhtunit} becomes
\[
          \mathscr R_{i+1}\bigl(\mathscr R_{i+1}+T_0^{l_i+l_{i+1}}/\mathscr R_i\bigr)^{Q-1}
                             =\mathscr R_i .
\]
Inductively these monic equations adjoin to $k[T_0]$ integral elements $\mathscr R_{i+1}$ which are units (the product on the left is the unit $\mathscr R_i$), giving a ring $R'$ finite over $k[T_0]$ with $R'/T_0R'\ne0$; otherwise $1/T_0$ would be integral over $k[T_0]$, which fails on setting $T_0=0$ in a cleared monic equation. Now
\[
             T_0^{Q l_i}\mathcal X(v_i)
                 =\mathscr R_i^Q-T_0^{(Q+1)l_i}\mathscr R_i^{-1}
\]
has unit image in $R'/T_0R'$. If $\mathcal X(v_i)=\mathcal X(v_{i'})$ with $l_i<l_{i'}$, multiplying by $T_0^{Ql_{i'}}$ would make one of these images zero. This proves distinctness; take $i=1,\ldots,r$. Finally $v_i$ is nonconstant by the second assertion of \eqref{eq:gxhpoints}, since $\mathcal X(v_i)\ne0$ vanishes at the central origin, and so is $\eta_i$ by the Hermitian equation.
\end{proof}

The choices on all components combine via \eqref{eq:gxhbranches}. The scalar twist of \eqref{eq:gxhaffinefree} preserves constants, and the equations defining the points have prime-field coefficients. No separability at infinity is used.

\subsection{Six coordinates and two commuting actions}\label{sec:gxhprod}

\sectionopening{In this subsection, we combine the two filtered algebras of Section~\ref{sec:gxhfiltered} with the coordinate ring of the Hermitian curve to obtain six homogeneous coordinates.}

\subsubsection{The second curve}

\sectionopening{Here we identify the two affine charts of the Hermitian curve used in Section~\ref{sec:gxhpoints} and compute its homogeneous pieces.}

Let $H$ be the plane curve
\[
                     U^h=Y^Q Z+Y Z^Q .
\]
On $Z\ne0$ put $u=U/Z$, $y=Y/Z$; the coordinate ring
$H_{\rm aff}=k[u,y]/(u^h-y^Q-y)$ is a domain. Indeed monic factors of $u^h-y^Q-y$ over $k(y)$ have coefficients integral over $k[y]$, hence in $k[y]$; modulo $y$ two nonconstant factors would be positive powers of $u$, forcing $y^2\mid y^Q+y$.

This holds over any extension field of $k$. The only point at infinity is $o=[0:1:0]$, with coordinates $U/Y,Z/Y$ satisfying the analogous equation. The two charts are free over the charts of the line $[Z:Y]$ on $(U/Z)^i$, resp.\ $(U/Y)^i$, $0\le i\le Q$; by freeness their intersection is dense in each, so $H$ is integral. It is smooth, the derivative in $y$, resp.\ $Z/Y$, being a unit.

Let $h_2=\mathcal O_H(1)$ be the pullback of $\mathcal O(1)$ from the line; its sections $Z,Y$ have no common zero. In the affine trivialization put
\begin{equation}\label{eq:gxhhbasis}
       D^H_j=H^0(H,jh_2)
          =\bigoplus_{0\le i\le Q,\ 0\le m\le j-i}k u^i y^m .
\end{equation}
Indeed the two chart bases differ by the factors $y^{-i}$, so $\mathcal O_H$ has direct image $\bigoplus_{i=0}^Q\mathcal O(-i)$; on the line, $H^0(\mathcal O(j-i))$ has basis $y^m$, $0\le m\le j-i$, and $H^1(\mathcal O(j-i))$ has basis the Laurent monomials $y^m$, $j-i<m<0$. Thus $H^1(H,jh_2)=0$ for $j\ge Q$, and
\begin{equation}\label{eq:gxhhsize}
                     \dim D^H_j=h(j+1)-Qh/2\qquad(j\ge Q).
\end{equation}

\subsubsection{Conventions on filtered spaces and their coordinates}

\sectionopening{Here we pair equal degrees in the filtrations of Section~\ref{sec:gxhfiltered} and in the homogeneous coordinate ring of the Hermitian curve.}

For a multiplicative filtration $E$ write
\[
       [E]=\bigoplus_{j\ge0}E_j,\qquad
       \widehat E=\bigoplus_{j\ge0}E_j\otimes_k D^H_j .
\]
Elements keep their degree; thus $1$ as a degree-one coordinate differs from the identity in degree zero. The hat (diagonal algebra) is used also for filtered modules, and the complex of localizations is called the covering complex. A graded space is good from $c$ on a list of degree-one coordinates if its grades are finite dimensional and its covering complex, augmented by the space, is exact in grades $j\ge c$; by Lemma~\ref{lem:gfreg} this is the regularity criterion from $c$. Shifts: $M(l)_j=M_{j+l}$.

The following localization facts are used also on the finite charts of the presentation.
\begin{lemma}\label{lem:gxhgood}
\leavevmode
\begin{enumerate}
\item Suppose a filtered module has finite levels and its list of coordinates contains the degree-one inclusion of consecutive levels and an element $z$ inducing bijections $E_j/E_{j-1}\to E_{j+1}/E_j$ for $j\ge c$. Then $[E]$ is good from $c-1$.
\item Suppose $M$ has finite grades, a degree-one coordinate $z$ is injective on it, and $M/zM$ is good from $c$. Then $M$ is good from $c-1$.
\item For two graded modules good from $c,c'$ on respective finite lists, the diagonal tensor product with all paired coordinates is good from $\max(c,c')$.
\end{enumerate}
\end{lemma}
\begin{proof}
(2) Localization is exact, so $0\to M(-1)\xrightarrow{z}M\to M/zM\to0$ shows that $z$ induces isomorphisms from grade $j-1$ to grade $j$ on the augmented cohomology for $j\ge c$. After inverting $z$ the complex is contractible (insert the index of $z$), so each class is killed by a power of $z$ and vanishes in the range of these isomorphisms.

(1) Apply (2) to the inclusion coordinate. On the quotient $z$ induces bijections from grade $c$ on, also after localizing at other coordinates (numerators only move to higher degrees), so adjoining or removing $z^{-1}$ gives isomorphisms on the intersections. Inserting that index, using the inverse isomorphisms on the corresponding summands, contracts the augmented complex of the quotient.

(3) For a nonempty set of pairs, the localized grade $j$ is the tensor product of the localized grades $j$ for the two projections of the set: write each localization as the direct limit over powers of the product of its coordinates, and take common powers of the product over the pairs in the two directed systems. The exponents of each projected coordinate grow at least linearly, so these stages represent all elements and detect all equalities, compatibly with adding pairs.

The complex indexed by nonempty sets of pairs has the same cohomology as the total complex of the two individual covers. To see this, add two lists of nonempty subsets, one in each individual index set, to the list of pairs. Use the tensor of the two localizations obtained by adjoining each individual subset to the corresponding projection. For fixed pairs the augmentations in the individual list directions are equivalences by inserting a projected index already inverted. For fixed individual subsets the augmentation in the pair direction is an equivalence by inserting any pair from their product. The differentials use alternating signs and the usual signs of total complexes. Computing in these directions successively, which is legitimate for bounded complexes by the finite filtration by the other degrees, compares the augmentations as well as the cohomology.

Over $k$ each individual complex is the sum of its cohomology and contractible pieces (choose complements to cycles and boundaries), so in the asserted range the cohomology is, via the augmentation, the tensor product of the original grades in degree zero. 
\end{proof}

\subsubsection{The order and its module}

\sectionopening{Here we define the order and the module on which the two algebras of Section~\ref{sec:gxmnetwork} act by commuting operators.}

Use the following ordered lists in degree one on $[S^0],[N^0],[F]$ respectively,
\[
                 (1,w_0,a_0),\qquad (1,w_0,0),\qquad (1,w,0).
\]
Pair them in the given order with $(1,y)$ on $[D^H]$, taking both entries for each first coordinate in turn. The resulting coordinates $y_0,\ldots,y_5$ define the central action of $R_0$. Write $\pi:S\to N_0$ for reduction and use the same letter on the induced graded maps. We define
\begin{equation}\label{eq:gxhalgebras}
 \begin{gathered}
        I_\pi=\ker\bigl(\widehat{S^0}\to\widehat{N^0}\bigr),
        \qquad \mathfrak R_d=\widehat F,\\
        \mathfrak L_d=
          \begin{pmatrix}\widehat{S^0}&\widehat{S^0}\\
                              I_\pi&\widehat{S^0}\end{pmatrix},
        \qquad N=\widehat{N^0}(Q).
 \end{gathered}
\end{equation}
The first list acts on $\mathfrak L_d$ by scalar matrices. The ring $\mathfrak L_d$ acts on $N$ by $\pi$ of the top left entry and multiplication, which is multiplicative since $\pi(I_\pi)=0$; $\mathfrak R_d$ acts by $\varphi\otimes1$ and multiplication, which preserves the grading by \eqref{eq:gxhsat} (with the scalars of \eqref{eq:gxhaffinefree}).

Both are left actions, commuting since the target is commutative, and they agree on $R_0$ since $\pi(a_0)=0$ and $\varphi(w)=\pi(w_0)$.

\begin{proposition}\label{prop:gxhalgebras}
The two algebras are nonnegatively graded and good from $Q$ with respect to their central coordinates, independently of $d$. The module $N$ is finite over $R_0$ and good from zero. For $j\ge0$ put $v=j+Q$. Then
\begin{equation}\label{eq:gxhnsize}
   \dim N_j=\bigl(h\kappa v+P\beta-\alpha_0 P(P-1)/2\bigr)
                                      h(v+1-Q/2).
\end{equation}
In particular $\dim N_j\le\kappa h^2(v+1)^2$ and the second forward difference in $j$ is exactly $2h^2\kappa$ throughout this range.
\end{proposition}
\begin{proof}
By \eqref{eq:gxhfree}, on the first two coordinates $[N^0]$ and $[F]$ are sums of shifts of a two-variable polynomial ring with generators in degrees $\le3$, resp.\ $\le h$; the third coordinate is zero and gives zero localizations. Above the generator degrees the second coordinate is bijective on successive quotients, so Lemma~\ref{lem:gxhgood}(1) applies from $2$, resp.\ $h-1=Q$.

On $[S^0]$, $a_0$ is injective and the quotient agrees with $[N^0]$ in grades $\ge3$ by Section~\ref{sec:gxhfiltered}, also after any localization; so $[S^0]$ is good from $2$ by Lemma~\ref{lem:gxhgood}(2). By \eqref{eq:gxhhbasis} and the same two-coordinate argument, $[D^H]$ is good from $Q$ on $(1,y)$.

By Lemma~\ref{lem:gxhgood}(3) the three diagonal algebras are good from $Q$; as $\pi$ is onto in that range, also after localization, so is $I_\pi$ by the exact sequence of augmented complexes. This proves the regularity assertions for \eqref{eq:gxhalgebras}. Moreover, by \eqref{eq:gxhfree} and \eqref{eq:gxhhbasis}, a common coordinate can be removed in both directions of each decomposable monomial of $\widehat{N^0}$ of degree $>Q$.

Indeed each tensor factor is a basis vector times a monomial in its two coordinates, and above both maximal generator degrees both monomials have positive degree; removing one variable from each factors out a paired coordinate, and induction gives finite generation, also after shifting. Equations \eqref{eq:gxhthickdim} and \eqref{eq:gxhhsize} give \eqref{eq:gxhnsize}; the bound follows from $T_*\le hg_*$, which gives $\beta\le0$, and the second difference is twice the leading coefficient.
\end{proof}

\subsection{Local equations in a fixed interval}\label{sec:gxhfinite}

\sectionopening{In this subsection, we describe the relations among the coordinates of Section~\ref{sec:gxhprod} through any prescribed finite range of degrees.}

We verify the hypotheses of Section~\ref{sec:gxmnetwork}, with $P,\mathfrak L_d,\mathfrak R_d,N,\kappa$ fixed for all intervals; only the local pieces, their maps and the bounds depend on the interval. Fix $B_*\ge0$ and put
\begin{equation}\label{eq:gxhw}
 \begin{gathered}
         v=B_*+Q,\qquad D=v+1,\qquad R_v=hD,\qquad
         M=DP,\qquad K=hM=R_v P .
 \end{gathered}
\end{equation}
Thus $v>0$ and $R_v\in\mathbb Z$.

\subsubsection{Restrictions, translations and boxes}

\sectionopening{Here we express the restrictions and translations of Section~\ref{sec:gxhsheets} as maps between truncated polynomial rings.}

Use the algebras
\begin{equation}\label{eq:gxhlocal}
 \begin{split}
   U&= k[t,x]/(x^K)\ \times\prod_{z\in Z}k[X,x]/(X^M),\\
   E&= k[X,x]/(X^M)\ \times k[X,x]/(X^M,x^K),\\
   J_0&= k[t,x]/(t^P,x^K),\qquad A'=k[\zeta]/(\zeta^{R_v}).
 \end{split}
\end{equation}
Grade $j\ge0$ of $U$ consists of the retained coefficients obeying \eqref{eq:gxhcentral} and \eqref{eq:gxhline} at level $Pj$; grade $j$ of $E$ has the line bound at that level on the first factor and the entire box on the second. Only these graded pieces are used; on the central part of $U$ their union may be smaller than the ambient ring.

These filtrations are multiplicative (degrees add; truncation discards coefficients), and we use the same letters for them in $[\,\cdot\,]$ and $\widehat{\phantom U}$ of Section~\ref{sec:gxhprod}.

Let $r_g:S\to U$ be restriction at $g$ to order $M$ and let $c_U:U\to J_0$ be projection to the central entry followed by reduction modulo $t^P$. For $\tau=(z,c)\in Z\times\Lambda$ put $\sigma_\tau=\sigma_{zc}$ and
\begin{equation}\label{eq:gxhedge}
 \begin{split}
 \alpha_\tau(f)&=\bigl(f_z,\ f_*(z+X,x)\bmod (X^M,x^K)\bigr),\\
 \beta_\tau(f)&=\bigl(f_z(X,x+c),\
                        f_z(X,x+c)\bmod (X^M,x^K)\bigr).
 \end{split}
\end{equation}
The translation is in the untruncated variable $x$ on the line, before passing to the box. All these maps are filtered algebra maps for $S^0$, and $1,w_0,a_0$ have the same images under $\alpha_\tau r_{\sigma_\tau g}$ and $\beta_\tau r_g$, since for every $f\in S$
\begin{equation}\label{eq:gxhedgeeq}
                 \alpha_\tau r_{\sigma_\tau g}(f)
                          =\beta_\tau r_g(f).
\end{equation}
For $0\le j\le v$, the tuple $(r_g)_g$ induces an isomorphism from $S^0_j$ onto the solutions of
\[
                  \alpha_\tau(u_{\sigma_\tau g})
                                  =\beta_\tau(u_g)
                      \quad(g\in G,\ \tau\in Z\times\Lambda)
\]
in $\bigoplus_gU_j$: the first entries are the line shifts and, each $\sigma_\tau$ being a permutation, the second entries are the node conditions, so the solutions are the arrays of order $M$ at level $Pj$; apply Proposition~\ref{prop:gxhprecision}, with $M>Pj+3C_0$ by \eqref{eq:gxhpchoice}.

Since $a^P=t^P b^P$, $c_Ur_g=\eta_g\pi$ for a unique ring map $\eta_g:N_0\to J_0$. As $K>hPv$, the $\eta_g$ jointly detect $D_{P,Pv}$, hence every $N^0_j$ with $3\le j\le v$, by Lemma~\ref{lem:gxhcancellation}. There is also a factorization
\begin{equation}\label{eq:gxhjet}
      \eta_g\varphi:O\xrightarrow{\lambda_g} A'
                 \xrightarrow{\zeta\mapsto x^P} J_0 ,
\end{equation}
with $\lambda_g(f)=\sum_{i<R_v}f_i^P\zeta^i$ for $\rho_g(f)=\sum_i f_i x^i$, a $k$-algebra map for the twisted scalars on $O$; indeed in the $P$-th power of a central representative all positive $t$-orders vanish modulo $t^P$. The second map is injective since $K=R_v P$. The maps in \eqref{eq:gxhjet} need no homogeneous target degree.

\subsubsection{Regularity without losing the order bound}

\sectionopening{Here we bound the degrees of the relations among the restricted coordinates of Section~\ref{sec:gxhprod} without increasing the truncation order.}

Give $c_U(U)$ the image filtration, and use the coordinates $1,w_0,a_0$ on $U$, their images under \eqref{eq:gxhedge} on $E$ for the given $\tau$, and their reductions on $c_U(U)$; in each case $1$ acts by inclusion into the next grade.
\begin{lemma}\label{lem:gxhlocalgood}
With these coordinates $[U],[E],[c_U(U)]$ are good from $3$. The three diagonal algebras and
\[
                 I_c=\ker(\widehat U\longrightarrow
                                           \widehat{c_U(U)})
\]
are good from $Q$.
\end{lemma}
\begin{proof}
Let $L_j$ be the level $j$ space of the line part, before grouping by $P$. We show that $a=(z+X)b$ induces bijections $L_j/L_{j-1}\to L_{j+1}/L_j$ for $j\ge1$. Divide each $X^m$-coefficient of an element of $L_{j+1}$ by $zb$: the quotient has level $j$ and the remainder degree $<\ell$.

Subtracting $a$ times the quotients leaves the remainders plus $Xb$ times the quotients, whose $X^m$-coefficient ($m\ge1$) has degree $\le\ell(j+Q(m-1)+1)\le\ell(j+Qm)$; so the difference has level $j$. Conversely, if $af\in L_j$, solving successively for $zb[X^m]f$ as in Lemma~\ref{lem:gxhcancellation} gives $f\in L_{j-1}$. Neither step uses coefficients at $m\ge M$.

Grouping by $P$ ordinary steps as in Section~\ref{sec:gxhfiltered}, $a_0$ is bijective on successive quotients from grade $3$. The central and rectangular spaces and $c_U(U)$ are constant in grades $\ge0$ (for $c_U(U)$, the central component may be chosen independently of the line entries).

Thus Lemma~\ref{lem:gxhgood}(1) applies to all three in the required range, and part (3) gives goodness from $Q\ge3$ for the paired coordinates. The map defining $I_c$ is surjective in every grade (image filtration, exactness of $\otimes_k$), so its kernel is good in the stated range by the exact sequence of augmented complexes.
\end{proof}

\subsection{The simultaneous presentation with uniform bounds}\label{sec:gxhnetwork}

\sectionopening{In this subsection, we combine the local equations of Section~\ref{sec:gxhfinite} into a presentation whose bounds are independent of the dimension $d$.}

Retain \eqref{eq:gxhw}. Define
\begin{equation}\label{eq:gxhbudget}
 \begin{aligned}
     l_0&=1+h\ell,\qquad m_*=R_v^2,\qquad
     L_v=D(\ell v+\ell Q D+1),\\
     s_1(v)&=\max\{ R_v(R_v+1)+h L_v,\ L_v+D R_v,\ R_v\},\\
     s_*&=2l_0 s_1(v) R_v .
 \end{aligned}
\end{equation}
These depend only on $p,B_*$, not on $d,|G|,P$ or any list of real vectors.

\begin{theorem}\label{thm:gxhnetwork}
The commuting module $N$ in \eqref{eq:gxhalgebras} admits the presentation of Section~\ref{sec:gxmnetwork} for every interval $[0,B_*]$, with \eqref{eq:gxhbudget}, $\Sigma=G$, $D_\Sigma=g_*$ and $\kappa=g_*P^2$. Equations \eqref{eq:gxmsecond} hold on the whole graded modules.
\end{theorem}
\begin{proof}
A map of first factors also denotes its tensor product with $1_{D^H}$.

\smallskip
\proofstep{The two columns}
Use graded left modules given by
\begin{equation}\label{eq:gxhcolumns}
 \begin{aligned}
       L'&=\binom{I_\pi}{I_\pi}(Q),&
       P'&=\binom{\widehat{S^0}}{I_\pi}(Q),\\
       U_g&=\binom{\widehat U}{I_c}(Q),&
       V_g&=\bigoplus_{\tau\in Z\times\Lambda}
                         \binom{\widehat E}{\widehat E}(Q).
 \end{aligned}
\end{equation}
The left order acts by matrix multiplication on $L',P'$, through $r_g$ on $U_g$, and through $\beta_\tau r_g$ on the $\tau$-summand of $V_g$; on $U_g$ both columns are preserved since $r_g(I_\pi)\subset I_c$ by $c_U r_g=\eta_g\pi$. The four modules are good by Proposition~\ref{prop:gxhalgebras}, its proof and Lemma~\ref{lem:gxhlocalgood}, the shifts in \eqref{eq:gxhcolumns} accounting for the regularity threshold.

Take $L'\to P'$ the inclusion and $\pi:P'\to N$ the reduction of the upper entry, a module map since the lower left entry reduces to zero. The composite is $0$; in grade $j\ge0$, $\pi$ is surjective since $Q+j\ge3$, with kernel $L'$.

\smallskip
\proofstep{The sheet equations}
Take $a_g:P'\to U_g$ by restriction of both entries. Use the identity permutation with the arrow $u\mapsto(-\beta_\tau u)_\tau$ on $U_g$. For each $\tau$ use the permutation $\sigma_\tau$ and the arrow $\alpha_\tau$ from $U_{\sigma_\tau g}$ into summand $\tau$ of $V_g$. The actions intertwine by \eqref{eq:gxhedgeeq}, and \eqref{eq:gxmnetwork} becomes
\begin{equation}\label{eq:gxhsheeteq}
               \alpha_\tau u_{\sigma_\tau g}-\beta_\tau u_g=0
                          \qquad(g\in G,\ \tau\in Z\times\Lambda).
\end{equation}
It holds for restricted columns in every grade. Conversely, for $0\le j\le B_*$ the equalizer computation of Section~\ref{sec:gxhfinite} at $j+Q\le v$, on both entries and tensored with $D^H_{j+Q}$, gives unique global entries in $\widehat{S^0}_{j+Q}$. The second entry has $c_Ur_g=0$ for all $g$ by definition of $I_c$, and the $\eta_g$ detect its reduction since $N^0_{j+Q}\subset D_{P,Pv}$.

Joint injectivity survives $\otimes_kD^H_{j+Q}$, so the lower entry lies in $I_\pi$. This identifies the solutions, without surjectivity onto $V_g$.

\smallskip
\proofstep{The evaluation maps}
Use the additional finite algebra
\[
      H'=H_{\rm aff}/(y^{v+1}),\qquad
      J'=J_0\otimes_k H',\qquad \mathcal A'=A'\otimes_k H'.
\]
By the monic equation, $H'$ has basis $u^iy^m$ ($0\le i\le Q$, $0\le m\le v$), so $\dim H'=R_v$, $D^H_v\hookrightarrow H'$ by \eqref{eq:gxhhbasis}, and $\dim\mathcal A'=R_v^2=m_*$. View $\mathcal A'\subset J'$ by \eqref{eq:gxhjet} and choose a $k$-basis $(e_\mu)_{1\le\mu\le m_*}$ of $\mathcal A'$.

For each $g$ let $J_g$ have one copy of $J'$ in \emph{each integer grade}. A homogeneous left matrix of degree $i$ acts by reducing its top left entry, applying $\bar\eta_g=\eta_g\otimes(H_{\rm aff}\to H')$ to affine representatives and multiplying, raising the degree by $i$; as in \eqref{eq:gxhalgebras} this is a unital action.

Since $y_0$ acts by the identity between consecutive copies, the augmented covering complex of $J_g$ is contractible in every degree, so $J_g$ is good.

For $j\ge0$ define $q_{j\mu g}:N(j)\to J_g$ on the copy of $N_{b+j}$ in grade $b$ by
\[
                         n\longmapsto e_\mu\,\bar\eta_g(n)
                                   \ \in (J_g)_b .
\]
Here $\bar\eta_g$ is evaluated on affine representatives of $N_{b+j}$, ignoring the shift $Q$; $q_{j\mu g}$ is a map of graded left modules since evaluation is multiplicative. Define $h_{j\mu g}:U_g(j)\to J_g$ likewise on the upper entry, with $c_U$ in place of $\eta_g$; it is left linear since $c_U$ kills the lower entry, so the upper right matrix entry contributes nothing. By $c_U r_g=\eta_g\pi$,
\[
                       q_{j\mu g}\pi(j)=h_{j\mu g}a_g(j).
\]
For $b,j\ge0$, $b+j\le B_*$, the first factors of the evaluated spaces lie in $N^0_{b+j+Q}\subset D_{P,Pv}$ and the second in $D^H_v$, so by the two injectivity assertions and $\otimes_k$ the $\bar\eta_g$ jointly detect $N_{b+j}$; as $1$ lies in the span of the $e_\mu$, so do the $q_{j\mu g}$.

The affine evaluation of the right algebra, followed by $\lambda_g$ and reduction to $H'$, defines a unital homomorphism $\chi_g:\mathfrak R_d\to\mathcal A'$. Define $\varrho_g(z)$ by
\begin{equation}\label{eq:gxhtranspose}
                e_\mu\chi_g(z)=\sum_\nu
                            \varrho_g(z)_{\mu\nu}e_\nu .
\end{equation}
So $\varrho_g(z)$ is the transposed matrix of multiplication by $\chi_g(z)$; these commute, so $\varrho_g$ is an algebra homomorphism with $\varrho_g(y_0)=1$. For homogeneous $z$ of degree $i\ge0$ and $n\in N_{b+j}$, \eqref{eq:gxhjet} gives
\[
 \begin{aligned}
    q_{j+i,\mu,g}(R_z n)
      &=e_\mu\chi_g(z)\bar\eta_g(n)\\
      &=\sum_\nu\varrho_g(z)_{\mu\nu} q_{j,\nu,g}(n)
                                      \qquad\text{in }(J_g)_b .
 \end{aligned}
\]
This holds for all $b$ and all $j\ge0$, so \eqref{eq:gxmsecond} holds on whole arrows, although detection is needed only inside the finite interval.

\smallskip
\proofstep{The bounds}
In grade $v$ the unpaired spaces have dimensions $\sum_{i<K}(i+1)$ (central), $\sum_{0\le m<M}(\ell(Pv+Qm)+1)$ (one line), and monomial rectangles (intersection, $J_0$):
\[
 \begin{array}{c|c|c}
  \text{space}&\text{dimension}&\text{upper bound}\\ \hline
  \text{central}&K(K+1)/2&P^2 R_v(R_v+1)\\
  \text{one line}&M(\ell Pv+1)+\ell Q M(M-1)/2&P^2 L_v\\
  \text{intersection}&M K&P^2 D R_v\\
  J_0&P K&P^2 R_v .
 \end{array}
\]
Hence the first-factor spaces $U_v,E_v,J_0$ of \eqref{eq:gxhlocal} have dimension $\le P^2 s_1(v)$, also in lower grades $\ge0$; the Hermitian factors have dimension $\le R_v$, also after the point reduction; and each local module has at most $2l_0$ entries. Thus
\[
          \dim S_b\le 2l_0 P^2 s_1(v)R_v=s_*\,\kappa/g_*
              \qquad(S=U_g,V_g,J_g,\ 0\le b\le B_*).
\]
Finally Proposition~\ref{prop:gxhalgebras} gives
\[
            s_{B_*}(N)\le \kappa (B_*+1)R_v^2
                    \le \kappa R_v^2(R_v+1)\le\kappa s_* .
\]
This proves \eqref{eq:gxmsize}.
\end{proof}

The presentation passes to the common algebras of Section~\ref{sec:gxmarkedpair} by pulling back modules and arrows along the projections in dimension $d$: the central coordinates are unchanged, the representations \eqref{eq:gxhtranspose} are composed with the right projection, and the bound $Q$ of Proposition~\ref{prop:gxhalgebras} does not depend on $d$. Thus the finite interval can be chosen before the dimension and the disjoint lists.

\section{Curves and the auxiliary representation}

\subsection{A single curve for the components and the common module}\label{sec:gxhcurve}

\sectionopening{In this subsection, we complete the affine cut using the algebra at infinity of Section~\ref{sec:gxhsplit} and extend the common module to this curve.}

No nonsingular completion of the reduced cut is needed: we use the completion defined by the filtration, which matters both for generating sections and for \eqref{eq:gxmarkedjoint}. Line bundles and their classes are written additively, and a divisor stands for its line bundle.

\subsubsection{Two charts}

\sectionopening{Here we glue the two affine algebras of Section~\ref{sec:gxhsplit} over their common localization to obtain a finite map $C\to\mathbf P^1$ (Proposition~\ref{ed:product-sections}).}

Let $C$ be obtained by gluing $\operatorname{Spec} O$ to $\operatorname{Spec} A_\infty$ over the common Laurent chart of Section~\ref{sec:gxhsplit}. The coordinate $w$ gives a map $C\to\mathbf P^1$ with homogeneous coordinates $[z_0:z_1]=[1:w]$ on the first chart. It is finite flat by \eqref{eq:gxhfree} and the basis at infinity; $C$ is reduced, with components $C_\lambda$ the reduced closures of the factors in \eqref{eq:gxhbranches}.

Indeed the chart rings are subrings of products of domains, hence reduced, and no component lies over $\infty$ since $z_\infty=1/w$ is injective on $A_\infty$: in a reduced ring with finitely many minimal primes, an element of a minimal prime $\mathfrak p$ kills the nonzero product of elements chosen in the other minimal primes outside $\mathfrak p$. Finiteness of the minimal primes follows from the embedding into a finite product of fields after inverting base polynomials.

Let $h_1$ be the pullback of $\mathcal O(1)$ and $a_\lambda$ the generic rank of $C_\lambda$ over the line. By the two bases in \eqref{eq:gxhfree} the direct image of $\mathcal O_C$ is $\bigoplus_i\mathcal O(-e_i)$, and
\begin{equation}\label{eq:gxhcurve}
       a_\lambda>0,\qquad \sum_\lambda a_\lambda=\alpha_0,
       \qquad H^0(C,jh_1)=F_j\qquad(j\in\mathbb Z).
\end{equation}
Here $a_\lambda>0$ as $w$ is transcendental on each $C_\lambda$; the last equality, including $j<0$ (all $e_i\ge0$), follows by intersecting the two chart modules in their Laurent localization.

There is a coherent $\mathcal O_C$-module $\mathcal F$ given on the charts by
\begin{equation}\label{eq:gxhcurveN}
 N_0,\qquad
         \bigcup_{m\ge0}w_0^{-m}N^0_m
                    =\bigoplus_i k[w_0^{-1}]\,w_0^{-e_i'} n_i .
\end{equation}
The action is via $\varphi$ and its localization, defined since $\varphi(F_j)N^0_m\subset N^0_{j+m}$. The direct image of $\mathcal F$ on the line is $\bigoplus_i\mathcal O(-e_i')$, $H^0(C,\mathcal F(jh_1))=N^0_j$ for all $j$, and on the affine chart $\mathcal F$ is free of rank $P^2$ over $O$ by \eqref{eq:gxhaffinefree}; only its generic rank on each component is used, and stalks at infinity may be nonfree.

Let
\[
                    X=C\times_k H,\qquad D_X=h_1+h_2
\]
with $h_i$ also denoting pullbacks. The scheme $X$ is finite over a product of two lines and reduced, with integral components $X_\lambda=C_\lambda\times H$: on an affine product chart embed the ring into the product over the function fields of the $C_\lambda$ and use the irreducibility over any field from Section~\ref{sec:gxhprod}.

Tensoring over $k$ preserves injections, so each product chart over a component embeds in the corresponding domain, and the chart intersections in each factor are dense on every component. The four product charts are the loci $s\ne0$ for the sections $s=z_0 Z,z_0 Y,z_1 Z,z_1 Y$ of $D_X$. On $X$ define
\[
                    \mathcal N=(\mathcal F\boxtimes\mathcal O_H)(QD_X).
\]
\begin{proposition}\label{ed:product-sections}
The following identifications respect multiplication and the given right action of $\mathfrak R_d$, including its scalar twist. In every degree $j$ one has
\begin{equation}\label{eq:gxhsurface}
 \begin{aligned}
    (\mathfrak R_d)_j &=H^0(X,jD_X),\\
                  N_j&=H^0(X,\mathcal N(jD_X)).
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
The covering calculation in the two directions gives the tensor product over $k$ of the chart intersections; e.g.\ an element regular on all rectangles lies in the kernels of the two first covering differentials, and over a field their intersection is the tensor product of the kernels. The inactive axes $y_4,y_5$ act by zero.

This identifies the sections of all twists with their multiplication; no embedding of $X$ into projective space by sections of $D_X$ is needed.
\end{proof}

\subsubsection{Cohomology on the indicated covers}

\sectionopening{Here we compute cohomology on the two affine charts using the filtered bases of Section~\ref{sec:gxhsplit}.}

Sheaves are coherent unless stated otherwise, and cohomology is computed by the affine covers above, with alternating localizations on the intersections. On an affine chart with a finite principal cover $D(f_i)$ the augmented complex of a module is exact: given a cocycle, choose $n$ such that multiplying its terms with added index $i$ by $f_i^n$ removes that localization and preserves the finitely many cocycle identities (enlarge $n$ if necessary), write $1=\sum b_i f_i^n$, and insert the index $i$ with weight $b_i f_i^n$.

The alternating terms cancel in pairs except for the cocycle, and $1=\sum b_if_i^n$ exists since no maximal ideal contains all $f_i$. On intersections this gives comparison via common refinements (the two directions of a double complex in turn), so the two directions of the product cover suffice, as in Lemma~\ref{lem:gxhgood}.

Short exact sequences give long exact cohomology sequences, by exactness on the affine intersections. Finite direct images have the same complexes, by taking the affine inverse images. A sheaf $\mathcal G$ of finite support has $H^i(\mathcal G)=0$ for $i>0$, and $\chi(\mathcal G)$ is its length, by a filtration with quotients the skyscraper sheaves at closed points.

Residue fields at maximal ideals of finitely generated $k$-algebras equal $k$: they are finite over the infinite field $k$ by the argument for finiteness of $R_z$ over $K$ in Section~\ref{sec:gxmcurve}, with $K$ replaced by $k$, and $k$ is algebraically closed. The same argument on principal opens shows that closed points detect vanishing of functions on reduced charts.

A finite module $M'$ over a local ring with maximal ideal $\mathfrak m$ and $M'=\mathfrak mM'$ is zero: write its generators as a column $v=Tv$ with entries of $T$ in $\mathfrak m$; then $\det(1-T)v=0$ and $\det(1-T)$ is a unit.

Dimension bounds for closed supports: the base of each product chart has dimension $\le2$: a nonzero prime of a two-variable polynomial ring contains a nonconstant polynomial which, after a linear change of variables (a direction where its top part is nonzero) and scaling, is monic in one variable, so that the quotient is finite over a one-variable polynomial ring.

Comparable primes in a finite extension with equal contraction coincide, since the fibre algebra is finite dimensional over a field. Hence the same dimension bound holds on the finite charts of $X$, and proper closed subsets of integral components have dimension at most one. For a curve finite over a line the bound is one, so such subsets have finite support.

We use finiteness of the irreducible components and coherence of kernels on these noetherian charts. For the ring assertion, ascending chains of ideals stabilize on adjoining a polynomial variable to a noetherian ring by taking the increasing ideals of possible leading coefficients up to each degree, choosing lifts of generators through stabilization and reducing highest terms.

Submodules of finite free modules are then finite by successive coordinate projections, which also handles finite algebras. In a noetherian space, if some closed set had no finite decomposition into irreducibles, there would be a minimal such closed set; being reducible, it is a union of two proper closed subsets, which decompose by minimality, a contradiction.

On a line over a noetherian affine base the two-chart calculation of $\mathcal O(j)$ gives free cohomology modules of ranks $(j+1)_+$ and $(-1-j)_+$ in degrees zero and one by Laurent monomials, with $x_+=\max(x,0)$. On a product of lines over $k$ the tensor calculation applies. For an arbitrary coherent sheaf choose generators on the finitely many charts; each extends to a global section after multiplication by a sufficiently high power of the defining chart coordinate, or paired coordinate in the product, with the corresponding twist. Indeed on each other chart clear its denominator on the intersection. On intersections of two other charts the discrepancies vanish after localization at the original coordinate, so one further common power kills all of them.

This gives a surjection from a finite sum of negative (diagonal) twists; iterating on the kernel, the cohomology sequences give finiteness in every degree and vanishing of positive cohomology in high twist, by descending induction on the cohomological degree from above the covering dimension, bounding the desired group by those of the finite sum and the next cohomology of the kernel.

The Laurent calculation gives the vanishing for the finite sums, and the surjection gives generation since nonnegative twists are generated. Both pass to finite covers by direct image (generators over the base generate over the finite algebra on affine inverse images). This proves both for $D_X$ on $X$, without assuming $C$ smooth.

\subsection{Uniform bounds on the components}\label{sec:gxhcomp}

\sectionopening{In this subsection, we bound the twists needed to generate sections on the components of the curve constructed in Section~\ref{sec:gxhcurve}.}

\subsubsection{A map on the component ideals}

\sectionopening{Here we extend the coefficient map of Section~\ref{sec:gxhsplit} to the ideals of the complementary unions of components.}

Let $\mathcal I_\lambda\subset\mathcal O_C$ be the ideal of the reduced union of the $C_\mu$, $\mu\ne\lambda$ ($\mathcal I_\lambda=\mathcal O_C$ if there are none). As $C$ is reduced, restriction embeds $\mathcal I_\lambda$ into $\mathcal O_{C_\lambda}$, of rank one there and generically zero on the other components; all these sheaves are regarded on $C$. Set
\[
                              B=h .
\]
For $P'=p^e$ let $\Phi$ be the absolute $P'$-power endomorphism of $C$, constants included; it is the identity on the underlying space, since $f^{P'}\in\mathfrak p\iff f\in\mathfrak p$ for primes $\mathfrak p$.

\begin{lemma}\label{lem:gxhcomp}
For $\mathcal U=\mathcal O_C,\mathcal O_{C_\lambda},\mathcal I_\lambda$ there is an $\mathcal O_C$-linear map
\begin{equation}\label{eq:gxhcomp}
            \Phi_*\mathcal U\longrightarrow \mathcal U(Bh_1)
\end{equation}
whose composite with the power map from $\mathcal U$ is multiplication by $z_0^B$. Consequently
\begin{equation}\label{eq:gxhcompest}
 \begin{aligned}
      H^1(C,\mathcal U(jh_1))&=0 &&(j\ge B+1),\\
      h^1(C_\lambda,-h_1)&\le (B+2)a_\lambda,\\
      h^0(C,\mathcal I_\lambda(jh_1))&\ge (j-B-1)a_\lambda
                                      &&(j\ge B+1).
 \end{aligned}
\end{equation}
Here $h^i$ is the dimension of $H^i$ over $k$.
\end{lemma}
\begin{proof}
On the affine chart take $\tau^e$ of \eqref{eq:gxhrootmaps}, a module map for the source action through the power since $\tau^e(v^{P'}f)=v\tau^e(f)$. It extends to the Laurent chart by
\[
                   w^{-P'm} f\longmapsto w^{-m}\tau^e(f)
\]
in the affine trivialization; by \eqref{eq:gxhinfty} every element at infinity has this form with $m\ge0$, $f\in F_{P'm}$ (enlarge the exponent to a multiple of $P'$). By Lemma~\ref{lem:gxhrootloss}, $\tau^e(f)\in F_{m+B}$, so $w^{-m-B}\tau^e(f)\in A_\infty$, i.e.\ the image is regular in the $z_1^B$ trivialization of the target. The composite with the power map is $z_0^B$ by \eqref{eq:gxhrootmaps} on the first chart, hence also on the second by injectivity into the Laurent localization.

For a component idempotent $\epsilon$, $\tau^e(\epsilon^{P'}f)=\epsilon\tau^e(f)$ preserves the corresponding affine factor; as membership at infinity in the ideal of a reduced union is detected in its generic fields, the map preserves these ideals, hence restricts to $\mathcal I_\lambda$ and descends to $\mathcal O_{C_\lambda}$, without $\epsilon$ being regular at infinity.

Multiplication by $z_0^B$ is injective on $\mathcal U$ with cokernel of finite support ($\mathcal U$ embeds into a sum of domain sheaves on which $z_0^B$ is generically nonzero), so it induces a surjection
\[
          H^1(C,\mathcal U((j-B)h_1))
                       \longrightarrow H^1(C,\mathcal U(jh_1)).
\]
By \eqref{eq:gxhcomp} it factors additively through $H^1(C,\mathcal U(P'(j-B)h_1))$: take $P'$-th powers in the two trivializations (transition functions go to their $P'$-th powers), then apply the map just constructed. For $j>B$ and $e$ large that group vanishes by Section~\ref{sec:gxhcurve}, proving the first assertion.

The direct images of $\mathcal O_{C_\lambda}$ and $\mathcal I_\lambda$ on the line are locally free of rank $a_\lambda$, being finite and torsion free over the one-variable polynomial rings of the charts (take a fraction field basis, clear denominators to embed into a finite free module, and project successively to principal ideals).

Thus $z_0:\mathcal U(jh_1)\to\mathcal U((j+1)h_1)$ has cokernel of length $a_\lambda$ for these $\mathcal U$. The cohomology sequences, descending from $B+1$ to $-1$, resp.\ ascending from $B+1$ with the vanishing at each step, give the second and third estimates.
\end{proof}

\subsubsection{Lines on a fibre and relative generation}

\sectionopening{Here we bound the degree needed for generation on the Hermitian fibres of the product introduced in Section~\ref{sec:gxhprod}.}

For a line bundle $M$ on one of the integral curves define
\[
                        \deg M=\chi(M)-\chi(\mathcal O)
\]
with $\chi=\sum_i(-1)^ih^i$. By the sequence of its divisor, a nonzero section of $M$ cuts out an effective Cartier divisor (possibly empty) of length $\deg M$; twisting that sequence by another line keeps the length, and every line is a difference of lines with nonzero sections (high generation), so $\deg$ is additive.

Hence $\deg M<0\Rightarrow H^0(M)=0$. By the chart ranks $\deg h_1|_{C_\lambda}=a_\lambda$ and $\deg h_2=h$, and the calculation of \eqref{eq:gxhhbasis} gives
\[
                g_H=1-\chi(\mathcal O_H)=Q(Q-1)/2 .
\]
For $\deg M=0$ on $H$, $\chi(M+Qh_2)=1-g_H+Qh>0$, and a nonzero section of $M+Qh_2$ embeds $(t-Q)h_2$ into $M+th_2$ with finite-support cokernel. This proves
\begin{equation}\label{eq:gxhvert}
 \begin{split}
     H^1(H,M+t h_2)&=0\qquad(t\ge2Q),\\
            M+t h_2&\text{ is generated by sections for }t\ge2Q+1 .
 \end{split}
\end{equation}
For generation, the vanishing for $t-1$ and the restriction sequence of a fibre of $H$ over the line show that global sections surject onto the sections over that finite fibre, which generate there; this suffices by the local module argument of Section~\ref{sec:gxhcurve}.

The relative argument keeps track of singular points of $C$. Let $L$ be a line on $X$ with $H^1=0$ on every closed fibre of $X\to C$. Then its direct image $\mathcal V$ on $C$ is locally free and commutes with arbitrary base change. Indeed, on an affine chart with base ring $A$ use the two-term covering complex in the $H$ direction.

Its terms are flat over $A$ as finite projective modules over the product rings of the affine intersections, which are flat over $A$. The cokernel is finite by Section~\ref{sec:gxhcurve}, and zero by right exactness of reduction at maximal ideals and the fibre vanishing.

Hence the kernel is flat (tensor the sequence with an injection; use flatness of the quotient, then of the middle term), commutes with arbitrary base change, and is finite. Over a local ring a lifted basis of the reduction gives a surjection from a finite free module, whose kernel vanishes by flatness and reduction; so $\mathcal V$ is locally free.

Consequently $H^i(X,L)=H^i(C,\mathcal V)$, in particular $H^2(X,L)=0$, also after restriction to any component of $C$. If moreover $L$ is generated on each vertical fibre and $H^1(X,L-h_1)=0$, then $L$ is generated on $X$: the fibre of $C$ over a closed point of the first projective line is finite and cut out by a regular section of $h_1$.

By the vanishing and local freeness, $H^0(C,\mathcal V)$ surjects onto the sections of $\mathcal V$ on this fibre, which generate there, and by base change their values at a closed point of $C$ are all sections on the vertical curve. Fibre generation concludes, also for nonreduced fibres over the first projective line.

\subsection{From affine points to morphisms of the whole curve}\label{sec:gxhmap}

\sectionopening{In this subsection, we extend the affine points of Section~\ref{sec:gxhpoints} to morphisms from the whole curve $C$ to the Hermitian curve $H$.}

The powers used to thicken the cut, to extend the points and to generate sections are different. Here we fix the extension power, which may depend on the curve and the points.

\subsubsection{A common power at all the poles}

\sectionopening{Here we use the denominator bound of Section~\ref{sec:gxhsplit} to choose a single power $R=Q^{2a}$ at all poles of the given functions.}

\begin{proposition}\label{prop:gxhmap}
There is a common power $R=Q^{2a}$ and for each $\lambda$ and $1\le i\le r$ a morphism
\[
                           f_{\lambda i}:C\longrightarrow H
\]
with affine value $(v_i^R,\eta_i^R)$ on $C_\lambda$ ($v_i,\eta_i$ from Proposition~\ref{prop:gxhpoints}) and constant value $o$ on every $C_\mu$, $\mu\ne\lambda$, and on the whole scheme fibre of $C$ over $\infty$. For fixed $\lambda$ the restrictions to $C_\lambda$ are distinct, of common degree at $o$
\begin{equation}\label{eq:gxhmapdeg}
     d_\lambda:=\deg\bigl((f_{\lambda i}|_{C_\lambda})^*
                           \mathcal O_H([o])\bigr)
                       =\frac{pR a_\lambda}{h Q^3}>0 .
\end{equation}
\end{proposition}
\begin{proof}
Write $z=z_\infty$ and $A_\infty'=A_\infty\otimes_{k[z]}k[z]_{(z)}$. Then $A_\infty'[1/z]$ is the product of the function fields of the $C_\lambda$, the algebra being finite and reduced over $k(z)$ with domain factors. For a pair $(v,\eta)$ on $C_\lambda$ let $1/\eta,v/\eta$ denote the elements with these entries in the field of $C_\lambda$ and $0$ elsewhere. They are the coordinates $Z/Y,U/Y$ at $o$, defined as $\eta$ is nonconstant. We show that after a common power they lie in $zA_\infty'$.

By \eqref{eq:gxhpoints} and the monic equation for $v$ over $k[\eta]$, $w$ is integral over $k[\eta]$ on the selected factor. Write
\[
                   w^l+\sum_{j=1}^l c_j(\eta)w^{l-j}=0 .
\]
Choose $m>\deg c_j$ for all $c_j\ne0$ and multiply by $z^l\eta^{-m}$: the result is a polynomial in $\eta^{-1}$ of degree $m$, with leading coefficient in $1+zk[z]$, lower coefficients in $zk[z]$ and constant term $0$, so it is also satisfied by the extension by zero. Dividing by the leading coefficient shows that $1/\eta$ is integral over $A_\infty'$ and nilpotent modulo $z$ in the algebra with $1/\eta$ adjoined. Since
\[
                  (v/\eta)^h=1/\eta+(1/\eta)^Q ,
\]
both conclusions hold for the second ratio too.

Let $A''\subset A_\infty'[1/z]$ be the finite algebra generated over $A_\infty'$ by all these ratios and all component idempotents. For each ratio $\rho$, $\rho^{m_\rho}\in zA''$ for some $m_\rho$; with $D\ge0$ such that $z^DA''\subset A_\infty'$ (clear the denominators of finitely many generators), $\rho^l\in z^{D+1}A''\subset zA_\infty'$ for $l\ge(D+1)m_\rho$.

(By Lemma~\ref{lem:gxhdenom} one may take $D=h$; only finiteness is needed.) Choose $R=Q^{2a}\ge(D+1)m_\rho$ for all ratios on all components; $R$ may depend on $d$. Clearing finitely many denominators nonvanishing at $z=0$ gives coordinates in the chart $Y=1$ on a neighbourhood of infinity. They satisfy the equation of $H$ (inject into the product of the fields) and vanish on the scheme fibre, lying in $zA_\infty'$.

On the affine part \eqref{eq:gxhbranches} take the powered pair on the chosen factor and $o$ on the others; these are morphisms since $H$ has prime-field coefficients, and they agree with the construction at infinity at the generic points of the overlap, hence everywhere by reducedness and separatedness of $H$. Indeed equality of projective images is the vanishing of the $2\times2$ minors of the homogeneous coordinates in local trivializations, and the intersection is reduced. So the maps glue, also over intersections of components. The restrictions are distinct by \eqref{eq:gxhpoints} and injectivity of $f\mapsto f^R$ in each field.

For the degree: at $o$ the coordinates $u'=U/Y$, $z'=Z/Y$ satisfy $(u')^h=z'(1+(z')^{Q-1})$, so $u'$ generates the maximal ideal, $z'$ has order $h$, $h_2=h[o]$, and $u=u'/z'$ has a pole of order $Q$. Hence $\mathcal X(u)$ has its only pole, of order $Q^3$, at $o$, and its zero divisor is linearly equivalent to $Q^3[o]$.

Pull back to $C_\lambda$, where the map is nonconstant. The zero divisor lies in the affine part, where the pulled-back function is a unit times $b^{pR}$ by \eqref{eq:gxhpoints}; the zero of $w=-b^h$ has length $a_\lambda$ by flatness over the line, and for a regular function cutting a finite divisor the zero length of a power is multiplied by the exponent (filter by successive powers). So the zero length is $pRa_\lambda/h$, proving \eqref{eq:gxhmapdeg}; lengths allow inseparable multiplicities.
\end{proof}

\subsection{Graph divisors and the two partial powers}\label{sec:gxhmixed}

\sectionopening{In this subsection, we associate line bundles on $C\times H$ to the graphs of the morphisms in Section~\ref{sec:gxhmap} and compute their transforms under the two partial Frobenius maps.}

\subsubsection{Normalization of the lines}

\sectionopening{Here we subtract the two pullbacks from the graph divisors of Section~\ref{sec:gxhmap} to obtain line bundles of degree zero on the fibres.}

Write $p_1,p_2$ for the projections of $X$ to $C,H$. For $f=f_{\lambda i}$ define the line
\begin{equation}\label{eq:gxhmixed}
       L_{\lambda i}=\mathcal O_X(\Gamma_f)
                           -p_1^* f^*\mathcal O_H([o])
                           -p_2^*\mathcal O_H([o]).
\end{equation}
The corrections are pullbacks of line bundles, not of divisors: on a component where $f\equiv o$ the pullback of the section cutting out $o$ vanishes identically.

Let $\Delta\subset H\times H$ be the diagonal; near its affine points put $\epsilon=\bar u-u$, $\delta=\bar y-y$. Then
\begin{equation}\label{eq:gxhdiff}
         \delta+\delta^Q
                 =u^Q\epsilon+u\epsilon^Q+\epsilon^{Q+1}.
\end{equation}
As $1+\delta^{Q-1}$ is a unit near $\delta=0$, $\epsilon$ generates the ideal of $\Delta$ there, and similarly on the other chart. Its pullback by $(f,1)$ generates the ideal of $\Gamma_f$ and is regular: at the generic point of each product component meeting the open set the second coordinate is a function on $H$ independent of the first, so the generator is nonzero.

As the product is reduced, $\Gamma_f$ is Cartier, with conormal $f^*\Omega^1_H$ (reduce the differences of chart parameters modulo the square of the ideal). On the affine chart $du$ generates $\Omega^1_H$ since $dy=u^Q du$; on the other, $dz'=(u')^Qdu'$, so
\[
                 du=d(u'/z')=-(z')^{Q-2}du'.
\]
Hence $\Omega^1_H=(Q-2)h_2$. These calculations also hold for the graph restricted to $C_\lambda\times H$.

The line in \eqref{eq:gxhmixed} is the pullback by $(f,1)$ of the normalized diagonal
\[
                  L_\Delta=\mathcal O(\Delta)
                     -\operatorname{pr}_1^*\mathcal O_H([o])
                     -\operatorname{pr}_2^*\mathcal O_H([o]).
\]
The line $L_\Delta$ is trivial on the two axes through $o$, which $\Delta$ meets at $(o,o)$ with multiplicity one. Hence, by Proposition~\ref{prop:gxhmap}, $L_{\lambda i}$ is trivial on $C\times\{o\}$, on $C_\mu\times H$ ($\mu\ne\lambda$), and on the product of the whole scheme fibre at infinity with $H$. On the vertical fibre over a closed point $x\in C$ it is $[f(x)]-[o]$, of degree zero.

The degree on $C_\mu\times\{y\}$ is also zero. For independence of $y$, twist by $mh_1$ with $H^1=0$ on every horizontal fibre; a common $m$ exists by the high vanishing of Section~\ref{sec:gxhcurve} for the finite map to the first line over each of the two affine charts of $H$.

The top cohomology of the two-term chart complex commutes with passage to residue fields (right exactness), so by the proof in Section~\ref{sec:gxhcomp} with the directions interchanged the direct image to $H$ is locally free with base change. Its rank on the integral curve $H$ is constant, hence so is the Euler characteristic of the twisted restrictions.

Removing the twist shifts all fibre degrees by the same amount, and the degree at $y=o$ is zero by triviality. All fibre degree statements thus hold for integral combinations of the lines \eqref{eq:gxhmixed}, called mixed lines.

\subsubsection{Eigenvalues by the tangent form}

\sectionopening{Here we use the tangent lines of the Hermitian curve to compute the action of partial Frobenius on the normalized graphs of Section~\ref{sec:gxhmap}.}

Let $F:H\to H$ be the $k$-morphism raising projective coordinates to the $Q^2$-th power; it preserves the equation, which has prime-field coefficients. On $X$ consider the commuting endomorphisms
\[
 \begin{array}{ll}
  F_2&\text{fixes }C\text{ and acts by }F\text{ on }H,\\
  F_1&\text{acts by absolute }Q^2\text{-power on }C
                  \text{ and fixes the prime-field coordinates of }H.
 \end{array}
\]
In the second line $X=C\times_{\mathbf F_p} H_{\mathbf F_p}$ for the prime-field model of $H$; so $F_1$ raises scalars to the $Q^2$-th power, and $F_1F_2$ is the absolute $Q^2$-power of $X$.
\begin{lemma}\label{lem:gxheigen}
For every mixed line $L$ on $X$,
\begin{equation}\label{eq:gxheigen}
                       F_1^*L=F_2^*L=-Q L .
\end{equation}
Here and below equality of lines means isomorphism.
\end{lemma}
\begin{proof}
On $H\times H$ the form
\[
                   U^Q\bar U-Y^Q\bar Z-Z^Q\bar Y
\]
is a section of $Qh_2\boxtimes h_2$, equal to $u^Q\epsilon-\delta$ on the affine chart. By \eqref{eq:gxhdiff} it vanishes to order $\ge Q$ generically along $\Delta$, and it vanishes on $\Gamma_F$ (raise the Hermitian equation to the power $Q$); $\Gamma_F$ and $\Delta$ are distinct integral Cartier divisors.

Hence it is divisible by the defining sections of $\Delta$ and $\Gamma_F$ with multiplicities $Q$ and $1$ (at each division the restriction to the integral divisor vanishes generically, hence identically). On a fibre over a first point the form is a nonzero linear form on $H$, as its three coefficients do not all vanish and $H$ lies in no line. The divisors $\Delta$ and $\Gamma_F$ each meet this fibre in one point of length one, so the residual section has degree $h-Q-1=0$ and is nonzero on every fibre, hence has no zeros. Thus the divisor of the form is
\[
                              Q\Delta+\Gamma_F .
\]
Now $\Gamma_F=(F,1)^*\Delta$ scheme-theoretically, $h_2=h[o]$ and $F^*[o]=Q^2[o]$; subtracting the two corrections gives
\[
              (F,1)^* L_\Delta=-Q L_\Delta ,
\]
since $Qh-Q^2=h-1=Q$, and symmetrically $(1,F)^*L_\Delta=-QL_\Delta$. Pulling back by $(f,1)$ gives the claim for $F_2$. For $F_1$: $L_\Delta$ and the prime-field coordinates of $H$ are defined over $\mathbf F_p$, and $F_1$ raises the coordinate functions of the first point, coefficients included, to the $Q^2$-th power and fixes the second point, so this is the pullback of the first identity. Additivity gives \eqref{eq:gxheigen}.
\end{proof}

\subsection{Euler differences and a form on each component}\label{sec:gxheuler}

\sectionopening{In this subsection, we compute the second differences of Euler characteristics for the line bundles of Section~\ref{sec:gxhmixed} on each component of $C\times H$.}

\subsubsection{A difference calculation}

\sectionopening{Here we express the intersection pairing for the divisors of Section~\ref{sec:gxhmixed} as a second difference of Euler characteristics.}

For coherent $\mathcal V$ on $X$ and a line bundle $L$ put $\chi_{\mathcal V}(L)=\chi(X,\mathcal V\otimes L)$; on functions $\phi$ of $L$ let $(T_A\phi)(L)=\phi(L+A)$ and $\partial_A=T_A-1$.
\begin{lemma}\label{lem:gxhdiff}
All third differences of $\chi_{\mathcal V}$ vanish. The second difference is independent of $L$ and is a symmetric biadditive pairing. Writing $(A,B)_\lambda$ for this pairing with the structure sheaf of $X_\lambda$, we have
\begin{equation}\label{eq:gxheuler}
      \partial_A\partial_B\chi_{\mathcal V}
           =\sum_\lambda\operatorname{rank}_{X_\lambda}(\mathcal V)
                                        (A,B)_\lambda .
\end{equation}
For a vector bundle $\mathcal V$, third differences also vanish for the function $L\mapsto[\mathcal V\otimes L]$ in the abelian group on vector bundles modulo the middle-minus-ends relations of short exact sequences.
\end{lemma}
\begin{proof}
For three generated lines choose sections $s_1,s_2,s_3$ without common zero: inductively, $s_i$ nonzero at the generic points of all components of the common zero set of $s_1,\ldots,s_{i-1}$, which is possible since a vector space over an infinite field is not a finite union of proper subspaces (the product of linear forms vanishing on them is a nonzero polynomial).

Each step lowers the dimension, so three suffice by the dimension bound of Section~\ref{sec:gxhcurve}. The Koszul complex of $s_1,s_2,s_3$ is locally split (some $s_i$ is a unit); twisting it and tensoring with $\mathcal V$ gives the vanishing third difference by additivity of $\chi$, and for a vector bundle all images are vector bundles, giving the assertion in the indicated group. Every line is a difference of generated lines (high generation), and the identity
\[
                       \partial_{A-B}=T_{-B}(\partial_A-\partial_B)
\]
proves the general case. On a support of dimension $\le1$ two sections without common zero suffice, so all second differences of $\chi$ vanish there.

Translation invariance of the second difference is the vanishing of the third, and biadditivity follows from $\partial_{A+B}=\partial_A+T_A\partial_B$. For \eqref{eq:gxheuler} choose a map to $\mathcal V$ from a sum of negative twists of the $\mathcal O_{X_\lambda}$ giving a basis at each generic point, by high generation of the coherent Hom sheaves (whose generic fibres are the generic vector spaces, $X$ being reduced). Kernel and cokernel are supported in dimension $\le1$, so contribute no second differences, and the twists do not affect the pairings.
\end{proof}

In particular $L\mapsto\chi_{\mathcal V}(L)-\chi_{\mathcal V}(-L)$ is additive: subtract the second differences at $(A,B)$ and $(-A,-B)$, using only biadditivity. The same holds with values in the group of vector bundles.

\subsubsection{The intersection numbers}

\sectionopening{Here we calculate the intersections of the normalized graphs of Section~\ref{sec:gxhmixed} with one another and with the two pullback classes.}

Put $b_\lambda=h a_\lambda$. The pairings on $X_\lambda$ satisfy
\begin{equation}\label{eq:gxhinter}
 \begin{aligned}
  (h_1,h_2)_\lambda&=b_\lambda,\qquad
                  (h_j,h_j)_\lambda=0 &&(j=1,2),\\
  (L_{\lambda i},h_j)_\lambda&=0 &&(j=1,2),\\
  (L_{\lambda i},L_{\lambda i})_\lambda&=-2g_H d_\lambda ,\\
  (L_{\lambda i},L_{\lambda i'})_\lambda&\ge-2d_\lambda
                                                        &&(i\ne i').
 \end{aligned}
\end{equation}
To prove these: for an integral curve $\Gamma$ cut out by an effective Cartier divisor, $(\Gamma,A)_\lambda=\deg A|_\Gamma$, by the sequence cutting out $\Gamma$ and additivity of degrees on $\Gamma$. For the pullback of an effective divisor on one factor, filter its finite scheme by residue fields; the pairing is then the sum of the degrees on the opposite fibres weighted by lengths.

This gives the pairings among $h_1,h_2$ and, by the fibre degrees, with the mixed lines. For distinct graphs over $C_\lambda$ the pairing is $\ge0$, since by the distinctness in Proposition~\ref{prop:gxhmap} the section defining one is nonzero on the other.

By the conormal computation of Section~\ref{sec:gxhmixed}, the self-pairing of a graph is the degree of its normal line, $-(Q-2)h d_\lambda$.

Each graph pairs to $d_\lambda$ with each of the two corrections of either normalized line (restrict to the graph); corrections on opposite factors pair to $d_\lambda$, on the same factor to $0$. So normalizing both graphs subtracts $4d_\lambda-2d_\lambda=2d_\lambda$ from their pairing. Since $(Q-2)h+2=2g_H$, this proves \eqref{eq:gxhinter}; on the other components the mixed line is trivial.

\subsubsection{Vanishing of the odd part}

\sectionopening{Here we use the Frobenius action of Section~\ref{sec:gxhmixed} to prove that the odd Euler difference vanishes for exterior products.}

For a power $m$ of $p$ let $F^{[m]}:H\to H$ raise the coordinates to the $m$-th power, fixing $k$. It is finite: each chart is its own inverse image, and its ring is finite over $k$ and the $m$-th powers of the coordinates (group monomials). Its generic degree is $m$: for $K=k(H)$, with image field $K^m$,
\[
 [K:K^m]=\frac{[K:k(y)]\,[k(y):k(y^m)]}{[K^m:k(y^m)]}=\frac{h\,m}{h}=m,
\]
where $[K:k(y)]=h$ by \eqref{eq:gxhhbasis} and the monic equation, and $[K^m:k(y^m)]=h$ by the power isomorphism ($k$ perfect).

\begin{lemma}\label{lem:gxhodd}
For every mixed line $L$ and any external product $\mathcal V$ of coherent sheaves on $C$ and $H$,
\begin{equation}\label{eq:gxhodd}
                        \chi_{\mathcal V}(L)=\chi_{\mathcal V}(-L).
\end{equation}
\end{lemma}
\begin{proof}
First take the structure sheaf of $X_\lambda$. The odd difference $o_\lambda(L)$ is additive by Lemma~\ref{lem:gxhdiff}, so
\[
                       o_\lambda(F_2^* L)=-Q o_\lambda(L).
\]
On the vertical curve $F_2$ has degree $Q^2$. Trivializing $L$ on affine opens gives $(F_2)_*F_2^*L=L\otimes(F_2)_*\mathcal O_{X_\lambda}$, where
\[
    (F_2)_*\mathcal O_{X_\lambda}=\mathcal O_{C_\lambda}\boxtimes F_*\mathcal O_H.
\]
The Euler calculation for this coefficient sheaf gives
\[
                       o_\lambda(F_2^* L)=Q^2 o_\lambda(L).
\]
Indeed $F_*\mathcal O_H$ has rank $Q^2$, and a generic basis of high twisted sections maps $Q^2$ copies of a negative twist to it with finite-support kernel and cokernel; each negative twist differs additively from $\mathcal O_H$ by finite-support terms (divisor of a section of the positive twist).

Point terms against $\mathcal O_{C_\lambda}$ contribute $0$ to the odd difference since horizontal degrees vanish. Hence $(Q^2+Q)o_\lambda(L)=0$ in $\mathbb Z$, so $o_\lambda(L)=0$.

On $C$ the same generic-basis argument, with Hom sheaves from the $\mathcal O_{C_\lambda}$, writes a coherent sheaf additively as the sum of the $\mathcal O_{C_\lambda}$ with their generic multiplicities plus point terms (compare a negative twist with $\mathcal O_{C_\lambda}$ via a nonzero section of the positive pullback twist); likewise on $H$.

External products are exact in each argument; point terms against curves give zero odd difference by the fibre degrees, and against points by length. This proves \eqref{eq:gxhodd}.
\end{proof}

Combining the lemma and \eqref{eq:gxheuler}, for these coefficients and a mixed line we obtain the exact identity
\begin{equation}\label{eq:gxheven}
       \chi_{\mathcal V}(L)=\chi_{\mathcal V}(0)
        +\frac12\sum_\lambda\operatorname{rank}_{X_\lambda}(\mathcal V)
                                            (L,L)_\lambda .
\end{equation}
Indeed
\[
  \chi_{\mathcal V}(L)+\chi_{\mathcal V}(-L)-2\chi_{\mathcal V}(0)
     =(\partial_L^2\chi_{\mathcal V})(-L);
\]
this is computed in $\mathbb Z$ before any division, for any characteristic of $k$.

\subsection{The same Euclidean directions in every component}\label{sec:gxhforms}

\sectionopening{In this subsection, we construct a single linear map that realizes the Euclidean inner product for every component form of Section~\ref{sec:gxheuler}.}

Let $\mathcal I$ be the finite set of pairs $(\lambda,i)$ in \eqref{eq:gxhmixed}, with $r=5^d$ indices $i$ in each block. For integral $z\in\mathbb Z^{\mathcal I}$ form the line $L(z)=\sum z_{\lambda i}L_{\lambda i}$. On the real space $\mathbb R^{\mathcal I}$ let $G_\lambda$ be the bilinear extension of
\begin{equation}\label{eq:gxhform}
                   G_\lambda(z,z')
                  =-\frac{(L(z),L(z'))_\lambda}{b_\lambda}.
\end{equation}
Only the $\lambda$ block contributes; the sign is explained by the dimension calculation below. Put
\[
                        A=2Q+2,\qquad J=Q+2=h+1
\]
(bounds for the generation argument).

\begin{proposition}\label{prop:gxhforms}
The forms $G_\lambda$ are positive semidefinite. There is a single linear map
\begin{equation}\label{eq:gxhiso}
       A_1:\mathbb R^d\longrightarrow\mathbb R^{\mathcal I},
       \qquad G_\lambda(A_1u,A_1v)=\langle u,v\rangle
                          \quad\text{for every }\lambda .
\end{equation}
\end{proposition}
\begin{proof}
On $X_\lambda$ let $W=L(z)+Ah_2-h_1$. Its restriction to $C_\lambda\times\{y\}$, $y\in H$ closed, has degree $-a_\lambda<0$, so $H^0(X_\lambda,W)=0$ by detection at closed points of the reduced surface; and $H^2(X_\lambda,W)=0$ by \eqref{eq:gxhvert} and the vertical direct image computation of Section~\ref{sec:gxhcomp}.

This holds for every integral $z$, including $z=0$, so \eqref{eq:gxheven} with the external coefficient of $Ah_2-h_1$ on this component gives
\begin{equation}\label{eq:gxhW}
        h^1(X_\lambda,W)=h^1(X_\lambda,Ah_2-h_1)
                             +\tfrac12 b_\lambda G_\lambda(z,z).
\end{equation}
Replacing $z$ by $mz$, $m\to\infty$, nonnegativity of the left side gives $G_\lambda(z,z)\ge0$, and homogeneity and continuity extend this to $\mathbb R^{\mathcal I}$.

By \eqref{eq:gxhinter} and \eqref{eq:gxhmapdeg}, in the $\lambda$ block every standard coordinate vector has the same squared length
\begin{equation}\label{eq:gxhL}
                    \Lambda_*=\frac{2g_H d_\lambda}{b_\lambda}
                            =\frac{2g_H pR}{h^2 Q^3}>0 .
\end{equation}
Pass to the Euclidean quotient of the block by the nullspace (a null vector is orthogonal to every vector, by positivity of the quadratic polynomial along real lines). By the lower bound in \eqref{eq:gxhinter} the normalized images $\bar e_i$ of distinct coordinate vectors satisfy $\langle\bar e_i,\bar e_{i'}\rangle\le1/g_H<1/2$, so $\|\bar e_i-\bar e_{i'}\|>1$.

If the quotient has dimension $d_\lambda'$, the $r=5^d$ disjoint open balls of radius $1/2$ about the $\bar e_i$ lie in the open ball of radius $3/2$ about $0$, so $5^d\le 3^{d_\lambda'}$ by comparing volumes, and $d_\lambda'\ge d$. Lifting $d$ orthonormal vectors of each quotient linearly to its block and concatenating gives \eqref{eq:gxhiso} ($A_1=0$ if $d=0$); no bound on the lifts is needed.
\end{proof}

For the rest of the construction fix a power
\begin{equation}\label{eq:gxhn}
            n=Q^{2e'},\qquad n\ge4r\sqrt{\Lambda_*},
            \qquad n^2\ge8(A+1)(B+2).
\end{equation}
(The letter $n$ is reused, the sheet set being fixed; $n$ does not depend on the real vectors under consideration.) If $\|v\|_2\le1$ and $z\in\mathbb Z^{\mathcal I}$ satisfies
\begin{equation}\label{eq:gxhclose}
                      |z_\nu-n(A_1v)_\nu|\le1
                              \qquad(\nu\in\mathcal I),
\end{equation}
the triangle inequality in each Euclidean quotient gives
\[
                  \sqrt{G_\lambda(z,z)}
                    \le n+r\sqrt{\Lambda_*}\le5n/4 .
\]
Only the $r$ entries of one block enter. By \eqref{eq:gxhcompest}, \eqref{eq:gxhhsize}, the product calculation and $H^1(H,Ah_2)=0$, the first term of \eqref{eq:gxhW} is at most $(B+2)a_\lambda h(A+1)$. Consequently
\begin{equation}\label{eq:gxhsmall}
 \begin{split}
      h^1(X_\lambda,L(z)+Ah_2-h_1)
        &\le \left(\frac18+\frac{25}{32}\right)b_\lambda n^2\\
        &=\frac{29}{32} b_\lambda n^2
                      < h^0(C,\mathcal I_\lambda(J n^2 h_1)).
 \end{split}
\end{equation}
Indeed by \eqref{eq:gxhcompest} the last dimension is $\ge(Jn^2-B-1)a_\lambda>hn^2a_\lambda=b_\lambda n^2$, as $J=h+1$ and $n^2>B+1$. The estimate holds simultaneously for all $\lambda$ and all $z$ in \eqref{eq:gxhclose}.

\subsection{Generation with a uniform twist}\label{sec:gxhgen}

\sectionopening{In this subsection, we prove a uniform generation bound for the line bundles associated to integral approximations of the vectors in Section~\ref{sec:gxhforms}.}

\subsubsection{Use of all component ideals}

\sectionopening{Here we use the component ideals of Section~\ref{sec:gxhcomp} to obtain sections of the direct image on the whole curve $C$.}

Fix $z$ as in \eqref{eq:gxhclose} and put $W=L(z)+Ah_2-h_1$ on $X$. Since $A\ge2Q+1$ and all vertical degrees of $L(z)$ are zero, the vertical direct image $\mathcal V$ of $W$ on $C$ is locally free and commutes with base change (Section~\ref{sec:gxhcomp}).
\begin{lemma}\label{lem:gxhgenfirst}
The line $L(z)+J n^2h_1+Ah_2$ is generated by its global sections.
\end{lemma}
\begin{proof}
Put $j=Jn^2$ and suppose $\phi\ne0$ is a linear functional on $H^1(C,\mathcal V(jh_1))$. The sum map $\bigoplus_\lambda\mathcal I_\lambda\to\mathcal O_C$ is injective (restriction to $C_\lambda$ detects the $\lambda$-summand), an isomorphism at every generic point, with finite-support cokernel; so after tensoring with the locally free $\mathcal V(jh_1)$ it is onto on $H^1$, and $\phi$ pulls back nontrivially to
\[
              H^1(C,\mathcal V\otimes\mathcal I_\lambda(jh_1))
\]
for some $\lambda$. A section $s\ne0$ of $\mathcal I_\lambda(jh_1)$ gives an injection $s:\mathcal O_{C_\lambda}\to\mathcal I_\lambda(jh_1)$ with finite-support cokernel, since $\mathcal I_\lambda$ embeds in the domain sheaf $\mathcal O_{C_\lambda}$, the action factors through it, and $s$ is generically nonzero on $C_\lambda$.

After tensoring with $\mathcal V$, $s$ is again onto on $H^1$, so $s\mapsto\phi\circ s$ is a linear injection
\[
        H^0(C,\mathcal I_\lambda(jh_1))
                 \longrightarrow H^1(C_\lambda,
                                      \mathcal V|_{C_\lambda})^\vee .
\]
By base change and the vertical computation the dualized group is $H^1(X_\lambda,W)$, contradicting \eqref{eq:gxhsmall}. Hence $H^1(X,W+J n^2h_1)=0$; the asserted line has generated vertical fibres by \eqref{eq:gxhvert}, so the relative generation criterion of Section~\ref{sec:gxhcomp} applies after adding back $h_1$.
\end{proof}

\subsubsection{Moving the large twist to the Hermitian factor}

\sectionopening{Here we apply the vanishing bounds of Section~\ref{sec:gxhcomp} to transfer the large twist to the Hermitian factor.}

If $G=L'+j h_1+m h_2$ is a generated line with $L'$ mixed, then
\begin{equation}\label{eq:gxhvan}
 H^1(X,G+r' h_1+t h_2)=0\qquad
                (r'\ge B+1,\ t\ge\max(Q,m+2Q)).
\end{equation}
Indeed take three sections of $G$ without common zero (dimension argument of Lemma~\ref{lem:gxhdiff}) and put $E'=r'h_1+t h_2$. In the exact Koszul complex ending at $G+E'$ the preceding terms are three copies of $E'$, three of $E'-G$ and one of $E'-2G$, with vanishing $H^1$, $H^2$, $H^3$ respectively: the first by the external product calculation, \eqref{eq:gxhcompest} and \eqref{eq:gxhhbasis}; the second by \eqref{eq:gxhvert} and reduction to the direct image; the third by the cohomological dimension of $X$. The short exact sequences of images give \eqref{eq:gxhvan}.

For $n=Q^{2e'}$ as above let
\[
     P_1=F_1^{2e'},\qquad P_2=F_2^{2e'},\qquad
     D'=P_2^*D_X=h_1+n^2 h_2,\qquad T=2A+2Q=6Q+4 .
\]
Thus $P_1,P_2$ raise the corresponding coordinates to the power $n^2$, and by \eqref{eq:gxheigen} $P_1^*=P_2^*=(-Q)^{2e'}=n$ on mixed lines; only $P_2$ is used for pushforwards. We first prove
\begin{equation}\label{eq:gxhgen}
                L(z)+T D'\quad\text{and}\quad -L(z)+T D'
                       \quad\text{are generated}.
\end{equation}
Pulling back the generated line of Lemma~\ref{lem:gxhgenfirst} by $P_2$ gives the generated line
\[
                     G=nL(z)+J n^2h_1+A n^2 h_2 .
\]
Applying \eqref{eq:gxhvan} with $r'=n^2>B+1$ and $t=(T-A)n^2$, where $T-A=A+2Q$, gives
\[
           H^1(X,P_1^*V)=0,\qquad
                  V=L(z)+(J+1)h_1+T n^2 h_2 .
\]
The map of Lemma~\ref{lem:gxhcomp} for the absolute $n^2$-power and $\mathcal U=\mathcal O_C$ extends to a map
\[
                     (P_1)_*\mathcal O_X\to\mathcal O_X(Bh_1)
\]
by tensoring over $\mathbf F_p$ with the identity on the prime-field charts of $H$ (well defined on intersections by the construction at infinity), and its composite with $\mathcal O_X\to(P_1)_*\mathcal O_X$ is $z_0^B$. The power map on $C$ is finite on affine charts (group exponents of finitely many algebra generators modulo $n^2$; $k$ is perfect); hence so is $P_1$, by the product description. Tensoring with $V$ and using the projection formula in a trivialization, $z_0^B:H^1(X,V)\to H^1(X,V+Bh_1)$ factors through $H^1(X,P_1^*V)=0$, hence is zero; additivity suffices, despite the scalar change of $P_1$.

It is also onto, since the vertical direct image of $V$ is locally free by \eqref{eq:gxhvert} and $z_0^B$ has finite-support cokernel on it. So $H^1(X,V+Bh_1)=0$, and adding one more $h_1$ gives generation by the relative argument, the vertical fibres being generated. As $T\ge J+B+2$, tensoring with a generated horizontal line gives the first assertion of \eqref{eq:gxhgen}.

The second follows by replacing $(z,v)$ by $(-z,-v)$ in \eqref{eq:gxhclose}. No flatness of a power map on the singular curve $C$ is used.

\subsection{Presentations of vector bundles over the section ring}\label{sec:gxhframes}

\sectionopening{In this subsection, we turn the generating sections of Section~\ref{sec:gxhgen} into matrices over the graded ring and study their behaviour in exact sequences.}

\subsubsection{Conventions and the exact triples}

\sectionopening{Here we represent vector bundles by locally split inclusions and six maps corresponding to the coordinates of Section~\ref{sec:gxhprod}.}

We pass from vector bundles on $X$ to bundle data \eqref{eq:gdmat} over $\mathfrak R_d$. A presentation of a vector bundle $\mathcal V$ of width $a$, twist $t$ and exponent $e$ is a locally split inclusion $\iota$ with six maps $b_i$ such that
\begin{equation}\label{eq:gxhframe}
 \begin{gathered}
  \iota:\mathcal V\longrightarrow\mathcal O_X(tD_X)^a,\qquad
  b_i:\mathcal O_X(tD_X)^a\longrightarrow\mathcal V(eD_X),\\
                  b_i\iota=y_i^e\,1_{\mathcal V}.
 \end{gathered}
\end{equation}
Here $t,e\ge0$ and $y_i^0=1$. The matrices $D_i=\iota(eD_X)b_i$ have entries in $(\mathfrak R_d)_e$ by \eqref{eq:gxhsurface} and satisfy \eqref{eq:gdmat}, the middle factor of $D_iD_l$ being $y_i^e$ (suitably twisted). The resulting bundle datum represents $\mathcal V$, and increasing its twist by $s$ with the same matrices presents $\mathcal V(sD_X)$.

On $y_i\ne0$, trivialized by $y_i$, $\im(y_i^{-e}D_i)=\im\iota$. For any bundle datum \eqref{eq:gdmat} the local projectors have the same image on overlaps, the joint solution space of \eqref{eq:gdsol}, so these direct summands glue to a vector bundle.

Let $\mathcal B_d$ be the real vector space on the bundle data over $\mathfrak R_d$ modulo middle minus ends of the exact triples of Section~\ref{sec:gdpush} (exactness being required on every ungraded left module on which some coordinate acts bijectively).
\begin{lemma}\label{lem:gxhframe}
Every vector bundle on $X$ admits such a presentation. Taking the class of the associated bundle datum in $\mathcal B_d$ is independent of choices and additive on exact sequences of vector bundles. Conversely taking the associated bundle sends an exact triple to an exact sequence of vector bundles. In particular Euler characteristic of the associated bundle tensored with any fixed coherent sheaf gives an additive scalar invariant.
\end{lemma}
\begin{proof}
For $t\gg0$, $\mathcal V^\vee(tD_X)$ is generated (Section~\ref{sec:gxhcurve}); dualizing the evaluation and twisting gives $\iota$ in \eqref{eq:gxhframe}, locally split since the quotient in the evaluation is locally free. Restriction of Hom from the ambient bundle to $\mathcal V$ is surjective on sheaves, and for the target $\mathcal V(eD_X)$ its kernel is a fixed coherent sheaf twisted by $eD_X$.

For $e$ with vanishing $H^1$ of this kernel, each $y_i^e 1_{\mathcal V}$ lifts to some $b_i$. This proves existence, with $t$ arbitrarily large.

Given a morphism of bundles and a presentation of the source, choose one of the target with large twist; each component of the composite of the morphism with the target inclusion extends to the ambient bundle of the source by the same Hom restriction argument, with target the line of the indicated twist. The threshold depends only on the source inclusion, not on the number of target components, and by \eqref{eq:gxhsurface} the resulting matrix is homogeneous of degree the difference of the target and source twists. For a short exact sequence choose the three presentations with increasing twists and lift both arrows.

Module condition: for each of the four active $y_i$, the degree-zero part of $\mathfrak R_d[1/y_i]$ is the corresponding product chart algebra. Indeed on the horizontal charts every section has finite filtration index on the first, resp.\ the form $w^{-j}f$, $f\in F_j$, on the second, and similarly on the vertical charts by the monic bases. Equalizing the two denominator exponents gives surjectivity on the rectangle; injectivity follows by restriction to the dense open of each component ($X$ reduced). The full homogeneous localization is the Laurent extension of this degree-zero ring by $y_i$.

On the affine chart the short exact sequence splits (the quotient is finite projective), hence stays split exact after extension to the Laurent ring and tensoring with any ungraded module on which $y_i$ is bijective; there the solutions are the images of the projectors, which commute with this tensor product.

The lifted matrices induce the same maps on these images, the powers of $y_i$ identifying the twists, and the two inactive coordinates are invertible only on $0$. So the lifted sequence is an exact triple, with no flatness assumption on the module.

Two presentations of one bundle are compared by lifting the identity from each to a common presentation of large twist; this gives exact triples ending in zero, so the classes agree (the zero datum has class $0$ by the triple of zero data). Hence the class is well defined and additive. Conversely, apply an exact triple to the full localization at each active coordinate, an allowed module.

Taking the pieces of degree zero after the prescribed twists preserves exactness, the matrices having the differences of twists as degrees; the induced maps of idempotent images are exact on each chart and agree on intersections. Finally, a short exact sequence of vector bundles is locally split, so stays exact after tensoring with a coherent sheaf.
\end{proof}

\subsection{A bounded presentation of the pushed lines}\label{sec:gxhrows}

\sectionopening{In this subsection, we use the generation theorem of Section~\ref{sec:gxhgen} to bound the degrees and sizes of matrices presenting direct images under the vertical power map.}

\subsubsection{Vertical coefficient maps}

\sectionopening{Here we extract coefficients along the finite map $F^{[M]}$ of Section~\ref{sec:gxheuler} to describe the vertical direct image (Lemma~\ref{ed:vertical-coefficients}).}

Put $M=n^2$, a positive power of $Q$ (unrelated to the truncation order of the finite interval), $P_H=F^{[M]}$ as in Section~\ref{sec:gxheuler}, and
\[
                  E_H=(P_H)_*\mathcal O_H,\qquad
              E=(P_2)_*\mathcal O_X=p_2^* E_H .
\]
The last equality holds on product charts by extension of scalars on the first factor.

On the affine $Z$-chart write $\phi$ for the endomorphism of $H_{\rm aff}$ mapping $u,y$ to $u^Q,y^Q$ and fixing $k$. For this map the source algebra over the target has presentation
\begin{equation}\label{eq:gxhvertbasis}
     k[u_t,y_t]/(u_t^h-y_t^Q-y_t)\,[T_0]/(T_0^Q-u_t),
             \qquad u=T_0,\quad y=T_0^{Q+1}-y_t .
\end{equation}
Indeed $(T_0^{Q+1}-y_t)^Q=u_t^{Q+1}-y_t^Q=y_t$ and $y^Q+y=u^{Q+1}$, and $u_t=u^Q$, $y_t=y^Q$, $T_0=u$ is the inverse substitution. Thus $1,u,\ldots,u^{Q-1}$ is a basis over the image of $\phi$, and by iteration (base-$Q$ digits of $i$) $u^i$, $0\le i<M$, is a basis over the image of the coordinate $M$-th power.

With $Y,Z$ interchanged the same holds on the other chart, so $E_H$ is locally free of rank $M$ and $P_2$ is finite flat.

Let $\lambda_i$ be the coefficient of $u^i$ in the iterated basis, as an element on the target.
\begin{lemma}\label{ed:vertical-coefficients}
For every $0\le i<M$ the coefficient map satisfies
\begin{equation}\label{eq:gxhvertcoef}
               \lambda_i(D^H_{M m})\subset D^H_{m+Q-1}
                                    \qquad(m\ge0).
\end{equation}
\end{lemma}
\begin{proof}
For one $Q$-step we allow initial total degree at most $Qm+Q-1$. For a monomial $u^a y^{Qb+s}$ with $0\le s<Q$, expand
\[
                u^a\phi(y)^b\bigl(u^h-\phi(y)\bigr)^s .
\]
The term using $l$ powers of $u^h$, $0\le l\le s$, contributes a target coefficient of degree at most
\[
 \begin{split}
       \big\lfloor(a+hl)/Q\big\rfloor+b+s-l
       &\le m+s+\big\lfloor(Q-1-s+l)/Q\big\rfloor\\
       &=m+s\le m+Q-1 .
 \end{split}
\]
The inequality uses $a+Qb+s\le Qm+Q-1$, and reduction by the monic equation for $u_t$ does not increase total degree. Since the additive term $Q-1$ is reproduced at each step, iteration proves \eqref{eq:gxhvertcoef}.
\end{proof}

Each $\lambda_i$ extends to a map $E_H\to\mathcal O_H((Q-1)h_2)$. Indeed write a source element on the $Y$-chart as $y^{-M m} f$ with $f\in D^H_{M m}$ ($Mm$ at least the total degrees of the monomials in $U/Y,Z/Y$ used); by target linearity its image on the intersection is $y_t^{-m}\lambda_i(f)$ in the $Z^{Q-1}$ trivialization, and in the $Y^{Q-1}$ trivialization it is $y_t^{-m-(Q-1)}\lambda_i(f)$, regular by \eqref{eq:gxhvertcoef}, and independent of $m$ by target linearity and injectivity into the localization. With $Y,Z$ interchanged we get a second block of $M$ coefficient maps. On each chart one block is a basis of coefficient maps in the local trivialization, so the two blocks give a locally split inclusion.

For the return map of $Z$ use the first block: its entries are the sections $U^i Z^{M-i}$ ($0\le i<M$) of $\mathcal O_H(Mh_2)$, i.e.\ sections of $E_H(h_2)$ on the target, mapping the ambient twist $Q-1$ to $E_H(Qh_2)$. The composite is $Z^Q\cdot1$ on the $Z$-chart by coefficient reconstruction, hence globally, the Hom sheaf being locally free on the integral curve.

For $Y$ use the second block. Horizontally use $\mathcal O_C\to\mathcal O_C((Q-1)h_1)^2$, $f\mapsto(z_0^{Q-1}f,z_1^{Q-1}f)$, with returns multiplying the respective components by $z_0,z_1$. Tensoring inclusions and returns, with zero returns for the two inactive coordinates, gives the presentation
\begin{equation}\label{eq:gxhEframe}
        E\ \text{of width }4M,\qquad t_E=Q-1,\qquad e_E=Q .
\end{equation}
No trace pairing for the inseparable morphism is used.

\subsubsection{A uniform presentation for each neighbour}

\sectionopening{Here we use the three generating sections supplied by Section~\ref{sec:gxhgen} to give a uniform presentation for both $L(z)$ and $-L(z)$.}

Put
\begin{equation}\label{eq:gxhc1}
               d_0=6T+2Q,\qquad c_1=d_0+Q=39Q+24 .
\end{equation}
For $L=\pm L(z)$, $z$ as in \eqref{eq:gxhclose}, choose three sections generating $-L+TD'$ (by \eqref{eq:gxhgen} and the dimension argument); dualizing gives a locally split inclusion
\[
                          L\longrightarrow\mathcal O_X(TD')^3 .
\]
Each section $P_2^*(y_i^{d_0})$ of $d_0D'$ is a combination of the three chosen sections with coefficients sections of $L+(d_0-T)D'$; by the Koszul resolution for the generators, ending at $d_0D'$, it suffices that
\begin{equation}\label{eq:gxhliftpowers}
  H^1(X,2L+(d_0-2T)D')=0,\qquad
  H^2(X,3L+(d_0-3T)D')=0 .
\end{equation}
Indeed, if $\mathcal K$ is the kernel of the last differential, the preceding rank-three term surjects onto $\mathcal K$ with kernel the initial line bundle, so the two vanishings give $H^1(X,\mathcal K)=0$. The first follows from \eqref{eq:gxhvan} with the generated line $2L+2TD'$ and
\[
              r'=d_0-4T=2T+2Q,\qquad t=(2T+2Q)M .
\]
Both bounds $r'\ge B+1$ and $t\ge\max(Q,2TM+2Q)$ hold, the vertical coefficient of the generated line being $2TM$. The second vanishing follows from the vertical computation since $(d_0-3T)M\ge2Q$. With $0$ for the inactive coordinates, the coefficients give the return maps of \eqref{eq:gxhframe} for the pulled-back coordinates.

Since $P_2$ is finite flat, $(P_2)_*$ is exact and preserves vector bundles (on affines a finite projective module over a finite projective algebra is projective over the base). Hence the resulting inclusion into $E(TD_X)^3$ has locally free quotient, hence splits locally; compose it with three copies of \eqref{eq:gxhEframe} twisted by $T$.

For each coordinate compose the two returns in reverse order, the second shifted by $e_E$; by the projection formula for $P_2$ the scalar factors multiply. Hence both $(P_2)_*(\pm L(z))$ admit presentations with
\begin{equation}\label{eq:gxhWframe}
                     a_W=12M,\qquad u_W=T+Q-1,\qquad d_W=c_1 .
\end{equation}
The constant $c_1$ is independent of $z$, the direction and $d$; the width $a_W=12M$ in \eqref{eq:gxhWframe} grows with $M$ and is divided by $M$ in the real combination.

\subsection{Round combinations under all additive invariants}\label{sec:gxhround}

\sectionopening{In this subsection, we combine the integral approximations of Section~\ref{sec:gxhforms} so that every additive functional gives a linear function of the Euclidean variable.}

\subsubsection{Linearity in the quotient}

\sectionopening{Here we use the vanishing of third differences in Section~\ref{sec:gxheuler} to prove additivity of $f(L)-f(-L)$ (Lemma~\ref{ed:odd-pushforward}).}

Brackets denote classes in $\mathcal B_d$, also of bundles via Lemma~\ref{lem:gxhframe}. For lines $L$ put
\[
        f(L)=[(P_2)_* L],\qquad \omega(L)=f(L)-f(-L).
\]
\begin{lemma}\label{ed:odd-pushforward}
The map $\omega$ is additive on the group of lines. For every mixed line $L$ one has
\begin{equation}\label{eq:gxhoddclass}
                    n\omega(L)=[E\otimes L]-[E\otimes(-L)] .
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:gxhdiff}, $f$ has vanishing third differences, $(P_2)_*$ and presentation classes being additive on exact sequences of bundles. The third difference at $0$ with increments $A,B,-A-B$ gives
\[
  0=f(A)+f(B)+f(-A-B)-f(-A)-f(-B)-f(A+B)
   =\omega(A)+\omega(B)-\omega(A+B).
\]
For a mixed line $L$, $P_2^*L=nL$ and additivity give $n\omega(L)=\omega(P_2^*L)$; the projection formula for $\pm L$ gives \eqref{eq:gxhoddclass}.
\end{proof}

For $\|v\|_2\le1$ write $nA_1v=\sum_z p_z z$ as a finite convex combination of integral $z$ as in \eqref{eq:gxhclose}: $p_z$ is the product over $\nu\in\mathcal I$ of the weights on the two integers adjacent to $n(A_1v)_\nu$ with barycentre $n(A_1v)_\nu$ (weight $1$ if it is an integer). For each $z$ with $p_z\ne0$ take presentations $W_z^\pm$ as in \eqref{eq:gxhWframe} for the two signs, and put
\begin{equation}\label{eq:gxhround}
                    R(v)=\sum_z\frac{p_z}{2hM}(W_z^+-W_z^-).
\end{equation}
Here $M=n^2$, and the weighted width is $\le\sum_z\frac{p_z}{2hM}\cdot2\cdot12M=12/h$. Additivity and the barycentre identity give
\begin{equation}\label{eq:gxhclass}
 \begin{aligned}
         [R(v)]&=\frac{n}{2hM}
                    \sum_{\nu\in\mathcal I}(A_1v)_\nu\omega(L_\nu)\\
               &=\frac{1}{2hM}
                    \sum_{\nu\in\mathcal I}(A_1v)_\nu
                          \bigl([E\otimes L_\nu]-[E\otimes(-L_\nu)]\bigr).
 \end{aligned}
\end{equation}
The second line is an identity of classes; the width bound for the representative \eqref{eq:gxhround} uses only $\sum_zp_z=1$, not the number of vertices of the integral box.

\subsubsection{The change of twist}

\sectionopening{Here we show that a common increase of the twists preserves the linear combination associated to each direction of Section~\ref{sec:gxhforms}.}

We show that a common increase of all twists leaves \eqref{eq:gxhclass} unchanged. Tensor product makes the group of vector bundles modulo exact sequences a ring; write $[\ ]_{\rm vb}$ for its classes and $1$ for its unit. Let $Z'$ be either the full fibre $z_0=0$ of $C$ times $H$, or $C\times\{o\}$.

Both are effective Cartier divisors on which each $L_\nu$ is trivial (Section~\ref{sec:gxhmixed}). Fixing a trivialization, form the fibre product of
\[
                         L_\nu\to\mathcal O_{Z'}
                                       \leftarrow\mathcal O_X .
\]
Its projections to $L_\nu$ and to $\mathcal O_X$ are onto with kernels $\mathcal O_X(-Z')$ and $L_\nu(-Z')$; both sequences split locally (the targets are lines), so the fibre product is a vector bundle. Comparing the two sequences and tensoring with $\mathcal O_X(Z')$ gives
\[
             ([L_\nu]_{\rm vb}-1)
                     ([\mathcal O_X(Z')]_{\rm vb}-1)=0.
\]
The same holds for $-L_\nu$. Using the first $Z'$ for $h_1$ and the $h$-th power of the second for $h_2=h[o]$, and factoring $x^h-1$ and $xy-1=(x-1)y+(y-1)$, we get
\[
       \bigl([L_\nu]_{\rm vb}-[-L_\nu]_{\rm vb}\bigr)
                   \bigl([\mathcal O_X(D_X)]_{\rm vb}-1\bigr)=0 ,
\]
and likewise for every nonnegative multiple of $D_X$. Tensor with $E$ and pass to $\mathcal B_d$ in \eqref{eq:gxhclass}. This uses triviality on the whole scheme fibre, nilpotents included.

Increasing all twists of a triple by the same integer $s\ge0$ keeps the matrices, the differences of twists and all ungraded solution spaces, so it acts on $\mathcal B_d$, and on classes of bundle presentations it is tensoring with $\mathcal O_X(sD_X)$. Applying the last identity to the right side of \eqref{eq:gxhclass} proves the assertion for the presentations on the left.

Increase every twist in \eqref{eq:gxhround} to
\begin{equation}\label{eq:gxhtwist}
                             t=2c_1
\end{equation}
(an increase, by \eqref{eq:gxhc1}) and write $R^+(v)$ for the result; its class is still \eqref{eq:gxhclass}. Define
\begin{equation}\label{eq:gxhtheta}
              \theta_i=R^+(\mathbf e_i)
                              \qquad(1\le i\le d)
\end{equation}
for the real standard basis. Then for any additive scalar invariant $\nu$ on exact triples,
\[
                \nu(R^+(v))=\sum_{i=1}^d v_i\nu(\theta_i)
                            \qquad(\|v\|_2\le1)
\]
by linearity of \eqref{eq:gxhclass} in $v$. Each term of $R^+(v)$ has exponent $c_1$ and twist $2c_1$, and the weighted width is $\le12/h\le 2c_1$, so the family is round with bound $2c_1$ in the sense of Section~\ref{sec:gxmarkedpair}, with one representative for all invariants at each $v$.

\subsection{The joint calculation at every nonnegative grade}\label{sec:gxhjoint}

\sectionopening{In this subsection, we evaluate the joint pairing of the combinations in Section~\ref{sec:gxhround} in every degree $j\geq0$.}

The identity \eqref{eq:gxmarkeddual} is eventual; for our presentations it can be computed from grade zero. We first let both lists act via the commutative algebra $\mathfrak R_d$, with joint dimension $h_j^{\rm com}$, and then realize the first list over the left order of \eqref{eq:gxhalgebras}.

\subsubsection{Two successive kernels}

\sectionopening{Here we identify the successive kernels for the two actions of Section~\ref{sec:gxhprod} with spaces of sections on $C\times H$.}

For a graded $\mathfrak R_d$-module $M'$ let $\widetilde{M'}$ be given on the product cover of $X$ by degree-zero homogeneous localization (local rings identified by Lemma~\ref{lem:gxhframe}); $M'\mapsto\widetilde{M'}$ is exact, and $\widetilde{M'(l)}=\widetilde{M'}(lD_X)$.

Modules are finite over $R_0$, so kernels in finite sums of their twists are finite (noetherian argument of Section~\ref{sec:gxhcurve}). The covering cohomology in a fixed grade is the cohomology of the twisted sheaf, the inactive localizations being zero.

\begin{lemma}\label{lem:gxhgoodsolutions}
For a good such module $M'$ let $W$ be any bundle datum over $\mathfrak R_d$ of twist $t$ and exponent $e$, with $t\ge2e$. Then the solution module $J_W(M')$ is good. Its sheaf is the tensor of $\widetilde{M'}$ with the associated bundle of $W$, including the twist of the presentation.
\end{lemma}
\begin{proof}
The sheaf assertion follows from the split idempotent description on the four active charts. In grades $j+t$ and $j+t+e$ ($j\ge0$) the augmentation is an isomorphism onto sections by goodness, so by left exactness it identifies the kernels of the equations with sections.

For higher cohomology suppress $D_X$ from the twists. Let $\iota:K\hookrightarrow Y=\widetilde{M'}(t)^{a_W}$ be the solution sheaf. By \eqref{eq:gdmat} each matrix gives $r_i:Y\to K(e)$ with $r_i\iota=y_i^e$, and $r=(r_i)_i:Y^6\to K(e)$ is surjective on the cover, $y_i$ being invertible on its chart. Its kernel $K'\subset Y^6$ has return maps
\[
          y_i^e 1_{Y^6}-\operatorname{in}_i\,\iota(e)r:
                                      Y^6\longrightarrow K'(e),
\]
where $\operatorname{in}_i$ inserts the $i$-th summand: their composite with $r(e)$ is $0$ by the scalar identity, and they restrict to $y_i^e$ on $K'$. Repeating for $K'\subset Y^6$, with next kernel $K''$, gives
\[
 \begin{split}
       0&\to K'(j-e)\to Y(j-e)^6\to K(j)\to0,\\
       0&\to K''(j-2e)\to Y(j-2e)^{36}\to K'(j-e)\to0 .
 \end{split}
\]
The middle terms are acyclic in positive degrees since $j+t-e,j+t-2e\ge0$, so $H^i(K(j))\cong H^{i+2}(K''(j-2e))=0$ for $i>0$ by the two-direction cover of $X$.
\end{proof}

Apply the lemma to $N$ with the second presentation, then to its solution module (which keeps the other action, the lists commuting) with the first; all terms of $R^+$ have $t=2c_1$, $e=c_1$. For the associated bundles $\mathcal V_U,\mathcal V_W$ the simultaneous kernel gives
\begin{equation}\label{eq:gxhcom}
       h_j^{\rm com}(U,W)=
                    \chi(X,\mathcal N(jD_X)\otimes\mathcal V_U
                                             \otimes\mathcal V_W)
                                      \quad(j\ge0).
\end{equation}
This matches the original arrays: the first kernel is a graded submodule of copies of a twist, and equality in its target grade is checked through the same inclusion, so the two systems are imposed simultaneously on arrays with entries in $N_{j+u_U+u_W}$, each shift counted once. The tensor product in \eqref{eq:gxhcom} is the sheaf tensor product of the locally split projectors.

\subsubsection{The sign and the normalization}

\sectionopening{Here we apply the simultaneous isometries of Section~\ref{sec:gxhforms} to obtain the pairing $-\kappa\langle u,v\rangle$ and compute the contribution of a single system.}

Fix $j\ge0$ and put $\mathcal V=\mathcal N(jD_X)$. By Lemma~\ref{lem:gxhframe} the right side of \eqref{eq:gxhcom} is additive on exact triples in both entries, so \eqref{eq:gxhclass} may be used in both; no additivity of dimensions of individual kernels is needed.

For lines $L,L'$ and the coefficient $\mathcal V\otimes E\otimes E$, the four signed terms
\[
 \chi(L+L')-\chi(L-L')-\chi(-L+L')+\chi(-L-L')=(\partial_{2L}\partial_{2L'}\chi)(-L-L')
\]
are four times the pairing by \eqref{eq:gxheuler}, and the coefficient has rank $P^2 M^2$ on each component by \eqref{eq:gxhcurveN} and \eqref{eq:gxhvertbasis}. Thus for $\|u\|_2,\|v\|_2\le1$
\begin{equation}\label{eq:gxhnegative}
 \begin{aligned}
   h_j^{\rm com}(R^+(u),R^+(v))
     &=\frac{4P^2M^2}{(2hM)^2}
                \sum_\lambda (-b_\lambda)\,
                         G_\lambda(A_1u,A_1v)\\
     &=-g_*P^2\langle u,v\rangle
       =-\kappa\langle u,v\rangle ,
 \end{aligned}
\end{equation}
using \eqref{eq:gxhiso} on every component and $\sum_\lambda b_\lambda=h^2 g_*$ by \eqref{eq:gxhcurve}. For a single system the coefficient is $\mathcal V\otimes E$, an external product by \eqref{eq:gxhcurveN} and the description of $E$, so Lemma~\ref{lem:gxhodd} gives
\begin{equation}\label{eq:gxhsingle}
             \sum_W R^+(v)(W)\dim_k J_W(N)_j=0
                                     \qquad(j\ge0).
\end{equation}
Here the external product structure is essential: generic ranks control the second differences in \eqref{eq:gxhnegative}, but not the constant and linear terms of an Euler characteristic.

\subsection{Returning the first argument to the order}\label{sec:gxhorder}

\sectionopening{In this subsection, we lift the first argument of the pairing in Section~\ref{sec:gxhjoint} to the order while preserving the required dimensions.}

\subsubsection{A block construction}

\sectionopening{Here we construct block matrices over the order of Section~\ref{sec:gxhprod} that induce the prescribed maps on its module.}

Put $\mathcal A=\widehat{S^0}$, $\mathcal B=\widehat{N^0}$, $\delta=c_1$ and $X_i=y_i^\delta$ (also for the central images). For a first presentation in $R^+(-u)$ of width $a'$ let $e_i$ be its matrices mapped along $\mathfrak R_d\to\mathcal B$, so that $e_i e_j=X_i e_j$, and let $f_i$ be homogeneous lifts of degree $\delta$ to matrices over $\mathcal A$; they exist since $\delta\ge Q$ by \eqref{eq:gxhc1} and reduction is onto in these degrees (Section~\ref{sec:gxhprod}).

Over $\mathcal A$ put
\begin{equation}\label{eq:gxhAB}
                 A_i=\binom{X_i I}{X_i I-f_i},\qquad
                 B_i=\begin{pmatrix}f_i&X_i I\end{pmatrix}.
\end{equation}
Then $B_iA_i=X_i^2I$ over $\mathcal A$, and, grouping the two internal entries, $A_iB_j\in M_{a'}(\mathfrak L_d)$ since its lower left block $(X_iI-f_i)f_j$ reduces to $0$. Let $D_j$, of width $6a'$, have blocks $(D_j)_{il}=\delta_{jl}A_iB_j$. Then $D_iD_j$ vanishes outside column $j$, with $(l,j)$ block
\[
                        A_l B_i A_i B_j=X_i^2 A_l B_j .
\]
This is \eqref{eq:gdmat} with exponent $2\delta$; the new presentation gets twist $t+\delta=3c_1$. The two internal coordinates are entries of elements of the order, so they do not multiply the charged width again.

\begin{lemma}\label{lem:gxhorder}
With any fixed second presentation of nonnegative twist, the new first presentation on $N$ has the same joint dimension in every grade $j\ge0$ as the old one acting via the commutative algebra. The comparison is induced by a map of graded solution modules and respects the second equations.
\end{lemma}
\begin{proof}
Let $a=j+t+u_W$ be the old grade of entries and suppress the second array index. As the order acts on $N$ through the top left entry, the new first equations for blocks $z_i$ with entries in $N_{a+\delta}$ are
\begin{equation}\label{eq:gxhorder}
                 X_i e_l z_l=X_l^2 z_i\qquad(0\le i,l\le5).
\end{equation}
An old solution $z$ gives $z_i=X_i z$, a solution of \eqref{eq:gxhorder} since $e_l z=X_l z$, and of the second equations since $X_i$ is central.

Conversely, $N_b\hookrightarrow N_0\otimes H_{\rm aff}$ for every $b$ ($N_0$ the thick affine ring of \eqref{eq:gxhaffinefree}), by the definition of the diagonal pieces and the monomial basis, and $X_0=1$ on affine representatives. Taking $i=l=0$, then $l=0$, in \eqref{eq:gxhorder} gives
\[
                     e_0 z_0=z_0,\qquad z_i=X_i z_0
                              \quad\text{in affine values}.
\]
Hence $e_l z_0=e_l e_0 z_0=X_l z_0$ there. The identity $X_l z_i=X_i z_l$, homogeneous of grade $a+2\delta$, holds in that grade by injectivity, so the $z_i/X_i$ glue on the active charts to a section in grade $a$; as $a\ge0$, goodness of $N$ gives a unique $z\in N_a$ (entrywise) with affine value $z_0$. Its old first equations hold by the affine identities and injectivity in the target grade.

So do the second equations (block zero, injectivity in the appropriate grade), and $X_i z=z_i$ in grade $a+\delta$ for every $i$ by the affine identities, also for inactive axes. Hence the two maps are inverse bijections; the forward map is multiplication by a fixed column of central elements with the indicated shifts, hence a map of graded modules over the central ring.
\end{proof}

\subsubsection{The spectator theorem}

\sectionopening{Here we replace $u$ by $-u$ in the calculation of Section~\ref{sec:gxhjoint} to realize $\kappa u_i$ for every $i$ and every nonnegative degree.}

\begin{theorem}\label{thm:gxhspectator}
Let $k$ be algebraically closed of characteristic $p>0$. There are common nonnegatively graded algebras $\mathfrak L,\mathfrak R$ over $k[y_0,\ldots,y_5]$, regular from degree $Q=p^3$, and a bound
\begin{equation}\label{eq:gxhc}
                          c=3c_1=117Q+72
\end{equation}
with the following properties. For every integer $d\ge0$ there are a good commuting module $N$ finite over the central polynomial ring, a scale $\kappa>0$, and a round right family $\theta_1,\ldots,\theta_d$ with bound $c$. For every real $u$ with $\|u\|_2\le1$ there is a left combination $w_u$ of weight at most $c$ satisfying
\begin{equation}\label{eq:gxhspectator}
          h_j(w_u,\theta_i)=\kappa u_i
                  \qquad(1\le i\le d,\ j\ge0).
\end{equation}
For every finite interval $[0,B_*]$ the same $N$ and scale satisfy the presentation of Section~\ref{sec:gxmnetwork} with bounds \eqref{eq:gxhbudget}. These bounds precede the choice of $d$, of the real vectors and of the disjoint sets.
\end{theorem}
\begin{proof}
For fixed $d$ take $N$ as in \eqref{eq:gxhalgebras}, $\kappa=g_*P^2$, the right presentations \eqref{eq:gxhtheta}, and the block constructions for $R^+(-u)$ with their original coefficients as $w_u$. The bounds on their twists, exponents and sums of weighted widths are
\[
 \begin{array}{c|ccc}
        &\text{twist}&\text{exponent}
                          &\text{weighted width}\\ \hline
 \text{right}&2c_1&c_1&12/h\\
 \text{left}&3c_1&2c_1&72/h
 \end{array}
\]
All are $\le c$ since $Q\ge8$. The right family is round by Section~\ref{sec:gxhround}. Lemma~\ref{lem:gxhorder} compares dimensions for individual pairs of terms, before combining, and \eqref{eq:gxhnegative} for $(-u,\mathbf e_i)$ gives $h_j(w_u,\theta_i)=-\kappa\langle-u,\mathbf e_i\rangle=\kappa u_i$, i.e.\ \eqref{eq:gxhspectator}. Theorem~\ref{thm:gxhnetwork} supplies the bounds for the same $N$. For $d=0$ the right list is empty and zero combinations serve for the sole direction.

Proposition~\ref{prop:gxhalgebras} gives the common regularity threshold $Q$. Take the two common algebras of Section~\ref{sec:gxmarkedpair}, adjoining the component algebras for all $d$ to the diagonal central algebra with finite exceptional support; their regularity refers to the section identity and vanishing on the tail, and the good spectator modules have finite-dimensional pieces.

Include the presentations in the corresponding components and pull back the module and the presentation of Theorem~\ref{thm:gxhnetwork} along the projections. By Section~\ref{sec:gxmarkedpair}, exact triples are preserved under inclusion (check on the image of the component idempotent) and the equations on $N$ are unchanged, so all assertions hold for the common algebras.
\end{proof}

\begin{corollary}\label{cor:gxhspectator}
In Theorem~\ref{thm:gxmmarked} use the six-coordinate spectator and choose the bounded allowance at least \eqref{eq:gxhc} before fixing the dependent intervals. The spectator regularity, roundness, simultaneous presentations and numerical duality required in that theorem are then satisfied. Under its remaining incidence, operator, coefficient and colour hypotheses for these choices, its vanishing conclusion follows.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:gxhspectator} with the orthonormal coordinates of the given Euclidean space. Its assertion for all $j\ge0$ implies the eventual identity \eqref{eq:gxmarkeddual}, and \eqref{eq:gxhbudget} has exactly the independence required to choose the grid parameters. Apply Theorem~\ref{thm:gxmmarked}.
\end{proof}

Here the numerical identity is a calculation with simultaneous equations on the spectator; its identification with a supported comparison on the incidence uses the geometric and coefficient assumptions of the preceding argument. The arithmetic part of the spectral exclusion is a separate question.

\section{From the geometric estimate to the spherical bound}

\subsection{Vanishing with a single marked construction}\label{sec:gxhmarked}

\sectionopening{In this subsection, we apply the coordinate identities of Section~\ref{sec:gxhorder} to recover the prescribed vector from a single marked object.}

In Section~\ref{sec:gxmarkedeta} the charge varies with its unmarked coefficients fixed; for the spectator just constructed the unmarked term already vanishes after taking the right combinations, before any comparison of two charges.

Keep $q=5$, $c_1=39p^3+24$ and $c=3c_1$ as in \eqref{eq:gxhc} (the power $p^3$ comes from the auxiliary curve; the residue cardinality of the place may be another power of $p$). Fix a real Euclidean space of dimension $d$ with an orthonormal basis, disjoint sets $C_i$ and unit ball vectors $u_i$; take $N,\theta_\nu,\kappa$ as in the proof of Theorem~\ref{thm:gxhspectator}, $w_i=w_{u_i}$, and in \eqref{eq:gxdualvalue}
\[
                   t=\kappa^{-1},\qquad A_i=C_i .
\]
All quantities on the right are evaluated in this one realization of the marked data; $E^+$ denotes its uncut object.

\begin{proposition}\label{prop:gxhmarked}
Under the hypotheses for the supported calculation of Theorems~\ref{thm:gxdualvalue} and~\ref{thm:gxuncutsamp}, for every supported pair $\xi=(x,V)$, set $A$ and integer $b\ge 5c_1$ one has
\begin{equation}\label{eq:gxhmarked}
       \sum_W\theta_\nu(W)c^\Theta(S_{W,b},V,A;0)
                                      =H(\xi,A)_\nu
                                    \qquad(1\le\nu\le d).
\end{equation}
Thus $p_\theta(E^+;\xi,A)=H(\xi,A)$. In a triangle \eqref{eq:gxdiscardcut} for $E^+$ whose discarded term is locally null as in Corollary~\ref{cor:gxdiscardtransfer}, the retained object $K$ satisfies the same identity.
\end{proposition}
\begin{proof}
For $W$ in a right support the exponent is $\le c_1$, so $S_{W,b}$ is good by Section~\ref{sec:gxmarkedeta}; the right action is unchanged in lifting the first action to the order. By \eqref{eq:gxhsingle} at the coordinate direction,
\[
          \sum_W\theta_\nu(W)\dim_k(S_{W,b})_l
            =\sum_W\theta_\nu(W)\dim_k J_W(N)_{b+l}
            =0\qquad(l\ge0).
\]
As $Z_l$ and the pair factors in \eqref{eq:gxdualcoeff} do not depend on $W$, at each index of the background sum
\[
                     \sum_W\theta_\nu(W) S^{(2)}(S_{W,b},V)=0 .
\]
For the remaining terms put $n_L=5c$. By \eqref{eq:gdeuler}, \eqref{eq:gxmarkediter} and \eqref{eq:gxhspectator},
\[
 \begin{aligned}
       \sum_W\theta_\nu(W)e(S_{W,b},w_i)
        &=\sum_{m=1}^{6}(-1)^{m-1}\binom{6}{m}
                               h_{b+mn_L}(w_i,\theta_\nu)\\
        &=\kappa (u_i)_\nu .
 \end{aligned}
\]
This includes the sign change in the first argument from the proof of Theorem~\ref{thm:gxhspectator}. Inserting both equalities into \eqref{eq:gxdualvalue} gives the left side of \eqref{eq:gxhmarked} as
\[
         \sum_{i,\gamma} (u_i)_\nu I(\xi)_\gamma\,
                          \mu(C_i\cap\gamma A)=H(\xi,A)_\nu
\]
by \eqref{eq:gxmarkedH}; all sums are finite and the pair uses the original sheet throughout.

Take $n_R=5c_1$ in \eqref{eq:gxuncutvalue}. Since \eqref{eq:gxhmarked} holds at each $b=ln_R$ and the six weights sum to $1$, the identity holds at twist zero, without the numerical formula for $S_{W,0}$. The transport to $K$ is Corollary~\ref{cor:gxdiscardtransfer}. For $d=0$ both identities hold trivially in the zero space.
\end{proof}

\begin{theorem}\label{thm:gxhmarked}
Keep the incidence and the measure, symmetry and representation hypotheses of Section~\ref{sec:gxmarkedav}. Assume the geometric, operator, coefficient and colour hypotheses of Theorem~\ref{thm:gxmmarked} for the marked construction above, with allowance $c$ fixed before choosing the intervals. No construction with all left combinations set to zero is required. Then
\[
            L_{w_P^{(2)}}=L_\chi=0\qquad\text{on }\ker(1-T)^s .
\]
For any fixed class and lift \eqref{eq:gxmarkedlift}, there are coefficients $b_j,d_l$ and for each $\delta>0$ a finite $W_{\rm out}\ge0$ such that
\begin{equation}\label{eq:gxhmarkedbound}
           |\ell_\Phi(H)|\le \delta B_\Phi+
                                     (W_{\rm out}/s!)D_\Phi
\end{equation}
uniformly over the Euclidean spaces, disjoint sets, vectors and maps $\Phi$ of Section~\ref{sec:gxmarkedav}.
\end{theorem}
\begin{proof}
Fix the class and finite lift, and use the common algebras of Theorem~\ref{thm:gxhspectator}. Choose the graph and line parameters of Theorem~\ref{thm:gxgraphvanish}, hence the grades $F,\ldots,F+r$ for Theorem~\ref{thm:gxqiter}. This fixes $b_j=b(t_j)$, $d_l=b(s_l)$ in \eqref{eq:gxmarkedcost} and the interval $[0,b_0+F+r]$ for the presentations; apply \eqref{eq:gxhbudget} on it and take the common bound $M_0$ of \eqref{eq:gxmM}.

Given $\delta$, use the tolerance \eqref{eq:gxqtolerance}, the counts \eqref{eq:gxmcount} and $W_{\rm out}=W(\rho(s))$ of \eqref{eq:gxqresult}, $\rho$ being the bound on counts. All choices so far precede the dimension and the disjoint list. Now take the data of Proposition~\ref{prop:gxhmarked}; Theorem~\ref{thm:gxmgoal} gives a diagram with the prescribed signs, sections and arrow estimates whose positive corner is $E^+$.

By Theorem~\ref{thm:gxqiter} the retained object $K$ at this corner satisfies \eqref{eq:gxmarkedcut}. Theorem~\ref{thm:gxgraphvanish} at the selected threshold makes the discarded term locally null on the required opens, so $p_\theta(K)=H$ by Proposition~\ref{prop:gxhmarked}.

For a finite object $J$ in this realization put $z(J)=\ell_\Phi(p_\theta(J))$. Theorem~\ref{thm:gxmarkedright} and roundness (Section~\ref{sec:gxmarkedpair}) give the variation bounds, linearity on triangles and the change of twists: the norm for each member of a disjoint list uses its own unit direction, hence its own combination of weight $\le c$, and these combinations are permitted simultaneously in \eqref{eq:gxmarkedbill}. Thus
\[
 \begin{aligned}
          |z(J)|&\le B_\Phi n(J),\\
          s!\,(\nabla z)(J)
                  &=\ell_\Phi(\Delta_{\mathcal T}p_\theta(J))
                    =\sum_l \langle s_l,r_l;p_\theta(J)\rangle_\Phi .
 \end{aligned}
\]
The second line follows from Lemma~\ref{lem:gxmarkedfactorial}, \eqref{eq:gxmarkedchange} and \eqref{eq:gxmarkedexact}, and gives $s!\,|(\nabla z)(J)|\le D_\Phi n(J)$. Applying \eqref{eq:gxmarkedcut} to $z$ with $p_\theta(K)=H$ gives \eqref{eq:gxhmarkedbound}. Lemma~\ref{lem:gxmarkedfinite} then gives vanishing on the chosen class, and Proposition~\ref{prop:gxdualremove} on the kernel.
\end{proof}

For the incidence class of \eqref{eq:gxdualtarget} only its own finite lift is needed. In \eqref{eq:gxhmarkedbound} there is no limit in the place, the gallery length or the nilpotence exponent; the uniformity is over the data entering the averaging at the fixed incidence. A separate choice of the incidence and its constants for every putative spectral point is admissible if the omitted value has already been fixed on the stipulated neighbourhood.

\subsection{The probability space and the two actions for a placed word}\label{sec:gxhadelic}

\sectionopening{In this subsection, we verify the symmetry and partition hypotheses for the lattice action on the adelic probability space used in Section~\ref{sec:gxhmarked}.}

In this subsection $E$ is the number field, $v$ the selected place of residue characteristic $p$ and $G$ the Chevalley group over $E$, including the product in Hypothesis~\ref{hyp:gap}. Put
\[
        \Omega=G(\mathbb A_E)/G(E),\qquad
        \gamma x=\widehat\gamma x,\qquad
           \widehat\gamma=(1,\ldots,\gamma_v=\gamma,\ldots,1).
\]
Let $\mu$ be the invariant Borel probability on $\Omega$, and let the smaller lattice $\Gamma\subset G(E_v)$ of Proposition~\ref{prop:paired} (any allowed coordinates and depths) act on $\Omega$. The auxiliary lattice $\Gamma'$ supplies comparisons among ordinary lattices, and the last implication of Proposition~\ref{prop:paired} makes a comparison satisfying its incidence condition return to $j(\Gamma)$.

\begin{proposition}\label{prop:gxhadelic}
For this action:
\begin{enumerate}
\item The symmetry hypothesis of Section~\ref{sec:av} holds. For each point of the joint approximate spherical spectrum the exact local representation constructed in Section~\ref{sec:omit}, restricted to $\Gamma$, has the required norm bound.
\item The action satisfies \eqref{apf:coc}--\eqref{apf:coords}. The uniform partition hypothesis \eqref{apd:cells} holds, including on the finite products with sheets used in Section~\ref{sec:gxmfinite}.
\item For this $p$ there exists a rich base with the wide-flag property of Section~\ref{apd:arrows} on which one can make the tower of Theorem~\ref{apf:ex}. The exact actions and the simultaneous evaluation of Theorem~\ref{apg:state} and Proposition~\ref{apg:real} are available with this base.
\end{enumerate}
\end{proposition}
\begin{proof}
Proposition~\ref{prop:paired} retains the conclusions of Proposition~\ref{prop:lattice}; in particular generators have algebraic entries in the original faithful matrix representation, which we use also when the coordinates for restriction of scalars in $j$ are chosen independently of the algebraic numbers.

The quotient is standard Borel: partition it into the successive Borel differences of the countable open charts of the discrete quotient, as in the proof of Proposition~\ref{apd:matrixcells}; each piece is Borel isomorphic to a Borel subset of the adelic matrices, a countable union of compact metrizable pieces with the given Borel structure.

Translation and the first available section $s$ are Borel. In that proposition the group is closed in $\SL_m(\mathbb A_E)$: $\det=1$ on the Chevalley representation by generation by root groups at every place, and an adelic matrix satisfying the (closed) defining equations locally is an adelic point of the group, since after clearing finitely many denominators the closed embedding and its inverse on its image are given by integral regular functions, the inverse matrix in determinant one being polynomial.

The subgroup $G(E)$ is discrete by the entry argument of the same proposition; for a product use the direct sum representation.

All local norms in the Gram limit of Section~\ref{sec:omit} use only the translation
\[
                  \sigma(\gamma)f(x)=f(\gamma^{-1}x)\qquad(f\in L^2(\Omega,\mu)),
\]
$L^2$ being the closure of the Borel step functions: for $z\in\C[\Gamma]$ one applies the norm bound for $z$ to finite sums of translates of the approximate vectors and passes to Gram limits. The commuting symmetries are translations away from $v$ by Proposition~\ref{prop:lattice}. In a product they act in both factors and the projection of the rational points to the local product is dense by the same root group argument. Neither a splitting of $\Gamma$ nor ergodicity of its action is needed here.

Use the countable target group $G(E)\times\Gamma$ for \eqref{apf:coc} and the cocycle
\[
               (\gamma,x)\longmapsto
                 (s(\gamma x)^{-1}\widehat\gamma s(x),\gamma).
\]
The cocycle identity holds pointwise by cancellation of intermediate factors. For the representation convention write, with the matrix basis $B_j$ of Section~\ref{sec:lattice} over $\Q$,
\[
        \widehat\gamma^{-1}B_j h
                     =\sum_i A(h,\gamma)_{ji}B_i .
\]
Substituting $(h,\gamma)$ and then $(h',\lambda)$ gives the argument $(\widehat\gamma\widehat\lambda)^{-1} B_j hh'$, hence
\[
             A(hh',\gamma\lambda)=A(h,\gamma)A(h',\lambda).
\]
For $h=s(\gamma x)^{-1}\widehat\gamma s(x)$ this matrix sends the column of traces against $s(x)^{-1}$ to that against $s(\gamma x)^{-1}$. Expanding the entries in a $\Q_l$-basis of $E\otimes_\Q\Q_l$ at each rational place $l$ gives \eqref{apf:coords} with copies of one rational matrix. Using all places recovers each entry of $s(x)^{-1}$ via matrix units, so the columns separate points.

Apply Proposition~\ref{apd:matrixcells} to the compact set of hats of the finite list of moves and their inverses. Fix the uncovered mass $\epsilon>0$; the compact set and $\epsilon$ enter $D_0$ in \eqref{apd:cells}, which is fixed before the finite family of measurable sets to be approximated and its fine tolerance $\xi>0$. For each such family the proposition gives approximation with zero error on a retained set $\Omega'$ with $\mu(\Omega\setminus\Omega')\le\epsilon$.

For finitely many sheets slice these families over all sheets; one partition serves for the union of these families, and crossing its cells with individual sheets leaves the incidence count of each move with a permutation unchanged. The group elements of these moves on $\Omega$ lie in the fixed list of Section~\ref{sec:gxmfinite}, so the bound is independent of the number of sheets.

Start with Theorem~\ref{apb:hard} at $p$. Corollary~\ref{apb:transport} preserves its estimates, with the same constant, under the embeddings in what follows. Theorem~\ref{apc:entropyflags} applies for every nonempty finite uniform space. Use Theorems~\ref{ape:single} and~\ref{ape:product}, taking the common extension in the latter as base $F$. In particular a partition ignoring a coordinate can use cuts supported off its site. This is the product hypothesis of Theorem~\ref{apf:ex}; with countability of $\Gamma$ (finite generation) and the columns above, all its hypotheses hold, and it supplies the tower. Use Theorem~\ref{apg:state}, retaining its extension $F_2$; Proposition~\ref{apg:real} applies to any subsequent category over $F_*\ge F$ with central coefficients as there. This proves the last assertion.
\end{proof}

The norm argument and the coefficient construction use the same action on sets: $\sigma(\gamma)\mathbf1_A=\mathbf1_{\gamma A}$, while in \eqref{apg:sym} the pullback has $P_\gamma\mathbf1_{\gamma A}=\mathbf1_A$ and $m_\gamma=P_{\gamma^{-1}}$ in \eqref{apg:move}. Hence
\[
        e_{\gamma A}\rho_\gamma=\rho_\gamma e_A,\qquad
        \int\mathbf1_{C_i}\,\sigma(\gamma)\mathbf1_A\,d\mu
                                  =\mu(C_i\cap\gamma A).
\]
This agrees with \eqref{eq:gxmarkedH}. The finite sheet permutations for \eqref{eq:gxmdensity} enter only the diagram estimate; no weak containment on the enlarged space is used.

\subsection{Compatibility of the coefficient fields in the marked calculation}\label{sec:gxhbase}

\sectionopening{In this subsection, we choose a common coefficient field for the two lifts and the action constructed in Section~\ref{sec:gxhadelic}.}

Keep the action of Proposition~\ref{prop:gxhadelic}, and put
\[
                 k=\overline{\F}_p,\qquad
        \Lambda=k[[u]],\qquad \mathscr K=k((u)).
\]
Here $\Lambda$ is the parameter ring, not the operator algebra of Appendix~\ref{aph:denom}.

\begin{proposition}\label{prop:gxhbase}
Assume the geometric hypotheses of Corollary~\ref{apj:use} on the original model and the hypotheses for its transport in Section~\ref{sec:glifted}. Then the action and realization assumptions in that transport and in Section~\ref{sec:gwscale} hold. In the application of the first and second lift theorems and Section~\ref{sec:gxmnetwork}, one can take a common wide base $F_*$, a single coefficient category over $F_*$ for all the first lifts in a marked construction and the prescribed scalar embeddings for both actions. This assertion assumes the geometric and regularity hypotheses on the underlying graded modules in those theorems.
\end{proposition}
\begin{proof}
\proofstep{The scalars of the operator construction}
Take the base $F$ of Proposition~\ref{prop:gxhadelic}. Extend the regular algebras with their faithful matrix ranks from $\F_p$ to $k$ as in Section~\ref{apg:scalar}. For the evaluation used in Appendix~\ref{aph:denom} we need just $\alpha_0$ and the column $(1)$ over $\F_p$. By \eqref{apg:all} the element $u=\alpha_0(1)$ has rank one. For $w$ with $uwu=u$ the idempotents satisfy $\operatorname{rank}(uw)=\operatorname{rank}(wu)=1$, so $\operatorname{rank}(1-uw)=\operatorname{rank}(1-wu)=0$ and faithfulness gives $uw=wu=1$, i.e.\ $u$ is a unit over the prime field. Extending the two identities \eqref{apg:sym} linearly and multiplying on the right by $\widehat u^{-1}$ gives \eqref{aph:beta}, using only linearity of the evaluation maps. Lemma~\ref{aph:retract} supplies the right module map used after dilation. In particular the construction requires no simultaneous choice in \eqref{apg:row} for the columns of a geometric section.

By Proposition~\ref{prop:gxhadelic} the action meets the hypothesis in Corollary~\ref{api:row}. With the stated geometric assumptions, Corollary~\ref{apj:use} gives the operators on the original model. In particular the normalized tuple needed in Theorem~\ref{aph:labels} comes from the geometric restriction and flag argument of Corollary~\ref{aph:geo}.

Theorem~\ref{aph:labels} fixes the sections and the two coefficient algebras before any further extension, scalar embedding or category. We may fix $F_*\ge F$ containing the required extension, for instance by retaining the system $F_2$ in Theorem~\ref{apg:state} at the outset. Proposition~\ref{apg:real} applies with this $F_*$ and with every further base.

The wide-flag property persists by Corollary~\ref{apb:transport}. The transport in Section~\ref{sec:glifted} changes the geometric entries and their degrees while retaining the operator identities and the action on measurable sets.

\proofstep{The first action}
By Theorem~\ref{apd:extend} over the perfect field $\F_p$ choose the initial split category with central $k$ over $F_*$, including the scale-one functor on $\mathcal S(F_*)$, which need only be $\F_p$-linear. In each successive step use an actual category $\mathcal S(T)$ with central $k$ and an embedding $F_*\to T$ as in Section~\ref{sec:gwscale}.

For an arbitrary category over $F_*$ first pass through its defining scale-one exact realization in such a category. On $\mathcal S(T)$ change scale by $r^{-a}$ using Lemma~\ref{apd:scale}, where $r$ is a power of $p$ and $a=\dim P$. Apply Proposition~\ref{aph:couple} with the embedding $c\mapsto c^{1/r}$ of $k$. This gives \eqref{eq:gwletter} and \eqref{eq:gwrpair}.

The projection for $A$ comes from $e_A$ over $\F_p$; by \eqref{apg:nat}, before the last scale-one realization its rank is $r^{-a}\ell(U)\,N(e_A)=r^{-a}\ell(U)\mu(A)$. The constant projections in the dilations have the same rank by \eqref{apd:limitformula} applied to equal copies with the reciprocal scale, and neither the embedding of $k$ nor the last scale-one realization changes it. The calculation applies on each successive split category of Section~\ref{sec:gxlattice}, with base field, scale rule and formal sections chosen once for all arrows.

\proofstep{A common target for the arcs}
Fix one set of marked data, i.e.\ the list $C_i$, the scale $t$ and the left combinations $w_i$. The algebra of Section~\ref{sec:gxlattice} uses one $\mathfrak L$ for all dimensions, and the construction there chooses one functor on each of the categories in the iteration. Apply Theorem~\ref{thm:gxlaurent}. Arbitrarily many variables in \eqref{eq:gxseveral} are supplied by the successive categories just described and the ordered iteration in that theorem.

Its target is over $F_*$ with central $\mathscr K$ and realizes the scalar action of $\Lambda$ by the inclusion $\Lambda\subset\mathscr K$. Exactness is needed only on the lattice diagrams of Theorem~\ref{thm:gxlaurent}, not for the additive extension on every module.

Choose the array of independent entries as in Section~\ref{sec:gxgeneric}, simultaneously for all indices of a countable grid; this uses countability of $k$ and uncountability of $u\Lambda$. At each vertex the $s$ elementary symmetric coefficients are algebraically independent, since the entries are algebraic over them and have transcendence degree $s$.

Hence the coefficient field $K=k(t_1,\ldots,t_s)$ of the generic fibre embeds into $\mathscr K$ at each vertex, possibly differently at different vertices, and all resulting column objects lie in the one realization over $\mathscr K$ above. Comparisons need commute only with the scalar functions of the array specified in Proposition~\ref{prop:gxmmeans}; they need not identify different embeddings of $K$.

\proofstep{Colours after means}
Theorem~\ref{thm:gxtransport} gives the move law for each arrow between patches on which the change of sheet is constant. On the diagrams of Section~\ref{sec:gxmfinite} the uniform density estimate is \eqref{eq:gxmdensity}. The cell bound of Proposition~\ref{prop:gxhadelic} and the wide-flag property of $F_*$ thus allow Corollary~\ref{apd:local} to be used with the fixed expanded shape in Section~\ref{sec:gxmmeans}.

Proposition~\ref{prop:gxmmeans} gives one target $\mathcal D$ over $F_*$ and exact $\mathscr K$-linear means, which by \eqref{eq:gxmeanrank} preserve the Boolean and move equations and average projection ranks. The second action needs the colours of the pieces themselves: at a fixed patch and grade $b$, by Proposition~\ref{prop:gxfinite} and \eqref{eq:gxmeandensity},
\[
      r(\overline K_{C'})\ \le\
             C(V,\Delta b)t\,s_{b_0}(N)\,\mu(C') .
\]
This is \eqref{apg:ac} with a finite constant for that object, not necessarily uniform over patches and grades (unlike \eqref{eq:gxmdensity}).

\proofstep{The second action}
Apply Theorem~\ref{aph:labels} on $\mathcal D$ with $K$ in that theorem equal to $\mathscr K$ and with
\[
                        k\longrightarrow\mathscr K,\qquad
                                    c\longmapsto c^{1/r}.
\]
Changing scale by $r^{-a}$ gives \eqref{eq:gxrootfun} and \eqref{eq:gxrootcolour} for all colours simultaneously. The root map is defined on the perfect field $k$ and the functor on the original category is $\mathscr K$-linear, so no root of $u$ or of a rational function of the arc entries is assumed. The resulting categories remain over $F_*$, so Corollary~\ref{apd:limit} applies with a common field for all powers $r$ and one limit on the entire diagram.
\end{proof}

Thus the two actions do not require two independent probability spaces: the first projections represent the measurable sets and the second realization restricts these projections to the pieces. The independence of the arc entries is a choice in $\Lambda$ and imposes no independence on the measurable sets in the spectral argument.

\subsection{A shorter power and the normalization of the squared trace}\label{sec:gxhpowers}

\sectionopening{In this subsection, we lower the exponent required in Section~\ref{sec:ann} and determine the factor relating the product of the two traces to the squared character.}

Return to the doubled word; here $W$ is the finite Weyl group of the product and $b=|\Phi^+|$ for that product. We give two refinements of the numerical reduction: the first uses the degree of a flag basis, the second keeps both factors of the normalization \eqref{eq:twoconst}. Neither is needed for a loss merely independent of the tensor exponent.

\begin{lemma}\label{lem:gxhpowers}
Theorem~\ref{thm:ann} and Corollary~\ref{cor:uniformwords} hold for
\[
                            h\ge k+b+1 .
\]
In particular the geometric assertion \eqref{eq:insertedrel} of Theorem~\ref{thm:tworelations} holds in this range, with $k=k_0$ there.
\end{lemma}
\begin{proof}
Use the polynomial ring $R$ and $R_0=R/(\delta)$ of Section~\ref{sec:liftword}. For the finite flag $\mathcal F$ of Lemma~\ref{lem:flag} define a column on a word $u$ by
\[
               E_u(f)_\epsilon=f(\bar x_\epsilon)
                         \qquad(f\in\mathcal F).
\]
Then $E_u$ preserves products and the grading, and $E_u(\mathcal F)\subset H_u^0$, by induction on word length from the empty word: on prepending a letter with finite root $\alpha$ and finite reflection $r$, put $(Jf)(w)=r(f(rw))$; the specialized recursion \eqref{eq:cons} requires
\[
                            E_u(f),\ E_u\big((f-Jf)/\alpha\big)\in H_u^0 .
\]
This holds since the divided difference preserves the flag (Lemma~\ref{lem:flag}), also for a negative highest root, where the reflection is unchanged and the quotient changes sign; hence also for words with affine letters. The construction evaluates a section at the finite part of each endpoint and does not change the endpoint conditions on word maps.

Write $p_0$ for the weight denoted by $p$ in \eqref{eq:lparts}. By the congruences across reflections, $f(w)=wp_0-p_0$ lies in $\mathcal F[1]$. The basis of Lemma~\ref{lem:flag} gives
\[
                  f^{b+1}=\sum_i r_i f_i,\qquad
          \deg f_i\le b,\qquad
          \deg r_i=b+1-\deg f_i\ge1
\]
with $r_i\in R_0$. On $D_a$ the reduction of $Y_a$ is $E_{D_a}(f)$. Lift $r_i$ and $E_{D_a}(f_i)$ homogeneously to $\widetilde r_i\in R$ and $u_i\in H_{D_a}$. As the specialization is the quotient of the lattice by $\delta$,
\begin{equation}\label{eq:gxhflagpower}
              Y_a^{b+1}=\sum_i\widetilde r_i u_i+\delta u_*,
                             \qquad u_*\in H_{D_a}[b].
\end{equation}
Extend these sections to the double by the constant section on the second half. For homogeneous $J\in H_{z_a}$, multiplication by $JC_a$ puts every term, even without its scalar coefficient, in the lattice with full endpoint one, since the lattice is closed under products and $C_a$ vanishes at every other endpoint; these are maps from the empty word.

By \eqref{eq:rotate} a positive-degree scalar times any such map has zero trace, since moving the scalar at the empty word multiplies the value by $Q^{\deg r}\ne1$. Hence
\[
                      \mathcal T_\emptyset(JY_a^{b+1}C_a)=0 .
\]

All terms of $J(B_a+Y_a)^hC_a$ not covered by this equality have a factor $B_a^{k+1}$; their vanishing is the calculation using \eqref{eq:bothgamma} and \eqref{eq:killfull}, whose uniform bound on the initial segment in the proof of Corollary~\ref{cor:uniformwords} holds for homogeneous multiples of $B_a^{k+1}C_a$ (first on a finite homogeneous basis, then by extracting positive-degree scalar factors), hence for the present terms. Since \eqref{eq:gxhflagpower} uses only maps from the empty word, with the same initial segment range Proposition~\ref{prop:placedtrace} and Theorem~\ref{thm:chamber} give \eqref{eq:insertedrel} by the proof of Theorem~\ref{thm:tworelations}.
\end{proof}

\begin{corollary}\label{cor:gxhpowers}
The conclusions of Corollaries~\ref{cor:openlinesZ} and~\ref{cor:finiteG5} and Proposition~\ref{prop:finiteG6} hold for $h\ge k_0+b+1$, under their other assumptions and with the initial segment range of Lemma~\ref{lem:gxhpowers}.
\end{corollary}
\begin{proof}
In the calculation on the ordinary support the only annihilation required for the opposite line is
\[
      c(F^Z_{\bar a})^h\xi_a^\circ
         = u_a^h\,\tau_a^\circ\left(
                  \sum_{g\in\mathcal R}
               [g,\emptyset,C(a,h,1),f(g\mathcal I)]\right)=0 .
\]
The first equality is the pushforward calculation of Section~\ref{sec:openlinesZ}, the second is Lemma~\ref{lem:gxhpowers}. On the own line the first power already annihilates the class, so by expansion the $h$-th power of any linear combination of the two first Chern operators annihilates it; so does the difference of the corresponding twist from one, which factors through that combination as in the proof of Corollary~\ref{cor:openlinesZ}.

The classes and pairings of Theorem~\ref{thm:finiteG4} are built from $C_a$ and $f$, independently of $h$, and the open calculation just checked enters \eqref{eq:finiteG5} after $J$. After the restrictions $R_c$, (G3) uses only the Laurent polynomial formula, valid for all integers $h\ge1$ if all $v_{a,d}>0$, and the corrections by $I_c$ use the same linear pairings. This proves \eqref{eq:finiteG5}. In \eqref{eq:finiteG6} the $h$ sections are the quotient coordinates of the corresponding $h$ summands, with no simultaneous zero on the indicated support. Their Koszul identity and the telescoping formula for \eqref{eq:finitePhi} use the chosen $h$ throughout.
\end{proof}

\subsubsection{The length of a longest element in the scalar factor}

\sectionopening{Here we use the longest element of the Weyl group to bound the factor $\Pi(Q)\Pi(Q^{-1})$ in the interval argument of Section~\ref{sec:gxhchoice}.}

For a product projector let $\chi_U$ be the character of its image $U$ and retain $\alpha,\beta$ from \eqref{eq:twoconst}. At a joint spectral point $\eta$ put
\begin{equation}\label{eq:gxhscale}
        \lambda=\frac{\alpha\beta}{Q^L}
             =\Pi(Q)\Pi(Q^{-1}),\qquad
              b'_0 b'_1=\lambda|\chi_U(\eta)|^2 .
\end{equation}
Here $L=|D|$ as in Theorem~\ref{thm:primitive}. The second identity is \eqref{eq:bopposite} with the two pairings on opposite sides as in Theorem~\ref{thm:finiteG4}; the powers $q_{\bar a}^{-L}$ contribute $Q^{-L}$ once since $q_0=1$, $q_1=Q$, and the phase of the character cancels by adjunction. Moreover
\begin{equation}\label{eq:gxhscaledown}
                      \lambda\ge Q^b .
\end{equation}
Indeed, all terms being positive, $\Pi(Q)=\sum_{w\in W}Q^{\ell(w)}\ge Q^{\ell(w_0)}=Q^b$ for a longest element $w_0$, and $\Pi(Q^{-1})\ge Q^{-\ell(1)}=1$. Hence if a moment product omits values above $C Q^h$ in the sense of Section~\ref{sec:moment}, division by $\lambda$ gives the exponent $h-b$ for the squared character: $k_0+1$ for $h=k_0+b+1$, and $k_0+|W|-b$ for the original $h=k_0+|W|$. This concerns only the numerical bound in the reduction; excluding the selected values still needs an independent vanishing argument.

\subsection{Uniform choices for an actual doubled word}\label{sec:gxhchoice}

\sectionopening{In this subsection, we choose the arithmetic and geometric data for both halves of the doubled word and apply the normalization of Section~\ref{sec:gxhpowers} to a prescribed interval.}

Fix a nonempty finite diagram with no isolated vertices and a product projector of Section~\ref{sec:ann}. Write $U$ for the irreducible image of $P\boxtimes P'$, and fix a prime $p$ and a length bound $k_0\in\Z_{\ge0}$. Use
\[
                      h=k_0+b+1,\qquad b=|\Phi^+|
\]
on the product (the construction also works at $h=k_0+|W|$). Let $s_0$ be the ordinary separation order and $s$ the dimension of the parameter space of the eventual incidence. The exponent of an exterior tensor projector is fixed independently of the integer $N$ below.

\subsubsection{Choices preceding the local field}

\sectionopening{Here we choose bounds on the residue cardinality and the absolute ramification index that suffice for the two actions of Section~\ref{sec:gxhadelic}.}

\begin{proposition}\label{prop:gxhdepth}
There are $Q_{\min},e_{\min}$ such that for every number field and finite place of residue characteristic $p$ with $Q\ge Q_{\min}$ and absolute ramification $e\ge e_{\min}$ one can use a single pair of lattices for the trace calculation and the marked construction. Both ordered halves have the same doubled model up to the indicated change of cut.

This model satisfies the hypotheses of Sections~\ref{sec:greplace} and~\ref{sec:glifted} concerning the original gallery, its formal comparisons and its operator construction. Its lines can be chosen with
\begin{equation}\label{eq:gxhdepth}
                 q_0=1,\quad q_1=Q,\qquad
                 \frac{a_0}{Qs_0}=\frac{a_1}{s_0}<2 ,
\end{equation}
and with the same opposite exponents $a_i$ in the cone and the ambient model. The bounds are independent of a centre of the length locus and of the interval under consideration.
\end{proposition}

\begin{proof}
Choose the ample cocycle, the word $D$ and the projectors in Theorem~\ref{thm:primitive}. The word contains every affine simple node of both factors of the product, so $d=2|D|=2L\ge2$. The two words are $DD^*$, $D^*D$, and the sites are the cuts at $2L$ and $L$ of $DD^*$, with the partial Frobenius convention of \eqref{eq:partfrob}.

Only one projective model, for $DD^*$, is needed; the ordinary fibres of the rotated words enter the comparisons, and the two rotations are not identified by inverting a Frobenius map on schemes.

Take the common bound on the initial segment of Lemma~\ref{lem:gxhpowers}, enlarged for the bounded families in Section~\ref{api:balls}, $r_*=h_*=3$ for the initial finite comparisons (these levels include the scheme cores and the first bracket neighbourhood of Section~\ref{sec:gcore}), and $n_0(d)\ge d$. The constants in \eqref{eq:gliftbounds} depend only on the fixed polynomial lifts and the input bound.

Compute them first at $u=b_M(3n_0+d)$, then compute $b_h$ and $u'$ by Section~\ref{sec:gformal} and \eqref{eq:gextra}, and use them also at $u'$. Choose $R$ to satisfy \eqref{eq:radii}, \eqref{eq:huradius}, \eqref{eq:gsize} and both requirements of \eqref{eq:gwide}. None of the lower bounds on $R$ at this step involves the auxiliary matrix rank $en$.

In the notation of Section~\ref{sec:gsize}, now $E_*,H,K=nH$ and $W_*=10E_*+4H$ are fixed. Take the ramification threshold so that
\[
        e\ge\max(100 E_*,W_*+K+1),\qquad
                        en\ge 2(nW_*)^2+nW_*+3 .
\]
As $E_*\ge b_M R$, this covers \eqref{eq:radii}. Choose $b_{\rm num}$ with the strict inequality of Section~\ref{sec:gsize}; the root pairings and $A_l$ are fixed by the word. In Lemma~\ref{api:num} the rational proportions $b_{\rm num}^j$ are fixed now, but the denominators of its solutions are cleared, simultaneously for all subsets, only after $Q$ and the common factor $c$ are chosen; the resulting integral cut degree may depend on both and is unrelated to $h$. Take $Q_{\min}$ at least each of
\[
                 p^4,\quad Q_*,\quad b_{\rm num}^{d+1},
                               \quad K-1+2p^2 .
\]
Here $Q_*$ is taken for all rotations as in Section~\ref{sec:gcore}; it bounds the nilpotence indices of finitely many ordinary return fibres fixed over $\F_p$, so it can be imposed before constructing the $Q$-dependent rotated cores. For $Q=p^f$, $Q\ge Q_{\min}\ge p^4$ gives $f\ge4$, as required for the link filtration, where $q_0'=p^2$ and $q_1'=p^{f-2}$ are both divisible by $p^2$. All bounds at this stage are simultaneous over the finite lists of the construction.

At the given place take Proposition~\ref{prop:paired} in the power basis of Section~\ref{sec:gsize}, with ambient depth four. Take the smaller group's depth to clear traces and inverse traces through bound $100 E_*$ and to ensure \eqref{eq:separation}. This is a finite compactness requirement by Section~\ref{sec:lattice}. The higher layers have $n(e-W_*)\ge K+1$ slots and $K,K+1\le nW_*$, so the linear rank and the two powers meet the assumptions of Section~\ref{sec:zip}. Apply Theorem~\ref{thm:dpairs} with the common degree choices of \eqref{eq:gpure}, longer list first; these degrees may depend on the place, and no preceding bound uses them.

By Theorem~\ref{thm:gblocks} we obtain the model $X$ smooth along its reduced support $Z$, the ample flag of the two-move locus, and the applicability of Corollary~\ref{apj:use} for our action by Proposition~\ref{prop:gxhadelic}. This uses that the original finite diagram, hence the product, has no isolated vertices.

Theorems~\ref{thm:gordinary} and~\ref{thm:gtower} identify the reduced and finite schemes with their transports. Use Proposition~\ref{prop:gambientcore} at level three for the actual scheme core. Theorem~\ref{thm:gformal} and Proposition~\ref{prop:gfullframes} then compare the entire completions at that core with their line bundle trivializations. In particular Theorem~\ref{thm:gspecialcompare} applies at level zero for all orders in the degeneration parameter.

The level stays fixed because the last theorem compares the horizontal closures of a fixed closed subscheme of $W_0$, to arbitrary order $t$; in particular the special scheme fibres used for the coefficient classes are compared with their multiplicities. The cohomological intervals and later powers of coordinates act on this fixed construction.

For the lines set $c$ as in \eqref{eq:gpure} and take a common sufficiently divisible large power $B_{\rm lin}$ in Section~\ref{sec:gdegrees}. Put
\[
 \begin{aligned}
          C_{\rm lin}&=2c B_{\rm lin}/Q, &
            s_0&=B_{\rm lin}N_*,\\
          a_0&=Q C_{\rm lin}(Q-1),&
          a_1&=C_{\rm lin}(Q-1).
 \end{aligned}
\]
By \eqref{eq:gratio} we may choose $B_{\rm lin}$ so that $C_{\rm lin}=(Q+2)u_0$ with $u_0$ large enough for Corollary~\ref{cor:recordsep} at all the required positive levels. By \eqref{eq:gline} and \eqref{eq:gfullframes} these lines restrict to the same lines used in \eqref{eq:sharpnew}, with \eqref{eq:gopposite} on the completions. The order obtained from the recorded chambers is at least $s_0$, since
\[
   (Q-1)(Q+K-1)-(Q+2)(Q-p^2)
                    =K(Q-1)+(p^2-4)Q+2p^2+1>0 .
\]
By Corollary~\ref{cor:gcost} the ambient order $s_0$ (of ordinary ideal powers) satisfies \eqref{eq:gxhdepth}. The normalized trivializations and the separating subsystems allow Proposition~\ref{prop:linearjets} on this model with this smaller order; no estimate of $B_{\rm lin}$ in terms of $Q$ is needed.
\end{proof}

\subsubsection{An interval and one scalar}

\sectionopening{Here we use the scalar factor of Section~\ref{sec:gxhpowers} to place a value $z(N)$ in a given open interval for every sufficiently large admissible $N$.}

Let the spread bound $D_i^*$ (not a half word) satisfy
\[
               D_i^*\ge1+\max_{x\text{ an endpoint on side }i}|\xi(l(x))|,
                 \qquad D_i^*\ge d_i^*+2 ,
\]
with $d_i^*$ from \eqref{eq:margin}; the extra unit in both allows a change of separation order. The first bound is finite since the word is fixed, the second is independent of $Q$ by the minor description in Section~\ref{sec:weightsites}. Put
\[
              C_* = 4^L\prod_{i=0,1}
                       \big[10^4(1+2D_i^*)\big]^h .
\]

\begin{lemma}\label{lem:gxhinterval}
At a place as in Proposition~\ref{prop:gxhdepth}, let
\[
                        C_* Q^{h-b}\le z_-<z_+ .
\]
There exist positive integers $A,e_i,w_i$ such that, for all sufficiently large integers $N$, setting
\[
                P_*=NA,\qquad E_i^*=Ne_i,\qquad W_i^*=Nw_i ,
\]
we have \eqref{eq:marginbound} with order $s_0$ and
\begin{equation}\label{eq:gxhinterval}
 \begin{gathered}
    v_{i,d}=E_i^*-a_i d>0,\qquad
    u_{i,d}=-W_i^*-(P_*+1)a_i d,\\
    R_i(N)=\sum_d\mu_{i,d}\left(\frac{-u_{i,d}}{v_{i,d}}\right)^h,
            \qquad r'_i=(-1)^h R_i(N),\\
    z(N)=\lambda^{-1}R_0(N)R_1(N)\in(z_-,z_+),\qquad
              r'_0\ne\sum_d\mu_{0,d}.
 \end{gathered}
\end{equation}
Moreover $v_{i,d}>0$ on the full lists of \eqref{eq:retlift}, including selectors of zero mass; the assertion holds along any further progression of sufficiently large positive multiples; and all choices precede any spectral point.
\end{lemma}
\begin{proof}
Take $U_i=q_i$ in Section~\ref{sec:moment}. By \eqref{eq:massprojector} the total variation on side $i$ is $\le2^L$, the moments of order $<b$ vanish, that of order $b$ is positive, and $b<h$. By \eqref{eq:gxhdepth} and $1+2QD_0^*\le Q(1+2D_0^*)$ on the first side, the signed moment bound there is $\le C_*Q^h\le\lambda z_-$, the last by \eqref{eq:gxhscaledown}.

Apply the interval argument to $(\lambda z_-,\lambda z_+)$ and to the exceptional value $(-1)^h\sum_d\mu_{0,d}$ on the first side. This gives \eqref{eq:gxhinterval} on the supports, together with
\[
             50 e_i\le A s_0 q_i,\qquad
                w_i\ge 50 A(a_iD_i^*+s_0)q_i .
\]
As there are finitely many additional selectors and $E_i^*\to\infty$ ($N\to\infty$) with $a_i,d$ fixed, enlarging the threshold on $N$ covers them and gives $E_i^*>R_i^+$. Moreover
\[
     50 E_i^*\le P_* s_0 q_i,\qquad
        W_i^*\ge50P_*(R_i^++s_0 q_i)
                        > E_i^*+(P_*+2)R_i^+ .
\]
This proves the margins. Both separation orders work simultaneously: for the recorded order $s_{\rm rec}=Q u_0(Q-1)$ of \eqref{eq:sharpnew},
\[
             s_0\le s_{\rm rec}\le a_1\le a_0 .
\]
Hence $50e_i\le As_{\rm rec}q_i$, and for the bound on $w_i$
\[
             a_iD_i^*+s_0\ge a_i(D_i^*-1)+s_{\rm rec},
\]
where $D_i^*-1$ still meets both spread requirements; thus the tuple works at the larger order with spread $D_i^*-1$. All conclusions persist on the indicated multiples. The signs of the individual $R_i$ played no role; $R_0(N)R_1(N)=\lambda z(N)>0$.
\end{proof}

\subsection{The class produced by an attained value}\label{sec:gxhincone}

\sectionopening{In this subsection, we construct a supported class of nonzero degree when the squared character takes the value chosen in Section~\ref{sec:gxhchoice}.}

Fix the choices of Section~\ref{sec:gxhchoice} and write
\[
                \tau=R_0(N)R_1(N)=\lambda z(N)>0 .
\]
The projective schemes are over an algebraic closure of the residue field and the coefficient scalars are complex; in particular a degree multiplied by the rank of a finite flat morphism is counted with its ordinary positive integer multiplicity, including when that integer is divisible by $p$.

\subsubsection{Simultaneous choices}

\sectionopening{Here we impose the positivity and divisibility conditions for the two factors of the scalar in Section~\ref{sec:gxhchoice} simultaneously.}

In Lemma~\ref{lem:gxhinterval} we may take $R_0(N),R_1(N)>0$. Indeed, choose rational $\epsilon_i\in(s_0q_i/100,\ s_0q_i/50)$ and put
\[
       Y_i=50(a_iD_i^*+s_0)q_i,\qquad
       F_i^{\rm mom}(y)=
                 \sum_d\mu_{i,d}\left(\frac{y+a_i d}{\epsilon_i}\right)^h .
\]
By the moment identities $\deg F_i^{\rm mom}=h-b$, with leading coefficient
\[
          \binom{h}{b}\epsilon_i^{-h}a_i^b\sum_d\mu_{i,d}d^b>0 .
\]
By the termwise estimate of Section~\ref{sec:moment}, $|F_i^{\rm mom}(Y_i)|\le B_i$ with $B_i=2^L[10^4(1+a_i D_i^*/s_0)]^h$. For $z\in(z_-,z_+)$ we have $\lambda z>B_0 B_1$; choose $\alpha_0>B_0$ with $\alpha_1=\lambda z/\alpha_0>B_1$. As $F_i^{\rm mom}(Y_i)\le B_i<\alpha_i$ and $F_i^{\rm mom}(y)\to\infty$ ($y\to\infty$) by the positive leading coefficient, continuity gives $y_i>Y_i$ with $F_i^{\rm mom}(y_i)=\alpha_i$.

Approximate the $y_i$ by rationals keeping both values positive and their product in $\lambda(z_-,z_+)$; clearing denominators and taking the limits of the finite sums as in Section~\ref{sec:moment} gives the assertion.

Fix the sections separating the finitely many sites, in a common power $B_\circ$ by Lemma~\ref{lem:gsiteopen} and Section~\ref{sec:grays}, and take the simultaneous bounds for Proposition~\ref{prop:linearjets} with trivial fixed twist and each choice of near line. These choices use the marked lines in Proposition~\ref{prop:gxhdepth}, before $N$ is chosen.

Take $N\in B_\circ\Z$ satisfying the inequalities of Lemma~\ref{lem:gxhinterval} and large enough for the constant prescriptions below (and divisible by any larger common power of the site sections used). Thus $P_*/B_\circ\in\Z$, and no further lower bound on the place is used. The mixed prescriptions, the choice of the polarizing degree, its multiples and the orders of the equations of the cover will be made after this choice of $N$.

The bound on the word lengths in the trace relations was fixed in Proposition~\ref{prop:gxhdepth}, independently of $N$.

\subsubsection{The class of nonzero degree}

\sectionopening{Here we show that equality $|\chi_U(\eta)|^2=z(N)$ for the value of Section~\ref{sec:gxhchoice} yields a class killed by $(1-T)^s$ with nonzero degree on $D$.}

\begin{theorem}\label{thm:gxhincone}
Let $\eta$ be a point of the joint spherical approximate spectrum with
\begin{equation}\label{eq:gxhwitness}
            \ell_{P\boxtimes P'}(Q,\eta)\le k_0,\qquad
                         |\chi_U(\eta)|^2=z(N).
\end{equation}
For any chosen side-zero site $c$ there is an incidence $\mathcal P$ with closed support $S_{\mathcal P}$ and a smooth integral projective $D\subset S_{\mathcal P}$ as in Section~\ref{sec:ginc}. With $T$ the twist by $\mathcal T$, the supported coefficient group has a class $\zeta$ satisfying
\begin{equation}\label{eq:gxhnonzero}
 \begin{aligned}
 (1-T)^s\zeta&=0,\\
 \deg_D\zeta&=\delta_1 b'_0\Big(\sum_d\mu_{0,d}-r'_0\Big)
                                    (-1)^{b+L} f_c\ne 0 .
 \end{aligned}
\end{equation}
Here $s\ge2$ is the dimension of the parameter projective space, $\delta_1\ge1$ is the full rank of the finite cover, and $\|f_c\|=1$. The alternating restriction of $\zeta$ belongs to filtration zero. One may also choose a class $\zeta^+$ with the same annihilator relation and
\begin{equation}\label{eq:gxhpositive}
                   \deg_D\zeta^+=\delta_1(-1)^{b+L}\tau f_c .
\end{equation}
The schemes and the site can be fixed before choosing a spectral point of \eqref{eq:gxhwitness}.
\end{theorem}
\begin{proof}
\proofstep{The chamber vector}
The spherical approximate spectrum uses the probability space of Proposition~\ref{prop:gxhadelic}; for its finite families of Hecke operators choose unit approximate eigenvectors for $\eta$. The limiting representation of Section~\ref{sec:omit} gives Theorem~\ref{thm:chamber}, with equivariance under the $\Gamma$ of Proposition~\ref{prop:gxhdepth}, so $\|f_c\|=1$ at every site. Corollary~\ref{cor:gxhpowers} applies at \eqref{eq:gxhwitness}, using Proposition~\ref{prop:placedtrace} for the panel and rotation identities. In particular the ordinary twists of the two classes in Theorem~\ref{thm:finiteG4} give the required vanishing after $J$ at this $h$. Equation~\eqref{eq:gxhscale} gives
\[
             b'_0 b'_1=\tau=r'_0 r'_1.
\]
No phase or sign of the $b'_i$ is chosen.

\proofstep{The correction and its support}
Use $\beta'_0=b'_0,\ \beta'_1=-r'_0$. Then
\[
                    \beta'_{\bar i} b'_i+\beta'_i r'_i=0
                       \qquad (i=0,1).
\]
The full-list positivity $v_{i,d}>0$ in \eqref{eq:gxhinterval} permits division by $v_{i,d}$ in (G3), even where the moment coefficient is zero. These two identities are the cancellations of the opposite restrictions in the proof of Corollary~\ref{cor:finiteG5}, and the correction by $I_c$ fixes the ordinary restrictions; so Proposition~\ref{prop:gcommon} transports the corrected classes to the family of Section~\ref{sec:greplace} with \eqref{eq:gsupportrel}.

Here own closures and opposite divisors are kept separate: equality after forgetting supports would not control the open where the nonvanishing block of the quotient is required, on which the $h$ block coordinates have no common zero on the corresponding support. Proposition~\ref{prop:finiteG6} and its calculation in \eqref{eq:gphism} now give the class $\Phi_X$ fixed by the tautological twist.

\proofstep{Keeping the nonzero degree while selecting the open}
For the two near lines prescribe the constant formal section $1$ modulo the first power of each own scheme ideal (the cores of one side are disjoint). With $n=1$, $u=P_*$ and $v=0$ in Proposition~\ref{prop:linearjets} the two lifts $s_i$ exist, by the choice of $N$. The required opposite degree in $H_i$ is available by \eqref{eq:gslack} and \eqref{eq:marginbound}.

Thus the graph over the retracing variety on side zero lies in the ordinary open and is closed in the selected space by the argument following \eqref{eq:ganchorprime}. The calculation of Theorem~\ref{thm:gdegree} applies to $\Phi_X$ and yields point classes on this graph with the degree in \eqref{eq:gphivalue}.

Use the full grading of Proposition~\ref{prop:glabels}. In particular keep the algebra \eqref{eq:gfullold} and include the extra finite lists of Section~\ref{sec:gsupplem} before selecting the degree. The latter use the strict margins with $P_*s_0 q_i/2$ on the near side, available since $50 E_i^*\le P_*s_0 q_i$ and $R_i^+<E_i^*$. The other strict margin follows from $W_i^*>(P_*+2)R_i^+$.

The mixed prescriptions of Section~\ref{sec:grays} are made at these same values, with subsequent independent sufficiently large lifting powers. This gives the everywhere generated multiple in addition to the open and the smoothness assertion in Theorem~\ref{thm:gselect}. Take a sufficiently large multiple of the common exponent in Corollary~\ref{cor:gsection}.

Use the transverse member $G$, a generating list for the whole open, the two entries giving the nonconstant base ratio, and the two entries of \eqref{eq:gindep}. The last ratio is transcendental over the base field $k(X)$, so the projective image has dimension at least two.
\proofstep{The finite cover and the fibre}
Use Theorem~\ref{thm:gcover} with the smooth ambient locus, the framed graph and the smooth neighbourhood in the zero locus of $G$. These are invariant and smooth before this choice. The pullback of $G$ is still transverse along the inverse graph since the morphism is flat and both the ambient and the inverse hypersurface are smooth there. The degree group of the surviving functions is the whole lattice, so passing to the projective quotient uses the free Laurent charts of Section~\ref{sec:gcover}.

By Proposition~\ref{prop:gdescend} the class on the quotient is fixed by the descended twist. Its restriction is still in filtration zero, with the degree multiplied by the covering rank $\delta_1$.

Order the entries as in \eqref{eq:gsectionlist}, including the minus sign on the last. Global generation makes the incidence \eqref{eq:gincidence} a $\mathbb P^{s-1}$-bundle. The calculation of Section~\ref{sec:ginc} gives
\[
 \dim\mathcal P=d+2h+s-2,\qquad
                \dim D=L+h-1,\qquad
   \operatorname{codim}_{\mathcal P}D=L+h+s-1 .
\]
Here $D$ lies over the graph in the support and over the parameter $o_*$. The pullback $\zeta=\pi^*\Phi_1$ has \eqref{eq:gxhnonzero} by Theorem~\ref{thm:gincdegree}. Since $b>0$, $\sum_d\mu_{0,d}=0$, so $\sum_d\mu_{0,d}-r'_0=-r'_0$; and $b'_0r'_0\ne0$ since $b'_0b'_1=r'_0r'_1=\tau>0$. The geometric choices use only the fixed finite lists, the site and the numerical data; only the classes with coefficients use the spectral point.

Finally replace $(\beta'_0,\beta'_1)$ by $(-r'_1,b'_1)=(-r'_1/b'_0)(\beta'_0,\beta'_1)$; both cancellation identities still hold, and scaling the entire linear construction by $-r'_1/b'_0$ yields \eqref{eq:gxhpositive}. Equivalently, make this choice in the correction from the beginning, since
\[
               (-r'_1)\sum_d\mu_{0,d}+b'_1 b'_0=\tau .
\]
This last expression uses no inverse of a Hecke operator.
\end{proof}

Both conclusions of \eqref{eq:gxhnonzero} hold at the same parameter: the nonzero degree occurs on a specified closed fibre of a generically varying family, so a dimension count of the support on the generic fibre alone does not rule them out.

\subsection{A presentation at the critical dimension}\label{sec:gxhterms}

\sectionopening{In this subsection, we give a finite presentation of the class of Section~\ref{sec:gxhincone} and compute its degree in the critical dimension.}

We compute the scalar for the class of Theorem~\ref{thm:gxhincone} before constructing either marked action. Use $P=\mathcal P$, $Z_P=S_{\mathcal P}$ as in Section~\ref{sec:gwbase} and put
\[
       d_D=\dim D=L+h-1,\qquad
         a=\dim P=2d_D+s,\qquad
                      \dim Y_1=2d_D+1 .
\]
Dimensions are over $k$, the parameter fibre is the full scheme fibre, and the Frobenius factors are measured by sheaves on the total space.

\begin{lemma}\label{lem:gxhterms}
Either of the classes of Theorem~\ref{thm:gxhincone} admits a presentation
\begin{equation}\label{eq:gxhterms}
      \sum_{j=1}^{J}[x_j,\mathcal V_j,v_j],\qquad
       \mathcal V_j=\OO_{\pi^{-1}\mathcal B_j},\qquad
               x_j=\text{generic point of }\pi^{-1}\mathcal B_j ,
\end{equation}
where $\mathcal B_j\subset S_1$ is an integral closed subvariety, and either
\[
         \mathcal B_j\cap V_1=\varnothing\qquad\text{or}\qquad
         \dim \mathcal B_j\le d_D+1 .
\]
Here $V_1$ denotes the inverse graph of Section~\ref{sec:gcover}. Thus $\dim\operatorname{Supp}\mathcal V_j\le a-d_D$ near $D$ for every $j$.
\end{lemma}

\begin{proof}
Filter the group with anchors of \eqref{eq:gxdualtransport} by $\dim\operatorname{Supp}$ of the sheaf in a symbol. (i) The part of dimension $\le l$ is spanned by structure sheaves of integral subvarieties of dimension $\le l$, each at its generic anchor. For (i), filter a sheaf by successively multiplying by the reduced component ideals of its support with repetitions, as in Lemma~\ref{lem:gwweight}.

The factors are sheaves on integral components. On such a component remove the torsion and compare with a free sheaf of the same generic rank by taking the intersection inside the rational vector space. The two differences and the torsion have smaller support. All these comparisons keep the old anchor until a component has been chosen, when \eqref{eq:gxdualtransport} changes it using the inverse move on the coefficient.

Induction on the support dimension proves (i); the same argument shows that an ordinary line twist minus the identity lowers the filtration by at least one.

(ii) Restriction to an open $U_0\subset Y_1$ gives the quotient by classes supported on its closed complement, with the anchors in $S_1$ and their given transports. For the open immersion $j_0$ a coherent sheaf $E$ on $U_0$ extends to a coherent subsheaf $\overline E\subset j_{0*}E$, so $\operatorname{Supp}\overline E\subset\overline{\operatorname{Supp}E}$.

Indeed $j_{0*}E$ is quasi-coherent by the equalizer on finite principal covers of the intersections with affines, since localization commutes with finite products and kernels. Cover $U_0$ by finitely many projective principal opens contained in it. Clear denominators on finitely many generators over each such open by powers of its defining form; by localization this first gives extensions on a finite affine trivializing cover.

On a finite affine refinement of the overlaps the differences are killed by further powers, since they localize to zero. A single additional power therefore gives global twisted extensions. Take the sum of the resulting images of inverse line twists. Two extensions of an anchored sheaf yield the same class modulo the complement. In their direct sum take the kernel of the map to the open direct image of the quotient by the graph of the identification.

Both projections from this kernel are isomorphisms on $U_0$. For a short exact sequence extend the middle term and intersect with the open direct image of the subobject, then use the quotient. For a transport relation the same extension on the smaller closure works also on the larger one. The anchor of a nonzero restriction belongs to the open since opens contain the generizations of their points. These operations give the inverse modulo classes on the complement.
Now set $U_0=Y_1^{\rm ord}\supset V_1$. In the ordinary coefficient group on $Z$ the classes $\xi_i^\circ$ have filtration $\le L$: $\mathcal F_Z$ has eigenvalue $Q^L$ on them and acts by $Q^{2L-l}$ on the dimension-$l$ quotient (Proposition~\ref{prop:correctF}), so, starting at $l=2L$, their images vanish successively in the quotients for $l>L$. By \eqref{eq:gsupportrel} the ordinary restrictions of the corrected classes are $\beta'_i\xi_i^\circ$.

After removing the free factors on the ordinary open, pullback to the open in the original projective bundle increases the filtration bound by at most $2h-1$. The subsequent finite flat pullback of Proposition~\ref{prop:gdescend} preserves that bound. These calculations apply to equalities in the ordinary group, since flat pullback preserves exact sequences and the component refinements in that proposition transport coefficients on every smaller support. The operators in each summand of \eqref{eq:gphism} now include $h-1$ ordinary line differences, namely
\[
                    (UA_{\bar i}-1)^l(A_{\bar i}-1)^{h-1-l}
                       \qquad(0\le l<h).
\]
The action of $U$ here is the line twist after removal of the trivializations. Hence the filtration bound on $U_0$ is
\[
               L+(2h-1)-(h-1)=d_D+1 .
\]
The order of these operations matters since a nontrivial character twist in an equivariant group can already change a class on a point.

Write the ordinary class in this filtration in integral generators and extend by taking their closures in $Y_1$, preserving their dimensions. By (ii) the remaining terms can be written with support on the complement, disjoint from $V_1$; apply (i) again to these terms. Finally pull back by the bundle $\pi$ of relative dimension $s-1$: each inverse image is integral and the bound near the graph becomes $(d_D+1)+(s-1)=a-d_D$, proving \eqref{eq:gxhterms}; the terms off $V_1$ are retained in the equality.
\end{proof}
\begin{proposition}\label{prop:gxhterms}
Let $F$ be absolute Frobenius on $P$ and $R=p^e$, $r=p^f$ be any two positive integral powers, allowing zero exponents. For the pairs of \eqref{eq:gxhterms} define
\[
    n_{j,\gamma}=\sum_i(-1)^i\chi\big(D,
              \operatorname{Tor}^P_i(\OO_D,\mathcal V_j)_\gamma\big).
\]
Here the parts are taken using the move to the site sheet in Section~\ref{sec:gxdualremove}. For all line bundle degrees $g,\beta$ put $E=\partial_\gamma[\mathcal V_j(g)]$. Then
\begin{equation}\label{eq:gxhpoint}
 \begin{aligned}
 \frac{\chi\big(P,(F^e_*L_\beta)\otimes(F^f_*\OO_P)^\vee\otimes E\big)}
                 {R^a r^a}
        &=n_{j,\gamma},\\
          w_P(E)=w_P^{(2)}(E)&=n_{j,\gamma}.
 \end{aligned}
\end{equation}
In particular for the presentation of $\zeta^+$ one has
\begin{equation}\label{eq:gxhpointvec}
                 \sum_{j,\gamma} n_{j,\gamma}\rho(\gamma)v_j
                         =\delta_1(-1)^{b+L}\tau f_c .
\end{equation}
\end{proposition}
\begin{proof}
For each pair only finitely many moves occur: the move
$\delta m_P(z,y)m_P(x_j,y)^{-1}$ is constant under specialization inside the intersection, both indices acquiring the same right multiplier, hence constant on each irreducible component and equal on any two meeting components. This gives open and closed parts with well-defined Tor classes.

The dimension hypothesis of \eqref{eq:gxdualpoint} holds by Lemma~\ref{lem:gxhterms}: the smooth ambient near $D$ has dimension $a$, and the alternating derived restriction on each part lies in filtration at most
\[
                 (a-d_D)+d_D-a=0 .
\]
Here we use the Frobenius filtration argument of Proposition~\ref{prop:gwtor} with ambient $P$, as in Section~\ref{sec:gxspecial}. The argument applies to the individual parts since absolute Frobenius fixes the topological space and hence each part. When $\dim\mathcal B_j<d_D+1$ this bound is strictly negative, giving zero. The assertion is about the alternating class and allows higher dimensional supports of its individual Tor sheaves.

Taking a direct image under $D\hookrightarrow P$ preserves filtration zero and its Euler characteristic. Twisting by $g$ has no effect on this filtration piece.

In a neighbourhood of $Z_P$ both tensors in the numerator of \eqref{eq:gxhpoint} are locally free of ranks $R^a,r^a$ by the monomial calculation of Section~\ref{sec:gfrobframes} iterated for powers of Frobenius. Tensoring a point class multiplies it by the rank, and a closed point has Euler characteristic $1$; this proves the first equality, and with \eqref{eq:gwpower} and \eqref{eq:gxdualpoint} the second. For the first factor the projection formula reads
\[
 F^e_*\big(L_\beta\otimes(F^e)^*\mathcal E\big)
                         =(F^e_*L_\beta)\otimes\mathcal E
\]
for a supported sheaf $\mathcal E$, directly by restriction of scalars on affines. The field Frobenius is an automorphism and preserves dimensions. The dual in the other factor is taken on $P$ before restriction to the parameter fibre; the smaller rank $r^{a-s}$ would lose a factor $r^s$ even on a point. Summing the equations with their moves and vectors in \eqref{eq:gxdualagainst}, the identification in the chosen trivialization at each site and \eqref{eq:gxhpositive} give \eqref{eq:gxhpointvec}.
\end{proof}

\subsection{The two graded algebras on the placed incidence}\label{sec:gxhinput}

\sectionopening{In this subsection, we verify the hypotheses on the two graded algebras associated to the incidence of Section~\ref{sec:gxhincone}.}

Take the incidence of Theorem~\ref{thm:gxhincone}, whether or not a spectral point exists, and check there the simultaneous hypotheses of the section and charge arguments. Two coordinate lists occur: the $a+1$ coordinates of a projective normalization compute cohomology, and the $s+1$ pulled parameter coordinates give one block of equations for restriction; their roles stay separate after adjoining the auxiliary projective space.

\begin{proposition}\label{prop:gxhinput}
For the fixed site and scheme choices in Section~\ref{sec:gxhincone} the following constructions are simultaneous.
\begin{enumerate}
\item There is a single indexed algebra $A$ for the total space $P$, with the generic localization $A^\circ$ of \eqref{eq:ggenring}, the section transport of Proposition~\ref{prop:glifted}, the operators of \eqref{eq:gthesection}--\eqref{eq:gthesectionthree}, and bounds as in Theorem~\ref{thm:gquant}.
\item For its word algebra $W$, put $W_*=W/(B_1,\ldots,B_s)$. The product algebras \eqref{eq:gmalgebras} with the left auxiliary algebra of Theorem~\ref{thm:gxhspectator} satisfy \eqref{eq:gpaxis}, \eqref{eq:glregular} and the parameter assumptions of Section~\ref{sec:gfchart}. The charge coefficients and the first finite interval of Theorem~\ref{thm:gdbox} are fixed for the bound $117p^3+72$ before the Euclidean dimension, the disjoint sets, the marked weights and the coefficient realization are chosen.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{Both projections of the graph}
By Section~\ref{sec:gxhchoice} the hypotheses of Theorem~\ref{apj:main} hold for $X$; in particular \eqref{apj:ordinary} holds on $X$ with its original degrees. Use the enlarged lattice of Proposition~\ref{prop:glabels} and the full finite cover of Theorem~\ref{thm:gcover}. The quotient $Y_1$ is integral projective and smooth along $S_1$. Its ordinary projection to $X$ is dominant since both nonzero blocks occur over all of $X$ before pulling up to the finite cover.

So the closure of the ordinary graph dominates both factors and pulls back to the projection graph of $P$ under the projective bundle of \eqref{eq:gincidence}; the pullback is integral, the reduced closure of the ordinary graph, with no extra components over the exceptional locus of the first projection.

Use now the nonconstant ratio on the base and the independent coordinate ratio supplied before the finite cover; they stay independent under its injective field map. For $K=k(t_1,\ldots,t_s)$ the argument of \eqref{eq:gparamlast} applies, since the last two coefficients were retained in the prescribed order. The coefficient of $t_{s-1}$ in the expression for $t_s$ is the ratio $a'_1/a'_0$.

This gives \eqref{eq:gdominc} and the geometric integrality of the incidence and graph over $K$ by Section~\ref{sec:ginc}. In particular on the generic parameter fibre the projection to $X_K$ is surjective, the projection to $P^\circ=P_K$ is birational, and
\[
                           D'=\dim P^\circ=a-s=2d_D .
\]
The support equality \eqref{eq:gsuppinc} on the whole graph holds also over $K$, with the two ideal power inclusions of \eqref{eq:gcofinal}. Indeed the new boundary has at most one vanishing parameter and there $\Sigma_c$ is invertible by the selection of the open. Here the sections of Lemma~\ref{lem:gsiteopen} control all components over a site.

In particular $S^\circ\ne\varnothing$, since $Z$ contains the retracing variety and the graph over $K$ surjects onto $X_K$. Theorem~\ref{thm:gscalar} gives the scalar isomorphisms also on this fibre. The descent in Proposition~\ref{prop:glifted} uses the pullback of the sheet system, with the sheet at $(y,x)$ determined by the multiplier $\eta(y,x)$ of \eqref{eq:gcrosstest} and the formula following it. All of its comparisons are available before taking sections on any individual arc.

\proofstep{The algebra and the denominators}
Use Proposition~\ref{prop:gxhbase}. Its geometric hypotheses on the old model follow from Proposition~\ref{prop:gxhdepth}, and those for its transport were checked in the preceding paragraphs. The two operator degrees $B_{\rm op},L_0$ of Section~\ref{sec:glifted} are nonnegative in the original grading, hence transport by \eqref{eq:gfullold} and \eqref{eq:gtransport}.

In particular the scalar entries $b',s'_X$ remain nonzero. The three identities in the first assertion hold with these denominators and retain the given order of the factors.

Adjoin to the full lattice the parameter line $\mathcal T$ with degree $T$ and a separate ample degree, taken to be the final sufficiently large multiple $H$ of Sections~\ref{sec:gpresentation} and~\ref{sec:gfrobframes}; a common multiple meets both requirements. The finitely many Frobenius trivializations there are taken on $P$ over $k$, smooth near $Z_P$ by Section~\ref{sec:ginc}.

The two generation requirements for the pure $H$-degrees concern the total embedding and the induced closed embedding on the generic parameter fibre. Generation beyond each threshold persists on further multiples. Take the signed generating lists and the other generators in Section~\ref{sec:gpresentation} to form $A=A_{\rm inc}$. Surjectivity of $\sigma$ ensures that the homogenizations used in \eqref{eq:ggenring} are nonzero.

The parameter degree is retained even though $B_0$ becomes a unit. With these choices Theorem~\ref{thm:gquant} gives the three estimates with exponents depending on signed degrees through $1+\|g\|_1$ and with the required multipliers in $A^\circ$. Smoothness of the generic fibre over the imperfect field $K$ was not used.
\proofstep{The central map and the one block}
Choose $x_0,\ldots,x_a$ by projective normalization as in Section~\ref{sec:gwbase}, in the final degree $H$. The indexed ring is a domain by multiplicative rational trivializations. Its pure $H$-ring is the embedding ring, and each module \eqref{eq:gwfinite} is finite torsion-free over $k[x_0,\ldots,x_a]$. The powers of the $x_i$ can be factored through generators in any fixed signed translate as in \eqref{eq:gwaxis}.

The coordinates generate $H$ and the $B_i$ generate $\mathcal T$, the pullback of the parameter line. Hence for each $j$ and $l\gg0$
\[
           x_j^l=\sum_{i=0}^s h_{ij}B_i,\qquad
                      h_{ij}\in A_{lH-T}.
\]
Indeed take the evaluation surjection with entries $B_i$, twist by $lH-\mathcal T$ and use high vanishing of first cohomology for the kernel together with generation in high translates. These identities apply in the central map of \eqref{eq:gwfrac}, which takes each scalar entry to its $r$th power at the $r$th component; the denominator $c$ of a word stays a fixed form there, and $c^{-1}$ need not be restricted to $D$.

The sequence $B_1,\ldots,B_s$ cuts out $P_*$ on $P$ and is a regular sequence in local trivializations there by the equation and exchange argument of Section~\ref{sec:ginc}. Off $P_*$ one member is a unit in its trivialization. In particular the parameter Koszul calculation of Proposition~\ref{prop:gwkoszul} applies, including away from $D$ where smoothness of $P_*$ was never asserted.

It resolves $W_*$ on the opens and gives high vanishing there; Proposition~\ref{prop:gwfrac} gives the corresponding bound for $W$, and Proposition~\ref{prop:gwflat} flatness on the support, in particular at the points of $D$. These facts concern the prescribed word construction, with its finite word lengths for each fraction.
\proofstep{The common charge}
Take the two nonnegatively graded algebras of Theorem~\ref{thm:gxhspectator}. Their six central coordinates have a common positive cohomology vanishing threshold $p^3$, fixed without the choice of a commuting module. For the product with $\mathfrak L$ use the same ordered $6(a+1)$ coordinates $x_i y_j$ on both algebras of \eqref{eq:gmalgebras}. The first normalization and multiplication by powers of the $y_j$ give \eqref{eq:gpaxis} as in Section~\ref{sec:gplocal}.

The maximum of the two word thresholds and $p^3$ works in \eqref{eq:glregular} by the rectangular calculation of Section~\ref{sec:gmfinite}. Since tensoring a chart resolution with the second algebra over the field is exact and localizing at a product coordinate inverts both factors, the central block
\[
                         b_1=B_0,\qquad V_1=\{1,\ldots,s\},
                 \qquad B_v\quad(v\in V_1)
\]
in the notation of Section~\ref{sec:gfchart} has the required generation and Koszul property after tensoring as well. Prescribe its twist $(T,0)$ in Theorem~\ref{thm:gmop}. The common central form degree $h$ in its charge \eqref{eq:gmcharge} is $(H,1)$.

For an actual coefficient category take the exact module representation and extended length of Theorem~\ref{thm:gwlength}. In the colour estimate use the sheet on the entire $D$ supplied by the chosen site; it is defined on $D$ since the projection to $X$ lies over the retracing variety in the site chart. All arrows on intersections use the transitions of Section~\ref{sec:glifted}.

Proposition~\ref{prop:gwcolour} and Theorem~\ref{thm:gwcolouraction} give the projections for these coherent tensor products. In particular Theorem~\ref{thm:gdpush} applies with $c$ of \eqref{eq:gxhc} and bounds \eqref{eq:gdfunctional} on \emph{every} finite fibre object by a common multiple of its size, even for independently chosen combinations for disjoint sets.

This supplies \eqref{eq:gfsigned} on the required domain. Theorems~\ref{thm:gmop}, \ref{thm:gfinput} and~\ref{thm:gdbox} therefore yield a fixed interval $0,\ldots,b_0$ and common real coefficients $Z_j$. For each choice of the marked functional this gives the additive functor and exactness at those grades; only the interval and the coefficients are independent of that choice.
\end{proof}

\subsection{The first lift at all vertices}\label{sec:gxhfirst}

\sectionopening{In this subsection, we construct the first lift at every vertex of the grid over the common base of Section~\ref{sec:gxhbase}.}

We apply the construction of Sections~\ref{sec:gxlattice}--\ref{sec:gxpatch} with the same $A,H,b_0$ as in Proposition~\ref{prop:gxhinput}. For a good spectator module $S$ in the sense of Section~\ref{sec:gxuncut} write
\[
                        s_b(S)=\sum_{l=0}^{b}\dim_k S_l.
\]
Fix temporarily a disjoint list, left combinations of weight $\le c$ and a scale $t>0$, with no upper bound on $t\,s_{b_0}(S)$.

\begin{proposition}\label{prop:gxhfirst}
For each vertex $\alpha$ of the grid in \eqref{eq:gxgrid}, use $\mathbf a=\mathbf a(\alpha)$ and set
\[
              J=P_K,\qquad Z_J=Z_P\times_P J,\qquad
              \mathcal F_\alpha(S)=\mathcal E_{\mathbf a,K}(S).
\]
For the marked data above the following hold simultaneously over the single base of Proposition~\ref{prop:gxhbase}.
\begin{enumerate}
\item The first lifts $\mathcal F_\alpha(S)$ exist for all good $S$ and arrows of good modules, with the identifications \eqref{eq:gxgen}. They have the two vanishings \eqref{eq:gxfreecond} for $H_1=m_1 H$ with any $m_1\ge\max(1,b_0)$.
\item For every coherent sheaf supported in $Z_P$ the tensor calculation of Theorem~\ref{thm:gxtorsupport} applies. On pieces with a chosen sheet the projected tensor product has \eqref{eq:gxtransport} and \eqref{eq:gxclass}. The germ and full-order constructions of Theorems~\ref{thm:gxjets} and~\ref{thm:gxpatch} apply, including the bound
\begin{equation}\label{eq:gxhfirst}
      r\big(K_{C'}\mid\mathcal N_V(\mathcal F_\alpha(S))_g\big)
                           \le C(V,g)t\,s_{b_0}(S)\,\mu(C')
\end{equation}
of Proposition~\ref{prop:gxfinite}. The estimates here use the indicated sheaf and degree, with constants independent of the vertex, the disjoint list, the scale and the spectator.
\end{enumerate}
\end{proposition}
\begin{proof}
\proofstep{Exactness before extending scalars}
The base $F_*$ has the actions of Proposition~\ref{prop:gxhbase}. Start the construction of Section~\ref{sec:gxlattice} with scalar extension to central $k$ and then take the successive targets of \eqref{eq:gwfamily}. For the same disjoint list and scale each target admits the full functor of Theorem~\ref{thm:gdbox} by Proposition~\ref{prop:gxhinput}. The active ray and the finite set of grades are
\[
    \Delta=\{l(H,1):l\in\Z_{\ge0}\},\qquad
                      \Box=\{l(H,1):l\in\Z,\ 0\le l\le b_0\}.
\]
Since $a_\nu\in u\Lambda$, the arc relations $B_\nu=a_\nu B_0$ give, in every grade and for every object $M$,
\[
      u^nM=0\ \Longrightarrow\ B_\nu^nM=0\qquad(\nu\ge1).
\]

For the ordinary quotient use the ideal $I_{\mathbf a}$ of \eqref{eq:gwarc}. For the earlier projection on a cyclic piece use its saturated ideal $I_{\mathbf a,J'}$ of \eqref{eq:gwsaturated}, writing $J'$ here for the defining ideal of the piece. The special support of this latter quotient is in the piece. The equations of the full parameter fibre give the Koszul hypothesis of Theorem~\ref{thm:gwdeform} for the former, and for the latter saturation removes $u$-power torsion from the quotient while the Frobenius module is locally free near its special support.

A high twist on each fixed translate works simultaneously for the full subsequent ray in Proposition~\ref{prop:gwtestfamily}. Tensoring with $S$ uses only finitely many copies at each specified grade, of multiplicity $\dim_k S_l$ on the ray. On objects killed by $u$ the two products are regular by the rectangular covering calculation in Section~\ref{sec:gdbox} and are killed by the parameter equations.

Proposition~\ref{prop:gwtestfamily} gives the ray exactness on arbitrary nilpotent objects. The finite filtrations in Lemma~\ref{lem:gxthin} extend the regularity and weight calculation from the objects killed by $u$. Thus Proposition~\ref{prop:gxboxes} verifies the lattice conditions, including the weights after all the permitted exact coefficient changes.

The high threshold for the ordinary quotient is uniform over the arcs; that for a saturated presentation may depend on it.

Apply Theorem~\ref{thm:gxlaurent} once on this category. The ordered powers required in its proof are available at every finite depth, since the sequence of target categories and the common grade conditions were constructed for all levels. The target of the theorem simultaneously realizes the lattices for all the vertices and all the spectators. Its additive extension takes the scalar $u$ to multiplication by $u$ in $\mathscr K$.

The exactness assertions used here are for short sequences at all grades of $\Delta$ and for initial segments beginning with zero as in \eqref{eq:gfstring} at the grades of $\Box$, whose composites must vanish in all grades.
\proofstep{Saturation and the generic fibre}
The augmented complexes of Section~\ref{sec:gxfirst} at a sufficiently high grade use twists by nonnegative multiples of $H$. At every grade considered they are exact including both ends by the contraction on the opens and high vanishing on the ordinary parameter fibre, then by the nilpotent filtrations. The consecutive maps have zero composite in all grades by the alternating signs and commutation of the central coordinates.

Appending zero gives the exactness condition just stated. Taking the direct limit of these complexes gives the saturation assertion of Proposition~\ref{prop:gxsat}. For a fixed lower twist the complex with the initial term omitted computes cohomology after the remaining shifts are sufficiently high. In Theorem~\ref{thm:gxtail} the nonnegative twists have terminal exactness after the section term throughout $\Delta$.

The negative twists $-vH$, $v\ge b_0$, use initial exactness below degree $D'$ on $\Box$, since $v-l\ge0$ in this range. Both use the estimate at the zero twist; the argument does not need a lift to preserve exactness at an isolated middle position.

Choose the entries of the whole array independently as in Proposition~\ref{prop:gxhbase}. At each vertex the elementary symmetric functions give the embedding $\lambda_{\mathbf a}$ of $K$ into $\mathscr K$. In particular on a trivialization chart the coefficient action of $K$ commutes with that of its coordinate algebra, agrees on $k$ and imposes the equations $B_\nu=t_\nu B_0$.

This gives \eqref{eq:gxgen} on the actual affine cochain complexes. Thus \eqref{eq:gxpositive} and \eqref{eq:gxdeep} imply both bounds in \eqref{eq:gxfreecond} for every specified $m_1$. We take $m_1$ fixed henceforth. The choice of the embedding of $K$ is local to the vertex.
\proofstep{Coherent sheaves}
The coefficient module $C=A_\Lambda/I_{\mathbf a}$ in Section~\ref{sec:gxtor} presents the arc on the full charts. In local trivializations the sequence $u,B_\nu-a_\nu B_0$ with $1\le\nu\le s$ is regular along its special zero set by the one-block check of Proposition~\ref{prop:gxhinput}. Permuting $u$ to the last position shows that $u$ is injective on the structure sheaf of the arc, on localizations of the chart cover; no flatness of the raw ring $C$ over $\Lambda$ is assumed.

For a coherent sheaf $V$ use \eqref{eq:gxlmodel}, removing the $u$-power torsion of the graded model after tensoring with $C$. Its sheaf modulo $u$ is supported in $Z_P\cap P_*$. Take the graded free resolution in Section~\ref{sec:gxtor}, with finite terms in each position. In applying Lemma~\ref{lem:gxtor} to exactness through index $b$ take the acyclicity thresholds through $b+a+3$, including the terms for dimension shifting.

This gives splittings over the truncated scalar ring, so the exactness condition on the full ray survives substitution of the possibly nonflat coefficient module. The composites vanish gradedly since the matrices came from a resolution over $C$. The same check works for each fixed $b$ with its own threshold. Upon localizing, a numerator representing a cycle can first be multiplied by a power of the denominator making it an actual cycle, then taken to high enough degree to lift through the preceding map. This is the hypothesis needed for the sheaf assertion of Proposition~\ref{prop:gxtorsheaf}.

Only now use the independence of the arc. The map $k[t_1,\ldots,t_s]\to\mathscr K$ factors by localization followed by field extension. Hence Theorem~\ref{thm:gxtorsupport} gives exact tensoring on the prescribed support. The discarded torsion has no effect after the scalar $u$ becomes invertible.

For a cyclic quotient with sheet use the second formula in Proposition~\ref{prop:gxboxes}. For a general coherent sheaf use the presentations of Section~\ref{sec:gxearly}. Thus Theorem~\ref{thm:gxtransport} gives the natural projection on the tensor and the change by $\gamma$ on each part of an intersection. The two inclusions of supports here are precisely those with the transports of \eqref{eq:gxdualtransport}.

Lemma~\ref{lem:gxspecial} and Theorem~\ref{thm:gxclass} now compute the projected alternating class. The passage to this class uses a single specialization to the parameter fibre.
\proofstep{Uniformity on the generic support}
The scheme $J$ is integral and regular along $Z_J$ by Section~\ref{sec:ginc}. Given the embedding by the induced system of $H_1$, the two cohomological bounds for $\mathcal F_\alpha(S)$ and the scalar estimates of Theorem~\ref{thm:gquant}, Proposition~\ref{prop:gxfree}, Theorem~\ref{thm:gxext} and Theorem~\ref{thm:gxreturn} apply. In the latter choose a multiple $d_*$ in the uniform high range of the ordinary quotient.

Neither this multiple nor the finite list of the resulting scalar multipliers involves $\alpha$ or $S$. Theorem~\ref{thm:gxjets} gives the common injective reductions and factorization \eqref{eq:gxjetimage}, also for full orders. For the projected sections Proposition~\ref{prop:gxfinite} gives \eqref{eq:gxhfirst}, using \eqref{eq:gxclass} for individual sheaves. In particular for an unprojected order there is a finite bound with measure one.

Use the same reductions for all restrictions to patches. The finitely many coefficients in the socle and relation calculations of Section~\ref{sec:gxglue} are available over each individual $\lambda_{\mathbf a}(K)$ and the transitions are those of Theorem~\ref{thm:gxtransport}. The resulting gluing of Theorem~\ref{thm:gxpatch} is preserved under exact changes of coefficients and supplies the comparison for the whole germ from the prescribed compatible elements, without exactness for arbitrary inverse limits of coefficient objects.
\end{proof}

\subsection{The second lift on the ordered product}\label{sec:gxhsecond}

\sectionopening{In this subsection, we extend the construction of Section~\ref{sec:gxhfirst} to the ordered cover with its additional factor $\mathbf P^a$.}

We check the other use of the word algebra and the charge. Here $a=\dim P$ for the total incidence; $Q,e$ at the original place and the two powers of $p$ for the cuts are already fixed.

\begin{proposition}\label{prop:gxhsecond}
At the incidence of Section~\ref{sec:gxhincone} take $\mathfrak R$ from Theorem~\ref{thm:gxhspectator} and the ordered cover of Section~\ref{sec:gxordered} with extra factor $\mathbb P^a$. The pure axes of \eqref{eq:gxgraphpol} satisfy the hypotheses of Proposition~\ref{prop:gxmarkedstage}. They can be fixed before choosing the graph germs. At any allowed graph choice use the disjoint list, left combinations and scale of Proposition~\ref{prop:gxhfirst}, and a mean with the coefficient hypotheses of Proposition~\ref{prop:gxhbase}.

For every good spectator the full and compact objects of Section~\ref{sec:gxuncut} exist, naturally for the spectator arrows. They have the tensor and projected Euler identities \eqref{eq:gxtensorsheaf}, \eqref{eq:gxdualvalue}. The fixed-grade estimates apply also after the length-preserving changes of coefficients in those assertions.
\end{proposition}
\begin{proof}
\proofstep{The old degrees on the ordered cover}
Choose $c_H=4M_H$ so large that $(c_H-1)H-T$, $T$ the parameter degree, is generated by ordinary forms in $A$ (possible by Section~\ref{sec:gpresentation}). Put $h_0=c_HH$ and take a basis $(a_\lambda)$ of $A_{h_0}$. The morphism of Proposition~\ref{prop:gxordered} has a finite locally free first step of rank $s!$ and a projective space factor, and is flat also in the framed charts; the proof there uses the monic equations in the ordered roots, so it works when $p\mid s!$ and needs no averaging by $s!$ in $k$.
For any fixed positive $m$ in \eqref{eq:gxgraphpol} use
\[
       z_{\lambda j}=(f^\#a_\lambda U_j)^m,\qquad
       z_{\lambda j}y_\nu\quad (0\le j\le a,\ 0\le \nu\le5)
\]
as the respective first and product coordinates. The first list covers by finite pullback of the base cover and the extra coordinate opens. At each such localization the coefficient identity of \eqref{eq:gxordered} makes each pair generate the unit ideal, since the $B_i$ do. The power argument of Section~\ref{sec:gxcutpolar} gives \eqref{eq:gpaxis} in every degree.

This uses monomials in the pairs while keeping the axes themselves free of pair factors. The fixed vector bundle calculation there gives high vanishing on the first factor. On the second use again the threshold $p^3$ of Theorem~\ref{thm:gxhspectator}, now for $\mathfrak R$. Thus Proposition~\ref{prop:gxmarkedstage} gives \eqref{eq:glregular} for $\mathcal B_{\mathscr Y}$. In particular the number
\[
             r_{\mathscr Y}+1=6(a+1)\dim_k A_{h_0}
\]
and the algebra regularity bound are independent of the degree used to choose the graph germs. The integer $m$ and the list stay fixed as those germs vary.

\proofstep{Means of the first objects}
Use any of the generating germ tuples of Section~\ref{sec:gxspread} with the stated number of entries. At each support point Proposition~\ref{prop:gxhinput} supplies a common clearing system in the old degrees by \eqref{eq:ggenring}. Reindex by \eqref{eq:gxretractdeg}. Propositions~\ref{prop:gxhfirst} and~\ref{prop:gxspread} apply to each member of the mean, on the entire germ, the full orders and the individual compact restrictions.

Use the same exact functors $L_\alpha$ and weights $\omega_\alpha$ of \eqref{eq:gxmean} on the full diagram. At each fixed grade $b$, the bounds and finite equations hold for the retracted grade $\Delta b$ before applying the mean. Equation~\eqref{eq:gxmeanrank} preserves them in the mean, so \eqref{eq:gxhfirst} gives \eqref{eq:gxmeandensity}. This is the absolute continuity hypothesis for the second action on each compact object; no constant common to all coherent sheaves is needed.
\proofstep{Two shifts and one scalar extension}
Use Proposition~\ref{prop:gxhbase} for the mean in the preceding paragraph. With the scaling $r^{-a}$, $r=p^e$, the functors have the action \eqref{eq:gxrootcolour}. The scalar embedding for the operators uses the inverse Frobenius on $k$ and is compatible with the $r$th powers of \eqref{eq:gxrootlaw}. In particular the change of coefficients on arrows from the spectator is still $\mathscr K$-linear.

For a fixed measured object $M$ the two finite presentations of Sections~\ref{sec:gxrootfun} and~\ref{sec:gxrootframe} apply. The first uses the full embedding coordinates in degree $H$, retained alongside the $a+1$ coordinates of the normalization. In the second use the fixed sections $t_i$ chosen on $P$ and $A_f=f_G(2H)$. In grade $b$ the columns in \eqref{eq:gxrootmatrix} use $b+A_f$ and the equations use $b+3A_f$.

There are $h_f r^a$ columns, each copy contributing $r^{-a}$ times its original length. Thus a length bound on the solution comes from one old grade, and computing it as a kernel uses only the two fixed grades. Every cross entry has degree $4H$ on $P$ and is in $A$. The hypotheses for applying \eqref{eq:gxrootmatrix} and the comparison with the full root maps are retained in the mean by \eqref{eq:gxmeanrank}.

For a nonzero homogeneous denominator use Theorem~\ref{thm:gxres}: by integrality of $P$ the cokernel of the original line injection has support dimension $\le a-1$, so the normalized defect tends to zero. This comparison is used separately for each fixed denominator in the quotient by length zero and imposes no nonvanishing requirement on the patches.

The compatibility across patches in Proposition~\ref{prop:gxwordgerm} uses the full-order gluing in Proposition~\ref{prop:gxhfirst}. Consequently Theorem~\ref{thm:gxword} gives the module action and the identity \eqref{eq:gxwordcolour}, naturally on the spectator diagram. The projection statement here is for the prescribed coherent sheaf with its sheet.
\proofstep{Tensoring and the projected value}
Take the finite graded model of any coherent sheaf $V$ supported on $Z_P$ with a free resolution having finite terms. Lemma~\ref{lem:gxtensororig} applies to \eqref{eq:gxtensororig}: exactness on the generic support holds by Theorem~\ref{thm:gxtorsupport}, and the finite reduction and patch assertions by Proposition~\ref{prop:gxhfirst}.

In carrying this resolution through the two comparison maps of \eqref{eq:gxrootboth}, the change called $\mathcal U$ there is exact. Its localization is checked on a finite homology diagram at each degree, by \eqref{eq:gxtensorzero}. Both comparison maps are compatible with the augmentation since its entries come from the maps in the original graded resolution. The proof of Theorem~\ref{thm:gxtensorstage} therefore gives the tensor assertion including its projection identity. Only maps to and from an exact comparison are used, not exactness of an arbitrary functor of solutions on these sequences.

The uniformity in the computation of this tensor's cohomology uses the dual of $F^e_*\OO_P$, $p^e=r$, before restriction. For a fixed sheaf and twist, first omit this dual. A finite part through $a+2$ steps of a resolution of $V$ by sums of negative multiples of $H$ suffices to give high acyclicity by dimension shifting. The positive Tor groups against $V$ vanish by Proposition~\ref{prop:gxhfirst}, and Proposition~\ref{prop:gxsat} supplies a common high threshold for the finitely many shifts.

With the dual present, use the $d_i=t_i^4$ of \eqref{eq:gxrootframe}. They cover the relevant support, so the Koszul calculation of Lemma~\ref{lem:gxdualhigh} applies. In the descent on cohomological degree the groups in the previously established range have shifts lowered by at most four times the length of this fixed list. Every individual summand of the surjection \eqref{eq:gxdualonto} factors through $r^a$ copies of the group without the dual at a shift lowered by two, and these groups vanish beyond a threshold independent of $r$. Thus the conclusion is uniform also with the dual.
The finite calculations of Theorem~\ref{thm:gxdualeuler} now have the same thresholds at all vertices. In \eqref{eq:gxduallimit} every summand before weighting is independent of the vertex, by Theorem~\ref{thm:gxclass} applied with the additional tensor, and $\sum_\alpha\omega_\alpha=1$. Theorems~\ref{thm:gxdualordinary} and~\ref{thm:gxdualvalue} give \eqref{eq:gxdualvalue}.

The moves in this formula have the same direction as in \eqref{eq:gxhpointvec}. The ordinary term uses the class $(1-T^{-1})^s[V]$ from the parameter equations once, whereas the marked term uses the direct restriction from $P$ to $D$. For pairs in \eqref{eq:gxhterms} the latter scalar is already $n_{j,\gamma}$ by Proposition~\ref{prop:gxhterms}. All constructions were made on the same spectator diagram. The asserted compatibility with further changes follows from Theorems~\ref{thm:gxtensorstage} and~\ref{thm:gxdualeuler}.
\end{proof}

In particular for a fixed disjoint list, fixed left combinations and fixed scale the two lifts may be used for the good modules in the presentation of Section~\ref{sec:gxmnetwork}, their nonnegative twists and the right solution modules in \eqref{eq:gxuncutvalue}. In the last case take only the indicated range $b\ge5c_1$ of Proposition~\ref{prop:gxhmarked}. In each use take the mean on the given arrows.

An arrow between means formed from different lists of vertices needs the additional intertwining of Proposition~\ref{prop:gxmmeans}.

\subsection{The uniform inequality for the placed incidence}\label{sec:gxhclose}

\sectionopening{In this subsection, we apply the marked calculation of Section~\ref{sec:gxhmarked} to obtain an inequality on the incidence that is uniform in the dimension of the Euclidean space.}

Take a word, field and place as in Proposition~\ref{prop:gxhdepth}. Fix powers and equations for the incidence as in Section~\ref{sec:gxhincone}. Write $s$ for the dimension of the parameter projective space. Use the sheets on $P$ and the coefficient vectors $I$ of \eqref{eq:gxmarkedI}. The estimates below concern the original probability space of Proposition~\ref{prop:gxhadelic}.

\begin{theorem}\label{thm:gxhclose}
Fix a finite identity as in \eqref{eq:gxmarkedlift}, including a finite expression for its last equality using the relations on the pairs. There are finite nonnegative coefficients $b_j,d_l$ and, for every $\delta>0$, a finite $W_\delta\ge0$ such that
\begin{equation}\label{eq:gxhplacedestimate}
 \left|\ell_\Phi(H)\right|\le
     \delta\sum_j b_j\|\Phi(m_j)\|_\infty
        +\frac{W_\delta}{s!}\sum_l d_l\|\Phi(r_l)\|_\infty .
\end{equation}
Here $H$ is \eqref{eq:gxmarkedH}. The same constants apply in every finite-dimensional real Euclidean space, for every finite list of disjoint Borel sets $C_i$ and unit ball vectors $u_i$, and for every equivariant real linear map $\Phi$ into step functions with values in this space.
\end{theorem}

\begin{proof}
We apply Proposition~\ref{prop:gxhmarked} with a single marking, first fixing the degrees and then bounding the modules in them. For fixed geometric data we prove
\[
 \exists\, (b_j),(d_l)\quad\forall\,\delta>0\quad
 \exists\,W_\delta\quad\forall\, V,(C_i,u_i),\Phi
 \quad\eqref{eq:gxhplacedestimate},
\]
$V$ being the Euclidean space of the statement.

\proofstep{The common axes and the graph}
Work with the two algebras of Theorem~\ref{thm:gxhspectator} for the fixed $p$. Use $q=5$ and
\[
                  c_1=39p^3+24,\qquad c=3c_1 .
\]
Proposition~\ref{prop:gxhinput} gives the charge interval ending at $b_0$ for the first algebra and this allowance $c$. Choose the axes of Proposition~\ref{prop:gxhsecond} with a fixed $m$. The numbers of axes are
\[
                       r_X+1=(a+1)\dim_k A_{h_0},\qquad
                         r+1=6(r_X+1).
\]
Here $a$ is the dimension of the placed incidence; these counts precede the graph. The products used for the line calculation satisfy the regularity assumption by that proposition. Use the prescribed twists of Section~\ref{sec:gxcutexist}, including both signs of the pair degrees. In particular the corresponding lower bound $v_0$ and the coefficient $\varrho$ in \eqref{eq:gxcutconstants} are fixed.

Take $g=r_X+5$ and choose
\[
                     0<\epsilon\le
                            \frac{1}{4(\varrho+1)(g+2)} .
\]
Write the choice in \eqref{eq:gxgraphslope} as
\[
        \delta_0=\frac{\epsilon}{2(1+\epsilon)},\qquad
        c_{\rm gr}=\lceil 2/\delta_0\rceil,\qquad
        L_{\rm gr}\ge 4pc_{\rm gr}/\delta_0,\quad L_{\rm gr}\in\Z .
\]
Here $c_{\rm gr}$ is a packing parameter and $c=3c_1$ remains the allowance for the invariants. The graph functions at degree $L_{\rm gr}$ use only the scalar germs of Proposition~\ref{prop:gxhinput}. In particular the retraction of degrees used on the ordered cover is now fixed.

For the modules on which these functions act, use a common $H_1=m_1 H$ with $m_1\ge\max(1,b_0)$ as in Proposition~\ref{prop:gxhfirst}. Fix the list of Theorem~\ref{thm:gxreturn} and choose
\[
       d_*=L_{\rm ret}H_1,\qquad L_{\rm ret}\ge\max(1,a-s)
\]
in the common high range of Proposition~\ref{prop:gxsat} and of the exactness condition used in \eqref{eq:gxgermonto}. The return forms $c_\nu=f_\nu x_\nu^{L_{\rm ret}}$ and their degrees $\gamma_\nu$ are now fixed. The letter $c$ used for a single such form in Section~\ref{sec:gxgraphrow} is local to that calculation. The two vanishings of that proposition and the scalar orders in Theorem~\ref{thm:gxreturn} are uniform.

In the argument for the complex, each further image in \eqref{eq:gxgraphtriple} is good by acyclicity on the nonnegative twists, so that the same choices apply there. Exactness of the complex uses only the initial grades through $b_0$ of the twisted modules. The sizes of the vector spaces $E_*(S)$ in the return are allowed to vary.

Choose $D_0$ in Section~\ref{sec:gxgraphpieces} so that for $d_1=mD_0$ the old degree $d_1(L_{\rm gr}+1)h_0-a_f-d_*$ has its generating list. With $\lambda_0$ as in \eqref{eq:gxgraphthreshold}, choose a single $n\ge1$ so large that
\[
  \begin{split}
        mn&\ge \tau+d_1(L_{\rm gr}+1)+1,\qquad
        mn-d_1\ge\max(0,\lambda_0),\\
        (g+1)n&\ge v_0
  \end{split}
\]
for all denominator degrees $\tau$ of \eqref{eq:gxgraphboth}. At the same time impose generation by old forms in both of the following degrees, for every denominator and return in the corresponding lists. In the first line write
\[
    \gamma'_\nu=d_1(L_{\rm gr}+1)h_0-a_f-d_*+2\gamma_\nu.
\]
In the second write $\deg b'=\mu'h_0$ for the denominator of \eqref{eq:gxgraphcross}.
\begin{equation}\label{eq:bothdegrees}
 \begin{aligned}
       &(mn-2\tau)h_0-\gamma'_\nu-4H,\\
       &(mn-\mu'-L_{\rm gr})h_0-4H-\gamma_\nu .
 \end{aligned}
\end{equation}
The first list generates what remains of $v_0'$ in \eqref{eq:gxgraphsig} after removing the factor $d$. The second gives the multiplier off the graph after removing $dc_\nu$. Indeed the cross expression contributes $(\mu'+L_{\rm gr})h_0$ in old degree and one in extra degree. A nonvanishing monomial in the extra variables of degree $mn-1$ supplies the rest of the extra degree.

With $dc_\nu$ restored the old degree is $mn h_0$. These lists comprise finitely many fixed translates of high pure degrees, so by Section~\ref{sec:gpresentation} they give only finitely many additional lower bounds on $n$. Theorem~\ref{thm:gxgraphvanish} now uses
\[
               n_0=mn,\qquad v=(g+1)n,\qquad
                      F=3+2ry/e
\]
where $e=1/128$ and $y$ is as in \eqref{eq:gxcutconstants}. Indeed
\[
 \epsilon m(F+r)\le\epsilon m\varrho(v+1)
           \le \epsilon m\varrho(g+2)n\le n_0.
\]
This allows exponent one throughout the finite interval of the cut (outside it the exponent of a localization may grow with the grade). By Theorem~\ref{thm:gxmarkedright} fix $b_j=b(t_j)$, $d_l=b(s_l)$ from \eqref{eq:gxmarkedcost}; this uses the supported sheaves of the finite lift, not the realization of the colours.

\proofstep{Finite lists for the matching}
Set
\[
      \mathcal S=\{(F+l)h_{\mathscr X}:0\le l\le r\},
      \qquad j_0=F+r,\qquad B_*=b_0+j_0 .
\]
Use the bounds $l_0,m_*,s_*$ of \eqref{eq:gxhbudget} for this interval. The grades $D_0',D_1'$ of \eqref{eq:gxmgrades} are now fixed. They include the retractions of both shifts $A_f,3A_f$ of Proposition~\ref{prop:gxhsecond} and the further sums with up to two return degrees. By Proposition~\ref{prop:gxhinput} there is a closed point $z$ of $Z_J$. Use \eqref{eq:gxonejet} at $z$ with one order for $D_1'$, and form $Q_*$ as in Section~\ref{sec:gxmnetwork}.

This choice and the lists of patches for \eqref{eq:gxmpatch} are available by Proposition~\ref{prop:gxhfirst}. The order for injectivity is fixed by the degrees and the uniform vanishings (the bound on the length of the receiving object can be much larger). In particular
\[
          M_0=1+h_f s_*\max_{d\in\mathcal S}
                                      C(Q_*,\Delta(d+A_f))
\]
is finite. In the positive corner, evaluation in the point restriction is monic and taking a mean is exact. The variables of the second lift use $h_f R^a$ copies at the first shift with scale $R^{-a}$ for each Frobenius power $R$. Hence \eqref{eq:gxmpoint} with $A=\Omega$ gives this bound at every grade considered as soon as $\kappa^{-1}s_{b_0}(N(j))\le s_*$ for $0\le j\le j_0$. Equations at the other shift can only lower the length of the solution.

\proofstep{The number of comparisons}
Take the fractions of Section~\ref{sec:gxmcurve} on the fixed thickened point. Since the variables $Z_i$ there are indeterminates, the bound $n_*$ for the evaluations, the two numbers in \eqref{eq:gxmshape}, the corresponding moves in $\Gamma$ and the number of additional permutations are fixed; no unknown multiplicity enters the bounds.

For any presentation of Theorem~\ref{thm:gxhspectator} write $N$ for its commuting module, $\kappa$ for its scale and $D_\Sigma$ for the number of indices. By \eqref{eq:gxmsize}, for $0\le j\le j_0$,
\[
 \begin{aligned}
         \kappa^{-1}s_{b_0}(N(j))&\le s_*,\\
         \kappa^{-1}s_{b_0}(S(j))&\le (b_0+1)s_*/D_\Sigma
             &&(S=U_\sigma,V_\sigma,J_\sigma).
 \end{aligned}
\]
This proves the bound used at the positive corner. At a single index the second bound gives the rank allowance
\[
      (b_0+1)s_* C_{\rm loc}\,\mu(A_\sigma)/D_\Sigma
\]
for each point restriction or patch system with the indicated data, by \eqref{eq:gxhfirst} and \eqref{eq:gxmpatch}. Here $C_{\rm loc}$ is the maximum of $1$ and the constants for the fixed lists. Thus summing as in \eqref{eq:gxmdensity} introduces at most a further factor $1+2k_c+m_* k_c^2$ relative to the probability $\mu_\Sigma$, where $k_c$ is the fixed number of returns.

The equation involving $\pi_\lambda$ has one target for the sum over $\lambda$. Its source term at index $\sigma$ is the slice at $\pi_\lambda\sigma$, so the move on the index set is $\pi_\lambda^{-1}$. By Proposition~\ref{prop:gxhadelic} the cell degree bound is uniform for these permutations. This gives the data for the comparison threshold of Section~\ref{sec:gxmmeans}.

Fix $\delta>0$. Use $M_0$ to form $\eta$ and $W$ by \eqref{eq:gxqtolerance}. In \eqref{eq:gxmcount} denote the successive numbers of roots by $b_i^{\rm grid}$ to distinguish them from the coefficients. At step $i$ the number
\[
       \rho(i)=2\sum_{a'<i}b_{a'}^{\rm grid}
\]
has already been determined. Thus the required accuracy
\[
       h_i=\frac{\eta(\rho(i))}
                 {(1+h_f+h_f^2)\max(1,(i+1)n_*)}
\]
is known before choosing $b_i^{\rm grid}$. The comparison threshold at this step uses the earlier numbers of roots and the fixed bounds just proved. It is finite by Proposition~\ref{prop:gxhadelic} and the wide-flag property and common base in Proposition~\ref{prop:gxhbase}. The induction ends with a finite
\[
                          W_\delta=W(\rho(s)).
\]
In particular the tolerance was chosen before selecting the dimension, the vectors, the events, the step functions or the actual presentations.

\proofstep{The selected diagram}
The statement is trivial in dimension zero. Fix a Euclidean space of positive dimension, an orthonormal basis and the disjoint list $(C_i,u_i)$; $\Phi$ may still be postponed. Take $N,\kappa,\theta_\nu,w_{u_i}$ as in Theorem~\ref{thm:gxhspectator}, and for the first lift the scale $\kappa^{-1}$, the events $C_i$ and the left combinations $w_{u_i}$.

Theorem~\ref{thm:gxhnetwork} gives \eqref{eq:gxmnetwork} with the same module and scale. The compositions, including \eqref{eq:gxmsecond}, have the specified identities in every grade. For $0\le j\le j_0$ only the short exact sequence and the injectivity statements after twisting by $j$ in degrees $0,\ldots,b_0$ are needed; before the twist these degrees lie in $[0,b_0+j_0]=[0,B_*]$.

Apply Proposition~\ref{prop:gxhfirst} on the independent array of the chosen sizes. The first lifts have the common target needed for taking means. For the finite evaluations the injection into the point restriction uses data from the whole thickened support in \eqref{eq:gxonejet}. Left exactness on the specified sequences and \eqref{eq:gxgermonto} yield the simultaneous equations and the multiplied lifts of \eqref{eq:gxmlift}.

Hence the estimate on the evaluations does not require surjectivity on all germs; Lemma~\ref{lem:gxmout} uses exactly these injectivity statements to identify the image of the evaluations. Proposition~\ref{prop:gxmmeans} now gives the means, the comparisons including their square errors and the disjoint lists of roots in \eqref{eq:gxmroots}. All rational functions used off direction $i$ in \eqref{eq:gxmlink} are defined, by independence.

At the positive mean the supported comparison is that of Proposition~\ref{prop:gxhsecond}, since the means act on the entire category.

For the second action the central field on the source of the exact realization is $\mathscr K$. To be over $F_*$ requires an embedding of tensor systems into a realization with this central field as in Section~\ref{apd:common}. There is no identification of $F_*$ with the scalar field. Proposition~\ref{apg:real} uses the prime field for the common scalars of the operator algebras.

Thus the embedding of $k$ used for their coefficients at power $R$ can send $c'$ to $(c')^{1/R}$, as in Proposition~\ref{prop:gxhbase}. A geometric scalar $c'$ represented by $(c')^R$ then acts by $c'$, while the exact functor on the original arrows remains $\mathscr K$-linear. This gives equality with the scalar in \eqref{eq:gxmsecond} and leaves the roots in \eqref{eq:gxmroots} unchanged.

Theorem~\ref{thm:gxmgoal} therefore gives the sign equations on all faces and \eqref{eq:gxqcount}. In grade $(F+l)h_{\mathscr Y}$ the second degree $F+l$ lies in $[0,j_0]$ and the first in $\mathcal S$. Negative covering cohomology vanishes for the modules, and the section identities identify the degree zero cohomology maps with the raw maps.

In particular their lengths are finite, bounded at the positive corner by $M_0$, and for each restriction belonging to $\mathcal E_i$ the sum of the two defect lengths is bounded by
\[
           (h_f+h_f^2)\max(1,(i+1)n_*)h_i\le\eta(\rho(i)).
\]
The two coefficients count the variables and equations respectively, after removing the common Frobenius rank.

\proofstep{Evaluation of the cut}
Theorem~\ref{thm:gxqiter} gives a threshold in $[2/5,3/5]$ satisfying \eqref{eq:gxmarkedcut} with $\delta,W_\delta$. The positive corner has no edges, so \eqref{eq:gxmsecond} identifies the second action of $D_c$ in every degree $j\ge0$. Thus the corner is the full uncut $E^+$ by Theorem~\ref{thm:gxmgoal}.

The means and both lifts use whole graded arrows. The bounds on the defects of face restrictions use only the translates $F,\ldots,F+r$. In contrast the right indices $b=l n_R$ with $n_R=5c_1$ and the left Euler indices $b+m n_L$ with $n_L=5c$ and $1\le l,m\le6$ are evaluated on the full positive corner. No inclusion of these indices in the comparison interval or even in $[0,j_0]$ is required.

Theorem~\ref{thm:gxgraphvanish} applies to the positive object at every threshold in the interval, so the discarded object is locally null at the selected threshold (no such assertion is made on the other faces). The two lifts give the supported tensor and Euler calculations of Proposition~\ref{prop:gxhsecond}. For the right indices the twists are $\ge5c_1$, so the hypotheses of Theorem~\ref{thm:gxuncutsamp} hold by the regularity in Proposition~\ref{prop:gxhmarked}. That proposition gives
\[
                           p_\theta(K)=H
\]
on the retained object $K$. The unmarked term cancels at the right indices within this one diagram, so no correction from a second diagram arises.

Finally fix any $\Phi$ and consider $z(J')=\ell_\Phi(p_\theta(J'))$ on \emph{all} finite objects $J'$ in the selected realization. Theorem~\ref{thm:gxmarkedright} supplies additivity and transport, including the twists of \eqref{eq:gxmarkedchange}. For a fixed pair $t'$ and coefficient vector $m$, partition by the level sets $A$ of $\Phi(m)$. On each $A$ choose the unit direction of $p_\theta(J';t',A)$, taking $0$ at the zero vector; by roundness it is represented by a scalar invariant of weight $\le c$. Applying \eqref{eq:gxmarkedbill} to these simultaneous choices gives
\[
 \sum_A\|p_\theta(J';t',A)\|\le b(t')n_Y(J'),\qquad
 |\langle t',m;p_\theta(J')\rangle_\Phi|
       \le \|\Phi(m)\|_\infty b(t')n_Y(J').
\]
The second inequality follows by pairing the vector on each set with the value of the step function there. Repeat separately for the coefficient vectors in each evaluation. Hence
\[
 \begin{aligned}
    |z(J')|&\le B_\Phi n_Y(J'),\\
    s!\,|(\nabla z)(J')|
       &=\left|\sum_l\langle s_l,r_l;p_\theta(J')\rangle_\Phi\right|
                           \le D_\Phi n_Y(J').
 \end{aligned}
\]
The equality uses Lemma~\ref{lem:gxmarkedfactorial} and \eqref{eq:gxmarkedexact} before estimating the variation. In particular the latter estimate concerns $J'$ itself, even when the finite relation uses positive and negative twists. Inserting these bounds in \eqref{eq:gxmarkedcut} at $K$ proves \eqref{eq:gxhplacedestimate}. Since the constants precede the list, we can also apply the estimate when the list has been chosen from the values of $\Phi$. The construction of the diagram and the cut in this case can depend on $\Phi$ through that list.
\end{proof}

\subsection{Exclusion on the length locus}\label{sec:gxhvalue}

\sectionopening{In this subsection, we use the uniform estimate of Section~\ref{sec:gxhclose} to exclude a common value of the squared character on the locus of bounded length.}

Return to the fixed nonempty diagram with no isolated vertices. Write $U$ for the irreducible image of a product projector $P\boxtimes P'$ as in Section~\ref{sec:gxhchoice}. Here $P$ again denotes a projector. Write $\Sigma_{G\times G}(E,v)$ for the joint spherical approximate spectrum and $Q=q_v$. Use $b=|\Phi^+|$ on the product and $h=k_0+b+1$. The integer $N$ in the following assertion indexes \eqref{eq:gxhinterval}, independently of the tensor power used to form $P$.

\begin{theorem}\label{thm:gxhvalue}
For fixed $p,U,k_0$ and the chosen projectors there are $C_*,Q_{\min},e_{\min}$ as in Section~\ref{sec:gxhchoice}. At every place of a number field of residue characteristic $p$, residue cardinality $Q\ge Q_{\min}$ and absolute ramification at least $e_{\min}$, take any
\[
                              C_*Q^{k_0+1}\le z_-<z_+ .
\]
The data of Section~\ref{sec:gxhincone} can be chosen with a fixed integer $N_{\rm div}>0$ such that for every sufficiently large $N\in N_{\rm div}\mathbb Z_{>0}$,
\begin{equation}\label{eq:gxhvalue}
 \begin{gathered}
                    z(N)\in(z_-,z_+),\\
       |\chi_U(\eta)|^2\ne z(N)
       \quad\text{for every }\eta\in\Sigma_{G\times G}(E,v)
          \text{ with }\ell_{P\boxtimes P'}(Q,\eta)\le k_0 .
 \end{gathered}
\end{equation}
\end{theorem}

\begin{proof}
\proofstep{Choice of the excluded value} Apply Proposition~\ref{prop:gxhdepth} and Lemma~\ref{lem:gxhinterval} with $h-b=k_0+1$. Impose the choices for positivity and divisibility at the beginning of Section~\ref{sec:gxhincone}. This fixes the interval construction and gives the first assertion for all the indicated $N$. Fix one such $N$. In particular
\[
                    \tau=R_0(N)R_1(N)=\lambda z(N)>0 .
\]
Suppose the second assertion fails. By Theorem~\ref{thm:gxhincone} take $\zeta^+$ from the spectral point, and by Lemma~\ref{lem:gxhterms} take its finite presentation with coefficients $v_j$ and pairs $t_j=(x_j,\mathcal V_j)$. In this presentation $I(t_j)=\sum_\gamma n_{j,\gamma}\gamma$ by Proposition~\ref{prop:gxhterms}. With $\rho$ the representation furnished by the spectral point,
\begin{equation}\label{eq:gxhrowval}
        (1-T)^s\zeta^+=0,\qquad
        \Big\|\sum_j\rho(I(t_j))v_j\Big\|=\delta_1\tau>0 .
\end{equation}
This uses the whole alternating restriction, including all Tor degrees and the move on each part. No sign assumption on any of the integers $n_{j,\gamma}$ is needed.

\proofstep{Passage to real coefficients} Regard the Hilbert space as a real $\Gamma$-module. The first identity in \eqref{eq:gxhrowval} survives: before the relations the coefficient presentation is a direct sum of copies of the Hilbert space, and the maps presenting isomorphisms, exact sequences and changes of anchor are complex linear, so their real images already contain all complex multiples (arbitrary source vectors being allowed).

Take the free lift of the first identity as in Proposition~\ref{prop:deg}: map one free real group module onto the Hilbert space and lift the $v_j$ to $m_j$. The vanishing in the presented group is a finite sum of defining relations; lift their vectors too. After subtracting the lifted relations from the lifted difference, the remaining coefficient at each pair maps to zero.

List these remainders as $(s_l,r_l)$, restrict to the finite set $I_0$ of generators used and write $q$ for the resulting module map. This gives \eqref{eq:gxmarkedlift}. Form the real coefficient vector
\[
                a_*=\sum_j I(t_j)m_j\quad\text{in }\R[\Gamma]^{I_0}.
\]
In particular $q(a_*)$ is the vector on the right of \eqref{eq:gxhpointvec}. All these coefficient vectors are fixed before using Theorem~\ref{thm:gxhclose}.

\proofstep{Evaluation on step functions} Let $F_i$ ($i\in I_0$) be step functions with values in a finite-dimensional complex Euclidean space, regarded as a real space, and let $\Phi$ send the generators to the $F_i$. Take $C_i$ now to index the distinct level sets of $\Phi(a_*)$ and $u_i$ the corresponding unit directions, with value zero on the zero level. Since the level sets of $\sigma(\gamma)\Phi(m_j)$ are the $\gamma$-translates of those for $\Phi(m_j)$, the exact evaluation is
\[
 \begin{aligned}
   \ell_\Phi(H)
     &=\sum_{i,j,\gamma} n_{j,\gamma}
          \int_{C_i}\langle u_i,\sigma(\gamma)\Phi(m_j)\rangle_\R\,d\mu\\
     &=\int\|\sigma(a_*)F\|\,d\mu .
 \end{aligned}
\]
In the first line the integral is of a step function on $C_i$. Its contribution from a value attained on $A$ before translation contains precisely $\mu(C_i\cap\gamma A)$.

\proofstep{The norm inequality} Fix $\delta>0$ and $W_\delta$ as in Theorem~\ref{thm:gxhclose}. The preceding evaluation gives the step-function inequality of Lemma~\ref{lem:mean}, with the weighted sums of \eqref{eq:gxhplacedestimate}. Write $f$ for a tuple of scalar step functions and $g_b=\sigma(b)f$ for each coefficient vector $b$ of the finite list $a_*,m_j,r_l$.

Apply the simultaneous convex averages $\Psi$ and the cutoff $c$ in the proof of Lemma~\ref{lem:mean} to this list, with error $\epsilon$. The symmetry assumption holds by Proposition~\ref{prop:gxhadelic}. With $F=c\Psi f$, the function obtained by applying $a_*$ on the left has integral norm at least $(1-\epsilon)\|g_{a_*}\|_2-O_f(\epsilon)$. Each function obtained by applying a coefficient vector $b$ on the right has supremum norm at most $\|g_b\|_2+O_f(\epsilon)$.

The errors do not depend on the number of symmetry translates in $\Psi$; letting $\epsilon\to0$ for these fixed coefficients gives
\[
 \|\sigma(a_*)f\|_2
  \le\delta\sum_j b_j\|\sigma(m_j)f\|_2
    +\frac{W_\delta}{s!}\sum_l d_l\|\sigma(r_l)f\|_2 .
\]
All the coefficient vectors have finite supports, so the inequality extends to arbitrary $L^2$ tuples by density.

\proofstep{The contradiction} In $\rho$, take first a tuple of finite sums of local translates of $\xi$. Substitute the corresponding translates of a common adelic approximate vector $\phi$ in this last inequality. After applying any of the coefficient vectors, the resulting squared norm is a finite sum of Gram coefficients for $\phi$ at local differences $y^{-1}x$. The construction of Section~\ref{sec:omit} therefore gives the same inequality in $\rho$ by passage to the limit.

Cyclic density extends it to the tuple of $q$-images of our free generators, including the lifts of the auxiliary relations. The coefficient vector $a_*$ gives the vector in \eqref{eq:gxhrowval}, the $m_j$ give $v_j$, and $q(r_l)=0$ exactly. Thus
\[
                  0<\delta_1\tau\le\delta\sum_j b_j\|v_j\| .
\]
Since $\sum_j b_j\|v_j\|$ was fixed before $\delta$, letting $\delta\to0$ gives a contradiction. Neither $W_\delta$ nor the number of translates in the convex averages needs a bound as $\delta\to0$.
\end{proof}

\begin{remark}[The coarser power also suffices]\label{rem:coarsepower}
One may dispense with both numerical improvements of Section~\ref{sec:gxhpowers} for the deduction of Arthur form. Here is the order of choices with the larger loss. On the doubled diagram put
\[
       r=|W|+|\Phi^+|+1,\qquad h=k_0+r .
\]
Fix this power before choosing bounds on the length of the initial segment, the separation and the ramification. The original power condition $h\ge k_0+|W|$ and the signed-moment condition $h>|\Phi^+|$ now both hold. For the former use Theorem~\ref{thm:ann}, Corollaries~\ref{cor:uniformwords}, \ref{cor:openlinesZ}, \ref{cor:finiteG5} and Proposition~\ref{prop:finiteG6} at this $h$. In Proposition~\ref{prop:gxhdepth} take the original bound on the length of the initial segment for this power.

In the interval construction use only $\lambda\ge1$, from the two identity terms in \eqref{eq:gxhscale}. If $C_*Q^{k_0+r}\le z_-$ then $C_*Q^h\le\lambda z_-$, as required in the proof of Lemma~\ref{lem:gxhinterval}. All subsequent uses of the power in the class construction and the averaging argument concern this fixed integer and the corresponding finite list of relations.

The contradiction in \eqref{eq:gxhrowval} therefore still excludes a common value in each such interval. The coefficient $C_*$ and thresholds may be recomputed for the fixed projector and $k_0$. Only the loss $r$ has to be independent of the tensor power. In particular this variant requires no estimate of the order of $\lambda$ as $Q$ increases.
\end{remark}

\begin{proposition}[Local choice of the initial segment length and the depth]\label{prop:pointprefix}
For the deduction of Hypothesis~\ref{hyp:gap} with the loss of Remark~\ref{rem:coarsepower} one can also omit the uniformity assertion of Corollary~\ref{cor:uniformwords}. It suffices to use Theorem~\ref{thm:ann} at the single power $h=k_0+r$ with multiplier $1$, choosing the bound on the initial segment after $Q$ and the centre of the neighbourhood. In this argument the lower bound for the absolute ramification index can depend on both.
\end{proposition}
\begin{proof}
Two finite word lists occur: the first is the doubled word of length $d=2L$ with its rotations, for the formal comparisons; the second consists of the words expressing the vanishing of the two insertions by rotation and panel relations. Only the first enters the residue threshold.

Choose the cocycle, $D$ and the primitive projectors, the orientations and cuts as in Proposition~\ref{prop:gxhdepth}. In \eqref{eq:gsize} fix
\[
       \ell_0=g+1,\qquad h_0=gd+2,\qquad
       H=2\ell_0d+h_0,\qquad K=nH
\]
using the original matrix rank $n$. These numbers are independent of the radius $R$. Choose $b_{\rm num}$ using the fixed root pairings and the word, and impose the residue bounds of Proposition~\ref{prop:gxhdepth}, in particular
\[
       Q\ge\max\{2,p^4,Q_*,b_{\rm num}^{d+1},K-1+2p^2\}.
\]
Only the ordinary return fibres of the first list enter $Q_*$. The formal comparison and specializations of Theorem~\ref{thm:gspecialcompare} use the original level-zero support with its two cuts. The remaining words enter \eqref{eq:trplaced} before restriction to the empty initial segment.

For the given $Q$ and centre $\xi$ of length at most $k_0$, take the neighbourhood and the finite bound on the length of the initial segment given by Theorem~\ref{thm:ann}. One may intersect with the length locus, which is open by the finite subset argument in the proof of Corollary~\ref{cor:uniformwords}. This openness needs no uniformity: the length bound fails iff $\pi_U(x)^{k_0+1}\ne0$ for some admissible $x$ supported on a subset $J$ of the root spaces. For fixed $J$ the existence of such $x$ in the sum of its root spaces is independent of the parameter, and this support is available exactly on the closed set $\{\eta^\alpha=Q\ (\alpha\in J)\}$; take the complement of the finitely many bad closed sets.

Enlarge $N_{\rm pre}$ for the finite list just obtained and the ball conditions, then choose $R$ by the four radius bounds in Proposition~\ref{prop:gxhdepth}. This changes $E_*=gR$ and $W_*=10E_*+4H$, but not $K$. Choose the absolute ramification threshold now by
\[
        e\ge\max\{100 E_*,W_*+K+1\},\qquad
              en\ge 2(nW_*)^2+nW_*+3 .
\]
The tail and trace construction in the proof of Theorem~\ref{thm:tworelations} needs $4b_M(N_{\rm pre}+d)<e$ and the stated separation of the lattice, both supplied by these choices and \eqref{eq:radii}. Thus rotation and the panel rule hold for all the words just selected. Applying Theorem~\ref{thm:ann} in that proof yields \eqref{eq:insertedrel} at this $h$ and $J=1$, simultaneously for every spectral point in the neighbourhood.

In Corollary~\ref{cor:openlinesZ}(d) the positive powers on the own side vanish by triviality there, leaving only the full $h$th power on the opposite side; its ordinary representative uses $C(a,h,1)$ and the empty initial segment, giving exactly the relation just obtained. Thus no longer word enters the comparison of formal completions, and no residue threshold for rotations of arbitrarily long initial segments is imposed.

Let $D_i^*$ be the spread bounds of Section~\ref{sec:gxhchoice}. Although $en$ and the line powers may depend on the place, the common power cancels in $a_i/s_0$ in \eqref{eq:gxhdepth}. It suffices that $a_i/s_0\le2KQ^{1-i}$. With $M_i=2^L$ bounding total variation by \eqref{eq:massprojector}, take
\[
       C=\prod_{i=0}^1 \left(M_i[10^4(1+2KD_i^*)]^h\right).
\]
The bound for the signed moment is $\le CQ^h$, independently of the bound on the initial segment, centre and place. The construction in Remark~\ref{rem:coarsepower} now excludes a common value in each interval with lower endpoint at least $CQ^h$ for this neighbourhood. This gives exactly the local quantifiers of Hypothesis~\ref{hyp:gap}. The larger-depth construction does not require a uniform bound on the diameters of the neighbourhoods or on the ramification thresholds.
\end{proof}

\begin{corollary}\label{cor:gxhopen}
For these product projectors the omission estimate of Hypothesis~\ref{hyp:gap} holds with $r=1$. Its neighbourhood can be chosen independently of the field, the ramification and the interval after fixing the centre, $Q$ and the projectors.
\end{corollary}
\begin{proof}
At a centre $\xi$ with the indicated length bound take as neighbourhood the complement in the parameter torus of the finite union of closed sets
\[
       \bigcup_{\alpha:\ \alpha(\xi)\ne Q}
                          \{\eta:\alpha(\eta)=Q\}.
\]
It contains $\xi$ by the indexing condition. The grading acts by $1$ on the Cartan part and by the indicated character on each root space; since $Q>1$, at each point of the neighbourhood the $Q$-eigenspace is contained in that at $\xi$, so every nilpotence condition through the projector at $\xi$ applies there and the length is $\le k_0$. Taking any $z(N)$ in \eqref{eq:gxhvalue} proves \eqref{eq:omit}; for integers $Q$ occurring at no such place the estimate is vacuous.
\end{proof}

\subsection{From the omitted values to the split group}\label{sec:gxhspectrum}

\sectionopening{In this subsection, we deduce the Arthur parameter constraint for the split group from the omitted values of Section~\ref{sec:gxhvalue} by varying the ramification index at fixed residue cardinality.}

We finish the deduction for individual finite places. The ramified steps change the \emph{absolute ramification index of the field} with the residue cardinality and the spherical parameter fixed; the local functions at every step are spherical.

\begin{proposition}\label{prop:gxhtest}
For each nonempty diagram without isolated vertices the smaller dual module of Section~\ref{sec:polar} satisfies all the requirements of Hypothesis~\ref{hyp:gap} with $r=1$. In fact for each $p,j,N,k$ in Proposition~\ref{prop:trace} one may take $e_1$ independent of $Q\ge Q_1$ and the point $g$.
\end{proposition}
\begin{proof}
The integral degrees on the module $V$ come from the dual root lattice, and each $E'_i$ acts nontrivially by the shortest root argument in Section~\ref{sec:polar}. The Lie generators are closed under adjoints with respect to the indicated positive form. Split the image of $P_{j,N}$ by orthogonal complements and take the corresponding irreducible projections $P$.

Fix also an irreducible nontrivial summand of $V$ on the second copy of the diagram, with projection $P'$. The product projector has irreducible image in the family used for the doubled word, by the first paragraph of Section~\ref{sec:ann}. In particular the construction by Proposition~\ref{prop:small} and Theorem~\ref{thm:primitive} works for each of these finitely many choices, which precede $k,Q$ and the place.

Take $i$ with $H'_i\ne0$ on the second summand; it exists, since otherwise the brackets with the $H'_i$ force all the raising and lowering operators to vanish. Put
\[
           \tau(x)_j=\exp(\mathrm i x A_{ij}),\qquad
                 t(x)=\chi_{P'}(\tau(x)).
\]
Put $m_\mu=\sum_j A_{ij}\mu_j$ in the transpose convention of Definition~\ref{def:Arthur}. Each weight contributes $\exp(\mathrm i x m_\mu)$, and simple reflection pairs $m_\mu$ with $-m_\mu$ with equal multiplicity. Thus $t$ is real, $t(0)=\operatorname{rank}P'>0$ and $t''(0)=-\sum_\mu m_\mu^2<0$ (with multiplicities); hence $t>0$ near $0$. Corollary~\ref{cor:gxhopen} gives the required omission for $P\boxtimes P'$.

For the uniformity in the depth, take $Q_1$ and $e_1$ to dominate the finitely many thresholds of Theorem~\ref{thm:gxhvalue} at $k_0=k$. At any place past both thresholds, let $g$ be spherical of length at most $k$ on $\im P_{j,N}$. Each $(g,\tau(x))$ belongs to the product spectrum by the tensor construction in Proposition~\ref{prop:trace} and Theorem~\ref{th:unit}.

Its $Q$-space on the second Lie algebra vanishes for \emph{all} real $x$, since $Q>1$ and every root value has modulus one. On the first summand the projector has length at most $k$ because $P_{j,N}P=P$. Hence $\ell_{P\boxtimes P'}(Q,(g,\tau(x)))\le k$ for all real $x$.

If $|\chi_P(g)|^2 t(0)^2>C_* Q^{k+1}$, the values $|\chi_P(g)|^2 t(x)^2$ for small real $x$ are attained squared traces of the product projector and fill a nondegenerate closed interval above this threshold, contradicting \eqref{eq:gxhvalue}. Hence $|\chi_P(g)|\le\sqrt{C_*}(\sqrt Q)^{k+1}/\operatorname{rank}P'$, and summing over $P$ gives
\begin{equation}\label{eq:gxhsum}
     \left|\operatorname{tr}(\Lambda^j D_g)\right|^N
           \le \left(\sum_P \frac{\sqrt{C_*(P,P')}}{\operatorname{rank}P'}\right)
                                  (\sqrt Q)^{k+1},
\end{equation}
by multiplicativity of trace under tensor products. The constant in parentheses depends on the fixed projectors and $k,p$, with no uniformity in $N$ needed.
\end{proof}

\begin{proposition}[Removing the loss at an arbitrary place]\label{prop:sharpfirst}
Keep the group and the module of Proposition~\ref{prop:gxhtest}. Let $A$ be any invariant subspace of $V^{\otimes n}$, $n\ge1$, with equivariant projector $P$ onto $A$. For $g\in\Sigma_G(E,v)$ and $q=q_v$, write $L=\ell_P(q,g)$. Then
\begin{equation}\label{eq:sharpfirst}
   |\alpha|\le q^{L/2}\quad(\alpha\text{ an eigenvalue of }D_g|_A),
   \qquad
   |\chi_P(g^a)|\le(\dim A)\,q^{aL/2}\quad(a\ge1).
\end{equation}
Here $D_g$ on a tensor power denotes the tensor action. These estimates follow from transfer and product omission before constructing any triple. For this implication it suffices that omission hold for the irreducible summands in arbitrary orthogonal decompositions of the tensor powers, with a fixed loss $r$ in the exponent, a neighbourhood of the individual point and a depth allowed to depend on that point as in Hypothesis~\ref{hyp:gap}.
\end{proposition}

\begin{proof}
The case $A=0$ is immediate. For an invariant subspace $B\subset V^{\otimes l}$ the orthogonal projection onto $B$ is equivariant, since the generators are closed under adjoints; decompose $B$ and its orthogonal complement separately into irreducibles. Every constituent projector of $B$ is eligible for the construction of Proposition~\ref{prop:gxhtest} with $j=1$ and $N=l$, since $P_{1,l}$ is the identity.

The preceding proposition permits this choice for every $B$, not only for one designated decomposition of each $V^{\otimes l}$.

Consequently for fixed $p,B,k$ the proof of Proposition~\ref{prop:trace}, summing just over $B$, gives
\[
          |\tr(D_{g'}|_B)|\le C_B(\sqrt Q)^{k+r}
\]
for $Q$ large, for a spectral $g'$ of length at most $k$ on $B$, at any place of residue characteristic $p$ and size $Q$ past the required depth. The constant is independent of $Q,g'$ and the field, and the required depth may depend on $Q,g'$. Length and trace depend only on the image, since $\pi(x)^{k+1}P=0$ iff $\pi(x)^{k+1}$ vanishes on $\im P$.

Put $\rho=\max_{\alpha}|\alpha|$ on $A$ and $m=\#\{\alpha:|\alpha|=\rho\}$, counted with multiplicity. For fixed $M\ge1$ use
\[
         B=(\Lambda^m A)^{\otimes M}\subset V^{\otimes nmM}.
\]
We take $\Lambda^m$ of all of $A$, since the span of the eigenvectors of maximal modulus need not be invariant. Before alternation a raising element acts on $A^{\otimes Mm}$ as $\sum_{i=1}^{Mm}x_i$, with $x_i$ acting in position $i$. These commute and $x_i^{L+1}=0$, so every monomial of degree $MmL+1$ vanishes, $(\sum_i x_i)^{MmL+1}=0$, and restriction to $B$ has length $\le k=MmL$.

Choose arbitrarily large primes $d$ as in Theorem~\ref{th:conditional}. The raising space for $(q^d,g^d)$ equals the original one. Apply the inert step and then as many totally ramified steps as needed for the specific depth at $(q^d,g^d)$. Since the last parameter is $g^d$, we get
\[
     \left|\tr\big(\Lambda^m((D_g|_A)^d)\big)\right|^M
                       \le C_B(\sqrt q)^{d(MmL+r)} .
\]
In a weight basis of $A$ exactly one $m$-element subset uses all indices of maximal modulus. Its product $b$ has $|b|=\rho^m$, and for some $\theta<1$ every other product (if any) has modulus $\le\theta\rho^m$. The trace inside the absolute value is therefore $b^d(1+O(\theta^d))$; distinct eigenvalues of equal modulus (e.g.\ $1,-1$, which cancel in the ordinary trace at every odd prime $d$) are treated together. Taking $d$th roots and letting $d\to\infty$ for fixed $M$ gives
\[
           \rho^{mM}\le q^{(MmL+r)/2}.
\]
Letting $M\to\infty$ gives the first bound in \eqref{eq:sharpfirst}; summing the moduli of the $a$th powers gives the second. No comparison of $C_B$ for different $M$ is involved.
\end{proof}

\begin{theorem}[Spherical Arthur form]\label{thm:gxhspectrum}
For the realizations of Section~\ref{sec:question}, every $z\in\Sigma_G(E,v)$ satisfies
\[
           |z^\mu|=1\quad(\mu\in Y_0),\qquad
           g_i=z^{c_i}=u_i q_v^{d_i/2}\quad(i\in I)
\]
with the simultaneous conditions of Definition~\ref{def:Arthur} for the based dual algebra of matrix $A^{\mathsf t}$. In particular the phase automorphism fixes both elements $e,f$ of the triple. The spectrum contains every tempered $z$.
\end{theorem}
\begin{proof}
Take first a Chevalley datum of nonempty diagram without isolated vertices and a spectral tuple $g$ at $q=q_v$. Apply Proposition~\ref{prop:sharpfirst} to $A=\Lambda^jV$ inside $V^{\otimes j}$ by alternation. The largest modulus on $A$ is $(\sqrt q)^{S_j}$, since a weight basis of $V$ gives the basis of exterior products and the largest sum is the sum $S_j$ of the first $j$ heights in decreasing order. Thus for every $j$, including ties,
\[
                    S_j\le\ell_j .
\]
In particular this holds at the strict cuts. Theorem~\ref{th:exterior} gives \eqref{eq:triple}. This argument uses neither a bound on the individual cuspidal parameters nor any prior description of the real part of $g$.

For an isolated vertex take a rank-one parameter $g$ and use Proposition~\ref{prop:levi} with $|u|=|g|^{-1/2}$. Choose the phase of $u$ with $u,gu\notin\{q,q^{-1}\}$. By the result for $A_2$ the parameter $(g,u)$ has Arthur form. If also $g\notin\{q,q^{-1}\}$, there is no $q$-root space, so $e=0$ and hence $h=0$ by \eqref{eq:triple}.

Thus $|g|=1$. At $g=q$ take the rank-one generating triple and at $g=q^{-1}$ exchange $e,f$ and negate $h$. Unit modulus uses the zero triple.

Apply the component argument of Section~\ref{sec:single} and transport the resulting triple by Section~\ref{sec:lie}. This gives the assertion for every Chevalley datum, the empty diagram having no triple conditions beyond the zero choice. For the split datum use Proposition~\ref{prop:cover} to obtain the Chevalley tuple $g_i=z^{c_i}$. Its dual generators satisfy
\[
                        [h_j,e_i]=A_{ji}e_i .
\]
Thus the phases $u_i=g_i/|g_i|$ act with the required grading on this dual algebra. By \eqref{eq:triple} the automorphism $s$ defined by these phases fixes $e$ and $f$, and the integers $d_i$ are the eigenvalues of $\operatorname{ad}h$ on the simple positive generators. For $\mu\in Y_0$ the central translation has a single coset and acts unitarily. Evaluating it at arbitrarily small error gives $|z^\mu|=1$ as in Theorem~\ref{th:unit}. That theorem also proves the asserted occurrence for tempered tuples, including the torus case.
\end{proof}

\paragraph{Scope.}
In the Chevalley case $\big(|g_i|=1\ \forall i\big)\iff\big(d_i=0\ \forall i\big)$. In the split case the same equivalence follows using the central condition. Indeed $Y_0$ together with the $c_i$ spans $Y\otimes\Q$ over $\Q$, by invertibility of $A$. If every $d_i=0$, then $\lambda\mapsto\log|z^\lambda|$ vanishes on this span.

Nonzero values of $d_i$ occur already for the constant function in Section~\ref{sec:rankone}. The argument gives a necessary condition on each spherical parameter; it proves neither occurrence of all allowable nontempered tuples nor a classification of local representations with no spherical vector.

\begin{corollary}[Exact length after the spherical bound]\label{cor:gxhsharp}
Let $g$ be a Chevalley spectral tuple and let $P$ be any equivariant projector on a graded module as in Section~\ref{sec:global}. On a nonzero image the extreme moduli of $D_g$ are
\[
                q^{-\ell_P(q,g)/2},\quad q^{\ell_P(q,g)/2}.
\]
Consequently $\left|\chi_P(g^d)\right|\le
   \operatorname{rank}(P) q^{d\ell_P(q,g)/2}$ for every positive integer $d$. Hence loss zero is admissible in Hypothesis~\ref{hyp:gap}.
\end{corollary}
\begin{proof}
Use the triple of Theorem~\ref{thm:gxhspectrum}. The action of $h$ on the image is diagonalizable, with eigenvalues $\log_{\sqrt q}|\alpha|$, $\alpha$ running over the eigenvalues of $D_g$ there. Indeed $P$ preserves all the weights, and on each weight this follows by multiplying the simple coordinates. Write $M$ for the largest eigenvalue and choose a nonzero $h$-eigenvector $w$ there. Then $ew=0$ and
\[
                       ef^i w=i(M-i+1) f^{i-1}w
\]
by induction on $i$ using the brackets. For $m=\max\{i:f^iw\ne0\}$ the identity at $m+1$ gives $M=m$. Thus $f^Mw$ has weight $-M$ and $e^Mf^Mw=(M!)^2w\ne0$. Applying the same argument to $(f,-h,e)$ shows that the minimum is at least $-M$. Every element of the $q$-space raises weights by two wherever nonzero, and $e$ lies in this space. The length is therefore $M$, including $M=0$.

Sum the moduli to get the estimate for the trace, also valid for the zero image. On a product and with $d=1$ the estimate bounds the squared trace by $\operatorname{rank}(P\boxtimes P')^2 Q^k$ at every spherical point of length at most $k$. On the neighbourhood of Corollary~\ref{cor:gxhopen} every value strictly above this bound is omitted, with no depth condition. This uses the spherical theorem, whose proof used the earlier loss of one before the tensor limit.
\end{proof}

\appendix

\section{A lower bound for crossing edges}\label{app:crossing}

\sectionopening{In this section, we prove the lower bound for crossings modulo a prime and deduce the separation of exchange matrices used in Appendix~\ref{apb:flags}.}

This appendix studies a finite counting problem that occurs in the construction of matrix coefficients for the proposed vanishing argument. Its conclusion concerns matrices over an algebraic closure of a finite field. Appendix~\ref{apb:flags} uses the matrix exclusion to construct wide flags. Proposition~\ref{prop:gxhadelic} uses those flags for the two actions in the marked calculation. The geometric hypotheses of Proposition~\ref{prop:gxhbase} enter separately.

The crossing argument, the diagonal construction modulo a prime and the passage to exchange matrices originate in the work of \textit{constantterm} \cite{GLN}. We include the proofs of sorting, packing, surfaces, universal systems and narrowing below. In the circuit argument we give a direct construction with one moving auxiliary entry.

\subsection{The crossing problem}

\sectionopening{In this subsection, we state Theorem~\ref{thm:crossingclaim} in terms of the number of thin squares needed to express $\chi_{2^k}$ modulo $p$.}

Unless otherwise specified, all counts, word lengths, bond sizes, moduli, powers, heights and induction indices in the finite constructions are nonnegative integers. The parameters $\delta,\theta$ and the lengths in Definition~\ref{sw:def-length} are real. Write $[N]=\{i\in\mathbb N:i<N\}$, also denoted by $[N)$ in Section~\ref{sec:hd}. Thus $[0]=\emptyset$. The \emph{crossing tensor} $\chi_N:[N]^4\to\Z$ is given by
\[
 \chi_N(x)=\mathbf 1[x_0=x_2]\,\mathbf 1[x_1=x_3].
\]

\begin{definition}\label{def:square}
Let $a_{01},a_{12},a_{23},a_{30},a_{02},a_{13}\ge1$. A function $F:[N]^4\to\Z$ is a \emph{square} with these bond sizes if there are relations $A\subseteq[N]\times[a_{30}]\times[a_{01}]\times[a_{02}]$, $B\subseteq[N]\times[a_{01}]\times[a_{12}]\times[a_{13}]$, $C\subseteq[N]\times[a_{12}]\times[a_{23}]\times[a_{02}]$, $D\subseteq[N]\times[a_{23}]\times[a_{30}]\times[a_{13}]$ with
\[
F(x)=\#\{(i,j,k,l,p,r): (x_0,l,i,p)\in A,\ (x_1,i,j,r)\in B,\ (x_2,j,k,p)\in C,\ (x_3,k,l,r)\in D\},
\]
where $i\in[a_{01}]$, $j\in[a_{12}]$, $k\in[a_{23}]$, $l\in[a_{30}]$, $p\in[a_{02}]$, $r\in[a_{13}]$. For $\delta\ge0$ and $k\ge0$, a function $F:[2^k]^4\to\Z$ is \emph{$\delta$-thin} if it is a square for some bond sizes and some $\theta\in[0,1]$ with $a_{01},a_{23}\le2^{(\theta+\delta)k}$, $a_{12},a_{30}\le2^{(1-\theta+\delta)k}$ and $a_{02},a_{13}\le2^{\delta k}$. (Allowing some bond size to be $0$ changes nothing: then $F=0$, which is also a square with all bond sizes $1$ and empty relations, and that square satisfies the same bounds.)
\end{definition}

\begin{definition}\label{def:crossingbuilt}
Let $q\ge1$. Say that \emph{crossings have subexponential thin rank modulo $q$} if for every $\delta>0$ and all sufficiently large $k$ there is a finite set $\mathcal F$ of $\delta$-thin functions $[2^k]^4\to\Z$ with $\#\mathcal F\le2^{\delta k}$ such that the reduction of $\chi_{2^k}$ modulo $q$ lies in the $\Z/q$-span of the reductions of the elements of $\mathcal F$.
\end{definition}

\begin{theorem}[Crossing lower bound]\label{thm:crossingclaim}
For every prime $p$, crossings do not have subexponential thin rank modulo $p$.
\end{theorem}

Thus for each prime $p$ there is $\delta=\delta(p)>0$ such that for infinitely many $k$ no family with these bounds spans $\chi_{2^k}$ modulo $p$. Under the assumption that crossings have subexponential thin rank, Proposition~\ref{prop:treesclaim} expresses the number of local assignments as a sum of plane networks modulo $p$.

The geometric ingredients for compression are a cut and a drawing construction, proved in Corollary~\ref{thm:ct-cut-holds} and Proposition~\ref{prop:d-draw}. They use contraction, the description of decorated plane graphs and graph division in Proposition~\ref{prop:d-contract} and Theorems~\ref{thm:pc-main} and~\ref{thm:dv-division}. Propositions~\ref{prop:r-round} and~\ref{prop:r-compress} then allow iteration of compression modulo $p$.

In Section~\ref{sec:hd} a universal system reproduces the result of compressing a shifted version of itself. The two values differ by one and would have to agree modulo $p$. The proof concludes in Theorem~\ref{hd-thm:crossing}. Section~\ref{sw:sec} deduces the obstruction to approximation of the exchange matrix.

\subsection{Sums of few terms}

\sectionopening{In this subsection, we describe how the number of summands changes under the substitutions in Proposition~\ref{prop:allmoves}.}

For a subset $S$ of an abelian group $M$ and $s\in\Z_{\ge0}$, write $T\in\Sigma_s(S)$ if $T=a_1+\cdots+a_m$ with $m\le s$ and all $a_i\in S$ (repetitions allowed; $m=0$ gives $T=0$).

\begin{lemma}\label{lem:fewterms}
Let $S,S_1\subseteq M$ and $S'\subseteq M'$ with $M'$ abelian. Take $U$ finite.
\begin{enumerate}[label=(\alph*)]
\item If $T\in\Sigma_s(S)$, $s\le s'$ and $S\subseteq S_1$, then $T\in\Sigma_{s'}(S_1)$. If $T\in\Sigma_s(S)$ and $T'\in\Sigma_{s'}(S)$, then $T+T'\in\Sigma_{s+s'}(S)$; and $\sum_{i\in U}T_i\in\Sigma_{\#U\cdot s}(S)$ if all $T_i\in\Sigma_s(S)$.
\item If $T\in\Sigma_s(S)$, $f:M\to M'$ is a homomorphism and $f(a)\in\Sigma_{s'}(S')$ for all $a\in S$, then $f(T)\in\Sigma_{ss'}(S')$.
\item If $c\in\Z_{\ge0}$ and $T\in\Sigma_s(S)$, then $cT\in\Sigma_{cs}(S)$.
\item If $E\ge0$ and $M$ is a group of functions $\iota\to\Z$ under pointwise addition, $T\in\Sigma_s(S)$ and $|a(i)|\le E$ for all $a\in S$, then $|T(i)|\le sE$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $T=\sum_{j=1}^m a_j$ with $m\le s$, $a_j\in S$. (a) Retain or concatenate the lists of summands. (b) $f(T)=\sum_jf(a_j)$ with $f(a_j)\in\Sigma_{s'}(S')$, so $f(T)\in\Sigma_{ms'}(S')\subseteq\Sigma_{ss'}(S')$ by (a). (c) Apply (a) to $c$ copies of $T$. (d) $|T(i)|\le\sum_j|a_j(i)|\le mE\le sE$.
\end{proof}

\subsection{Networks on a multigraph}

\sectionopening{In this subsection, we express thin squares as sums of networks on a cycle and deduce the congruence for $\chi_{2^k}$ in Lemma~\ref{lem:uncross}.}

Let $P$ be a finite set of \emph{vertices} and $X$ any set. A \emph{multigraph} on $P$ is a finite multiset $W=\{\varepsilon(i)\}_{i\in I}$ of unordered pairs of vertices, allowing loops $\{p,p\}$. For $b\ge0$, a \emph{network of height $b$ on $W$} is a function $T:X^P\to\Z$ of the following form. For each $p\in P$ choose $t_p:X\times\{0,1\}^I\to\{0,\ldots,2^b\}$ so that $t_p(x,z)$ depends only on $x$ and the coordinates $z_i$ with $p\in\varepsilon(i)$. Then
\[
T(x)=\sum_{z\in\{0,1\}^I}\prod_{p\in P}t_p(x_p,z)\qquad(x\in X^P).
\]
Call $i\in I$ an \emph{edge} and $t_p$ the \emph{vertex weight} at $p$. Two realizations $(I,\varepsilon)$ of $W$ differ by an endpoint-preserving bijection, and reindexing the coordinates of $z$ by it leaves the sum unchanged.

\begin{lemma}\label{lem:countnetwork}
Let $(I,\varepsilon)$ realize $W$, let $e:\kappa\to P$ be a map from a finite set $\kappa$, and for each $c\in\kappa$ let $\tau_c\subseteq X\times\{0,1\}^I$ be a relation such that whether $(x,z)\in\tau_c$ depends only on $x$ and on the $z_i$ with $e(c)\in\varepsilon(i)$. Then $x\mapsto\#\{z\in\{0,1\}^I:(x_{e(c)},z)\in\tau_c\text{ for all }c\}$ is a network of height $0$ on $W$.
\end{lemma}
\begin{proof}
Put
\[
    t_p(y,z)=\prod_{c:e(c)=p}\mathbf 1[(y,z)\in\tau_c],
\]
with empty product $1$. Then $t_p$ involves only the edges at $p$, and $\prod_pt_p(x_p,z)=\mathbf 1[(x_{e(c)},z)\in\tau_c\ \forall c\in\kappa]$.
\end{proof}

\begin{lemma}\label{lem:removewires}
Every network of height $b$ on $W+W'$ is the sum of at most $2^{\#W'}$ networks of height $b$ on $W$.
\end{lemma}
\begin{proof}
Write $I\sqcup J$ for the edge set, with $J$ realizing $W'$. For each $\rho\in\{0,1\}^J$ put
\[
 T_\rho(x)=\sum_{z\in\{0,1\}^I}\prod_p t_p(x_p,(z,\rho)).
\]
Each $T_\rho$ is a network of height $b$ on $W$, and $T=\sum_{\rho\in\{0,1\}^J}T_\rho$ has $2^{\#J}=2^{\#W'}$ terms.
\end{proof}

\begin{lemma}\label{lem:netbound}
A network $T$ of height $0$ on $W$ satisfies $|T(x)|\le2^{\#W}$.
\end{lemma}
\begin{proof}
$T(x)$ is a sum of $2^{\#I}=2^{\#W}$ products of vertex weights, each in $\{0,1\}$.
\end{proof}

On the vertices $\{0,1,2,3\}$ let $\mathrm{cyc}(u,v)$ be the multigraph with $u$ copies of each of $\{0,1\}$ and $\{2,3\}$ and $v$ copies of each of $\{1,2\}$ and $\{0,3\}$. Let $\Theta_k$ be the set of networks of height $0$ on $\mathrm{cyc}(u,v)$ with $X=[2^k]$, for some $u,v\ge0$ with $u+v=k$.

\begin{lemma}\label{lem:squarecycle}
Let $R\ge1$ be an integer and let $F:[N]^4\to\Z$ be a square with bond sizes satisfying $a_{01},a_{23}\le R2^u$, $a_{12},a_{30}\le R2^v$ and $a_{02},a_{13}\le R$. Then $F$ is a sum of at most $R^6$ networks of height zero on $\mathrm{cyc}(u,v)$.
\end{lemma}
\begin{proof}
Choose injections $e_{01}:[a_{01}]\to[R]\times\{0,1\}^u$, $e_{23}:[a_{23}]\to[R]\times\{0,1\}^u$, $e_{12}:[a_{12}]\to[R]\times\{0,1\}^v$, $e_{30}:[a_{30}]\to[R]\times\{0,1\}^v$, $e_{02}:[a_{02}]\to[R]$, $e_{13}:[a_{13}]\to[R]$. Realize $\mathrm{cyc}(u,v)$ by edges $I=I_{01}\sqcup I_{23}\sqcup I_{12}\sqcup I_{30}$, where $I_{ab}$ consists of the copies of $\{a,b\}$ in a fixed order shared by both endpoints.

For $\rho=(\rho_{01},\rho_{12},\rho_{23},\rho_{30},\rho_{02},\rho_{13})\in[R]^6$ and $z\in\{0,1\}^I$ put $w_{ab}=(\rho_{ab},z|_{I_{ab}})$ for the four sides. Define the conditions
\begin{align*}
\tau_0&:\ \exists\,l,i,p:\ e_{30}(l)=w_{30},\ e_{01}(i)=w_{01},\ e_{02}(p)=\rho_{02},\ (x_0,l,i,p)\in A,\\
\tau_1&:\ \exists\,i,j,r:\ e_{01}(i)=w_{01},\ e_{12}(j)=w_{12},\ e_{13}(r)=\rho_{13},\ (x_1,i,j,r)\in B,\\
\tau_2&:\ \exists\,j,k,p:\ e_{12}(j)=w_{12},\ e_{23}(k)=w_{23},\ e_{02}(p)=\rho_{02},\ (x_2,j,k,p)\in C,\\
\tau_3&:\ \exists\,k,l,r:\ e_{23}(k)=w_{23},\ e_{30}(l)=w_{30},\ e_{13}(r)=\rho_{13},\ (x_3,k,l,r)\in D.
\end{align*}
Condition $\tau_a$ involves only $x_a$ and the edges of the two sides at $a$, so by Lemma~\ref{lem:countnetwork} $F_\rho(x)=\#\{z:\tau_0,\ldots,\tau_3\text{ hold}\}$ is a network of height $0$ on $\mathrm{cyc}(u,v)$. We claim $F=\sum_{\rho\in[R]^6}F_\rho$. Map a tuple $(i,j,k,l,p,r)$ counted by $F(x)$ to the pair $(\rho,z)$ determined by $(\rho_{01},z|_{I_{01}})=e_{01}(i)$, $(\rho_{12},z|_{I_{12}})=e_{12}(j)$, $(\rho_{23},z|_{I_{23}})=e_{23}(k)$, $(\rho_{30},z|_{I_{30}})=e_{30}(l)$, $\rho_{02}=e_{02}(p)$, $\rho_{13}=e_{13}(r)$.

Then $\tau_0,\ldots,\tau_3$ hold, and the map is injective since each $e_{ab}$ is. It is onto $\{(\rho,z):\tau_0,\ldots,\tau_3\text{ hold}\}$: the $i$ given by $\tau_0$ and by $\tau_1$ both satisfy $e_{01}(i)=w_{01}$, hence coincide; likewise for $j,k,l,p,r$, and the common values form a preimage.
\end{proof}

\begin{lemma}\label{lem:thincycle}
If $F$ is $\delta$-thin on $[2^k]^4$ and $r\in\Z_{\ge0}$ satisfies $\delta k\le r$, then $F\in\Sigma_{2^{6(r+1)}}(\Theta_k)$.
\end{lemma}
\begin{proof}
Let $\theta$ be as in Definition~\ref{def:square}, $u=\lfloor\theta k\rfloor$ and $v=k-u\ge0$. Then $(\theta+\delta)k<u+1+r$, $(1-\theta+\delta)k\le v+r$ and $\delta k\le r$, so $a_{01},a_{23}\le2^{r+1}2^u$, $a_{12},a_{30}\le2^{r+1}2^v$ and $a_{02},a_{13}\le2^{r+1}$. Apply Lemma~\ref{lem:squarecycle} with $R=2^{r+1}$.
\end{proof}

\begin{lemma}[uncrossing]\label{lem:uncross}
Let $q\ge1$ and suppose crossings have subexponential thin rank modulo $q$. For every $t\ge0$ and all sufficiently large $k$ there are $s\ge1$ with $s^{t+1}\le2^k$, an element $R\in\Sigma_s(\Theta_k)$ and $Z:[2^k]^4\to\Z$ with $\chi_{2^k}=R+qZ$.
\end{lemma}
\begin{proof}
Take $\delta=1/(14(t+1))$ and $k$ so large that Definition~\ref{def:crossingbuilt} applies and $k\ge2(q+13)(t+1)$. Put $r=\lfloor k/(14(t+1))\rfloor+1$. Then $\delta k\le r$, and $7r(t+1)\le k/2+7(t+1)$ together with $(q+13)(t+1)\le k/2$ gives $(7r+q+6)(t+1)\le k$. Let $\mathcal F$ be as in Definition~\ref{def:crossingbuilt}; then $\#\mathcal F\le2^{\delta k}\le2^r$.

Choose integers $c_F\in[0,q)$ with $\chi_{2^k}\equiv\sum_Fc_FF\pmod q$ pointwise, and put $R=\sum_Fc_FF$ and $Z=(\chi_{2^k}-R)/q$, an integer-valued function. By Lemmas~\ref{lem:thincycle} and \ref{lem:fewterms}(a),(c), $c_FF\in\Sigma_{q2^{6r+6}}(\Theta_k)$, so $R\in\Sigma_{2^r\cdot q\cdot2^{6r+6}}(\Theta_k)\subseteq\Sigma_s(\Theta_k)$ with $s=2^{7r+q+6}$, using $q<2^q$. Finally $s^{t+1}=2^{(7r+q+6)(t+1)}\le2^k$.
\end{proof}

\subsection{Substituting a crossing}

\sectionopening{In this subsection, we show how to apply the congruence of Lemma~\ref{lem:uncross} to two crossing families of $k$ edges each.}

From now on the vertex set is $[p]$ with its order. For an injection $e:\{0,1,2,3\}\to[p]$ and a multigraph $W'$ on $\{0,1,2,3\}$ write $e(W')$ for the image multigraph.

\begin{lemma}\label{lem:substitute}
Let $e:\{0,1,2,3\}\to[p]$ be injective and let $T:X^{[p]}\to\Z$ be a network of height $b$ on $W+k\{e_0,e_2\}+k\{e_1,e_3\}$, where $k\{\alpha,\beta\}$ denotes $k$ copies of $\{\alpha,\beta\}$. There is a homomorphism $\Lambda$ from the group of functions $[2^k]^4\to\Z$ to the group of functions $X^{[p]}\to\Z$ with $\Lambda(\chi_{2^k})=T$, such that $\Lambda(F)$ is a network of height $b+k$ on $W+e(W')$ whenever $F$ is a network of height $0$ on a multigraph $W'$ on $\{0,1,2,3\}$.
\end{lemma}
\begin{proof}
Realize the multigraph of $T$ by $I\sqcup J_1\sqcup J_2$, where $I$ realizes $W$ and $J_1,J_2$ consist of the $k$ copies of $\{e_0,e_2\}$ and of $\{e_1,e_3\}$. Fix bijections $J_1\cong[k]\cong J_2$ and $g:[2^k]\to\{0,1\}^k$. For $a\in[p]$, $y\in X$, $z\in\{0,1\}^I$ and $c\in[2^k]$ put $\tau_a(y,z,c)=t_a(y,(z,g(c),g(c)))$, the vertex weight of $T$ with the coordinates in both families $J_1,J_2$ set to $g(c)$.

Since $e_0,e_2$ meet only $J_1$ among the two families, $e_1,e_3$ only $J_2$, and other vertices neither, the vertex weight $t_{e_0}(y,(z,g(u),g(v)))$ equals $\tau_{e_0}(y,z,u)$, and similarly $t_{e_1}=\tau_{e_1}(\cdot,\cdot,v)$, $t_{e_2}=\tau_{e_2}(\cdot,\cdot,u)$, $t_{e_3}=\tau_{e_3}(\cdot,\cdot,v)$, while $t_a=\tau_a(\cdot,\cdot,0)$ for $a\notin e(\{0,1,2,3\})$. Define
\[
\Lambda(F)(x)=\sum_{z\in\{0,1\}^I}\sum_{\xi\in[2^k]^4}F(\xi)\prod_{i=0}^3\tau_{e_i}(x_{e_i},z,\xi_i)\prod_{a\notin\operatorname{im}e}\tau_a(x_a,z,0).
\]
$\Lambda$ is additive, and $\chi_{2^k}(\xi)=1$ exactly for $\xi=(u,v,u,v)$, so
\[
\Lambda(\chi_{2^k})(x)=\sum_z\sum_{u,v}\prod_at_a(x_a,(z,g(u),g(v)))=T(x).
\]

Let $F$ be a network of height $0$ on $W'$, realized by edges $J'$ with vertex weights $A_i:[2^k]\times\{0,1\}^{J'}\to\{0,1\}$. Realize $W+e(W')$ by $I\sqcup J'$, an edge $j\in J'$ joining the images under $e$ of its ends. Define vertex weights $t'_{e_i}(y,(z,w))=\sum_{c\in[2^k]}A_i(c,w)\tau_{e_i}(y,z,c)$ and $t'_a(y,(z,w))=\tau_a(y,z,0)$ for $a\notin\operatorname{im}e$.

Then $t'_{e_i}\le2^{k+b}$, $t'_a\le2^b$, and every $t'_a$ ($a\in[p]$) depends only on the edges of $W+e(W')$ at $a$ (for $a=e_i$: the edges of $I$ at $e_i$ and of $J'$ at $i$). Expanding the sums over $c$,
\[
\sum_{z,w}\prod_at'_a=\sum_z\sum_\xi\Bigl(\sum_w\prod_iA_i(\xi_i,w)\Bigr)\prod_i\tau_{e_i}(x_{e_i},z,\xi_i)\prod_{a\notin\operatorname{im}e}\tau_a(x_a,z,0)=\Lambda(F)(x).\qedhere
\]
\end{proof}

\subsection{A potential and the planarization of crossings}

\sectionopening{In this subsection, we use the decrease of $\ell(W)$ to bound the number of substitutions in Proposition~\ref{prop:allmoves}.}

For a multigraph $W$ on $[p]$ say that $W$ has \emph{degree at most $d$} if every vertex lies in at most $d$ edges (counted with multiplicity), and that $W$ is \emph{flat} if there are no $\alpha<\beta<\gamma<\epsilon$ in $[p]$ with $\{\alpha,\gamma\}\in W$ and $\{\beta,\epsilon\}\in W$. Put $\ell\{a,b\}=ab+p|a-b|$ and $\ell(W)=\sum_{w\in W}\ell(w)$ (with multiplicity).

\begin{lemma}\label{lem:potential}
For $a<b<c<d$ in $[p]$,
\[
\ell\{a,b\}+\ell\{c,d\}<\ell\{a,c\}+\ell\{b,d\},\qquad\ell\{b,c\}+\ell\{a,d\}<\ell\{a,c\}+\ell\{b,d\}.
\]
\end{lemma}
\begin{proof}
Right side minus left side is, respectively (the terms with $p$ contributing $2p(c-b)$ and $0$),
\[
 (c-b)(a-d)+2p(c-b)=(c-b)(2p+a-d)>0,\qquad
 (b-a)(d-c)>0,
\]
since $a<b<c<d<p$.
\end{proof}

\begin{proposition}\label{prop:allmoves}
Let $q\ge1$, let $M$ be an abelian group with $qM=0$, let $\phi$ be a homomorphism from the functions $X^{[p]}\to\Z$ to $M$ and $S\subseteq M$. Let $k,s,s_0,d,B\ge0$ with $s\ge1$, and suppose:
\begin{enumerate}[label=(\roman*)]
\item $\chi_{2^k}=R+qZ$ with $R\in\Sigma_s(\Theta_k)$ and $Z$ integer valued;
\item $\phi(N)\in\Sigma_{s_0}(S)$ for every network $N$ of height $B$ on a flat multigraph of degree at most $d$.
\end{enumerate}
Let $t\ge0$ and let $T$ be a network of height $b$ on a multigraph $W$ of degree at most $d$ with $\ell(W)<tk$ and $b+tk\le B$. Then $\phi(T)\in\Sigma_{s^t2^{p^2k}s_0}(S)$.
\end{proposition}
\begin{proof}
Induction on $t$, for all $b,W,T$ at once; $t=0$ is vacuous as $\ell(W)\ge0$. Step $t\to t+1$: assume $\ell(W)<(t+1)k$ and $b+(t+1)k\le B$. Split $W=W_{\ge k}+W_{<k}$, where $W_{\ge k}$ (resp.\ $W_{<k}$) consists of all copies of the unordered pairs of multiplicity $\ge k$ (resp.\ $<k$).

Suppose $W_{\ge k}$ is flat. There are at most $p^2$ pairs, so $\#W_{<k}\le p^2k$, and by Lemma~\ref{lem:removewires} $T$ is a sum of at most $2^{p^2k}$ networks of height $b$ on $W_{\ge k}$, of degree $\le d$, with vertex weights $\le2^b\le2^B$. Thus (ii) and Lemma~\ref{lem:fewterms}(b) give
\[
    \phi(T)\in\Sigma_{2^{p^2k}s_0}(S)\subseteq\Sigma_{s^{t+1}2^{p^2k}s_0}(S).
\]

Otherwise there are $a<b'<c<d'$ with $\{a,c\}$ and $\{b',d'\}$ each occurring at least $k$ times in $W$. Write $W=W'+k\{a,c\}+k\{b',d'\}$ and apply Lemma~\ref{lem:substitute} with $e=(a,b',c,d')$. Since $\Lambda$ is additive and $\Lambda(\chi_{2^k})=T$, (i) gives
\[
    \phi(T)=\phi\Lambda(R)+q\,\phi\Lambda(Z)=\phi\Lambda(R),
\]
as $qM=0$. Let $F\in\Theta_k$, a network of height $0$ on $\mathrm{cyc}(u,v)$ with $u+v=k$. Then $\Lambda(F)$ is a network of height $b+k$ on
\[
W''=W'+u\{a,b'\}+u\{c,d'\}+v\{b',c\}+v\{a,d'\}.
\]
At each of $a,b',c,d'$, $k$ edges are removed and $u+v=k$ added, and other vertices are unaffected; so $W''$ has degree at most $d$. By Lemma~\ref{lem:potential} and integrality, $\ell\{a,b'\}+\ell\{c,d'\}\le\ell\{a,c\}+\ell\{b',d'\}-1$ and $\ell\{b',c\}+\ell\{a,d'\}\le\ell\{a,c\}+\ell\{b',d'\}-1$; multiplying by $u$ and $v$ and adding,
\[
\ell(W'')\le\ell(W)-u-v=\ell(W)-k<tk,
\]
and $(b+k)+tk\le B$. By the induction hypothesis $\phi\Lambda(F)\in\Sigma_{s^t2^{p^2k}s_0}(S)$. By (i) and Lemma~\ref{lem:fewterms}(b) applied to $\phi\circ\Lambda$,
\[
    \phi(T)=\phi\Lambda(R)\in\Sigma_{s^{t+1}2^{p^2k}s_0}(S).\qedhere
\]
\end{proof}

\subsection{Patches, constraint networks and plane trees}

\sectionopening{In this subsection, we represent a patch on $[2^n]$ by a network of degree at most $10n$ and introduce the constraints used in Proposition~\ref{prop:constrainttree}.}

\paragraph{Sequences.} For a set $\beta$ let $\beta^*$ be the set of finite sequences in $\beta$, and $|u|$ the length of $u\in\beta^*$; $\beta^\ell$ is the set of sequences of length $\ell$. For sequences $u,v$ and elements $a,b$ we write $(u;a;b;v)$ for the concatenation of $u$, the sequence $(a,b)$ and $v$; similarly $(u;c;v)$, $(u;w;v)$ with $w$ a sequence.

Terms of a sequence are indexed from $0$. For $m,\ell\in\mathbb N$ we write $[m]^\ell\subseteq\mathbb N^*$ for the sequences of length $\ell$ all of whose terms are $<m$. For $y\in\mathbb N^*$ and $a\in\mathbb N$ put $\hat y(a)=y_a$ if $a<|y|$ and $\hat y(a)=0$ otherwise; for $p\in\mathbb N$ we use the same symbol for the restriction $\hat y\in\mathbb N^{[p]}$.

For a map $x:\mathbb N\to\beta$ and $v\in\mathbb N^*$ let $x\circ v=(x(v_0),\dots,x(v_{|v|-1}))\in\beta^*$. For a statement $P$, $[P]\in\{0,1\}$ is its indicator.

\begin{definition}[plane networks]\label{def:plane}
Let $m\in\mathbb N$. The sets $\mathrm{Plane}_m(k,\ell)$ ($k,\ell\in\mathbb N$) of functions $\mathbb N^*\to\mathbb N$ are defined inductively as the smallest family with the following three closure properties.
\begin{enumerate}[label=(\roman*)]
\item (cap) If $k\ge0$ and $F((a))\le1$ for all $a<m$, then $F\in\mathrm{Plane}_m(k+1,1)$.
\item (merge) If $i,j,k\ge0$, $G\in\mathrm{Plane}_m(k,i+j+1)$, $t\subseteq\mathbb N^3$, and
\[F(u;a;b;v)=\sum_{c<m}[(a,b,c)\in t]\,G(u;c;v)\qquad(u\in[m]^i,\ v\in[m]^j,\ a,b<m),\]
then $F\in\mathrm{Plane}_m(k+1,i+j+2)$.
\item (split) If $i,j,k\ge0$, $G\in\mathrm{Plane}_m(k,i+j+2)$, $t\subseteq\mathbb N^3$, and
\[F(u;a;v)=\sum_{b<m}\sum_{c<m}[(a,b,c)\in t]\,G(u;b;c;v)\qquad(u\in[m]^i,\ v\in[m]^j,\ a<m),\]
then $F\in\mathrm{Plane}_m(k+1,i+j+1)$.
\end{enumerate}
Thus $F\in\mathrm{Plane}_m(k,\ell)$ iff this follows by finitely many applications of (i)--(iii); we argue by induction on their number. The conditions constrain $F$ only on $[m]^\ell$. Proposition~\ref{prop:treesclaim} uses only (cap) and (merge); the construction with an auxiliary entry in Lemma~\ref{hd-hyp:plane} uses all three rules.
\end{definition}

\begin{lemma}\label{lem:planemono}
If $F\in\mathrm{Plane}_m(k,\ell)$ and $k\le k'$, then $F\in\mathrm{Plane}_m(k',\ell)$.
\end{lemma}
\begin{proof}
Induction on the construction of $F$, for all $k'$ at once. If $F$ arises by (cap) with index $k+1\le k'$, then $k'=k''+1$ and (cap) gives $F\in\mathrm{Plane}_m(k''+1,1)$. If $F$ arises by (merge) or (split) from $G\in\mathrm{Plane}_m(k,\cdot)$ with $k+1\le k'$, write $k'=k''+1$ with $k\le k''$; by induction $G\in\mathrm{Plane}_m(k'',\cdot)$, and the same rule with the same $t$ gives $F\in\mathrm{Plane}_m(k''+1,\ell)$.
\end{proof}

\begin{definition}[patches]\label{def:patch}
Let $m,Q,\ell\in\mathbb N$ and $F:\mathbb N^*\to\mathbb N$. Then $F$ is a \emph{patch with parameters $(m,Q,\ell)$} if there are $q\in\mathbb N$, a map $\mathrm{nb}$ from $V=[\ell]\sqcup[q]$ to the subsets of $V$, and relations $\mathrm{ok}_{v,w}\subseteq\mathbb N\times\mathbb N$ ($v,w\in V$), such that $\ell+q\le Q$, $\#\mathrm{nb}(v)\le4$ for all $v$, $w\in\mathrm{nb}(v)$ implies $v\in\mathrm{nb}(w)$, and for every $y\in[m]^\ell$
\[
F(y)=\#\bigl\{\zeta:[q]\to[m]\ :\ (\alpha_{y,\zeta}(v),\alpha_{y,\zeta}(w))\in\mathrm{ok}_{v,w}\text{ for all }v\in V,\ w\in\mathrm{nb}(v)\bigr\},
\]
where $\alpha_{y,\zeta}(i)=\hat y(i)$ for $i$ in the first summand $[\ell]$ (the \emph{legs}) and $\alpha_{y,\zeta}(j)=\zeta(j)$ for $j$ in the second summand $[q]$ (the \emph{inner sites}).
\end{definition}

\begin{lemma}\label{lem:degcard}
If $W$ is a multigraph on $[p]$ of degree at most $d$, then $\#W\le pd$.
\end{lemma}
\begin{proof}
Realize $W$ by $(I,\varepsilon)$. As $\varepsilon(i)\ne\emptyset$ for all $i$, $I=\bigcup_{a\in[p]}\{i:a\in\varepsilon(i)\}$, so $\#W=\#I\le\sum_a\#\{i:a\in\varepsilon(i)\}\le pd$.
\end{proof}

\begin{lemma}\label{lem:patchnetwork}
Let $n,Q,\ell,p\in\mathbb N$ with $Q\le p$, and let $F$ be a patch with parameters $(2^n,Q,\ell)$. There are a multigraph $W$ on $[p]$ of degree at most $10n$ and a network $T:\mathbb N^{[p]}\to\mathbb Z$ of height $0$ on $W$ (with $X=\mathbb N$) such that $T(\hat y)=F(y)$ for all $y\in[2^n]^\ell$. (As in the definition of degree, a loop $\{a,a\}$ counts once at $a$.)
\end{lemma}
\begin{proof}
Let $q,\mathrm{nb},\mathrm{ok}$ be as in Definition~\ref{def:patch}. Since $\ell+q\le Q\le p$, the map $e:V\to[p]$ with $e(i)=i$ for legs $i\in[\ell]$ and $e(j)=\ell+j$ for inner sites $j\in[q]$ is injective. Fix a bijection $g:\{0,1\}^n\to[2^n]$. Let
\[J=\{(v,w)\in V\times V:\ w\in\{v\}\cup\mathrm{nb}(v)\},\qquad I=J\times[n],\qquad\varepsilon((v,w),r)=\{e(v),e(w)\},\]
and let $W$ be the multiset $\{\varepsilon(\iota)\}_{\iota\in I}$. For $z\in\{0,1\}^I$ and $(v,w)\in J$ put $\mathrm{val}_z(v,w)=g\bigl((z_{((v,w),r)})_{r<n}\bigr)\in[2^n]$ and $\mathrm{own}_z(v)=\mathrm{val}_z(v,v)$ (note $(v,v)\in J$). For $v\in V$ let $\tau_v\subseteq\mathbb N\times\{0,1\}^I$ consist of the $(x,z)$ with
\begin{enumerate}[label=(\arabic*)]
\item $\mathrm{val}_z(v,w)=\mathrm{own}_z(v)$ for all $w$ with $(v,w)\in J$;
\item if $v$ is a leg, $\mathrm{own}_z(v)=x$;
\item $(\mathrm{own}_z(v),\mathrm{val}_z(w,v))\in\mathrm{ok}_{v,w}$ for all $w\in\mathrm{nb}(v)$ (then $(w,v)\in J$ by symmetry of $\mathrm{nb}$).
\end{enumerate}
Condition $\tau_v$ involves $z$ only through edges $((v,w),r)$ and $((w,v),r)$, all of which contain $e(v)$. By Lemma~\ref{lem:countnetwork} (with $\kappa=V$ and the map $e$),
\[T(x)=\#\{z\in\{0,1\}^I:(x_{e(v)},z)\in\tau_v\text{ for all }v\in V\}\]
is a network of height $0$ on $W$.

\emph{Degree.} Vertices of $[p]$ outside $e(V)$ lie on no edge. Let $a=e(v)$. As $e$ is injective, $a\in\varepsilon((u,w),r)\iff v\in\{u,w\}$. If $u=v$, then $w\in\{v\}\cup\mathrm{nb}(v)$; if $w=v$, then $(u,v)\in J$ gives $u\in\{v\}\cup\mathrm{nb}(v)$ by symmetry of $\mathrm{nb}$. Each case allows $\le5$ choices, so at most $10$ pairs $(u,w)$ and $10n$ edges contain $a$.

\emph{Values.} Fix $y\in[2^n]^\ell$ and put $x=\hat y$; thus $x_{e(i)}=y_i$ for legs $i$. For $\zeta:[q]\to[2^n]$ write $\alpha=\alpha_{y,\zeta}$; it takes values in $[2^n]$ (legs because $y\in[2^n]^\ell$). Let $\Phi(\zeta)=z$ with $(z_{((v,w),r)})_{r<n}=g^{-1}(\alpha(v))$. Then $\mathrm{val}_z(v,w)=\alpha(v)$ for all $(v,w)\in J$ and $\mathrm{own}_z=\alpha$.

If $\zeta$ is counted by $F(y)$, then (1) is trivial, (2) is $\mathrm{own}_z(i)=y_i=x_{e(i)}$, and (3) is $(\alpha(v),\alpha(w))\in\mathrm{ok}_{v,w}$; so $\Phi(\zeta)$ is counted by $T(x)$. $\Phi$ is injective, as $\zeta(j)=\mathrm{own}_{\Phi(\zeta)}(j)$ for inner sites $j$. Surjectivity onto the set counted by $T(x)$: given $z$ there, put $\zeta(j)=\mathrm{own}_z(j)$.

Then $\alpha_{y,\zeta}=\mathrm{own}_z$, on inner sites by definition and on legs by (2). For $v\in V$ and $w\in\mathrm{nb}(v)$, (3) at $v$ gives
\[
    (\mathrm{own}_z(v),\mathrm{val}_z(w,v))\in\mathrm{ok}_{v,w},
\]
and (1) at $w$ (applicable as $(w,v)\in J$) gives $\mathrm{val}_z(w,v)=\mathrm{own}_z(w)$; so $\zeta$ is counted by $F(y)$. Finally $\Phi(\zeta)=z$: by (1) at $v$,
\[
    g((z_{((v,w),r)})_r)=\mathrm{val}_z(v,w)=\mathrm{own}_z(v)=\alpha(v).
\]
Hence $T(\hat y)=F(y)$.
\end{proof}

\begin{definition}[constraint networks]\label{def:constraintnetwork}
Let $W$ be a multigraph on $[p]$, $X$ a set and $m,b\in\mathbb N$. A function $T:X^{[p]}\to\mathbb Z$ is a \emph{constraint network of width $m$ and height $b$ on $W$} if there are functions $f_a:X\times[m]\to\mathbb N$ ($a\in[p]$) with $f_a\le2^b$ and relations $\mathrm{rel}_{a,c}\subseteq[m]\times[m]$ ($a,c\in[p]$) with $\mathrm{rel}_{a,c}=[m]\times[m]$ whenever $\{a,c\}\notin W$, such that for all $x\in X^{[p]}$
\[
T(x)=\sum_{y\in[m]^{[p]}}\bigl[(y_a,y_c)\in\mathrm{rel}_{a,c}\text{ for all }a<c\bigr]\prod_{a\in[p]}f_a(x_a,y_a).
\]
\end{definition}

\begin{lemma}\label{lem:constraintnetwork}
If $T$ is a network of height $b$ on a multigraph $W$ on $[p]$ of degree at most $d$, then $T$ is a constraint network of width $2^d$ and height $b$ on $W$.
\end{lemma}
\begin{proof}
Let $(I,\varepsilon)$ and vertex weights $t_a$ realize $T$. For $a\in[p]$ let $I_a=\{i:a\in\varepsilon(i)\}$; then $\#I_a\le d$, so there is an injection $\mathrm{emb}_a:\{0,1\}^{I_a}\to[2^d]$. Put $\mathrm{enc}_a(z)=\mathrm{emb}_a(z|_{I_a})$ for $z\in\{0,1\}^I$; thus $\mathrm{enc}_a(z)=\mathrm{enc}_a(z')\iff z|_{I_a}=z'|_{I_a}$. Define $f_a(x,y)=t_a(x,z)$ if $y=\mathrm{enc}_a(z)$ for some $z$ (well defined, as $t_a(x,z)$ depends only on $z|_{I_a}$) and $f_a(x,y)=0$ otherwise; so $f_a\le2^b$.

Put
\[
\mathrm{rel}_{a,c}=\bigl\{(y,y')\in[2^d]^2:\ z_i=z'_i\text{ whenever }\mathrm{enc}_a(z)=y,\ \mathrm{enc}_c(z')=y',\ \varepsilon(i)=\{a,c\}\bigr\}.
\] If $\{a,c\}\notin W$ there is no such edge and $\mathrm{rel}_{a,c}=[2^d]\times[2^d]$.

Let $E(z)=(\mathrm{enc}_a(z))_{a\in[p]}$. $E$ is injective: each edge $i$ has an end $a_i\in\varepsilon(i)$, and $\mathrm{enc}_{a_i}(z)$ determines $z_i$. For $y=E(z)$ the relation condition holds (if $a<c$, $\mathrm{enc}_a(z^a)=\mathrm{enc}_a(z)$, $\mathrm{enc}_c(z^c)=\mathrm{enc}_c(z)$ and $\varepsilon(i)=\{a,c\}$, then $z^a_i=z_i=z^c_i$), and $\prod_af_a(x_a,y_a)=\prod_at_a(x_a,z)$.

Let $y\notin E(\{0,1\}^I)$ and suppose its term is nonzero. Then the relation condition holds and, for each $a$, $y_a=\mathrm{enc}_a(z^a)$ for some $z^a$. Define $z_i=z^{a_i}_i$. For $i\in I_a$, $\varepsilon(i)=\{a,a_i\}$ and $z^{a_i}_i=z^a_i$: trivially if $a_i=a$, and by the relation condition for the pair $\{a_i,a\}$ (in increasing order) otherwise.

Hence $\mathrm{enc}_a(z)=\mathrm{enc}_a(z^a)=y_a$ for all $a$, i.e.\ $y=E(z)$, a contradiction. Therefore the sum in Definition~\ref{def:constraintnetwork} equals $\sum_z\prod_at_a(x_a,z)=T(x)$.
\end{proof}

\begin{definition}[expanded functions]\label{def:expanded}
Let $m_0,m,\ell,k,s,b\in\mathbb N$ and $T:\mathbb N^{[p]}\to\mathbb Z$. Then $T$ is \emph{expanded with parameters $(m_0,m,\ell,k,s,b)$} if there are a finite set $\iota$ with $\#\iota=s$, numbers $\nu_i\le b$ and $N_i\in\mathrm{Plane}_m(k,\ell)$ ($i\in\iota$) with $T(\hat y)=\sum_{i\in\iota}2^{\nu_i}N_i(y)$ for all $y\in[m_0]^\ell$.
\end{definition}

\subsection{Weighted plane trees and their digits}

\sectionopening{In this subsection, we expand the weights of a plane tree in base $2$ to obtain the $(B+1)^\ell$ terms of Lemma~\ref{lem:treedigits}.}

Throughout this subsection $\beta$ is a finite set.

\begin{definition}[trees]\label{def:tree}
Let $B\in\mathbb N$. The sets $\mathrm{Tree}_\beta(B,\ell)$ of functions $\beta^*\to\mathbb N$ are the smallest family such that: (cap) if $F((a))\le2^B$ for all $a\in\beta$ then $F\in\mathrm{Tree}_\beta(B,1)$; (merge) if $i,j\ge0$, $G\in\mathrm{Tree}_\beta(B,i+j+1)$, $t:\beta^3\to\mathbb N$ with $t\le2^B$, and $F(u;a;b;v)=\sum_{c\in\beta}t(a,b,c)\,G(u;c;v)$ for all $u\in\beta^i$, $v\in\beta^j$, $a,b\in\beta$, then $F\in\mathrm{Tree}_\beta(B,i+j+2)$.
\end{definition}

\begin{lemma}\label{lem:digits}
For $a\le2^B$, writing $a_r\in\{0,1\}$ for the binary digits of $a$, $\sum_{r=0}^{B}2^ra_r=a$.
\end{lemma}
\begin{proof}
By induction on $N$, $\sum_{r<N}2^ra_r=a\bmod 2^N$ (the step uses $a\bmod2^{N+1}=a\bmod2^N+2^Na_N$). Take $N=B+1$ and use $a\le2^B<2^{B+1}$.
\end{proof}

\begin{lemma}\label{lem:treedigits}
Let $F\in\mathrm{Tree}_\beta(B,\ell)$, $m\in\mathbb N$ and $\mathrm{dec}:\mathbb N\to\beta$ with $\sum_{c<m}g(\mathrm{dec}(c))=\sum_{c\in\beta}g(c)$ for all $g:\beta\to\mathbb N$. There are a finite set $\iota$ with $\#\iota=(B+1)^\ell$, numbers $\nu_i\le B\ell$ and $N_i\in\mathrm{Plane}_m(\ell,\ell)$ with $F(\mathrm{dec}\circ y)=\sum_i2^{\nu_i}N_i(y)$ for all $y\in\mathbb N^\ell$.
\end{lemma}
\begin{proof}
Induction on the construction of $F$. (Cap, $\ell=1$.) Take $\iota=\{0,\ldots,B\}$, $\nu_r=r$ and $N_r(y)$ equal to the $r$-th binary digit of $F(\mathrm{dec}\circ y)$. Since $N_r((a))\le1$, the cap rule gives $N_r\in\mathrm{Plane}_m(1,1)$. Lemma~\ref{lem:digits} recovers $F(\mathrm{dec}\circ y)=\sum_r2^rN_r(y)$ for $|y|=1$, as $F((\mathrm{dec}(a)))\le2^B$.

(Merge, $\ell=i+j+2$.) Let $(\iota,\nu,N)$ be given by induction for $G\in\mathrm{Tree}_\beta(B,i+j+1)$. For $(\kappa,d)\in\iota\times\{0,\dots,B\}$ and $y\in\mathbb N^*$ with $|y|\ge i+2$, written $y=(u;a;b;v)$ with $|u|=i$, put
\[N'_{\kappa,d}(y)=\sum_{c<m}\bigl[\text{the $d$-th digit of }t(\mathrm{dec}(a),\mathrm{dec}(b),\mathrm{dec}(c))\text{ is }1\bigr]\,N_\kappa(u;c;v),\]
and $N'_{\kappa,d}(y)=0$ if $|y|<i+2$. By (merge), with $t'=\{(a,b,c):\text{that digit is }1\}$, $N'_{\kappa,d}\in\mathrm{Plane}_m(i+j+2,i+j+2)$. Put $\nu'_{\kappa,d}=\nu_\kappa+d\le B(i+j+1)+B=B\ell$; the index set has $(B+1)^{i+j+1}(B+1)=(B+1)^\ell$ elements. For $y=(u;a;b;v)\in\mathbb N^\ell$ with $|u|=i$, $|v|=j$, using the hypothesis on $\mathrm{dec}$, Lemma~\ref{lem:digits} for $t\le2^B$ and the induction hypothesis for $(u;c;v)\in\mathbb N^{i+j+1}$,
\begin{align*}
F(\mathrm{dec}\circ y)&=\sum_{c\in\beta}t(\mathrm{dec}(a),\mathrm{dec}(b),c)\,G(\mathrm{dec}\circ u;c;\mathrm{dec}\circ v)\\
&=\sum_{c<m}t(\mathrm{dec}(a),\mathrm{dec}(b),\mathrm{dec}(c))\,G(\mathrm{dec}\circ(u;c;v))\\
&=\sum_{c<m}\sum_{d\le B}2^d\,[\text{digit}_d=1]\sum_{\kappa}2^{\nu_\kappa}N_\kappa(u;c;v)=\sum_{\kappa,d}2^{\nu_\kappa+d}N'_{\kappa,d}(y).\qedhere
\end{align*}
\end{proof}

\begin{definition}[branches and boughs]\label{def:branch}
Let $B,\ell\in\mathbb N$. A function $G:\beta^*\times\beta\to\mathbb N$ is a \emph{branch}, $G\in\mathrm{Branch}_\beta(B,\ell)$, if for all $i,j\in\mathbb N$ and $H\in\mathrm{Tree}_\beta(B,i+j+1)$ there is $F\in\mathrm{Tree}_\beta(B,i+j+\ell)$ with
\[F(u;w;v)=\sum_{c\in\beta}G(w,c)\,H(u;c;v)\qquad(u\in\beta^i,\ w\in\beta^\ell,\ v\in\beta^j).\]
Let $b\in\mathbb N$ and $v\in\mathbb N^*$. A function $G:\beta^{\mathbb N}\times\beta\to\mathbb N$ (of $x:\mathbb N\to\beta$ and $s\in\beta$) is a \emph{bough}, $G\in\mathrm{Bough}_\beta(B,b,v)$, if either (i) $v$ is empty and there is $g:\beta\to\mathbb N$ with $g\le2^b$ and $G(x,s)=g(s)$ for all $x,s$; or (ii) there are $M:\beta\times\beta\to\mathbb N$ with $M\le2^b$ and $G_0\in\mathrm{Branch}_\beta(B,|v|)$ with $G(x,s)=\sum_{c\in\beta}M(s,c)\,G_0(x\circ v,c)$ for all $x,s$.
\end{definition}

\begin{lemma}\label{lem:branch}
\begin{enumerate}[label=(\alph*)]
\item (leaf) $G(w,c)=[w=(c)]$ lies in $\mathrm{Branch}_\beta(B,1)$.
\item (node) If $G\in\mathrm{Branch}_\beta(B,\ell)$, $G'\in\mathrm{Branch}_\beta(B,\ell')$ and $t:\beta^3\to\mathbb N$ with $t\le2^B$, then $\mathrm{Branch}_\beta(B,\ell+\ell')$ contains
\[G''(w,c)=\sum_{b\in\beta}\sum_{a\in\beta}t(a,b,c)\,G(w_{<\ell},a)\,G'(w_{\ge\ell},b),\]
where $w_{<\ell}$ and $w_{\ge\ell}$ are the first $\ell$ terms of $w$ and the rest.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $F=H$: for $w=(a)$, $\sum_c[w=(c)]H(u;c;v)=H(u;a;v)$.

(b) Let $H\in\mathrm{Tree}_\beta(B,i+j+1)$. Define $H_1(y)=\sum_ct(a,b,c)H(u;c;v)$ if $y=(u;a;b;v)$ with $|u|=i$, and $H_1(y)=0$ if $|y|<i+2$. By (merge), $H_1\in\mathrm{Tree}_\beta(B,i+(j+1)+1)$. Applying the branch property of $G$ with $(i,j+1)$ gives $H_2\in\mathrm{Tree}_\beta(B,i+j+1+\ell)$ with $H_2(u;w;v')=\sum_aG(w,a)H_1(u;a;v')$ for $|u|=i$, $|w|=\ell$, $|v'|=j+1$.

Since $i+j+1+\ell=(i+\ell)+j+1$, the branch property of $G'$ with $(i+\ell,j)$ gives $F\in\mathrm{Tree}_\beta(B,(i+\ell)+j+\ell')=\mathrm{Tree}_\beta(B,i+j+(\ell+\ell'))$ with $F(u';w';v)=\sum_bG'(w',b)H_2(u';b;v)$ for $|u'|=i+\ell$, $|w'|=\ell'$, $|v|=j$. For $|u|=i$, $|w|=\ell+\ell'$, $|v|=j$, take $u'=(u;w_{<\ell})$ and $w'=w_{\ge\ell}$:
\[F(u;w;v)=\sum_bG'(w_{\ge\ell},b)\sum_aG(w_{<\ell},a)\sum_ct(a,b,c)H(u;c;v)=\sum_cG''(w,c)H(u;c;v).\qedhere\]
\end{proof}

\begin{lemma}\label{lem:bough}
\begin{enumerate}[label=(\alph*)]
\item (node) Let $G\in\mathrm{Bough}_\beta(B,b,v)$, $G'\in\mathrm{Bough}_\beta(B,b',v')$, $t:\beta^3\to\mathbb N$ with $t\le1$, and $n\in\mathbb N$ with $(\#\beta)^2\le2^n$ and $n+b+b'\le B$. Then
\[G''(x,s)=\sum_{(a,a')\in\beta^2}t(a,a',s)\,G(x,a)\,G'(x,a')\]
lies in $\mathrm{Bough}_\beta(B,n+b+b',(v;v'))$.
\item (leaf) Let $\mathrm{enc}:\beta\to\mathbb N$, $\ell,a\in\mathbb N$ and $g:\mathbb N\times\beta\to\mathbb N$ with $g\le2^b$. Then $G(x,s)=g(e,s)$, with $e=\mathrm{enc}(x(a))$ if $a<\ell$ and $e=0$ otherwise, lies in $\mathrm{Bough}_\beta(B,b,v)$, where $v=(a)$ if $a<\ell$ and $v$ is empty otherwise.
\item (cap) Let $G\in\mathrm{Bough}_\beta(B,b,v)$ with $v$ nonempty, and $g:\beta\to\mathbb N$ with $g\le2^{b'}$, where $\#\beta\cdot2^{b'}\cdot2^b\le2^B$. There is $F\in\mathrm{Tree}_\beta(B,|v|)$ with $F(x\circ v)=\sum_{s\in\beta}g(s)G(x,s)$ for all $x$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $g,g':\beta\to\mathbb N$ with $g\le2^b$, $g'\le2^{b'}$ we have $\sum_{a,a'}t(a,a',s)g(a)g'(a')\le(\#\beta)^2\,2^{b+b'}\le2^{n+b+b'}$ $(\ast)$. If both $G,G'$ are of type (i), with $g,g'$, then $G''$ is of type (i) (with $v,v'$ empty) via $s\mapsto\sum t(a,a',s)g(a)g'(a')$, bounded by $(\ast)$. If $G$ is of type (i) with $g$ and $G'$ of type (ii) with $M',G'_0$, then $(v;v')=v'$ and
\[G''(x,s)=\sum_{c}\Bigl(\sum_{a,a'}t(a,a',s)g(a)M'(a',c)\Bigr)G'_0(x\circ v',c),\]
of type (ii) with the bracket $\le2^{n+b+b'}$ by $(\ast)$ applied to $g'=M'(\cdot,c)$. The symmetric case is the same. If both are of type (ii), with $M,G_0$ and $M',G'_0$, put $t''(c,c',s)=\sum_{a,a'}t(a,a',s)M(a,c)M'(a',c')\le2^{n+b+b'}\le2^B$ by $(\ast)$. By Lemma~\ref{lem:branch}(b), $G''_0(w,s)=\sum_{c'}\sum_ct''(c,c',s)G_0(w_{<|v|},c)G'_0(w_{\ge|v|},c')$ lies in $\mathrm{Branch}_\beta(B,|v|+|v'|)$. With $M''(s,c)=[s=c]\le2^{n+b+b'}$ and $x\circ(v;v')=(x\circ v;x\circ v')$,
\begin{align*}
\sum_c M''(s,c)G''_0(x\circ(v;v'),c)
 &=\sum_{a,a'}t(a,a',s)\Bigl(\sum_c M(a,c)G_0(x\circ v,c)\Bigr)\\[-2pt]
 &\hspace{6em}\cdot\Bigl(\sum_{c'}M'(a',c')G'_0(x\circ v',c')\Bigr)\\
 &=G''(x,s).
\end{align*}

(b) If $a<\ell$, take $M(s,c)=g(\mathrm{enc}(c),s)\le2^b$ and the leaf branch of Lemma~\ref{lem:branch}(a): $\sum_cM(s,c)[(x(a))=(c)]=g(\mathrm{enc}(x(a)),s)$. Otherwise $G(x,s)=g(0,s)$ is of type (i).

(c) $G$ is of type (ii), with $M,G_0$. Let $H(y)=\sum_sg(s)M(s,y_0)$ for nonempty $y$ and $H(\emptyset)=0$. Then $H((c))\le\#\beta\cdot2^{b'}2^b\le2^B$, so $H\in\mathrm{Tree}_\beta(B,1)$. The branch property with $i=j=0$ gives $F\in\mathrm{Tree}_\beta(B,|v|)$ with $F(w)=\sum_cG_0(w,c)H((c))$ for $|w|=|v|$; hence
\[
    F(x\circ v)=\sum_cG_0(x\circ v,c)\sum_sg(s)M(s,c)=\sum_sg(s)G(x,s).
\]

\end{proof}

\subsection{Flat constraint networks are expanded}

\sectionopening{In this subsection, we sum over the interior vertices of a flat network and apply Lemma~\ref{lem:treedigits} to the resulting tree.}

\paragraph{Marginals.} For $s\subseteq[p]$, $\Phi:[m]^{[p]}\to\mathbb N$ and $y\in[m]^{[p]}$ put
\[
\mathrm{marg}_s\Phi(y)=\sum_{y'\in[m]^{[p]}:\ y'_a=y_a\ \forall a\notin s}\Phi(y').
\] It depends only on $y|_{[p]\setminus s}$; $\mathrm{marg}_\emptyset\Phi=\Phi$ and $\mathrm{marg}_{[p]}\Phi(y)=\sum_{y'}\Phi(y')$.

\begin{lemma}\label{lem:marginal}
\begin{enumerate}[label=(\alph*)]
\item If $\Phi(y')=c\Psi(y')$ for all $y'$ agreeing with $y$ off $s$, then $\mathrm{marg}_s\Phi(y)=c\,\mathrm{marg}_s\Psi(y)$.
\item If $s\cap s'=\emptyset$, then $\mathrm{marg}_{s\cup s'}\Phi=\mathrm{marg}_s(\mathrm{marg}_{s'}\Phi)$.
\item If $a\notin s$, then $\mathrm{marg}_{s\cup\{a\}}\Phi(y)=\sum_{c\in[m]}\mathrm{marg}_s\Phi(y[a\mapsto c])$, where $y[a\mapsto c]$ is $y$ with its $a$-th value replaced by $c$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is termwise. (b) The pairs $(u,y')$ with $u$ agreeing with $y$ off $s$ and $y'$ agreeing with $u$ off $s'$ correspond bijectively to the $y'$ agreeing with $y$ off $s\cup s'$, via $(u,y')\mapsto y'$ with inverse $y'\mapsto(u,y')$, $u=y'$ on $s$ and $u=y$ off $s$ (for $a\in s$ we have $a\notin s'$, so $y'_a=u_a$ is forced). (c) By (b),
\[
    \mathrm{marg}_{\{a\}\cup s}\Phi=\mathrm{marg}_{\{a\}}(\mathrm{marg}_s\Phi),
\]
and the $y'$ agreeing with $y$ off $\{a\}$ are the $y[a\mapsto c]$, $c\in[m]$, each once.
\end{proof}

\begin{lemma}[apex]\label{lem:apex}
Let $W$ be a flat multigraph on $[p]$ and $i,j\in[p]$ with $i+1<j$. There is $k$ with $i<k<j$ such that whenever $i\le a<k<c\le j$ and $\{a,c\}\in W$, then $a=i$ and $c=j$.
\end{lemma}
\begin{proof}
Let $k$ be the largest element of $K=\{k':i<k'<j,\ k'=i+1\text{ or }\{i,k'\}\in W\}$, which contains $i+1$. Let $i\le a<k<c\le j$ with $\{a,c\}\in W$. If $a=i$ and $c<j$, then $c\in K$ and $c>k$, contradicting maximality; so $c=j$. If $a>i$, then $k>a>i$ gives $k\ne i+1$, so $\{i,k\}\in W$, and $i<a<k<c$ with $\{i,k\},\{a,c\}\in W$ contradicts flatness.
\end{proof}

\paragraph{Arcs.} Fix $p,m,\ell,b,n\in\mathbb N$, $\beta=[m]\times[m]$, a map $\mathrm{enc}:\beta\to\mathbb N$, functions $f_a:\mathbb N\times[m]\to\mathbb N$ ($a\in[p]$) with $f_a\le2^b$, and relations $\mathrm{rel}_{a,c}\subseteq[m]^2$. For $x:\mathbb N\to\beta$ and $a\in[p]$ let $e_x(a)=\mathrm{enc}(x(a))$ if $a<\ell$ and $e_x(a)=0$ otherwise, and for $i\le j$ in $[p]$ and $y\in[m]^{[p]}$
\[\mathrm{arc}^x_{i,j}(y)=\bigl[(y_a,y_c)\in\mathrm{rel}_{a,c}\text{ whenever }i\le a<c\le j\bigr]\prod_{i\le a<j}f_a(e_x(a),y_a).\]
It depends only on $y|_{\{i,\dots,j\}}$. Let $L(i,d)\in\mathbb N^*$ be the increasing sequence of those $a\in\{i,\dots,i+d-1\}$ with $a<\ell$, so that $L(i,d_1+d_2)=(L(i,d_1);L(i+d_1,d_2))$.

\begin{lemma}\label{lem:flatbough}
In this setting let $W$ be a flat multigraph on $[p]$ with $\mathrm{rel}_{a,c}=[m]^2$ whenever $\{a,c\}\notin W$, and suppose $m^4\le2^n$. For every $d\ge1$ and $i,j\in[p]$ with $j=i+d$ there are $b'\in\mathbb N$ and $G\in\mathrm{Bough}_\beta(p(b+n),b',L(i,d))$ with $b'+n=d(b+n)$ and
\[\mathrm{marg}_{(i,j)}\mathrm{arc}^x_{i,j}(y)=G(x,(y_i,y_j))\qquad(x:\mathbb N\to\beta,\ y\in[m]^{[p]}),\]
where $(i,j)=\{a:i<a<j\}$.
\end{lemma}
\begin{proof}
Strong induction on $d$. If $d=1$, take $b'=b$ (so $b'+n=1\cdot(b+n)$) and $G$ from Lemma~\ref{lem:bough}(b) with $a=i$ and $g(e,s)=[(s_1,s_2)\in\mathrm{rel}_{i,j}]f_i(e,s_1)\le2^b$; here $L(i,1)$ is $(i)$ if $i<\ell$ and empty otherwise, as required. Since $(i,j)=\emptyset$, the only pair $i\le a<c\le j$ is $(i,j)$ and the product has the single factor $a=i$,
\[
    \mathrm{marg}_\emptyset\mathrm{arc}^x_{i,j}(y)=[(y_i,y_j)\in\mathrm{rel}_{i,j}]f_i(e_x(i),y_i)=G(x,(y_i,y_j)).
\]

Let $d\ge2$, so $i+1<j$, and let $k$ be given by Lemma~\ref{lem:apex}; put $d_1=k-i$, $d_2=j-k$, so $1\le d_1,d_2<d$. By induction there are $b_1,G_1$ for $(i,k)$ and $b_2,G_2$ for $(k,j)$, with $b_r+n=d_r(b+n)$. Apply Lemma~\ref{lem:bough}(a) with
\[t\bigl((a_1,a_2),(a'_1,a'_2),(s_1,s_2)\bigr)=\bigl[(a'_1,a'_2)=(a_2,s_2),\ a_1=s_1,\ (s_1,s_2)\in\mathrm{rel}_{i,j}\bigr]\le1;\]
here $(\#\beta)^2=m^4\le2^n$ and, since $d=j-i<p$, $n+b_1+b_2=(d_1+d_2)(b+n)-n\le p(b+n)$. This gives $G\in\mathrm{Bough}_\beta(p(b+n),b',L(i,d))$ with $b'=n+b_1+b_2$, so $b'+n=(b_1+n)+(b_2+n)=d(b+n)$, and
\[G(x,(s_1,s_2))=\sum_{c\in[m]}[(s_1,s_2)\in\mathrm{rel}_{i,j}]\,G_1(x,(s_1,c))\,G_2(x,(c,s_2)).\]
\emph{Factorization:}
\[
    \mathrm{arc}^x_{i,j}(y)=[(y_i,y_j)\in\mathrm{rel}_{i,j}]\,\mathrm{arc}^x_{i,k}(y)\,\mathrm{arc}^x_{k,j}(y).
\]
The vertex factors agree as $[i,j)=[i,k)\sqcup[k,j)$, and every condition on the right occurs on the left. Conversely, let $i\le a<c\le j$. If $c\le k$ or $a\ge k$, the condition occurs in $\mathrm{arc}^x_{i,k}$ or $\mathrm{arc}^x_{k,j}$. If $a<k<c$, it is automatic unless $\{a,c\}\in W$, and then $(a,c)=(i,j)$ by Lemma~\ref{lem:apex}.

Now $(i,j)=\{k\}\sqcup(i,k)\sqcup(k,j)$. Fix $y$ and let $y'$ agree with $y$ off $(i,k)$, and $y''$ agree with $y'$ off $(k,j)$. Then $y''$ agrees with $y'$ on $\{i,\dots,k\}$ and at $j$, so by the factorization
\[
    \mathrm{arc}^x_{i,j}(y'')=[(y'_i,y'_j)\in\mathrm{rel}_{i,j}]\,\mathrm{arc}^x_{i,k}(y')\,\mathrm{arc}^x_{k,j}(y'').
\]
By Lemma~\ref{lem:marginal}(a) and induction, using $y'_i=y_i$, $y'_k=y_k$, $y'_j=y_j$,
\[
    \mathrm{marg}_{(k,j)}\mathrm{arc}^x_{i,j}(y')=[(y_i,y_j)\in\mathrm{rel}_{i,j}]\,G_2(x,(y_k,y_j))\,\mathrm{arc}^x_{i,k}(y').
\]
Again by Lemma~\ref{lem:marginal}(a) and induction,
\[\mathrm{marg}_{(i,k)}\mathrm{marg}_{(k,j)}\mathrm{arc}^x_{i,j}(y)=[(y_i,y_j)\in\mathrm{rel}_{i,j}]\,G_2(x,(y_k,y_j))\,G_1(x,(y_i,y_k)).\]
By Lemma~\ref{lem:marginal}(c),(b), summing over the remaining middle vertex gives
\begin{align*}
 \mathrm{marg}_{(i,j)}\mathrm{arc}^x_{i,j}(y)
 &=\sum_{c\in[m]}[(y_i,y_j)\in\mathrm{rel}_{i,j}]
                  G_1(x,(y_i,c))\,G_2(x,(c,y_j))\\
 &=G(x,(y_i,y_j)).
\end{align*}
Here $i,j\ne k$, so the endpoint relation is independent of $c$.
\end{proof}

\begin{proposition}\label{prop:constrainttree}
Let $p,m,b,n,\ell\in\mathbb N$ with $1\le m$, $m^4\le2^n$ and $1\le\ell\le p$. Let $W$ be a flat multigraph on $[p+2]$ and $T:\mathbb N^{[p+2]}\to\mathbb Z$ a constraint network of width $m$ and height $b$ on $W$. Then $T$ is expanded with parameters
\[\bigl(m,\ m^2,\ \ell,\ \ell,\ ((p+2)(b+n)+1)^\ell,\ (p+2)(b+n)\ell\bigr).\]
\end{proposition}
\begin{proof}
Let $f_a,\mathrm{rel}_{a,c}$ be as in Definition~\ref{def:constraintnetwork}, $\beta=[m]^2$, and fix a bijection $\sigma:\beta\to[m^2]$; put $\mathrm{enc}=\sigma$ (as a map to $\mathbb N$) and $\mathrm{dec}(c)=\sigma^{-1}(c\bmod m^2)$, so
\[
    \sum_{c<m^2}g(\mathrm{dec}(c))=\sum_{s\in\beta}g(s).
\]
Write $B=(p+2)(b+n)$. Apply Lemma~\ref{lem:flatbough} on $[p+2]$ with $d=p+1$, $i=0$, $j=p+1$: there are $b',G$ with $b'+n=(p+1)(b+n)$, $G\in\mathrm{Bough}_\beta(B,b',L(0,p+1))$ and $\mathrm{marg}_{(0,p+1)}\mathrm{arc}^x_{0,p+1}(y)=G(x,(y_0,y_{p+1}))$.

Since $\ell\le p+1$, $L(0,p+1)=(0,1,\dots,\ell-1)=:r_\ell$, which is nonempty. Apply Lemma~\ref{lem:bough}(c) to the bough $G$ of height $b'$ and $g(s)=f_{p+1}(0,s_2)\le2^b$ (so the exponents called $b$ and $b'$ in that lemma are here $b'$ and $b$): its hypothesis holds because $m^2\le m^4\le2^n$ (as $m\ge1$) and $n+b+b'=(p+1)(b+n)+b\le B$, so $m^2\,2^b2^{b'}\le2^B$. We get $F\in\mathrm{Tree}_\beta(B,\ell)$ with
\[F(x\circ r_\ell)=\sum_{(u,v)\in\beta}f_{p+1}(0,v)\,G(x,(u,v)).\]
Lemma~\ref{lem:treedigits} (with $m^2$ in place of $m$) gives $\iota$, $\#\iota=(B+1)^\ell$, $\nu_i\le B\ell$, $N_i\in\mathrm{Plane}_{m^2}(\ell,\ell)$ with $F(\mathrm{dec}\circ y)=\sum_i2^{\nu_i}N_i(y)$ for $y\in\mathbb N^\ell$.

Let $y\in[m]^\ell$ and $x(a)=\mathrm{dec}(\hat y(a))$. Then $\mathrm{dec}\circ y=x\circ r_\ell$. Moreover $e_x(a)=\hat y(a)$ for all $a$: for $a<\ell$, $\mathrm{enc}(\mathrm{dec}(y_a))=y_a\bmod m^2=y_a$ since $y_a<m\le m^2$; for $a\ge\ell=|y|$ both sides are $0$. Hence
\[
    \mathrm{arc}^x_{0,p+1}(y')=[\forall\,a<c:(y'_a,y'_c)\in\mathrm{rel}_{a,c}]\prod_{a\le p}f_a(\hat y(a),y'_a).
\]

Let $\Phi(y')$ be the summand of Definition~\ref{def:constraintnetwork} at $x=\hat y$. As $\hat y(p+1)=0$ (because $p+1>\ell$),
\[
    \Phi(y')=f_{p+1}(0,y'_{p+1})\,\mathrm{arc}^x_{0,p+1}(y').
\]
By Lemma~\ref{lem:marginal}(c) twice, (a), and Lemma~\ref{lem:flatbough},
\[T(\hat y)=\mathrm{marg}_{[p+2]}\Phi(0)=\sum_{u,v\in[m]}f_{p+1}(0,v)\,G(x,(u,v))=F(x\circ r_\ell)=F(\mathrm{dec}\circ y)=\sum_i2^{\nu_i}N_i(y).\qedhere\]
\end{proof}

\subsection{Patches modulo \texorpdfstring{$q$}{q} are sums of plane networks}

\sectionopening{In this subsection, we combine Propositions~\ref{prop:allmoves} and~\ref{prop:constrainttree} to express patches modulo $q$ as sums of plane networks, assuming crossings have subexponential thin rank modulo $q$.}

\begin{lemma}\label{lem:polyle}
Let $c,e\in\mathbb N$. Then $(cn+1)^e\le2^n$ for all $n\ge n_0(c,e):=\max(c+1,(2e+1)^{2e+1})$.
\end{lemma}
\begin{proof}
For $e=0$ this is $1\le2^n$. Let $e\ge1$, $r=2e+1$ and $n\ge n_0$; then $n\ge r^r\ge r$. Since $\frac{n-i}{r-i}\ge\frac nr$ for $0\le i<r$,
\[
    2^n\ge\binom nr\ge(n/r)^r=n^{2e}\cdot n/r^r\ge n^{2e}.
\]
As $c\le n-1$, $cn+1\le n^2-n+1\le n^2$, so $(cn+1)^e\le n^{2e}\le2^n$.
\end{proof}

\begin{lemma}\label{lem:potentialbound}
For $a,b\in[p]$, $\ell\{a,b\}\le2p^2$. (Recall that $\ell$ depends on the number $p$ of vertices; below it is used with $p=Q+2$.)
\end{lemma}
\begin{proof}
$ab\le p^2$ and $|a-b|\le p$.
\end{proof}

For $q\ge1$ and $n,\ell\in\mathbb N$ let $M_{n,\ell}$ be the group of functions $[2^n]^\ell\to\mathbb Z/q$, so that $qM_{n,\ell}=0$; let $\mathcal T_{n,\ell}\subseteq M_{n,\ell}$ be the set of functions $y\mapsto N(y)\bmod q$ with $N\in\mathrm{Plane}_{2^{20n}}(\ell,\ell)$. For $p\in\mathbb N$ let $\rho=\rho_{p,n,\ell}$ be the homomorphism from functions $\mathbb N^{[p]}\to\mathbb Z$ to $M_{n,\ell}$ given by $\rho(T)(y)=T(\hat y)\bmod q$.

\begin{lemma}\label{lem:fewtrees}
Let $q\ge1$ and $Q,c\in\mathbb N$, and let $n\ge\max\bigl(q,n_0((Q+2)(c+40),Q)\bigr)$. Let $1\le\ell\le Q$, let $W$ be a flat multigraph on $[Q+2]$ of degree at most $10n$, and let $N$ be a network of height $cn$ on $W$ with $X=\mathbb N$. Then
\[
    \rho_{Q+2,n,\ell}(N)\in\Sigma_{2^n\cdot2^n}(\mathcal T_{n,\ell}).
\]

\end{lemma}
\begin{proof}
By Lemma~\ref{lem:constraintnetwork}, $N$ is a constraint network of width $2^{10n}$ and height $cn$ on $W$. Apply Proposition~\ref{prop:constrainttree} with $p=Q$, $m=2^{10n}\ge1$, $b=cn$ and $40n$ in place of $n$ (indeed $m^4=2^{40n}$), and $1\le\ell\le Q$: $N$ is expanded with parameters $(2^{10n},2^{20n},\ell,\ell,s,\cdot)$, where $s=((Q+2)(cn+40n)+1)^\ell=((Q+2)(c+40)n+1)^\ell$.

Let $\iota,\nu_i,N_i$ be as in Definition~\ref{def:expanded}. For $y\in[2^n]^\ell\subseteq[2^{10n}]^\ell$, $N(\hat y)=\sum_i2^{\nu_i}N_i(y)$, so
\[\rho(N)=\sum_{i\in\iota}c_i\,\bigl(y\mapsto N_i(y)\bmod q\bigr),\qquad c_i=2^{\nu_i}\bmod q\in[0,q).\]
Each bracket lies in $\mathcal T_{n,\ell}$, so by Lemma~\ref{lem:fewterms}(c),(a) each summand lies in
\[
    \Sigma_{c_i}(\mathcal T_{n,\ell})\subseteq\Sigma_{2^n}(\mathcal T_{n,\ell}),
\]
since $c_i<q\le n<2^n$. Hence $\rho(N)\in\Sigma_{\#\iota\cdot2^n}(\mathcal T_{n,\ell})$, and $\#\iota=s\le((Q+2)(c+40)n+1)^Q\le2^n$ by $\ell\le Q$ and Lemma~\ref{lem:polyle}.
\end{proof}

\begin{definition}\label{def:treesclaim}
Let $q\ge1$. The statement $\mathrm{TC}(q)$ asserts: there is $C\ge1$ such that for every $Q\in\mathbb N$ there is $n_1$ such that for all $n\ge n_1$, all $\ell\ge1$ and every patch $F$ with parameters $(2^n,Q,\ell)$, there are $s\le2^{Cn}$ and $N_0,\dots,N_{s-1}\in\mathrm{Plane}_{2^{Cn}}(C\ell,\ell)$ with
\[\sum_{i<s}N_i(y)\equiv F(y)\pmod q\qquad(y\in[2^n]^\ell).\]
\end{definition}

\begin{proposition}\label{prop:treesclaim}
Let $q\ge1$ and suppose crossings have subexponential thin rank modulo $q$. Then $\mathrm{TC}(q)$ holds with $C=20$.
\end{proposition}
\begin{proof}
Fix $Q$. Put $A=(Q+2)^2\ge1$ and $t=40A(Q+2)^3$. By Lemma~\ref{lem:uncross} (with this $t$) there is $k_0$ such that for every $k\ge k_0$ there are $s\ge1$ with $s^{t+1}\le2^k$ and $\chi_{2^k}=R+qZ$ with $R\in\Sigma_s(\Theta_k)$. Let $n_1=\max\bigl(q,\ n_0((Q+2)(t+41),Q),\ A\max(k_0,1)\bigr)$ (the second term as in Lemma~\ref{lem:polyle}, so that Lemma~\ref{lem:fewtrees} applies with $c=t+1$). Let $n\ge n_1$, $k=\lfloor n/A\rfloor$; then $k\ge\max(k_0,1)$, $Ak\le n$, $k\le n$, and $n<A(k+1)\le2Ak$.

Let $\ell\ge1$ and $F$ a patch with parameters $(2^n,Q,\ell)$; then $\ell\le Q$ since $\ell+q'\le Q$ for its $q'$. By Lemma~\ref{lem:patchnetwork} (with $p=Q+2\ge Q$) there are a multigraph $W$ on $[Q+2]$ of degree at most $10n$ and a network $T$ of height $0$ on $W$ with $T(\hat y)=F(y)$ for $y\in[2^n]^\ell$. By Lemmas~\ref{lem:potentialbound} and \ref{lem:degcard},
\[\ell(W)\le\#W\cdot2(Q+2)^2\le10(Q+2)n\cdot2(Q+2)^2=20(Q+2)^3n\le20(Q+2)^3\cdot2Ak=tk<(t+1)k,\]
using $k\ge1$. Apply Proposition~\ref{prop:allmoves} with vertex set $[Q+2]$, $X=\mathbb N$, $M=M_{n,\ell}$, $\phi=\rho_{Q+2,n,\ell}$, $S=\mathcal T_{n,\ell}$, $d=10n$, $B=(t+1)n$, $s_0=2^n2^n$, $t+1$ in place of $t$ and $b=0$: hypothesis (i) is the choice of $s$ above; (ii) is Lemma~\ref{lem:fewtrees} with $c=t+1$; and $0+(t+1)k\le(t+1)n=B$. Hence $\rho(T)\in\Sigma_{s'}(\mathcal T_{n,\ell})$ with
\[s'=s^{t+1}\,2^{(Q+2)^2k}\,2^n2^n\le2^{k+Ak+2n}\le2^{4n}\le2^{20n}.\]
Write $\rho(T)=\sum_{i<s''}\overline{N_i}$ with $s''\le s'$ and $\overline{N_i}(y)=N_i(y)\bmod q$, $N_i\in\mathrm{Plane}_{2^{20n}}(\ell,\ell)\subseteq\mathrm{Plane}_{2^{20n}}(20\ell,\ell)$ by Lemma~\ref{lem:planemono}. For $y\in[2^n]^\ell$, $\sum_iN_i(y)\equiv\rho(T)(y)=T(\hat y)=F(y)\pmod q$.
\end{proof}

In Proposition~\ref{prop:treesclaim}, $N_i\in\mathrm{Plane}_{2^{20n}}(\ell,\ell)$ already before Lemma~\ref{lem:planemono} is applied, and $2^{20n}=m^2$ for the $m=2^{10n}$ of Lemma~\ref{lem:fewtrees}.

\subsection{Counted tile sets and one round of compression}\label{sec:r-round}

\sectionopening{In this subsection, we deduce the compression of counted tile sets in Proposition~\ref{prop:r-compress} from the assertions on trees, cutting and drawing.}

We prove that one round of compression follows from the \emph{cut}, \emph{draw} and \emph{trees} claims, stated here as hypotheses, and that the round can be iterated; all results are implications from these claims. The modulus, called $q$ in the earlier subsections, is called $p$ here, and $p$ no longer denotes a number of vertices.

Throughout, a statement is identified with its indicator in $\{0,1\}$. Multisets are finite; $|R|$ is the cardinality of a multiset $R$ counted with multiplicity, and sums and products over $t\in R$ are taken with multiplicity. For a list $\lambda=(\lambda_1,\ldots,\lambda_k)$ we write $|\lambda|=k$. Lists of natural numbers are elements of $\bigcup_{k\ge0}\mathbb N^k$. For $b\in\mathbb N$, $\mathrm{range}(b)$ is the list $(0,1,\ldots,b-1)$.

For a set $A$ and a map $f$ from $A$ to a commutative monoid we use the \emph{finitary sum}
\[
\textstyle\sum^{\mathrm f}_{a\in A}f(a)=\sum_{a\in A,\ f(a)\ne0}f(a)\ \text{ if this index set is finite, and }0\text{ otherwise}.
\]
If $A$ is finite this is the ordinary sum.

For $m,a,a'\in\mathbb R$ write $a\equiv a'\pmod{m}$ if $a'-a\in m\mathbb Z$; this is an equivalence relation compatible with finite sums. For $a,a'\in\mathbb N$, $a\equiv a'\pmod p$ in the usual sense if and only if
\[
    (a:\mathbb R)\equiv(a':\mathbb R)\pmod{(p:\mathbb R)}.
\]
No property of $p$ (such as primality) is used.

\subsubsection{Ports, nets and planar discs}

\begin{definition}\label{def:r-net}
Let $W$ be a set. A \emph{port} over $W$ is a pair $d=(e,\epsilon)\in W\times\{0,1\}$. Its \emph{symbol} is $e$, and its \emph{mate} is $d^\vee=(e,1-\epsilon)$. A \emph{net} over $W$ is a multiset $G$ of finite lists of ports over $W$; the lists are its \emph{vertices}. The multiset $\partial G$ of \emph{ports of $G$} is the multiset sum, over the vertices $v$ of $G$, of the entries of $v$.

The net $G$ is \emph{paired} if for every port $d$ the multiplicities of $d$ and $d^\vee$ in $\partial G$ agree, i.e.\ $d\mapsto d^\vee$ preserves the multiset $\partial G$.
\end{definition}

\begin{definition}\label{def:r-disc}
Let $G$ be a net over $W$ and write $\mathbb F_2=\mathbb Z/2$.
\begin{enumerate}[label=(\alph*)]
\item $G$ is \emph{linked} if every vertex of $G$ is a nonempty list and, for every $U\subseteq W$ such that each vertex $v$ of $G$ has all or none of the symbols of its entries in $U$, all or none of the symbols of elements of $\partial G$ lie in $U$.
\item A \emph{cycle} of $G$ is a map $f:W\to\mathbb F_2$ such that $\sum_{d\in v}f(\text{symbol of }d)=0$ for every vertex $v$ (the sum running over the entries of the list $v$), and such that $f(e)=0$ whenever $(e,\epsilon)\notin\partial G$ for some $\epsilon\in\{0,1\}$.
\item A cycle $f$ is a \emph{boundary} of $G$ if there exists $\varphi:W\times\{0,1\}\to\mathbb F_2$ with $f(e)=\varphi(d)+\varphi(d^\vee)$ for every $d=(e,\epsilon)\in\partial G$ such that every vertex $v=(d_1,\ldots,d_k)$ of $G$ \emph{turns} under $\varphi$. For $k>0$ this means $\varphi(d_i^\vee)=\varphi(d_{i+1})$ for $1\le i\le k$, with $d_{k+1}=d_1$. For $k=0$ the condition is vacuous.
\item Let $L,E$ be sets and $\lambda=(l_1,\ldots,l_k)$ a list of elements of $L$. Its \emph{outer vertex} is the list $o(\lambda)=((l_k,0),(l_{k-1},0),\ldots,(l_1,0))$ of ports over $L\sqcup E$. A net $G$ over $L\sqcup E$ is a \emph{disc with boundary $\lambda$}, written $\mathrm{Disc}(\lambda,G)$, if (i) the net $o(\lambda)+G$ (the vertex $o(\lambda)$ added to $G$) is paired; (ii) $\partial G$ has no repeated element; (iii) no port $(l,0)$ with $l\in L$ lies in $\partial G$; (iv) $G$ is linked; and (v) every cycle of $o(\lambda)+G$ is a boundary of $o(\lambda)+G$.
\end{enumerate}
\end{definition}

No property of $\mathrm{Disc}$ is used in this subsection; it occurs only in the hypotheses and conclusions of the cut and draw claims.

\subsubsection{Boxes, diagrams and expansions}

\begin{definition}\label{def:r-box}
Let $L$ be a set (of \emph{leg symbols}). A \emph{box} $S$ over $L$ consists of a set $E_S$ of \emph{edge symbols}, a finite set $T_S$ of \emph{tiles}, and for each tile $t$ a list $\pi_S(t)$ of ports over $L\sqcup E_S$ (the \emph{ports of $t$}), such that no port of the form $(l,0)$ with $l\in L$ occurs in any $\pi_S(t)$. For a list $\lambda$ of elements of $L$:
\begin{enumerate}[label=(\alph*)]
\item the set of \emph{diagrams} of $S$ with boundary $\lambda$ is
\[
    \mathcal D_S(\lambda)=\{R \text{ a multiset of tiles}: o(\lambda)+\{\pi_S(t)\}_{t\in R}\text{ is paired}\},
\]
where $\{\pi_S(t)\}_{t\in R}$ is the net whose vertices are the $\pi_S(t)$, $t\in R$, with multiplicity;
\item for $M\in\mathbb N$, $S$ is \emph{good} at $(\lambda,M)$, written $\mathrm{Good}_S(\lambda,M)$, if every $R\in\mathcal D_S(\lambda)$ satisfies $|R|\le M$ and $\mathrm{Disc}(\lambda,\{\pi_S(t)\}_{t\in R})$;
\item for a map $\nu:L\to\mathbb N$ and $b\in\mathbb N$, $S$ is \emph{tight} for $(\nu,b)$, written $\mathrm{Tight}_S(\nu,b)$, if for every list $\lambda$ of elements of $L$ such that $\mathcal D_S(\lambda)\ne\emptyset$ and the list $\nu(\lambda)=(\nu(\lambda_1),\ldots,\nu(\lambda_{|\lambda|}))$ contains $0$ exactly once, $\nu(\lambda)$ is a permutation of $\mathrm{range}(b)$;
\item for a commutative semiring $A$ and $\omega:T_S\to A$, the \emph{total} is $\mathrm{tot}_S(\lambda,\omega)=\sum^{\mathrm f}_{R\in\mathcal D_S(\lambda)}\prod_{t\in R}\omega(t)$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:r-expand}
For $b\in\mathbb N$ and $x:\mathbb N\to\{0,1\}$ let $\mathrm{lw}_b(x)$ be the list $((0,x(0)),(1,x(1)),\ldots,(b-1,x(b-1)))$ of elements of $\mathbb N\times\mathbb N$. Let $S$ be a box over $\mathbb N$ and $m\in\mathbb N$. The \emph{expansion} $S^{(m)}$ is the box over $\mathbb N\times\mathbb N$ defined as follows. Its edge symbols are $E_S\times\mathbb N$.

Its tiles are the pairs $t=(s,u)$ with $s\in T_S$ and $u\in[m]^{|\pi_S(s)|}$; we write $\bar t=s$ and regard $u(t)=u$ as a list of natural numbers. If $\pi_S(s)=(d_1,\ldots,d_k)$, then
\[
    \pi_{S^{(m)}}(s,u)=(\alpha(d_1,u_1),\ldots,\alpha(d_k,u_k)),
\]
where $\alpha((l,\epsilon),y)=((l,y),\epsilon)$ for $l\in\mathbb N$ and $\alpha((e,\epsilon),y)=((e,y),\epsilon)$ for $e\in E_S$. (The defining condition on ports $(l,0)$ holds for $S^{(m)}$ because it holds for $S$.) For a commutative semiring $A$, a map $\Phi:T_S\times\bigcup_k\mathbb N^k\to A$, $b\in\mathbb N$ and $x:\mathbb N\to\{0,1\}$, the \emph{contraction} is
\[
\mathrm{con}_S(m,\Phi,b,x)=\mathrm{tot}_{S^{(m)}}\bigl(\mathrm{lw}_b(x),\ t\mapsto\Phi(\bar t,u(t))\bigr).
\]
\end{definition}

\begin{lemma}\label{lem:r-expand}
Let $S$ be a box over $\mathbb N$, $m,b\in\mathbb N$ and $x:\mathbb N\to\{0,1\}$. If $R\in\mathcal D_{S^{(m)}}(\mathrm{lw}_b(x))$, then the multiset $\bar R=\{\bar t\}_{t\in R}$ lies in $\mathcal D_S(\mathrm{range}(b))$, and $|\bar R|=|R|$.
\end{lemma}
\begin{proof}
Let $f$ send a port $((l,y),\epsilon)$ to $(l,\epsilon)$ and a port $((e,y),\epsilon)$ to $(e,\epsilon)$. Then $f(d^\vee)=f(d)^\vee$, and applying $f$ entrywise maps $\pi_{S^{(m)}}(t)\mapsto\pi_S(\bar t)$ (both of length $|\pi_S(\bar t)|$) and $o(\mathrm{lw}_b(x))\mapsto o(\mathrm{range}(b))$. Hence the multiset of ports of $o(\mathrm{range}(b))+\{\pi_S(\bar t)\}_{t\in R}$ is the image under $f$ of the multiset $X$ of ports of $o(\mathrm{lw}_b(x))+\{\pi_{S^{(m)}}(t)\}_{t\in R}$.

If $X^\vee=X$, then $f(X)^\vee=f(X^\vee)=f(X)$; and $|\bar R|=|R|$ since $t\mapsto\bar t$ is applied termwise.
\end{proof}

\subsubsection{Counters, counted tile sets and their values}

\begin{definition}\label{def:r-counter}
A \emph{counter} is a map $c:\mathbb N\to\mathbb Z$; counters form the abelian group $\mathcal C=\mathbb Z^{\mathbb N}$ under pointwise addition. We write $c\ge0$ if $c(j)\ge0$ for all $j$. The \emph{weight} of $c$ is the real number
\[
\mathrm{wt}(c)=\begin{cases}(-1)^{c(1)}\,2^{-c(0)}&\text{if }c\ge0,\\0&\text{otherwise.}\end{cases}
\]
Let $\mathbb N[\mathcal C]$ be the monoid semiring of $\mathcal C$ over $\mathbb N$: its elements are the finitely supported maps $\mathcal C\to\mathbb N$, written $\sum_cn_c[c]$, with $[c][c']=[c+c']$. For $c_0\in\mathcal C$ let $\mathrm{ev}_{c_0}:\mathbb N[\mathcal C]\to\mathbb R$ be the additive map with
\[
    \mathrm{ev}_{c_0}(\sum_cn_c[c])=\sum_cn_c\,\mathrm{wt}(c_0+c).
\]
For a multiset $R$ and $\gamma:R\to\mathcal C$ we have $\prod_{t\in R}[\gamma(t)]=[\sum_{t\in R}\gamma(t)]$.
\end{definition}

\begin{definition}\label{def:r-cts}
A \emph{counted tile set} $P$ is a box over $\mathbb N\times\mathbb N$ (with tiles $T_P$ and ports $\pi_P$) together with a map $\kappa_P:T_P\to\mathcal C$ (the \emph{count}) and a counter $\sigma_P$ (the \emph{start}). For a multiset $R$ of tiles its \emph{diagram counter} is
\[
    \overline\kappa_P(R)=\sigma_P+\sum_{t\in R}\kappa_P(t).
\]
The counted tile set $P$ is \emph{whole} if $\kappa_P(t)(0)=0$ for all tiles $t$ and $\sigma_P(0)=0$.
\end{definition}

\begin{definition}\label{def:r-fits}
Let $P$ be a counted tile set and $b,r,n\in\mathbb N$. Then $P$ \emph{fits} $(b,r,n)$, written $\mathrm{Fits}_P(b,r,n)$, if:
\begin{enumerate}[label=(F\arabic*)]
\item\label{it:r-good} $\mathrm{Good}_P(\mathrm{lw}_b(x),2^r)$ for every $x:\mathbb N\to\{0,1\}$;
\item $\mathrm{Tight}_P(\mathrm{pr}_1,b)$, where $\mathrm{pr}_1(l,y)=l$;
\item $|\pi_P(t)|\le3$ for every tile $t$;
\item $|T_P|\le2^n$;
\item $|\kappa_P(t)(j)|\le2^r$ for all $t$ and $j$;
\item $|\sigma_P(j)|\le2^r$ for all $j$;
\item $\kappa_P(t)(j)=0$ for all $t$ and all $j\ge r$;
\item $\sigma_P(j)=0$ for all $j\ge r$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:r-value}
Let $h,w\in\mathbb N$ and put $b_{h,w}=h^3+2hw$. A \emph{setting} is a map $y:[2^h]\times[h]\times[w]\to\{0,1\}$. For $x:\mathbb N\to\mathbb N$, a setting $y$ and $i\in[2^h]$, define $\xi_{x,y,i}:\mathbb N\to\{0,1\}$ as follows.
\begin{itemize}
\item For $k<h^3$, $\xi_{x,y,i}(k)$ is the binary digit of weight $2^k$ of the integer $(i+2^hx(i))\bmod 2^{h^3}$.
\item For $k\ge h^3$ put $\delta=k-h^3$, and let $\rho=\lfloor\delta/(2w)\rfloor$ and $q=\delta\bmod 2w$, with the conventions $\lfloor\delta/0\rfloor=0$ and $\delta\bmod0=\delta$. If $\rho<h$ and $q<w$, then $\xi_{x,y,i}(k)=y(i,\rho,q)$. If $\rho<h$ and $w\le q<2w$, then $\xi_{x,y,i}(k)=y(i',\rho,2w-1-q)$, where $i'=(i+2^\rho)\bmod 2^h$. In all other cases $\xi_{x,y,i}(k)=0$.
\end{itemize}
Let $P$ be a counted tile set. The set of \emph{fillings} $\mathrm{Fill}_P(h,w,x)$ consists of the pairs $(y,R)$ where $y$ is a setting and $R=(R_i)_{i\in[2^h]}$ is a family of multisets of tiles with $R_i\in\mathcal D_P(\mathrm{lw}_{b_{h,w}}(\xi_{x,y,i}))$ for every $i$. The \emph{value} of $P$ is the real number
\[
\mathrm{val}_P(h,w,x)=\textstyle\sum^{\mathrm f}_{(y,R)\in\mathrm{Fill}_P(h,w,x)}\mathrm{wt}\Bigl(\sum_{i\in[2^h]}\overline\kappa_P(R_i)\Bigr).
\]
For $V\in\mathbb N$, $P$ has \emph{size} $V$ at $(h,w)$, written $\mathrm{Size}_P(h,w,V)$, if for every $x$ and every $(y,R)\in\mathrm{Fill}_P(h,w,x)$ with $\sum_i\overline\kappa_P(R_i)\ge0$ we have $\sum_i|R_i|\le2^hV$.

Finally, for a box $S$ over $\mathbb N\times\mathbb N$, a commutative semiring $A$ and $\omega:T_S\to A$, the \emph{sum over settings} is
\[
\Phi_S(h,w,x;\omega)=\sum_{y}\ \prod_{i\in[2^h]}\mathrm{tot}_S\bigl(\mathrm{lw}_{b_{h,w}}(\xi_{x,y,i}),\omega\bigr),
\]
the sum running over all settings.
\end{definition}

\subsubsection{Recall: patches and plane networks}
The following notions occur here only inside the trees, cut and draw claims.

\begin{definition}\label{def:belowR}
For $m,\ell\in\mathbb N$, a list $ys$ of natural numbers is \emph{below $(m,\ell)$} if $|ys|=\ell$ and every entry of $ys$ is $<m$.
\end{definition}

\begin{definition}\label{def:planeR}
Fix $m\in\mathbb N$. The relation $\mathrm{Plane}_m(k,\ell,F)$, for $k,\ell\in\mathbb N$ and $F:\bigcup_j\mathbb N^j\to\mathbb N$, is the smallest relation closed under the following three rules. In each rule, $u$ and $v$ range over lists below $(m,i)$ and $(m,j)$ respectively, $\tau:\mathbb N^3\to\{0,1\}$ is arbitrary, and juxtaposition denotes concatenation of lists.
\begin{enumerate}[label=(\roman*)]
\item (cap) If $F((a))\le1$ for all $a<m$, then $\mathrm{Plane}_m(k+1,1,F)$ for every $k$.
\item (merge) Suppose $\mathrm{Plane}_m(k,i+j+1,G)$ and, for all $u,v$ and all $a,b<m$, $F(u\,a\,b\,v)=\sum_{c<m}\tau(a,b,c)\,G(u\,c\,v)$. Then $\mathrm{Plane}_m(k+1,i+j+2,F)$.
\item (split) Suppose $\mathrm{Plane}_m(k,i+j+2,G)$ and, for all $u,v$ and all $a<m$, $F(u\,a\,v)=\sum_{b,c<m}\tau(a,b,c)\,G(u\,b\,c\,v)$. Then $\mathrm{Plane}_m(k+1,i+j+1,F)$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:patchR}
Let $m,Q,\ell\in\mathbb N$ and $F:\bigcup_j\mathbb N^j\to\mathbb N$. For $q\in\mathbb N$ put $X=[\ell]\sqcup[q]$. Given a list $ys$ and $z:[q]\to[m]$, define $\mathrm{as}_{ys,z}:X\to\mathbb N$ by the first $\ell$ entries of $ys$ (extended by zeros if necessary) on $[\ell]$ and by $z$ on $[q]$. A \emph{patch} of type $(m,Q,\ell)$ is such a function $F$ for which there exist $q$ with $\ell+q\le Q$, a map $\mathrm{nb}:X\to\mathcal P(X)$ and relations $\mathrm{ok}_{a,a'}\subseteq\mathbb N^2$ for $a,a'\in X$ satisfying
\[
 |\mathrm{nb}(a)|\le4,\qquad
 a'\in\mathrm{nb}(a)\ \Longleftrightarrow\ a\in\mathrm{nb}(a')
 \qquad(a,a'\in X),
\]
and, for every $ys$ below $(m,\ell)$,
\[
F(ys)=\#\bigl\{z:[q]\to[m]\ :\ (\mathrm{as}_{ys,z}(a),\mathrm{as}_{ys,z}(a'))\in\mathrm{ok}_{a,a'}\text{ for all }a\in X\text{ and }a'\in\mathrm{nb}(a)\bigr\}.
\]
\end{definition}

\subsubsection{The four claims}
For a multiset $\varpi$ of counters write $\Sigma\varpi=\sum_{d\in\varpi}d\in\mathcal C$.

\begin{definition}[cut claim]\label{def:r-cut}
The \emph{cut claim} asserts: for every $g\in\mathbb N$ there is $Q\in\mathbb N$ with the following property. Let $P$ be a counted tile set, let $b,M,m\in\mathbb N$, and let $Z\subseteq\mathcal C$ be a finite set. Assume $b\ge1$, $\mathrm{Good}_P(\mathrm{lw}_b(x),M)$ for all $x:\mathbb N\to\{0,1\}$, $|\pi_P(t)|\le3$ and $\kappa_P(t)\in Z$ for all $t\in T_P$, and $3|T_P|+2\le m$.

Then there are a box $S$ over $\mathbb N$, for each $s\in T_S$ a multiset $\varpi(s)$ of counters, and maps $F_s:\bigcup_j\mathbb N^j\to\mathbb N$, such that:
\begin{enumerate}[label=(C\arabic*)]
\item\label{it:r-c1} $\mathrm{Good}_S(\mathrm{range}(b),QM)$ and $\mathrm{Tight}_S(\mathrm{id},b)$;
\item\label{it:r-c2} $|T_S|\le(M+b+|Z|+1)^Q$;
\item\label{it:r-c3} for every $s\in T_S$: $\varpi(s)\ne\emptyset$, $|\varpi(s)|\le Q$, every element of $\varpi(s)$ lies in $Z$, $\ell_s:=|\pi_S(s)|\ge1$, and $F_s$ is a patch of type $(m,Q,\ell_s)$;
\item\label{it:r-c4} for every $D\in\mathcal D_S(\mathrm{range}(b))$, $g\sum_{s\in D}\ell_s\le\sum_{s\in D}|\varpi(s)|+gb$;
\item\label{it:r-c5} for every $x:\mathbb N\to\{0,1\}$, in $\mathbb N[\mathcal C]$,
\[
\mathrm{tot}_P\bigl(\mathrm{lw}_b(x),t\mapsto[\kappa_P(t)]\bigr)=\mathrm{con}_S\bigl(m,(s,ys)\mapsto F_s(ys)\,[\Sigma\varpi(s)],b,x\bigr).
\]
\end{enumerate}
\end{definition}

\begin{definition}[draw claim]\label{def:r-draw}
The \emph{draw claim} is the following statement. Let $S$ be a box over $\mathbb N$, let $b,M,m,m',K\in\mathbb N$, let $\Theta$ be a finite set (of \emph{tags}), and let $\mathrm{sh}:\Theta\to T_S$, $\mathrm{ct}:\Theta\to\mathcal C$, $k:\Theta\to\mathbb N$ and $N_\theta:\bigcup_j\mathbb N^j\to\mathbb N$ ($\theta\in\Theta$) be maps. Assume $b\ge1$, $2\le m\le m'$, $\mathrm{Good}_S(\mathrm{range}(b),M)$, $\mathrm{Tight}_S(\mathrm{id},b)$, and $k(\theta)\le K$ and $\mathrm{Plane}_{m'}(k(\theta),|\pi_S(\mathrm{sh}(\theta))|,N_\theta)$ for every $\theta\in\Theta$. Then there are a box $P'$ over $\mathbb N\times\mathbb N$ and a map $c:T_{P'}\to\mathcal C$ such that:
\begin{enumerate}[label=(D\arabic*)]
\item\label{it:r-d1} $\mathrm{Good}_{P'}(\mathrm{lw}_b(x),KM)$ for all $x$, and $\mathrm{Tight}_{P'}(\mathrm{pr}_1,b)$;
\item\label{it:r-d2} $|T_{P'}|\le|\Theta|\cdot K\cdot m'^3$;
\item\label{it:r-d3} for every $t\in T_{P'}$: $|\pi_{P'}(t)|\le3$, and either $c(t)=0$ or $c(t)=\mathrm{ct}(\theta)$ for some $\theta\in\Theta$;
\item\label{it:r-d4} for every $x$ and every $R\in\mathcal D_{P'}(\mathrm{lw}_b(x))$ there is a multiset $\Gamma$ of tags with $\{\mathrm{sh}(\theta)\}_{\theta\in\Gamma}\in\mathcal D_S(\mathrm{range}(b))$, $\sum_{t\in R}c(t)=\sum_{\theta\in\Gamma}\mathrm{ct}(\theta)$ and $|R|\le\sum_{\theta\in\Gamma}k(\theta)$;
\item\label{it:r-d5} for every $x$, in $\mathbb N[\mathcal C]$,
\[
\mathrm{tot}_{P'}\bigl(\mathrm{lw}_b(x),t\mapsto[c(t)]\bigr)=\mathrm{con}_S\Bigl(m,(s,ys)\mapsto\sum_{\theta:\ \mathrm{sh}(\theta)=s}N_\theta(ys)\,[\mathrm{ct}(\theta)],b,x\Bigr).
\]
\end{enumerate}
\end{definition}

\begin{definition}[trees claim]\label{def:r-trees}
For $p\in\mathbb N$, the \emph{trees claim modulo $p$} asserts: there is $C\ge1$ such that for every $Q\in\mathbb N$ there is $n_0$ with the following property. Let $n\ge n_0$, $\ell\ge1$, and let $F$ be a patch of type $(2^n,Q,\ell)$. Then there are $a\le2^{Cn}$ and $N_0,\ldots,N_{a-1}:\bigcup_j\mathbb N^j\to\mathbb N$ such that $\mathrm{Plane}_{2^{Cn}}(C\ell,\ell,N_i)$ holds for every $i$, and $\sum_{i<a}N_i(ys)\equiv F(ys)\pmod p$ for every list $ys$ below $(2^n,\ell)$.
\end{definition}

\begin{definition}[round claim]\label{def:r-round}
For $p\in\mathbb N$, the \emph{round claim modulo $p$} asserts: there is $C\in\mathbb N$ such that for every $g\in\mathbb N$ there is $K\in\mathbb N$ with the following property. Let $h,w,r,n,V\in\mathbb N$, put $b=b_{h,w}$, and let $P$ be a counted tile set. Assume
\[
h\ge1,\quad K\le r,\quad r^3\le n,\quad Cb\le V\le2^r,\quad\mathrm{Fits}_P(b,r,n),\quad\mathrm{Size}_P(h,w,gV),\quad P\text{ whole}.
\]
Then there is a whole counted tile set $P'$ with $\mathrm{Fits}_{P'}(b,r+K,Cn)$ and $\mathrm{Size}_{P'}(h,w,V)$, such that $\mathrm{val}_{P'}(h,w,x)\equiv\mathrm{val}_P(h,w,x)\pmod{(p:\mathbb R)}$ for every $x:\mathbb N\to\mathbb N$.
\end{definition}

\subsubsection{Elementary lemmas}

\begin{lemma}\label{lem:r-mono}
Let $P$ be a counted tile set.
\begin{enumerate}[label=(\alph*)]
\item If $\mathrm{Fits}_P(b,r,n)$, $r\le r'$ and $n\le n'$, then $\mathrm{Fits}_P(b,r',n')$.
\item If $\mathrm{Size}_P(h,w,V)$ and $V\le V'$, then $\mathrm{Size}_P(h,w,V')$.
\item If $\mathrm{Fits}_P(b_{h,w},r,n)$, then $\mathrm{Size}_P(h,w,2^r)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The bounds $2^r$ and $2^n$ in (F1), (F4)--(F6) only increase, the vanishing conditions (F7), (F8) for $j\ge r'$ follow from those for $j\ge r$, and (F2), (F3) do not involve $r,n$. (b) $2^hV\le2^hV'$. (c) For $(y,R)\in\mathrm{Fill}_P(h,w,x)$, $R_i\in\mathcal D_P(\mathrm{lw}_{b_{h,w}}(\xi_{x,y,i}))$, so $|R_i|\le2^r$ by (F1) and $\sum_{i\in[2^h]}|R_i|\le2^h2^r$, whatever the sign of the counter.
\end{proof}

\begin{lemma}\label{lem:r-cardcounts}
If $\mathrm{Fits}_P(b,r,n)$, then the set $\{\kappa_P(t):t\in T_P\}$ has at most $2^{(r+2)r}$ elements.
\end{lemma}
\begin{proof}
By (F7) a count is determined by its restriction to $[r]$. By (F5) that restriction lies in $([-2^r,2^r]\cap\mathbb Z)^{[r]}$, a set with $(2^{r+1}+1)^r\le(2^{r+2})^r=2^{(r+2)r}$ elements.
\end{proof}

\begin{lemma}\label{lem:r-finite}
Let $T$ be a finite set and $M\in\mathbb N$. There are only finitely many multisets on $T$ of cardinality at most $M$. Consequently, if $\mathrm{Good}_S(\lambda,M)$, then $\mathcal D_S(\lambda)$ is finite.
\end{lemma}
\begin{proof}
Such a multiset is the multiset of entries of a list of length $\le M$ in $T$, and there are finitely many such lists.
\end{proof}

\begin{lemma}[Sums over settings]\label{lem:r-framesum}
Let $h,w\in\mathbb N$ and $x:\mathbb N\to\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item Let $S$ be a box over $\mathbb N\times\mathbb N$ such that $\mathcal D_S(\mathrm{lw}_{b_{h,w}}(\eta))$ is finite for every $\eta:\mathbb N\to\{0,1\}$. Then for every commutative semiring $A$ and $\omega:T_S\to A$,
\[
\Phi_S(h,w,x;\omega)=\sum_y\ \sum_{R}\ \prod_{t\in\sum_iR_i}\omega(t),
\]
where $R=(R_i)_{i\in[2^h]}$ runs over the finite set $\prod_{i}\mathcal D_S(\mathrm{lw}_{b_{h,w}}(\xi_{x,y,i}))$.
\item Let $P$ be a counted tile set and $M\in\mathbb N$ with $\mathrm{Good}_P(\mathrm{lw}_{b_{h,w}}(\eta),M)$ for every $\eta:\mathbb N\to\{0,1\}$. Then
\[
\mathrm{val}_P(h,w,x)=\mathrm{ev}_{2^h\sigma_P}\bigl(\Phi_P(h,w,x;t\mapsto[\kappa_P(t)])\bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Put $\mathcal D_i=\mathcal D_S(\mathrm{lw}_{b_{h,w}}(\xi_{x,y,i}))$, a finite set. Each total is then the ordinary sum $\sum_{R_i\in\mathcal D_i}\prod_{t\in R_i}\omega(t)$, and by distributivity and commutativity
\[
    \prod_i\sum_{R_i\in\mathcal D_i}\prod_{t\in R_i}\omega(t)=\sum_{R\in\prod_i\mathcal D_i}\prod_{t\in\sum_iR_i}\omega(t).
\]

(b) By Lemma~\ref{lem:r-finite} every $\mathcal D_P(\mathrm{lw}_{b_{h,w}}(\eta))$ is finite, and there are finitely many settings, so $\mathrm{Fill}_P(h,w,x)$ is finite. Hence $\mathrm{val}_P(h,w,x)$ is the ordinary sum over the fillings, i.e.\ the pairs $(y,R)$ with $R\in\prod_i\mathcal D_i$. For such a pair,
\[
\textstyle\sum_i\overline\kappa_P(R_i)=2^h\sigma_P+\sum_{t\in\sum_iR_i}\kappa_P(t).
\]
By (a) with $\omega(t)=[\kappa_P(t)]$,
\[
    \Phi_P(h,w,x;\omega)=\sum_y\sum_R[\sum_{t\in\sum_iR_i}\kappa_P(t)].
\]
Applying the additive map $\mathrm{ev}_{2^h\sigma_P}$ gives $\sum_y\sum_R\mathrm{wt}(2^h\sigma_P+\sum_{t\in\sum_iR_i}\kappa_P(t))=\mathrm{val}_P(h,w,x)$.
\end{proof}

\begin{lemma}\label{lem:r-twopow}
For all $K,k\in\mathbb N$ there is $t_0$ such that $(Kt)^k\le2^t$ for all $t\ge t_0$.
\end{lemma}
\begin{proof}
If $K=0$ then $(Kt)^k\le1\le2^t$. Let $K\ge1$ and $t\ge\max(2k,\,2^{k+1}(k+1)!\,K^k)$. Since $t-i\ge t/2$ for $0\le i\le k$,
\[
2^t\ge\binom{t}{k+1}=\frac{t(t-1)\cdots(t-k)}{(k+1)!}\ge\frac{t^{k+1}}{2^{k+1}(k+1)!}\ge K^kt^k=(Kt)^k.\qedhere
\]
\end{proof}

For $a,b',d,e\in\mathbb Z$ and $c\in\mathcal C$ define the counter
\[
\mathrm{push}(a,b',d,e;c)=\bigl(c(0)+a,\ c(1)+b',\ d,\ e,\ c(0),\ c(1),\ c(2),\ldots\bigr),
\]
i.e.\ $\mathrm{push}(\ldots;c)(j+4)=c(j)$ for $j\ge0$.

\begin{lemma}\label{lem:r-push}
\begin{enumerate}[label=(\alph*)]
\item The map $\mathrm{push}$ is additive in the five arguments jointly. For any finite family indexed by $R$ this gives
\[
  \sum_{t\in R}\mathrm{push}(a_t,b'_t,d_t,e_t;c_t)
  =\mathrm{push}\Big(\sum a_t,\sum b'_t,\sum d_t,\sum e_t;\sum c_t\Big),
\]
where repeated indices in a multiset are counted with multiplicity.
\item $\mathrm{push}(a,b',d,e;c)\ge0$ if and only if $c\ge0$, $c(0)+a\ge0$, $c(1)+b'\ge0$, $d\ge0$ and $e\ge0$.
\item If $|c(j)|\le X$ for all $j$, and $X+|a|\le Y$, $X+|b'|\le Y$, $|d|\le Y$, $|e|\le Y$ and $X\le Y$, then $|\mathrm{push}(a,b',d,e;c)(j)|\le Y$ for all $j$.
\item If $c(j)=0$ for all $j\ge r$, then $\mathrm{push}(a,b',d,e;c)(j)=0$ for all $j\ge r+4$.
\end{enumerate}
\end{lemma}
\begin{proof}
All four are checked coordinatewise, using $\mathrm{push}(a,b',d,e;c)(j)=c(j-4)$ for $j\ge4$: in (b) these coordinates are all $\ge0$ if and only if $c\ge0$; in (c) they are bounded by $X\le Y$; in (d) $j\ge r+4$ gives $j-4\ge r$.
\end{proof}

\subsubsection{Congruences}

\begin{lemma}\label{lem:r-weightint}
If $c\in\mathcal C$ satisfies $c(0)=0$, then $\mathrm{wt}(c)\in\{-1,0,1\}\subseteq\mathbb Z$.
\end{lemma}
\begin{proof}
If $c\ge0$, then $c(1)\ge0$ and $\mathrm{wt}(c)=(-1)^{c(1)}2^0=\pm1$. Otherwise $\mathrm{wt}(c)=0$.
\end{proof}

\begin{lemma}\label{lem:r-modeqframe}
Let $h,w,p\in\mathbb N$ and $x:\mathbb N\to\mathbb N$. Let $S$ be a box over $\mathbb N\times\mathbb N$ such that $\mathcal D_S(\mathrm{lw}_{b_{h,w}}(\eta))$ is finite for every $\eta:\mathbb N\to\{0,1\}$. Let $F,F':T_S\to\mathbb N$ satisfy $F'(t)\equiv F(t)\pmod p$ for all $t$. Let $\gamma:T_S\to\mathcal C$ satisfy $\gamma(t)(0)=0$ for all $t$, and let $c_0\in\mathcal C$ with $c_0(0)=0$. Then
\[
\mathrm{ev}_{c_0}\bigl(\Phi_S(h,w,x;t\mapsto F'(t)[\gamma(t)])\bigr)\equiv\mathrm{ev}_{c_0}\bigl(\Phi_S(h,w,x;t\mapsto F(t)[\gamma(t)])\bigr)\pmod{(p:\mathbb R)}.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:r-framesum}(a) and additivity of $\mathrm{ev}_{c_0}$, both sides are finite sums over the same pairs $(y,R)$, and congruence is compatible with finite sums; so it suffices to compare the terms of one pair. Put $R^\ast=\sum_iR_i$. For $\Psi\in\{F,F'\}$,
\[
\prod_{t\in R^\ast}\bigl(\Psi(t)[\gamma(t)]\bigr)=A_\Psi\Bigl[\sum_{t\in R^\ast}\gamma(t)\Bigr],\qquad A_\Psi=\prod_{t\in R^\ast}\Psi(t),
\]
so the term is $A_\Psi z$ with $z=\mathrm{wt}(c_0+\sum_{t\in R^\ast}\gamma(t))$. As $(c_0+\sum_{t\in R^\ast}\gamma(t))(0)=0$, Lemma~\ref{lem:r-weightint} gives $z\in\mathbb Z$; congruences multiply, so $A_{F'}\equiv A_F\pmod p$ and $A_{F'}z-A_Fz\in p\mathbb Z$: the terms are congruent.
\end{proof}

\subsubsection{Making the size visible}

\begin{lemma}\label{lem:r-sized}
Let $P$ be a whole counted tile set and $b,r,n,h,w,V\in\mathbb N$ with $\mathrm{Fits}_P(b,r,n)$, $\mathrm{Size}_P(h,w,V)$ and $V\le2^r$. Then there is a whole counted tile set $P_1$ with $\mathrm{Fits}_{P_1}(b,r+4,n)$, $\kappa_{P_1}(t)(2)=-1$ for every tile $t$, $\sigma_{P_1}(2)=V$, and $\mathrm{val}_{P_1}(h,w,x)=\mathrm{val}_P(h,w,x)$ for all $x$.
\end{lemma}
\begin{proof}
Let $P_1$ have the same box as $P$, with $\kappa_{P_1}(t)=\mathrm{push}(0,0,-1,0;\kappa_P(t))$ and $\sigma_{P_1}=\mathrm{push}(0,0,V,0;\sigma_P)$. Then $\kappa_{P_1}(t)(2)=-1$ and $\sigma_{P_1}(2)=V$. Wholeness is inherited, as $\mathrm{push}(0,0,d,0;c)(0)=c(0)$.

\emph{Fits.} (F1) holds with $2^{r+4}\ge2^r$, and (F2)--(F4) are unchanged. For (F5) apply Lemma~\ref{lem:r-push}(c) with $X=2^r$, $Y=2^{r+4}$: $2^r+0\le2^{r+4}$, $|-1|=1\le2^{r+4}$ and $0\le2^{r+4}$. For (F6) use the same lemma with $|V|\le2^r\le2^{r+4}$. (F7) and (F8) for $j\ge r+4$ follow from Lemma~\ref{lem:r-push}(d).

\emph{Values.} The two counted tile sets have the same box, hence the same fillings. Fix a filling $(y,R)$ and put $c=\sum_i\overline\kappa_P(R_i)$. By Lemma~\ref{lem:r-push}(a),
\[
\overline\kappa_{P_1}(R_i)=\mathrm{push}(0,0,V,0;\sigma_P)+\sum_{t\in R_i}\mathrm{push}(0,0,-1,0;\kappa_P(t))=\mathrm{push}(0,0,V-|R_i|,0;\overline\kappa_P(R_i)),
\]
and summing over $i$ gives $\sum_i\overline\kappa_{P_1}(R_i)=\mathrm{push}(0,0,D,0;c)$ with $D=2^hV-\sum_i|R_i|$. By Lemma~\ref{lem:r-push}(b) and $\mathrm{Size}_P(h,w,V)$ (which gives $D\ge0$ when $c\ge0$),
\[
\mathrm{push}(0,0,D,0;c)\ge0\iff(c\ge0\ \wedge\ D\ge0)\iff c\ge0,
\]
and then both weights equal $(-1)^{c(1)}2^{-c(0)}$, as $\mathrm{push}(0,0,D,0;c)(j)=c(j)$ for $j=0,1$. Hence $\mathrm{wt}(\sum_i\overline\kappa_{P_1}(R_i))=\mathrm{wt}(\sum_i\overline\kappa_P(R_i))$ for every filling, and the two values agree.
\end{proof}

\subsubsection{One round}

\begin{proposition}\label{prop:r-core}
Let $p\in\mathbb N$ and assume the trees claim modulo $p$, the cut claim and the draw claim. There is $C_1\in\mathbb N$ such that for every $g\in\mathbb N$ there is $G\in\mathbb N$ with the following property. Let $h,w,r,n,V\in\mathbb N$, put $b=b_{h,w}$, and let $P$ be a counted tile set such that
\begin{enumerate}[label=(H\arabic*)]
\item\label{it:r-h1} $h\ge1$ and $r\ge1$;
\item\label{it:r-h2} $Gr^2\le n$;
\item\label{it:r-h3} $C_1b\le V\le2^r$;
\item\label{it:r-h4} $\mathrm{Fits}_P(b,r,n)$ and $3|T_P|+2\le2^n$;
\item\label{it:r-h5} $P$ is whole, $\kappa_P(t)(2)=-1$ for every tile $t$, and $\sigma_P(2)=gV$.
\end{enumerate}
Then there is a whole counted tile set $P''$ with $\mathrm{Fits}_{P''}(b,r+G,C_1n)$ and $\mathrm{Size}_{P''}(h,w,V)$, such that $\mathrm{val}_{P''}(h,w,x)\equiv\mathrm{val}_P(h,w,x)\pmod{(p:\mathbb R)}$ for all $x$.
\end{proposition}
\begin{proof}
Let $C\ge1$ be the constant of the trees claim and put $C_1=4C+2$. Fix $g$. Let $Q$ be given by the cut claim for the parameter $g'=2C(g+1)$, and let $n_0$ be given by the trees claim for this $Q$. Put
\[
G=n_0+5Q+CQ+CQ^2.
\]
Let $h,w,r,n,V,P$ satisfy (H1)--(H5).

\emph{Step 0: elementary consequences.} Since $r\ge1$, $G\le Gr^2\le n$; in particular $n_0\le n$, $5Q\le n$, $Q\le G$ and $CQ\le G\le n<2^n$. Also $1\le h^3\le b\le C_1b\le V\le2^r$. From (H4), $2^n\ge3|T_P|+2\ge2$. Also $G2^r\le2^G2^r=2^{r+G}$, since $G<2^G$.

\emph{Step 1: cutting.} Let $Z=\{\kappa_P(t):t\in T_P\}$. Apply the cut claim (with parameter $g'$ and constant $Q$) to $P$, $b$, $M=2^r$, $m=2^n$ and $Z$. Its hypotheses hold: $b\ge1$, (F1), (F3), $\kappa_P(t)\in Z$, and $3|T_P|+2\le2^n$. We obtain $S$, $\varpi$, $(F_s)_{s\in T_S}$ satisfying (C1)--(C5) with $M=2^r$, $m=2^n$, $g=g'$.

\emph{Step 2: $|T_S|\le2^n$.} By Lemma~\ref{lem:r-cardcounts}, $|Z|\le2^{(r+2)r}$, and $b\le2^r\le2^{(r+2)r}$. Hence
\[
2^r+b+|Z|+1\le3\cdot2^{(r+2)r}+1\le4\cdot2^{(r+2)r}=2^{(r+2)r+2}.
\]
For $r\ge1$, $5r^2-((r+2)r+2)=2(2r+1)(r-1)\ge0$. By (C2), $5Q\le G$ and (H2),
\[
|T_S|\le2^{((r+2)r+2)Q}\le2^{5r^2Q}\le2^{Gr^2}\le2^n.
\]

\emph{Step 3: trees.} Let $s\in T_S$. By (C3), $\ell_s\ge1$ and $F_s$ is a patch of type $(2^n,Q,\ell_s)$, and $n\ge n_0$, so the trees claim gives $a_s\le2^{Cn}$ and $N_{s,0},\ldots,N_{s,a_s-1}$ with $\mathrm{Plane}_{2^{Cn}}(C\ell_s,\ell_s,N_{s,i})$ for all $i$, and
\begin{equation}\label{eq:r-treecong}
\textstyle\sum_{i<a_s}N_{s,i}(ys)\equiv F_s(ys)\pmod p\qquad\text{for every list $ys$ below }(2^n,\ell_s).
\end{equation}
Also $\ell_s\le Q$, since $\ell_s+q\le Q$ for some $q\in\mathbb N$ by the patch property.

\emph{Step 4: drawing.} Let $\Theta=\{(s,i):s\in T_S,\ i<a_s\}$, a finite set with $|\Theta|=\sum_sa_s\le|T_S|\,2^{Cn}\le2^n2^{Cn}$. Put $\mathrm{sh}(s,i)=s$, $\mathrm{ct}(s,i)=\Sigma\varpi(s)$, $k(s,i)=C\ell_s$ and $N_{(s,i)}=N_{s,i}$. Apply the draw claim to $S$, $b$, $M=Q2^r$, $m=2^n$, $m'=2^{Cn}$, $K=CQ$ and these data. Its hypotheses hold: $b\ge1$; $2\le2^n\le2^{Cn}$ since $C\ge1$; (C1) gives goodness with $QM$ replaced by $Q2^r$, and tightness; $k(s,i)=C\ell_s\le CQ$; and $\mathrm{Plane}_{2^{Cn}}(C\ell_s,\ell_s,N_{s,i})$.

We obtain $P'$ and $c$ satisfying (D1)--(D5) with $KM=CQ\cdot Q2^r$. Let $P''$ be the counted tile set with the box $P'$, count $\kappa_{P''}=c$ and start $\sigma_{P''}=\sigma_P$.

\emph{Step 5: coordinates of $c$.} If $j\in\mathbb N$, $z\in\mathbb Z$ and $\kappa_P(t)(j)=z$ for all $t\in T_P$, then $(\Sigma\varpi(s))(j)=|\varpi(s)|\,z$ for every $s$, as all elements of $\varpi(s)$ lie in $Z$ by (C3). With (D3) we obtain:
\begin{enumerate}[label=(\roman*)]
\item if $\kappa_P(t)(j)=0$ for all $t$, then $c(t)(j)=0$ for all $t\in T_{P'}$;
\item for every $s$, $(\Sigma\varpi(s))(2)=-|\varpi(s)|$, by (H5);
\item $|c(t)(j)|\le Q2^r$ for all $t,j$: either $c(t)=0$, or $c(t)=\Sigma\varpi(s)$ is a sum of $|\varpi(s)|\le Q$ counts of $P$, each of absolute value $\le2^r$ at $j$ by (F5).
\end{enumerate}

\emph{Step 6: $\mathrm{Fits}_{P''}(b,r+G,C_1n)$.}
(F1): By (D1), every diagram has at most $CQ\cdot Q2^r\le G2^r\le2^{r+G}$ tiles (as $CQ^2\le G$), and the disc condition is part of (D1).
(F2) and (F3): by (D1) and (D3).
(F4): by (D2), Step 4, $CQ\le2^n$ and Step 2,
\[
|T_{P'}|\le|\Theta|\cdot CQ\cdot2^{3Cn}\le2^n2^{Cn}\cdot2^n\cdot2^{3Cn}=2^{(4C+2)n}=2^{C_1n}.
\]
(F5): by Step 5(iii), $|c(t)(j)|\le Q2^r\le G2^r\le2^{r+G}$.
(F6) and (F8): $\sigma_{P''}=\sigma_P$, and Lemma~\ref{lem:r-mono}(a) applied to $\mathrm{Fits}_P(b,r,n)$ gives these properties with $r+G$.
(F7): if $j\ge r+G\ge r$, then $\kappa_P(t)(j)=0$ for all $t$ by (F7) for $P$, so $c(t)(j)=0$ by Step 5(i).

\emph{Step 7: wholeness.} $\sigma_{P''}(0)=\sigma_P(0)=0$, and $c(t)(0)=0$ by Step 5(i), since $P$ is whole.

\emph{Step 8: $\mathrm{Size}_{P''}(h,w,V)$.} Let $(y,R)\in\mathrm{Fill}_{P''}(h,w,x)$, so $R_i\in\mathcal D_{P'}(\mathrm{lw}_b(\xi_{x,y,i}))$. We first show, for each $i$,
\begin{equation}\label{eq:r-key}
2(g+1)|R_i|+\overline\kappa_{P''}(R_i)(2)\le2(g+1)V.
\end{equation}
By (D4) there is a multiset $\Gamma$ of tags with
\[
    D=\{\mathrm{sh}(\theta)\}_{\theta\in\Gamma}\in\mathcal D_S(\mathrm{range}(b)),
\]
$\sum_{t\in R_i}c(t)=\sum_{\theta\in\Gamma}\mathrm{ct}(\theta)$ and $|R_i|\le\sum_{\theta\in\Gamma}k(\theta)$. Put $X=\sum_{(s,i')\in\Gamma}\ell_s$ and $Y=\sum_{(s,i')\in\Gamma}|\varpi(s)|$. Then:
\begin{itemize}
\item (C4) for $D$ gives $2C(g+1)X\le Y+2C(g+1)b$;
\item Step 5(ii) gives $\bigl(\sum_{\theta\in\Gamma}\mathrm{ct}(\theta)\bigr)(2)=-Y$, so $\overline\kappa_{P''}(R_i)(2)=\sigma_P(2)-Y=gV-Y$;
\item $|R_i|\le\sum_{\theta\in\Gamma}k(\theta)=CX$;
\item $2Cb\le(4C+2)b\le V$ by (H3).
\end{itemize}
Adding the first inequality, $2(g+1)$ times the third, $(g+1)$ times the fourth, and $0\le V$ gives
\[
2C(g+1)X+2(g+1)|R_i|+2C(g+1)b\le Y+2C(g+1)b+2C(g+1)X+(g+1)V+V,
\]
that is, $2(g+1)|R_i|-Y\le(g+2)V$; adding $gV$ and using $\overline\kappa_{P''}(R_i)(2)=gV-Y$ gives \eqref{eq:r-key}. Summing \eqref{eq:r-key} over $i\in[2^h]$,
\[
\textstyle2(g+1)\sum_i|R_i|+\bigl(\sum_i\overline\kappa_{P''}(R_i)\bigr)(2)\le2^h\cdot2(g+1)V.
\]
If $\sum_i\overline\kappa_{P''}(R_i)\ge0$, the second term on the left is $\ge0$, so $\sum_i|R_i|\le2^hV$ after division by $2(g+1)>0$.

\emph{Step 9: values.} Write $S^\ast=S^{(2^n)}$, a box over $\mathbb N\times\mathbb N$. For $t\in T_{S^\ast}$ put $\gamma(t)=\Sigma\varpi(\bar t)$, $F(t)=F_{\bar t}(u(t))$ and $F'(t)=\sum_{i<a_{\bar t}}N_{\bar t,i}(u(t))$. Since $u(t)\in[2^n]^{\ell_{\bar t}}$ is below $(2^n,\ell_{\bar t})$, \eqref{eq:r-treecong} gives $F'(t)\equiv F(t)\pmod p$.

By the identity $(\Sigma\varpi(s))(j)=|\varpi(s)|\,z$ of Step 5 with $j=z=0$ (wholeness of $P$), $\gamma(t)(0)=0$. Every $\mathcal D_{S^\ast}(\mathrm{lw}_b(\eta))$ is finite: by Lemma~\ref{lem:r-expand} and (C1) its elements have at most $Q2^r$ tiles, and Lemma~\ref{lem:r-finite} applies. Put $c_0=2^h\sigma_P$; then $c_0(0)=0$.

For every $\eta$, (C5) and the definition of the contraction give
\[
\mathrm{tot}_P(\mathrm{lw}_b(\eta),t\mapsto[\kappa_P(t)])=\mathrm{tot}_{S^\ast}(\mathrm{lw}_b(\eta),t\mapsto F(t)[\gamma(t)]).
\]
Likewise (D5) gives
\[
\begin{aligned}
 &\mathrm{tot}_{P'}(\mathrm{lw}_b(\eta),t\mapsto[c(t)])\\
 &\quad=\mathrm{tot}_{S^\ast}\Bigl(\mathrm{lw}_b(\eta),t\mapsto\sum_{(s,i):\,s=\bar t}N_{s,i}(u(t))\,[\Sigma\varpi(s)]\Bigr)\\
 &\quad=\mathrm{tot}_{S^\ast}(\mathrm{lw}_b(\eta),t\mapsto F'(t)[\gamma(t)]),
\end{aligned}
\]
since the tags with shape $\bar t$ are exactly the $(\bar t,i)$, $i<a_{\bar t}$. Taking $\eta=\xi_{x,y,i}$, multiplying over $i$ and summing over $y$ shows
\[
\Phi_P(h,w,x;[\kappa_P])=\Phi_{S^\ast}(h,w,x;F[\gamma])\quad\text{and}\quad\Phi_{P'}(h,w,x;[c])=\Phi_{S^\ast}(h,w,x;F'[\gamma]).
\]
By (F1) for $P$ and (D1) for $P''$, Lemma~\ref{lem:r-framesum}(b) applies to both counted tile sets, whose starts both equal $\sigma_P$. Lemma~\ref{lem:r-modeqframe} then gives
\[
\mathrm{val}_{P''}(h,w,x)=\mathrm{ev}_{c_0}\Phi_{S^\ast}(h,w,x;F'[\gamma])\equiv\mathrm{ev}_{c_0}\Phi_{S^\ast}(h,w,x;F[\gamma])=\mathrm{val}_P(h,w,x)\pmod{(p:\mathbb R)}.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:r-round}
Let $p\in\mathbb N$. The trees claim modulo $p$, the cut claim and the draw claim together imply the round claim modulo $p$.
\end{proposition}
\begin{proof}
Let $C_1$ be as in Proposition~\ref{prop:r-core} and put $C=2C_1$. Given $g$, let $G$ be the constant of Proposition~\ref{prop:r-core} for $g$, and put $K=2G+g+4$. Let $h,w,r,n,V,P$ satisfy the hypotheses of the round claim with these $C,K$, and put $b=b_{h,w}$. Since $r\ge K\ge4$, $4\le r\le r^3\le n$.

By Lemma~\ref{lem:r-mono}(a), $\mathrm{Fits}_P(b,g+r,n)$. Also $gV\le2^g2^r=2^{g+r}$. Lemma~\ref{lem:r-sized}, applied with $gV$ in place of $V$ and $g+r$ in place of $r$, gives a whole $P_1$ with $\mathrm{Fits}_{P_1}(b,g+r+4,n)$, $\kappa_{P_1}(t)(2)=-1$, $\sigma_{P_1}(2)=gV$ and $\mathrm{val}_{P_1}=\mathrm{val}_P$.

We apply Proposition~\ref{prop:r-core} to $P_1$ with $r_1=g+r+4$ and $n_1=2n$, and check (H1)--(H5).
(H1): $h\ge1$ and $r_1\ge1$.
(H2): from $K\le r$ we get $g+4\le r$ and $2G\le r$. Hence $r_1\le2r$ and $Gr_1^2\le4Gr^2=2(2G)r^2\le2r^3\le2n=n_1$.
(H3): $C_1b\le2C_1b=Cb\le V\le2^r\le2^{r_1}$.
(H4): $\mathrm{Fits}_{P_1}(b,r_1,2n)$ by Lemma~\ref{lem:r-mono}(a). Since $|T_{P_1}|\le2^n$ and $n\ge3$,
\[
    3|T_{P_1}|+2\le3\cdot2^n+2\le8\cdot2^n=2^{n+3}\le2^{2n}.
\]

(H5): as constructed.
Proposition~\ref{prop:r-core} gives a whole $P'$ with $\mathrm{Fits}_{P'}(b,r_1+G,C_1n_1)$, $\mathrm{Size}_{P'}(h,w,V)$ and
\[
    \mathrm{val}_{P'}\equiv\mathrm{val}_{P_1}=\mathrm{val}_P\pmod{(p:\mathbb R)}.
\]
Finally $r_1+G=g+r+4+G\le r+K$ and $C_1n_1=Cn$, so $\mathrm{Fits}_{P'}(b,r+K,Cn)$ by Lemma~\ref{lem:r-mono}(a).
\end{proof}

\subsubsection{Iterating the round}

\begin{proposition}\label{prop:r-compress}
Let $p\in\mathbb N$ and assume the round claim modulo $p$. For every $K\in\mathbb N$ there is $t_1$ such that for all $t\ge t_1$ the following holds. Let $h,w,n\in\mathbb N$, put $b=b_{h,w}$, and let $P$ be a whole counted tile set with
\[
h=16^t,\quad 2^t\le n\le h,\quad b\le2^{Kt},\quad\mathrm{Fits}_P(b,Kt,n).
\]
Then there is a whole counted tile set $P'$ with $\mathrm{Fits}_{P'}(b,h,2^tn)$ and $\mathrm{Size}_{P'}(h,w,hb)$, such that $\mathrm{val}_{P'}(h,w,x)\equiv\mathrm{val}_P(h,w,x)\pmod{(p:\mathbb R)}$ for all $x$.
\end{proposition}
\begin{proof}
Let $C$ be the constant of the round claim. Put $c=C+1$, so that $c\ge1$ and $C\le2^c$. Let $\gamma=2^{2Kc}$, and let $G$ be the constant given by the round claim for $g=\gamma$. By Lemma~\ref{lem:r-twopow}, choose $t_1\ge c+C+G+1$ such that $((3K+5+G)t)^3\le2^t$ for all $t\ge t_1$. Fix $t\ge t_1$ and $h,w,n,P$ as in the statement.

\emph{Preliminaries.} $h=16^t=2^{4t}$, $t<2^t\le n$, and $b\ge h^3\ge1$, so $h\le hb$. Let $\rho=\lfloor t/c\rfloor$; as $t\ge c$, $\rho\ge1$ and $c\rho\le t<c(\rho+1)\le2c\rho$, so
\[
c\rho\le t\le2c\rho,\qquad\rho\le c\rho\le t.
\]
Moreover $C\le t<2^t\le h$ and $G\le t$.

\emph{Claim.} For all $i,j\in\mathbb N$ with $i+j=\rho$ there is a whole counted tile set $P_i$ with
\[
\mathrm{Fits}_{P_i}\bigl(b,(3K+5)t+Gi,\,2^{ci}n\bigr),\qquad\mathrm{Size}_{P_i}(h,w,\gamma^jhb),\qquad\mathrm{val}_{P_i}\equiv\mathrm{val}_P\pmod{(p:\mathbb R)}.
\]
Induction on $i$.

\emph{Base case $i=0$, $j=\rho$.} Take $P_0=P$. Since $Kt\le(3K+5)t$, Lemma~\ref{lem:r-mono}(a) gives $\mathrm{Fits}_P(b,(3K+5)t,n)$. By Lemma~\ref{lem:r-mono}(c), $\mathrm{Size}_P(h,w,2^{Kt})$. Since $Kt\le2Kc\rho$, we have
\[
    2^{Kt}\le2^{2Kc\rho}=\gamma^\rho\le\gamma^\rho hb,
\]
so Lemma~\ref{lem:r-mono}(b) gives $\mathrm{Size}_P(h,w,\gamma^\rho hb)$. The congruence is trivial.

\emph{Induction step.} Let $(i+1)+j=\rho$. The induction hypothesis at $(i,j+1)$ gives $P_i$ with $\mathrm{Fits}_{P_i}(b,r_i,n_i)$, where $r_i=(3K+5)t+Gi$ and $n_i=2^{ci}n$, together with $\mathrm{Size}_{P_i}(h,w,\gamma\cdot V_j)$, where $V_j=\gamma^jhb$, and wholeness. We apply the round claim with $g=\gamma$ to $h,w,r_i,n_i,V_j,P_i$, and check its hypotheses.
\begin{itemize}
\item $h\ge1$.
\item $G\le t\le r_i$.
\item $r_i^3\le n_i$: since $i\le\rho\le t$, $r_i\le(3K+5+G)t$, so $r_i^3\le((3K+5+G)t)^3\le2^t\le n\le2^{ci}n=n_i$.
\item $Cb\le V_j$: $C\le h$, so $Cb\le hb\le\gamma^jhb$.
\item $V_j\le2^{r_i}$: since $j\le\rho$, $cj\le c\rho\le t$. With $h=2^{4t}$ and $b\le2^{Kt}$,
\[
V_j=2^{2Kcj}\,h\,b\le2^{2Kt+4t+Kt}=2^{(3K+4)t}\le2^{r_i}.
\]
\item $\mathrm{Fits}_{P_i}(b,r_i,n_i)$, $\mathrm{Size}_{P_i}(h,w,\gamma V_j)$, and $P_i$ is whole.
\end{itemize}
The round claim gives a whole $P_{i+1}$ with $\mathrm{Fits}_{P_{i+1}}(b,r_i+G,Cn_i)$, $\mathrm{Size}_{P_{i+1}}(h,w,V_j)$ and
\[
    \mathrm{val}_{P_{i+1}}\equiv\mathrm{val}_{P_i}\equiv\mathrm{val}_P.
\]
Now $r_i+G=(3K+5)t+G(i+1)$ and $Cn_i\le2^c2^{ci}n=2^{c(i+1)}n$, so Lemma~\ref{lem:r-mono}(a) gives the claim for $(i+1,j)$.

\emph{Conclusion.} The claim with $i=\rho$, $j=0$ gives a whole $P'=P_\rho$ with $\mathrm{Fits}_{P'}(b,(3K+5)t+G\rho,2^{c\rho}n)$, $\mathrm{Size}_{P'}(h,w,hb)$ and the congruence. Finally,
\[
(3K+5)t+G\rho\le(3K+5+G)t\le((3K+5+G)t)^3\le2^t\le n\le h
\]
(as $u\le u^3$ for $u\in\mathbb N$), and $2^{c\rho}n\le2^tn$. Lemma~\ref{lem:r-mono}(a) gives $\mathrm{Fits}_{P'}(b,h,2^tn)$.
\end{proof}

\paragraph{Remarks on the hypotheses.} (1) Proposition~\ref{prop:r-core} has no hypothesis $n\le2^r$, and the round claim of Definition~\ref{def:r-round} has neither $n\le2^r$ nor $K\le V$. The congruence modulo $p$ replaces the approximate agreement used in a variant of the round claim with real error terms; that variant is not treated here. (2) In Proposition~\ref{prop:r-compress} the hypothesis $n\le h$ is used only in the final inequality $2^t\le h$ and in $C\le h$, both of which also follow from $h=2^{4t}$ and $t<2^t$. (3) No step above uses a property of $\mathrm{Disc}$, of $\mathrm{Plane}$ or of patches beyond the inequality $\ell\le Q$ for a patch of type $(m,Q,\ell)$.

\subsection{Drawing plane networks: the draw and contraction claims}\label{sec:d-draw}

\sectionopening{In this subsection, we show how to contract a connected part of a disc and how to realize the plane networks of Section~\ref{sec:r-round} by tiles with at most three ports.}

This subsection proves the draw claim of Definition~\ref{def:r-draw}, used as a hypothesis in \S\ref{sec:r-round} (Proposition~\ref{prop:d-draw}), and the contraction claim, stated in Definition~\ref{def:d-contract} (Proposition~\ref{prop:d-contract}). We use the conventions of \S\ref{sec:r-round} and its notions of ports, nets, discs, boxes, diagrams, expansions and plane networks (Definitions~\ref{def:r-net}, \ref{def:r-disc}, \ref{def:r-box}, \ref{def:r-expand}, \ref{def:belowR}, \ref{def:planeR}), and the semiring $\mathbb N[\mathcal C]$ of Definition~\ref{def:r-counter}. Unlike \S\ref{sec:r-round}, the arguments below use the definition of the condition $\mathrm{Disc}$.

\paragraph{Conventions.} For a port $d=(e,\epsilon)$ we write $\mathrm{lb}(d)=e$ for its symbol. A list is identified, where a multiset is needed, with the multiset of its entries; ``$d\in v$'' means that $d$ is an entry of the list $v$. Juxtaposition $u\,v$ denotes concatenation of lists, and $\mathrm{rev}(v)$ is the reversed list. For a list $B=(d_1,\dots,d_k)$ of ports put
\[
    \overline B=(d_k^\vee,\dots,d_1^\vee)=\mathrm{rev}(d_1^\vee,\dots,d_k^\vee).
\]

For a multiset $D$ of ports, $D^\vee$ is its image under $d\mapsto d^\vee$. For a net $G$ and lists $v,w$ we write $\{v\}+G$ and $\{v,w\}+G$ for the net obtained by adding the vertex $v$ (resp.\ the vertices $v,w$) to $G$; $G+H$ is the multiset sum of nets. Thus $\partial(\{v\}+G)=v+\partial G$ and $\partial(G+H)=\partial G+\partial H$. For a map $f:W\to W'$ and a port $d=(e,\epsilon)$ over $W$ put $f_*d=(f(e),\epsilon)$; $f_*$ is applied entrywise to lists, elementwise to multisets of ports, and vertexwise to nets, so $\partial(f_*G)=f_*\partial G$ and $(f_*d)^\vee=f_*(d^\vee)$.

A multiset ``has no repeated element'' if every element has multiplicity at most $1$. For nets $q',q$ we write $q'\le q$ if $q'$ is a submultiset of $q$.

\subsubsection{Balanced multisets, runs and flat nets}

\begin{definition}\label{def:d-bal}
Let $W$ be a set.
\begin{enumerate}[label=(\alph*)]
\item A multiset $D$ of ports over $W$ is \emph{balanced} if $D^\vee=D$. Thus a net $G$ is paired if and only if $\partial G$ is balanced.
\item For $f:W\to\mathbb F_2$ and a list $v$ of ports put $\langle f,v\rangle=\sum_{d\in v}f(\mathrm{lb}(d))\in\mathbb F_2$.
\item For $\varphi:W\times\{0,1\}\to\mathbb F_2$, $a,b\in\mathbb F_2$ and a list $v=(d_1,\ldots,d_k)$ of ports, write $\mathrm{Run}_\varphi(a,v,b)$ (\emph{$\varphi$ runs from $a$ to $b$ along $v$}) if some $a_0,\ldots,a_k\in\mathbb F_2$ satisfy
\[
 a_0=a,\qquad a_k=b,\qquad
 (\varphi(d_i),\varphi(d_i^\vee))=(a_{i-1},a_i)\quad(1\le i\le k).
\]
For $k=0$ this reduces to $a=b$. By Definition~\ref{def:r-disc}(c), $v$ turns under $\varphi$ if and only if $\mathrm{Run}_\varphi(a,v,a)$ for some $a$ (for $k>0$: $a=\varphi(d_1)$, $a_i=\varphi(d_i^\vee)$, $1\le i\le k$).
\item A net $G$ over $W$ is \emph{flat} if every cycle of $G$ is a boundary of $G$ (Definition~\ref{def:r-disc}(b),(c)). Thus condition (v) of Definition~\ref{def:r-disc}(d) says that $\{o(\lambda)\}+G$ is flat.
\item For a net $G$, $\mathrm{loose}(G)=\{d\in\partial G:d^\vee\notin\partial G\}$, the submultiset of $\partial G$ with multiplicities as in $\partial G$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:d-bal}
Let $D,I$ be multisets of ports over $W$.
\begin{enumerate}[label=(\alph*)]
\item If $D$ is balanced, $d\in D$ and $\mathrm{lb}(d')=\mathrm{lb}(d)$, then $d'\in D$.
\item If $I$ is balanced, then $D+I$ is balanced if and only if $D$ is.
\item If $D$ is balanced and $U\subseteq W$, then $D_U=\{d\in D:\mathrm{lb}(d)\in U\}$ is balanced.
\item If $U\subseteq W$, $\mathrm{lb}(d)\notin U$ for $d\in D$ and $\mathrm{lb}(d)\in U$ for $d\in I$, then $D+I$ is balanced if and only if $D$ and $I$ are both balanced.
\item $I+I^\vee$ is balanced.
\item Let $f:W\to W'$. If $D$ is balanced, so is $f_*D$. If $f$ is injective and $f_*D$ is balanced, so is $D$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Two ports with the same symbol are equal or mates, so $d'\in\{d,d^\vee\}$, and $d^\vee\in D^\vee=D$. (b) $(D+I)^\vee=D^\vee+I^\vee=D^\vee+I$, and $D^\vee+I=D+I$ if and only if $D^\vee=D$. (c) Mates have the same symbol, so $(D_U)^\vee=(D^\vee)_U=D_U$. (d) If $D+I$ is balanced, then by (c) so is $(D+I)_U=I$, and then $D$ is balanced by (b). The converse is (b). (e) $(I+I^\vee)^\vee=I^\vee+I$. (f) $(f_*D)^\vee=f_*(D^\vee)$; if $f$ is injective, so are $d\mapsto f_*d$ and the induced map on multisets, and $f_*(D^\vee)=f_*D$ implies $D^\vee=D$.
\end{proof}

\begin{lemma}\label{lem:d-run}
Let $\varphi,\psi:W\times\{0,1\}\to\mathbb F_2$, $f:W\to\mathbb F_2$, $a,b,c\in\mathbb F_2$, and let $u,v$ be lists of ports over $W$.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Run}_\varphi(a,u\,v,c)$ if and only if $\mathrm{Run}_\varphi(a,u,b)$ and $\mathrm{Run}_\varphi(b,v,c)$ for some $b$.
\item If $\mathrm{Run}_\varphi(a,v,b)$ and $\psi(d')=\varphi(d')$ for every port $d'$ whose symbol occurs in $v$, then $\mathrm{Run}_\psi(a,v,b)$.
\item For $g:W'\to W$ and a list $v'$ over $W'$: $\mathrm{Run}_\varphi(a,g_*v',b)$ if and only if $\mathrm{Run}_{\varphi\circ g_*}(a,v',b)$.
\item If $\mathrm{Run}_\varphi(a,v,b)$, then $\mathrm{Run}_\varphi(b,\overline v,a)$.
\item If $\mathrm{Run}_\varphi(a,v,b)$ and $f(\mathrm{lb}(d))=\varphi(d)+\varphi(d^\vee)$ for every $d\in v$, then $b=a+\langle f,v\rangle$.
\item Let $\Pi$ be a set of ports and let $v_\Pi$ be the list of entries of $v$ lying in $\Pi$, in their order. If $\mathrm{Run}_\varphi(a,v,b)$ and $\varphi(d^\vee)=\varphi(d)$ for every entry $d\notin\Pi$ of $v$, then $\mathrm{Run}_\varphi(a,v_\Pi,b)$.
\item If the symbols of the entries of $v$ are pairwise distinct, then for every $a$ there is $\psi$ with $\mathrm{Run}_\psi(a,v,a+\langle f,v\rangle)$ and $f(e)=\psi(e,0)+\psi(e,1)$ for every $e\in W$.
\end{enumerate}
Moreover $\langle f,u\,v\rangle=\langle f,u\rangle+\langle f,v\rangle$ and
\[
    \langle f,\overline v\rangle=\langle f,\mathrm{rev}(v)\rangle=\langle f,v\rangle.
\]
\end{lemma}
\begin{proof}
Write $v=(d_1,\dots,d_k)$. (a) A sequence $a_0,\dots,a_{|u|+k}$ for $\mathrm{Run}_\varphi(a,u\,v,c)$ splits at index $|u|$ into sequences for $\mathrm{Run}_\varphi(a,u,b)$ and $\mathrm{Run}_\varphi(b,v,c)$ with $b=a_{|u|}$, and conversely two such sequences glue. (b) The conditions only involve $\varphi$ at the ports $d_i,d_i^\vee$, whose symbols occur in $v$. (c) The $i$-th entry of $g_*v'$ is $g_*d'_i$, and $(g_*d'_i)^\vee=g_*(d_i'^\vee)$, so the defining conditions coincide. (d) Let $a_0,\dots,a_k$ be as in the definition of $\mathrm{Run}_\varphi(a,v,b)$. The $i$-th entry of $\overline v$ is $d_{k+1-i}^\vee$, and $\varphi(d_{k+1-i}^\vee)=a_{k+1-i}$, $\varphi((d_{k+1-i}^\vee)^\vee)=\varphi(d_{k+1-i})=a_{k-i}$; so the reversed sequence $a_k,a_{k-1},\dots,a_0$ gives $\mathrm{Run}_\varphi(b,\overline v,a)$. (e) $a_i=\varphi(d_i^\vee)=\varphi(d_i)+f(\mathrm{lb}(d_i))=a_{i-1}+f(\mathrm{lb}(d_i))$ (we are in characteristic $2$), so $b=a_k=a+\sum_if(\mathrm{lb}(d_i))$. (f) Let $i_1<\dots<i_r$ be the indices with $d_{i}\in\Pi$, and $i_0=0$. If $d_i\notin\Pi$ then
\[
    a_i=\varphi(d_i^\vee)=\varphi(d_i)=a_{i-1}.
\]
Hence $a_{i_s-1}=a_{i_{s-1}}$ for $1\le s\le r$ and $a_k=a_{i_r}$. Thus the subsequence $a_0,a_{i_1},\dots,a_{i_r}$ gives $\mathrm{Run}_\varphi(a,v_\Pi,b)$: $\varphi(d_{i_s})=a_{i_s-1}=a_{i_{s-1}}$ and $\varphi(d_{i_s}^\vee)=a_{i_s}$. (g) Let $e_i=\mathrm{lb}(d_i)$ and $a_i=a+\sum_{1\le j\le i}f(e_j)$. The $2k$ ports $d_i,d_i^\vee$ are pairwise distinct, since the $e_i$ are distinct and $d\ne d^\vee$. Define $\psi(d_i)=a_{i-1}$, $\psi(d_i^\vee)=a_i$, and for $e\notin\{e_1,\dots,e_k\}$ put $\psi(e,1)=f(e)$, $\psi(e,0)=0$. Then
\[
    \psi(d_i)+\psi(d_i^\vee)=a_{i-1}+a_i=f(e_i),
\]
so $f(e)=\psi(e,0)+\psi(e,1)$ for all $e$, and the sequence $a_0,\dots,a_k$ gives $\mathrm{Run}_\psi(a,v,a_k)$ with $a_k=a+\langle f,v\rangle$. The final statement holds as $\langle f,v\rangle=\sum_{d\in v}f(\mathrm{lb}(d))$ and $\mathrm{lb}(d^\vee)=\mathrm{lb}(d)$.
\end{proof}

\subsubsection{Operations preserving discs}

\begin{lemma}\label{lem:d-discmap}
Let $L,E,L',E'$ be sets, $f:L'\sqcup E'\to L\sqcup E$, $\lambda'$ a list in $L'$, $\lambda$ a list in $L$, and $G$ a net over $L'\sqcup E'$. Assume that $f_*o(\lambda')=o(\lambda)$, that $\{o(\lambda')\}+G$ is paired, that no port $(l,0)$ with $l\in L'$ lies in $\partial G$, and that $\mathrm{Disc}(\lambda,f_*G)$. Then $\mathrm{Disc}(\lambda',G)$.
\end{lemma}
\begin{proof}
Put $H=\{o(\lambda')\}+G$, so that $f_*H=\{o(\lambda)\}+f_*G$, and let $\Lambda$ be the set of symbols of elements of $\partial H$.

\emph{Step 1.} For $d\in\partial H$ we have $(\mathrm{lb}(d),1)\in\partial G$: by Lemma~\ref{lem:d-bal}(a) it lies in $\partial H$, and the entries of $o(\lambda')$ have second coordinate $0$.

\emph{Step 2.} $\partial(f_*G)=f_*\partial G$ has no repeated element (condition (ii) for $f_*G$). Hence $\partial G$ has no repeated element and $d\mapsto f_*d$ is injective on the elements of $\partial G$. Consequently $f$ is injective on $\Lambda$: if $e,e'\in\Lambda$ and $f(e)=f(e')$, then $(e,1),(e',1)\in\partial G$ by Step 1 and $f_*(e,1)=f_*(e',1)$, so $e=e'$.

\emph{Step 3.} By Step 2, for every set $Y$, map $c:L'\sqcup E'\to Y$ and $z\in Y$ there is $c':L\sqcup E\to Y$ with $c'(f(e))=c(e)$ for $e\in\Lambda$ and $c'(w)=z$ for $w\notin f(\Lambda)$.

We check (i)--(v) of Definition~\ref{def:r-disc}(d) for $\lambda',G$. (i) and (iii) are hypotheses, and (ii) was shown in Step 2. (iv) The vertices of $f_*G$ are nonempty, hence so are those of $G$. Let $U\subseteq L'\sqcup E'$ be such that every vertex of $G$ has all or none of its symbols in $U$. Apply Step 3 to the indicator of $U$ with $z=0$ and let $U'$ be the set where $c'=1$; thus $f(e)\in U'\Leftrightarrow e\in U$ for $e\in\Lambda$.

The symbols of a vertex $f_*w$ of $f_*G$ are the $f(\mathrm{lb}(d))$, $d\in w$, with $\mathrm{lb}(d)\in\Lambda$; so every vertex of $f_*G$ has all or none of its symbols in $U'$. As $f_*G$ is linked, all or none of the symbols of $\partial(f_*G)$ lie in $U'$, i.e.\ all or none of the symbols of $\partial G$ lie in $U$.

(v) Let $g$ be a cycle of $H$, and let $g'$ be given by Step 3 with $z=0$. We claim that $g'$ is a cycle of $f_*H$. For a vertex $w$ of $H$, $\langle g',f_*w\rangle=\langle g,w\rangle=0$, since the symbols of $w$ lie in $\Lambda$. Let $d'=(w',\epsilon)$ be a port with $d'\notin\partial(f_*H)$. If $w'=f(e)$ with $e\in\Lambda$, say $e=\mathrm{lb}(d)$ with $d\in\partial H$, then $(e,\epsilon)\in\partial H$ by Lemma~\ref{lem:d-bal}(a), and $d'=f_*(e,\epsilon)\in f_*\partial H=\partial(f_*H)$, a contradiction.

So $w'\notin f(\Lambda)$ and $g'(w')=0$. By (v) for $f_*G$ there is $\varphi$ with $g'(\mathrm{lb}(d'))=\varphi(d')+\varphi(d'^\vee)$ for $d'\in\partial(f_*H)$, under which every vertex of $f_*H$ turns. Put $\psi=\varphi\circ f_*$. For $d\in\partial H$, $f_*d\in\partial(f_*H)$, so
\[
    g(\mathrm{lb}(d))=g'(f(\mathrm{lb}(d)))=\varphi(f_*d)+\varphi(f_*d^\vee)=\psi(d)+\psi(d^\vee).
\]
By Lemma~\ref{lem:d-run}(c), every vertex of $H$ turns under $\psi$. So $g$ is a boundary of $H$.
\end{proof}

\begin{lemma}[peeling]\label{lem:d-flatpeel}
Let $u,A,v,B$ be lists of ports over $W$ and $G$ a net over $W$. Assume that the symbols of the entries of $B$ are pairwise distinct and that no element of $\partial(\{u\,A\,v\}+G)$ has the symbol of an entry of $B$. If $\{u\,A\,v\}+G$ is flat, then so is $H'=\{u\,B\,v,\ A\,\overline B\}+G$.
\end{lemma}
\begin{proof}
Let $H=\{u\,A\,v\}+G$ and $\beta$ the set of symbols of entries of $B$. Then $\partial H'=\partial H+B+B^\vee$, and $d\in B+B^\vee\iff\mathrm{lb}(d)\in\beta$. Let $f$ be a cycle of $H'$. Its evenness at $u\,B\,v$ and at $A\,\overline B$ gives, by Lemma~\ref{lem:d-run},
\begin{equation}\label{eq:d-peel}
\langle f,u\rangle+\langle f,B\rangle+\langle f,v\rangle=0,\qquad\langle f,A\rangle=\langle f,B\rangle.
\end{equation}
Let $f_0$ agree with $f$ off $\beta$ and vanish on $\beta$. Then $f_0$ is a cycle of $H$: no symbol of $u,A,v$ is in $\beta$, so $\langle f_0,u\,A\,v\rangle=\langle f,u\rangle+\langle f,A\rangle+\langle f,v\rangle=0$ by \eqref{eq:d-peel}; the vertices of $G$ have no symbol in $\beta$ and are even for $f$; and for $d\notin\partial H$: if $\mathrm{lb}(d)\in\beta$ then $f_0(\mathrm{lb}(d))=0$; otherwise $d\notin B+B^\vee$, so $d\notin\partial H'$ and $f_0(\mathrm{lb}(d))=f(\mathrm{lb}(d))=0$.

Let $\varphi$ exhibit $f_0$ as a boundary of $H$. For $d\in\partial H$ we have $\mathrm{lb}(d)\notin\beta$, so
\[
    f(\mathrm{lb}(d))=\varphi(d)+\varphi(d^\vee).
\]
By Lemma~\ref{lem:d-run}(a) there are $a,b,c$ with $\mathrm{Run}_\varphi(a,u,b)$, $\mathrm{Run}_\varphi(b,A,c)$, $\mathrm{Run}_\varphi(c,v,a)$, and Lemma~\ref{lem:d-run}(e) gives $c=b+\langle f,A\rangle=b+\langle f,B\rangle$.

Lemma~\ref{lem:d-run}(g) gives $\psi$ with $\mathrm{Run}_\psi(b,B,c)$ and $f(e)=\psi(e,0)+\psi(e,1)$ for all $e$. Let $\chi=\psi$ on ports with symbol in $\beta$ and $\chi=\varphi$ otherwise. Then $f(\mathrm{lb}(d))=\chi(d)+\chi(d^\vee)$ for $d\in\partial H'$: by the choice of $\psi$ if $\mathrm{lb}(d)\in\beta$, and by the choice of $\varphi$ otherwise (then $d\in\partial H$).

By Lemma~\ref{lem:d-run}(b), $\mathrm{Run}_\chi(a,u,b)$, $\mathrm{Run}_\chi(b,B,c)$, $\mathrm{Run}_\chi(c,v,a)$, $\mathrm{Run}_\chi(b,A,c)$, and every vertex of $G$ turns under $\chi$. By Lemma~\ref{lem:d-run}(d), $\mathrm{Run}_\chi(c,\overline B,b)$. By Lemma~\ref{lem:d-run}(a), $\mathrm{Run}_\chi(a,u\,B\,v,a)$ and $\mathrm{Run}_\chi(b,A\,\overline B,b)$. So $f$ is a boundary of $H'$.
\end{proof}

\begin{lemma}\label{lem:d-discpeel}
Let $L,E$ be sets, $\lambda$ a list in $L$, $u,A,v,B$ lists of ports over $L\sqcup E$ and $G$ a net over $L\sqcup E$. Assume $B\ne()$, the symbols of the entries of $B$ are pairwise distinct and none lies in $L$, and no element of $\partial(\{u\,A\,v\}+G)$ has the symbol of an entry of $B$. If $\mathrm{Disc}(\lambda,\{u\,A\,v\}+G)$, then $\mathrm{Disc}(\lambda,\{u\,B\,v,\ A\,\overline B\}+G)$.
\end{lemma}
\begin{proof}
Let $H=\{u\,A\,v\}+G$, $H'=\{u\,B\,v,\,A\,\overline B\}+G$ and $\beta$ as before; $\partial H'=\partial H+(B+B^\vee)$. (i) $o(\lambda)+\partial H'=(o(\lambda)+\partial H)+(B+B^\vee)$ is balanced by Lemma~\ref{lem:d-bal}(b),(e). (ii) $\partial H$ has no repeated element; neither has $B+B^\vee$, since its elements have pairwise distinct symbols except for the pairs $d,d^\vee$, and $d\ne d^\vee$; and the two are disjoint, as symbols of $\partial H$ avoid $\beta$. (iii) No $(l,0)$, $l\in L$, lies in $\partial H$, nor in $B+B^\vee$ since $\beta\cap L=\emptyset$. (iv) $u\,B\,v$ and $A\,\overline B$ are nonempty as $B\ne()$; the vertices of $G$ are nonempty since $H$ is linked.

Let $U$ be such that each vertex of $H'$ has all or none of its symbols in $U$. Fix an entry $b_0$ of $B$ and put $P(d):\ \mathrm{lb}(d)\in U$. For $d\in u\,B\,v$, $P(d)\Leftrightarrow P(b_0)$. For $d\in u\,A\,v$: if $d\in A$ then $d$ and $b_0^\vee$ are entries of $A\,\overline B$, so $P(d)\Leftrightarrow P(b_0^\vee)\Leftrightarrow P(b_0)$; otherwise $d\in u$ or $d\in v$ and $P(d)\Leftrightarrow P(b_0)$.

Hence every vertex of $H$ has all or none of its symbols in $U$, and since $H$ is linked, $P$ is constant on $\partial H$; as $u\,A\,v$ is nonempty, this constant value is $P(b_0)$. Ports of $B+B^\vee$ have the symbol of an entry of $B$, so $P\Leftrightarrow P(b_0)$ on all of $\partial H'=\partial H+B+B^\vee$. (v) Apply Lemma~\ref{lem:d-flatpeel} with $G$ replaced by $\{o(\lambda)\}+G$: the entries of $o(\lambda)$ have symbols in $L$, hence not in $\beta$, and $\{o(\lambda),u\,A\,v\}+G$ is flat by (v) for $H$.
\end{proof}

\begin{lemma}[gluing]\label{lem:d-flatglue}
Let $u_1,u_2,v_1,v_2$ be lists of ports over $W$, $d$ a port and $G$ a net. Put $H=\{u_1\,d\,u_2,\ v_1\,d^\vee\,v_2\}+G$ and $H_0=\{u_1\,v_2\,v_1\,u_2\}+G$. If no element of $\partial H_0$ has symbol $\mathrm{lb}(d)$ and $H$ is flat, then $H_0$ is flat.
\end{lemma}
\begin{proof}
We have $\partial H=\partial H_0+\{d,d^\vee\}$. Let $f$ be a cycle of $H_0$ and let $g$ agree with $f$ except
\[
    g(\mathrm{lb}(d))=\langle f,u_1\rangle+\langle f,u_2\rangle.
\]
Then $g=f$ on all symbols of $\partial H_0$. We check that $g$ is a cycle of $H$. At $u_1\,d\,u_2$:
\[
    \langle f,u_1\rangle+g(\mathrm{lb}(d))+\langle f,u_2\rangle=0.
\]
At $v_1\,d^\vee\,v_2$:
\[
    \langle f,v_1\rangle+\langle f,u_1\rangle+\langle f,u_2\rangle+\langle f,v_2\rangle=\langle f,u_1\,v_2\,v_1\,u_2\rangle=0.
\]

At vertices of $G$, $g=f$. If $d'\notin\partial H$, then $d'\notin\{d,d^\vee\}$, so $\mathrm{lb}(d')\ne\mathrm{lb}(d)$, and $g(\mathrm{lb}(d'))=f(\mathrm{lb}(d'))=0$ since $d'\notin\partial H_0$. Let $\varphi$ exhibit $g$ as a boundary of $H$. For $d'\in\partial H_0\subseteq\partial H$,
\[
    f(\mathrm{lb}(d'))=g(\mathrm{lb}(d'))=\varphi(d')+\varphi(d'^\vee).
\]

By Lemma~\ref{lem:d-run}(a), there are $a,b$ with $\mathrm{Run}_\varphi(a,u_1,\varphi(d))$, $\mathrm{Run}_\varphi(\varphi(d^\vee),u_2,a)$, $\mathrm{Run}_\varphi(b,v_1,\varphi(d^\vee))$ and $\mathrm{Run}_\varphi(\varphi(d),v_2,b)$. By Lemma~\ref{lem:d-run}(a) again, $\mathrm{Run}_\varphi(a,u_1\,v_2\,v_1\,u_2,a)$, and the vertices of $G$ turn under $\varphi$; so $f$ is a boundary of $H_0$.
\end{proof}

\begin{lemma}[filtering]\label{lem:d-flatfilter}
Let $v$ be a list of ports, $G$ a net, and $\Pi$ a set of ports, and let $v_\Pi$ be as in Lemma~\ref{lem:d-run}(f). If no entry of $v$ lies in $\partial G$ and $\{v\}+G$ is flat, then $\{v_\Pi\}+G$ is flat.
\end{lemma}
\begin{proof}
Let $f$ be a cycle of $\{v_\Pi\}+G$. An entry $d\notin\Pi$ of $v$ is not in $\partial(\{v_\Pi\}+G)$ (it is not in $v_\Pi$, nor in $\partial G$), so $f(\mathrm{lb}(d))=0$. Hence
\[
    \langle f,v\rangle=\langle f,v_\Pi\rangle=0,
\]
and $f$ is a cycle of $\{v\}+G$ (its support condition follows from $\partial(\{v_\Pi\}+G)\subseteq\partial(\{v\}+G)$). Let $\varphi$ exhibit $f$ as a boundary of $\{v\}+G$.

Then the boundary identity holds on $\partial(\{v_\Pi\}+G)$, the vertices of $G$ turn, and for an entry $d\notin\Pi$ of $v$, $\varphi(d^\vee)=\varphi(d)+f(\mathrm{lb}(d))=\varphi(d)$; by Lemma~\ref{lem:d-run}(f), $v_\Pi$ turns under $\varphi$.
\end{proof}

\begin{lemma}\label{lem:d-existsflat}
Let $z$ be a list and $q$ a net over $W$ such that $\partial(\{z\}+q)$ has no repeated element, and assume:
\begin{itemize}
\item[(H)] for every $q'\le q$ with $q'\ne0$ there is $d\in\partial(\{z\}+q)$ with $d\notin\partial q'$ and $d^\vee\in\partial q'$.
\end{itemize}
Then there is a list $v$ whose multiset of entries is $\mathrm{loose}(\{z\}+q)$ such that, for every net $G$ over $W$ for which no element of $\partial(\{z\}+q)$ lies in $\partial G$ and $\{z\}+q+G$ is flat, the net $\{v\}+G$ is flat.
\end{lemma}
\begin{proof}
Induction on $|q|$, for all $z$ at once. If $q=0$, let $v=z_\Pi$ with $\Pi=\{d:d^\vee\notin z\}$. Its multiset of entries is $\mathrm{loose}(\{z\})$, and Lemma~\ref{lem:d-flatfilter} gives the flatness statement.

Let $q\ne0$. By (H) with $q'=q$ there is $d\in\partial(\{z\}+q)$ with $d\notin\partial q$, so $d\in z$, and $d^\vee\in\partial q$. Write $z=u_1\,d\,u_2$, let $y=v_1\,d^\vee\,v_2$ be a vertex of $q$ containing $d^\vee$, and $q=\{y\}+q_0$. Put $z'=u_1\,v_2\,v_1\,u_2$. Then
\[\partial(\{z\}+q)=\{d,d^\vee\}+\partial(\{z'\}+q_0),\]
so $\partial(\{z'\}+q_0)$ has no repeated element and contains neither $d$ nor $d^\vee$. We check (H) for $(z',q_0)$. Let $0\ne q'\le q_0$. Then $q'\le q$, and (H) gives $d'\in\partial(\{z\}+q)$ with $d'\notin\partial q'$ and $d'^\vee\in\partial q'\subseteq\partial(\{z'\}+q_0)$. If $d'\in\{d,d^\vee\}$, then $d'^\vee\in\{d,d^\vee\}$ would lie in $\partial(\{z'\}+q_0)$, which is impossible.

So $d'\in\partial(\{z'\}+q_0)$, and (H) holds for $(z',q_0)$. By induction ($|q_0|<|q|$) we get a list $v$ with entries $\mathrm{loose}(\{z'\}+q_0)$ and the flatness transfer for $(z',q_0)$.

\emph{Loose ports.} Both $\mathrm{loose}(\{z'\}+q_0)$ and $\mathrm{loose}(\{z\}+q)$ have no repeated element, so it suffices to compare memberships. Write $\partial'=\partial(\{z'\}+q_0)$. If $x\in\partial'$, then $x\notin\{d,d^\vee\}$, so $x^\vee\notin\{d,d^\vee\}$, and $x^\vee\notin\partial(\{z\}+q)$ if and only if $x^\vee\notin\partial'$. If $x\in\{d,d^\vee\}$, then $x\notin\partial'$ and $x^\vee\in\{d,d^\vee\}\subseteq\partial(\{z\}+q)$, so $x$ is loose in neither. Hence the two multisets are equal.

\emph{Flatness.} Let $G$ be as in the statement. Now
\[
    \{z\}+q+G=\{u_1\,d\,u_2,\,v_1\,d^\vee\,v_2\}+(q_0+G).
\]
No element of $\partial(\{z'\}+q_0+G)$ has symbol $\mathrm{lb}(d)$: such an element would be $d$ or $d^\vee$, which are not in $\partial(\{z'\}+q_0)$ and not in $\partial G$ by hypothesis. By Lemma~\ref{lem:d-flatglue}, $\{z'\}+q_0+G$ is flat.

No element of $\partial(\{z'\}+q_0)\subseteq\partial(\{z\}+q)$ lies in $\partial G$, so $\{v\}+G$ is flat by the induction hypothesis.
\end{proof}

\begin{lemma}\label{lem:d-exit}
Let $p,q$ be nonzero nets over $W$ such that $p+q$ is linked and $\partial(p+q)$ has no repeated element. Then there is $d\in\partial p$ with $d\notin\partial q$ and $d^\vee\in\partial q$.
\end{lemma}
\begin{proof}
The multisets $\partial p,\partial q$ are disjoint. Suppose no $d\in\partial p$ has $d^\vee\in\partial q$; then $\partial p$ and $\partial q$ have disjoint sets of symbols. Let $U$ be the set of symbols in $\partial q$. Every vertex of $q$ has all its symbols in $U$ and every vertex of $p$ has none, so, $p+q$ being linked, all or none of the symbols of $\partial(p+q)$ lie in $U$. But $p,q\ne0$ have nonempty vertices, so $\partial p$ has an element with symbol outside $U$ and $\partial q$ one with symbol in $U$; contradiction.
\end{proof}

\begin{lemma}\label{lem:d-disccontract}
Let $E$ be a set, $\lambda\ne()$ a list in $\mathbb N$, $p,G$ nets over $\mathbb N\sqcup E$ with $p\ne0$, and $v$ a list whose multiset of entries is $\mathrm{loose}(p)$. If $\mathrm{Disc}(\lambda,p+G)$ and $\{o(\lambda),v\}+G$ is flat, then $\mathrm{Disc}(\lambda,\{v\}+G)$.
\end{lemma}
\begin{proof}
By (ii), $\partial p$ and $\partial G$ have no repeated elements and are disjoint. Let $I$ be the submultiset of $\partial p$ of elements $d$ with $d^\vee\in\partial p$. Then $I^\vee$ and $I$ have no repeated element and the same members, so $I$ is balanced; and $\partial p=\mathrm{loose}(p)+I$, so $\partial(p+G)=\partial(\{v\}+G)+I$. (i) $o(\lambda)+\partial(p+G)$ is balanced, hence so is $o(\lambda)+\partial(\{v\}+G)$ by Lemma~\ref{lem:d-bal}(b). (ii), (iii) hold as $\partial(\{v\}+G)\le\partial(p+G)$. (v) is a hypothesis.

(iv) The vertices of $G$ are nonempty. If $G=0$, pick $l$ in $\lambda$. As $(l,0)\in o(\lambda)$, Lemma~\ref{lem:d-bal}(a) gives $(l,1)\in o(\lambda)+\partial p$, hence $(l,1)\in\partial p$; and $(l,0)\notin\partial p$ by (iii). So $(l,1)\in\mathrm{loose}(p)$ and $v\ne()$. If $G\ne0$, Lemma~\ref{lem:d-exit} gives $d\in\partial p$ with $d^\vee\in\partial G$, so $d^\vee\notin\partial p$, $d\in\mathrm{loose}(p)$ and $v\ne()$.

Let $U$ be such that every vertex of $\{v\}+G$ has all or none of its symbols in $U$. Let $\Lambda_p$ be the set of symbols of $\partial p$, let $\kappa$ be the statement $\exists d\in v:\ \mathrm{lb}(d)\in U$, and define $U'=U\cup\Lambda_p$ if $\kappa$ holds and $U'=U\setminus\Lambda_p$ otherwise. For $d\in v$, $\mathrm{lb}(d)\in\Lambda_p$, and $\kappa\Leftrightarrow\mathrm{lb}(d)\in U$ (as $v$ has all or none of its symbols in $U$); so $\mathrm{lb}(d)\in U'\Leftrightarrow\mathrm{lb}(d)\in U$.

For $d\in\partial G$ the same equivalence holds: trivially if $\mathrm{lb}(d)\notin\Lambda_p$; otherwise some element of $\partial p$ has symbol $\mathrm{lb}(d)$, and it is $d^\vee$ since $d\notin\partial p$; then $d=(d^\vee)^\vee\notin\partial p$, so $d^\vee\in\mathrm{loose}(p)$, i.e.\ $d^\vee\in v$, and the claim follows from the case $d^\vee\in v$ since $\mathrm{lb}(d)=\mathrm{lb}(d^\vee)$.

Now every vertex of $p+G$ has all or none of its symbols in $U'$: vertices of $p$ have all symbols in $\Lambda_p$, on which membership in $U'$ is constant; for vertices of $G$, membership in $U'$ agrees with membership in $U$. As $p+G$ is linked, all or none of the symbols of $\partial(p+G)\supseteq\partial(\{v\}+G)$ lie in $U'$, hence all or none of the symbols of $\partial(\{v\}+G)$ lie in $U$.
\end{proof}

\begin{definition}[contraction claim]\label{def:d-contract}
The \emph{contraction claim} asserts: for every set $E$ and every net $p$ over $\mathbb N\sqcup E$ there is a list $v$ of ports over $\mathbb N\sqcup E$, whose multiset of entries is $\mathrm{loose}(p)$, such that for every list $\lambda$ in $\mathbb N$ and every net $G$ over $\mathbb N\sqcup E$: if $\lambda\ne()$, $p\ne0$, $p$ is linked and $\mathrm{Disc}(\lambda,p+G)$, then $\mathrm{Disc}(\lambda,\{v\}+G)$.
\end{definition}

\begin{proposition}\label{prop:d-contract}
The contraction claim holds.
\end{proposition}
\begin{proof}
If $p=0$, or $p$ is not linked, or $\partial p$ has a repeated element, let $v$ be any list of the elements of $\mathrm{loose}(p)$; the implication is then vacuous, since $\mathrm{Disc}(\lambda,p+G)$ implies that $\partial p\le\partial(p+G)$ has no repeated element. Otherwise write $p=\{z\}+q$. We check (H) of Lemma~\ref{lem:d-existsflat}: if $0\ne q'\le q$, write $q=q'+r$; then $p=(\{z\}+r)+q'$ with both summands nonzero, and Lemma~\ref{lem:d-exit} gives $d\in\partial(\{z\}+r)\subseteq\partial p$ with $d\notin\partial q'$ and $d^\vee\in\partial q'$.

Let $v$ be given by Lemma~\ref{lem:d-existsflat}. Let $\lambda\ne()$ and $G$ with $\mathrm{Disc}(\lambda,p+G)$. Apply the flatness statement of Lemma~\ref{lem:d-existsflat} to the net $\{o(\lambda)\}+G$: no element of $\partial p$ lies in $o(\lambda)$ (by (iii), as entries of $o(\lambda)$ are $(l,0)$) or in $\partial G$ (by (ii)), and $p+\{o(\lambda)\}+G$ is flat by (v). Hence $\{v,o(\lambda)\}+G$ is flat, and Lemma~\ref{lem:d-disccontract} gives $\mathrm{Disc}(\lambda,\{v\}+G)$.
\end{proof}

\subsubsection{The semiring $\mathcal A_W$ and the closing map}
Write $\mathcal S=\mathbb N[\mathcal C]$ (Definition~\ref{def:r-counter}), a commutative semiring with monomials $[c]$ and $[0]=1$.

\begin{definition}\label{def:d-arr}
Let $W$ be a set and $\mathfrak M_W$ the commutative monoid of multisets of ports over $W$ under addition. Let $\mathcal A_W$ be the monoid semiring of $\mathfrak M_W$ over $\mathcal S$: its elements are finitely supported maps $\mathfrak M_W\to\mathcal S$, written $\sum_Ds_D\langle D\rangle$, with $\langle D\rangle\langle D'\rangle=\langle D+D'\rangle$ and $\langle0\rangle=1$.

It is a commutative $\mathcal S$-algebra. For a list $v$ of ports, $\langle v\rangle$ means $\langle D\rangle$ for the multiset $D$ of entries of $v$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{closing map} $\mathrm{cl}:\mathcal A_W\to\mathcal S$ is the $\mathcal S$-linear map with $\mathrm{cl}\langle D\rangle=1$ if $D$ is balanced and $0$ otherwise.
\item For $X\subseteq W$, $\mathrm{Off}(X)\subseteq\mathcal A_W$ is the $\mathcal S$-span of the $\langle D\rangle$ with $\mathrm{lb}(d)\notin X$ for all $d\in D$.
\item For $X\subseteq W$ and $a,b\in\mathcal A_W$ write $a\equiv_Xb$ if $\mathrm{cl}(ar)=\mathrm{cl}(br)$ for all $r\in\mathrm{Off}(X)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:d-eqv}
Let $X\subseteq Y\subseteq W$ and $a,b,c\in\mathcal A_W$.
\begin{enumerate}[label=(\alph*)]
\item $1\in\mathrm{Off}(X)$, and $\mathrm{Off}(X)$ is closed under addition, $\mathcal S$-scaling and products; hence finite products of elements of $\mathrm{Off}(X)$ lie in $\mathrm{Off}(X)$.
\item If $\mathrm{cl}(a\langle D\rangle)=\mathrm{cl}(b\langle D\rangle)$ for all $D$ without symbols in $X$, then $a\equiv_Xb$.
\item $\equiv_X$ is reflexive and transitive; if $a\equiv_Xb$ then $a\equiv_Yb$ and $sa\equiv_Xsb$ for $s\in\mathcal S$; if moreover $c\in\mathrm{Off}(X)$ then $ca\equiv_Xcb$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $1=\langle0\rangle$; $\langle D\rangle\langle D'\rangle=\langle D+D'\rangle$ has no symbol in $X$ if $D,D'$ have none, and multiplication is $\mathcal S$-bilinear. (b) Write $r=\sum_is_i\langle D_i\rangle$; by $\mathcal S$-linearity of $\mathrm{cl}$ and of multiplication,
\[
    \mathrm{cl}(ar)=\sum_is_i\mathrm{cl}(a\langle D_i\rangle),
\]
and similarly for $b$. (c) Reflexivity and transitivity are clear; $\mathrm{Off}(Y)\subseteq\mathrm{Off}(X)$ as $X\subseteq Y$; $\mathrm{cl}(sar)=s\,\mathrm{cl}(ar)$; and $\mathrm{cl}(car)=\mathrm{cl}(a(cr))$ with $cr\in\mathrm{Off}(X)$ by (a).
\end{proof}

\begin{lemma}\label{lem:d-eqvprod}
Let $G$ be a multiset without repeated elements on a set $\Theta$, and for $\theta\in\Theta$ let $X_\theta\subseteq W$ and $a_\theta,b_\theta\in\mathcal A_W$ with $a_\theta\equiv_{X_\theta}b_\theta$, $a_{\theta'}\in\mathrm{Off}(X_\theta)$ for $\theta'\ne\theta$, and $b_{\theta'}\in\mathrm{Off}(X_\theta)$ for all $\theta,\theta'$. Write $A_H=\prod_{\theta\in H}a_\theta$ and $B_H=\prod_{\theta\in H}b_\theta$. If $r\in\mathrm{Off}(X_\theta)$ for every $\theta$, then $\mathrm{cl}(A_G r)=\mathrm{cl}(B_G r)$.
\end{lemma}
\begin{proof}
Induction on $|G|$, for all $r$; $G=0$ is trivial. Let $G=\{\theta\}+G'$ with $\theta\notin G'$. By Lemma~\ref{lem:d-eqv}(a), $A_{G'}r\in\mathrm{Off}(X_\theta)$ and $b_\theta r\in\mathrm{Off}(X_{\theta'})$ for every $\theta'\in G'$. So $a_\theta\equiv_{X_\theta}b_\theta$ and then induction give
\[
 \mathrm{cl}(A_G r)=\mathrm{cl}(a_\theta A_{G'}r)
  =\mathrm{cl}(A_{G'}(b_\theta r))
  =\mathrm{cl}(B_{G'}(b_\theta r))=\mathrm{cl}(B_G r).
\]
\end{proof}

\begin{lemma}\label{lem:d-fib}
Let $T$ be a finite set, $\pi:T\to T'$ a map, $A$ a commutative semiring, $w:T\to A$, and $G$ a multiset on $T'$ without repeated element. The set $\mathrm{fib}(G)=\{R\text{ a multiset on }T:\pi(R)=G\}$ is finite, and
\[\sum_{R\in\mathrm{fib}(G)}\prod_{t\in R}w(t)=\prod_{s\in G}\ \sum_{t\in T,\ \pi(t)=s}w(t).\]
\end{lemma}
\begin{proof}
Finiteness follows from Lemma~\ref{lem:r-finite}, as $|R|=|G|$. Let $G=\{s_1,\dots,s_k\}$ with the $s_i$ distinct. The map $(t_1,\dots,t_k)\mapsto\{t_1,\dots,t_k\}$ from $\prod_i\pi^{-1}(s_i)$ to $\mathrm{fib}(G)$ is a bijection: if $\pi(R)=G$, then, since each $s_i$ has multiplicity one in $G$, $R$ has exactly one element $t_i$ over $s_i$ and $R=\{t_1,\dots,t_k\}$; this gives the inverse. Expanding the product of sums gives the identity.
\end{proof}

\begin{lemma}\label{lem:d-goodnodup}
Let $S$ be a box over $L$ with $\mathrm{Good}_S(\lambda,M)$. Then every $G\in\mathcal D_S(\lambda)$ has no repeated tile.
\end{lemma}
\begin{proof}
If $G=\{s,s\}+G'$, then $\pi_S(s)$ is nonempty since $\{\pi_S(t)\}_{t\in G}$ is linked, and an entry of $\pi_S(s)$ occurs twice in $\partial\{\pi_S(t)\}_{t\in G}$, contradicting (ii) of $\mathrm{Disc}$.
\end{proof}

\begin{definition}\label{def:d-covers}
Let $P$ be a box over $\mathbb N\times\mathbb N$, $S$ a box over $\mathbb N$ and $\pi:T_P\to T_S$. Write $\mathrm{pr}_1(l,y)=l$. We say $P$ \emph{covers $S$ along $\pi$} if there is $f:E_P\to E_S$ such that $(\mathrm{pr}_1\sqcup f)_*\pi_P(t)=\pi_S(\pi(t))$ for every tile $t$ of $P$.
\end{definition}

\begin{lemma}\label{lem:d-covers}
Let $P$ cover $S$ along $\pi$, and $b,M\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item If $R\in\mathcal D_P(\lambda)$, then $\pi(R)\in\mathcal D_S(\mathrm{pr}_1(\lambda))$, where $\mathrm{pr}_1(\lambda)$ is the list of first coordinates.
\item If $\mathrm{Good}_S(\mathrm{range}(b),M)$, then $\mathrm{Good}_P(\mathrm{lw}_b(x),M)$ for every $x:\mathbb N\to\{0,1\}$.
\item If $\mathrm{Tight}_S(\mathrm{id},b)$, then $\mathrm{Tight}_P(\mathrm{pr}_1,b)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $f$ be as in Definition~\ref{def:d-covers} and $h=\mathrm{pr}_1\sqcup f$; then $h_*o(\lambda)=o(\mathrm{pr}_1(\lambda))$. (a) $\partial(\{o(\lambda)\}+\{\pi_P(t)\}_{t\in R})$ is balanced; its image under $h_*$ is
\[
    \partial(\{o(\mathrm{pr}_1\lambda)\}+\{\pi_S(\pi t)\}_{t\in R}),
\]
balanced by Lemma~\ref{lem:d-bal}(f). (b) Let $R\in\mathcal D_P(\mathrm{lw}_b(x))$.

As $\mathrm{pr}_1(\mathrm{lw}_b(x))=\mathrm{range}(b)$, (a) gives $\pi(R)\in\mathcal D_S(\mathrm{range}(b))$, so $|R|=|\pi(R)|\le M$ and
\[
    \mathrm{Disc}(\mathrm{range}(b),h_*\{\pi_P(t)\}_{t\in R}).
\]
Lemma~\ref{lem:d-discmap} (with $f:=h$, $\lambda'=\mathrm{lw}_b(x)$, $\lambda=\mathrm{range}(b)$; pairedness is $R\in\mathcal D_P$, and the leg condition holds by Definition~\ref{def:r-box}) gives $\mathrm{Disc}(\mathrm{lw}_b(x),\{\pi_P(t)\}_{t\in R})$. (c) If $R\in\mathcal D_P(\lambda)$ and $\mathrm{pr}_1(\lambda)$ contains $0$ once, then $\pi(R)\in\mathcal D_S(\mathrm{pr}_1\lambda)$ and $\mathrm{Tight}_S(\mathrm{id},b)$ applies to $\mathrm{pr}_1(\lambda)$.
\end{proof}

\begin{lemma}\label{lem:d-coverstotal}
Let $P$ cover $S$ along $\pi$, assume $\mathrm{Good}_S(\mathrm{range}(b),M)$, let $x:\mathbb N\to\{0,1\}$, $w:T_P\to\mathcal S$, $W$ a set and $\rho:(\mathbb N\times\mathbb N)\sqcup E_P\to W$ injective. For $s\in T_S$ put
\[
    Z_s=\sum_{t\in T_P,\ \pi(t)=s}w(t)\langle\rho_*\pi_P(t)\rangle\in\mathcal A_W.
\]
Then
\[\mathrm{tot}_P(\mathrm{lw}_b(x),w)=\sum_{G\in\mathcal D_S(\mathrm{range}(b))}\mathrm{cl}\Bigl(\bigl(\prod_{s\in G}Z_s\bigr)\cdot\langle\rho_*o(\mathrm{lw}_b(x))\rangle\Bigr),\]
both sums being finite.
\end{lemma}
\begin{proof}
$\mathcal D_S(\mathrm{range}(b))$ is finite by Lemma~\ref{lem:r-finite}, and $\mathcal D_P(\mathrm{lw}_b(x))$ is finite by Lemma~\ref{lem:d-covers}(b) and Lemma~\ref{lem:r-finite}, so the finitary sum defining the total is an ordinary sum. By Lemma~\ref{lem:d-covers}(a), $R\mapsto\pi(R)$ maps $\mathcal D_P(\mathrm{lw}_b(x))$ into $\mathcal D_S(\mathrm{range}(b))$, so
\[
    \mathrm{tot}_P(\mathrm{lw}_b(x),w)=\sum_G\sum_{R\in\mathrm{fib}(G)\cap\mathcal D_P(\mathrm{lw}_b(x))}\prod_{t\in R}w(t).
\]
Fix $G$; it has no repeated element by Lemma~\ref{lem:d-goodnodup}. By Lemma~\ref{lem:d-fib} in $\mathcal A_W$,
\[\prod_{s\in G}Z_s=\sum_{R\in\mathrm{fib}(G)}\prod_{t\in R}\bigl(w(t)\langle\rho_*\pi_P(t)\rangle\bigr)=\sum_{R\in\mathrm{fib}(G)}\Bigl(\prod_{t\in R}w(t)\Bigr)\bigl\langle\rho_*\partial\{\pi_P(t)\}_{t\in R}\bigr\rangle.\]
Multiplying by $\langle\rho_*o(\mathrm{lw}_b(x))\rangle$ and applying $\mathrm{cl}$, the term of $R$ contributes $\prod_{t\in R}w(t)$ if $\rho_*\bigl(o(\mathrm{lw}_b(x))+\partial\{\pi_P(t)\}_{t\in R}\bigr)$ is balanced and $0$ otherwise; by Lemma~\ref{lem:d-bal}(f) ($\rho$ injective) the condition is $R\in\mathcal D_P(\mathrm{lw}_b(x))$.
\end{proof}

\subsubsection{Words and the sums $\mathrm{arr}(l,F)$}

\begin{definition}\label{def:d-words}
Let $E$ be a set and $\mathrm{bd}:\mathbb N\sqcup E\to\mathbb N$. We identify $(\mathbb N\times\mathbb N)\sqcup(E\times\mathbb N)$ with $(\mathbb N\sqcup E)\times\mathbb N$, and write $\mathrm{pr}(w,y)=w$.
\begin{enumerate}[label=(\alph*)]
\item For a list $l=(d_1,\dots,d_k)$ of ports over $\mathbb N\sqcup E$, $\mathrm{Wd}(l)=\{(y_1,\dots,y_k)\in\mathbb N^k:y_i<\mathrm{bd}(\mathrm{lb}(d_i))\ (1\le i\le k)\}$, a finite set.
\item For a port $d=(w,\epsilon)$ over $\mathbb N\sqcup E$ and $y\in\mathbb N$ put $\alpha(d,y)=((w,y),\epsilon)$ (this agrees with $\alpha$ of Definition~\ref{def:r-expand}). For $y=(y_1,\dots,y_k)$ let $\mathrm{lab}(l,y)$ be the multiset $\{\alpha(d_1,y_1),\dots,\alpha(d_k,y_k)\}$, and let $\mathrm{zip}(l,y)$ be the list $(\alpha(d_1,y_1),\dots,\alpha(d_k,y_k))$.
\item For $X\subseteq\mathbb N\sqcup E$ put $X^\uparrow=X\times\mathbb N$.
\item For $F:\bigcup_j\mathbb N^j\to\mathbb N$ put
\[
    \mathrm{arr}(l,F)=\sum_{y\in\mathrm{Wd}(l)}F(y)\langle\mathrm{lab}(l,y)\rangle\in\mathcal A_{(\mathbb N\sqcup E)\times\mathbb N}.
\]
A map $\bigcup_j\mathbb N^j\to\{0,1\}$ is regarded as $\mathbb N$-valued.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:d-words}
In the setting of Definition~\ref{def:d-words}, let $l,u,v,B$ be lists of ports and $m\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item Every $y\in\mathrm{Wd}(l)$ has length $|l|$. If $\mathrm{bd}\le m$, every $y\in\mathrm{Wd}(l)$ is below $(m,|l|)$ and $|\mathrm{Wd}(l)|\le m^{|l|}$. If $\mathrm{bd}(\mathrm{lb}(d))=m$ for every $d\in l$, then $\mathrm{Wd}(l)$ is the set of lists below $(m,|l|)$.
\item $(y,z)\mapsto y\,z$ is a bijection $\mathrm{Wd}(u)\times\mathrm{Wd}(v)\to\mathrm{Wd}(u\,v)$, and $\mathrm{rev}$ is a bijection $\mathrm{Wd}(B)\to\mathrm{Wd}(\overline B)$. Moreover $\mathrm{lab}(u\,v,y\,z)=\mathrm{lab}(u,y)+\mathrm{lab}(v,z)$ for $(y,z)\in\mathrm{Wd}(u)\times\mathrm{Wd}(v)$, and $\mathrm{lab}(\overline B,\mathrm{rev}(c))=\mathrm{lab}(B,c)^\vee$ for $c\in\mathrm{Wd}(B)$.
\item $\mathrm{pr}_*\alpha(d,y)=d$, and $\mathrm{lb}(\alpha(d,y))\in X^\uparrow$ if and only if $\mathrm{lb}(d)\in X$. Hence, if no entry of $l$ has symbol in $X$, no element of $\mathrm{lab}(l,y)$ has symbol in $X^\uparrow$, and $\mathrm{arr}(l,F)\in\mathrm{Off}(X^\uparrow)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\mathrm{bd}\le m$, then $y_i<\mathrm{bd}(\mathrm{lb}(d_i))\le m$ for each $i$, so $y\in[m]^{|l|}$. (b) The conditions on $y\,z$ split coordinatewise; $\mathrm{lb}(d^\vee)=\mathrm{lb}(d)$, so the $i$-th condition for $\overline B$ on $\mathrm{rev}(z)$ is the $(k+1-i)$-th for $B$ on $z$. The first identity is clear; for the second, the entries of $\mathrm{zip}(\overline B,\mathrm{rev}(z))$ are the $\alpha(d_i^\vee,z_i)=\alpha(d_i,z_i)^\vee$. (c) Direct from the definitions.
\end{proof}

\begin{lemma}\label{lem:d-ballab}
Let $B$ be a list of ports whose symbols are pairwise distinct and $y,z$ lists of length $|B|$. Then $\mathrm{lab}(B,y)+\mathrm{lab}(B,z)^\vee$ is balanced if and only if $y=z$.
\end{lemma}
\begin{proof}
If $y=z$ use Lemma~\ref{lem:d-bal}(e). Conversely let $B=(d_1,\dots,d_k)$, $d_i=(e_i,\epsilon_i)$. The elements of the multiset whose symbol has first coordinate $e_i$ are exactly $\alpha(d_i,y_i)=((e_i,y_i),\epsilon_i)$ and $\alpha(d_i,z_i)^\vee=((e_i,z_i),1-\epsilon_i)$, as the $e_j$ are distinct. If the multiset is balanced, then $((e_i,y_i),1-\epsilon_i)$ belongs to it, so it equals $((e_i,z_i),1-\epsilon_i)$ and $y_i=z_i$.
\end{proof}

\begin{lemma}\label{lem:d-eqvpeel}
Let $X\subseteq\mathbb N\sqcup E$, and let $u,A,v,B$ be lists of ports such that the symbols of $B$ are pairwise distinct and lie in $X$, and no entry of $u\,A\,v$ has symbol in $X$. Let $F,G,T:\bigcup_j\mathbb N^j\to\mathbb N$ satisfy
\[F(y\,a\,z)=\sum_{c\in\mathrm{Wd}(B)}T(a\,\mathrm{rev}(c))\,G(y\,c\,z)\qquad(y\in\mathrm{Wd}(u),\ a\in\mathrm{Wd}(A),\ z\in\mathrm{Wd}(v)).\]
Then
\[
    \mathrm{arr}(A\,\overline B,T)\cdot\mathrm{arr}(u\,B\,v,G)\equiv_{X^\uparrow}\mathrm{arr}(u\,A\,v,F).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:d-eqv}(b) it suffices to show
\[
\mathrm{cl}\bigl(\mathrm{arr}(A\,\overline B,T)\,\mathrm{arr}(u\,B\,v,G)\langle D\rangle\bigr)=\mathrm{cl}\bigl(\mathrm{arr}(u\,A\,v,F)\langle D\rangle\bigr)
\]
for every multiset $D$ without symbols in $X^\uparrow$. By Lemma~\ref{lem:d-words}(b), the left side times $\langle D\rangle$ equals
\[\sum_{y,a,z}\ \sum_{c,c'\in\mathrm{Wd}(B)}T(a\,\mathrm{rev}(c'))G(y\,c\,z)\bigl\langle\Delta+\mathrm{lab}(B,c)+\mathrm{lab}(B,c')^\vee\bigr\rangle,\]
where $\Delta=\mathrm{lab}(u,y)+\mathrm{lab}(A,a)+\mathrm{lab}(v,z)+D$ and $y,a,z$ range over $\mathrm{Wd}(u),\mathrm{Wd}(A),\mathrm{Wd}(v)$. No port in $\Delta$ has its symbol in $X^\uparrow$ (Lemma~\ref{lem:d-words}(c)), whereas every port in $\mathrm{lab}(B,c)+\mathrm{lab}(B,c')^\vee$ does. By Lemma~\ref{lem:d-bal}(d) and Lemma~\ref{lem:d-ballab}, $\Delta+\mathrm{lab}(B,c)+\mathrm{lab}(B,c')^\vee$ is balanced if and only if $\Delta$ is balanced and $c=c'$.

By Lemma~\ref{lem:d-words}(b), the closing is
\[
\begin{aligned}
 &\sum_{y,a,z}[\Delta\text{ balanced}]\sum_cT(a\,\mathrm{rev}(c))G(y\,c\,z)\\
 &\qquad=\sum_{y,a,z}F(y\,a\,z)[\Delta\text{ balanced}]
 =\mathrm{cl}(\mathrm{arr}(u\,A\,v,F)\langle D\rangle).
\end{aligned}
\]
\end{proof}

\subsubsection{Plane drawings}

\begin{definition}\label{def:d-gadget}
Let $E$ be a set, $\mathrm{bd}:\mathbb N\sqcup E\to\mathbb N$, $X\subseteq\mathbb N\sqcup E$, $l$ a list of ports over $\mathbb N\sqcup E$, $F:\bigcup_j\mathbb N^j\to\mathbb N$ and $k\in\mathbb N$. A \emph{plane drawing} for $(\mathrm{bd},X,l,F,k)$ consists of $n\in\mathbb N$, lists $v_0,\dots,v_n$ of ports over $\mathbb N\sqcup E$ and maps $T_0,\dots,T_n:\bigcup_j\mathbb N^j\to\{0,1\}$ such that:
\begin{enumerate}[label=(G\arabic*)]
\item\label{it:d-g1} $n<k$, and $|v_j|\le3$ for all $j$;
\item\label{it:d-g2} there is a balanced multiset $I$ without repeated elements, all of whose elements have symbols in $X$, with $v_0+\dots+v_n=l+I$ as multisets;
\item\label{it:d-g3} if $\mu:\{0,\dots,n\}\to\mathbb N$ satisfies $\mu(j)=\mu(j')$ whenever some $d\in v_j$ with $\mathrm{lb}(d)\in X$ has $d^\vee\in v_{j'}$, then $\mu$ is constant;
\item\label{it:d-g4} for every list $\lambda$ in $\mathbb N$ and every net $G$ over $\mathbb N\sqcup E$ such that no port in $\partial G$ has its symbol in $X$: if $\mathrm{Disc}(\lambda,\{l\}+G)$ then $\mathrm{Disc}(\lambda,\{v_0,\dots,v_n\}+G)$;
\item\label{it:d-g5} $\prod_{j=0}^n\mathrm{arr}(v_j,T_j)\equiv_{X^\uparrow}\mathrm{arr}(l,F)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:d-step}
Let $X'\subseteq X\subseteq\mathbb N\sqcup E$ with $X\cap\mathbb N=\emptyset$, and let $u,A,v,B$ be lists of ports with $B\ne()$, $|A|+|B|\le3$, the symbols of $B$ pairwise distinct and in $X\setminus X'$, and no symbol of $u\,A\,v$ in $X$. Let $(n,(v_j),(T_j))$ be a plane drawing for $(\mathrm{bd},X',u\,B\,v,G,k)$, and let $T:\bigcup_j\mathbb N^j\to\{0,1\}$ and $F$ satisfy
\[F(y\,a\,z)=\sum_{c\in\mathrm{Wd}(B)}T(a\,\mathrm{rev}(c))\,G(y\,c\,z)\qquad(y\in\mathrm{Wd}(u),\ a\in\mathrm{Wd}(A),\ z\in\mathrm{Wd}(v)).\]
Then $n+1$, the lists $v'_0=A\,\overline B$, $v'_{j+1}=v_j$, and the maps $T'_0=T$, $T'_{j+1}=T_j$ form a plane drawing for $(\mathrm{bd},X,u\,A\,v,F,k+1)$.
\end{lemma}
\begin{proof}
No entry of $A\,\overline B$ has symbol in $X'$: symbols of $A$ are not in $X\supseteq X'$, and symbols of $B$ are not in $X'$.
\ref{it:d-g1}: $n+1<k+1$; $|v'_0|=|A|+|B|\le3$.
\ref{it:d-g2}: Let $I$ be as in \ref{it:d-g2} for the given plane drawing and $I'=B+B^\vee+I$. It is balanced (Lemma~\ref{lem:d-bal}(b),(e)); $B+B^\vee$ and $I$ have no repeated element, and they are disjoint since symbols of $B$ are not in $X'$ while those of $I$ are; symbols of $I'$ lie in $X$. Finally $v'_0+\sum_jv_j=A+B^\vee+u+B+v+I=(u+A+v)+I'$.
\ref{it:d-g3}: Let $\mu$ satisfy the hypothesis for the new plane drawing. Its restriction $j\mapsto\mu(j+1)$ satisfies the hypothesis for the old plane drawing (as $X'\subseteq X$), so $\mu(j+1)=\mu(1)$ for all $j\le n$. Pick $b\in B$. As $b\in u\,B\,v\le\sum_jv_j$, $b\in v_j$ for some $j$; $\mathrm{lb}(b)\in X$ and $b^\vee\in v'_0$, so $\mu(j+1)=\mu(0)$. Thus $\mu$ is constant.
\ref{it:d-g4}: Let $\lambda$, $H$ be such that no port in $\partial H$ has its symbol in $X$, and $\mathrm{Disc}(\lambda,\{u\,A\,v\}+H)$. Lemma~\ref{lem:d-discpeel} applies: symbols of $B$ lie in $X$, so not in $\mathbb N$, and no element of $\partial(\{u\,A\,v\}+H)$ has its symbol in $X$. It gives $\mathrm{Disc}(\lambda,\{u\,B\,v\}+(\{A\,\overline B\}+H))$.

As no symbol of $\partial(\{A\,\overline B\}+H)$ lies in $X'$, \ref{it:d-g4} for the given plane drawing yields
\[\mathrm{Disc}(\lambda,\{v_0,\dots,v_n,A\,\overline B\}+H).\]

\ref{it:d-g5}: By Lemma~\ref{lem:d-words}(c), $\mathrm{arr}(A\,\overline B,T)\in\mathrm{Off}(X'^\uparrow)$. Since $X'^\uparrow\subseteq X^\uparrow$, \ref{it:d-g5} for the given plane drawing and Lemma~\ref{lem:d-eqv}(c) give
\[\begin{aligned}\prod_{j=0}^{n+1}\mathrm{arr}(v'_j,T'_j)&=\mathrm{arr}(A\,\overline B,T)\prod_{j=0}^n\mathrm{arr}(v_j,T_j)\\&\equiv_{X^\uparrow}\mathrm{arr}(A\,\overline B,T)\,\mathrm{arr}(u\,B\,v,G),\end{aligned}\]
and Lemma~\ref{lem:d-eqvpeel} (with $X$) identifies the right side with $\mathrm{arr}(u\,A\,v,F)$ up to $\equiv_{X^\uparrow}$.
\end{proof}

\begin{proposition}\label{prop:d-gadget}
Let $E$ be a set, $\iota:\mathbb N\to E$ injective, $m\in\mathbb N$, and $\mathrm{bd}:\mathbb N\sqcup E\to\mathbb N$ with $\mathrm{bd}\le m$ and $\mathrm{bd}(\iota(j))=m$ for all $j$. For $n\in\mathbb N$ let
\[
    X_n=\{\iota(j):j\ge n\}\subseteq E\subseteq\mathbb N\sqcup E.
\]
If $\mathrm{Plane}_m(k,\ell,F)$, $n\in\mathbb N$, and $l$ is a list of ports of length $\ell$ none of whose symbols lies in $X_n$, then a plane drawing for $(\mathrm{bd},X_n,l,F,k)$ exists.
\end{proposition}
\begin{proof}
We have $X_{n+2}\subseteq X_n$, $X_n\cap\mathbb N=\emptyset$, and $\iota(j)\in X_n\Leftrightarrow j\ge n$ (injectivity). We induct on the derivation of $\mathrm{Plane}_m(k,\ell,F)$ by the rules of Definition~\ref{def:planeR}, for all $n$ and $l$.

\emph{(cap)} Here $k=k_0+1$, $\ell=1$, $l=(d)$, and $F((a))\le1$ for $a<m$. Take $n_{\mathrm g}=0$, $v_0=(d)$, $T_0(y)=[F(y)=1]$. \ref{it:d-g1}: $0<k$, $|v_0|=1$; \ref{it:d-g2}: $I=0$; \ref{it:d-g3}: trivial; \ref{it:d-g4}: $\{v_0\}+G=\{l\}+G$. \ref{it:d-g5}: $\mathrm{Wd}((d))=\{(a):a<\mathrm{bd}(\mathrm{lb}(d))\}$ and $a<\mathrm{bd}(\mathrm{lb}(d))\le m$ gives $F((a))\in\{0,1\}$, so $F((a))=T_0((a))$ and $\mathrm{arr}(v_0,T_0)=\mathrm{arr}(l,F)$.

\emph{(merge)} Here $k=k_0+1$, $\ell=i+j+2$, $\mathrm{Plane}_m(k_0,i+j+1,G)$, and $F(y\,a\,b\,z)=\sum_{c<m}\tau(a,b,c)G(y\,c\,z)$ for $y,z$ below $(m,i),(m,j)$ and $a,b<m$. Write $l=u\,A\,v$ with $|u|=i$, $|A|=2$, $|v|=j$, and let $B=((\iota(n),1))$. The list $u\,B\,v$ has length $i+j+1$ and no symbol in $X_{n+2}$ (symbols of $u,v$ are not in $X_n\supseteq X_{n+2}$, and $\iota(n)\notin X_{n+2}$).

By induction there is a plane drawing for $(\mathrm{bd},X_{n+2},u\,B\,v,G,k_0)$. Apply Lemma~\ref{lem:d-step} with $X'=X_{n+2}$, $X=X_n$ and $T((u_1,u_2,u_3))=\tau(u_1,u_2,u_3)$ on triples and $T=0$ off triples. Its hypotheses hold: $B\ne()$, $|A|+|B|=3$, $\iota(n)\in X_n\setminus X_{n+2}$, no symbol of $u\,A\,v$ in $X_n$. For $y\in\mathrm{Wd}(u)$, $(a,b)\in\mathrm{Wd}(A)$, $z\in\mathrm{Wd}(v)$, Lemma~\ref{lem:d-words}(a) shows $y,z$ below $(m,i),(m,j)$ and $a,b<m$, and $\mathrm{Wd}(B)=\{(c):c<m\}$ since $\mathrm{bd}(\iota(n))=m$; so
\[\sum_{c'\in\mathrm{Wd}(B)}T((a,b)\,\mathrm{rev}(c'))G(y\,c'\,z)=\sum_{c<m}\tau(a,b,c)G(y\,c\,z)=F(y\,a\,b\,z).\]
Lemma~\ref{lem:d-step} gives a plane drawing for $(\mathrm{bd},X_n,l,F,k_0+1)$.

\emph{(split)} Here $k=k_0+1$, $\ell=i+j+1$, $\mathrm{Plane}_m(k_0,i+j+2,G)$, and \[
 F(y\,a\,z)=\sum_{b,c<m}\tau(a,b,c)G(y\,b\,c\,z)
        \qquad(y\in[m]^i,\ z\in[m]^j,\ a<m).
\]
Write $l=u\,A\,v$ with $|u|=i,\ |A|=1,\ |v|=j$. Set $B=((\iota(n),1),(\iota(n+1),1))$. Its symbols are distinct and lie in $X_n\setminus X_{n+2}$, and $u\,B\,v$ has length $i+j+2$ and no symbol in $X_{n+2}$. By induction there is a plane drawing for $(\mathrm{bd},X_{n+2},u\,B\,v,G,k_0)$. Apply Lemma~\ref{lem:d-step} with $T((u_1,u_2,u_3))=\tau(u_1,u_3,u_2)$ on triples and $T=0$ off triples.

Now $|A|+|B|=3$, $\mathrm{Wd}(B)=\{(b,c):b,c<m\}$, and $T((a)\,\mathrm{rev}(b,c))=T(a,c,b)=\tau(a,b,c)$, so the required identity is the defining identity of $F$, the lists being below as before.
\end{proof}

\subsubsection{Substituting plane drawings for tags}
Fix in this paragraph a set $E$, $\mathrm{bd}:\mathbb N\sqcup E\to\mathbb N$, a set $\Theta$, and for each $\theta\in\Theta$ a set $X_\theta\subseteq\mathbb N\sqcup E$, a list $l_\theta$, a map $N_\theta$, $k_\theta\in\mathbb N$ and a plane drawing $(n_\theta,(v^\theta_j),(T^\theta_j))$ for $(\mathrm{bd},X_\theta,l_\theta,N_\theta,k_\theta)$. Assume
\begin{itemize}
\item[(T1)] the sets $X_\theta$ are pairwise disjoint;
\item[(T2)] no entry of any $l_{\theta'}$ has its symbol in any $X_\theta$.
\end{itemize}
Let $\mathcal V=\{(\theta,j):\theta\in\Theta,\ 0\le j\le n_\theta\}$; for $t=(\theta,j)$ put $v_t=v^\theta_j$ and $T_t=T^\theta_j$. For a multiset $G$ of tags let
\[
    \mathrm{bl}(G)=\sum_{\theta\in G}\{(\theta,0),\dots,(\theta,n_\theta)\},
\]
a multiset on $\mathcal V$, and for a multiset $R$ on $\mathcal V$ let $v(R)$ be the net $\{v_t\}_{t\in R}$; for a multiset $G$ of tags let $l(G)=\{l_\theta\}_{\theta\in G}$.

\begin{lemma}\label{lem:d-blow}
\begin{enumerate}[label=(\alph*)]
\item For any map $\phi$ from $\mathcal V$ to a commutative monoid we have
\[
 \prod_{t\in\mathrm{bl}(G)}\phi(t)=\prod_{\theta\in G}\prod_{j=0}^{n_\theta}\phi(\theta,j),
 \qquad |\mathrm{bl}(G)|=\sum_{\theta\in G}(n_\theta+1).
\]
The analogous sum identity holds in additive notation.
\item $\mathrm{mult}_{(\theta,j)}(\mathrm{bl}(G))=\mathrm{mult}_\theta(G)$. Hence $\mathrm{bl}$ is injective.
\item If $d\in v^\theta_j$, then $d\in l_\theta$ or $\mathrm{lb}(d)\in X_\theta$. Consequently, if $\theta'\ne\theta$, no entry of $v^{\theta'}_j$ has its symbol in $X_\theta$.
\item For every multiset $D$ of ports, $D+\partial v(\mathrm{bl}(G))$ is balanced if and only if $D+\partial l(G)$ is.
\item Let $d\in v^\theta_j$ with $\mathrm{lb}(d)\in X_\theta$. For every multiset $R$ on $\mathcal V$, $\mathrm{mult}_d(\partial v(R))=\mathrm{mult}_{(\theta,j)}(R)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a), (b) are immediate from the definition of $\mathrm{bl}$; for injectivity compare multiplicities of $(\theta,0)$. (c) By \ref{it:d-g2}, $d\in\sum_jv^\theta_j=l_\theta+I_\theta$ with symbols of $I_\theta$ in $X_\theta$. If $\theta'\ne\theta$, an entry of $v^{\theta'}_j$ lies in $l_{\theta'}$ (symbol not in $X_\theta$ by (T2)) or has symbol in $X_{\theta'}$, disjoint from $X_\theta$ by (T1). (d) We have
\[
    \partial v(\mathrm{bl}(G))=\sum_{\theta\in G}\sum_jv^\theta_j=\sum_{\theta\in G}(l_\theta+I_\theta)=\partial l(G)+\sum_{\theta\in G}I_\theta,
\]
and $\sum_\theta I_\theta$ is balanced; apply Lemma~\ref{lem:d-bal}(b). (e) $\mathrm{mult}_d(\partial v(R))=\sum_{t\in R}\mathrm{mult}_d(v_t)$.

For $t=(\theta',j')$ with $\theta'\ne\theta$ the term is $0$ by (c). We have
\[
    \sum_{j'}\mathrm{mult}_d(v^\theta_{j'})=\mathrm{mult}_d(l_\theta+I_\theta)=\mathrm{mult}_d(I_\theta)\le1,
\]
using (T2) and that $I_\theta$ has no repeated element; since $\mathrm{mult}_d(v^\theta_j)\ge1$, we get $\mathrm{mult}_d(v^\theta_j)=1$ and $\mathrm{mult}_d(v^\theta_{j'})=0$ for $j'\ne j$. The claim follows.
\end{proof}

\begin{lemma}\label{lem:d-existsblow}
Assume $\Theta$ finite. Let $R$ be a multiset on $\mathcal V$ and $D$ a multiset of ports whose symbols lie outside every $X_\theta$. If $D+\partial v(R)$ is balanced, then $R=\mathrm{bl}(G)$ for some $G$.
\end{lemma}
\begin{proof}
Let
\[
    G=\sum_\theta\mathrm{mult}_{(\theta,0)}(R)\cdot\{\theta\}.
\]
By Lemma~\ref{lem:d-blow}(b) it suffices to show that $\mu(j)=\mathrm{mult}_{(\theta,j)}(R)$ is constant in $j$, for each $\theta$. Use \ref{it:d-g3}: let $d\in v^\theta_j$ with $\mathrm{lb}(d)\in X_\theta$ and $d^\vee\in v^\theta_{j'}$; then $\mathrm{lb}(d^\vee)\in X_\theta$. By Lemma~\ref{lem:d-blow}(e) and the hypothesis on $D$, $\mathrm{mult}_d(D+\partial v(R))=\mu(j)$ and $\mathrm{mult}_{d^\vee}(D+\partial v(R))=\mu(j')$, which are equal by balance.
\end{proof}

\begin{lemma}\label{lem:d-discblow}
Let $\lambda$ be a list in $\mathbb N$, $G$ a multiset of tags without repeated element, and $H$ a net such that no port in $\partial H$ has its symbol in $X_\theta$ for $\theta\in G$. If $\mathrm{Disc}(\lambda,l(G)+H)$, then $\mathrm{Disc}(\lambda,v(\mathrm{bl}(G))+H)$.
\end{lemma}
\begin{proof}
Induction on $|G|$, for all $H$. Let $G=\{\theta\}+G'$, $\theta\notin G'$. Then $l(G)+H=\{l_\theta\}+(l(G')+H)$ and no element of $\partial(l(G')+H)$ has symbol in $X_\theta$ (by (T2) and the hypothesis). By \ref{it:d-g4}, $\mathrm{Disc}(\lambda,l(G')+H')$ with $H'=\{v^\theta_0,\dots,v^\theta_{n_\theta}\}+H$. For $\theta'\in G'$, $\theta'\ne\theta$, so no element of $\partial H'$ has symbol in $X_{\theta'}$ (Lemma~\ref{lem:d-blow}(c) and the hypothesis). By induction $\mathrm{Disc}(\lambda,v(\mathrm{bl}(G'))+H')$, and $v(\mathrm{bl}(G'))+H'=v(\mathrm{bl}(G))+H$.
\end{proof}

\begin{lemma}\label{lem:d-closeblow}
Let $G$ be a multiset of tags without repeated element, $\gamma:\Theta\to\mathcal C$, and let $\hat\gamma(\theta,j)=\gamma(\theta)$ if $j=0$ and $\hat\gamma(\theta,j)=0$ otherwise. If $r\in\mathrm{Off}(X_\theta^\uparrow)$ for every $\theta$, then
\[\mathrm{cl}\Bigl(\bigl(\prod_{t\in\mathrm{bl}(G)}[\hat\gamma(t)]\,\mathrm{arr}(v_t,T_t)\bigr)\cdot r\Bigr)=\mathrm{cl}\Bigl(\bigl(\prod_{\theta\in G}[\gamma(\theta)]\,\mathrm{arr}(l_\theta,N_\theta)\bigr)\cdot r\Bigr).\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:d-blow}(a) and $[0]=1$, the two products are $\prod_{\theta\in G}a_\theta$ and $\prod_{\theta\in G}b_\theta$, where
\[
    a_\theta=[\gamma(\theta)]\prod_j\mathrm{arr}(v^\theta_j,T^\theta_j),\qquad b_\theta=[\gamma(\theta)]\,\mathrm{arr}(l_\theta,N_\theta).
\]
By \ref{it:d-g5} and Lemma~\ref{lem:d-eqv}(c), $a_\theta\equiv_{X_\theta^\uparrow}b_\theta$. For $\theta'\ne\theta$, $a_{\theta'}\in\mathrm{Off}(X_\theta^\uparrow)$ by Lemma~\ref{lem:d-blow}(c), Lemma~\ref{lem:d-words}(c) and Lemma~\ref{lem:d-eqv}(a); and $b_{\theta'}\in\mathrm{Off}(X_\theta^\uparrow)$ for all $\theta,\theta'$ by (T2). Lemma~\ref{lem:d-eqvprod} concludes.
\end{proof}

\subsubsection{Proof of the draw claim}

\begin{definition}\label{def:d-fill}
Let $S$ be a box over $\mathbb N$, $\mathrm{bd}:\mathbb N\sqcup E_S\to\mathbb N$ (Definition~\ref{def:d-words} with $E=E_S$), and $T:T_S\times\bigcup_j\mathbb N^j\to\{0,1\}$. The box $\mathrm{fill}(S,\mathrm{bd},T)$ over $\mathbb N\times\mathbb N$ has edge symbols $E_S\times\mathbb N$, tiles the pairs $(s,y)$ with $s\in T_S$, $y\in\mathrm{Wd}(\pi_S(s))$ and $T(s,y)=1$ (a finite set), and ports $\mathrm{zip}(\pi_S(s),y)$. (No port $((l,y'),0)$ occurs, since $\mathrm{pr}_*$ maps $\mathrm{zip}(\pi_S(s),y)$ to $\pi_S(s)$.)
\end{definition}

\begin{lemma}\label{lem:d-fill}
Let $S$, $\mathrm{bd}$, $T$ be as in Definition~\ref{def:d-fill}, $m\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{fill}(S,\mathrm{bd},T)$ covers $S$ along $(s,y)\mapsto s$, and $S^{(m)}$ covers $S$ along $t\mapsto\bar t$.
\item If $\mathrm{Good}_S(\mathrm{range}(b),M)$ and $\omega:T_S\to\mathcal S$, then for every $x$
\begin{multline*}\mathrm{tot}_{\mathrm{fill}(S,\mathrm{bd},T)}\bigl(\mathrm{lw}_b(x),(s,y)\mapsto\omega(s)\bigr)\\=\sum_{G\in\mathcal D_S(\mathrm{range}(b))}\mathrm{cl}\Bigl(\bigl(\prod_{s\in G}\omega(s)\,\mathrm{arr}(\pi_S(s),T(s,\cdot))\bigr)\cdot\langle o(\mathrm{lw}_b(x))\rangle\Bigr).\end{multline*}
\item Let $E$ be a set, $f:E_S\to E$ injective, $\mathrm{bd}':\mathbb N\sqcup E\to\mathbb N$ with $\mathrm{bd}'((\mathrm{id}\sqcup f)(w))=m$ for all $w\in\mathbb N\sqcup E_S$, $\mathrm{Good}_S(\mathrm{range}(b),M)$, and $\Phi:T_S\times\bigcup_j\mathbb N^j\to\mathcal S$. Write $\pi'(s)=(\mathrm{id}\sqcup f)_*\pi_S(s)$ and use $\mathrm{Wd}$ for $\mathrm{bd}'$. Then
\begin{multline*}\mathrm{con}_S(m,\Phi,b,x)\\=\sum_{G\in\mathcal D_S(\mathrm{range}(b))}\mathrm{cl}\Bigl(\bigl(\prod_{s\in G}\bigl(\sum_{y\in\mathrm{Wd}(\pi'(s))}\Phi(s,y)\langle\mathrm{lab}(\pi'(s),y)\rangle\bigr)\bigr)\cdot\langle o(\mathrm{lw}_b(x))\rangle\Bigr).\end{multline*}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $f=\mathrm{pr}_1:E_S\times\mathbb N\to E_S$ in both cases; $\mathrm{pr}_*\mathrm{zip}(\pi_S(s),y)=\pi_S(s)$ for $|y|=|\pi_S(s)|$ (Lemma~\ref{lem:d-words}(a),(c)). (b) Apply Lemma~\ref{lem:d-coverstotal} with $\rho=\mathrm{id}$ to obtain
\[
Z_s=\sum_{y\in\mathrm{Wd}(\pi_S(s)),\,T(s,y)=1}\omega(s)\langle\mathrm{lab}(\pi_S(s),y)\rangle=\omega(s)\,\mathrm{arr}(\pi_S(s),T(s,\cdot)).
\]
(c) Apply Lemma~\ref{lem:d-coverstotal} to $S^{(m)}$, $w(t)=\Phi(\bar t,u(t))$ and the injective $\rho=\mathrm{id}\sqcup(f\times\mathrm{id})$. Then $\rho_*o(\mathrm{lw}_b(x))=o(\mathrm{lw}_b(x))$, and for a tile $(s,u)$, $\rho_*\pi_{S^{(m)}}(s,u)=\mathrm{zip}(\pi'(s),u)$. By Lemma~\ref{lem:d-words}(a), $\mathrm{Wd}(\pi'(s))$ is the set of lists below $(m,|\pi_S(s)|)$, i.e.\ $[m]^{|\pi_S(s)|}$, so
\[
    Z_s=\sum_{y\in\mathrm{Wd}(\pi'(s))}\Phi(s,y)\langle\mathrm{lab}(\pi'(s),y)\rangle.
\]
The left side of Lemma~\ref{lem:d-coverstotal} is $\mathrm{con}_S(m,\Phi,b,x)$ by Definition~\ref{def:r-expand}.
\end{proof}

\begin{proposition}\label{prop:d-draw}
The draw claim (Definition~\ref{def:r-draw}) holds.
\end{proposition}
\begin{proof}
Let $S,b,M,m,m',K,\Theta,\mathrm{sh},\mathrm{ct},k,N$ be as in Definition~\ref{def:r-draw}. (The hypothesis $b\ge1$ is not used.)

\emph{Setup.} Let $E=E_S\sqcup(\Theta\times\mathbb N)$ and $e:\mathbb N\sqcup E_S\to\mathbb N\sqcup E$ the inclusion. Let $\mathrm{bd}:\mathbb N\sqcup E\to\mathbb N$ be $m$ on $\mathbb N\sqcup E_S$ and $m'$ on $\Theta\times\mathbb N$; then $\mathrm{bd}\le m'$. For $\theta\in\Theta$ let $X_\theta=\{(\theta,j):j\in\mathbb N\}\subseteq E$ and $l_\theta=e_*\pi_S(\mathrm{sh}(\theta))$.

Then (T1) holds, and (T2) holds because the symbols of each $l_{\theta'}$ lie in $\mathbb N\sqcup E_S$. No $l_\theta$ contains a port $(i,0)$ with $i\in\mathbb N$ (Definition~\ref{def:r-box}). By Proposition~\ref{prop:d-gadget} (with $m:=m'$, $\iota(j)=(\theta,j)$, $n=0$, $X_0=X_\theta$, $\ell=|\pi_S(\mathrm{sh}\,\theta)|=|l_\theta|$) choose for each $\theta$ a plane drawing $(n_\theta,(v^\theta_j),(T^\theta_j))$ for $(\mathrm{bd},X_\theta,l_\theta,N_\theta,k(\theta))$.

Use the notation $\mathcal V,v_t,T_t,\mathrm{bl},v(\cdot),l(\cdot)$ of the previous paragraph; $\mathcal V$ is finite. Let $S'$ be the box over $\mathbb N$ with edge symbols $E$, tiles $\mathcal V$, and ports $\pi_{S'}(t)=v_t$; by Lemma~\ref{lem:d-blow}(c), an entry of $v_t$ lies in $l_\theta$ or has symbol in $X_\theta\subseteq E$, so no port $(i,0)$, $i\in\mathbb N$, occurs.

\emph{Diagrams of $S'$.} For every list $\lambda$ in $\mathbb N$ and multiset $G$ of tags, $\{o(\lambda)\}+l(G)$ is paired if and only if $\mathrm{sh}(G)\in\mathcal D_S(\lambda)$: $e_*o(\lambda)=o(\lambda)$, so
\[
    \partial(\{o(\lambda)\}+l(G))=e_*\partial(\{o(\lambda)\}+\{\pi_S(s)\}_{s\in\mathrm{sh}(G)}),
\]
and Lemma~\ref{lem:d-bal}(f) applies ($e$ injective). Hence, for a multiset $R$ on $\mathcal V$,
\begin{equation}\label{eq:d-dia}
R\in\mathcal D_{S'}(\lambda)\iff R=\mathrm{bl}(G)\text{ for some }G\text{ with }\mathrm{sh}(G)\in\mathcal D_S(\lambda).
\end{equation}
For ``$\Leftarrow$'' use Lemma~\ref{lem:d-blow}(d) with $D=o(\lambda)$. For ``$\Rightarrow$'', the symbols of $o(\lambda)$ lie in $\mathbb N$ and hence outside every $X_\theta$, so Lemma~\ref{lem:d-existsblow} gives $R=\mathrm{bl}(G)$, and Lemma~\ref{lem:d-blow}(d) gives $\mathrm{sh}(G)\in\mathcal D_S(\lambda)$. Also, by Lemma~\ref{lem:d-blow}(a) and \ref{it:d-g1},
\begin{equation}\label{eq:d-card}
|\mathrm{bl}(G)|=\sum_{\theta\in G}(n_\theta+1)\le\sum_{\theta\in G}k(\theta).
\end{equation}

\emph{$S'$ is good and tight.} Let $R\in\mathcal D_{S'}(\mathrm{range}(b))$, so $R=\mathrm{bl}(G)$ with $\mathrm{sh}(G)\in\mathcal D_S(\mathrm{range}(b))$. By $\mathrm{Good}_S(\mathrm{range}(b),M)$, $|G|=|\mathrm{sh}(G)|\le M$, and by \eqref{eq:d-card} and $k(\theta)\le K$, $|R|\le K|G|\le KM$. Next, let $\beta:\mathbb N\sqcup E\to\mathbb N\sqcup E_S$ be the identity on $\mathbb N\sqcup E_S$ and send $\Theta\times\mathbb N$ to $0\in\mathbb N$; then $\beta_*l_\theta=\pi_S(\mathrm{sh}(\theta))$ and $\beta_*o(\mathrm{range}(b))=o(\mathrm{range}(b))$.

Since $\mathrm{Disc}(\mathrm{range}(b),\{\pi_S(s)\}_{s\in\mathrm{sh}(G)})$, $\{o(\mathrm{range}(b))\}+l(G)$ is paired and $(i,0)\notin\partial l(G)$ for all $i$, Lemma~\ref{lem:d-discmap} gives $\mathrm{Disc}(\mathrm{range}(b),l(G))$. By Lemma~\ref{lem:d-goodnodup}, $\mathrm{sh}(G)$, hence $G$, has no repeated element, and Lemma~\ref{lem:d-discblow} with $H=0$ gives $\mathrm{Disc}(\mathrm{range}(b),v(R))$.

So $\mathrm{Good}_{S'}(\mathrm{range}(b),KM)$. If $R\in\mathcal D_{S'}(\lambda)$, then $\mathrm{sh}(G)\in\mathcal D_S(\lambda)$ by \eqref{eq:d-dia}, and $\mathrm{Tight}_S(\mathrm{id},b)$ gives $\mathrm{Tight}_{S'}(\mathrm{id},b)$.

\emph{The box $P'$.} Let $T(t,y)=T_t(y)$ and $\hat c(\theta,j)=\mathrm{ct}(\theta)$ if $j=0$, $\hat c(\theta,j)=0$ otherwise. Let $P'=\mathrm{fill}(S',\mathrm{bd},T)$ and $c(t,y)=\hat c(t)$. By Lemma~\ref{lem:d-fill}(a), $P'$ covers $S'$ along $(t,y)\mapsto t$.

\ref{it:r-d1}: Lemma~\ref{lem:d-covers}(b),(c).

\ref{it:r-d2}: For $t\in\mathcal V$, $\#\{\text{tiles over }t\}\le|\mathrm{Wd}(v_t)|\le m'^{|v_t|}\le m'^3$ (Lemma~\ref{lem:d-words}(a), $\mathrm{bd}\le m'$, and $m'\ge m\ge2\ge1$, $|v_t|\le3$). And
\[
    |\mathcal V|=\sum_\theta(n_\theta+1)\le\sum_\theta k(\theta)\le|\Theta|K.
\]
So $|T_{P'}|\le|\Theta|\cdot K\cdot m'^3$.

\ref{it:r-d3}: $|\pi_{P'}(t,y)|=|v_t|\le3$, and $c(t,y)\in\{0\}\cup\{\mathrm{ct}(\theta)\}$.

\ref{it:r-d4}: Let $R\in\mathcal D_{P'}(\mathrm{lw}_b(x))$ and $R_1=\{t\}_{(t,y)\in R}$. By Lemma~\ref{lem:d-covers}(a), $R_1\in\mathcal D_{S'}(\mathrm{range}(b))$, so $R_1=\mathrm{bl}(\Gamma)$ with
\[
    \{\mathrm{sh}(\theta)\}_{\theta\in\Gamma}\in\mathcal D_S(\mathrm{range}(b)).
\]
Then, by Lemma~\ref{lem:d-blow}(a),
\[
    \sum_{(t,y)\in R}c(t,y)=\sum_{t\in\mathrm{bl}(\Gamma)}\hat c(t)=\sum_{\theta\in\Gamma}\sum_j\hat c(\theta,j)=\sum_{\theta\in\Gamma}\mathrm{ct}(\theta),
\]
and $|R|=|\mathrm{bl}(\Gamma)|\le\sum_{\theta\in\Gamma}k(\theta)$ by \eqref{eq:d-card}.

\ref{it:r-d5}: Fix $x$ and write $\langle o\rangle=\langle o(\mathrm{lw}_b(x))\rangle$. By Lemma~\ref{lem:d-fill}(b) for $S'$ (good, as shown) with $\omega(t)=[\hat c(t)]$,
\[\mathrm{tot}_{P'}(\mathrm{lw}_b(x),t\mapsto[c(t)])=\sum_{R'\in\mathcal D_{S'}(\mathrm{range}(b))}\mathrm{cl}\Bigl(\bigl(\prod_{t\in R'}[\hat c(t)]\,\mathrm{arr}(v_t,T_t)\bigr)\cdot\langle o\rangle\Bigr).\]
On the other side let $\Phi(s,y)=\sum_{\theta:\,\mathrm{sh}(\theta)=s}N_\theta(y)[\mathrm{ct}(\theta)]$ and apply Lemma~\ref{lem:d-fill}(c) with $f$ the inclusion $E_S\to E$ and $\mathrm{bd}'=\mathrm{bd}$ (which is $m$ on $\mathbb N\sqcup E_S$); here $\pi'(s)=e_*\pi_S(s)=l_\theta$ whenever $\mathrm{sh}(\theta)=s$. Thus
\[\sum_{y\in\mathrm{Wd}(\pi'(s))}\Phi(s,y)\langle\mathrm{lab}(\pi'(s),y)\rangle=\sum_{\theta:\,\mathrm{sh}(\theta)=s}[\mathrm{ct}(\theta)]\,\mathrm{arr}(l_\theta,N_\theta).\]
For $G'\in\mathcal D_S(\mathrm{range}(b))$, without repeated element (Lemma~\ref{lem:d-goodnodup}), Lemma~\ref{lem:d-fib} with $\pi=\mathrm{sh}$ gives
\[\prod_{s\in G'}\ \sum_{\theta:\,\mathrm{sh}(\theta)=s}[\mathrm{ct}(\theta)]\,\mathrm{arr}(l_\theta,N_\theta)=\sum_{\Gamma:\,\mathrm{sh}(\Gamma)=G'}\ \prod_{\theta\in\Gamma}[\mathrm{ct}(\theta)]\,\mathrm{arr}(l_\theta,N_\theta).\]
Hence the right side of \ref{it:r-d5} equals
\[
    \sum_{\Gamma}\mathrm{cl}\bigl(\bigl(\prod_{\theta\in\Gamma}[\mathrm{ct}(\theta)]\,\mathrm{arr}(l_\theta,N_\theta)\bigr)\cdot\langle o\rangle\bigr),
\]
summed over the finitely many multisets $\Gamma$ of tags with $\mathrm{sh}(\Gamma)\in\mathcal D_S(\mathrm{range}(b))$ (each $\Gamma$ determines $G'=\mathrm{sh}(\Gamma)$).

Each such $\Gamma$ has no repeated element, and $\langle o\rangle\in\mathrm{Off}(X_\theta^\uparrow)$ for all $\theta$, since the symbols of $o(\mathrm{lw}_b(x))$ lie in $\mathbb N\times\mathbb N$; so by Lemma~\ref{lem:d-closeblow} (with $\gamma=\mathrm{ct}$, $\hat\gamma=\hat c$) the term of $\Gamma$ equals
\[
    \mathrm{cl}\bigl(\bigl(\prod_{t\in\mathrm{bl}(\Gamma)}[\hat c(t)]\,\mathrm{arr}(v_t,T_t)\bigr)\cdot\langle o\rangle\bigr).
\]

Finally, by \eqref{eq:d-dia} and Lemma~\ref{lem:d-blow}(b), $\Gamma\mapsto\mathrm{bl}(\Gamma)$ is a bijection from these $\Gamma$ onto $\mathcal D_{S'}(\mathrm{range}(b))$, so the two sides agree.
\end{proof}

\subsection{Planar markings: the decorated plane graph statement}\label{sec:pc}

\sectionopening{In this subsection, we use a spanning tree and its Euler tour to characterize planarity by local conditions, without changing the number of tilings in Section~\ref{sec:ct}.}

This subsection proves the \emph{decorated plane graph statement} (Definition~\ref{def:pc-statement}), one of the hypotheses used to derive the cut claim (Definition~\ref{def:r-cut}). It says, roughly, that the discs of Definition~\ref{def:r-disc} with at most $M$ vertices of degree at most $3$ and boundary $\mathrm{range}(b)$ can be described by a polynomially large set $N$ of decorated vertices.

The symbols describe a spanning tree, an Euler tour around it, and the nested family of open chords along the tour (a \emph{planar marking}). Every disc is decorated by vertices from $N$ in exactly one way, up to the symbols that do not occur in it. Conversely, every net assembled from vertices in $N$ whose ports pair up with the outer vertex is a disc. Everything below is self-contained: no result from graph theory is quoted.

We use the notions of Definitions~\ref{def:r-net} and~\ref{def:r-disc} (ports, mates $d^\vee$, nets, the multiset $\partial G$, paired, linked, cycles, boundaries, turning, outer vertices $o(\lambda)$, and $\mathrm{Disc}$). As in \S\ref{sec:r-round}, statements are identified with their indicators in $\{0,1\}$, $|R|$ is the cardinality with multiplicity of a multiset $R$, $|\lambda|$ is the length of a list $\lambda$, and $\mathrm{range}(b)=(0,1,\ldots,b-1)$. For $a\in\mathbb N$ we write $a\bmod 0=a$. We write $[n]=\{0,\ldots,n-1\}$ and $\mathbb F_2=\mathbb Z/2$.

\subsubsection{Conventions and the statement}

Throughout, $E$ denotes a set, and a \emph{port} means a port over the disjoint union $\mathbb N\sqcup E$. We identify $\mathbb N$ and $E$ with their images in $\mathbb N\sqcup E$, and write $\mathrm{lab}(d)$ for the symbol of a port $d$. A port $(e,\epsilon)$ is \emph{edged} if $e\in E$ and a \emph{leg port} if $e\in\mathbb N$. The mate of an edged port is edged, and the mate of a leg port is a leg port.

For $l\in\mathbb N$ put $\iota_l=(l,1)$. If $v=(d_1,\ldots,d_k)$ is a finite list, we write $d\in v$ if $d$ is an entry of $v$. The \emph{corners} of $v$ are the pairs $(d_1,d_2),\ldots,(d_{k-1},d_k),(d_k,d_1)$; there is one corner $(d_1,d_1)$ if $k=1$ and none if $k=0$. For a property $Q$ of entries, the \emph{first entry of $v$ satisfying $Q$} is $d_{\min\{i:Q(d_i)\}}$, if $\{i:Q(d_i)\}\ne\emptyset$.

For a net $G$ let $\mathcal K(G)=\sum_{v\in G}\{\text{corners of }v\}$ (a multiset). The second coordinates of the corners of $v$ form $v$ rotated by one place, a permutation of $v$. Hence
\begin{equation}\label{eq:pc-corners}
\{p_1\}_{(p_1,p_2)\in\mathcal K(G)}=\partial G=\{p_2\}_{(p_1,p_2)\in\mathcal K(G)}\qquad\text{as multisets.}
\end{equation}
For a map $f:E\to E'$ and a port $d$ let $f_*(d)=d$ if $d$ is a leg port and $f_*(e,\epsilon)=(f(e),\epsilon)$ if $e\in E$. On lists, $f_*$ acts entrywise. Then $f_*(d^\vee)=f_*(d)^\vee$, $f_*(d)$ is edged if and only if $d$ is, and $f_*(d)=(l,\epsilon)\iff d=(l,\epsilon)$ for $l\in\mathbb N$.

\begin{definition}[decorated plane graph statement]\label{def:pc-statement}
The \emph{decorated plane graph statement} asserts: there is $C\in\mathbb N$ such that for all $b,M\in\mathbb N$ with $b\ge1$ there are a set $\Lambda$ and a finite set $N$ of finite lists of ports over $\mathbb N\sqcup\Lambda$ with:
\begin{enumerate}[label=(N\arabic*)]
\item\label{it:pc-n1} $|N|\le(M+b+1)^C$;
\item\label{it:pc-n2} every $v\in N$ has $|v|\le3$, and no entry of $v$ has the form $(l,0)$ with $l\in\mathbb N$;
\item\label{it:pc-n3} if $G$ is a net over $\mathbb N\sqcup\Lambda$ all of whose vertices lie in $N$ and $o(\mathrm{range}(b))+G$ is paired, then $|G|\le CM$ and $\mathrm{Disc}(\mathrm{range}(b),G)$;
\item\label{it:pc-n4} if $\lambda$ is a list of natural numbers and $G$ is a net over $\mathbb N\sqcup\Lambda$ all of whose vertices lie in $N$, such that $o(\lambda)+G$ is paired and $0$ occurs exactly once in $\lambda$, then $\lambda$ is a permutation of $\mathrm{range}(b)$;
\item\label{it:pc-n5} for every set $E$ and every net $G$ over $\mathbb N\sqcup E$ with $\mathrm{Disc}(\mathrm{range}(b),G)$, $|G|\le M$ and $|v|\le3$ for all vertices $v$ of $G$, there is $f:E\to\Lambda$ with $f_*(v)\in N$ for all vertices $v$ of $G$; moreover, every $f':E\to\Lambda$ with $f'_*(v)\in N$ for all vertices $v$ of $G$ satisfies $f'_*(v)=f_*(v)$ for all vertices $v$ of $G$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:pc-main}
The decorated plane graph statement holds, with $C=76$.
\end{theorem}

The proof is at the end of this subsection.

\subsubsection{Simple nets}

\begin{definition}\label{def:pc-simple}
Let $b\in\mathbb N$. A net $G$ over $\mathbb N\sqcup E$ is \emph{simple for $b$} if: $b\ge1$; $\partial G$ has no repeated element; $d^\vee\in\partial G$ for every edged $d\in\partial G$; and $(l,\epsilon)\in\partial G\iff(\epsilon=1\wedge l<b)$ for all $l\in\mathbb N$, $\epsilon\in\{0,1\}$.
\end{definition}

\begin{lemma}\label{lem:pc-paired}
Let $\lambda$ be a list of natural numbers and $G$ a net over $\mathbb N\sqcup E$ such that $o(\lambda)+G$ is paired.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{mult}_d(\partial G)=\mathrm{mult}_{d^\vee}(\partial G)$ for every edged port $d$.
\item If no port $(l,0)$ with $l\in\mathbb N$ lies in $\partial G$, then for every $l\in\mathbb N$, $\mathrm{mult}_{\iota_l}(\partial G)$ is the number of occurrences of $l$ in $\lambda$.
\item If $b\ge1$, $\lambda=\mathrm{range}(b)$, $\partial G$ has no repeated element, and no $(l,0)$ with $l\in\mathbb N$ lies in $\partial G$, then $G$ is simple for $b$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $X=\partial(o(\lambda)+G)=\{(l,0)\}_{l\in\lambda}+\partial G$; pairedness says $\mathrm{mult}_d(X)=\mathrm{mult}_{d^\vee}(X)$ for every port $d$. (a) Neither $d$ nor $d^\vee$ occurs in $o(\lambda)$. (b) $\mathrm{mult}_{\iota_l}(X)=\mathrm{mult}_{\iota_l}(\partial G)$, and, as $(l,0)\notin\partial G$, $\mathrm{mult}_{\iota_l^\vee}(X)=\mathrm{mult}_{(l,0)}(X)$ is the number of occurrences of $l$ in $\lambda$. (c) By (a), every edged $d\in\partial G$ has $d^\vee\in\partial G$. By hypothesis $(l,0)\notin\partial G$. By (b), $\iota_l\in\partial G\iff l\in\mathrm{range}(b)\iff l<b$.
\end{proof}

\begin{lemma}\label{lem:pc-cyclic}
Let $G$ be simple for $b$.
\begin{enumerate}[label=(\alph*)]
\item Every $d\in\partial G$ is an entry of exactly one vertex of $G$, denoted $v_G(d)$: if $v,v'$ are vertices of $G$ containing $d$, then $v=v'$. Moreover $v_G(d)$ has no repeated entry. Further, $\iota_0\in\partial G$, and if $d\in\partial G$ and $d^\vee\in\partial G$ then $d$ is edged.
\item For $d\in\partial G$ write $v_G(d)=(d_1,\ldots,d_k)$ and $d=d_i$, and put $\mathrm{nx}(d)=d_{i+1}$ if $i<k$ and $\mathrm{nx}(d)=d_1$ if $i=k$. Then $\mathrm{nx}$ is a permutation of $\partial G$ mapping the entries of each vertex to themselves, and the corners of a vertex $v$ are exactly the pairs $(d,\mathrm{nx}(d))$, $d\in v$.
\item For every map $\varphi$ from ports to $\mathbb F_2$ and every vertex $v$ of $G$, $\sum_{d\in v}\bigl(\varphi(d)+\varphi(\mathrm{nx}(d))\bigr)=0$.
\item A vertex $v$ of $G$ turns under $\varphi$ (Definition~\ref{def:r-disc}(c)) if and only if $\varphi(\mathrm{nx}(d))=\varphi(d^\vee)$ for all $d\in v$.
\item Let $Q$ be a property of ports and $v$ a vertex of $G$ with $Q(d)\Rightarrow Q(\mathrm{nx}(d))$ for every $d\in v$. If $Q$ holds at one entry of $v$, it holds at all entries of $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $d$ occurred in two different vertices, or in a vertex of multiplicity at least $2$ in $G$, or twice in one vertex, then $d$ would have multiplicity at least $2$ in $\partial G$. We have $\iota_0\in\partial G$ because $0<b$. If $d=(l,\epsilon)$ is a leg port, one of $d,d^\vee$ equals $(l,0)\notin\partial G$.
(b) By (a), $\partial G$ is the disjoint union of the entry sets of the vertices, and on each of them $\mathrm{nx}$ is the cyclic shift, a bijection. The description of the corners is their definition.
(c) Since $\mathrm{nx}$ permutes the distinct entries of $v$, $\sum_{d\in v}\varphi(\mathrm{nx}(d))=\sum_{d\in v}\varphi(d)$; now add in $\mathbb F_2$.
(d) If $v=()$, both conditions are vacuous. Otherwise $v=(d_1,\ldots,d_k)$, $k\ge1$, and the turning conditions $\varphi(d_{i+1})=\varphi(d_i^\vee)$ ($i<k$), $\varphi(d_1)=\varphi(d_k^\vee)$ read $\varphi(\mathrm{nx}(d_i))=\varphi(d_i^\vee)$ for all $i$.
(e) If $d\in v$ and $Q(d)$, then $Q(\mathrm{nx}^i(d))$ for all $i\in\mathbb N$, and $\{\mathrm{nx}^i(d):i\in\mathbb N\}$ is the set of entries of $v$, as $\mathrm{nx}$ is the cyclic shift on $v$ (proof of (b)).
\end{proof}

\subsubsection{Marks, spanning trees and tours}

\begin{definition}\label{def:pc-mark}
A \emph{mark} is a quintuple $(\delta,\upsilon,\tau,\eta,\sigma)\in\mathbb N\times\{0,1\}\times\mathbb N\times\mathbb N\times\mathbb N$; its entries are its \emph{depth}, \emph{parent indicator}, \emph{time}, \emph{height} and \emph{leg count}. Let $\mu$ be a map from ports to marks. We write
\[
    \mu(d)=(\delta_\mu(d),\upsilon_\mu(d),\tau_\mu(d),\eta_\mu(d),\sigma_\mu(d)),
\]
and drop the subscript $\mu$ when it is clear.
\begin{enumerate}[label=(\alph*)]
\item A port $d$ is a \emph{branch} port if it is edged and $\big(\upsilon(d)=1\ \text{or}\ \upsilon(d^\vee)=1\big)$. It is a \emph{chord} port if it is edged and not a branch port. Both notions are invariant under $d\mapsto d^\vee$.
\item $\mathrm{cr}(d)=d^\vee$ if $d$ is a branch port, and $\mathrm{cr}(d)=d$ otherwise. Since $d^\vee$ is a branch port if and only if $d$ is, $\mathrm{cr}$ is an involution of the set of ports. Moreover $\mathrm{cr}(d)\in\{d,d^\vee\}$, and $\mathrm{cr}(d)\ne d$ only if $d$ is edged.
\item $\mathrm{rise}(d)\in\mathbb Z$ is defined by
\[
\mathrm{rise}(d)=\begin{cases}1&\text{if $d$ is a chord port and }\tau(d)<\tau(d^\vee),\\-1&\text{if $d$ is a chord port and }\tau(d)\ge\tau(d^\vee),\\0&\text{if $d$ is not a chord port}.\end{cases}
\]
\item A finite list $v$ of ports is a \emph{tree vertex} for $\mu$ if:
\begin{enumerate}[label=(T\arabic*)]
\item\label{it:pc-t1} all entries of $v$ have the same depth;
\item\label{it:pc-t2} if $\iota_0\in v$ then $\delta(\iota_0)=0$;
\item\label{it:pc-t3} $\delta(d)\le\delta(d^\vee)+1$ for every edged $d\in v$;
\item\label{it:pc-t4} for every $d\in v$: $\upsilon(d)=1$ if and only if $d$ is the first entry of $v$ satisfying \emph{$c$ is edged and $\delta(c^\vee)<\delta(c)$};
\item\label{it:pc-t5} $\iota_0\in v$, or $\upsilon(d)=1$ for some $d\in v$.
\end{enumerate}
\item If $G$ is simple for $b$ and $d\in\partial G$, put $\mathrm{af}(d)=\mathrm{nx}(\mathrm{cr}(d))$ (this is defined by Lemma~\ref{lem:pc-after}(a) below).
\end{enumerate}
\end{definition}
Branch and chord ports, $\mathrm{cr}$ and $\mathrm{af}$ depend only on the parent indicators. Tree vertices depend only on depths and parent indicators.

\begin{lemma}\label{lem:pc-after}
Let $\mu$ be a map from ports to marks.
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a multiset of ports with $\mathrm{mult}_d(X)=\mathrm{mult}_{d^\vee}(X)$ for every edged $d$. Then $\{\mathrm{cr}(d)\}_{d\in X}=X$. In particular, if $G$ is simple for $b$, then $\mathrm{cr}$ maps $\partial G$ bijectively onto itself.
\item If $G$ is simple for $b$, then $\mathrm{af}$ is a permutation of $\partial G$, and $\mathrm{af}(\mathrm{cr}(d))=\mathrm{nx}(d)$ for $d\in\partial G$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $\mathrm{cr}$ is an involution, $\mathrm{mult}_d\{\mathrm{cr}(c)\}_{c\in X}=\mathrm{mult}_{\mathrm{cr}(d)}(X)=\mathrm{mult}_d(X)$, as either $\mathrm{cr}(d)=d$, or $d$ is edged and $\mathrm{cr}(d)=d^\vee$. For simple $G$ the hypothesis holds for $X=\partial G$: each edged port in $\partial G$ occurs once, together with its mate. (b) By Lemma~\ref{lem:pc-cyclic}(b), $\mathrm{af}$ is the composite of the permutations $\mathrm{cr}|_{\partial G}$ and $\mathrm{nx}$, and $\mathrm{cr}^2=\mathrm{id}$.
\end{proof}

\begin{definition}\label{def:pc-tree}
Let $G$ be a net over $\mathbb N\sqcup E$, $b\in\mathbb N$ and $\mu$ a map from ports to marks. Then $\mu$ is a \emph{tree} on $G$ (for $b$) if $G$ is simple for $b$ and every vertex of $G$ is a tree vertex for $\mu$. It is a \emph{tour} on $G$ if moreover $\tau(\iota_0)=0$, and $\tau(\mathrm{af}(d))=\tau(d)+1$ for every $d\in\partial G$ with $\mathrm{af}(d)\ne\iota_0$.
\end{definition}

\begin{lemma}\label{lem:pc-descend}
Let $\mu$ be a tree on $G$ for $b$.
\begin{enumerate}[label=(\alph*)]
\item If $d\in\partial G$ and $\upsilon(d)=1$, then $d$ is edged and $\delta(d^\vee)<\delta(d)$.
\item Let $Q$ be a property of ports such that: $Q(\iota_0)$; $Q(d)\Rightarrow Q(d')$ for every vertex $v$ of $G$ and $d,d'\in v$; and $Q(d^\vee)\Rightarrow Q(d)$ for every $d\in\partial G$ with $\upsilon(d)=1$. Then $Q(d)$ for all $d\in\partial G$.
\item $G$ is linked.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \ref{it:pc-t4} for $v_G(d)$, $d$ satisfies the property named there.
(b) Strong induction on $\delta(d)$, $d\in\partial G$. Let $v=v_G(d)$. By \ref{it:pc-t5}, either $\iota_0\in v$, and then $Q(d)$ follows from $Q(\iota_0)$; or some $c\in v$ has $\upsilon(c)=1$. In the second case, by (a) $c$ is edged and $\delta(c^\vee)<\delta(c)=\delta(d)$ (using \ref{it:pc-t1}), and $c^\vee\in\partial G$ by simplicity. By induction $Q(c^\vee)$, hence $Q(c)$, hence $Q(d)$.
(c) By \ref{it:pc-t5} every vertex of $G$ is nonempty. Let $U\subseteq\mathbb N\sqcup E$ be such that each vertex has all or none of its entry symbols in $U$. Apply (b) to $Q(d):\ \mathrm{lab}(d)\in U\iff0\in U$. It holds at $\iota_0$; it is constant on vertices by the choice of $U$; and $Q(d^\vee)\iff Q(d)$ as $\mathrm{lab}(d^\vee)=\mathrm{lab}(d)$. Hence every symbol of an element of $\partial G$ lies in $U$ if $0\in U$, and none does otherwise.
\end{proof}

\begin{lemma}\label{lem:pc-acyclic}
Let $\mu$ be a tree on $G$ for $b$, and let $g$ be a map from ports to $\mathbb F_2$ such that: $g(d)=0$ for every $d\in\partial G$ that is not a branch port; $g(d^\vee)=g(d)$ for every branch port $d$; and $\sum_{d\in v}g(d)=0$ for every vertex $v$ of $G$. Then $g(d)=0$ for all $d\in\partial G$.
\end{lemma}
\begin{proof}
Suppose not; choose $d\in\partial G$ with $g(d)\ne0$ and $\delta(d)$ maximal, and let $v=v_G(d)$. \emph{Claim:} $\upsilon(c)=1$ for every $c\in v$ with $g(c)\ne0$. Such $c$ is a branch port, so $\upsilon(c)=1$ or $\upsilon(c^\vee)=1$. If $\upsilon(c^\vee)=1$, then $c^\vee\in\partial G$ and Lemma~\ref{lem:pc-descend}(a) for $c^\vee$ gives $\delta(c)<\delta(c^\vee)$; but $g(c^\vee)=g(c)\ne0$, so maximality gives $\delta(c^\vee)\le\delta(d)=\delta(c)$, a contradiction. By \ref{it:pc-t4} at most one entry of $v$ has parent indicator $1$, so $d$ is the only entry of $v$ with $g\ne0$, and, $v$ having no repeated entry, $\sum_{c\in v}g(c)=g(d)\ne0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:pc-reach}
Let $\mu$ be a tree on $G$ for $b$. For every $d\in\partial G$ there is $k\in\mathbb N$ with $\mathrm{af}^k(\iota_0)=d$.
\end{lemma}
\begin{proof}
Let $O=\{\mathrm{af}^k(\iota_0):k\in\mathbb N\}\subseteq\partial G$. Then $\mathrm{af}(O)\subseteq O$, so $\mathrm{af}(O)=O$ as $\mathrm{af}$ is injective and $O$ finite. Hence $\mathrm{af}(d)\in O\iff d\in O$ for $d\in\partial G$, and by Lemma~\ref{lem:pc-after}(b), $\mathrm{nx}(d)=\mathrm{af}(\mathrm{cr}(d))\in O\iff\mathrm{cr}(d)\in O$.

Let $\chi=\mathbf 1_O$, with values in $\mathbb F_2$, and $g(d)=\chi(d)+\chi(\mathrm{cr}(d))$. If $d$ is not a branch port, $g(d)=0$. If $d$ is a branch port, $g(d^\vee)=\chi(d^\vee)+\chi(d)=g(d)$. For a vertex $v$, $\sum_{d\in v}g(d)=\sum_{d\in v}(\chi(d)+\chi(\mathrm{nx}(d)))=0$ by Lemma~\ref{lem:pc-cyclic}(c). By Lemma~\ref{lem:pc-acyclic}, $\mathrm{cr}(d)\in O\iff d\in O$ for all $d\in\partial G$.

Now apply Lemma~\ref{lem:pc-descend}(b) to the property $d\in O$: $\iota_0\in O$; if $d\in v$ and $d\in O$, then $\mathrm{cr}(d)\in O$, so $\mathrm{nx}(d)\in O$, and all entries of $v$ lie in $O$ by Lemma~\ref{lem:pc-cyclic}(e); if $\upsilon(d)=1$ and $d^\vee\in O$, then $d$ is a branch port, so $\mathrm{cr}(d)=d^\vee\in O$ and $d\in O$. Hence $O=\partial G$.
\end{proof}

\begin{lemma}\label{lem:pc-walk}
Let $\mu$ be a tour on $G$ for $b$.
\begin{enumerate}[label=(\alph*)]
\item Let $Q$ be a property of ports with $Q(\iota_0)$ and $Q(d)\Rightarrow Q(\mathrm{af}(d))$ for every $d\in\partial G$ with $\mathrm{af}(d)\ne\iota_0$. Then $Q(d)$ for all $d\in\partial G$.
\item If $d,d'\in\partial G$ and $\tau(d)=\tau(d')$, then $d=d'$.
\item If $d\in\partial G$ and $\mathrm{af}(d)=\iota_0$, then $\tau(c)\le\tau(d)$ for all $c\in\partial G$.
\item If $d\in\partial G$ is edged, then $\tau(d^\vee)\ne\tau(d)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Strong induction on $\tau(d)$. If $d=\iota_0$, $Q(d)$ is a hypothesis. Otherwise, by Lemma~\ref{lem:pc-after}(b), $d=\mathrm{af}(c)$ with $c\in\partial G$. Then $\tau(d)=\tau(c)+1$, so $Q(c)$ holds by induction, and hence $Q(d)$.
(b) By (a), $\mathrm{af}^{\tau(d)}(\iota_0)=d$ for all $d\in\partial G$: this holds at $\iota_0$ as $\tau(\iota_0)=0$, and if it holds at $d$ and $\mathrm{af}(d)\ne\iota_0$, then $\mathrm{af}^{\tau(\mathrm{af}(d))}(\iota_0)=\mathrm{af}^{\tau(d)+1}(\iota_0)=\mathrm{af}(d)$. Hence $d=\mathrm{af}^{\tau(d)}(\iota_0)=\mathrm{af}^{\tau(d')}(\iota_0)=d'$.

(c) Apply (a) to $Q(c)$: $\tau(c)\le\tau(d)$. It holds at $\iota_0$. If it holds at $c$ and $\mathrm{af}(c)\ne\iota_0$, then $c\ne d$, so $\tau(c)\ne\tau(d)$ by (b), so $\tau(\mathrm{af}(c))=\tau(c)+1\le\tau(d)$.
(d) $d^\vee\in\partial G$ and $d^\vee\ne d$; apply (b).
\end{proof}

\subsubsection{Open chords, passed legs and planarity}

\begin{definition}\label{def:pc-nested}
Let $G$ be simple for $b$ and $\mu$ a map from ports to marks. For $t\in\mathbb N$ put
\[
\mathcal O(t)=\{d\in\partial G\ \text{a chord port}:\ \tau(d)<t\le\tau(d^\vee)\},\qquad\mathcal P(t)=\{l\in[b]:\ \tau(\iota_l)<t\}.
\]
For $g:\mathbb N\sqcup E\to\mathbb F_2$ and a port $d$, the \emph{colour} of $d$ is
\[
\mathrm{col}_g(d)=\sum_{c\in\mathcal O(\tau(d))}g(\mathrm{lab}(c))+\sum_{l\in\mathcal P(\tau(d))}g(l)\in\mathbb F_2.
\]
We say $\mu$ is \emph{nested} on $G$ if:
\begin{enumerate}[label=(Ne\arabic*)]
\item\label{it:pc-ne1} $\mathcal O(\tau(d^\vee))=\mathcal O(\tau(d))\cup\{d\}$ for every chord port $d\in\partial G$ with $\tau(d)<\tau(d^\vee)$;
\item\label{it:pc-ne2} $\mathcal O(\tau(\iota_l))=\emptyset$ for every $l<b$;
\item\label{it:pc-ne3} $\mathcal P(\tau(\iota_l))=[l]$ for every $l<b$.
\end{enumerate}
\end{definition}
By definition, $\mathcal O(0)=\mathcal P(0)=\emptyset$, $d\notin\mathcal O(\tau(d))$ and $l\notin\mathcal P(\tau(\iota_l))$.

\begin{lemma}\label{lem:pc-open-step}
Let $\mu$ be a tour on $G$ for $b$, and $d\in\partial G$.
\begin{enumerate}[label=(\alph*)]
\item Let $c$ be a port with $c\notin\{d,d^\vee\}$ if $c$ is a chord port. Then $c\in\mathcal O(\tau(d)+1)\iff c\in\mathcal O(\tau(d))$.
\item $\mathcal O(\tau(\mathrm{af}(d)))=\mathcal O(\tau(d)+1)$.
\item For every abelian group $A$ and every $g:\mathbb N\sqcup E\to A$,
\[
\sum_{c\in\mathcal O(\tau(\mathrm{af}(d)))}g(\mathrm{lab}(c))=\sum_{c\in\mathcal O(\tau(d))}g(\mathrm{lab}(c))+\mathrm{rise}(d)\,g(\mathrm{lab}(d)).
\]
In particular $|\mathcal O(\tau(\mathrm{af}(d)))|=|\mathcal O(\tau(d))|+\mathrm{rise}(d)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We may assume that $c\in\partial G$ is a chord port. Then $c^\vee\in\partial G$, and $\tau(c)\ne\tau(d)$ and $\tau(c^\vee)\ne\tau(d)$ by Lemma~\ref{lem:pc-walk}(b). Hence $\tau(c)<\tau(d)+1\iff\tau(c)<\tau(d)$, and $\tau(d)+1\le\tau(c^\vee)\iff\tau(d)\le\tau(c^\vee)$.
(b) If $\mathrm{af}(d)\ne\iota_0$ this is the tour property. If $\mathrm{af}(d)=\iota_0$, the left side is $\mathcal O(0)=\emptyset$. For a chord port $c\in\partial G$, Lemma~\ref{lem:pc-walk}(c) gives $\tau(c^\vee)\le\tau(d)<\tau(d)+1$, so $c\notin\mathcal O(\tau(d)+1)$.
(c) By (b) we compare $\mathcal O(\tau(d)+1)$ with $\mathcal O(\tau(d))$. Ports $c$ other than $d,d^\vee$ satisfy the hypothesis of (a), since $d^\vee$ is a chord port if and only if $d$ is.
\emph{Case 1: $d$ is a chord port and $\tau(d)<\tau(d^\vee)$.} Then $d\in\mathcal O(\tau(d)+1)\setminus\mathcal O(\tau(d))$, and $d^\vee$ lies in neither set (that would require $\tau(d^\vee)<\tau(d)+1$). Hence $\mathcal O(\tau(d)+1)=\mathcal O(\tau(d))\sqcup\{d\}$, and the sums differ by $g(\mathrm{lab}(d))$; here $\mathrm{rise}(d)=1$.
\emph{Case 2: $d$ is a chord port and $\tau(d)\ge\tau(d^\vee)$,} so $\tau(d^\vee)<\tau(d)$ by Lemma~\ref{lem:pc-walk}(d). Then the chord port $d^\vee$ lies in $\mathcal O(\tau(d))\setminus\mathcal O(\tau(d)+1)$, and $d$ lies in neither set (that would require $\tau(d)<\tau(d^\vee)$). Hence $\mathcal O(\tau(d))=\mathcal O(\tau(d)+1)\sqcup\{d^\vee\}$, and since $\mathrm{lab}(d^\vee)=\mathrm{lab}(d)$ the sums differ by $-g(\mathrm{lab}(d))$; here $\mathrm{rise}(d)=-1$.
\emph{Case 3: $d$ is not a chord port.} Then neither is $d^\vee$, (a) applies to all $c$, the two sets agree, and $\mathrm{rise}(d)=0$.
The last assertion is the case $A=\mathbb Z$, $g=1$.
\end{proof}

\begin{lemma}\label{lem:pc-pass-step}
Let $\mu$ be a tour on $G$ for $b$, and $d\in\partial G$.
\begin{enumerate}[label=(\alph*)]
\item If $F$ is a map on finite subsets of $\mathbb N$ with $F([b])=F(\emptyset)$, then $F(\mathcal P(\tau(\mathrm{af}(d))))=F(\mathcal P(\tau(d)+1))$.
\item If $d$ is edged, then $\mathcal P(\tau(d)+1)=\mathcal P(\tau(d))$.
\item If $l<b$, then $\mathcal P(\tau(\iota_l)+1)=\mathcal P(\tau(\iota_l))\sqcup\{l\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\mathrm{af}(d)\ne\iota_0$ this is the tour property. Otherwise the left side is $F(\mathcal P(0))=F(\emptyset)=F([b])$, and $\mathcal P(\tau(d)+1)=[b]$ because $\tau(\iota_l)\le\tau(d)$ for all $l<b$ by Lemma~\ref{lem:pc-walk}(c).
For (b) and (c) note: if $k<b$ and $\iota_k\ne d$, then $\tau(\iota_k)\ne\tau(d)$ by Lemma~\ref{lem:pc-walk}(b), so $k\in\mathcal P(\tau(d)+1)\iff k\in\mathcal P(\tau(d))$.
(b) An edged $d$ is not of the form $\iota_k$. (c) Apply the note with $d=\iota_l$ to $k\ne l$; and $l\in\mathcal P(\tau(\iota_l)+1)\setminus\mathcal P(\tau(\iota_l))$.
\end{proof}

\begin{lemma}\label{lem:pc-colour-step}
Let $\mu$ be a tour on $G$ for $b$ and $g:\mathbb N\sqcup E\to\mathbb F_2$ with $\sum_{l<b}g(l)=0$. Let $d\in\partial G$.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{col}_g(\mathrm{af}(d))=\mathrm{col}_g(d)$ if $d$ is a branch port, and $\mathrm{col}_g(\mathrm{af}(d))=\mathrm{col}_g(d)+g(\mathrm{lab}(d))$ otherwise.
\item $\mathrm{col}_g(\mathrm{nx}(d))=\mathrm{col}_g(d^\vee)$ if $d$ is a branch port, and $\mathrm{col}_g(\mathrm{nx}(d))=\mathrm{col}_g(d)+g(\mathrm{lab}(d))$ otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:pc-open-step}(c), and Lemma~\ref{lem:pc-pass-step}(a) with $F(s)=\sum_{l\in s}g(l)$ (note $F([b])=0=F(\emptyset)$),
\[
\mathrm{col}_g(\mathrm{af}(d))=\sum_{c\in\mathcal O(\tau(d))}g(\mathrm{lab}(c))+\mathrm{rise}(d)g(\mathrm{lab}(d))+\sum_{l\in\mathcal P(\tau(d)+1)}g(l).
\]
If $d$ is edged, $\mathcal P(\tau(d)+1)=\mathcal P(\tau(d))$ by Lemma~\ref{lem:pc-pass-step}(b), and $\mathrm{rise}(d)g(\mathrm{lab}(d))$ is $0$ for a branch port and $\pm g(\mathrm{lab}(d))=g(\mathrm{lab}(d))$ for a chord port. If $d$ is not edged, then $d=\iota_l$ with $l<b$ by simplicity, $d$ is not a branch port, $\mathrm{rise}(d)=0$, and $\sum_{k\in\mathcal P(\tau(d)+1)}g(k)=\sum_{k\in\mathcal P(\tau(d))}g(k)+g(\mathrm{lab}(d))$ by Lemma~\ref{lem:pc-pass-step}(c).
(b) By Lemma~\ref{lem:pc-after}(b), $\mathrm{nx}(d)=\mathrm{af}(\mathrm{cr}(d))$ with $\mathrm{cr}(d)\in\partial G$. Apply (a) to $\mathrm{cr}(d)$, which is a branch port if and only if $d$ is. If $d$ is a branch port, $\mathrm{cr}(d)=d^\vee$; otherwise $\mathrm{cr}(d)=d$.
\end{proof}

\begin{proposition}\label{prop:pc-plane-of-nested}
Let $\mu$ be a tour on $G$ for $b$ which is nested on $G$. Then every cycle of $o(\mathrm{range}(b))+G$ is a boundary of $o(\mathrm{range}(b))+G$.
\end{proposition}
\begin{proof}
Let $f$ be a cycle of $o(\mathrm{range}(b))+G$. The outer vertex $o(\mathrm{range}(b))=((b-1,0),\ldots,(0,0))$ gives $\sum_{l<b}f(l)=0$. Write $\mathrm{col}=\mathrm{col}_f$ and $S_n=\sum_{k<n}f(k)$. For $n<b$, \ref{it:pc-ne2} and \ref{it:pc-ne3} give
\begin{equation}\label{eq:pc-colleg}
\mathrm{col}(\iota_n)=S_n.
\end{equation}
Define
\[
\varphi(d)=\begin{cases}\mathrm{col}(d)&\text{if }d\in\partial G,\\ \mathrm{col}(d^\vee)+f(\mathrm{lab}(d))&\text{if }d\notin\partial G;\end{cases}
\]
in particular $\varphi(l,0)=\mathrm{col}(\iota_l)+f(l)$, as $(l,0)\notin\partial G$.

\emph{Step 1: if $d\in\partial G$ is not a branch port, then $\varphi(d^\vee)=\varphi(d)+f(\mathrm{lab}(d))$.} If $d$ is not edged, then $d=\iota_l$ and this is the definition of $\varphi(l,0)$. Suppose $d$ is edged, hence a chord port. First let $c\in\partial G$ be any chord port with $\tau(c)<\tau(c^\vee)$; we show $\mathrm{col}(c^\vee)=\mathrm{col}(c)+f(\mathrm{lab}(c))$.

For $l<b$, \ref{it:pc-ne2} gives $c\notin\mathcal O(\tau(\iota_l))$, i.e.\ $\neg(\tau(c)<\tau(\iota_l)\le\tau(c^\vee))$, and $\tau(\iota_l)\ne\tau(c)$ by Lemma~\ref{lem:pc-walk}(b). Hence $\tau(\iota_l)<\tau(c^\vee)\iff\tau(\iota_l)<\tau(c)$, so $\mathcal P(\tau(c^\vee))=\mathcal P(\tau(c))$. With $\mathcal O(\tau(c^\vee))=\mathcal O(\tau(c))\sqcup\{c\}$ from \ref{it:pc-ne1}, this gives the claim.

Now if $\tau(d)<\tau(d^\vee)$, apply the claim to $c=d$. Otherwise $\tau(d^\vee)<\tau(d)$ by Lemma~\ref{lem:pc-walk}(d); apply the claim to $c=d^\vee$ and use $\mathrm{lab}(d^\vee)=\mathrm{lab}(d)$ and characteristic $2$. Since $d,d^\vee\in\partial G$, $\varphi=\mathrm{col}$ at both.

\emph{Step 2: $\varphi(\mathrm{nx}(d))=\varphi(d^\vee)$ for $d\in\partial G$.} Here $\mathrm{nx}(d)\in\partial G$, so $\varphi(\mathrm{nx}(d))=\mathrm{col}(\mathrm{nx}(d))$; use Lemma~\ref{lem:pc-colour-step}(b). If $d$ is a branch port, the value is $\mathrm{col}(d^\vee)=\varphi(d^\vee)$, as $d^\vee\in\partial G$. Otherwise it is $\mathrm{col}(d)+f(\mathrm{lab}(d))=\varphi(d^\vee)$ by Step 1.

\emph{Step 3: $f(\mathrm{lab}(d))=\varphi(d)+\varphi(d^\vee)$ for $d\in\partial G$.} Apply Lemma~\ref{lem:pc-acyclic} to $g(d)=f(\mathrm{lab}(d))+\varphi(d)+\varphi(d^\vee)$. It vanishes at non-branch ports of $\partial G$ by Step 1, satisfies $g(d^\vee)=g(d)$ for every port $d$, and for a vertex $v$ of $G$, $\sum_{d\in v}f(\mathrm{lab}(d))=0$ because $f$ is a cycle, while $\sum_{d\in v}(\varphi(d)+\varphi(d^\vee))=\sum_{d\in v}(\varphi(d)+\varphi(\mathrm{nx}(d)))=0$ by Step 2 and Lemma~\ref{lem:pc-cyclic}(c).

\emph{Conclusion.} The ports of $o(\mathrm{range}(b))+G$ are those of $\partial G$ and the $(l,0)=\iota_l^\vee$ with $l<b$. For both kinds, Step 3 (applied to $d$, respectively to $\iota_l\in\partial G$) gives $f(\mathrm{lab}(d))=\varphi(d)+\varphi(d^\vee)$. Every vertex of $G$ turns under $\varphi$ by Step 2 and Lemma~\ref{lem:pc-cyclic}(d). For the outer vertex, write $p_i=(b-i,0)$ for $1\le i\le b$.

By \eqref{eq:pc-colleg}, $\varphi(\iota_n)=S_n$ and $\varphi(n,0)=S_{n+1}$ for $n<b$. For $1\le i<b$ we get
\[
    \varphi(p_{i+1})=\varphi(b-i-1,0)=S_{b-i}=\varphi(\iota_{b-i})=\varphi(p_i^\vee).
\]
Also
\[
    \varphi(p_b^\vee)=\varphi(\iota_0)=S_0=0=S_b=\varphi(b-1,0)=\varphi(p_1).
\]
So the outer vertex turns, and $f$ is a boundary.
\end{proof}

\begin{lemma}\label{lem:pc-colour-of-plane}
Let $\mu$ be a tour on $G$ for $b$. Suppose every cycle of $o(\mathrm{range}(b))+G$ is a boundary of $o(\mathrm{range}(b))+G$. Let $g:\mathbb N\sqcup E\to\mathbb F_2$ with $\sum_{l<b}g(l)=0$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{col}_g(d^\vee)=\mathrm{col}_g(d)+g(\mathrm{lab}(d))$ for every chord port $d\in\partial G$;
\item $\mathrm{col}_g(\iota_l)=\sum_{k<l}g(k)$ for every $l<b$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\mathrm{col}=\mathrm{col}_g$. For $d\in\partial G$ we have $(\mathrm{lab}(d),1)\in\partial G$: leg ports in $\partial G$ are of the form $\iota_l$, and if $d=(e,0)$ is edged then $d^\vee\in\partial G$. Define $f:\mathbb N\sqcup E\to\mathbb F_2$ by
\[
f(e)=\begin{cases}\mathrm{col}(d)+\mathrm{col}(d^\vee)&\text{if }d=(e,1)\in\partial G\text{ is a branch port},\\ g(e)&\text{if }d=(e,1)\in\partial G\text{ is not a branch port},\\ 0&\text{if }(e,1)\notin\partial G.\end{cases}
\]

Since branch ports and the sum $\mathrm{col}(d)+\mathrm{col}(d^\vee)$ are invariant under $d\mapsto d^\vee$, we get for every $d\in\partial G$:
\begin{equation}\label{eq:pc-fdef}
f(\mathrm{lab}(d))=\begin{cases}\mathrm{col}(d)+\mathrm{col}(d^\vee)&\text{if $d$ is a branch port},\\ g(\mathrm{lab}(d))&\text{otherwise}.\end{cases}
\end{equation}
In particular $f(l)=g(l)$ for $l<b$, as $\iota_l$ is not a branch port.

\emph{$f$ is a cycle of $o(\mathrm{range}(b))+G$.} The outer vertex gives $\sum_{l<b}f(l)=\sum_{l<b}g(l)=0$. For a vertex $v$ of $G$ and $d\in v$, \eqref{eq:pc-fdef} and Lemma~\ref{lem:pc-colour-step}(b) give $f(\mathrm{lab}(d))=\mathrm{col}(d)+\mathrm{col}(\mathrm{nx}(d))$; summing over $v$ gives $0$ by Lemma~\ref{lem:pc-cyclic}(c). For the support condition, suppose $(e,\epsilon)$ is not a port of $o(\mathrm{range}(b))+G$; we show $(e,1)\notin\partial G$.

If $e=l\in\mathbb N$ and $\epsilon=0$, then $l\ge b$, so $\iota_l\notin\partial G$. If $\epsilon=1$ this is immediate. If $e\in E$ and $\epsilon=0$, then $(e,1)\notin\partial G$, since otherwise its mate $(e,0)$ would lie in $\partial G$.

Hence there is $\varphi$ with $f(\mathrm{lab}(d))=\varphi(d)+\varphi(d^\vee)$ for all ports $d$ of $o(\mathrm{range}(b))+G$, such that all vertices, including the outer one, turn under $\varphi$. By \eqref{eq:pc-fdef}, for $d\in\partial G$ not a branch port,
\begin{equation}\label{eq:pc-phinb}
\varphi(d^\vee)=\varphi(d)+g(\mathrm{lab}(d)).
\end{equation}
\emph{Claim: $\mathrm{col}(d)=\varphi(d)-\varphi(\iota_0)$ for all $d\in\partial G$.} We use Lemma~\ref{lem:pc-walk}(a). At $\iota_0$ both sides vanish, since $\tau(\iota_0)=0$ and $\mathcal O(0)=\mathcal P(0)=\emptyset$. Suppose the claim holds at $d\in\partial G$. The vertex $v_G(\mathrm{cr}(d))$ turns under $\varphi$, so Lemma~\ref{lem:pc-cyclic}(d) gives
\[
    \varphi(\mathrm{af}(d))=\varphi(\mathrm{nx}(\mathrm{cr}(d)))=\varphi(\mathrm{cr}(d)^\vee).
\]

If $d$ is a branch port this is $\varphi(d)$, and $\mathrm{col}(\mathrm{af}(d))=\mathrm{col}(d)$ by Lemma~\ref{lem:pc-colour-step}(a). Otherwise it is $\varphi(d^\vee)=\varphi(d)+g(\mathrm{lab}(d))$, and $\mathrm{col}(\mathrm{af}(d))=\mathrm{col}(d)+g(\mathrm{lab}(d))$ by the same lemma. Either way the claim holds at $\mathrm{af}(d)$.

(a) A chord port $d$ is not a branch port, and $d^\vee\in\partial G$. By the claim and \eqref{eq:pc-phinb},
\[
    \mathrm{col}(d^\vee)=\varphi(d)+g(\mathrm{lab}(d))-\varphi(\iota_0)=\mathrm{col}(d)+g(\mathrm{lab}(d)).
\]

(b) Write $p_i=(b-i,0)$. The turning of the outer vertex gives $\varphi(p_{i+1})=\varphi(p_i^\vee)$ for $1\le i<b$. With $l=b-1-i$ this reads $\varphi(l,0)=\varphi(\iota_{l+1})$ for $0\le l\le b-2$. We induct on $l$. For $l=0$, the claim gives $\mathrm{col}(\iota_0)=0$. If $l+1<b$, then by the claim, the turning relation, and \eqref{eq:pc-phinb} for the non-branch port $\iota_l$,
\[
\begin{aligned}\mathrm{col}(\iota_{l+1})&=\varphi(\iota_{l+1})-\varphi(\iota_0)=\varphi(l,0)-\varphi(\iota_0)\\&=\varphi(\iota_l)+g(l)-\varphi(\iota_0)=\mathrm{col}(\iota_l)+g(l)=\textstyle\sum_{k<l+1}g(k).\end{aligned}\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:pc-nested-of-plane}
Let $\mu$ be a tour on $G$ for $b$. Suppose every cycle of $o(\mathrm{range}(b))+G$ is a boundary of $o(\mathrm{range}(b))+G$. Then $\mu$ is nested on $G$.
\end{proposition}
\begin{proof}
\emph{Step 1.} Let $c\in\mathcal O(t)$ for some $t$. Thus $c\in\partial G$ is a chord port with $\tau(c)<\tau(c^\vee)$, and $\mathrm{lab}(c)\in E$. We show:
(i) for every chord port $d\in\partial G$ with $\mathrm{lab}(d)\ne\mathrm{lab}(c)$, $c\in\mathcal O(\tau(d^\vee))\iff c\in\mathcal O(\tau(d))$;
(ii) $c\notin\mathcal O(\tau(\iota_l))$ for all $l<b$.
Let $g=\mathbf 1_{\{\mathrm{lab}(c)\}}:\mathbb N\sqcup E\to\mathbb F_2$. Then $g|_{\mathbb N}=0$, so $\sum_{l<b}g(l)=0$. The ports with symbol $\mathrm{lab}(c)$ are $c$ and $c^\vee$. Moreover $c^\vee$ lies in no $\mathcal O(t')$, since that would need $\tau(c^\vee)<t'\le\tau(c)$. Hence $\mathrm{col}_g(d)=[c\in\mathcal O(\tau(d))]$.

Lemma~\ref{lem:pc-colour-of-plane}(a), with $g(\mathrm{lab}(d))=0$, gives (i). Lemma~\ref{lem:pc-colour-of-plane}(b) gives $\mathrm{col}_g(\iota_l)=0$, which is (ii).

\ref{it:pc-ne2} follows from (ii). For \ref{it:pc-ne1}, let $d\in\partial G$ be a chord port with $\tau(d)<\tau(d^\vee)$. Then $d\in\mathcal O(\tau(d^\vee))$. Let $c\ne d$ lie in $\mathcal O(\tau(d^\vee))\cup\mathcal O(\tau(d))$. If $\mathrm{lab}(c)=\mathrm{lab}(d)$, then $c=d^\vee$, and $d^\vee\in\mathcal O(t)$ would need $\tau(d^\vee)<\tau(d)$, which is false. So $\mathrm{lab}(c)\ne\mathrm{lab}(d)$, and by (i), $c$ lies in both sets. Hence $\mathcal O(\tau(d^\vee))=\mathcal O(\tau(d))\cup\{d\}$.

For \ref{it:pc-ne3}, let $l<b$. If $l=0$, both sides are empty since $\tau(\iota_0)=0$. Let $l\ge1$. By Lemma~\ref{lem:pc-walk}(b), $\tau(\iota_l)\ne\tau(\iota_0)=0$, so $0\in\mathcal P(\tau(\iota_l))$, which settles $k=0$. Elements $k\ge b$ lie in neither $\mathcal P(\tau(\iota_l))$ nor $[l]$. Let $0<k<b$ and $g=\mathbf 1_{\{k\}}+\mathbf 1_{\{0\}}$ (values in $\mathbb F_2$). Then $\sum_{j<b}g(j)=1+1=0$. By \ref{it:pc-ne2}, $\mathcal O(\tau(\iota_l))=\emptyset$, so
\[
\mathrm{col}_g(\iota_l)=[k\in\mathcal P(\tau(\iota_l))]+[0\in\mathcal P(\tau(\iota_l))]=[k\in\mathcal P(\tau(\iota_l))]+1,
\]
and Lemma~\ref{lem:pc-colour-of-plane}(b) gives $\mathrm{col}_g(\iota_l)=\sum_{j<l}g(j)=[k<l]+1$. Hence $k\in\mathcal P(\tau(\iota_l))\iff k<l$.
\end{proof}

\subsubsection{Consistent markings}

\begin{definition}\label{def:pc-passes}
Let $b,B\in\mathbb N$ and let $\mu$ be a map from ports to marks.
\begin{enumerate}[label=(\alph*)]
\item For ports $d,d'$, the relation $\mathrm{Step}_\mu(d,d')$ means: (S1) if $d'\ne\iota_0$ then $\tau(d')=\tau(d)+1$; (S2) $\eta(d')=\eta(d)+\mathrm{rise}(d)$ in $\mathbb Z$; (S3) $\sigma(d')=\sigma(d)$ if $d$ is edged, and $\sigma(d')=(\sigma(d)+1)\bmod b$ otherwise.
\item A mark $(\delta,\upsilon,\tau,\eta,\sigma)$ is \emph{small} (for $b,B$) if $\delta<B$, $\tau<B$, $\eta<B$ and $\sigma<b$.
\item $\mu$ is \emph{consistent} at a finite list $v$ of ports (for $b,B$) if:
\begin{enumerate}[label=(P\arabic*)]
\item\label{it:pc-p1} $v$ is a tree vertex for $\mu$;
\item\label{it:pc-p2} $\mathrm{Step}_\mu(\mathrm{cr}(p_1),p_2)$ for every corner $(p_1,p_2)$ of $v$;
\item\label{it:pc-p3} for every leg port $(l,\epsilon)\in v$: $\epsilon=1$, $l<b$, $\sigma(\iota_l)=l$, $\eta(\iota_l)=0$, and $\tau(\iota_l)=0$ if $l=0$;
\item\label{it:pc-p4} $\eta(d^\vee)=\eta(d)+1$ for every chord port $d\in v$ with $\tau(d)<\tau(d^\vee)$;
\item\label{it:pc-p5} $\mu(d)$ is small for every $d\in v$, and so is $\mu(d^\vee)$ if $d$ is edged.
\end{enumerate}
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:pc-cert-tour}
Let $G$ be simple for $b$, and let $\mu$ be consistent at every vertex of $G$ (for $b,B$). Then:
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Step}_\mu(d,\mathrm{af}(d))$ for every $d\in\partial G$;
\item $\sigma(\iota_l)=l$ and $\eta(\iota_l)=0$ for $l<b$, and $\tau(\iota_0)=0$;
\item $\mu$ is a tour on $G$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{lem:pc-after}(a), $\mathrm{cr}(d)\in\partial G$; let $v=v_G(\mathrm{cr}(d))$. By Lemma~\ref{lem:pc-cyclic}(b), $(\mathrm{cr}(d),\mathrm{nx}(\mathrm{cr}(d)))$ is a corner of $v$. Then \ref{it:pc-p2} gives $\mathrm{Step}_\mu(\mathrm{cr}(\mathrm{cr}(d)),\mathrm{af}(d))$, i.e.\ $\mathrm{Step}_\mu(d,\mathrm{af}(d))$.
(b) $\iota_l\in\partial G$ lies in a vertex; apply \ref{it:pc-p3} (with $0<b$ for $\tau(\iota_0)$). (c) Tree vertices by \ref{it:pc-p1}; $\tau(\iota_0)=0$ by (b); the time condition is (S1) of (a).
\end{proof}

\begin{proposition}\label{prop:pc-cert-nested}
Let $G$ be simple for $b$ and let $\mu$ be consistent at every vertex of $G$. Then $\mu$ is nested on $G$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:pc-cert-tour}, $\mu$ is a tour, and Lemmas~\ref{lem:pc-walk}--\ref{lem:pc-pass-step} apply.

\emph{Heights.} $\eta(d)=|\mathcal O(\tau(d))|$ for all $d\in\partial G$, by Lemma~\ref{lem:pc-walk}(a): at $\iota_0$ both sides are $0$ by Lemma~\ref{lem:pc-cert-tour}(b) and $\mathcal O(0)=\emptyset$, and the inductive step is (S2) with Lemma~\ref{lem:pc-open-step}(c).

\emph{Leg counts.} For every $d\in\partial G$ there is $k$ with $\mathcal P(\tau(d))=[k]$ and $\sigma(d)=k\bmod b$. First we note: if $l<b$, $\mathcal P(\tau(\iota_l))=[k]$ and $\sigma(\iota_l)=k\bmod b$, then $k=l$. Indeed $l\notin\mathcal P(\tau(\iota_l))$ gives $k\le l<b$, so $l=\sigma(\iota_l)=k\bmod b=k$. Now use Lemma~\ref{lem:pc-walk}(a). At $\iota_0$ take $k=0$.

Suppose the claim holds at $d$ with $k$, and $\mathrm{af}(d)\ne\iota_0$, so $\tau(\mathrm{af}(d))=\tau(d)+1$. If $d$ is edged, then $\mathcal P(\tau(d)+1)=\mathcal P(\tau(d))$ and $\sigma(\mathrm{af}(d))=\sigma(d)$ by (S3), so $k$ works again. Otherwise $d=\iota_l$ with $l<b$, and $k=l$ by the note. Then $\mathcal P(\tau(d)+1)=[l]\sqcup\{l\}=[l+1]$ and $\sigma(\mathrm{af}(d))=(l+1)\bmod b$, so $k+1$ works.

\ref{it:pc-ne2}: $|\mathcal O(\tau(\iota_l))|=\eta(\iota_l)=0$. \ref{it:pc-ne3}: apply the leg-count claim at $\iota_l$ and the note.

\ref{it:pc-ne1}: we prove by strong induction on $\tau(d)$ that $\mathcal O(\tau(d^\vee))=\mathcal O(\tau(d))\cup\{d\}$ for every chord port $d\in\partial G$ with $\tau(d)<\tau(d^\vee)$. As $d\notin\mathcal O(\tau(d))$ and $|\mathcal O(\tau(d^\vee))|=\eta(d^\vee)=\eta(d)+1$ by \ref{it:pc-p4}, both sides have $\eta(d)+1$ elements, so it suffices to show $\mathcal O(\tau(d))\cup\{d\}\subseteq\mathcal O(\tau(d^\vee))$.

As $\tau(d)<\tau(d^\vee)$, $d\in\mathcal O(\tau(d^\vee))$. Let $c\in\mathcal O(\tau(d))$, so $c$ is a chord port with $\tau(c)<\tau(d)\le\tau(c^\vee)$. By induction (as $\tau(c)<\tau(d)$), $\mathcal O(\tau(c^\vee))=\mathcal O(\tau(c))\cup\{c\}$. Now $d\ne c$, and $d\notin\mathcal O(\tau(c))$ because $\tau(d)>\tau(c)$; hence $d\notin\mathcal O(\tau(c^\vee))$. Moreover $d\ne c^\vee$, since otherwise $\tau(d^\vee)=\tau(c)<\tau(d)$.

So $\tau(d)\ne\tau(c^\vee)$ by Lemma~\ref{lem:pc-walk}(b), i.e.\ $\tau(d)<\tau(c^\vee)$, and then $d\notin\mathcal O(\tau(c^\vee))$ forces $\tau(c^\vee)>\tau(d^\vee)$. With $\tau(c)<\tau(d)<\tau(d^\vee)$ this gives $c\in\mathcal O(\tau(d^\vee))$.
\end{proof}

\begin{lemma}\label{lem:pc-depth-le}
Let $\mu$ and $\mu'$ be trees on the same net $G$ for $b$. Then $\delta_{\mu'}(d)\le\delta_\mu(d)$ for all $d\in\partial G$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:pc-descend}(b), for the tree $\mu$, to the property $\delta_{\mu'}(d)\le\delta_\mu(d)$. At $\iota_0$ both depths are $0$ by \ref{it:pc-t2}. The property is constant on vertices by \ref{it:pc-t1} for both maps. If $\upsilon_\mu(d)=1$ and $\delta_{\mu'}(d^\vee)\le\delta_\mu(d^\vee)$, then Lemma~\ref{lem:pc-descend}(a) and \ref{it:pc-t3} for $\mu'$ give
\[
    \delta_{\mu'}(d)\le\delta_{\mu'}(d^\vee)+1\le\delta_\mu(d^\vee)+1\le\delta_\mu(d).
\]
\end{proof}

\begin{proposition}\label{prop:pc-unique}
Let $G$ be simple for $b$, and let $\mu,\mu'$ both be consistent at every vertex of $G$ (for $b,B$). Then $\mu'(d)=\mu(d)$ for all $d\in\partial G$.
\end{proposition}
\begin{proof}
Both maps are tours by Lemma~\ref{lem:pc-cert-tour}. By Lemma~\ref{lem:pc-depth-le} in both directions, the depths agree on $\partial G$. For a vertex $v$ of $G$ and $c\in v$, the property in \ref{it:pc-t4} involves only $\delta(c)$ and, for edged $c$, $\delta(c^\vee)$ with $c^\vee\in\partial G$; so by \ref{it:pc-t4} the parent indicators agree on $\partial G$.

Therefore branch ports, $\mathrm{cr}$ and $\mathrm{af}$ coincide on $\partial G$ for $\mu$ and $\mu'$, and by Lemma~\ref{lem:pc-cert-tour}(a), $\mathrm{Step}_{\mu'}(d,\mathrm{af}_\mu(d))$ for $d\in\partial G$. Times: $\tau_{\mu'}=\tau_\mu$ on $\partial G$ by Lemma~\ref{lem:pc-walk}(a) for $\mu$, since both vanish at $\iota_0$, and if $\mathrm{af}(d)\ne\iota_0$ then $\tau_{\mu'}(\mathrm{af}(d))=\tau_{\mu'}(d)+1=\tau_\mu(d)+1=\tau_\mu(\mathrm{af}(d))$.

Consequently chord ports and $\mathrm{rise}$ agree on $\partial G$. Heights and leg counts agree on $\partial G$ by Lemma~\ref{lem:pc-walk}(a): at $\iota_0$ both maps have height $0$ and leg count $0$ (Lemma~\ref{lem:pc-cert-tour}(b)), and the inductive step is (S2), (S3) for both maps.
\end{proof}

\begin{lemma}\label{lem:pc-exists-tree}
Let $G$ be simple for $b$ and linked. Then there is a tree on $G$.
\end{lemma}
\begin{proof}
For vertices $v$ of $G$ define $J_k(v)$ recursively: $J_0(v)$ means $\iota_0\in v$; $J_{k+1}(v)$ means that some edged $d\in v$ satisfies $J_k(v_G(d^\vee))$. Here $d^\vee\in\partial G$ by simplicity. Call $d\in\partial G$ \emph{reached} if $J_k(v_G(d))$ for some $k$.

\emph{Every $d\in\partial G$ is reached.} First, if $d\in\partial G$ and some reached $c\in\partial G$ has $\mathrm{lab}(c)=\mathrm{lab}(d)$, then $d$ is reached. Indeed $c\in\{d,d^\vee\}$. If $c=d^\vee\ne d$, then $d$ is edged by Lemma~\ref{lem:pc-cyclic}(a), and $J_{k+1}(v_G(d))$ holds via the entry $d$. Let $U$ be the set of symbols of reached ports.

If an entry $d$ of a vertex $v$ has its symbol in $U$, then $d$ is reached. So $J_k(v)$ holds for some $k$, every entry of $v$ is reached, and all symbols of entries of $v$ lie in $U$. Since $\iota_0$ is reached ($J_0(v_G(\iota_0))$), $0\in U$; as $G$ is linked, every symbol of an element of $\partial G$ lies in $U$; hence every $d\in\partial G$ is reached.

Every vertex $v$ of $G$ is nonempty (linkedness), hence $J_k(v)$ for some $k$; let $\delta(v)=\min\{k:J_k(v)\}$. Define $\mu(d)=(0,0,0,0,0)$ for $d\notin\partial G$. For $d\in\partial G$ let $\mu(d)=(\delta(v_G(d)),\upsilon(d),0,0,0)$, where $\upsilon(d)=1$ exactly if $d$ is the first entry $c$ of $v_G(d)$ that is edged with $\delta(v_G(c^\vee))<\delta(v_G(c))$, and $\upsilon(d)=0$ otherwise.

We check \ref{it:pc-t1}--\ref{it:pc-t5} for a vertex $v$ of $G$, using $v_G(d)=v$ for $d\in v$. \ref{it:pc-t1}: $\delta_\mu(d)=\delta(v)$ for $d\in v$. \ref{it:pc-t2}: $\iota_0\in v$ gives $J_0(v)$, so $\delta(v)=0$. \ref{it:pc-t3}: for edged $d\in v$, $J_{\delta(v_G(d^\vee))+1}(v)$ holds via $d$, so $\delta(v)\le\delta(v_G(d^\vee))+1$. \ref{it:pc-t4} is the definition, since $\delta_\mu(c)=\delta(v)$ and $\delta_\mu(c^\vee)=\delta(v_G(c^\vee))$. \ref{it:pc-t5}: if $\delta(v)=0$ then $\iota_0\in v$. If $\delta(v)=k+1$, some edged $c\in v$ has $J_k(v_G(c^\vee))$, so $\delta(v_G(c^\vee))\le k<\delta(v)$; thus a first entry with the property in \ref{it:pc-t4} exists, and it has parent indicator $1$.
\end{proof}

\begin{lemma}\label{lem:pc-exists-tour}
If $\mu$ is a tree on $G$ for $b$, then there is a tour on $G$ for $b$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pc-reach}, for $d\in\partial G$ let $\kappa(d)$ be the least $k$ with $\mathrm{af}^k(\iota_0)=d$; put $\kappa(d)=0$ otherwise. Let $\mu'$ agree with $\mu$ except that $\tau_{\mu'}=\kappa$. Depths and parent indicators are unchanged, so $\mu'$ is a tree with the same map $\mathrm{af}$. Then $\kappa(\iota_0)=0$. Let $d\in\partial G$ with $\mathrm{af}(d)\ne\iota_0$.

Since $\mathrm{af}^{\kappa(d)+1}(\iota_0)=\mathrm{af}(d)$, we have $\kappa(\mathrm{af}(d))\le\kappa(d)+1$. Conversely $\kappa(\mathrm{af}(d))\ne0$, say $\kappa(\mathrm{af}(d))=k+1$. Then $\mathrm{af}(\mathrm{af}^k(\iota_0))=\mathrm{af}(d)$ with $\mathrm{af}^k(\iota_0)\in\partial G$, so $\mathrm{af}^k(\iota_0)=d$ by injectivity, and $\kappa(d)\le k$.
\end{proof}

\begin{lemma}\label{lem:pc-descent}
Let $X$ be a multiset and $a$ a map from its elements to $\mathbb N$ such that for every $d\in X$ with $a(d)\ne0$ there is $c\in X$ with $a(d)=a(c)+1$. Then $a(d)<|X|$ for every $d\in X$.
\end{lemma}
\begin{proof}
By induction on $a(d)$, $\{0,1,\ldots,a(d)\}\subseteq\{a(c):c\in X\}$, so $a(d)+1\le|\{a(c):c\in X\}|\le|X|$.
\end{proof}

\begin{proposition}\label{prop:pc-exists-cert}
Let $b\ge1$, let $G$ be a net over $\mathbb N\sqcup E$ with $\mathrm{Disc}(\mathrm{range}(b),G)$, and let $B\in\mathbb N$ with $|\partial G|<B$. Then there is a map $\nu$ from ports to marks which is consistent at every vertex of $G$ for $b,B$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:pc-paired}(c), $G$ is simple for $b$. By Lemmas~\ref{lem:pc-exists-tree} and~\ref{lem:pc-exists-tour}, there is a tour $\mu$ on $G$. By Proposition~\ref{prop:pc-nested-of-plane} and condition (v) of $\mathrm{Disc}$, $\mu$ is nested. Define $\nu(d)$ to agree with $\mu(d)$ except that $\eta_\nu(d)=|\mathcal O(\tau(d))|$ and $\sigma_\nu(d)=|\mathcal P(\tau(d))|\bmod b$, where $\mathcal O,\mathcal P$ are formed with $\mu$.

Depths, parent indicators and times are unchanged. So branch and chord ports, $\mathrm{cr}$, $\mathrm{af}$, $\mathrm{rise}$, $\mathcal O$ and $\mathcal P$ are the same for $\nu$ and $\mu$, and $\nu$ is a tour.

\emph{Smallness of $\nu(d)$ for $d\in\partial G$.} Depth: we apply Lemma~\ref{lem:pc-descent} to $X=\partial G$ and $a=\delta$. If $\delta(d)\ne0$, then $\iota_0\notin v_G(d)$ by \ref{it:pc-t1}, \ref{it:pc-t2}. So by \ref{it:pc-t5} some $c\in v_G(d)$ has parent indicator $1$, and by Lemma~\ref{lem:pc-descend}(a) and \ref{it:pc-t3}, $\delta(d)=\delta(c)=\delta(c^\vee)+1$ with $c^\vee\in\partial G$.

Hence $\delta(d)<|\partial G|<B$. Time: if $\tau(d)\ne0$ then $d\ne\iota_0$, so $d=\mathrm{af}(c)$ with $c\in\partial G$ and $\tau(d)=\tau(c)+1$; Lemma~\ref{lem:pc-descent} gives $\tau(d)<B$. Height: $\mathcal O(\tau(d))\subseteq\partial G$, so $\eta_\nu(d)\le|\partial G|<B$. Leg count: $\sigma_\nu(d)<b$ as $b\ge1$.

\emph{$\mathrm{Step}_\nu(d,\mathrm{af}(d))$ for $d\in\partial G$.} (S1) is the tour property. (S2) is Lemma~\ref{lem:pc-open-step}(c). For (S3), Lemma~\ref{lem:pc-pass-step}(a) with $F(s)=|s|\bmod b$ (and $F([b])=0=F(\emptyset)$) gives $\sigma_\nu(\mathrm{af}(d))=|\mathcal P(\tau(d)+1)|\bmod b$. If $d$ is edged, this is $\sigma_\nu(d)$ by Lemma~\ref{lem:pc-pass-step}(b). If $d=\iota_l$, it is $(|\mathcal P(\tau(d))|+1)\bmod b=(\sigma_\nu(d)+1)\bmod b$ by Lemma~\ref{lem:pc-pass-step}(c).

\emph{$\nu$ is consistent at every vertex $v$ of $G$.} \ref{it:pc-p1}: tree vertices depend only on depths and parent indicators. \ref{it:pc-p2}: a corner of $v$ is $(c,\mathrm{nx}(c))$ with $c\in v$. Apply the previous paragraph to $\mathrm{cr}(c)\in\partial G$, and note $\mathrm{af}(\mathrm{cr}(c))=\mathrm{nx}(c)$. \ref{it:pc-p3}: a leg port in $v$ is $\iota_l$ with $l<b$ by simplicity.

By \ref{it:pc-ne3}, \ref{it:pc-ne2}, $\sigma_\nu(\iota_l)=|[l]|\bmod b=l$ and $\eta_\nu(\iota_l)=0$, and $\tau(\iota_0)=0$. \ref{it:pc-p4}: by \ref{it:pc-ne1},
\[
    \eta_\nu(d^\vee)=|\mathcal O(\tau(d))\sqcup\{d\}|=\eta_\nu(d)+1.
\]
\ref{it:pc-p5}: $d\in\partial G$, and $d^\vee\in\partial G$ for edged $d$.
\end{proof}

\subsubsection{Transport and local consistency}

\begin{lemma}\label{lem:pc-transport}
Let $f:E\to E'$, let $v$ be a finite list of ports over $\mathbb N\sqcup E$, and let $\mu,\mu'$ be maps to marks from ports over $\mathbb N\sqcup E$, respectively $\mathbb N\sqcup E'$. Assume that $f_*$ is injective on the entries of $v$, and that $\mu'(f_*(d))=\mu(d)$ for every port $d$ which is an entry of $v$ or edged. Then, for all $b,B$, $\mu'$ is consistent at $f_*(v)$ if and only if $\mu$ is consistent at $v$.
\end{lemma}
\begin{proof}
Let $D$ be the set of ports that are entries of $v$ or edged. If $d\in D$ is edged then $d^\vee\in D$. For $d\in D$:
\begin{itemize}
\item $d$ is a branch (chord) port for $\mu$ if and only if $f_*(d)$ is one for $\mu'$. For edged $d$, the parent indicators of $d,d^\vee$ and of $f_*(d),f_*(d)^\vee=f_*(d^\vee)$ agree. For non-edged $d$, neither $d$ nor $f_*(d)$ is edged.
\item Hence $\mathrm{cr}_{\mu'}(f_*(d))=f_*(\mathrm{cr}_\mu(d))$ with $\mathrm{cr}_\mu(d)\in D$, and $\mathrm{rise}_{\mu'}(f_*(d))=\mathrm{rise}_\mu(d)$, since the times of $d,d^\vee$ agree with those of $f_*(d),f_*(d)^\vee$ for chord ports.
\end{itemize}
Also $(l,\epsilon)\in f_*(v)$ if and only if $(l,\epsilon)\in v$, and then $\mu'(l,\epsilon)=\mu(l,\epsilon)$. The entries of $f_*(v)$ are the $f_*(d)$ with $d\in v$, and the corners of $f_*(v)$ are the $(f_*(p_1),f_*(p_2))$ for the corners $(p_1,p_2)$ of $v$.
\ref{it:pc-t1}, \ref{it:pc-t3}, \ref{it:pc-p4}, \ref{it:pc-p5}: substitute $\mu'(f_*(d))=\mu(d)$ and $\mu'(f_*(d)^\vee)=\mu(d^\vee)$ for edged $d$. \ref{it:pc-t2}, \ref{it:pc-t5}, \ref{it:pc-p3}: legs correspond as noted; in \ref{it:pc-p3} the condition forces $\epsilon=1$ on both sides, so $\iota_l\in v$. \ref{it:pc-t4}: let $Q(c)$ be the property \emph{$c$ is edged and $\delta(c^\vee)<\delta(c)$}.

For $c\in v$, $Q$ holds at $f_*(c)$ for $\mu'$ if and only if $Q(c)$ holds for $\mu$. Hence the first entry of $f_*(v)$ satisfying $Q$ exists if and only if the first entry $c_0$ of $v$ satisfying $Q$ exists, and it is then $f_*(c_0)$ (same position). For $d\in v$, $f_*(d)=f_*(c_0)$ if and only if $d=c_0$, by injectivity; and $\upsilon_{\mu'}(f_*(d))=\upsilon_\mu(d)$. \ref{it:pc-p2}: for a corner $(p_1,p_2)$ of $v$, $\mathrm{Step}_{\mu'}(\mathrm{cr}_{\mu'}(f_*(p_1)),f_*(p_2))$ is $\mathrm{Step}_{\mu'}(f_*(\mathrm{cr}_\mu(p_1)),f_*(p_2))$.

Its conditions are those of $\mathrm{Step}_\mu(\mathrm{cr}_\mu(p_1),p_2)$, since $f_*(p_2)=\iota_0\iff p_2=\iota_0$, both ports lie in $D$, rise is preserved, and edgedness is preserved.
\end{proof}

With $f=\mathrm{id}_E$, Lemma~\ref{lem:pc-transport} says that whether $\mu$ is consistent at $v$ depends only on the values of $\mu$ at the entries of $v$ and at edged ports.

\begin{definition}\label{def:pc-local}
Let $b,B\in\mathbb N$, $\mu$ a map from ports to marks and $v$ a finite list of ports. Then $\mathrm{Loc}_{b,B}(\mu,v)$ means: there is a map $\nu$ from ports to marks with $\nu(d)=\mu(d)$ for all edged $d$, which is consistent at $v$ for $b,B$. By \ref{it:pc-p3}, if $\mathrm{Loc}_{b,B}(\mu,v)$ then every leg port $(l,\epsilon)\in v$ has $\epsilon=1$ and $l<b$. In particular, if $\mathrm{Loc}_{b,B}(\mu,v)$ for all vertices $v$ of a net $G$, then no $(l,0)$ lies in $\partial G$.
\end{definition}

\begin{lemma}\label{lem:pc-tight}
Let $b,B\in\mathbb N$, $\mu$ a map to marks, $\lambda$ a list of natural numbers and $G$ a net over $\mathbb N\sqcup E$. Assume $\mathrm{Loc}_{b,B}(\mu,v)$ for every vertex $v$ of $G$, that $o(\lambda)+G$ is paired, and that $0$ occurs exactly once in $\lambda$. Then $\lambda$ is a permutation of $\mathrm{range}(b)$.
\end{lemma}
\begin{proof}
For $\gamma:\mathbb N\to\mathbb N$ and a port $d$ let $S_\gamma(d)=\gamma(l)$ if $d=(l,\epsilon)$ is a leg port, and $S_\gamma(d)=\sigma_\mu(d)$ if $d$ is edged. Let $\gamma_1(l)=(l+1)\bmod b$. We show the multiset identity
\begin{equation}\label{eq:pc-seen}
\{S_{\mathrm{id}}(d)\}_{d\in\partial G}=\{S_{\gamma_1}(d)\}_{d\in\partial G}.
\end{equation}
Let $(p_1,p_2)$ be a corner of a vertex $v$, and choose $\nu$ as in the definition of $\mathrm{Loc}_{b,B}(\mu,v)$. Branch ports depend only on values at edged ports, so $\mathrm{cr}_\mu(p_1)=\mathrm{cr}_\nu(p_1)=:q$; here $q\in v$ or $q$ is edged. For every $\gamma$ and every port $d$ that is an entry of $v$ or edged:
$S_\gamma(d)=\sigma_\nu(d)$ if $d$ is edged, since $\nu=\mu$ there; and $S_\gamma(d)=\gamma(\sigma_\nu(d))$ otherwise, because then $d=(l,\epsilon)\in v$ and \ref{it:pc-p3} gives $\epsilon=1$ and $\sigma_\nu(\iota_l)=l$. Hence $S_{\mathrm{id}}(p_2)=\sigma_\nu(p_2)$, and by (S3) of \ref{it:pc-p2}, $\sigma_\nu(p_2)=S_{\gamma_1}(q)$. Summing over $\mathcal K(G)$ and using \eqref{eq:pc-corners},
\[
    \{S_{\mathrm{id}}(d)\}_{d\in\partial G}=\{S_{\gamma_1}(\mathrm{cr}_\mu(d))\}_{d\in\partial G}.
\]

This equals $\{S_{\gamma_1}(d)\}_{d\in\partial G}$ by Lemma~\ref{lem:pc-after}(a), whose hypothesis holds by Lemma~\ref{lem:pc-paired}(a).

By Definition~\ref{def:pc-local}, no $(l,0)$ lies in $\partial G$. So by Lemma~\ref{lem:pc-paired}(b), the leg ports in $\partial G$ form the multiset $\{\iota_l\}_{l\in\lambda}$. Splitting both sides of \eqref{eq:pc-seen} into edged and leg ports and cancelling the common edged part $\{\sigma_\mu(d)\}$ gives the multiset identity $\{l\}_{l\in\lambda}=\{\gamma_1(l)\}_{l\in\lambda}$.

Every entry $l$ of $\lambda$ satisfies $l<b$: $\iota_l\in\partial G$ lies in some vertex, and Definition~\ref{def:pc-local} applies. Let $n(l)$ be the number of occurrences of $l$ in $\lambda$. For $k<b$, $\gamma_1(k)=k+1$ if $k+1<b$ and $\gamma_1(b-1)=0$; so the multiset identity gives $n(l+1)=\#\{k\in\lambda:\gamma_1(k)=l+1\}=n(l)$ for $l+1<b$.

As $n(0)=1$ by hypothesis, induction gives $n(l)=1$ for every $l<b$, and $n(l)=0$ for $l\ge b$. Hence $\lambda$ is a permutation of $\mathrm{range}(b)$.
\end{proof}

\begin{lemma}\label{lem:pc-glue}
Let $b,B\in\mathbb N$, $\mu$ a map to marks, and $G$ a net over $\mathbb N\sqcup E$ with $\mathrm{Loc}_{b,B}(\mu,v)$ for every vertex $v$ of $G$ and $o(\mathrm{range}(b))+G$ paired. Then there is a map $\nu$ to marks with $\nu(d)=\mu(d)$ for all edged $d$, which is consistent at every vertex of $G$.
\end{lemma}
\begin{proof}
For every vertex $v$ choose a map $\nu_v$ as in the definition of $\mathrm{Loc}_{b,B}(\mu,v)$. By Definition~\ref{def:pc-local} no $(l,0)$ lies in $\partial G$, so by Lemma~\ref{lem:pc-paired}(b) $\mathrm{mult}_{\iota_l}(\partial G)\le1$ for every $l$. Hence every leg port $d\in\partial G$ (necessarily some $\iota_l$) is an entry of exactly one vertex $v_d$ of $G$. Put $\nu(d)=\mu(d)$ if $d$ is edged or $d\notin\partial G$, and $\nu(d)=\nu_{v_d}(d)$ for leg ports $d\in\partial G$.

For a vertex $v$, $\nu$ and $\nu_v$ agree at the edged ports and at the entries of $v$. By Lemma~\ref{lem:pc-transport} with $f=\mathrm{id}$, $\nu$ is consistent at $v$.
\end{proof}

\begin{lemma}\label{lem:pc-times}
Let $\mu$ be consistent at every vertex of a net $G$ over $\mathbb N\sqcup E$ (for some $b,B$), and let $o(\mathrm{range}(b))+G$ be paired. Then the multiset $\{\tau_\mu(d)\}_{d\in\partial G}$ has no repeated element. In particular $\partial G$ has no repeated element.
\end{lemma}
\begin{proof}
For a corner $p=(p_1,p_2)\in\mathcal K(G)$ of a vertex $v$, \ref{it:pc-p3} and (S1) give
\[
\tau(p_2)=0\text{ if }p_2=\iota_0,\qquad\tau(p_2)=\tau(\mathrm{cr}(p_1))+1\text{ otherwise}.
\]
Let $n(t)=\mathrm{mult}_t\{\tau(d)\}_{d\in\partial G}$; by \eqref{eq:pc-corners}, $n(t)=\#\{p\in\mathcal K(G):\tau(p_2)=t\}$. Then $n(0)\le\#\{p\in\mathcal K(G):p_2=\iota_0\}=\mathrm{mult}_{\iota_0}(\partial G)\le1$ by Lemma~\ref{lem:pc-paired}(b), as no $(l,0)$ lies in $\partial G$ by \ref{it:pc-p3}.

Next, $n(t+1)\le\#\{p\in\mathcal K(G):\tau(\mathrm{cr}(p_1))=t\}$. By \eqref{eq:pc-corners} and Lemma~\ref{lem:pc-after}(a) (applicable by Lemma~\ref{lem:pc-paired}(a)), this is the multiplicity of $t$ in
\[
    \{\tau(\mathrm{cr}(d))\}_{d\in\partial G}=\{\tau(d)\}_{d\in\partial G},
\]
namely $n(t)$. By induction $n(t)\le1$ for all $t$.
\end{proof}

\begin{proposition}\label{prop:pc-sound}
Let $b\ge1$, $B\in\mathbb N$, $\mu$ a map to marks, and $G$ a net over $\mathbb N\sqcup E$ with $\mathrm{Loc}_{b,B}(\mu,v)$ for every vertex $v$ and $o(\mathrm{range}(b))+G$ paired. Then $|G|\le B$ and $\mathrm{Disc}(\mathrm{range}(b),G)$.
\end{proposition}
\begin{proof}
Let $\nu$ be as in Lemma~\ref{lem:pc-glue}. By Lemma~\ref{lem:pc-times}, $\partial G$ has no repeated element. By Definition~\ref{def:pc-local} it contains no $(l,0)$. So $G$ is simple for $b$ by Lemma~\ref{lem:pc-paired}(c). By Lemma~\ref{lem:pc-cert-tour}, $\nu$ is a tour; by Lemma~\ref{lem:pc-descend}(c), $G$ is linked. By Propositions~\ref{prop:pc-cert-nested} and~\ref{prop:pc-plane-of-nested}, every cycle of $o(\mathrm{range}(b))+G$ is a boundary.

Hence $\mathrm{Disc}(\mathrm{range}(b),G)$. Since every vertex is nonempty, $|G|\le|\partial G|$. The times $\tau_\nu(d)$, $d\in\partial G$, are distinct (Lemma~\ref{lem:pc-times}) and smaller than $B$ by \ref{it:pc-p5}, so $|\partial G|\le B$.
\end{proof}

\subsubsection{Counting the symbols; proof of Theorem~\ref{thm:pc-main}}

\begin{definition}\label{def:pc-valid}
Let $\Lambda$ be the set of maps $\{0,1\}\to\{\text{marks}\}$. For a map $m$ from $\mathbb N\times\{0,1\}$ to marks, define $\rho_m$ on ports over $\mathbb N\sqcup\Lambda$ by $\rho_m(l,\epsilon)=m(l,\epsilon)$ for $l\in\mathbb N$ and $\rho_m(a,\epsilon)=a(\epsilon)$ for $a\in\Lambda$. Let $\rho_0=\rho_m$ for $m$ constantly equal to the zero mark $(0,0,0,0,0)$.

For $b,B\in\mathbb N$, a finite list $v$ of ports over $\mathbb N\sqcup\Lambda$ is \emph{allowed} for $(b,B)$ if $v$ has no repeated entry, $|v|\le3$, and $\mathrm{Loc}_{b,B}(\rho_0,v)$.
\end{definition}

\begin{lemma}\label{lem:pc-count}
Let $b,B,Y\in\mathbb N$ with $b\le Y$, $B\le Y$ and $2\le Y$. Then the set $N$ of lists allowed for $(b,B)$ is finite, and $|N|\le Y^{38}$.
\end{lemma}
\begin{proof}
Let $K$ be the set of ports over $\mathbb N\sqcup\Lambda$ that are either $(l,\epsilon)$ with $l<b$, or $(a,\epsilon)$ with $a(0)$ and $a(1)$ both small for $b,B$. Every entry of an allowed $v$ lies in $K$. Choose $\nu$ as in the definition of $\mathrm{Loc}_{b,B}(\rho_0,v)$. A leg entry $(l,\epsilon)$ has $l<b$ by \ref{it:pc-p3}. For an edged entry $d=(a,\epsilon)$, \ref{it:pc-p5} says $\nu(d)=\rho_0(d)=a(\epsilon)$ and $\nu(d^\vee)=a(1-\epsilon)$ are small. The number of small marks is at most $B\cdot2\cdot B\cdot B\cdot b\le2Y^4$. Hence, using $Y\le Y^{10}$ and $4\le Y^2$,
\[
|K|\le2\bigl(b+(2Y^4)^2\bigr)\le2(Y+4Y^8)\le2\cdot2Y^{10}\le Y^{12}.
\]
Allowed lists are lists of length at most $3$ over $K$, so
\[
    |N|\le\sum_{j=0}^3|K|^j\le4Y^{36}\le Y^{38},
\]
using $|K|\le Y^{12}$, $Y^{12}\ge1$ and $4\le Y^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pc-main}]
Let $C=76$, and let $b,M\in\mathbb N$ with $b\ge1$. Put $Y=(M+b+1)^2$ and $B=4M$. Then $b\le M+b+1\le Y$, $B\le(M+2)^2\le Y$ and $Y\ge4$. Take $\Lambda$ as in Definition~\ref{def:pc-valid} and $N$ the set of lists allowed for $(b,B)$.

\ref{it:pc-n1}: $|N|\le Y^{38}=(M+b+1)^{76}$ by Lemma~\ref{lem:pc-count}.

\ref{it:pc-n2}: $|v|\le3$ by definition of allowed lists, and no entry $(l,0)$ by Definition~\ref{def:pc-local}.

\ref{it:pc-n3}: Proposition~\ref{prop:pc-sound} with $\mu=\rho_0$ gives $|G|\le4M\le76M$ and $\mathrm{Disc}(\mathrm{range}(b),G)$.

\ref{it:pc-n4}: Lemma~\ref{lem:pc-tight} with $\mu=\rho_0$.

\ref{it:pc-n5}: Let $G$ be a net over $\mathbb N\sqcup E$ with $\mathrm{Disc}(\mathrm{range}(b),G)$, $|G|\le M$ and all vertices of length at most $3$. By Lemma~\ref{lem:pc-paired}(c), $G$ is simple for $b$. Then $|\partial G|\le3|G|\le3M$. Since $\iota_0\in\partial G$, $|\partial G|\ge1$, hence $M\ge1$ and $|\partial G|<4M=B$. Proposition~\ref{prop:pc-exists-cert} gives $\mu$ consistent at every vertex of $G$ for $(b,B)$; by Lemma~\ref{lem:pc-cert-tour} it is a tour.

\emph{Existence.} Define $f(e)\in\Lambda$ by $f(e)(\epsilon)=\mu(e,\epsilon)$, and let $m(l,\epsilon)=\mu(l,\epsilon)$. Then $\rho_m(f_*(d))=\mu(d)$ for every port $d$ over $\mathbb N\sqcup E$. Let $v$ be a vertex of $G$. If $d,c\in v$ and $f_*(d)=f_*(c)$, then $\mu(d)=\mu(c)$, so $\tau(d)=\tau(c)$ and $d=c$ by Lemma~\ref{lem:pc-walk}(b). Thus $f_*$ is injective on $v$.

As $v$ has no repeated entry (Lemma~\ref{lem:pc-cyclic}(a)), neither has $f_*(v)$; and $|f_*(v)|=|v|\le3$. The map $\rho_m$ agrees with $\rho_0$ on edged ports, both giving $a(\epsilon)$ at $(a,\epsilon)$. By Lemma~\ref{lem:pc-transport} (with $\mu'=\rho_m$), $\rho_m$ is consistent at $f_*(v)$. Hence $\mathrm{Loc}_{b,B}(\rho_0,f_*(v))$, and $f_*(v)\in N$.

\emph{Uniqueness.} Let $f':E\to\Lambda$ with $f'_*(v)\in N$ for all vertices $v$. For each vertex $v$ choose $\nu_v$ as in the definition of $\mathrm{Loc}_{b,B}(\rho_0,f'_*(v))$, and put $\mu_v=\nu_v\circ f'_*$. Since $f'_*(v)$ has no repeated entry, $f'_*$ is injective on $v$. By Lemma~\ref{lem:pc-transport} (with $\mu'=\nu_v$ and $\mu=\mu_v$), $\mu_v$ is consistent at $v$.

For edged $d$, $\mu_v(d)=\rho_0(f'_*(d))=:\mu^\circ(d)$. Thus $\mathrm{Loc}_{b,B}(\mu^\circ,v)$ for all vertices $v$, where $\mu^\circ=\rho_0\circ f'_*$. By Lemma~\ref{lem:pc-glue} there is $\nu$ with $\nu=\mu^\circ$ on edged ports, consistent at every vertex of $G$. By Proposition~\ref{prop:pc-unique}, $\nu=\mu$ on $\partial G$. Let $(e,\epsilon)$ be an edged entry of a vertex $v$ and $\epsilon'\in\{0,1\}$. Then $(e,\epsilon')\in\partial G$ by simplicity, and
\[
f'(e)(\epsilon')=\rho_0(f'(e),\epsilon')=\mu^\circ(e,\epsilon')=\nu(e,\epsilon')=\mu(e,\epsilon')=f(e)(\epsilon').
\]
So $f'(e)=f(e)$ for every symbol $e\in E$ occurring in $v$. Since $f_*$ and $f'_*$ fix leg ports, $f'_*(v)=f_*(v)$.
\end{proof}

Only \ref{it:pc-n1} needs $C=76$; \ref{it:pc-n3} holds with $|G|\le4M$.

\subsection{Division of plane graphs: the division claim}\label{sec:dv}

\sectionopening{In this subsection, we divide a disc of maximum degree three into bounded pieces and prove the uniqueness needed in Theorem~\ref{thm:ct-bij}.}

We next cut a disc of maximum degree three into pieces of bounded size drawn from a catalogue of polynomial size. We need few cut ports and a \emph{unique} admissible division, since multiplicities affect the counting argument. Section~\ref{sec:dv-moves} decreases a weighted cut by a factor $23/24$, up to an additive term, while multiplying the class masses by at most $13$.

Section~\ref{sec:dv-euler} proves sparsity after contraction using linear algebra over $\mathbb F_2$. Section~\ref{sec:dv-codes} attaches the clustering history to the edge symbols, so that it can be verified locally on each piece.

We use the conventions of \S\ref{sec:r-round}, in particular ports, mates, nets, $\partial G$, pairedness, linked nets, cycles, boundaries, outer vertices $o(\lambda)$ and discs (Definitions~\ref{def:r-net} and~\ref{def:r-disc}). As there, multisets are finite, $|\cdot|$ counts with multiplicity, and conditions are expressed by indicators with values in $\{0,1\}$. For a statement $\Phi$, $[\Phi]\in\{0,1\}$ is its indicator; $[3]=\{0,1,2\}$.

For $x,N\in\mathbb N$, $x\bmod N$ and $\lfloor x/N\rfloor$ have their usual meaning when $N\ge1$, with the conventions $x\bmod 0=x$ and $\lfloor x/0\rfloor=0$; in all cases $x=N\lfloor x/N\rfloor+(x\bmod N)$. For a list $v=(d_1,\ldots,d_k)$ and $j\in\mathbb N$ we write $v[j]=d_{j+1}$ if $j<k$, and say that $v[j]$ is \emph{undefined} if $j\ge k$. A port over $L\sqcup E$ is a \emph{leg port} if its symbol lies in $L$ and an \emph{edge port} if its symbol lies in $E$.

\subsubsection{The statement}

\begin{definition}\label{def:dv-rename}
Let $W,W'$ be sets and $\iota:W\to W'$ a map. For a port $d=(w,\epsilon)$ over $W$ put $\iota(d)=(\iota(w),\epsilon)$; for a list $v$ of ports, $v^\iota$ is the list obtained by applying $\iota$ to every entry, and for a net $G$, $G^\iota$ is the net $\{v^\iota\}_{v\in G}$ (with multiplicity). If $W=L\sqcup E$, $W'=L\sqcup E'$ and $f:E\to E'$, the \emph{renaming} along $f$ is the case $\iota=\mathrm{id}_L\sqcup f$; we write $f_*v$ for $v^{\mathrm{id}_L\sqcup f}$.

For a net $p$ over $W$, the multiset of \emph{loose ports} of $p$ is the sub-multiset $\mathrm{loose}(p)=\{d\in\partial p:d^\vee\notin\partial p\}$ of $\partial p$, with multiplicities as in $\partial p$.
\end{definition}

\begin{definition}[division claim]\label{def:dv-claim}
The \emph{division claim} asserts: for every $g\in\mathbb N$ there is $Q\in\mathbb N$ with the following property. Let $E$ be a set and $\mathcal N$ a finite set of lists of ports over $\mathbb N\sqcup E$, each of length at most $3$. Then there are a set $\Lambda$ and a finite set $\mathcal P$ of nets over $\mathbb N\sqcup(E\times\Lambda)$ such that, writing $\mathrm{pr}_1:E\times\Lambda\to E$ for the first projection,
\begin{enumerate}[label=(D\arabic*)]
\item\label{it:dv-d1} $|\mathcal P|\le(|\mathcal N|+2)^Q$;
\item\label{it:dv-d2} every $p\in\mathcal P$ is nonempty, has $|p|\le Q$, is linked, and satisfies $(\mathrm{pr}_1)_*v\in\mathcal N$ for every vertex $v$ of $p$;
\item\label{it:dv-d3} for every list $\lambda$ of natural numbers and every net $G$ over $\mathbb N\sqcup E$ with $\mathrm{Disc}(\lambda,G)$ and all vertices in $\mathcal N$, there is a multiset $H_0$ of nets over $\mathbb N\sqcup(E\times\Lambda)$ with
\[
g\sum_{p\in H_0}|\mathrm{loose}(p)|\le|G|+g|\lambda|,
\]
such that for every multiset $H$ of nets over $\mathbb N\sqcup(E\times\Lambda)$ the following are equivalent: (i) every element of $H$ lies in $\mathcal P$, the net $\sum_{p\in H}p$ satisfies $(\sum_{p\in H}p)^{\mathrm{id}\sqcup\mathrm{pr}_1}=G$, and $o(\lambda)+\sum_{p\in H}p$ is paired; (ii) $H=H_0$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:dv-division}
The division claim holds. More precisely, for $g\in\mathbb N$ one can take
\[
Q=Q'+CQ',\qquad Q'=2^{69(g+3)},\qquad C=5\,\bigl(69(g+3)+3\bigr)\bigl(17(g+3)+1\bigr),
\]
and $\Lambda=\mathbb N\times\mathbb N$.
\end{theorem}

The proof is completed in \S\ref{sec:dv-final}.

\subsubsection{Vertex-indexed nets on a surface}\label{sec:dv-surface}

Throughout, $L$ and $E$ are sets, and $\beta:\mathbb N\to\{\text{lists of ports over }L\sqcup E\}$ is a map (the \emph{ports} of the vertex $v$ are the entries of $\beta(v)$). For a finite set $S\subseteq\mathbb N$ let $\beta[S]$ be the net $\{\beta(v)\}_{v\in S}$; thus $\partial\beta[S]=\sum_{v\in S}\beta(v)$, and $d\in\partial\beta[S]$ if and only if $d\in\beta(v)$ for some $v\in S$.

\begin{definition}\label{def:dv-surface}
Let $\gamma\in\mathbb N$ and let $N$ be a net over a set $W$. We say $N$ has \emph{at most $\gamma$ handles} if there is an $\mathbb F_2$-linear map $\Theta:\mathbb F_2^W\to\mathbb F_2^\gamma$ such that every cycle $f$ of $N$ with $\Theta(f)=0$ is a boundary of $N$ (Definition~\ref{def:r-disc}). For a finite set $G\subseteq\mathbb N$ and a list $\lambda$ of elements of $L$, the triple $(\beta,G,\lambda)$ \emph{lies on a surface with $\gamma$ handles}, written $\mathrm{Surf}(\beta,G,\lambda,\gamma)$, if
(a) $|\beta(v)|\le3$ for $v\in G$;
(b) no port $(l,0)$ with $l\in L$ is an entry of $\beta(v)$, $v\in G$;
(c) $\partial\beta[G]$ has no repeated element;
(d) $o(\lambda)+\beta[G]$ is paired;
(e) $\beta[G]$ has at most $\gamma$ handles.
\end{definition}

\begin{lemma}\label{lem:dv-owner}
Assume $\mathrm{Surf}(\beta,G,\lambda,\gamma)$.
\begin{enumerate}[label=(\alph*)]
\item For $v\in G$ the list $\beta(v)$ has no repeated entry.
\item If $u,v\in G$ and a port $d$ is an entry of both $\beta(u)$ and $\beta(v)$, then $u=v$. In particular every $d\in\partial\beta[G]$ has a unique \emph{owner} $v\in G$ with $d$ an entry of $\beta(v)$.
\item If $u,v\in G$, $i,j\in\mathbb N$ and $\beta(u)[i]=\beta(v)[j]$ (both defined), then $u=v$ and $i=j$.
\item If $v\in G$ and $\beta(v)[j]$ is defined, then $j<3$.
\item If $(e,\epsilon)\in\partial\beta[G]$ with $e\in E$, then $(e,1-\epsilon)\in\partial\beta[G]$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a), (b) Since $\partial\beta[G]=\sum_{v\in G}\beta(v)$, a repetition within one list or a common entry of $\beta(u),\beta(v)$ with $u\ne v$ would contradict Definition~\ref{def:dv-surface}(c). (c) By (b), $u=v$; by (a), $i=j$. (d) $j<|\beta(v)|\le3$. (e) Pairedness gives $(e,1-\epsilon)\in\partial(o(\lambda)+\beta[G])$, hence $(e,1-\epsilon)\in\partial\beta[G]$, as $o(\lambda)$ has only leg ports.
\end{proof}

\begin{definition}\label{def:dv-wire}
Let $G\subseteq\mathbb N$ be finite. An \emph{edge numbering} for $(\beta,G)$ is a map $n:\mathbb N\times\mathbb N\to\mathbb N$ such that
(a) $n(v,j)\in G$ for $v\in G$ and $j<3$;
(b) $\sum_{v\in G}\sum_{j<3}F(v,n(v,j))=\sum_{v\in G}\sum_{j<3}F(n(v,j),v)$ for every $F:\mathbb N\times\mathbb N\to\mathbb N$;
(c) if $v\in G$ and $\beta(v)[j]=(e,\epsilon)$ with $e\in E$, then $(e,1-\epsilon)$ is an entry of $\beta(n(v,j))$;
(d) if $v\in G$ and $\beta(v)[j]$ is not an edge port (it is a leg port or undefined), then $n(v,j)=v$.
\end{definition}

\begin{lemma}\label{lem:dv-wire}
If $\mathrm{Surf}(\beta,G,\lambda,\gamma)$, then there is an edge numbering $n$ for $(\beta,G)$. Moreover, for every edge numbering $n$, every $v\in G$ and every $j$, either $n(v,j)=v$, or $\beta(v)[j]=(e,\epsilon)$ with $e\in E$ and $(e,1-\epsilon)$ is an entry of $\beta(n(v,j))$.
\end{lemma}
\begin{proof}
For $v\in G$ and $j\in\mathbb N$ choose $(u,i)=(n(v,j),m(v,j))\in G\times\mathbb N$ as follows. If $\beta(v)[j]=(e,\epsilon)$ is an edge port, then $(e,1-\epsilon)\in\partial\beta[G]$ by Lemma~\ref{lem:dv-owner}(e), so $(e,1-\epsilon)=\beta(u)[i]$ for some $u\in G$ and $i$; choose such $(u,i)$. Otherwise put $(u,i)=(v,j)$. Extend $n,m$ arbitrarily outside $G\times\mathbb N$.

Properties (a), (c), (d) hold by construction ((a) because $u\in G$). Let $\sigma(v,j)=(n(v,j),m(v,j))$ on $G\times[3]$. We claim $\sigma$ maps $G\times[3]$ to itself and $\sigma\circ\sigma=\mathrm{id}$. If $\beta(v)[j]$ is not an edge port, $\sigma(v,j)=(v,j)$. If $\beta(v)[j]=(e,\epsilon)$ is an edge port, then $\beta(u)[i]=(e,1-\epsilon)$, so $i<3$ by Lemma~\ref{lem:dv-owner}(d); then $\sigma(u,i)=(u',i')$ with $\beta(u')[i']=(e,\epsilon)=\beta(v)[j]$, hence $(u',i')=(v,j)$ by Lemma~\ref{lem:dv-owner}(c).

So $\sigma$ is a bijection of $G\times[3]$ with $\sigma(x)_1=n(x)$ and $n(\sigma(x))=x_1$; hence
\[
\textstyle\sum_{x}F(x_1,n(x))=\sum_xF(\sigma(x)_1,n(\sigma(x)))=\sum_xF(n(x),x_1),
\]
which is (b). The final assertion is immediate from (c) and (d).
\end{proof}

\subsubsection{Colourings of cubic structures and moves}\label{sec:dv-moves}

\begin{definition}\label{def:dv-cubic}
A \emph{cubic structure} $\Gamma=(G,n)$ is a finite set $G\subseteq\mathbb N$ with a map $n:\mathbb N\times\mathbb N\to\mathbb N$ satisfying (a) and (b) of Definition~\ref{def:dv-wire}. Fix $\Gamma$ and $g,N\in\mathbb N$. A \emph{colouring} is any map $c:\mathbb N\to\mathbb N$; we write $c(G)$ for the image of $G$. For $A,B\in\mathbb N$ define
\begin{align*}
\ell_c(A,B)&=\#\{(v,j)\in G\times[3]:c(v)=A,\ c(n(v,j))=B\}\quad(\text{the \emph{link}}),\\
\mu_c(A)&=\textstyle\sum_{v\in G,\ c(v)=A}\bigl(1+g\,\#\{j<3:c(n(v,j))\ne A\}\bigr)\quad(\text{the \emph{mass}}),\\
\rho_c(A)&=\mu_c(A)N+A\quad(\text{the \emph{rank}}),\qquad \mathrm{cut}(c)=\#\{(v,j)\in G\times[3]:c(n(v,j))\ne c(v)\}.
\end{align*}
(The mass and rank depend on $g$, and the rank on $N$; we suppress them when they are fixed.) The colouring $c$ is \emph{connected}, $\mathrm{Conn}(c)$, if $c(v)\in G$ and $c(c(v))=c(v)$ for every $v\in G$, and for every property $P$ of natural numbers such that $P(v)\Leftrightarrow P(n(v,j))$ whenever $v\in G$, $j<3$ and $c(n(v,j))=c(v)$, we have $P(v)\Leftrightarrow P(c(v))$ for all $v\in G$. For $\gamma\in\mathbb N$, $c$ is \emph{$\gamma$-sparse} if for every finite $T\subseteq\mathbb N$
\[
\#\{(A,B)\in T\times T:A\ne B,\ \ell_c(A,B)>0\}\le6(|T|+\gamma).
\]
A map $\pi:\mathbb N\to\mathbb N$ is a \emph{move} for $c$ (with respect to $g,N$) if for all $A\in c(G)$:
(M1) $\pi(A)\in c(G)$; (M2) $\pi(\pi(A))=\pi(A)$; (M3) if $\pi(A)\ne A$ then $\mu_c(A)\le12g\,\ell_c(A,\pi(A))$; (M4) $\rho_c(A)\le\rho_c(\pi(A))$; (M5) for every $B\in c(G)$ with $\pi(B)=B$ and $\mu_c(A)\le12g\,\ell_c(A,B)$ we have $\rho_c(B)\le\rho_c(\pi(A))$.
\end{definition}

\begin{lemma}\label{lem:dv-link}
Let $\Gamma=(G,n)$ be a cubic structure, $g,N\in\mathbb N$ and $c$ a colouring.
\begin{enumerate}[label=(\alph*)]
\item $\ell_c(A,B)=\ell_c(B,A)$ for all $A,B$.
\item $\ell_c(A,B)>0\iff\exists\,v\in G,\ j<3:\ c(v)=A,\ c(n(v,j))=B$.
\item For every $F:\mathbb N\times\mathbb N\to\mathbb N$, $\sum_{v\in G}\sum_{j<3}F(c(v),c(n(v,j)))=\sum_{A,B\in c(G)}\ell_c(A,B)F(A,B)$.
\item For $A\in c(G)$, $\mu_c(A)=\#\{v\in G:c(v)=A\}+g\sum_{B\in c(G),B\ne A}\ell_c(A,B)$.
\item $\mu_c(A)>0$ for $A\in c(G)$, and $\#\{v\in G:c(v)=A\}\le\mu_c(A)$ for all $A$.
\item For every $\pi:\mathbb N\to\mathbb N$, $\mathrm{cut}(\pi\circ c)=\sum_{A,B\in c(G)}[\pi(B)\ne\pi(A)]\,\ell_c(A,B)$. In particular $\mathrm{cut}(c)=\sum_{A,B\in c(G)}[B\ne A]\ell_c(A,B)$.
\item If $A,B<N$, then $\rho_c(A)\bmod N=A$, and $\rho_c(A)=\rho_c(B)$ implies $A=B$. If $A<N$ and $\mu_c(A)<\mu_c(B)$, then $\rho_c(A)<\rho_c(B)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Apply Definition~\ref{def:dv-wire}(b) to $F(u,w)=[c(u)=A\wedge c(w)=B]$. (b) is the definition. (c) Group the pairs $(v,j)\in G\times[3]$ according to $(c(v),c(n(v,j)))\in c(G)\times c(G)$ (note $n(v,j)\in G$); the group of $(A,B)$ has $\ell_c(A,B)$ elements. (d) Applying (c) to $F(A',B)=[A'=A][B\ne A]$ gives, as $A\in c(G)$,
\[
\textstyle\sum_{v\in G,c(v)=A}\#\{j<3:c(n(v,j))\ne A\}=\sum_{B\in c(G),B\ne A}\ell_c(A,B);
\]
multiply by $g$ and add $\#\{v\in G:c(v)=A\}$. (e) Each summand of $\mu_c(A)$ is $\ge1$, and there is at least one if $A\in c(G)$. (f) Apply (c) to $F(A,B)=[\pi(B)\ne\pi(A)]$; for $\pi=\mathrm{id}$ this gives the second formula. (g) $\rho_c(A)=\mu_c(A)N+A$ with $A<N$ gives the residue, and then equal ranks have equal residues. If $\mu_c(A)<\mu_c(B)$ and $A<N$, then
\[
    \rho_c(A)<(\mu_c(A)+1)N\le\mu_c(B)N\le\rho_c(B).
\]
\end{proof}

\begin{lemma}\label{lem:dv-layer}
Let $S\subseteq\mathbb N$ be finite, $R$ a relation on $\mathbb N$, $m:\mathbb N\to\mathbb N$ and $\gamma,Q\in\mathbb N$ with $m(A)\le Q$ for all $A$. Suppose that $\sum_{A,B\in T}[R(A,B)]\le6(|T|+\gamma)$ for every finite $T\subseteq\mathbb N$. Then
\[
\textstyle\sum_{A,B\in S}[R(A,B)]\min(m(A),m(B))\le6\bigl(\sum_{A\in S}m(A)+\gamma Q\bigr).
\]
\end{lemma}
\begin{proof}
Put $S_l=\{A\in S:m(A)>l\}$ for $0\le l<Q$. As $m(A)\le Q$ for all $A$, for $A,B\in S$ one has $\#\{l<Q:A\in S_l\}=m(A)$ and $\#\{l<Q:(A,B)\in S_l\times S_l\}=\min(m(A),m(B))$. Summing the hypothesis for $T=S_l$ over $l<Q$ bounds the left side by
\[
 6\sum_{l<Q}(|S_l|+\gamma)
 =6\left(\sum_{A\in S}m(A)+\gamma Q\right).
\]
\end{proof}

\begin{lemma}\label{lem:dv-kernel}
Let $S\subseteq\mathbb N$ be finite, $\mathrm{rk}:\mathbb N\to\mathbb N$ a function and $R$ a relation on $\mathbb N$. There exists $K\subseteq S$ such that for every $A\in S$,
\[
 A\in K\quad\Longleftrightarrow\quad
 \mathrm{rk}(B)\le\mathrm{rk}(A)\ \text{for all }B\in K\text{ with }R(A,B).
\]
\end{lemma}
\begin{proof}
Induct on $|S|$, taking $K=\emptyset$ for $S=\emptyset$. Otherwise choose $a$ of minimum rank in $S$ and apply induction to $S\setminus\{a\}$ to obtain $K'$. Adjoin $a$ to $K'$ exactly when $\mathrm{rk}(B)\le\mathrm{rk}(a)$ for all $B\in K'$ with $R(a,B)$. This gives the equivalence at $a$ since $B=a$ imposes no restriction. For $A\ne a$ neither membership nor the rank condition changes, as $\mathrm{rk}(a)\le\mathrm{rk}(A)$.
\end{proof}

\begin{lemma}\label{lem:dv-move-exists}
Let $\Gamma$ be a cubic structure, $g,N\in\mathbb N$, and $c$ a colouring with $A<N$ for all $A\in c(G)$. Then there is a move $\pi$ for $c$.
\end{lemma}
\begin{proof}
Write $R(A,B)$ for $\mu_c(A)\le12g\,\ell_c(A,B)$. Apply Lemma~\ref{lem:dv-kernel} to $S=c(G)$ with rank $\rho_c$ and relation $R$. For each $A$ choose $\pi(A)$ of maximal rank in the finite nonempty set $D_A=\{A\}\cup\{B\in K:R(A,B)\}$. For $A\in c(G)$, (M1), (M3) and (M4) follow from $D_A\subseteq c(G)$, the definition of $D_A$ and maximality, respectively. \emph{Claim}: $\pi(A)=A\iff A\in K$. If $A\in K$, the defining property of $K$ gives $\rho_c(\pi(A))\le\rho_c(A)$, with equality by maximality. Both indices are $<N$, so Lemma~\ref{lem:dv-link}(g) gives $\pi(A)=A$. Conversely, if $\pi(A)=A$, every $B\in K$ with $R(A,B)$ lies in $D_A$ and hence has rank at most $\rho_c(A)$, so $A\in K$.

Thus $\pi(A)\in K$ in either case, proving (M2). For (M5), if $\pi(B)=B$ with $B\in c(G)$ and $R(A,B)$, then $B\in K$, so $B\in D_A$ and $\rho_c(B)\le\rho_c(\pi(A))$.
\end{proof}

\begin{lemma}\label{lem:dv-move-conn}
Let $\pi$ be a move for $c$ with $\mathrm{Conn}(c)$. Then $\mathrm{Conn}(\pi\circ c)$.
\end{lemma}
\begin{proof}
For $v\in G$, $\pi(c(v))\in c(G)$ by (M1), say $\pi(c(v))=c(u)$ with $u\in G$; hence $\pi(c(v))\in G$ and $c(\pi(c(v)))=c(c(u))=c(u)=\pi(c(v))$. Consequently $\pi(c(\pi(c(v))))=\pi(\pi(c(v)))=\pi(c(v))$ by (M2). For the spreading property let $P$ satisfy $P(v)\Leftrightarrow P(n(v,j))$ whenever $\pi(c(n(v,j)))=\pi(c(v))$. In particular this holds whenever $c(n(v,j))=c(v)$, so $\mathrm{Conn}(c)$ gives $P(w)\Leftrightarrow P(c(w))$ for all $w\in G$.

Let $v\in G$ and $A=c(v)$. If $\pi(A)=A$ we are done. Otherwise (M3) and Lemma~\ref{lem:dv-link}(e) give $0<\mu_c(A)\le12g\,\ell_c(A,\pi(A))$, so $\ell_c(A,\pi(A))>0$ and there are $u\in G$, $j<3$ with $c(u)=A$, $c(n(u,j))=\pi(A)$. Then $\pi(c(n(u,j)))=\pi(\pi(A))=\pi(A)=\pi(c(u))$, so $P(u)\Leftrightarrow P(n(u,j))$, and
\[
P(v)\Leftrightarrow P(A)=P(c(u))\Leftrightarrow P(u)\Leftrightarrow P(n(u,j))\Leftrightarrow P(c(n(u,j)))=P(\pi(c(v))).
\]
\end{proof}

\begin{lemma}\label{lem:dv-move-mass}
If $\pi$ is a move for $c$, then $\mu_{\pi\circ c}(B)\le13\,\mu_c(B)$ for every $B\in\mathbb N$.
\end{lemma}
\begin{proof}
Let $v\in G$ with $\pi(c(v))=B$. As $c(n(v,j))=c(v)$ implies $\pi(c(n(v,j)))=B$,
\[
\#\{j<3:\pi(c(n(v,j)))\ne B\}\le\#\{j<3:c(n(v,j))\ne c(v)\},
\]
so the summand of $v$ in $\mu_{\pi\circ c}(B)$ is at most its summand in $\mu_c(c(v))$. Grouping the $v$ by $A=c(v)$ gives
\[
    \mu_{\pi\circ c}(B)\le\sum_{A\in c(G),\pi(A)=B}\mu_c(A).
\]
If $B\notin c(G)$, this sum is empty by (M1). If $B\in c(G)$, the term $A=B$ contributes at most $\mu_c(B)$, and for $A\ne B$ with $\pi(A)=B$, (M3) and Lemma~\ref{lem:dv-link}(a) give $\mu_c(A)\le12g\,\ell_c(B,A)$. So the sum is at most $\mu_c(B)+12\,g\sum_{A\in c(G),A\ne B}\ell_c(B,A)\le\mu_c(B)+12\mu_c(B)$ by Lemma~\ref{lem:dv-link}(d).
\end{proof}

\begin{lemma}\label{lem:dv-move-cut}
Let $\pi$ be a move for $c$ with respect to $g,N$, suppose $A<N$ for all $A\in c(G)$, that $c$ is $\gamma$-sparse, and that $\mu_c(A)\le Q$ for all $A$. Then
\[
24\,g\,\mathrm{cut}(\pi\circ c)\le23\,g\,\mathrm{cut}(c)+|G|+\gamma Q.
\]
\end{lemma}
\begin{proof}
All double sums run over $A,B\in S:=c(G)$; write $\ell=\ell_c$, $\mu=\mu_c$, $\rho=\rho_c$. Put
\[
\sigma(A,B)=[\pi(A)=B][\pi(A)\ne A]\,\ell(A,B),\qquad\tau(A,B)=[\pi(A)\ne A][B\ne A]\,\ell(A,B).
\]
\emph{Step 1.} $\sum_{A\in S}\mu(A)=|G|+g\,\mathrm{cut}(c)$, by Lemma~\ref{lem:dv-link}(d),(f). Hence Lemma~\ref{lem:dv-layer} (with $R(A,B)$: $A\ne B$ and $\ell(A,B)>0$, $m=\mu$; its hypothesis is sparseness) gives
\[
\textstyle\Sigma_{\min}:=\sum_{A,B}[A\ne B,\ \ell(A,B)>0]\min(\mu(A),\mu(B))\le6(|G|+g\,\mathrm{cut}(c)+\gamma Q).
\]
\proofstep{Step 2}
\[
    \mathrm{cut}(\pi\circ c)+2\sum_{A,B}\sigma(A,B)\le\mathrm{cut}(c).
\]
By Lemma~\ref{lem:dv-link}(f) and symmetry of $\ell$ it suffices to show, for all $A,B\in S$,
\[
    [\pi(B)\ne\pi(A)]\ell(A,B)+\sigma(A,B)+\sigma(B,A)\le[B\ne A]\ell(A,B).
\]
If $\pi(A)=B\ne A$, then $\pi(B)=\pi(\pi(A))=\pi(A)=B$ by (M2), so the first term and $\sigma(B,A)$ vanish and the inequality reads $\ell(A,B)\le\ell(A,B)$.

The case $\pi(B)=A\ne B$ is symmetric (and the two cases exclude each other, since together they would give $\pi(B)=\pi(\pi(A))=\pi(A)=B$). Otherwise both $\sigma$'s vanish, and the first term is $0$ if $A=B$ and at most $\ell(A,B)$ in general.

\emph{Step 3.} $g\sum_{A,B}\tau(A,B)\le12g\sum_{A,B}\sigma(A,B)$. Fix $A$. If $\pi(A)=A$ both inner sums vanish. Otherwise $\sum_B\tau(A,B)=\sum_{B\ne A}\ell(A,B)$ and $\sum_B\sigma(A,B)=\ell(A,\pi(A))$ (as $\pi(A)\in S$), and by Lemma~\ref{lem:dv-link}(d) and (M3),
\[
    g\sum_{B\ne A}\ell(A,B)\le\mu(A)\le12g\,\ell(A,\pi(A)).
\]

\emph{Step 4.} $12g\,\mathrm{cut}(c)\le24g\sum_{A,B}\tau(A,B)+\Sigma_{\min}$. Using $\sum_{A,B}(\tau(A,B)+\tau(B,A))=2\sum\tau$, and since the summand $[B\ne A]\ell(A,B)$ of $\mathrm{cut}(c)$ vanishes if $A=B$ or $\ell(A,B)=0$, it suffices to show for $A\ne B$ with $\ell(A,B)>0$ that $12g\,\ell(A,B)\le12g(\tau(A,B)+\tau(B,A))+\min(\mu(A),\mu(B))$. If $\pi(A)\ne A$ or $\pi(B)\ne B$, then $\tau(A,B)+\tau(B,A)\ge\ell(A,B)$.

If $\pi(A)=A$ and $\pi(B)=B$, we show $12g\,\ell(A,B)\le\mu(A)$ and $12g\,\ell(A,B)\le\mu(B)$. By (M5), $\mu(A)\le12g\ell(A,B)$ implies $\rho(B)\le\rho(\pi(A))=\rho(A)$, and $\mu(B)\le12g\ell(A,B)$ implies $\rho(A)\le\rho(B)$; also $\rho(A)\ne\rho(B)$ by Lemma~\ref{lem:dv-link}(g). Suppose $\mu(A)<12g\ell(A,B)$. Then $\rho(B)<\rho(A)$, hence $\mu(B)\le\mu(A)$ (otherwise $\rho(A)<\rho(B)$ by Lemma~\ref{lem:dv-link}(g)), so $\mu(B)<12g\ell(A,B)$ and $\rho(A)\le\rho(B)$, a contradiction. Symmetrically $\mu(B)\ge12g\ell(A,B)$.

\emph{Conclusion.} Let $x=\mathrm{cut}(c)$, $y=\mathrm{cut}(\pi\circ c)$, $s=\sum\sigma$. By Steps 4, 3, 1: $12gx\le24\cdot12gs+6(|G|+gx+\gamma Q)$, i.e.\ $gx\le48gs+|G|+\gamma Q$. By Step 2, $24gy+48gs\le24gx$, so, working in $\mathbb Z$,
\[
    24gy\le24gx-48gs\le24gx-(gx-|G|-\gamma Q)=23gx+|G|+\gamma Q.
\]
\end{proof}

\subsubsection{Local steps and the clustering process}\label{sec:dv-steps}

\begin{definition}\label{def:dv-step}
Let $g,N,t\in\mathbb N$, $Y\subseteq\mathbb N$ finite, $o:\mathbb N^2\to\mathbb N$ and $\eta:\mathbb N^3\to\mathbb N$. For $A,B\in\mathbb N$ put
\begin{align*}
\mathrm m_t(A)&=\textstyle\sum_{y\in Y,\ o(y,t)\bmod N=A}\bigl(1+g\,\#\{j<3:\eta(y,j,t)\bmod N\ne A\}\bigr),\\
\mathrm p_t(A,B)&=\textstyle\sum_{y\in Y,\ o(y,t)\bmod N=A}\#\{j<3:\eta(y,j,t)=B\text{ and }\eta(y,j,t+1)\bmod N=B\bmod N\}.
\end{align*}
For $x,B\in\mathbb N$ write $\mathrm{Ch}_t(x,B)$ if $B=o(x,t)$ or $\mathrm m_t(o(x,t)\bmod N)\le12g\,\mathrm p_t(o(x,t)\bmod N,B)$. We say that the \emph{step at time $t$ holds at $x$} for the tuple $(g,N,Y,o,\eta)$, written $\mathrm{Step}_t(g,N,Y,o,\eta;x)$, if (i) $\lfloor o(x,t)/N\rfloor=\mathrm m_t(o(x,t)\bmod N)$, and (ii) there is $B$ with $\mathrm{Ch}_t(x,B)$, $o(x,t+1)\bmod N=B\bmod N$, and $B'\le B$ for every $B'$ with $\mathrm{Ch}_t(x,B')$.

Fix a cubic structure $\Gamma=(G,n)$ and $r:\mathbb N^2\to\mathbb N$. Define $\eta_r(v,j,u)=r(n(v,j),u)$. We write $\mathrm{Steps}_t(\Gamma,g,N,r)$ when $\mathrm{Step}_t(g,N,G,r,\eta_r;v)$ holds for every $v\in G$.
\end{definition}

\begin{lemma}\label{lem:dv-step-congr}
Let $g,N,t,x\in\mathbb N$, $X,Y\subseteq\mathbb N$ finite, $o,o',\eta,\eta'$ as in Definition~\ref{def:dv-step}, and $f:\mathbb N\to\mathbb N$ injective on $X$ with $f(X)\subseteq Y$. Assume: $o(y,u)=o'(f(y),u)$ and $\eta(y,j,u)=\eta'(f(y),j,u)$ for $y\in X$, $j<3$, $u\le t+1$; $x\in X$; and every $w\in Y$ with $o'(w,t)\bmod N=o'(f(x),t)\bmod N$ is of the form $f(y)$ with $y\in X$. Then $\mathrm{Step}_t(g,N,X,o,\eta;x)\Leftrightarrow\mathrm{Step}_t(g,N,Y,o',\eta';f(x))$.
\end{lemma}
\begin{proof}
Let $A=o'(f(x),t)\bmod N=o(x,t)\bmod N$. The mass $\mathrm m_t(A)$ for $(X,o,\eta)$ equals that for $(Y,o',\eta')$: $f$ maps $X$ injectively into $Y$ preserving the summands (which only involve times $t$), and the summands of $w\in Y\setminus f(X)$ vanish because $o'(w,t)\bmod N\ne A$ for such $w$. The same argument (the summands involve times $t$ and $t+1$) shows that $\mathrm p_t(A,B)$ agrees for every $B$.

Since moreover $o(x,t)=o'(f(x),t)$ and $o(x,t+1)=o'(f(x),t+1)$, the relations $\mathrm{Ch}_t(x,\cdot)$ and $\mathrm{Ch}_t(f(x),\cdot)$ coincide and both conditions (i), (ii) agree.
\end{proof}

\begin{lemma}\label{lem:dv-steps-unique}
Let $\Gamma$ be a cubic structure, $g,N,t\in\mathbb N$ and $c$ a colouring.
\begin{enumerate}[label=(\alph*)]
\item If $r(v,t)\bmod N=c(v)$ for all $v\in G$, then the mass $\mathrm m_t(A)$ for the tuple $(g,N,G,r,\eta_r)$ equals $\mu_c(A)$ for every $A$.
\item If $\mathrm{Steps}_t(\Gamma,g,N,r)$, $\mathrm{Steps}_t(\Gamma,g,N,r')$ and $r(v,t)\equiv r'(v,t)\pmod N$ for all $v\in G$, then for all $v\in G$: $r(v,t)=r'(v,t)$ and $r(v,t+1)\equiv r'(v,t+1)\pmod N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Substitute $r(v,t)\bmod N=c(v)$ and $r(n(v,j),t)\bmod N=c(n(v,j))$ (as $n(v,j)\in G$) into the definition. (b) Let $c(v)=r(v,t)\bmod N$. By (a), applied to $r$ and to $r'$, condition (i) gives
\[
    \lfloor r(v,t)/N\rfloor=\mu_c(c(v))=\lfloor r'(v,t)/N\rfloor,
\]
and the residues agree, so $r(v,t)=r'(v,t)$ for $v\in G$. Suppose the second assertion fails, and among the $v\in G$ with $r(v,t+1)\not\equiv r'(v,t+1)$ choose one with $r(v,t)$ maximal.

We claim that $\mathrm{Ch}_t(v,B)$ for $r$ and for $r'$ agree for every $B\ge r(v,t)$. For $B=r(v,t)=r'(v,t)$ both hold. For $B>r(v,t)$ the first alternative fails for both, the masses agree by (a), and the pulls agree: the summand of $(u,j)$ involves the condition $r(w,t)=B$, $r(w,t+1)\equiv B$ for $w=n(u,j)\in G$; here $r(w,t)=r'(w,t)$, and if $r(w,t)=B>r(v,t)$ then $r(w,t+1)\equiv r'(w,t+1)$ by maximality.

Now let $B$, $B'$ be the elements given by (ii) for $r$ and $r'$. Since $\mathrm{Ch}_t(v,r(v,t))$ holds, $B,B'\ge r(v,t)$; so $\mathrm{Ch}_t(v,B)$ holds for $r'$, giving $B\le B'$, and symmetrically $B'\le B$. Then $r(v,t+1)\equiv B=B'\equiv r'(v,t+1)$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:dv-move-steps}
Let $\pi$ be a move for $c$ (w.r.t.\ $g,N$) with $A<N$ for all $A\in c(G)$, and let $r$ satisfy $r(v,t)=\rho_c(c(v))$ for all $v\in\mathbb N$ and $r(v,t+1)\bmod N=\pi(c(v))$ for all $v\in G$. Then $\mathrm{Steps}_t(\Gamma,g,N,r)$.
\end{lemma}
\begin{proof}
For $v\in G$, $r(v,t)\bmod N=c(v)$ by Lemma~\ref{lem:dv-link}(g); so masses are $\mu_c$ by Lemma~\ref{lem:dv-steps-unique}(a). \emph{Claim}: for $B\in c(G)$, $\mathrm p_t(A,\rho_c(B))=[\pi(B)=B]\,\ell_c(A,B)$. Indeed, for $v\in G$ with $c(v)=A$ and $j<3$, with $w=n(v,j)\in G$: $r(w,t)=\rho_c(c(w))=\rho_c(B)$ iff $c(w)=B$ (Lemma~\ref{lem:dv-link}(g)), and $r(w,t+1)\bmod N=\pi(c(w))$ while $\rho_c(B)\bmod N=B$; so the condition is $c(w)=B\wedge\pi(B)=B$.

Let $v\in G$, $A=c(v)\in c(G)$. (i) $\lfloor\rho_c(A)/N\rfloor=\mu_c(A)$ as $A<N$. (ii) Take $B=\rho_c(\pi(A))$. Then $\mathrm{Ch}_t(v,B)$: if $\pi(A)=A$ then $B=r(v,t)$; otherwise $\mathrm p_t(A,B)=\ell_c(A,\pi(A))$ by the claim and (M1), (M2), and (M3) applies. Next $r(v,t+1)\bmod N=\pi(A)=B\bmod N$. Finally let $\mathrm{Ch}_t(v,B')$. If $B'=r(v,t)=\rho_c(A)$, then $B'\le B$ by (M4).

Otherwise $0<\mu_c(A)\le12g\,\mathrm p_t(A,B')$, so some summand of $\mathrm p_t(A,B')$ is positive, which yields $w\in G$ with $B'=r(w,t)=\rho_c(C)$, $C=c(w)\in c(G)$. By the claim $\pi(C)=C$ and $\mu_c(A)\le12g\,\ell_c(A,C)$, so $B'=\rho_c(C)\le\rho_c(\pi(A))=B$ by (M5).
\end{proof}

\begin{definition}\label{def:dv-par}
For $k,a\in\mathbb N$ put $s=17(k+2)$, $Q_k=2^{69(k+2)}$, $d=a+69(k+2)+1$ and $h=d(s+1)$; these depend on the \emph{parameter} $(k,a)$, which will be clear from context. Let $\Gamma=(G,n)$ be a cubic structure and $r:\mathbb N^2\to\mathbb N$. We say $r$ \emph{solves} $\Gamma$ (for $(k,a)$) if
(S1) $r(v,0)\bmod2^a=v$ for $v\in G$;
(S2) $\mathrm{Steps}_t(\Gamma,2^k,2^a,r)$ for every $t<s$;
(S3) $r(v,s)<2^a$ for $v\in G$.
For $\gamma\in\mathbb N$, $r$ is a \emph{regular solution} with $\gamma$ if it solves $\Gamma$ and moreover
(T1) $r(v,t)<2^d$ for $v\in G$ and all $t$;
(T2) for $v\in G$ and $t\le s$: $r(v,t)\bmod2^a\in G$ and $r(r(v,t)\bmod 2^a,s)=r(v,s)$;
(T3) the colouring $r(\cdot,s)$ is connected;
(T4) $\#\{v\in G:r(v,s)=A\}\le Q_k$ for every $A$;
(T5) $2^k\,\mathrm{cut}(r(\cdot,s))\le2|G|+\gamma Q_k$.
\end{definition}

\begin{lemma}\label{lem:dv-solves-unique}
If $r$ and $r'$ both solve $\Gamma$, then $r(v,t)=r'(v,t)$ for all $v\in G$ and $t\le s$.
\end{lemma}
\begin{proof}
By induction on $t\le s$, $r(v,t)\equiv r'(v,t)\pmod{2^a}$ for $v\in G$: for $t=0$ by (S1), and the inductive step by Lemma~\ref{lem:dv-steps-unique}(b) and (S2). For $t<s$, Lemma~\ref{lem:dv-steps-unique}(b) then gives equality; for $t=s$, equality follows from the congruence and (S3).
\end{proof}

\begin{proposition}\label{prop:dv-exists-true}
Let $\Gamma=(G,n)$ be a cubic structure, $(k,a)$ a parameter and $\gamma\in\mathbb N$. Suppose $v<2^a$ for $v\in G$, and every connected colouring is $\gamma$-sparse. Then there is a regular solution with $\gamma$.
\end{proposition}
\begin{proof}
Masses and ranks are taken with $g=2^k$, $N=2^a$. If $c$ is connected then $c(G)\subseteq G\subseteq[0,2^a)$, so by Lemma~\ref{lem:dv-move-exists} we may choose a move $\pi_c$ for each connected $c$. Define $c_0=\mathrm{id}$ and $c_{t+1}=\pi_{c_t}\circ c_t$; by induction, using Lemma~\ref{lem:dv-move-conn} (and that $\mathrm{id}$ is trivially connected), every $c_t$ is connected, so the definition makes sense.

\emph{Masses.} $\mu_{c_t}(A)\le2^{k+2+4t}$ for all $t,A$: for $t=0$,
\[
    \mu_{\mathrm{id}}(A)=[A\in G](1+2^k\#\{j<3:n(A,j)\ne A\})\le1+3\cdot2^k\le2^{k+2},
\]
and the inductive step is Lemma~\ref{lem:dv-move-mass} with $13\le2^4$. Since $k+2+4s=69(k+2)$, we get $\mu_{c_t}(A)\le Q_k$ for $t\le s$.

\emph{Cuts.} For $t\le s$: $24^t\,2^k\,\mathrm{cut}(c_t)\le23^t\,2^{k+2}|G|+24^t(|G|+\gamma Q_k)$. For $t=0$, $\mathrm{cut}(\mathrm{id})\le3|G|$ and $3\cdot2^k\le2^{k+2}$. For $t+1\le s$, Lemma~\ref{lem:dv-move-cut} (with $Q=Q_k$, valid by the mass bound at time $t$, and with sparseness of $c_t$) gives $24\cdot2^k\mathrm{cut}(c_{t+1})\le23\cdot2^k\mathrm{cut}(c_t)+|G|+\gamma Q_k$; multiply by $24^t$ and use the inductive hypothesis.

\emph{The solution.} Define $r(v,t)=\rho_{c_t}(c_t(v))$ if $t<s$ and $r(v,t)=c_t(v)$ if $t\ge s$. For $v\in G$, $c_t(v)\in G$, so $c_t(v)<2^a$ and $r(v,t)\bmod 2^a=c_t(v)$; also $r(v,s)=c_s(v)$. (S1): $c_0(v)=v$. (S2): Lemma~\ref{lem:dv-move-steps} for $c_t$, $\pi_{c_t}$, since $r(v,t+1)\bmod2^a=c_{t+1}(v)=\pi_{c_t}(c_t(v))$ for $v\in G$. (S3): $c_s(v)\in G$. (T1): $2^d=2\cdot2^aQ_k$; for $t<s$,
\[
    r(v,t)=\mu_{c_t}(c_t(v))2^a+c_t(v)<(Q_k+1)2^a\le2\cdot2^aQ_k,
\]
and for $t\ge s$, $r(v,t)<2^a$. (T2): $r(v,t)\bmod2^a=c_t(v)\in G$, and $c_{s'}(c_t(v))=c_{s'}(v)$ for all $s'\ge t$ by induction on $s'$ (base: $c_t(c_t(v))=c_t(v)$ by connectedness; step: apply $\pi_{c_{s'}}$); take $s'=s$. (T3): $c_s$ is connected. (T4): Lemma~\ref{lem:dv-link}(e) and the mass bound. (T5): since
\[
    \Bigl(1+\frac1{23}\Bigr)^{17}\ge1+\frac{17}{23}+\frac{136}{23^2}+\frac{680}{23^3}=\frac{24968}{12167}\ge2,
\]
we have $2\cdot23^{17}\le24^{17}$, hence $23^s2^{k+2}=(2\cdot23^{17})^{k+2}\le24^s$, and the cut bound at $t=s$ gives $24^s2^k\mathrm{cut}(c_s)\le24^s(2|G|+\gamma Q_k)$.
\end{proof}

\subsubsection{Sparsity of contracted graphs on a surface}\label{sec:dv-euler}

\begin{definition}\label{def:dv-runs}
Let $\varphi:W\times\{0,1\}\to\mathbb F_2$ and $a,b\in\mathbb F_2$. A list $v=(d_1,\ldots,d_k)$ of ports over $W$ \emph{runs from $a$ to $b$ under $\varphi$} if either $k=0$ and $a=b$, or $k\ge1$, $\varphi(d_1)=a$, $\varphi(d_{i+1})=\varphi(d_i^\vee)$ for $1\le i<k$ and $\varphi(d_k^\vee)=b$. Thus $v$ turns under $\varphi$ in the sense of Definition~\ref{def:r-disc}(c) if and only if it runs from $a$ to $a$ for some $a$.
\end{definition}

\begin{lemma}\label{lem:dv-turns}
(a) If $v$ runs from $a$ to $b$ under $\varphi$ and from $a'$ to $b'$ under $\psi$, then for every map $\mathrm{op}:\mathbb F_2\times\mathbb F_2\to\mathbb F_2$ it runs from $\mathrm{op}(a,a')$ to $\mathrm{op}(b,b')$ under $d\mapsto\mathrm{op}(\varphi(d),\psi(d))$.
(b) If $v=(d_1,\ldots,d_k)$ runs from $a$ to $b$ under $\varphi$, then
\[
    \sum_{i=1}^k(\varphi(d_i)+\varphi(d_i^\vee))=a+b.
\]
\end{lemma}
\begin{proof}
(a) Each defining equation is preserved by applying $\mathrm{op}$ to the two equations. (b) For $k=0$ both sides are $0$ ($a=b$). For $k\ge1$,
\[
    \sum_i\varphi(d_i)+\sum_i\varphi(d_i^\vee)=a+\sum_{1\le i<k}\varphi(d_{i+1})+\sum_{1\le i<k}\varphi(d_i^\vee)+b=a+b,
\]
as the two middle sums agree.
\end{proof}

\begin{lemma}\label{lem:dv-spanning}
Let $\Sigma$ be a finite set, $M$ an $\mathbb F_2$-vector space, $\Phi\subseteq\mathbb F_2^\Sigma$ a subset such that $(i\mapsto\mathrm{op}(\varphi(i),\psi(i)))\in\Phi$ for all $\varphi,\psi\in\Phi$ and all maps $\mathrm{op}:\mathbb F_2^2\to\mathbb F_2$, and $\delta:\mathbb F_2^\Sigma\to M$ an additive map such that $\#\{i:\varphi(i)\ne0\}\ge3$ for every $\varphi\in\Phi$ with $\delta(\varphi)\ne0$.

Then for every $U\subseteq\Sigma$ there is a finite $B\subseteq M$ with $3|B|\le|U|$ such that $\delta(\varphi)\in\mathrm{span}(B)$ for every $\varphi\in\Phi$ vanishing outside $U$.
\end{lemma}
\begin{proof}
Strong induction on $U$ (with respect to inclusion). \emph{Case 1}: there are $\chi\in\Phi$ and $i,j\in U$ with $\chi(i)=0\ne\chi(j)$. Let $U_0=\{u\in U:\chi(u)=0\}$ and $U_1=U\setminus U_0$; both are proper subsets of $U$ (missing $j$, resp.\ $i$). Let $B_0,B_1$ be given for them by induction and $B=B_0\cup B_1$; then $3|B|\le|U_0|+|U_1|=|U|$. For $\varphi\in\Phi$ vanishing outside $U$, let $\varphi_0(u)=\varphi(u)[\chi(u)=0]$ and $\varphi_1(u)=\varphi(u)[\chi(u)\ne0]$.

These lie in $\Phi$ (take $\mathrm{op}(x,y)=x[y=0]$, resp.\ $x[y\ne0]$), vanish outside $U_0$, resp.\ $U_1$, and $\varphi=\varphi_0+\varphi_1$; so
\[
    \delta(\varphi)=\delta(\varphi_0)+\delta(\varphi_1)\in\mathrm{span}(B_0)+\mathrm{span}(B_1)=\mathrm{span}(B).
\]
\emph{Case 2}: every $\chi\in\Phi$ with $\chi(j)\ne0$ for some $j\in U$ is nonzero on all of $U$.

If some $\chi\in\Phi$ vanishing outside $U$ has $\delta(\chi)\ne0$, put $B=\{\delta(\mathbf 1_U)\}$, where $\mathbf 1_U$ is the indicator function of $U$; then $|U|\ge\#\{i:\chi(i)\ne0\}\ge3$. For $\varphi\in\Phi$ vanishing outside $U$, either $\varphi=0$ and $\delta(\varphi)=0$, or $\varphi(j)\ne0$ for some $j\in U$, and then $\varphi=\mathbf 1_U$ (it is $1$ on $U$ by Case 2, and $0$ outside $U$). Otherwise take $B=\emptyset$: then $\delta(\varphi)=0$ for every $\varphi\in\Phi$ vanishing outside $U$.
\end{proof}

\begin{lemma}\label{lem:dv-another-port}
Assume $\mathrm{Surf}(\beta,G,\lambda,\gamma)$. Let $\varphi$ be a map from ports to $\mathbb F_2$ under which every $\beta(v)$, $v\in G$, turns. Let $c:\mathbb N\to\mathbb N$ and let $\mathrm{cl}$ be a map from ports to $\mathbb N$ with $\mathrm{cl}(x)=c(v)$ whenever $v\in G$ and $x$ is an entry of $\beta(v)$. Let $d\in\partial\beta[G]$ with $\varphi(d)\ne\varphi(d^\vee)$ and $\mathrm{cl}(d^\vee)\ne\mathrm{cl}(d)$.

Then there is $d'\in\partial\beta[G]$ with $d'\ne d$, $\mathrm{cl}(d')=\mathrm{cl}(d)$, $\varphi(d')\ne\varphi(d'^\vee)$, and $\neg\bigl(d'^\vee\in\partial\beta[G]\wedge\mathrm{cl}(d'^\vee)=\mathrm{cl}(d')\bigr)$.
\end{lemma}
\begin{proof}
Suppose not. Let $S=\{x\in\partial\beta[G]:\mathrm{cl}(x)=\mathrm{cl}(d),\ \varphi(x)\ne\varphi(x^\vee)\}$; thus $\varphi(x)+\varphi(x^\vee)=1$ for $x\in S$. By Lemma~\ref{lem:dv-owner}(b), $S$ is the disjoint union over $v\in G$ of the sets $S_v$ of entries $x$ of $\beta(v)$ with these properties. If $c(v)\ne\mathrm{cl}(d)$ then $S_v=\emptyset$.

If $c(v)=\mathrm{cl}(d)$, then $S_v$ consists of the entries $x$ of $\beta(v)$ with $\varphi(x)\ne\varphi(x^\vee)$, so, as $\beta(v)$ has no repeated entry and runs from some $a$ to $a$, Lemma~\ref{lem:dv-turns}(b) gives
\[
    \sum_{x\in S_v}(\varphi(x)+\varphi(x^\vee))=\sum_{x\in\beta(v)}(\varphi(x)+\varphi(x^\vee))=a+a=0.
\]
Hence $|S|$ is even. On the other hand, $d\in S$, and for $x\in S\setminus\{d\}$ the negated conclusion gives $x^\vee\in\partial\beta[G]$ and $\mathrm{cl}(x^\vee)=\mathrm{cl}(x)=\mathrm{cl}(d)$; also $\varphi(x^\vee)\ne\varphi(x)=\varphi(x^{\vee\vee})$, and $x^\vee\ne d$ (otherwise $\mathrm{cl}(d^\vee)=\mathrm{cl}(x)=\mathrm{cl}(d)$).

So $x\mapsto x^\vee$ is a fixed-point-free involution of $S\setminus\{d\}$, which therefore has even cardinality. Thus $|S|$ is odd, a contradiction.
\end{proof}

\begin{definition}\label{def:dv-ends}
For a finite $G\subseteq\mathbb N$ let $\partial_G:\mathbb F_2^W\to\mathbb F_2^{\mathbb N}$ be the linear map with $\partial_G(f)(v)=\sum_{x}f(\text{symbol of }x)$, the sum over the \emph{set} of entries $x$ of $\beta(v)$, if $v\in G$, and $\partial_G(f)(v)=0$ if $v\notin G$. For $v\in\mathbb N$ let $e_v\in\mathbb F_2^{\mathbb N}$ and for $w\in W$ let $e_w\in\mathbb F_2^W$ be the indicator functions of $\{v\}$, $\{w\}$.
\end{definition}

\begin{lemma}\label{lem:dv-ends}
Assume $\mathrm{Surf}(\beta,G,\lambda,\gamma)$ and $W=L\sqcup E$. (a) For $v\in G$, $\partial_G(f)(v)=\sum_{x\in\beta(v)}f(\text{symbol of }x)$, the sum over the entries of the list. (b) If $u,v\in G$, $d$ is an entry of $\beta(u)$ and $d^\vee$ an entry of $\beta(v)$, then $\partial_G(e_{w})=e_u+e_v$, where $w$ is the symbol of $d$.
\end{lemma}
\begin{proof}
(a) $\beta(v)$ has no repeated entry. (b) The ports with symbol $w$ are $d$ and $d^\vee$. For $x\in G$, by (a), $\partial_G(e_w)(x)=[d\in\beta(x)]+[d^\vee\in\beta(x)]=[x=u]+[x=v]$ by Lemma~\ref{lem:dv-owner}(b). For $x\notin G$ both sides vanish since $u,v\in G$.
\end{proof}

\begin{proposition}\label{prop:dv-pairs}
Assume $\mathrm{Surf}(\beta,G,\lambda,\gamma)$, let $n$ be an edge numbering for $(\beta,G)$, $\Gamma=(G,n)$ (a cubic structure), and $c$ a connected colouring. Let $T\subseteq\mathbb N$ be finite and $\mathcal P\subseteq\mathbb N\times\mathbb N$ a finite set such that every $(A,B)\in\mathcal P$ satisfies $A,B\in T$, $A<B$ and $\ell_c(A,B)>0$. Then $|\mathcal P|\le3(|T|+\gamma)$.
\end{proposition}
\begin{proof}
Write $\mathcal A=\partial\beta[G]$ and $W=L\sqcup E$. Let $\mathrm{cl}(x)=c(\text{owner of }x)$ for $x\in\mathcal A$ and $\mathrm{cl}(x)=0$ otherwise. A port and its mate have the same symbol, and two ports with the same symbol are equal or mates. Call a port $x$ \emph{internal} if $x\in\mathcal A$, $x^\vee\in\mathcal A$ and $\mathrm{cl}(x^\vee)=\mathrm{cl}(x)$; $x$ is internal iff $x^\vee$ is.

Let $\mathcal F$ be the subspace of $f\in\mathbb F_2^W$ vanishing on the symbol of every non-internal port, and $\mathcal Z=\partial_G(\mathcal F)$.

\emph{Step 1: $e_v+e_{c(v)}\in\mathcal Z$ for $v\in G$.} Apply connectedness to $P(u):\ e_u+e_{c(v)}\in\mathcal Z$. Let $u\in G$, $j<3$ with $c(n(u,j))=c(u)$, and $u'=n(u,j)$. If $u'=u$ there is nothing to show. Otherwise (Lemma~\ref{lem:dv-wire}) $\beta(u)[j]=x$ is an edge port with $x^\vee$ an entry of $\beta(u')$. Both $x,x^\vee\in\mathcal A$ and $\mathrm{cl}(x)=c(u)=c(u')=\mathrm{cl}(x^\vee)$, so $x$ and $x^\vee$ are internal and $e_w\in\mathcal F$ for the symbol $w$ of $x$; by Lemma~\ref{lem:dv-ends}(b), $e_u+e_{u'}\in\mathcal Z$, whence $P(u)\Leftrightarrow P(u')$. So $P(v)\Leftrightarrow P(c(v))$, and $P(c(v))$ holds as $e_{c(v)}+e_{c(v)}=0$.

\emph{Step 2: choices for each pair.} Let $q=(A,B)\in\mathcal P$. By Lemma~\ref{lem:dv-link}(b) there are $u\in G$, $j<3$ with $c(u)=A$, $c(u')=B$, $u'=n(u,j)$. As $A\ne B$, $u'\ne u$, so $d_q:=\beta(u)[j]$ is an edge port with $d_q^\vee$ an entry of $\beta(u')$; thus $d_q,d_q^\vee\in\mathcal A$, $\mathrm{cl}(d_q)=A$, $\mathrm{cl}(d_q^\vee)=B$, and $d_q$ is not internal.

By Step 1, $e_u+e_A+e_{u'}+e_B=\partial_G(f)$ with $f\in\mathcal F$. Put $f_q=e_{w_q}+f$, $w_q$ the symbol of $d_q$. Then $\partial_G(f_q)=e_A+e_B$ (Lemma~\ref{lem:dv-ends}(b)) and $f_q(\text{symbol of }x)=[\text{symbol of }x=w_q]$ for every non-internal port $x$. If $q\ne q'\in\mathcal P$ then $w_q\ne w_{q'}$: otherwise $d_q=d_{q'}$, giving $q=q'$ via $\mathrm{cl}$, or $d_q=d_{q'}^\vee$, giving $A_q=\mathrm{cl}(d_q)=B_{q'}$ and $B_q=A_{q'}$, contradicting $A_q<B_q$, $A_{q'}<B_{q'}$.

\emph{Step 3: a spanning set.} Let $\Sigma=\mathcal P\times\{0,1\}$ and $\mathrm{side}(q,1)=d_q$, $\mathrm{side}(q,0)=d_q^\vee$. Call $\varphi$ (a map from ports to $\mathbb F_2$) a \emph{face function} if every $\beta(v)$, $v\in G$, turns under $\varphi$, and every $x\in\mathcal A$ with $\varphi(x)\ne\varphi(x^\vee)$ is internal or has symbol $w_q$ for some $q$.

Let $\Phi=\{\varphi\circ\mathrm{side}:\varphi\text{ a face function}\}\subseteq\mathbb F_2^\Sigma$ and $\delta:\mathbb F_2^\Sigma\to\mathbb F_2^{\mathcal P}$, $\delta(\psi)(q)=\psi(q,1)+\psi(q,0)$. Face functions are closed under pointwise $\mathrm{op}$ by Lemma~\ref{lem:dv-turns}(a) (if $\mathrm{op}(\varphi(x),\psi(x))\ne\mathrm{op}(\varphi(x^\vee),\psi(x^\vee))$ then $\varphi(x)\ne\varphi(x^\vee)$ or $\psi(x)\ne\psi(x^\vee)$), hence so is $\Phi$.

We check the hypothesis of Lemma~\ref{lem:dv-spanning}. Let $\varphi$ be a face function with $\delta(\varphi\circ\mathrm{side})\ne0$, so $\varphi(d_p)\ne\varphi(d_p^\vee)$ for some $p$. Each $q$ with $\varphi(d_q)\ne\varphi(d_q^\vee)$ gives some $(q,\epsilon)\in\Sigma$ with $(\varphi\circ\mathrm{side})(q,\epsilon)\ne0$; so it suffices to find three such $q$.

Let $x\in\{d_p,d_p^\vee\}$. Then $\varphi(x)\ne\varphi(x^\vee)$ and $\mathrm{cl}(x^\vee)\ne\mathrm{cl}(x)$, so Lemma~\ref{lem:dv-another-port} gives $y\in\mathcal A$, $y\ne x$, $\mathrm{cl}(y)=\mathrm{cl}(x)$, $\varphi(y)\ne\varphi(y^\vee)$, $y$ not internal. As $\varphi$ is a face function, $y$ has symbol $w_q$, i.e.\ $y\in\{d_q,d_q^\vee\}$, for some $q$; then $\varphi(d_q)\ne\varphi(d_q^\vee)$ and $\mathrm{cl}(x)\in\{A_q,B_q\}$; and $q\ne p$, since otherwise $y$ would be the element of $\{d_p,d_p^\vee\}$ other than $x$, but these have different $\mathrm{cl}$.

Taking $x=d_p$ gives $q\ne p$ with $A_p\in\{A_q,B_q\}$, and $x=d_p^\vee$ gives $q'\ne p$ with $B_p\in\{A_{q'},B_{q'}\}$. If $q=q'$, then $\{A_p,B_p\}=\{A_q,B_q\}$ and ordering gives $p=q$; so $p,q,q'$ are distinct. Lemma~\ref{lem:dv-spanning} with $U=\Sigma$ yields a finite $\mathcal B\subseteq\mathbb F_2^{\mathcal P}$ with $3|\mathcal B|\le2|\mathcal P|$ and $\delta(\Phi)\subseteq\mathrm{span}(\mathcal B)$.

\emph{Step 4: linear algebra.} Let $\Theta:\mathbb F_2^W\to\mathbb F_2^\gamma$ be as in Definition~\ref{def:dv-surface}(e). Define $F:\mathbb F_2^{\mathcal P}\to\mathbb F_2^W$, $F(z)=\sum_qz_qf_q$, and $\Psi:\mathbb F_2^{\mathcal P}\to\mathbb F_2^T\times\mathbb F_2^\gamma$, $\Psi(z)=(\partial_G(F(z))|_T,\Theta(F(z)))$. For a non-internal port $y$, $F(z)(\text{symbol of }y)=\sum_qz_q[\text{symbol of }y=w_q]$; hence (*) if $F(z)(\text{symbol of }y)\ne0$, then $y$ is internal or has some symbol $w_q$.

We claim $\ker\Psi\subseteq\mathrm{span}(\mathcal B)$. Let $\Psi(z)=0$ and $f=F(z)$. Then $f$ is a cycle of $\beta[G]$: for $v\in G\cap T$, the vertex sum $\partial_G(f)(v)$ vanishes; for $v\in G\setminus T$, $\partial_G(f)(v)=\sum_qz_q(e_{A_q}+e_{B_q})(v)=0$ as $A_q,B_q\in T$; and if $y\notin\mathcal A$, then $y$ is not internal and has no symbol $w_q$ (as $d_q,d_q^\vee\in\mathcal A$), so $f(\text{symbol of }y)=0$ by (*).

As $\Theta(f)=0$, $f$ is a boundary: there is $\varphi$ with $f(\text{symbol of }x)=\varphi(x)+\varphi(x^\vee)$ for $x\in\mathcal A$ and all $\beta(v)$, $v\in G$, turning under $\varphi$. By (*), $\varphi$ is a face function, so $\delta(\varphi\circ\mathrm{side})\in\mathrm{span}(\mathcal B)$. Finally
\[
    \delta(\varphi\circ\mathrm{side})(p)=\varphi(d_p)+\varphi(d_p^\vee)=f(w_p)=\sum_qz_q[w_p=w_q]=z_p,
\]
as $d_p$ is not internal and by the injectivity in Step 2. So $z\in\mathrm{span}(\mathcal B)$.

By rank--nullity, $|\mathcal P|=\dim\mathrm{im}\Psi+\dim\ker\Psi\le(|T|+\gamma)+|\mathcal B|$; with $3|\mathcal B|\le2|\mathcal P|$ this gives $3|\mathcal P|\le3(|T|+\gamma)+2|\mathcal P|$.
\end{proof}

\begin{lemma}\label{lem:dv-sparse}
Under the hypotheses of Proposition~\ref{prop:dv-pairs} on $\beta,G,\lambda,\gamma,n$, every connected colouring $c$ of $\Gamma=(G,n)$ is $\gamma$-sparse.
\end{lemma}
\begin{proof}
Let $T$ be finite. By Lemma~\ref{lem:dv-link}(a), the pairs $(A,B)\in T^2$ with $A\ne B$ and $\ell_c(A,B)>0$ are the pairs in $\mathcal P=\{(A,B)\in T^2:A<B,\ \ell_c(A,B)>0\}$ and their reverses; so their number is $2|\mathcal P|\le6(|T|+\gamma)$ by Proposition~\ref{prop:dv-pairs}.
\end{proof}

\subsubsection{Codes, decorated ports and pieces}\label{sec:dv-codes}

For $w,y,i\in\mathbb N$ let $\mathrm{dig}_w(y,i)=\lfloor y/2^{wi}\rfloor\bmod2^w$, the $i$-th digit of $y$ in base $2^w$.

\begin{lemma}\label{lem:dv-digits}
Let $w,n\in\mathbb N$. (a) If $x,y<2^{wn}$ and $\mathrm{dig}_w(x,i)=\mathrm{dig}_w(y,i)$ for all $i<n$, then $x=y$. (b) If $F:\mathbb N\to\mathbb N$ satisfies $F(i)<2^w$ for all $i$, there is $y<2^{wn}$ with $\mathrm{dig}_w(y,i)=F(i)$ for all $i<n$.
\end{lemma}
\begin{proof}
Both are induction on $n$ using $\mathrm{dig}_w(y,i+1)=\mathrm{dig}_w(\lfloor y/2^w\rfloor,i)$ and $\mathrm{dig}_w(y,0)=y\bmod2^w$. (a) For $n=0$, $x=y=0$. For $n+1$, $\lfloor x/2^w\rfloor,\lfloor y/2^w\rfloor<2^{wn}$ have equal digits $i<n$, so are equal by induction, and $x\bmod2^w=y\bmod 2^w$. (b) For $n=0$ take $y=0$; for $n+1$ take $y=F(0)+2^wy'$, where $y'<2^{wn}$ is obtained by induction for $i\mapsto F(i+1)$; then $y<2^w+2^w(2^{wn}-1)=2^{w(n+1)}$.
\end{proof}

\begin{definition}\label{def:dv-codes}
Fix a parameter $(k,a)$ and $s,Q_k,d,h$ as in Definition~\ref{def:dv-par}. For a \emph{code} $y\in\mathbb N$ put
\[
\mathrm{vt}(y)=\mathrm{dig}_h(y,4),\qquad\eta(y,j,t)=\mathrm{dig}_d(\mathrm{dig}_h(y,j),t),\qquad o(y,t)=\eta(y,3,t).
\]
The \emph{decorated ports} $\beta^\sharp(y)$ form the list of ports over $L\sqcup(E\times\mathbb N\times\mathbb N)$ obtained from $\beta(\mathrm{vt}(y))$ by keeping leg ports and replacing the entry $(e,\epsilon)$ with index $j$, $e\in E$, by $((e,\mathrm{dig}_h(y,3),\mathrm{dig}_h(y,j)),1)$ if $\epsilon=1$ and by $((e,\mathrm{dig}_h(y,j),\mathrm{dig}_h(y,3)),0)$ if $\epsilon=0$. A finite set $X\subseteq\mathbb N$ of codes is \emph{consistent} if
(P1) $X\ne\emptyset$;
(P2) $y<2^{5h}$ for $y\in X$;
(P3) for $y\in X$ and $j<3$ such that $\beta(\mathrm{vt}(y))[j]$ is absent or is a non-edge port, $\mathrm{dig}_h(y,j)=\mathrm{dig}_h(y,3)$;
(P4) $o(y,0)\bmod2^a=\mathrm{vt}(y)$ for $y\in X$;
(P5) $\mathrm{Step}_t(2^k,2^a,X,o,\eta;y)$ for $y\in X$ and $t<s$;
(P6) for $y\in X$ and $t\le s$ there is $y'\in X$ with $\mathrm{vt}(y')=o(y,t)\bmod2^a$;
(P7) $o(y,s)<2^a$ for $y\in X$;
(P8) $o(y,s)=o(y',s)$ for $y,y'\in X$.
\end{definition}

For $\mathrm{pr}_1:E\times\mathbb N\times\mathbb N\to E$,
\[
    (\mathrm{pr}_1)_*\beta^\sharp(y)=\beta(\mathrm{vt}(y))
\]
(each entry keeps its second coordinate and its symbol in $L$, resp.\ the $E$-coordinate of its symbol).

\begin{definition}\label{def:dv-labels}
Let $\Gamma=(G,n)$ be a cubic structure. A \emph{decoration} is a map $f:\mathbb N\to\mathbb N$ such that for $v\in G$: $f(v)<2^{5h}$, $\mathrm{vt}(f(v))=v$, and $\mathrm{dig}_h(f(v),j)=\mathrm{dig}_h(f(n(v,j)),3)$ for $j<3$.
\end{definition}

\begin{lemma}\label{lem:dv-labels}
Let $\Gamma=(G,n)$ be a cubic structure and $(k,a)$ a parameter.
\begin{enumerate}[label=(\alph*)]
\item If $f,f'$ are decorations and $o(f(v),t)=o(f'(v),t)$ for all $v\in G$ and $t\le s$, then $f=f'$ on $G$.
\item If $v<2^a$ for $v\in G$ and $r(v,t)<2^d$ for $v\in G$ and all $t$, there is a decoration $f$ with $o(f(v),t)=r(v,t)$ for $v\in G$, $t\le s$.
\item Let $f$ be a decoration and $r$ with $o(f(v),t)=r(v,t)$ for $v\in G$, $t\le s$. Let $X\subseteq f(G)$ be finite, $t<s$, $v\in G$ with $f(v)\in X$, and suppose $f(u)\in X$ for every $u\in G$ with $r(u,t)\equiv r(v,t)\pmod{2^a}$. Then $\mathrm{Step}_t(2^k,2^a,X,o,\eta;f(v))\Leftrightarrow\mathrm{Step}_t(2^k,2^a,G,r,\eta_r;v)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Put $H_v=\mathrm{dig}_h(f(v),3)$ and $H'_v=\mathrm{dig}_h(f'(v),3)$. Since $h=d(s+1)$, the common digits $o(f(v),t)=o(f'(v),t)$ for $t\le s$ give $H_v=H'_v$ by Lemma~\ref{lem:dv-digits}(a). Both $f(v)$ and $f'(v)$ therefore have the five base-$2^h$ digits
\[
 H_{n(v,0)},\quad H_{n(v,1)},\quad H_{n(v,2)},\quad H_v,\quad v.
\]
Here $n(v,j)\in G$ for $j<3$. The same lemma with $n=5$ gives equality. (b) Conversely, use Lemma~\ref{lem:dv-digits}(b) to choose $H_v<2^h$ with $\mathrm{dig}_d(H_v,t)=r(v,t)$ for $t\le s$. Apply it again to form $f(v)<2^{5h}$ from the five displayed digits, all $<2^h$ since $v<2^a$ and $a\le d\le h$.

Then $\mathrm{vt}(f(v))=v$,
\[
    \mathrm{dig}_h(f(v),j)=H_{n(v,j)}=\mathrm{dig}_h(f(n(v,j)),3),
\]
and $o(f(v),t)=\mathrm{dig}_d(H_v,t)=r(v,t)$. (c) Apply Lemma~\ref{lem:dv-step-congr} with $\mathrm{vt}$ in place of $f$, $Y=G$, $o'=r$, $\eta'=\eta_r$, $x=f(v)$. As $\mathrm{vt}\circ f=\mathrm{id}$ on $G$ and $X\subseteq f(G)$, $\mathrm{vt}$ is injective on $X$ and maps it into $G$.

For $y=f(w)\in X$, $u\le t+1\le s$ and $j<3$, we have $o(y,u)=r(w,u)$ and
\[
 \eta(y,j,u)=\mathrm{dig}_d(\mathrm{dig}_h(f(n(w,j)),3),u)
            =o(f(n(w,j)),u)=r(n(w,j),u).
\]
Finally every $u\in G$ with $r(u,t)\equiv r(\mathrm{vt}(f(v)),t)=r(v,t)$ equals $\mathrm{vt}(f(u))$ with $f(u)\in X$.
\end{proof}

\begin{definition}\label{def:dv-pieces}
For a cubic structure $\Gamma=(G,n)$, a map $r:\mathbb N^2\to\mathbb N$ and a decoration $f$, let $C_A=\{v\in G:r(v,s)=A\}$ and let the set of \emph{pieces} be $\mathrm{Pc}(\Gamma,r,f)=\{f(C_A):A\in r(G,s)\}$, where $r(G,s)=\{r(v,s):v\in G\}$.
\end{definition}

\begin{lemma}\label{lem:dv-pieces-basic}
Let $f$ be a decoration. Then $f$ is injective on $G$; for $v\in G$, $f(v)\in f(C_A)$ iff $r(v,s)=A$; the map $A\mapsto f(C_A)$ is injective on $r(G,s)$, so $\sum_{X\in\mathrm{Pc}}F(X)=\sum_{A\in r(G,s)}F(f(C_A))$ for every $F$; and the multiset sum of the pieces is the multiset $f(G)$, each element once.
\end{lemma}
\begin{proof}
$\mathrm{vt}$ is a left inverse of $f$ on $G$. The second claim follows from injectivity. If $f(C_A)=f(C_{A'})$ with $A=r(v,s)$, then $f(v)\in f(C_{A'})$, so $A'=A$. The pieces are the images of the classes $C_A$, which partition $G$.
\end{proof}

\begin{lemma}\label{lem:dv-pieces-pass}
Let $n$ be an edge numbering for $(\beta,G)$, $\Gamma=(G,n)$, $r$ a regular solution with some $\gamma$, and $f$ a decoration with $o(f(v),t)=r(v,t)$ for $v\in G$, $t\le s$. Then every piece is consistent.
\end{lemma}
\begin{proof}
Let $X=f(C_A)$, $A=r(u,s)$, $u\in G$; every element of $X$ is $f(v)$ with $v\in G$, $r(v,s)=A$. (P1) $f(u)\in X$. (P2) decoration. (P3) If $\beta(v)[j]$ is not an edge port, $n(v,j)=v$, so $\mathrm{dig}_h(f(v),j)=\mathrm{dig}_h(f(n(v,j)),3)=\mathrm{dig}_h(f(v),3)$.
(P4) $o(f(v),0)\bmod 2^a=r(v,0)\bmod2^a=v=\mathrm{vt}(f(v))$ by (S1). (P5) By Lemma~\ref{lem:dv-labels}(c) and (S2); its hypothesis holds since, if $w\in G$ and $r(w,t)\equiv r(v,t)\pmod{2^a}$, then by (T2) $r(w,s)=r(r(w,t)\bmod2^a,s)=r(r(v,t)\bmod2^a,s)=r(v,s)=A$, so $f(w)\in X$. (P6) By (T2) $m=r(v,t)\bmod2^a\in G$ and $r(m,s)=r(v,s)=A$; so $f(m)\in X$ and $\mathrm{vt}(f(m))=m=o(f(v),t)\bmod 2^a$. (P7) $o(f(v),s)=r(v,s)<2^a$ by (S3). (P8) $o(f(v),s)=r(v,s)=A$ for all $f(v)\in X$.
\end{proof}

\begin{lemma}\label{lem:dv-pieces-only}
Assume $\mathrm{Surf}(\beta,G,\lambda,\gamma)$, let $n$ be an edge numbering for $(\beta,G)$, $\Gamma=(G,n)$, $r$ a solution of $\Gamma$, and $f$ a decoration with $o(f(v),t)=r(v,t)$ for $v\in G$, $t\le s$. Let $H$ be a multiset of finite subsets of $\mathbb N$ such that every $X\in H$ is consistent, the multiset $Y=\sum_{X\in H}X$ satisfies $\mathrm{vt}(Y)=G$ (as multisets: every element of $G$ once), and $o(\lambda)+\beta^\sharp[Y]$ is paired, where $\beta^\sharp[Y]=\{\beta^\sharp(y)\}_{y\in Y}$. Then $H=\mathrm{Pc}(\Gamma,r,f)$ (as multisets).
\end{lemma}
\begin{proof}
Write $H=\{X_1,\ldots,X_m\}$. Since $\mathrm{vt}(Y)$ has no repeated element, $Y$ has none, so the $X_i$ are pairwise disjoint, and $\mathrm{vt}$ is injective on (the support of) $Y$, with $\mathrm{vt}(y)\in G$ for $y\in Y$. As each $X_i\ne\emptyset$ by (P1), the $X_i$ are distinct, so $H$ is a set. For $v\in G$ let $f'(v)\in Y$ be the unique element with $\mathrm{vt}(f'(v))=v$, and $i(v)$ the index with $f'(v)\in X_{i(v)}$; then $f'(\mathrm{vt}(y))=y$ for $y\in Y$, and $X_i\subseteq f'(G)$.

\emph{$f'$ is a decoration.} The bound is (P2) and $\mathrm{vt}(f'(v))=v$. Let $v\in G$, $j<3$, and write $D_i(y)=\mathrm{dig}_h(y,i)$. If $\beta(v)[j]$ is not an edge port, $n(v,j)=v$ and (P3) gives $D_j(f'(v))=D_3(f'(v))$. If $\beta(v)[j]=(e,\epsilon)$ is an edge port, the $j$-th entry of $\beta^\sharp(f'(v))$ is $((e,\alpha),\epsilon)$ with $\alpha=(D_3(f'(v)),D_j(f'(v)))$ if $\epsilon=1$ and $\alpha=(D_j(f'(v)),D_3(f'(v)))$ if $\epsilon=0$.

By pairedness (and since $o(\lambda)$ has only leg ports) its mate $((e,\alpha),1-\epsilon)$ is the $i$-th entry of $\beta^\sharp(y)$ for some $y\in Y$ and $i$. By definition of $\beta^\sharp$, $\beta(\mathrm{vt}(y))[i]=(e,1-\epsilon)$ and $\alpha=(D_3(y),D_i(y))$ if $1-\epsilon=1$, $\alpha=(D_i(y),D_3(y))$ if $1-\epsilon=0$. By Definition~\ref{def:dv-wire}(c), $(e,1-\epsilon)$ is also an entry of $\beta(n(v,j))$, so $\mathrm{vt}(y)=n(v,j)$ by Lemma~\ref{lem:dv-owner}(b), i.e.\ $y=f'(n(v,j))$.

Comparing the coordinates of $\alpha$: for $\epsilon=1$ the second coordinate gives $D_j(f'(v))=D_3(y)$, and for $\epsilon=0$ the first coordinate gives the same. So $D_j(f'(v))=D_3(f'(n(v,j)))$.

\emph{Closure.} Let $X=X_i\in H$, $f'(v)\in X$, $t\le s$, $u\in G$ with $o(f'(u),t)\equiv o(f'(v),t)\pmod{2^a}$. Then $f'(u)\in X$: by (P6) for $X$ and for $X_{i(u)}$ there are $y\in X$ and $y'\in X_{i(u)}$ with $\mathrm{vt}(y)=o(f'(v),t)\bmod2^a=o(f'(u),t)\bmod2^a=\mathrm{vt}(y')$; so $y=y'$, hence $X_{i(u)}\cap X\ne\emptyset$, so $X_{i(u)}=X$ and $f'(u)\in X$.

\emph{$r'(v,t)=o(f'(v),t)$ solves $\Gamma$.} (S1) is (P4); (S3) is (P7); (S2): for $t<s$, $v\in G$, Lemma~\ref{lem:dv-labels}(c) (for $f'$, $r'$, $X=X_{i(v)}$, whose hypothesis is the closure property) and (P5) give $\mathrm{Step}_t(2^k,2^a,G,r',\eta_{r'};v)$.

By Lemma~\ref{lem:dv-solves-unique}, $o(f'(v),t)=r(v,t)=o(f(v),t)$ for $v\in G$, $t\le s$, so $f'=f$ on $G$ by Lemma~\ref{lem:dv-labels}(a). \emph{Key claim}: if $X\in H$, $v\in G$ and $f(v)\in X$, then $f(C_{r(v,s)})=X$. Indeed, if $u\in C_{r(v,s)}$ then $o(f(u),s)=r(u,s)=r(v,s)=o(f(v),s)$, so $f(u)\in X$ by closure. Conversely, $y\in X$ is $f(u)$ with $u\in G$, and $r(u,s)=o(f(u),s)=o(f(v),s)=r(v,s)$ by (P8).

Now every $X\in H$ contains some $f(v)$ (by (P1) and $X\subseteq f(G)$) and so is a piece, and every piece $f(C_A)$, $A=r(v,s)$, equals $X_{i(v)}\in H$. As both $H$ and $\mathrm{Pc}$ are sets, they are equal.
\end{proof}

\begin{lemma}\label{lem:dv-rename}
Let $\iota:W\to W'$ and let $N$ be a net over $W$. (a) $\partial(N^\iota)$ is the image of $\partial N$ under $d\mapsto\iota(d)$. (b) If $N$ is paired, so is $N^\iota$. (c) If $N$ is linked, so is $N^\iota$. (d) $|\mathrm{loose}(N^\iota)|\le|\mathrm{loose}(N)|$.
\end{lemma}
\begin{proof}
(a) $\partial(N^\iota)=\sum_{v\in N}v^\iota$. Note $\iota(d^\vee)=\iota(d)^\vee$. (b) Applying the mate map to $\partial N^\iota=\iota(\partial N)$ gives $\iota((\partial N)^\vee)=\iota(\partial N)$. (c) Vertices stay nonempty; given $U'\subseteq W'$, apply linkedness of $N$ to $U=\iota^{-1}(U')$. (d) By (a), $\mathrm{loose}(N^\iota)$ is the image under $\iota$ of the sub-multiset of $\partial N$ of those $d$ with $\iota(d^\vee)\notin\iota(\partial N)$; for these $d^\vee\notin\partial N$, so this sub-multiset is contained in $\mathrm{loose}(N)$.
\end{proof}

\begin{proposition}[pieces]\label{prop:dv-pieces}
Let $L,E$ be sets, $(k,a)$ a parameter, $\beta$ as above, $G\subseteq\mathbb N$ finite, $\lambda$ a list of elements of $L$ and $\gamma\in\mathbb N$, with $\mathrm{Surf}(\beta,G,\lambda,\gamma)$ and $v<2^a$ for $v\in G$. Then there is a finite set $H_0$ of finite subsets of $\mathbb N$ such that
\begin{enumerate}[label=(\roman*)]
\item for every multiset $H$ of finite subsets of $\mathbb N$: [every $X\in H$ is consistent, $\mathrm{vt}(\sum_{X\in H}X)=G$ as multisets, and $o(\lambda)+\beta^\sharp[\sum_{X\in H}X]$ is paired] if and only if $H=H_0$;
\item every $X\in H_0$ has $|X|\le Q_k$, and if $\beta(v)\ne()$ for all $v\in G$ then $\beta^\sharp[X]$ is linked;
\item $2^k\sum_{X\in H_0}|\mathrm{loose}(\beta^\sharp[X])|\le2|G|+\gamma Q_k+2^k|\lambda|$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $n$ be an edge numbering (Lemma~\ref{lem:dv-wire}) and $\Gamma=(G,n)$. By Lemma~\ref{lem:dv-sparse} and Proposition~\ref{prop:dv-exists-true} there is a regular solution $r$ with $\gamma$; by (T1) and Lemma~\ref{lem:dv-labels}(b) a decoration $f$ with $o(f(v),t)=r(v,t)$ for $v\in G$, $t\le s$. Write $c=r(\cdot,s)$, $C_A=\{v\in G:c(v)=A\}$, $D_i(y)=\mathrm{dig}_h(y,i)$, and put $H_0=\mathrm{Pc}(\Gamma,r,f)$.

\emph{Renaming.} For a port $x\in\partial\beta[G]$ let $\omega(x)$ be its owner. Define $\iota:L\sqcup E\to L\sqcup(E\times\mathbb N\times\mathbb N)$ by $\iota(l)=l$ and $\iota(e)=(e,D_3(f(\omega(e,1))),D_3(f(\omega(e,0))))$ (with $\omega$ extended arbitrarily). We claim $\beta^\sharp(f(v))=\beta(v)^\iota$ for $v\in G$. Leg entries agree. If $\beta(v)[j]=(e,\epsilon)$ is an edge port, then $j<3$, $\omega(e,\epsilon)=v$, and $(e,1-\epsilon)$ is an entry of $\beta(n(v,j))$, so $\omega(e,1-\epsilon)=n(v,j)$; and $D_j(f(v))=D_3(f(n(v,j)))$.

As in the definition of $\beta^\sharp$, we obtain
\[
 \iota(e)=
 \begin{cases}
 (e,D_3(f(v)),D_j(f(v))) & \epsilon=1,\\
 (e,D_j(f(v)),D_3(f(v))) & \epsilon=0.
 \end{cases}
\]
Consequently, for $S\subseteq G$, $\beta^\sharp[f(S)]=(\beta[S])^\iota$ (using injectivity of $f$ on $G$).

(i) If the bracket holds, then $H=H_0$ by Lemma~\ref{lem:dv-pieces-only}. Conversely, the pieces are consistent (Lemma~\ref{lem:dv-pieces-pass}); their multiset sum is $f(G)$ (Lemma~\ref{lem:dv-pieces-basic}), and $\mathrm{vt}(f(G))=G$; and $o(\lambda)+\beta^\sharp[f(G)]=(o(\lambda)+\beta[G])^\iota$ (as $\iota$ fixes $L$) is paired by Lemma~\ref{lem:dv-rename}(b).

(ii) For $X=f(C_A)\in H_0$, $|X|\le|C_A|\le Q_k$ by (T4). Suppose all $\beta(v)$ are nonempty. By Lemma~\ref{lem:dv-rename}(c) it suffices that $\beta[C_A]$ is linked. Its vertices are nonempty. Let $U\subseteq L\sqcup E$ be such that for each $v\in C_A$ the symbols of the entries of $\beta(v)$ are all in $U$ or all outside $U$. Let $P(v)$ be: if $c(v)=A$ then all symbols of entries of $\beta(v)$ lie in $U$.

If $v\in G$, $j<3$, $c(n(v,j))=c(v)$ and $u=n(v,j)\ne v$, then $\beta(v)[j]$ and an entry of $\beta(u)$ are mates and thus have the same symbol; if $c(v)=c(u)=A$ the all-or-none property for $v$ and for $u$ yields $P(v)\Leftrightarrow P(u)$, and otherwise both hold vacuously. By (T3), $P(v)\Leftrightarrow P(c(v))$ for $v\in G$. Now let $x,x'$ be entries of $\beta(u),\beta(u')$ with $u,u'\in C_A$ and the symbol of $x$ in $U$. Then $P(u)$ holds, hence $P(A)$ ($A=c(u)$), hence $P(u')$, so the symbol of $x'$ is in $U$.

(iii) \emph{Legs.} The leg ports in $\partial\beta[G]$ are distinct, are of the form $(l,1)$ by Definition~\ref{def:dv-surface}(b), and for each of them $(l,0)\in\partial(o(\lambda)+\beta[G])\setminus\partial\beta[G]$, so $l$ is an entry of $\lambda$. Hence $\sum_{v\in G}\#\{\text{leg entries of }\beta(v)\}\le|\lambda|$. \emph{Per vertex.} For $v\in C_A$ the number of entries $x$ of $\beta(v)$ with $x^\vee\notin\partial\beta[C_A]$ is at most $\#\{\text{leg entries of }\beta(v)\}+\#\{j<3:c(n(v,j))\ne c(v)\}$: if $x=\beta(v)[j]$ is an edge port (so $j<3$), then $x^\vee$ is an entry of $\beta(n(v,j))$, and $c(n(v,j))=A$ would give $x^\vee\in\partial\beta[C_A]$. Summing, by Lemmas~\ref{lem:dv-pieces-basic} and~\ref{lem:dv-rename}(d),
\[
\begin{aligned}
 \sum_{X\in H_0}|\mathrm{loose}(\beta^\sharp[X])|
 &=\sum_{A\in c(G)}|\mathrm{loose}(\beta[C_A]^\iota)|\\
 &\le\sum_A\sum_{v\in C_A}\#\{x\in\beta(v):x^\vee\notin\partial\beta[C_A]\}\\
 &\le|\lambda|+\mathrm{cut}(c).
\end{aligned}
\]
Multiplying by $2^k$ and using (T5) gives (iii).
\end{proof}

\subsubsection{Proof of Theorem~\ref{thm:dv-division}}\label{sec:dv-final}

\begin{lemma}\label{lem:dv-subsets}
Let $Q,n,m\in\mathbb N$ with $n\le m$ and $m>0$. The set of subsets $X\subseteq\{0,\ldots,n-1\}$ with $|X|\le Q$ has at most $(Q+1)m^Q$ elements.
\end{lemma}
\begin{proof}
For $i\le Q$ there are $\binom ni\le n^i\le m^i\le m^Q$ subsets of size $i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dv-division}]
Fix $g$, put $k=g+1$, so that $Q_k=Q'=2^{69(g+3)}$ for every $a$, and let $C$ be as in the statement, i.e.\ $C=5h$ for the parameter $(k,2)$. \emph{Claim:} for $A\ge1$, the value $h$ for the parameter $(k,A+1)$ satisfies $5h\le AC$. Indeed with $X=69(k+2)$, $h=(A+2+X)(s+1)$ and $AC=5A(3+X)(s+1)$, and $A+2+X\le3A+AX$ for $A\ge1$.

Let $E$ and $\mathcal N$ be given, $\nu=|\mathcal N|$, and let $A=\lfloor\log_2(\nu+2)\rfloor\ge1$ and $a=A+1$. Then $\nu<\nu+2<2^a$, and $2^{5h}\le2^{AC}\le(\nu+2)^C$. Fix the parameter $(k,a)$. Enumerate $\mathcal N=\{w_0,\ldots,w_{\nu-1}\}$, put $\beta(i)=w_i$ for $i<\nu$ and $\beta(i)=()$ otherwise, and $\mathrm{idx}(w_i)=i$. Let $\Lambda=\mathbb N\times\mathbb N$ and, for finite $X\subseteq\mathbb N$, $\mathrm{net}(X)=\beta^\sharp[X]$, a net over $\mathbb N\sqcup(E\times\Lambda)$.

Let $\mathcal O$ be the set of finite $X\subseteq\{0,\ldots,2^{5h}-1\}$ with $|X|\le Q'$ that are consistent, such that $\mathrm{net}(X)$ is linked and $\mathrm{vt}(y)<\nu$ for $y\in X$; and $\mathcal P=\mathrm{net}(\mathcal O)$.

\ref{it:dv-d1}: By Lemma~\ref{lem:dv-subsets} with $m=(\nu+2)^C$,
\[
    |\mathcal P|\le|\mathcal O|\le(Q'+1)(\nu+2)^{CQ'}\le(\nu+2)^{Q'}(\nu+2)^{CQ'},
\]
using $Q'+1\le2^{Q'}\le(\nu+2)^{Q'}$.

\ref{it:dv-d2}: For $X\in\mathcal O$: $\mathrm{net}(X)\ne\emptyset$ by (P1); $|\mathrm{net}(X)|=|X|\le Q'\le Q$; it is linked; and
\[
    (\mathrm{pr}_1)_*\beta^\sharp(y)=\beta(\mathrm{vt}(y))=w_{\mathrm{vt}(y)}\in\mathcal N.
\]

\ref{it:dv-d3}: Let $\mathrm{Disc}(\lambda,G)$ with all vertices of $G$ in $\mathcal N$. The multiset $G$ has no repeated vertex: vertices are nonempty (linkedness), and a repeated vertex would make its first entry a repeated element of $\partial G$. So $V=\mathrm{idx}(G)$ is a set with $\beta[V]=G$ and $v<\nu\le2^a$ for $v\in V$. We check $\mathrm{Surf}(\beta,V,\lambda,0)$: (a)--(d) are the degree bound on $\mathcal N$ and Definition~\ref{def:r-disc}(d)(iii),(ii),(i).

For (e) take $\Theta=0$: if $f$ is a cycle of $G$, then $f(l)=0$ for $l\in\mathbb N$ since $(l,0)\notin\partial G$, so the vertex sum of $o(\lambda)$ vanishes and $f$ is a cycle of $o(\lambda)+G$ (its support condition follows from that for $G$); by (v) it is a boundary of $o(\lambda)+G$, and the same $\varphi$ shows it is a boundary of $G$. Apply Proposition~\ref{prop:dv-pieces} to get $H_0$, and put $H_0'=\{\mathrm{net}(X)\}_{X\in H_0}$.

\emph{The bound.} Let $x=\sum_{X\in H_0}|\mathrm{loose}(\mathrm{net}(X))|=\sum_{p\in H_0'}|\mathrm{loose}(p)|$. Proposition~\ref{prop:dv-pieces}(iii) with $\gamma=0$, $k=g+1$ gives $2^{g+1}x\le2|G|+2^{g+1}|\lambda|$, i.e.\ $2^gx\le|G|+2^g|\lambda|$. If $x\le|\lambda|$ then $gx\le g|\lambda|$. Otherwise $x=|\lambda|+z$ with $2^gz\le|G|$, and $gx=g|\lambda|+gz\le g|\lambda|+2^gz\le g|\lambda|+|G|$.

\emph{(ii)$\Rightarrow$(i).} By Proposition~\ref{prop:dv-pieces}(i), the members of $H_0$ are consistent, $\mathrm{vt}(Y_0)=V$ for $Y_0=\sum_{X\in H_0}X$, and $o(\lambda)+\beta^\sharp[Y_0]$ is paired. Each $X\in H_0$ lies in $\mathcal O$: $|X|\le Q'$ and $\mathrm{net}(X)$ is linked by (ii) of the proposition (all $\beta(v)$, $v\in V$, are nonempty), its elements are $<2^{5h}$ by (P2), and $\mathrm{vt}(y)\in V$, so $\mathrm{vt}(y)<\nu$.

Moreover $\sum_{p\in H_0'}p=\beta^\sharp[Y_0]$, and
\[
    (\beta^\sharp[Y_0])^{\mathrm{id}\sqcup\mathrm{pr}_1}=\beta[\mathrm{vt}(Y_0)]=\beta[V]=G.
\]

\emph{(i)$\Rightarrow$(ii).} For $q\in\mathcal P$ choose $X_q\in\mathcal O$ with $\mathrm{net}(X_q)=q$, and let $H^\flat=\{X_q\}_{q\in H}$, $Y=\sum_{q\in H}X_q$. Then $\sum_{q\in H}q=\beta^\sharp[Y]$, so $o(\lambda)+\beta^\sharp[Y]$ is paired, and $\beta[\mathrm{vt}(Y)]=G$. Applying $\mathrm{idx}$, and using $\mathrm{idx}(\beta(i))=i$ for $i<\nu$ and $\mathrm{vt}(y)<\nu$ for $y\in Y$, we get $\mathrm{vt}(Y)=\mathrm{idx}(G)=V$. As all $X_q$ are consistent, Proposition~\ref{prop:dv-pieces}(i) gives $H^\flat=H_0$, hence $H=\{\mathrm{net}(X_q)\}_{q\in H}=H_0'$.
\end{proof}

\paragraph{Remark.} Nothing in this subsection uses the planarity condition of $\mathrm{Disc}$ beyond the consequence that $\beta[V]$ has at most $0$ handles; Proposition~\ref{prop:dv-pieces} is proved for an arbitrary number $\gamma$ of handles, with the additive term $\gamma Q_k$.

\subsection{Cutting counted tile sets: the cut claim}\label{sec:ct}

\sectionopening{In this subsection, we use the division of Section~\ref{sec:dv} to express the total over tilings as a sum of products of the numbers of fillings of the pieces.}

This subsection derives the cut claim (Definition~\ref{def:r-cut}) from three statements proved earlier: the decorated plane graph statement (Definition~\ref{def:pc-statement}), the division claim (Definition~\ref{def:dv-claim}) and the contraction claim (Definition~\ref{def:d-contract}). This is Theorem~\ref{thm:ct-cut}. Since all three statements hold (Theorem~\ref{thm:pc-main}, Theorem~\ref{thm:dv-division}, Proposition~\ref{prop:d-contract}), the cut claim holds unconditionally (Corollary~\ref{thm:ct-cut-holds}).

These three statements combine into a \emph{plane gluing family} (Definition~\ref{def:ct-pgf}): a catalogue $\mathcal P$ of \emph{pieces}, of polynomial size. Each piece is a small net whose open ports are collected into one list $\mathrm{bd}(p)$. Every small disc can be written in exactly one way as a union of pieces glued along their open ports.

The tiles of the box $S$ are the pieces decorated with counters (\emph{shapes}). A diagram of the counted tile set $P$ is cut into pieces, and the edge symbols of $P$ along the cuts become the indices $ys$ of the expansion $S^{(m)}$. For a given shape and indices, the number of ways to fill the shape with tiles of $P$ is a patch. Cutting is a bijection (Theorem~\ref{thm:ct-bij}), so the totals agree (Theorem~\ref{thm:ct-total}).

\paragraph{Conventions.} We use the notions and conventions of \S\ref{sec:r-round} and \S\ref{sec:d-draw}: ports, mates $d^\vee$, symbols $\mathrm{lb}(d)$, nets, $\partial G$, paired and balanced, $\mathrm{loose}(p)$, linked nets, outer vertices $o(\lambda)$, $\mathrm{Disc}$, boxes, diagrams $\mathcal D_S(\lambda)$, $\mathrm{Good}$, $\mathrm{Tight}$, totals, expansions $S^{(m)}$, contractions $\mathrm{con}_S$, counters $\mathcal C$, the semiring $\mathbb N[\mathcal C]$ with monomials $[c]$, finitary sums $\sum^{\mathrm f}$, lists below $(m,\ell)$, and patches (Definitions~\ref{def:r-net}--\ref{def:patchR}, \ref{def:d-bal}). A list is identified with the multiset of its entries where a multiset is needed. In addition:
\begin{itemize}
\item For a map $\iota:W\to W'$, $\iota_*$ is as in \S\ref{sec:d-draw}: $\iota_*(w,\epsilon)=(\iota(w),\epsilon)$, applied entrywise to lists and vertexwise to nets. For sets $L,E,E'$ and a map $f:E\to E'$ we also write $f_*$ for $(\mathrm{id}_L\sqcup f)_*$ (\emph{renaming along $f$}), as in \S\ref{sec:pc} and \S\ref{sec:dv}. The domain of $f$ shows which is meant.
\item For a multiset $R$ on a set $X$ and a map $\varphi$ from $X$ to lists of ports, $\varphi[R]$ is the net $\{\varphi(t)\}_{t\in R}$, with multiplicity. For a multiset $H$ of nets, $\Sigma H=\sum_{p\in H}p$ is their multiset sum. Thus $\partial(\Sigma H)=\sum_{p\in H}\partial p$ and $|\Sigma H|=\sum_{p\in H}|p|$. For a multiset $K$ of pairs (or triples), $\mathrm{pr}_1(K)$ is the multiset of first coordinates, and similarly for other coordinates.
\item A multiset is \emph{multiplicity-free} if it has no repeated element. For a list $\lambda$ in $L$ and a map $a:L\to L'$, $a(\lambda)$ is the list obtained by applying $a$ entrywise.
\item For a box $S$ over $\mathbb N$, $m\in\mathbb N$ and a tile $d=(s,u)$ of $S^{(m)}$, we write $\bar d=s$ (as in Definition~\ref{def:r-expand}) and $\mathrm{idx}(d)=u$, regarded as a list of natural numbers of length $|\pi_S(s)|$.
\item Indicator values lie in $\{0,1\}$. For $x:\mathbb N\to\{0,1\}$, $\mathrm{lw}_b(x)=((0,x(0)),\ldots,(b-1,x(b-1)))$ as in Definition~\ref{def:r-expand}.
\end{itemize}
The following facts follow directly from the definitions and are used without comment. Let $\iota:W\to W'$ and $\kappa:W'\to W''$.
\begin{enumerate}[label=(R\arabic*)]
\item\label{it:ct-r1} $\partial(\iota_*G)=\iota_*\partial G$, $\iota_*(d^\vee)=(\iota_*d)^\vee$, $(\kappa\circ\iota)_*=\kappa_*\circ\iota_*$, and $|\iota_*v|=|v|$. For $\iota,\iota':W\to W'$ and a list $v$, $\iota_*v=\iota'_*v$ if and only if $\iota(\mathrm{lb}(d))=\iota'(\mathrm{lb}(d))$ for every entry $d$ of $v$.
\item\label{it:ct-r2} For $a:L\to L'$ and $f:E\to E'$, $(a\sqcup f)_*o(\lambda)=o(a(\lambda))$.
\item\label{it:ct-r3} If $G$ is paired, so is $\iota_*G$ (Lemma~\ref{lem:d-bal}(f)). Hence, by \ref{it:ct-r2}, if $o(\lambda)+G$ is paired, then so is $o(a(\lambda))+(a\sqcup f)_*G$.
\item\label{it:ct-r4} If $G$ is paired and $(w,\epsilon)\in\partial G$, then $(w,\epsilon')\in\partial G$ for both $\epsilon'\in\{0,1\}$ (Lemma~\ref{lem:d-bal}(a)).
\item\label{it:ct-r5} (\emph{Matchings}.) Let $A$ be a multiset on $X$, $B$ a multiset on $Y$ and $f:X\to Z$, $g:Y\to Z$ maps with $\{f(a)\}_{a\in A}=\{g(b)\}_{b\in B}$. Then $A$ and $B$ can be enumerated with multiplicity as $(a_1,\ldots,a_k)$ and $(b_1,\ldots,b_k)$ with $f(a_i)=g(b_i)$ for all $i$. Indeed, by induction on $|A|$: if $A\ne0$, pick $a_1\in A$; then $f(a_1)=g(b_1)$ for some $b_1\in B$, and one removes $a_1$ and $b_1$. Consequently, if $A=A_1+A_2$ then $B=B_1+B_2$ with $\{f(a)\}_{a\in A_i}=\{g(b)\}_{b\in B_i}$ for $i=1,2$.
\end{enumerate}

\subsubsection{Relabelling, factoring and contracting}

\begin{lemma}\label{lem:ct-paired}
Let $L,E$ be sets, $\lambda$ a list in $L$ and $G$ a net over $L\sqcup E$ such that $o(\lambda)+G$ is paired.
\begin{enumerate}[label=(\alph*)]
\item If $e\in E$ and $(e,\epsilon)\in\partial G$, then $(e,\epsilon')\in\partial G$ for both $\epsilon'$.
\item If $l$ is an entry of $\lambda$, then $(l,1)\in\partial G$.
\item Let $E'$ be a set and $u:E\to E'$ a map such that $\partial(u_*G)$ is multiplicity-free. Let $X$ be a nonempty set and $g:E\to X$. Then there is $f:E'\to X$ with $f_*(u_*v)=g_*v$ for every vertex $v$ of $G$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \ref{it:ct-r4}, $(e,\epsilon')\in o(\lambda)+\partial G$. The entries of $o(\lambda)$ have symbols in $L$, so $(e,\epsilon')\in\partial G$. (b) $(l,0)$ is an entry of $o(\lambda)$. By \ref{it:ct-r4}, $(l,1)\in o(\lambda)+\partial G$, and the entries of $o(\lambda)$ have second coordinate $0$. (c) Let $E_1=\{e\in E:(e,1)\in\partial G\}$. Then $u|_{E_1}$ is injective: if $e\ne e'$ in $E_1$ and $u(e)=u(e')$, then $(u(e),1)=u_*(e,1)=u_*(e',1)$ occurs at least twice in $u_*\partial G=\partial(u_*G)$. Fix $x_0\in X$, and put $f(u(e))=g(e)$ for $e\in E_1$ and $f(e')=x_0$ for $e'\notin u(E_1)$. Let $d$ be an entry of a vertex of $G$. If $\mathrm{lb}(d)\in L$, both renamings fix $d$; if $d=(e,\epsilon)$ with $e\in E$, then $e\in E_1$ by (a), so $f(u(e))=g(e)$. Hence $f_*(u_*d)=g_*d$.
\end{proof}

\begin{lemma}\label{lem:ct-disc}
\begin{enumerate}[label=(\alph*)]
\item Let $E,E'$ be sets, $\lambda$ a list in $\mathbb N$, $G$ a net over $\mathbb N\sqcup E$ such that $o(\lambda)+G$ is paired, and $u:E\to E'$. If $\mathrm{Disc}(\lambda,u_*G)$, then $\mathrm{Disc}(\lambda,G)$.
\item Let $L,E,L',E'$ be sets, $\lambda$ a list in $L$, $\lambda'$ a list in $L'$, and $G$ a net over $L\sqcup E$ with $\mathrm{Disc}(\lambda,G)$. Let $F:L\sqcup E\to L'\sqcup E'$ and $\sigma:L'\sqcup E'\to L\sqcup E$ be maps such that $\sigma(F(\mathrm{lb}(d)))=\mathrm{lb}(d)$ for every $d\in\partial G$, $F_*o(\lambda)=o(\lambda')$, and no port $(l',0)$ with $l'\in L'$ lies in $\partial(F_*G)$. Then $\mathrm{Disc}(\lambda',F_*G)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Apply Lemma~\ref{lem:d-discmap} with $f=\mathrm{id}\sqcup u$ and $\lambda'=\lambda$. Here $f_*o(\lambda)=o(\lambda)$ by \ref{it:ct-r2}, and $o(\lambda)+G$ is paired by hypothesis. No port $(l,0)$ with $l\in\mathbb N$ lies in $\partial G$: otherwise $(l,0)=u_*(l,0)\in\partial(u_*G)$, contrary to condition (iii) for $u_*G$. Finally $\mathrm{Disc}(\lambda,f_*G)$ is the hypothesis.

(b) Apply Lemma~\ref{lem:d-discmap} to the net $G'=F_*G$, the lists $\lambda'$ (in the role of $\lambda'$) and $\lambda$, and the map $f=\sigma$. For an entry $l$ of $\lambda$, $(l,1)\in\partial G$ by Lemma~\ref{lem:ct-paired}(b), applied via condition (i) for $G$. Hence $\sigma(F(l))=l$ and $\sigma_*o(\lambda')=\sigma_*F_*o(\lambda)=o(\lambda)$. Next, $o(\lambda')+G'=F_*(o(\lambda)+G)$ is paired by \ref{it:ct-r3}.

The condition on ports $(l',0)$ is a hypothesis. Finally, $\sigma\circ F$ fixes every symbol of $\partial G$, so $\sigma_*G'=G$ by \ref{it:ct-r1}, and $\mathrm{Disc}(\lambda,G)$ holds. Lemma~\ref{lem:d-discmap} gives $\mathrm{Disc}(\lambda',G')$.
\end{proof}

\begin{lemma}\label{lem:ct-nets}
Let $W$ be a set.
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a set, $R$ a multiset on $X$, and $\varphi$ a map from $X$ to lists of ports over $W$ (resp.\ to nets over $W$) such that $\partial(\varphi[R])$ (resp.\ $\partial(\sum_{s\in R}\varphi(s))$) is multiplicity-free. If $s,t\in R$ and some port is an entry of both $\varphi(s)$ and $\varphi(t)$ (resp.\ lies in both $\partial\varphi(s)$ and $\partial\varphi(t)$), then $s=t$.
\item If $\partial G$ is multiplicity-free and every vertex of $G$ is nonempty, then $G$ is multiplicity-free.
\item Let $p,G$ be nets over $W$ with $\partial p$ multiplicity-free, and $v$ a list whose multiset of entries is $\mathrm{loose}(p)$. Then $p+G$ is paired if and only if $\{v\}+G$ is paired.
\item Let $\beta$ be a map from nets over $W$ to lists of ports over $W$ such that the multiset of entries of $\beta(p)$ is $\mathrm{loose}(p)$ for every net $p$. Let $H$ be a multiset of nets with $\partial p$ multiplicity-free for every $p\in H$, and let $G$ be a net. Then $G+\Sigma H$ is paired if and only if $G+\beta[H]$ is paired.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $s\ne t$, then $R=\{s,t\}+R'$, and the port occurs at least twice in $\partial(\varphi[R])\ge\varphi(s)+\varphi(t)$ (resp.\ in $\partial\varphi(s)+\partial\varphi(t)$). (b) If a vertex $v$ occurred twice in $G$, its first entry would occur twice in $\partial G$. (c) Let $I\le\partial p$ consist of the elements $d$ with $d^\vee\in\partial p$, so that $\partial p=I+\mathrm{loose}(p)$.

Both $I$ and $I^\vee$ are multiplicity-free, as $\partial p$ is multiplicity-free and $d\mapsto d^\vee$ is injective. They have the same elements: $d\in I^\vee\iff(d^\vee\in\partial p\wedge d\in\partial p)\iff d\in I$. So $I^\vee=I$ is balanced. Now $\partial(p+G)=I+\partial(\{v\}+G)$, and Lemma~\ref{lem:d-bal}(b) gives the claim. (d) Induction on $|H|$, for all $G$ at once.

For $H=0$ there is nothing to prove. If $H=\{p\}+H'$, then $G+\Sigma H=p+(G+\Sigma H')$. By (c) this is paired if and only if $\{\beta(p)\}+G+\Sigma H'$ is paired. By induction, applied to the net $\{\beta(p)\}+G$, this holds if and only if $\{\beta(p)\}+G+\beta[H']=G+\beta[H]$ is paired.
\end{proof}

\begin{lemma}\label{lem:ct-contract}
Assume the contraction claim. Let $E$ be a set, and for every net $p$ over $\mathbb N\sqcup E$ let $\beta(p)$ be a list provided by the contraction claim for $p$ (Definition~\ref{def:d-contract}). Let $\lambda\ne()$ be a list in $\mathbb N$, $H$ a multiset of nonzero linked nets over $\mathbb N\sqcup E$, and $G$ a net over $\mathbb N\sqcup E$. If $\mathrm{Disc}(\lambda,G+\Sigma H)$, then $\mathrm{Disc}(\lambda,G+\beta[H])$.
\end{lemma}
\begin{proof}
Induction on $|H|$, for all $G$ at once. If $H=\{p\}+H'$, then $G+\Sigma H=p+(G+\Sigma H')$. Since $\lambda\ne()$ and $p$ is nonzero and linked, the contraction claim gives $\mathrm{Disc}(\lambda,\{\beta(p)\}+G+\Sigma H')$. Induction, applied to the net $\{\beta(p)\}+G$, gives $\mathrm{Disc}(\lambda,\{\beta(p)\}+G+\beta[H'])$, and $\{\beta(p)\}+G+\beta[H']=G+\beta[H]$.
\end{proof}

\subsubsection{Plane gluing families}

\begin{definition}\label{def:ct-pgf}
Let $b,M,g,Q\in\mathbb N$. A \emph{plane gluing family} with parameters $(b,M,g,Q)$ consists of a set $\Lambda$, a finite set $\mathcal P$ of nets over $\mathbb N\sqcup\Lambda$ (the \emph{pieces}), and a map $\mathrm{bd}$ from nets over $\mathbb N\sqcup\Lambda$ to lists of ports over $\mathbb N\sqcup\Lambda$, such that:
\begin{enumerate}[label=(G\arabic*)]
\item\label{it:ct-g1} for every net $p$, the multiset of entries of $\mathrm{bd}(p)$ is $\mathrm{loose}(p)$;
\item\label{it:ct-g2} $|\mathcal P|\le(M+b+1)^Q$;
\item\label{it:ct-g3} every $p\in\mathcal P$ satisfies $p\ne0$, $|p|\le Q$ and $\mathrm{bd}(p)\ne()$;
\item\label{it:ct-g4} $\partial p$ is multiplicity-free for every $p\in\mathcal P$;
\item\label{it:ct-g5} for every $p\in\mathcal P$ and every vertex $v$ of $p$: $v\ne()$, $|v|\le3$, and no entry of $v$ has the form $(l,0)$ with $l\in\mathbb N$;
\item\label{it:ct-g6} (\emph{soundness}) for every multiset $H$ of elements of $\mathcal P$ such that $o(\mathrm{range}(b))+\mathrm{bd}[H]$ is paired: $|H|\le QM$, $\mathrm{Disc}(\mathrm{range}(b),\mathrm{bd}[H])$, $\mathrm{Disc}(\mathrm{range}(b),\Sigma H)$, and
\[
g\sum_{p\in H}|\mathrm{bd}(p)|\le|\Sigma H|+gb;
\]
\item\label{it:ct-g7} (\emph{tightness}) for every list $\lambda$ in $\mathbb N$ and every multiset $H$ of elements of $\mathcal P$ such that $o(\lambda)+\mathrm{bd}[H]$ is paired and $0$ occurs exactly once in $\lambda$, $\lambda$ is a permutation of $\mathrm{range}(b)$;
\item\label{it:ct-g8} (\emph{existence and uniqueness}) for every net $G$ over $\mathbb N\sqcup\mathbb N$ with $\mathrm{Disc}(\mathrm{range}(b),G)$, $|G|\le M$ and $|v|\le3$ for all vertices $v$, there are a multiset $H$ of elements of $\mathcal P$ and a map $u:\Lambda\to\mathbb N$ such that $o(\mathrm{range}(b))+\mathrm{bd}[H]$ is paired and $u_*(\Sigma H)=G$.

Moreover, every pair $(H',u')$ with the same three properties (elements of $H'$ in $\mathcal P$, $o(\mathrm{range}(b))+\mathrm{bd}[H']$ paired, $u'_*(\Sigma H')=G$) satisfies $H'=H$ and $u'_*v=u_*v$ for every vertex $v$ of $\Sigma H$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:ct-pgf}
Assume the decorated plane graph statement, the division claim and the contraction claim. Let $C$ be the constant of the decorated plane graph statement. For $g\in\mathbb N$ let $Q_{\mathrm d}$ be the constant given by the division claim for $g$, and put $Q_0=(C+2)Q_{\mathrm d}+C+Q_{\mathrm d}$. Then for all $b,M\in\mathbb N$ with $b\ge1$ there is a plane gluing family with parameters $(b,M,g,Q_0)$.
\end{theorem}
\begin{proof}
Fix $b\ge1$ and $M$. The decorated plane graph statement gives a set $\Lambda_1$ and a finite set $N$ of lists of ports over $\mathbb N\sqcup\Lambda_1$ satisfying \ref{it:pc-n1}--\ref{it:pc-n5}. By \ref{it:pc-n2} the lists in $N$ have length at most $3$. So the division claim for $g$, with $E=\Lambda_1$ and $\mathcal N=N$, gives a set $\Lambda_2$ and a finite set $\mathcal P_{\mathrm d}$ of nets over $\mathbb N\sqcup(\Lambda_1\times\Lambda_2)$ satisfying \ref{it:dv-d1}--\ref{it:dv-d3}.

Put $\Lambda=\Lambda_1\times\Lambda_2$ and let $\mathrm{pr}_1:\Lambda\to\Lambda_1$ be the projection. For every net $p$ over $\mathbb N\sqcup\Lambda$, choose a list $\mathrm{bd}(p)$ as provided by the contraction claim (with $E=\Lambda$). Thus the entries of $\mathrm{bd}(p)$ form $\mathrm{loose}(p)$, and Lemma~\ref{lem:ct-contract} applies with $\beta=\mathrm{bd}$.

\emph{Step 1.} Let $H$ be a multiset of elements of $\mathcal P_{\mathrm d}$. (1a) Every vertex of $(\mathrm{pr}_1)_*(\Sigma H)$ lies in $N$, by \ref{it:dv-d2}. (1b) Assume that $o(\mathrm{range}(b))+\Sigma H$ is paired. Then $o(\mathrm{range}(b))+(\mathrm{pr}_1)_*(\Sigma H)$ is paired by \ref{it:ct-r3}, and by (1a) and \ref{it:pc-n3},
\[
|\Sigma H|=|(\mathrm{pr}_1)_*(\Sigma H)|\le CM\quad\text{and}\quad\mathrm{Disc}(\mathrm{range}(b),(\mathrm{pr}_1)_*(\Sigma H)).
\]
By Lemma~\ref{lem:ct-disc}(a), $\mathrm{Disc}(\mathrm{range}(b),\Sigma H)$. Every $p\in H$ is nonzero and linked by \ref{it:dv-d2}, and $\mathrm{range}(b)\ne()$ as $b\ge1$. So Lemma~\ref{lem:ct-contract} with $G=0$ gives $\mathrm{Disc}(\mathrm{range}(b),\mathrm{bd}[H])$.

\emph{Step 2.} Let $\mathcal U$ be the set of $p\in\mathcal P_{\mathrm d}$ for which there is a multiset $H$ of elements of $\mathcal P_{\mathrm d}$ with $p\in H$ and $o(\mathrm{range}(b))+\Sigma H$ paired. For such $p$ and $H$, $\partial p\le\partial(\Sigma H)$, which is multiplicity-free by Step 1 and condition (ii) of $\mathrm{Disc}$; so $\partial p$ is multiplicity-free. Hence Lemma~\ref{lem:ct-nets}(d) gives, for every multiset $H$ of elements of $\mathcal U$ and every list $v$,
\begin{equation}\label{eq:ct-join}
\{v\}+\Sigma H\text{ is paired}\quad\Longleftrightarrow\quad\{v\}+\mathrm{bd}[H]\text{ is paired}.
\end{equation}

We show that $(\Lambda,\mathcal U,\mathrm{bd})$ is a plane gluing family with parameters $(b,M,g,Q_0)$.

\ref{it:ct-g1} holds by the choice of $\mathrm{bd}$.

\ref{it:ct-g2}: $|\mathcal U|\le|\mathcal P_{\mathrm d}|\le(|N|+2)^{Q_{\mathrm d}}$ by \ref{it:dv-d1}. Put $X=(M+b+1)^C$. Then $X\ge1$ and $|N|\le X$ by \ref{it:pc-n1}. Since $M+b+1\ge2$, $(M+b+1)^{C+2}\ge4X\ge X+2\ge|N|+2$. Hence
\[
    |\mathcal U|\le(M+b+1)^{(C+2)Q_{\mathrm d}}\le(M+b+1)^{Q_0},
\]
because $(C+2)Q_{\mathrm d}\le Q_0$ and $M+b+1\ge1$.

\ref{it:ct-g3}: Let $p\in\mathcal U$. By \ref{it:dv-d2}, $p\ne0$ and $|p|\le Q_{\mathrm d}\le Q_0$. Choose a multiset $H$ containing $p$ as in the definition of $\mathcal U$. By Step 1, $\mathrm{bd}[H]$ is a disc, hence linked, so its vertex $\mathrm{bd}(p)$ is nonempty.

\ref{it:ct-g4} was shown in Step 2.

\ref{it:ct-g5}: Let $v$ be a vertex of $p\in\mathcal U$. Then $v\ne()$ because $p$ is linked (\ref{it:dv-d2}). Also $(\mathrm{pr}_1)_*v\in N$, so $|v|=|(\mathrm{pr}_1)_*v|\le3$ by \ref{it:pc-n2}. If $(l,0)$ with $l\in\mathbb N$ were an entry of $v$, then $(l,0)=(\mathrm{pr}_1)_*(l,0)$ would be an entry of $(\mathrm{pr}_1)_*v\in N$, contrary to \ref{it:pc-n2}.

\ref{it:ct-g6}: Let $H$ be a multiset of elements of $\mathcal U$ such that $o(\mathrm{range}(b))+\mathrm{bd}[H]$ is paired. By \eqref{eq:ct-join}, $o(\mathrm{range}(b))+\Sigma H$ is paired. Put $G=(\mathrm{pr}_1)_*(\Sigma H)$. By Step 1, $\mathrm{Disc}(\mathrm{range}(b),G)$, all vertices of $G$ lie in $N$, $|\Sigma H|\le CM$, $\mathrm{Disc}(\mathrm{range}(b),\Sigma H)$ and $\mathrm{Disc}(\mathrm{range}(b),\mathrm{bd}[H])$.

Apply \ref{it:dv-d3} with $\lambda=\mathrm{range}(b)$ to $G$, and let $H_0$ be the resulting multiset. The multiset $H$ satisfies condition (i) of \ref{it:dv-d3}: its elements lie in $\mathcal P_{\mathrm d}$, $(\Sigma H)^{\mathrm{id}\sqcup\mathrm{pr}_1}=G$, and $o(\mathrm{range}(b))+\Sigma H$ is paired. Hence $H=H_0$, and
\[
g\sum_{p\in H}|\mathrm{bd}(p)|=g\sum_{p\in H}|\mathrm{loose}(p)|\le|G|+g\,|\mathrm{range}(b)|=|\Sigma H|+gb.
\]
Finally, every $p\in H$ has $|p|\ge1$, so $|H|\le|\Sigma H|\le CM\le Q_0M$.

\ref{it:ct-g7}: Let $H$ be a multiset of elements of $\mathcal U$ and $\lambda$ a list in which $0$ occurs exactly once, such that $o(\lambda)+\mathrm{bd}[H]$ is paired. By \eqref{eq:ct-join} and \ref{it:ct-r3}, $o(\lambda)+(\mathrm{pr}_1)_*(\Sigma H)$ is paired. Its vertices other than $o(\lambda)$ lie in $N$ by (1a). By \ref{it:pc-n4}, $\lambda$ is a permutation of $\mathrm{range}(b)$.

\ref{it:ct-g8}: Let $G$ be a net over $\mathbb N\sqcup\mathbb N$ with $\mathrm{Disc}(\mathrm{range}(b),G)$, $|G|\le M$ and all vertices of length at most $3$. By \ref{it:pc-n5} with $E=\mathbb N$, there is $f:\mathbb N\to\Lambda_1$ with $f_*v\in N$ for all vertices $v$ of $G$, and every $f'$ with this property satisfies $f'_*v=f_*v$ for all vertices $v$ of $G$.

In particular $\Lambda_1\ne\emptyset$. Put $G_1=f_*G$. Then $o(\mathrm{range}(b))+G_1$ is paired (by \ref{it:ct-r3}) and all its vertices other than the outer one lie in $N$. So $\mathrm{Disc}(\mathrm{range}(b),G_1)$ by \ref{it:pc-n3}, and in particular $\partial(f_*G)$ is multiplicity-free. Lemma~\ref{lem:ct-paired}(c), with $u=f$, $X=\mathbb N$ and $g=\mathrm{id}$, gives $\sigma:\Lambda_1\to\mathbb N$ with $\sigma_*(f_*v)=v$ for every vertex $v$ of $G$.

Apply \ref{it:dv-d3} with $\lambda=\mathrm{range}(b)$ to $G_1$, and let $H$ be the resulting $H_0$. By the implication (ii)$\Rightarrow$(i), the elements of $H$ lie in $\mathcal P_{\mathrm d}$, $(\mathrm{pr}_1)_*(\Sigma H)=G_1$, and $o(\mathrm{range}(b))+\Sigma H$ is paired. So every element of $H$ lies in $\mathcal U$ (take $H$ itself in the definition of $\mathcal U$).

Put $u=\sigma\circ\mathrm{pr}_1:\Lambda\to\mathbb N$. Then $o(\mathrm{range}(b))+\mathrm{bd}[H]$ is paired by \eqref{eq:ct-join}, and
\[
u_*(\Sigma H)=\sigma_*\bigl((\mathrm{pr}_1)_*(\Sigma H)\bigr)=\sigma_*(f_*G)=G.
\]
\emph{Uniqueness.} Let $H'$ be a multiset of elements of $\mathcal U$ and $u':\Lambda\to\mathbb N$ such that $o(\mathrm{range}(b))+\mathrm{bd}[H']$ is paired and $u'_*(\Sigma H')=G$. By \eqref{eq:ct-join}, $o(\mathrm{range}(b))+\Sigma H'$ is paired, and the elements of $H'$ lie in $\mathcal P_{\mathrm d}$. Moreover, $\partial(u'_*(\Sigma H'))=\partial G$ is multiplicity-free. Lemma~\ref{lem:ct-paired}(c), with $u=u'$, $X=\Lambda_1$ and $g=\mathrm{pr}_1$, gives $f':\mathbb N\to\Lambda_1$ with $f'_*(u'_*v)=(\mathrm{pr}_1)_*v$ for every vertex $v$ of $\Sigma H'$.

Every vertex of $G$ has the form $u'_*v$ with $v$ a vertex of $\Sigma H'$, and then $f'_*(u'_*v)=(\mathrm{pr}_1)_*v\in N$ by (1a). By the uniqueness in \ref{it:pc-n5}, $f'_*w=f_*w$ for all vertices $w$ of $G$. Therefore
\begin{equation}\label{eq:ct-key}
(\mathrm{pr}_1)_*v=f_*(u'_*v)\qquad\text{for every vertex $v$ of }\Sigma H'.
\end{equation}
Hence $(\mathrm{pr}_1)_*(\Sigma H')=f_*(u'_*(\Sigma H'))=f_*G=G_1$, so $H'$ satisfies condition (i) of \ref{it:dv-d3} for $G_1$, and $H'=H_0=H$. Finally, for a vertex $v$ of $\Sigma H=\Sigma H'$, \eqref{eq:ct-key} gives
\[
    u_*v=\sigma_*((\mathrm{pr}_1)_*v)=\sigma_*(f_*(u'_*v))=u'_*v,
\]
because $u'_*v$ is a vertex of $G$.
\end{proof}

\subsubsection{Lifts and counting}

\begin{lemma}\label{lem:ct-graph}
\begin{enumerate}[label=(\alph*)]
\item If $D$ is a multiplicity-free multiset on a set $\alpha$, then there are $n\in\mathbb N$ and an injective map $e:[n]\to\alpha$ with $D=\{e(i)\}_{i\in[n]}$.
\item Let $I$ be a finite set, $e:I\to\alpha$ injective, $\beta$ a set and $\mathfrak P$ a property of multisets on $\alpha\times\beta$. For $z:I\to\beta$ put $\Gamma_z=\{(e(i),z(i))\}_{i\in I}$. Then $z\mapsto\Gamma_z$ is a bijection from $\{z:I\to\beta:\mathfrak P(\Gamma_z)\}$ onto $\{K:\mathrm{pr}_1(K)=\{e(i)\}_{i\in I}\text{ and }\mathfrak P(K)\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) List the elements of $D$ in some order. (b) $\mathrm{pr}_1(\Gamma_z)=\{e(i)\}_{i\in I}$. \emph{Injectivity:} if $\Gamma_z=\Gamma_{z'}$ and $i\in I$, then $(e(i),z'(i))\in\Gamma_z$, so $(e(i),z'(i))=(e(j),z(j))$ for some $j$. Then $j=i$ by injectivity of $e$, and $z'(i)=z(i)$. \emph{Surjectivity:} let $K$ have $\mathrm{pr}_1(K)=\{e(i)\}_{i\in I}$ and $\mathfrak P(K)$.

For each $i$ choose $z(i)$ with $(e(i),z(i))\in K$. The multiset $\Gamma_z$ is multiplicity-free (its first coordinates are pairwise distinct) and each of its elements lies in $K$, so $\Gamma_z\le K$. As $|K|=|\mathrm{pr}_1(K)|=|I|=|\Gamma_z|$, we get $\Gamma_z=K$, and so $\mathfrak P(\Gamma_z)$.
\end{proof}

\begin{definition}\label{def:ct-lifts}
For a multiset $D$ on a set $\alpha$ and a map $F$ from $\alpha$ to subsets of a set $\beta$, let $\mathrm{Lift}(D,F)$ be the set of multisets $K$ on $\alpha\times\beta$ with $\mathrm{pr}_1(K)=D$ and $z\in F(a)$ for every $(a,z)\in K$.
\end{definition}

\begin{lemma}\label{lem:ct-lifts}
If $D$ is multiplicity-free and every $F(a)$ is finite, then $\mathrm{Lift}(D,F)$ is finite and $\#\mathrm{Lift}(D,F)=\prod_{a\in D}\#F(a)$.
\end{lemma}
\begin{proof}
Write $D=\{e(i)\}_{i\in[n]}$ by Lemma~\ref{lem:ct-graph}(a). Lemma~\ref{lem:ct-graph}(b), with $\mathfrak P(K)$ the condition ``$z\in F(a)$ for all $(a,z)\in K$'', gives a bijection from $\{z:[n]\to\beta: z(i)\in F(e(i))\text{ for all }i\}=\prod_{i}F(e(i))$ onto $\mathrm{Lift}(D,F)$. The product is finite with $\prod_i\#F(e(i))=\prod_{a\in D}\#F(a)$ elements.
\end{proof}

\begin{lemma}\label{lem:ct-patchcount}
Let $W$ be a set, $T$ a finite set and $n,m,Q\in\mathbb N$. Let $e_0,\ldots,e_{n-1}$ and $B=(B_1,\ldots,B_\ell)$ be lists of ports over $W$, and put $N_e=\{e_i\}_{i<n}$. For $i<n$, $t\in T$ and $y:W\to\mathbb N$ let $\mathrm{Val}_i(t,y)$ be a property. Assume:
\begin{itemize}
\item the multiset of entries of $B$ is $\mathrm{loose}(N_e)$, and $\partial N_e$ is multiplicity-free;
\item $|e_i|\le3$ for all $i$;
\item whenever $\mathrm{Val}_i(t,y)$ holds, then for every $y':W\to\mathbb N$, $\mathrm{Val}_i(t,y')$ holds if and only if $y'(\mathrm{lb}(d))=y(\mathrm{lb}(d))$ for every entry $d$ of $e_i$;
\item $|T|\le m$ and $4n\le Q$.
\end{itemize}
Then the function
\[
\begin{aligned}F(ys)=\#\bigl\{z:[n]\to T\ :\ {}&\exists\,y:W\to\mathbb N\text{ with }ys=(y(\mathrm{lb}(B_1)),\ldots,y(\mathrm{lb}(B_\ell)))\\&\text{and }\mathrm{Val}_i(z(i),y)\text{ for all }i<n\bigr\}\end{aligned}
\]
is a patch of type $(m,Q,\ell)$.
\end{lemma}
\begin{proof}
Since $|T|\le m$ there is an injective map $c:T\to[m]$. Let $X=[\ell]\sqcup[n]$, and write $j$ for elements of $[\ell]$ and $i$ for elements of $[n]$. For $\rho\in X$ let $\mathrm{pts}(\rho)$ be the list $(B_{j+1}^\vee)$ if $\rho=j\in[\ell]$, and $e_i$ if $\rho=i\in[n]$. $B$ has no repeated entry, its entries forming a submultiset of the multiplicity-free $\partial N_e$; and $B_j^\vee\notin\partial N_e$, as $B_j$ is loose.

\emph{(Own.) Every port is an entry of $\mathrm{pts}(\rho)$ for at most one $\rho$.} If $B_{j+1}^\vee=B_{j'+1}^\vee$, then $B_{j+1}=B_{j'+1}$ and $j=j'$. A port $B_{j+1}^\vee$ is not an entry of any $e_i$, since $B_{j+1}^\vee\notin\partial N_e$. For $i,i'\in[n]$ use Lemma~\ref{lem:ct-nets}(a).

For $\rho\in X$, $a\in\mathbb N$ and $y:W\to\mathbb N$ let $V(\rho,a,y)$ mean $y(\mathrm{lb}(B_{j+1}))=a$ if $\rho=j$, and ``there is $t\in T$ with $c(t)=a$ and $\mathrm{Val}_i(t,y)$'' if $\rho=i$.

\emph{(Det.) If $V(\rho,a,y)$, then for every $y'$: $V(\rho,a,y')$ holds if and only if $y'$ and $y$ agree on the symbols of the entries of $\mathrm{pts}(\rho)$.} For $\rho=j$ this holds because $\mathrm{lb}(B_{j+1}^\vee)=\mathrm{lb}(B_{j+1})$. For $\rho=i$, let $t$ satisfy $c(t)=a$ and $\mathrm{Val}_i(t,y)$. Since $c$ is injective, $V(i,a,y')\iff\mathrm{Val}_i(t,y')$, and the hypothesis on $\mathrm{Val}_i$ applies.

Define
\[
\mathrm{nb}(\rho)=\{\rho\}\cup\{\rho'\in X:\ \text{some entry $\delta$ of $\mathrm{pts}(\rho)$ has $\delta^\vee$ an entry of $\mathrm{pts}(\rho')$}\},
\]
and let $\mathrm{ok}_{\rho,\rho'}$ be the set of $(a,a')\in\mathbb N^2$ such that $V(\rho,a,y)$ and $V(\rho',a',y)$ for some $y$. We verify Definition~\ref{def:patchR} with $q=n$.

(1) $\ell+n\le Q$: $\ell=|\mathrm{loose}(N_e)|\le|\partial N_e|=\sum_i|e_i|\le3n$, so $\ell+n\le4n\le Q$.

(2) $|\mathrm{nb}(\rho)|\le1+|\mathrm{pts}(\rho)|\le4$: by (Own) applied to $\delta^\vee$, each entry $\delta$ of $\mathrm{pts}(\rho)$ contributes at most one $\rho'$, and $|\mathrm{pts}(\rho)|\le3$.

(3) Symmetry: if $\rho'\in\mathrm{nb}(\rho)\setminus\{\rho\}$, then $\delta\in\mathrm{pts}(\rho)$ and $\delta^\vee\in\mathrm{pts}(\rho')$ for some $\delta$; as $(\delta^\vee)^\vee=\delta$, $\rho\in\mathrm{nb}(\rho')$.

(4) Let $ys$ be below $(m,\ell)$, write $\mathrm{as}=\mathrm{as}_{ys,z'}$ for $z':[n]\to[m]$, and denote by $Z$ the set of maps $z:[n]\to T$ counted by $F(ys)$. Put
\[
 Z'=\{z':[n]\to[m]:(\mathrm{as}(\rho),\mathrm{as}(\rho'))\in\mathrm{ok}_{\rho,\rho'}\text{ for all }\rho\text{ and }\rho'\in\mathrm{nb}(\rho)\}.
\]
We show that $z\mapsto c\circ z$ is a bijection $Z\to Z'$.

\emph{Well defined.} Let $z\in Z$ with associated map $y$, and put $z'=c\circ z$. For $j\in[\ell]$, $\mathrm{as}(j)$ is the $(j+1)$-st entry of $ys$, which is $y(\mathrm{lb}(B_{j+1}))$; so $V(j,\mathrm{as}(j),y)$. For $i\in[n]$, $\mathrm{as}(i)=c(z(i))$, and $V(i,\mathrm{as}(i),y)$ holds with $t=z(i)$. So the single map $y$ satisfies all constraints, and $z'\in Z'$.

\emph{Injective,} since $c$ is injective.

\emph{Surjective.} Let $z'\in Z'$. As $\rho\in\mathrm{nb}(\rho)$, for every $\rho$ there is $y_\rho$ with $V(\rho,\mathrm{as}(\rho),y_\rho)$. Let $w\in W$ be the symbol of an entry $(w,\epsilon)$ of $\mathrm{pts}(\rho)$ and of an entry $(w,\epsilon')$ of $\mathrm{pts}(\rho')$. We claim $y_\rho(w)=y_{\rho'}(w)$. If $\epsilon=\epsilon'$, then $\rho=\rho'$ by (Own).

Otherwise $(w,\epsilon')=(w,\epsilon)^\vee$, so $\rho'\in\mathrm{nb}(\rho)$, and there is $y'$ with $V(\rho,\mathrm{as}(\rho),y')$ and $V(\rho',\mathrm{as}(\rho'),y')$. By (Det), $y'(w)=y_\rho(w)$ and $y'(w)=y_{\rho'}(w)$. Hence there is $Y:W\to\mathbb N$ with $Y(w)=y_\rho(w)$ whenever $w$ occurs as a symbol in $\mathrm{pts}(\rho)$ (put $Y(w)=0$ on all other symbols).

By (Det), $V(\rho,\mathrm{as}(\rho),Y)$ for every $\rho$. For $i\in[n]$ this gives $t_i\in T$ with $c(t_i)=z'(i)$ and $\mathrm{Val}_i(t_i,Y)$. For $j\in[\ell]$ it gives $Y(\mathrm{lb}(B_{j+1}))=\mathrm{as}(j)$, the $(j+1)$-st entry of $ys$. Since $|ys|=\ell$, $ys=(Y(\mathrm{lb}(B_1)),\ldots,Y(\mathrm{lb}(B_\ell)))$. So $z=(t_i)_i\in Z$ with associated map $Y$, and $c\circ z=z'$.

Hence $F(ys)=\#Z=\#Z'$ for every $ys$ below $(m,\ell)$, which is the required formula.
\end{proof}

\subsubsection{Shapes, the box $S_Z$ and fillings}
\emph{Throughout the rest of this subsection, $b,M,g,Q\in\mathbb N$ are fixed, and $(\Lambda,\mathcal P,\mathrm{bd})$ is a plane gluing family with parameters $(b,M,g,Q)$.}

\begin{definition}\label{def:ct-word}
Let $\Lambda'$ be a set and $y:\mathbb N\sqcup\Lambda'\to\mathbb N$. Define
\[
\mathrm{wd}_y:\mathbb N\sqcup\Lambda'\to(\mathbb N\times\mathbb N)\sqcup\mathbb N,\qquad \mathrm{wd}_y(l)=(l,y(l))\ (l\in\mathbb N),\quad \mathrm{wd}_y(e)=y(e)\ (e\in\Lambda'),
\]
\[
\mathrm{tg}_y:\mathbb N\sqcup\Lambda'\to(\mathbb N\times\mathbb N)\sqcup(\Lambda'\times\mathbb N),\qquad \mathrm{tg}_y(l)=(l,y(l)),\quad \mathrm{tg}_y(e)=(e,y(e)).
\]
For $x:\mathbb N\to\{0,1\}$ and $u:\Lambda'\to\mathbb N$, let $y_{x,u}:\mathbb N\sqcup\Lambda'\to\mathbb N$ be $x$ on $\mathbb N$ and $u$ on $\Lambda'$, and let $\xi_x:\mathbb N\to\mathbb N\times\mathbb N$, $\xi_x(l)=(l,x(l))$; thus $\xi_x(\mathrm{range}(b))=\mathrm{lw}_b(x)$. Finally, $\mathrm{st}=(\mathrm{pr}_1\sqcup\mathrm{id})_*$ maps lists of ports over $(\mathbb N\times\mathbb N)\sqcup\mathbb N$ to lists of ports over $\mathbb N\sqcup\mathbb N$.
\end{definition}

\begin{lemma}\label{lem:ct-word}
In the situation of Definition~\ref{def:ct-word}:
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{wd}_y(w)=\mathrm{wd}_{y'}(w)$ if and only if $y(w)=y'(w)$. If $\mathrm{tg}_y(w)=\mathrm{tg}_{y'}(w')$, then $w=w'$ and $y(w)=y'(w')$.
\item $\mathrm{wd}_{y_{x,u}}=\xi_x\sqcup u$ and $\mathrm{tg}_{y_{x,u}}=\xi_x\sqcup(e\mapsto(e,u(e)))$.
\item For every list $v$ of ports over $\mathbb N\sqcup\Lambda'$: $\mathrm{st}((\mathrm{wd}_{y_{x,u}})_*v)=u_*v$ and $(\mathrm{wd}_{y_{x,\mathrm{id}}})_*(u_*v)=(\mathrm{wd}_{y_{x,u}})_*v$. Here $y_{x,\mathrm{id}}:\mathbb N\sqcup\mathbb N\to\mathbb N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\mathrm{wd}_y$ maps $\mathbb N$ into the first summand and $\Lambda'$ into the second, and the second coordinate (resp.\ the value) is $y(w)$. The same holds for $\mathrm{tg}_y$, and the first coordinate of $\mathrm{tg}_y(w)$ is $w$. (b) is the definition. (c) By \ref{it:ct-r1} it suffices to compare symbols. For $l\in\mathbb N$: $l\mapsto(l,x(l))\mapsto l$, and $l\mapsto l\mapsto(l,x(l))$. For $e\in\Lambda'$: $e\mapsto u(e)\mapsto u(e)$ in both cases.
\end{proof}

\begin{lemma}\label{lem:ct-expand}
Let $S$ be a box over $\mathbb N$ and $m\in\mathbb N$.
\begin{enumerate}[label=(\alph*)]
\item Tiles $d,d'$ of $S^{(m)}$ are equal if and only if $\bar d=\bar d'$ and $\mathrm{idx}(d)=\mathrm{idx}(d')$.
\item For $s\in T_S$ and $ys$ below $(m,|\pi_S(s)|)$ there is a tile $d$ of $S^{(m)}$ with $\bar d=s$ and $\mathrm{idx}(d)=ys$.
\item Let $d$ be a tile of $S^{(m)}$ and $y:\mathbb N\sqcup E_S\to\mathbb N$ with $\mathrm{idx}(d)=(y(\mathrm{lb}(d_1)),\ldots,y(\mathrm{lb}(d_k)))$, where $\pi_S(\bar d)=(d_1,\ldots,d_k)$. Then $\pi_{S^{(m)}}(d)=(\mathrm{tg}_y)_*\pi_S(\bar d)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a), (b): The tiles are the pairs $(s,u)$ with $u\in[m]^{|\pi_S(s)|}$. (c) The $i$-th entry of $\pi_{S^{(m)}}(d)$ is $\alpha(d_i,y(\mathrm{lb}(d_i)))=(\mathrm{tg}_y)_*d_i$, in the notation of Definition~\ref{def:r-expand}.
\end{proof}

\begin{lemma}\label{lem:ct-pieces}
\begin{enumerate}[label=(\alph*)]
\item For every net $p$ and port $d$: $d$ is an entry of $\mathrm{bd}(p)$ if and only if $d\in\partial p$ and $d^\vee\notin\partial p$.
\item For $p\in\mathcal P$: no port $(l,0)$ with $l\in\mathbb N$ lies in $\partial p$, and $p$ is multiplicity-free.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is \ref{it:ct-g1}. (b) The first claim is \ref{it:ct-g5}. The second follows from Lemma~\ref{lem:ct-nets}(b) by \ref{it:ct-g4} and \ref{it:ct-g5}.
\end{proof}

\begin{definition}\label{def:ct-shapes}
Let $Z\subseteq\mathcal C$ be finite. A \emph{shape} (for $Z$) is a multiset $s$ of pairs $(v,c)$, where $v$ is a list of ports over $\mathbb N\sqcup\Lambda$ and $c\in\mathcal C$, such that the net $s^\flat=\mathrm{pr}_1(s)$ lies in $\mathcal P$ and every $c$ with $(v,c)\in s$ lies in $Z$. Let $\mathrm{Sh}(Z)$ be the set of shapes, and put $\varpi(s)=\mathrm{pr}_2(s)$, a multiset of counters.

The box $S_Z$ over $\mathbb N$ has edge symbols $\Lambda$, tiles $\mathrm{Sh}(Z)$, and ports $\pi_{S_Z}(s)=\mathrm{bd}(s^\flat)$. This is a box: $\mathrm{Sh}(Z)$ is finite by Lemma~\ref{lem:ct-shapes}(a) below, and no entry of $\mathrm{bd}(s^\flat)$ has the form $(l,0)$, by Lemma~\ref{lem:ct-pieces}.
\end{definition}

\begin{lemma}\label{lem:ct-shapes}
Let $Z\subseteq\mathcal C$ be finite.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Sh}(Z)$ is finite, and $|\mathrm{Sh}(Z)|\le(M+b+1)^Q(|Z|+1)^Q$.
\item Every shape $s$ is multiplicity-free, and $|\varpi(s)|=|s|=|s^\flat|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By definition,
\[
    \mathrm{Sh}(Z)=\bigcup_{p\in\mathcal P}\mathrm{Lift}(p,F_Z),
\]
where $F_Z(v)=Z$ for every list $v$. Every $p\in\mathcal P$ is multiplicity-free (Lemma~\ref{lem:ct-pieces}(b)), so Lemma~\ref{lem:ct-lifts} and $|p|\le Q$ (\ref{it:ct-g3}) give $\#\mathrm{Lift}(p,F_Z)=|Z|^{|p|}\le(|Z|+1)^Q$. Hence $|\mathrm{Sh}(Z)|\le|\mathcal P|(|Z|+1)^Q\le(M+b+1)^Q(|Z|+1)^Q$ by \ref{it:ct-g2}. (b) A repeated element of $s$ would give one of $s^\flat\in\mathcal P$; and $|\mathrm{pr}_1(s)|=|s|=|\mathrm{pr}_2(s)|$.
\end{proof}

\begin{definition}\label{def:ct-fills}
Let $T$ be a finite set, $\pi$ a map from $T$ to lists of ports over $(\mathbb N\times\mathbb N)\sqcup\mathbb N$, and $\kappa:T\to\mathcal C$. For a multiset $s$ of pairs $(v,c)$ as in Definition~\ref{def:ct-shapes} and a list $ys$ of natural numbers, let $\mathrm{Fill}(s,ys)=\mathrm{Fill}_{\pi,\kappa}(s,ys)$ be the set of multisets $q$ of triples $(v,c,t)$ with $t\in T$ such that $\{(v,c)\}_{(v,c,t)\in q}=s$ and there is $y:\mathbb N\sqcup\Lambda\to\mathbb N$ with
\[
ys=\bigl(y(\mathrm{lb}(\delta))\bigr)_{\delta\in\mathrm{bd}(s^\flat)}\quad\text{(in the order of the list $\mathrm{bd}(s^\flat)$)},
\]
and $\kappa(t)=c$, $\pi(t)=(\mathrm{wd}_y)_*v$ for every $(v,c,t)\in q$.
\end{definition}

\begin{lemma}\label{lem:ct-fills}
In the situation of Definition~\ref{def:ct-fills}, let $Z\subseteq\mathcal C$ be finite and $s\in\mathrm{Sh}(Z)$.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Fill}(s,ys)$ is finite for every $ys$.
\item If $|T|\le m$, then $ys\mapsto\#\mathrm{Fill}(s,ys)$ is a patch of type $(m,4Q,|\mathrm{bd}(s^\flat)|)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Regard a triple $(v,c,t)$ as the pair $((v,c),t)$. (a) $\mathrm{Fill}(s,ys)\subseteq\mathrm{Lift}(s,F_T)$ with $F_T\equiv T$, which is finite by Lemma~\ref{lem:ct-lifts}, as $s$ is multiplicity-free (Lemma~\ref{lem:ct-shapes}(b)) and $T$ is finite.

(b) Put $p=s^\flat\in\mathcal P$. By Lemma~\ref{lem:ct-graph}(a) write $s=\{(v_i,c_i)\}_{i\in[n]}$ with $i\mapsto(v_i,c_i)$ injective. Then $n=|s|=|p|\le Q$ and $p=\{v_i\}_{i<n}$. Apply Lemma~\ref{lem:ct-patchcount} with $W=\mathbb N\sqcup\Lambda$, $e_i=v_i$, $B=\mathrm{bd}(p)$, $Q$ replaced by $4Q$, and
\[
\mathrm{Val}_i(t,y):\quad\kappa(t)=c_i\ \text{ and }\ \pi(t)=(\mathrm{wd}_y)_*v_i.
\]
Hypotheses: the entries of $B$ form $\mathrm{loose}(p)=\mathrm{loose}(N_e)$ by \ref{it:ct-g1}, $\partial p$ is multiplicity-free by \ref{it:ct-g4}, $|v_i|\le3$ by \ref{it:ct-g5}, and, if $\mathrm{Val}_i(t,y)$, then by \ref{it:ct-r1} and Lemma~\ref{lem:ct-word}(a)
\[
\mathrm{Val}_i(t,y')\ \Leftrightarrow\ (\mathrm{wd}_{y'})_*v_i=(\mathrm{wd}_y)_*v_i\ \Leftrightarrow\ y'=y\text{ on the symbols of the entries of }v_i.
\]
As $|T|\le m$ and $4n\le4Q$, the function $F$ of Lemma~\ref{lem:ct-patchcount} is a patch of type $(m,4Q,|\mathrm{bd}(p)|)$.

It remains to show $F(ys)=\#\mathrm{Fill}(s,ys)$ for every $ys$. Let $\mathfrak P(q)$ denote the statement
\[
    \exists y:\ ys=(y(\mathrm{lb}(\delta)))_{\delta\in\mathrm{bd}(p)}\ \wedge\ \forall(v,c,t)\in q:\ \kappa(t)=c,\ \pi(t)=(\mathrm{wd}_y)_*v .
\]
Then
\[
    \mathrm{Fill}(s,ys)=\{q:\{(v,c)\}_{(v,c,t)\in q}=s,\ \mathfrak P(q)\}.
\]
For $z:[n]\to T$,
\[
\mathfrak P(\{(v_i,c_i,z(i))\}_i)\ \Leftrightarrow\ \exists y:\ ys=(y(\mathrm{lb}(\delta)))_\delta\ \wedge\ \forall i\ \mathrm{Val}_i(z(i),y).
\]
So Lemma~\ref{lem:ct-graph}(b) gives a bijection between the set counted by $F(ys)$ and $\mathrm{Fill}(s,ys)$.
\end{proof}

\subsubsection{Filled tiles and the tiling bijection}
\emph{In addition, fix a finite set $Z\subseteq\mathcal C$, $m\in\mathbb N$, a finite set $T$, a map $\pi$ from $T$ to lists of ports over $(\mathbb N\times\mathbb N)\sqcup\mathbb N$, and $\kappa:T\to\mathcal C$. Write $S=S_Z$, so that $S^{(m)}$ is a box over $\mathbb N\times\mathbb N$ with edge symbols $\Lambda\times\mathbb N$. An \emph{edge symbol} of a port over $(\mathbb N\times\mathbb N)\sqcup\mathbb N$ is a symbol in the second summand $\mathbb N$.}

\begin{definition}\label{def:ct-filled}
A \emph{filled tile} is a pair $a=(d,q)$ where $d$ is a tile of $S^{(m)}$ and $q$ is a multiset of triples $(v,c,t)$, with $v$ a list of ports over $\mathbb N\sqcup\Lambda$, $c\in\mathcal C$ and $t\in T$. Its \emph{piece} is $\mathrm{pc}(a)=\bar d^\flat\in\mathcal P$. For a multiset $K$ of filled tiles put $\mathrm{pc}[K]=\{\mathrm{pc}(a)\}_{a\in K}$ and
\[
\mathrm{tiles}(K)=\sum_{(d,q)\in K}\{t\}_{(v,c,t)\in q},
\]
a multiset on $T$. Let $y:\mathbb N\sqcup\Lambda\to\mathbb N$. The filled tile $a=(d,q)$ is \emph{$y$-local} if
\begin{enumerate}[label=(L\arabic*)]
\item\label{it:ct-l1} $\{(v,c)\}_{(v,c,t)\in q}=\bar d$;
\item\label{it:ct-l2} $\mathrm{idx}(d)=(y(\mathrm{lb}(\delta)))_{\delta\in\mathrm{bd}(\mathrm{pc}(a))}$;
\item\label{it:ct-l3} $\kappa(t)=c$ and $\pi(t)=(\mathrm{wd}_y)_*v$ for every $(v,c,t)\in q$.
\end{enumerate}
A multiset $K$ of filled tiles \emph{lies over $y$} if $o(\mathrm{range}(b))+\mathrm{bd}[\mathrm{pc}[K]]$ is paired and every $a\in K$ is $y$-local.
\end{definition}

If $a=(d,q)$ is $y$-local, then $q\in\mathrm{Fill}(\bar d,\mathrm{idx}(d))$, realized by $y$.

\begin{lemma}\label{lem:ct-over}
Let $K$ lie over $y$.
\begin{enumerate}[label=(\alph*)]
\item For $a=(d,q)\in K$, $\mathrm{pc}(a)=\{v\}_{(v,c,t)\in q}$. Moreover $\pi[\mathrm{tiles}(K)]=(\mathrm{wd}_y)_*(\Sigma\,\mathrm{pc}[K])$.
\item If $y=y_{x,u}$ with $x:\mathbb N\to\{0,1\}$ and $u:\Lambda\to\mathbb N$, then $o(\mathrm{lw}_b(x))+\pi[\mathrm{tiles}(K)]$ is paired, and $\{d\}_{(d,q)\in K}\in\mathcal D_{S^{(m)}}(\mathrm{lw}_b(x))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \ref{it:ct-l1},
\[
    \mathrm{pc}(a)=\mathrm{pr}_1(\bar d)=\{v\}_{(v,c,t)\in q}.
\]
Hence
\[
\Sigma\,\mathrm{pc}[K]=\sum_{(d,q)\in K}\{v\}_{(v,c,t)\in q},\qquad\mathrm{tiles}(K)=\sum_{(d,q)\in K}\{t\}_{(v,c,t)\in q},
\]
and $\pi(t)=(\mathrm{wd}_y)_*v$ for each such triple by \ref{it:ct-l3}.

(b) By \ref{it:ct-g1}, \ref{it:ct-g4} and Lemma~\ref{lem:ct-nets}(d), $o(\mathrm{range}(b))+\Sigma\,\mathrm{pc}[K]$ is paired. By (a), Lemma~\ref{lem:ct-word}(b) and \ref{it:ct-r3},
\[
o(\xi_x(\mathrm{range}(b)))+(\xi_x\sqcup u)_*(\Sigma\,\mathrm{pc}[K])=o(\mathrm{lw}_b(x))+\pi[\mathrm{tiles}(K)]
\]
is paired. Next, \ref{it:ct-r3} applied to $o(\mathrm{range}(b))+\mathrm{bd}[\mathrm{pc}[K]]$ with $\xi_x\sqcup(e\mapsto(e,u(e)))=\mathrm{tg}_y$ shows that $o(\mathrm{lw}_b(x))+(\mathrm{tg}_y)_*\mathrm{bd}[\mathrm{pc}[K]]$ is paired.

By \ref{it:ct-l2} and Lemma~\ref{lem:ct-expand}(c),
\[
\pi_{S^{(m)}}(d)=(\mathrm{tg}_y)_*\pi_S(\bar d)=(\mathrm{tg}_y)_*\mathrm{bd}(\mathrm{pc}(a))\qquad(a=(d,q)\in K),
\]
which gives the second claim.
\end{proof}

\begin{lemma}\label{lem:ct-strip}
Let $x:\mathbb N\to\{0,1\}$ and let $G$ be a net over $(\mathbb N\times\mathbb N)\sqcup\mathbb N$ with $\mathrm{Disc}(\mathrm{lw}_b(x),G)$. Then $\mathrm{Disc}(\mathrm{range}(b),\mathrm{st}[G])$, and $(\mathrm{wd}_{y_{x,\mathrm{id}}})_*(\mathrm{st}(v))=v$ for every vertex $v$ of $G$. Here $\mathrm{st}[G]=\{\mathrm{st}(v)\}_{v\in G}$.
\end{lemma}
\begin{proof}
Write $\sigma=\mathrm{wd}_{y_{x,\mathrm{id}}}$ and $F=\mathrm{pr}_1\sqcup\mathrm{id}$, so that $\mathrm{st}=F_*$. We claim $\sigma(F(\mathrm{lb}(d)))=\mathrm{lb}(d)$ for $d\in\partial G$. If $\mathrm{lb}(d)=e$ lies in the second summand, then $\sigma(F(e))=\sigma(e)=e$. If $\mathrm{lb}(d)=(l,y')$, then $((l,y'),0)\in o(\mathrm{lw}_b(x))+\partial G$ by \ref{it:ct-r4} for $o(\mathrm{lw}_b(x))+G$, and $((l,y'),0)\notin\partial G$ by condition (iii) of $\mathrm{Disc}$; so $(l,y')=(k,x(k))$ for some $k<b$, and
\[
    \sigma(F(l,y'))=\sigma(l)=(l,x(l))=(l,y').
\]
The claim and \ref{it:ct-r1} give the second statement. The first follows from Lemma~\ref{lem:ct-disc}(b) with $\lambda=\mathrm{lw}_b(x)$, $\lambda'=\mathrm{range}(b)$, $F$ and $\sigma$: indeed $F_*o(\mathrm{lw}_b(x))=o(\mathrm{range}(b))$ by \ref{it:ct-r2}, and a port $(l,0)\in\partial(F_*G)$ with $l$ in the first summand $\mathbb N$ would be $F_*((l,y'),0)$ with $((l,y'),0)\in\partial G$, contrary to condition (iii) for $G$.
\end{proof}

\begin{lemma}\label{lem:ct-glue}
Let $x:\mathbb N\to\{0,1\}$ and let $K$ be a multiset of filled tiles with $D:=\{d\}_{(d,q)\in K}\in\mathcal D_{S^{(m)}}(\mathrm{lw}_b(x))$ and $q\in\mathrm{Fill}(\bar d,\mathrm{idx}(d))$ for every $(d,q)\in K$. Then there is $u:\Lambda\to\mathbb N$ such that $K$ lies over $y_{x,u}$.
\end{lemma}
\begin{proof}
(1) For $a=(d,q)\in K$, $\pi_S(\bar d)=\mathrm{bd}(\mathrm{pc}(a))$, so by Lemma~\ref{lem:r-expand}, $o(\mathrm{range}(b))+\mathrm{bd}[\mathrm{pc}[K]]$ is paired. By \ref{it:ct-g6}, $\mathrm{Disc}(\mathrm{range}(b),\Sigma\,\mathrm{pc}[K])$; in particular $\partial(\sum_{a\in K}\mathrm{pc}(a))$ is multiplicity-free.

(2) For every element $a=(d,q)$ of $K$ (one choice per element, regardless of multiplicity) choose $y_a:\mathbb N\sqcup\Lambda\to\mathbb N$ realizing $q\in\mathrm{Fill}(\bar d,\mathrm{idx}(d))$:
\[
    \mathrm{idx}(d)=(y_a(\mathrm{lb}(\delta)))_{\delta\in\mathrm{bd}(\mathrm{pc}(a))},
\]
and $\kappa(t)=c$, $\pi(t)=(\mathrm{wd}_{y_a})_*v$ for $(v,c,t)\in q$.

By Lemma~\ref{lem:ct-expand}(c),
\[
    \pi_{S^{(m)}}(d)=(\mathrm{tg}_{y_a})_*\mathrm{bd}(\mathrm{pc}(a)).
\]
Let $\mathcal G=\pi_{S^{(m)}}[D]$. Then $o(\mathrm{lw}_b(x))+\mathcal G$ is paired, and
\[
    \partial\mathcal G=\sum_{a\in K}(\mathrm{tg}_{y_a})_*\mathrm{bd}(\mathrm{pc}(a)).
\]

(3) \emph{Legs.} Let $a\in K$ and $(l,\epsilon)\in\partial\,\mathrm{pc}(a)$ with $l\in\mathbb N$. We show $y_a(l)=x(l)$. By Lemma~\ref{lem:ct-pieces}(b), $\epsilon=1$ and $(l,0)\notin\partial\,\mathrm{pc}(a)$. So $(l,1)$ is an entry of $\mathrm{bd}(\mathrm{pc}(a))$ by Lemma~\ref{lem:ct-pieces}(a), and $((l,y_a(l)),1)\in\partial\mathcal G$. By \ref{it:ct-r4},
\[
    ((l,y_a(l)),0)\in o(\mathrm{lw}_b(x))+\partial\mathcal G.
\]

If it lay in $\partial\mathcal G$, it would be $(\mathrm{tg}_{y_{a'}})_*\delta$ with $a'\in K$ and $\delta$ an entry of $\mathrm{bd}(\mathrm{pc}(a'))$, and Lemma~\ref{lem:ct-word}(a) would give $\delta=(l,0)\in\partial\,\mathrm{pc}(a')$, contrary to Lemma~\ref{lem:ct-pieces}(b). Hence $(l,y_a(l))=(k,x(k))$ for some $k$, i.e.\ $y_a(l)=x(l)$.

(4) \emph{Edges.} Let $a,a'\in K$ and $e\in\Lambda$ with $(e,\epsilon)\in\partial\,\mathrm{pc}(a)$ and $(e,\epsilon')\in\partial\,\mathrm{pc}(a')$. We show $y_a(e)=y_{a'}(e)$. If $(e,\epsilon')\in\partial\,\mathrm{pc}(a)$, then $a=a'$ by (1) and Lemma~\ref{lem:ct-nets}(a). Otherwise $\epsilon'\ne\epsilon$, so $(e,\epsilon)\in\partial\,\mathrm{pc}(a)$ and $(e,\epsilon')\notin\partial\,\mathrm{pc}(a)$; thus $(e,\epsilon)$ is an entry of $\mathrm{bd}(\mathrm{pc}(a))$ and $((e,y_a(e)),\epsilon)\in\partial\mathcal G$. By Lemma~\ref{lem:ct-paired}(a) for $o(\mathrm{lw}_b(x))+\mathcal G$, $((e,y_a(e)),\epsilon')\in\partial\mathcal G$, i.e.\ it is $(\mathrm{tg}_{y_{a''}})_*\delta$ with $a''\in K$ and $\delta$ an entry of $\mathrm{bd}(\mathrm{pc}(a''))$; Lemma~\ref{lem:ct-word}(a) gives $\delta=(e,\epsilon')$ and $y_{a''}(e)=y_a(e)$. As $(e,\epsilon')$ lies in $\partial\,\mathrm{pc}(a'')$ and in $\partial\,\mathrm{pc}(a')$, Lemma~\ref{lem:ct-nets}(a) gives $a''=a'$, so $y_{a'}(e)=y_a(e)$.

(5) By (4) there is $u:\Lambda\to\mathbb N$ with $u(e)=y_a(e)$ whenever $e$ is the symbol of an element of $\partial\,\mathrm{pc}(a)$ for some $a\in K$; put $u(e)=0$ for all other $e$. With (3), $y:=y_{x,u}$ satisfies $y(\mathrm{lb}(\delta))=y_a(\mathrm{lb}(\delta))$ for all $a\in K$ and $\delta\in\partial\,\mathrm{pc}(a)$.

(6) $K$ lies over $y$: pairedness is (1). Let $a=(d,q)\in K$. \ref{it:ct-l1} is part of $q\in\mathrm{Fill}(\bar d,\mathrm{idx}(d))$; \ref{it:ct-l2} follows from (2) and (5), as the entries of $\mathrm{bd}(\mathrm{pc}(a))$ lie in $\partial\,\mathrm{pc}(a)$. For \ref{it:ct-l3}, let $(v,c,t)\in q$: then $\kappa(t)=c$, $v$ is a vertex of $\mathrm{pc}(a)$ by \ref{it:ct-l1}, so its symbols are symbols of $\partial\,\mathrm{pc}(a)$, and $\pi(t)=(\mathrm{wd}_{y_a})_*v=(\mathrm{wd}_y)_*v$ by (5), \ref{it:ct-r1} and Lemma~\ref{lem:ct-word}(a).
\end{proof}

\begin{lemma}\label{lem:ct-locals}
Assume that $m\ge2$, that every edge symbol of an entry of $\pi(t)$ is $<m$, and that $\kappa(t)\in Z$, for every $t\in T$. Let $x:\mathbb N\to\{0,1\}$, $u:\Lambda\to\mathbb N$, $y=y_{x,u}$, let $H$ be a multiset of elements of $\mathcal P$, and let $R$ be a multiset on $T$ with $(\mathrm{wd}_y)_*(\Sigma H)=\pi[R]$. Then there is a multiset $K$ of $y$-local filled tiles with $\mathrm{pc}[K]=H$ and $\mathrm{tiles}(K)=R$.
\end{lemma}
\begin{proof}
\emph{One piece.} Let $p\in\mathcal P$ and let $R_p$ be a multiset on $T$ with $(\mathrm{wd}_y)_*p=\pi[R_p]$. By \ref{it:ct-r5}, enumerate $p=(v_1,\ldots,v_k)$ and $R_p=(t_1,\ldots,t_k)$ with $(\mathrm{wd}_y)_*v_i=\pi(t_i)$. Put $q=\{(v_i,\kappa(t_i),t_i)\}_{1\le i\le k}$ and $s=\{(v_i,\kappa(t_i))\}_{1\le i\le k}$. Then $s^\flat=p\in\mathcal P$ and all $\kappa(t_i)\in Z$, so $s\in\mathrm{Sh}(Z)$.

The list $ys=(y(\mathrm{lb}(\delta)))_{\delta\in\mathrm{bd}(p)}$ is below $(m,|\mathrm{bd}(p)|)$: for $l\in\mathbb N$, $y(l)=x(l)\le1<m$; for an entry $\delta=(e,\epsilon)$ of $\mathrm{bd}(p)$ with $e\in\Lambda$, $\delta\in\partial p$ is an entry of some $v_i$, so $(\mathrm{wd}_y)_*\delta=(u(e),\epsilon)$ is an entry of $\pi(t_i)$ and $u(e)<m$.

Lemma~\ref{lem:ct-expand}(b) gives a tile $d$ of $S^{(m)}$ with $\bar d=s$ and $\mathrm{idx}(d)=ys$. The filled tile $a=(d,q)$ is $y$-local (\ref{it:ct-l1}--\ref{it:ct-l3} hold by construction), $\mathrm{pc}(a)=s^\flat=p$, and $\{t\}_{(v,c,t)\in q}=R_p$.

\emph{General case.} Induction on $|H|$. If $H=0$, then $\pi[R]=0$, so $R=0$ and $K=0$ works. If $H=\{p\}+H'$, then
\[
    (\mathrm{wd}_y)_*(\Sigma H)=(\mathrm{wd}_y)_*p+(\mathrm{wd}_y)_*(\Sigma H').
\]
By \ref{it:ct-r5}, $R=R_p+R'$ with $(\mathrm{wd}_y)_*p=\pi[R_p]$ and $(\mathrm{wd}_y)_*(\Sigma H')=\pi[R']$. Take $a$ from the first part and $K'$ from the induction hypothesis, and put $K=\{a\}+K'$.
\end{proof}

\begin{lemma}\label{lem:ct-unique}
Let $x:\mathbb N\to\{0,1\}$ and $u,u':\Lambda\to\mathbb N$. Let $K$ lie over $y_{x,u}$ and $K'$ over $y_{x,u'}$. Assume $\mathrm{tiles}(K)=\mathrm{tiles}(K')$, $\partial(\pi[\mathrm{tiles}(K)])$ multiplicity-free, $\mathrm{pc}[K]=\mathrm{pc}[K']$, and $u_*v=u'_*v$ for every vertex $v$ of $\Sigma\,\mathrm{pc}[K]$. Then $K=K'$.
\end{lemma}
\begin{proof}
Put $H=\mathrm{pc}[K]=\mathrm{pc}[K']$. By \ref{it:ct-g6}, $\mathrm{Disc}(\mathrm{range}(b),\mathrm{bd}[H])$, so $\partial(\mathrm{bd}[H])$ is multiplicity-free and the vertices of $\mathrm{bd}[H]$ are nonempty. By Lemma~\ref{lem:ct-nets}(b), $\mathrm{bd}[H]$, hence $H$, hence $K$ is multiplicity-free; and $|K|=|H|=|K'|$. So it suffices to show $a\in K'$ for every $a\in K$.

Let $a=(d,q)\in K$. Since $\mathrm{pc}(a)\in H=\mathrm{pc}[K']$, there is $a'=(d',q')\in K'$ with $\mathrm{pc}(a')=\mathrm{pc}(a)=:p$.

(i) For every vertex $v$ of $p$, hence of $\Sigma H$, Lemma~\ref{lem:ct-word}(c) and $u_*v=u'_*v$ give
\[
    (\mathrm{wd}_{y_{x,u}})_*v=(\mathrm{wd}_{y_{x,\mathrm{id}}})_*(u_*v)=(\mathrm{wd}_{y_{x,\mathrm{id}}})_*(u'_*v)=(\mathrm{wd}_{y_{x,u'}})_*v.
\]

(ii) $q=q'$. By Lemma~\ref{lem:ct-over}(a), $p=\{v\}_{(v,c,t)\in q}=\{v\}_{(v,c,t)\in q'}$. As $p$ is multiplicity-free (Lemma~\ref{lem:ct-pieces}(b)), $q$ is multiplicity-free, and $|q|=|p|=|q'|$. Let $(v,c,t)\in q$. Since $v$ is a vertex of $p$, there is $(v,c',t')\in q'$. By \ref{it:ct-l3} for $a$ and $a'$ and by (i),
\[
    \pi(t)=(\mathrm{wd}_{y_{x,u}})_*v=(\mathrm{wd}_{y_{x,u'}})_*v=\pi(t').
\]

Since $v\ne()$ (\ref{it:ct-g5}), $\pi(t)=\pi(t')$ has an entry; as $t,t'\in\mathrm{tiles}(K)=\mathrm{tiles}(K')$, Lemma~\ref{lem:ct-nets}(a) gives $t=t'$, and $c=\kappa(t)=\kappa(t')=c'$. As $q$ is multiplicity-free, $q\le q'$, and $q=q'$ since $|q|=|q'|$.

(iii) $d=d'$. By \ref{it:ct-l1} and (ii), $\bar d=\{(v,c)\}_{(v,c,t)\in q}=\bar d'$. By \ref{it:ct-l2},
\[
    \mathrm{idx}(d)=(y_{x,u}(\mathrm{lb}(\delta)))_{\delta\in\mathrm{bd}(p)},\qquad\mathrm{idx}(d')=(y_{x,u'}(\mathrm{lb}(\delta)))_{\delta\in\mathrm{bd}(p)}.
\]
Each entry $\delta$ of $\mathrm{bd}(p)$ lies in $\partial p$, hence in a vertex $v$ of $p$, so (i) and \ref{it:ct-r1} give $\mathrm{wd}_{y_{x,u}}(\mathrm{lb}(\delta))=\mathrm{wd}_{y_{x,u'}}(\mathrm{lb}(\delta))$, and Lemma~\ref{lem:ct-word}(a) gives $y_{x,u}(\mathrm{lb}(\delta))=y_{x,u'}(\mathrm{lb}(\delta))$. So $\mathrm{idx}(d)=\mathrm{idx}(d')$, and $d=d'$ by Lemma~\ref{lem:ct-expand}(a).

Thus $a=a'\in K'$.
\end{proof}

\begin{theorem}[the tiling bijection]\label{thm:ct-bij}
Assume that $m\ge2$, and that for every $t\in T$: every edge symbol of an entry of $\pi(t)$ is $<m$, $\kappa(t)\in Z$, and $|\pi(t)|\le3$. Let $x:\mathbb N\to\{0,1\}$, let $\mathcal R_x$ be the set of multisets $R$ on $T$ such that $o(\mathrm{lw}_b(x))+\pi[R]$ is paired, and assume $|R|\le M$ and $\mathrm{Disc}(\mathrm{lw}_b(x),\pi[R])$ for every $R\in\mathcal R_x$. Let $\mathcal K_x$ be the set of multisets $K$ of filled tiles that lie over $y_{x,u}$ for some $u:\Lambda\to\mathbb N$. Then $K\mapsto\mathrm{tiles}(K)$ is a bijection $\mathcal K_x\to\mathcal R_x$.
\end{theorem}
\begin{proof}
For $R\in\mathcal R_x$ put $G_R=\mathrm{st}[\pi[R]]$. By hypothesis and Lemma~\ref{lem:ct-strip}, $\mathrm{Disc}(\mathrm{range}(b),G_R)$. Moreover $|G_R|=|R|\le M$ and every vertex $\mathrm{st}(\pi(t))$ has length $|\pi(t)|\le3$. Let $(H_R,u_R)$ be given by \ref{it:ct-g8} for $G_R$.

\emph{Maps into $\mathcal R_x$:} Lemma~\ref{lem:ct-over}(b).

\emph{Injective.} Let $K$ lie over $y_{x,u}$ and $K'$ over $y_{x,u'}$, with $\mathrm{tiles}(K)=\mathrm{tiles}(K')=:R$. By Lemma~\ref{lem:ct-over}, $R\in\mathcal R_x$ and
\[
    \pi[R]=(\mathrm{wd}_{y_{x,u}})_*(\Sigma\,\mathrm{pc}[K]).
\]
Applying $\mathrm{st}$ and Lemma~\ref{lem:ct-word}(c) gives $G_R=u_*(\Sigma\,\mathrm{pc}[K])$. As $\mathrm{pc}[K]\subseteq\mathcal P$ and $o(\mathrm{range}(b))+\mathrm{bd}[\mathrm{pc}[K]]$ is paired, the uniqueness in \ref{it:ct-g8} gives $\mathrm{pc}[K]=H_R$ and $u_*v=(u_R)_*v$ for all vertices $v$ of $\Sigma H_R$; likewise $\mathrm{pc}[K']=H_R$ and $u'_*v=(u_R)_*v$. Hence $\mathrm{pc}[K]=\mathrm{pc}[K']$ and $u_*v=u'_*v$ for all vertices $v$ of $\Sigma\,\mathrm{pc}[K]$. As $\partial(\pi[R])$ is multiplicity-free (condition (ii) of $\mathrm{Disc}(\mathrm{lw}_b(x),\pi[R])$), Lemma~\ref{lem:ct-unique} gives $K=K'$.

\emph{Surjective.} Let $R\in\mathcal R_x$, $H=H_R$ and $u=u_R$. Then $u_*(\Sigma H)=G_R=\mathrm{st}[\pi[R]]$; applying $(\mathrm{wd}_{y_{x,\mathrm{id}}})_*$, Lemmas~\ref{lem:ct-word}(c) and~\ref{lem:ct-strip} give $(\mathrm{wd}_{y_{x,u}})_*(\Sigma H)=\pi[R]$. Lemma~\ref{lem:ct-locals} gives a multiset $K$ of $y_{x,u}$-local filled tiles with $\mathrm{pc}[K]=H$ and $\mathrm{tiles}(K)=R$. As $o(\mathrm{range}(b))+\mathrm{bd}[H]$ is paired, $K$ lies over $y_{x,u}$, so $K\in\mathcal K_x$.
\end{proof}

\subsubsection{Totals and the proof of the cut claim}

\begin{theorem}[totals]\label{thm:ct-total}
Under the hypotheses of Theorem~\ref{thm:ct-bij} (for the given $x$), we have, in $\mathbb N[\mathcal C]$,
\[
\textstyle\sum^{\mathrm f}_{R\in\mathcal R_x}\ \prod_{t\in R}[\kappa(t)]=\mathrm{con}_{S}\Bigl(m,\ (s,ys)\mapsto\#\mathrm{Fill}_{\pi,\kappa}(s,ys)\,\bigl[\Sigma\varpi(s)\bigr],\ b,\ x\Bigr).
\]
\end{theorem}
\begin{proof}
For a tile $d$ of $S^{(m)}$ put
\[
    F(d)=\mathrm{Fill}(\bar d,\mathrm{idx}(d)),
\]
a finite set by Lemma~\ref{lem:ct-fills}(a). Write $\mathcal D=\mathcal D_{S^{(m)}}(\mathrm{lw}_b(x))$. By Definition~\ref{def:r-expand}, the right-hand side is
\[
\textstyle\sum^{\mathrm f}_{D\in\mathcal D}\ \prod_{d\in D}\bigl(\#F(d)\,[\Sigma\varpi(\bar d)]\bigr).
\]

\emph{Every $D\in\mathcal D$ is multiplicity-free, and $\mathcal D$ is finite.} By Lemma~\ref{lem:r-expand},
\[
    \{\bar d\}_{d\in D}\in\mathcal D_S(\mathrm{range}(b)),
\]
i.e.\ $o(\mathrm{range}(b))+\mathrm{bd}[H]$ is paired, where $H=\{\bar d^\flat\}_{d\in D}$ is a multiset of elements of $\mathcal P$. By \ref{it:ct-g6}, $\mathrm{Disc}(\mathrm{range}(b),\mathrm{bd}[H])$.

By Lemma~\ref{lem:ct-nets}(b), $\mathrm{bd}[H]$ and hence $D$ is multiplicity-free. As $S^{(m)}$ has finitely many tiles ($\mathrm{Sh}(Z)$ is finite, Lemma~\ref{lem:ct-shapes}(a)), there are finitely many multiplicity-free multisets of tiles, so $\mathcal D$ is finite.

\emph{$\mathcal K_x=\bigsqcup_{D\in\mathcal D}\mathrm{Lift}(D,F)$.} Let $K\in\mathcal K_x$, lying over $y_{x,u}$, and put $D=\{d\}_{(d,q)\in K}$. By Lemma~\ref{lem:ct-over}(b), $D\in\mathcal D$. Each $(d,q)\in K$ is $y_{x,u}$-local, so $q\in F(d)$, and hence $K\in\mathrm{Lift}(D,F)$. Conversely, if $D\in\mathcal D$ and $K\in\mathrm{Lift}(D,F)$, then $K\in\mathcal K_x$ by Lemma~\ref{lem:ct-glue}.

These sets are pairwise disjoint, since $D=\mathrm{pr}_1(K)$, and finite with $\#\mathrm{Lift}(D,F)=\prod_{d\in D}\#F(d)$ by Lemma~\ref{lem:ct-lifts}, as $D$ is multiplicity-free.

\emph{The summands.} Let $D\in\mathcal D$ and $K\in\mathrm{Lift}(D,F)$. For $(d,q)\in K$ we have $q\in F(d)$, so $\{(v,c)\}_{(v,c,t)\in q}=\bar d$ and $\kappa(t)=c$ for $(v,c,t)\in q$. Hence
\[
\prod_{t\in\mathrm{tiles}(K)}[\kappa(t)]=\prod_{(d,q)\in K}\ \prod_{(v,c,t)\in q}[c]=\prod_{(d,q)\in K}\Bigl[\sum_{(v,c)\in\bar d}c\Bigr]=\prod_{d\in D}[\Sigma\varpi(\bar d)].
\]

\emph{Conclusion.} Reindexing along the bijection $K\mapsto\mathrm{tiles}(K)$, $\mathcal K_x\to\mathcal R_x$, of Theorem~\ref{thm:ct-bij},
\[
\textstyle\sum^{\mathrm f}_{R\in\mathcal R_x}\prod_{t\in R}[\kappa(t)]=\sum^{\mathrm f}_{K\in\mathcal K_x}\prod_{t\in\mathrm{tiles}(K)}[\kappa(t)].
\]
As $\mathcal K_x=\bigsqcup_{D\in\mathcal D}\mathrm{Lift}(D,F)$ is finite, this is an ordinary sum, equal to
\[
\sum_{D\in\mathcal D}\ \sum_{K\in\mathrm{Lift}(D,F)}\ \prod_{d\in D}[\Sigma\varpi(\bar d)]=\sum_{D\in\mathcal D}\Bigl(\prod_{d\in D}\#F(d)\Bigr)\Bigl[\sum_{d\in D}\Sigma\varpi(\bar d)\Bigr]=\sum_{D\in\mathcal D}\ \prod_{d\in D}\bigl(\#F(d)\,[\Sigma\varpi(\bar d)]\bigr).
\]
As $\mathcal D$ is finite, this is the right-hand side.
\end{proof}

\begin{lemma}\label{lem:ct-code}
Let $P$ be a box over $\mathbb N\times\mathbb N$ with $|\pi_P(t)|\le3$ for all tiles $t$. There is a map $\mathrm{code}:E_P\to\mathbb N$ with $\mathrm{code}(e)\le3|T_P|$ for all $e$ such that, for every list $\lambda$ in $\mathbb N\times\mathbb N$ and every multiset $R$ on $T_P$, writing $\pi'(t)=\mathrm{code}_*\pi_P(t)$:
\begin{enumerate}[label=(\alph*)]
\item $o(\lambda)+\pi'[R]$ is paired if and only if $R\in\mathcal D_P(\lambda)$;
\item if $\mathrm{Disc}(\lambda,\pi_P[R])$, then $\mathrm{Disc}(\lambda,\pi'[R])$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\Omega$ be the set of symbols of entries of the lists $\pi_P(t)$, $t\in T_P$. Then $k:=|\Omega|\le3|T_P|$. Enumerate $\Omega=\{w_0,\ldots,w_{k-1}\}$ injectively. Put $\mathrm{code}(e)=i$ if $e=w_i$, and $\mathrm{code}(e)=0$ if $e\notin\Omega$; so $\mathrm{code}(e)\le k\le3|T_P|$. Let $\sigma:(\mathbb N\times\mathbb N)\sqcup\mathbb N\to(\mathbb N\times\mathbb N)\sqcup E_P$ be the identity on $\mathbb N\times\mathbb N$, send $i<k$ to $w_i$, and send $i\ge k$ to $(0,0)\in\mathbb N\times\mathbb N$.

Put $F=\mathrm{id}\sqcup\mathrm{code}$. Then $\sigma(F(w))=w$ for $w\in\Omega$: trivially if $w\in\mathbb N\times\mathbb N$, and $\sigma(F(w_i))=\sigma(i)=w_i$ if $w_i\in E_P$. Hence $\sigma_*\pi'(t)=\pi_P(t)$ for every $t$, by \ref{it:ct-r1}. Moreover $F_*o(\lambda)=o(\lambda)=\sigma_*o(\lambda)$.

(a) If $R\in\mathcal D_P(\lambda)$, then $o(\lambda)+\pi'[R]=F_*(o(\lambda)+\pi_P[R])$ is paired by \ref{it:ct-r3}. Conversely, if $o(\lambda)+\pi'[R]$ is paired, then so is $\sigma_*(o(\lambda)+\pi'[R])=o(\lambda)+\pi_P[R]$.

(b) Apply Lemma~\ref{lem:ct-disc}(b) with $\lambda'=\lambda$, $F$ and $\sigma$; the symbols of $\partial(\pi_P[R])$ lie in $\Omega$. Since $F(E_P)\subseteq\mathbb N$ and $F|_{\mathbb N\times\mathbb N}=\mathrm{id}$, a port $(l,0)\in\partial(F_*\pi_P[R])$ with $l\in\mathbb N\times\mathbb N$ would come from $(l,0)\in\partial(\pi_P[R])$, contrary to condition (iii) of $\mathrm{Disc}(\lambda,\pi_P[R])$.
\end{proof}

\begin{theorem}\label{thm:ct-cut}
The decorated plane graph statement, the division claim and the contraction claim together imply the cut claim (Definition~\ref{def:r-cut}). More precisely, let $C$ be a constant for which the decorated plane graph statement holds and, for $g\in\mathbb N$, let $Q_{\mathrm d}$ be a constant for which the division claim holds at $g$. Then the property in Definition~\ref{def:r-cut} holds for $g$ with
\[
Q=4Q_0,\qquad Q_0=(C+2)Q_{\mathrm d}+C+Q_{\mathrm d}.
\]
\end{theorem}
\begin{proof}
Let $g\in\mathbb N$, and let $Q_0$ and $Q=4Q_0$ be as stated. Let $P$, $b,M,m$ and $Z$ satisfy the hypotheses of Definition~\ref{def:r-cut}: $b\ge1$; $\mathrm{Good}_P(\mathrm{lw}_b(x),M)$ for all $x$; $|\pi_P(t)|\le3$ and $\kappa_P(t)\in Z$ for all $t$; and $3|T_P|+2\le m$. By Theorem~\ref{thm:ct-pgf} there is a plane gluing family $(\Lambda,\mathcal P,\mathrm{bd})$ with parameters $(b,M,g,Q_0)$.

We apply the preceding constructions with this family (so $Q_0$ plays the role of $Q$ there), with $Z$ and $m$, with $T=T_P$, $\kappa=\kappa_P$, and with $\pi=\pi'=\mathrm{code}_*\circ\pi_P$, where $\mathrm{code}$ is given by Lemma~\ref{lem:ct-code}. Put
\[
S=S_Z,\qquad\varpi(s)=\mathrm{pr}_2(s),\qquad F_s(ys)=\#\mathrm{Fill}_{\pi',\kappa_P}(s,ys)\qquad(s\in\mathrm{Sh}(Z)).
\]
For $G\in\mathcal D_S(\lambda)$ write $H_G=\{s^\flat\}_{s\in G}$, a multiset of elements of $\mathcal P$, so that $\pi_S[G]=\mathrm{bd}[H_G]$ and $|H_G|=|G|$.

\ref{it:r-c1}: Let $G\in\mathcal D_S(\mathrm{range}(b))$. Then $o(\mathrm{range}(b))+\mathrm{bd}[H_G]$ is paired. By \ref{it:ct-g6}, $|G|=|H_G|\le Q_0M\le QM$ and $\mathrm{Disc}(\mathrm{range}(b),\pi_S[G])$. So $\mathrm{Good}_S(\mathrm{range}(b),QM)$. Tightness: if $0$ occurs exactly once in the list $\lambda$ and $G\in\mathcal D_S(\lambda)$, then $o(\lambda)+\mathrm{bd}[H_G]$ is paired, so $\mathrm{id}(\lambda)=\lambda$ is a permutation of $\mathrm{range}(b)$ by \ref{it:ct-g7}.

\ref{it:r-c2}: By Lemma~\ref{lem:ct-shapes}(a),
\[
    |T_S|\le(M+b+1)^{Q_0}(|Z|+1)^{Q_0}\le(M+b+|Z|+1)^{2Q_0}\le(M+b+|Z|+1)^{Q}.
\]

\ref{it:r-c3}: Let $s\in\mathrm{Sh}(Z)$. By Lemma~\ref{lem:ct-shapes}(b) and \ref{it:ct-g3}, $1\le|\varpi(s)|=|s^\flat|\le Q_0\le Q$. The elements of $\varpi(s)$ lie in $Z$ by definition of shapes; $\ell_s=|\mathrm{bd}(s^\flat)|\ge1$ by \ref{it:ct-g3}; and $|T_P|\le3|T_P|+2\le m$, so by Lemma~\ref{lem:ct-fills}(b) $F_s$ is a patch of type $(m,4Q_0,\ell_s)=(m,Q,\ell_s)$.

\ref{it:r-c4}: Let $G\in\mathcal D_S(\mathrm{range}(b))$. By \ref{it:ct-g6}, $g\sum_{p\in H_G}|\mathrm{bd}(p)|\le|\Sigma H_G|+gb$. Here $\sum_{p\in H_G}|\mathrm{bd}(p)|=\sum_{s\in G}\ell_s$, and $|\Sigma H_G|=\sum_{s\in G}|s^\flat|=\sum_{s\in G}|\varpi(s)|$ by Lemma~\ref{lem:ct-shapes}(b).

\ref{it:r-c5}: Fix $x:\mathbb N\to\{0,1\}$. The hypotheses of Theorem~\ref{thm:ct-bij} hold for $\pi'$ and $\kappa_P$: $m\ge2$; edge symbols of entries of $\pi'(t)$ are $\mathrm{code}(e)\le3|T_P|<m$; $\kappa_P(t)\in Z$; and $|\pi'(t)|=|\pi_P(t)|\le3$. If $R$ is a multiset on $T_P$ with $o(\mathrm{lw}_b(x))+\pi'[R]$ paired, then $R\in\mathcal D_P(\mathrm{lw}_b(x))$ by Lemma~\ref{lem:ct-code}(a), so $|R|\le M$ and $\mathrm{Disc}(\mathrm{lw}_b(x),\pi_P[R])$ by $\mathrm{Good}_P(\mathrm{lw}_b(x),M)$, and hence $\mathrm{Disc}(\mathrm{lw}_b(x),\pi'[R])$ by Lemma~\ref{lem:ct-code}(b). By Lemma~\ref{lem:ct-code}(a), $\mathcal R_x=\mathcal D_P(\mathrm{lw}_b(x))$. Theorem~\ref{thm:ct-total} therefore gives
\[
\mathrm{tot}_P\bigl(\mathrm{lw}_b(x),t\mapsto[\kappa_P(t)]\bigr)=\textstyle\sum^{\mathrm f}_{R\in\mathcal R_x}\prod_{t\in R}[\kappa_P(t)]=\mathrm{con}_S\bigl(m,(s,ys)\mapsto F_s(ys)\,[\Sigma\varpi(s)],b,x\bigr).\qedhere
\]
\end{proof}

\begin{corollary}\label{thm:ct-cut-holds}
The cut claim of Definition~\ref{def:r-cut} holds. Explicitly: for every $g\in\mathbb N$, let $Q'=2^{69(g+3)}$, $C'=5\,(69(g+3)+3)(17(g+3)+1)$, $Q_{\mathrm d}=Q'+C'Q'$, and
\[
Q=4\bigl(78\,Q_{\mathrm d}+76+Q_{\mathrm d}\bigr)=316\,Q_{\mathrm d}+304.
\]
Let $P$ be a counted tile set, let $b,M,m\in\mathbb N$, and let $Z\subseteq\mathcal C$ be a finite set, such that $b\ge1$, $\mathrm{Good}_P(\mathrm{lw}_b(x),M)$ for all $x:\mathbb N\to\{0,1\}$, $|\pi_P(t)|\le3$ and $\kappa_P(t)\in Z$ for all tiles $t$, and $3|T_P|+2\le m$. Then there are a box $S$ over $\mathbb N$, multisets $\varpi(s)$ of counters ($s\in T_S$) and maps $F_s:\bigcup_j\mathbb N^j\to\mathbb N$ satisfying \ref{it:r-c1}--\ref{it:r-c5}.
\end{corollary}
\begin{proof}
The decorated plane graph statement holds with $C=76$ (Theorem~\ref{thm:pc-main}). The division claim holds, and for $g$ one may take $Q_{\mathrm d}$ as stated (Theorem~\ref{thm:dv-division}). The contraction claim holds (Proposition~\ref{prop:d-contract}). Theorem~\ref{thm:ct-cut} gives the cut claim with $Q=4((C+2)Q_{\mathrm d}+C+Q_{\mathrm d})$, which for $C=76$ is the stated value.
\end{proof}

The bounds tracked are $(M+b+1)^Q$ in \ref{it:ct-g2}, $QM$ in \ref{it:ct-g6}, $4Q$ in Lemma~\ref{lem:ct-fills}(b) and $3|T_P|$ in Lemma~\ref{lem:ct-code}; Lemma~\ref{lem:ct-fills}(a) makes every $\#\mathrm{Fill}(s,ys)$ finite.

\subsection{The diagonal argument modulo \texorpdfstring{$p$}{p}}\label{sec:hd}

\sectionopening{In this subsection, we apply the compression of Proposition~\ref{prop:r-compress} twice to obtain the congruence $0\equiv1\pmod p$ under the round claim.}

Assuming the round claim modulo $p$, we prove $p=1$. The idea is to express the value of a system, for every argument $x$, first as the value of a matching model, with a global condition of multiset equality, then as that of a vertex model with local conditions, and finally in terms of tiles that survive compression. Two additional conversions in the reverse direction are needed. One system recovers a tile set from its argument, and a second construction makes the compressed tile sets small enough to be expressed in this way again. In these comparisons we use exact identities with signed integral weights.

\subsubsection{Conventions and notation}\label{hd-sec:conv}

We keep the general weight formulas for packing; in the diagonal argument the shares vanish, and the comparison is then exact (Section~\ref{hd-sec:share}).

\paragraph{Objects shared with \S\ref{sec:r-round}.} Boxes, diagrams, goodness and tightness (Definition~\ref{def:r-box}), expansions and contractions (Definition~\ref{def:r-expand}), counters, weights $\mathrm{wt}$ and $\mathbb N[\mathcal C]$ (Definition~\ref{def:r-counter}), counted tile sets and wholeness (Definition~\ref{def:r-cts}), $\mathrm{Fits}$ (Definition~\ref{def:r-fits}), settings $y$, the $\{0,1\}$-valued functions $\xi_{x,y,i}$, fillings, values $\mathrm{val}_P$, $\mathrm{Size}$ and sums over settings (Definition~\ref{def:r-value}), finitary sums, and congruences $a\equiv a'\pmod{(p:\R)}$ of real numbers, are exactly those of \S\ref{sec:r-round}.

\paragraph{Conventions for the comparisons.}
\begin{enumerate}[label=(N\arabic*)]
\item We write $b_{h,w}=h^3+2hw$ for the number of legs and $\mathrm{val}_P(h,w,x)$ for the value of a counted tile set as in Definition~\ref{def:r-value}. Values of vertex models, matching models and systems are written $M(h,w;x)$, $M(h,V;x)$ and $S(h;x)$.
\item In \S\ref{hd-sec:packvalue} a counter is written with subscripts, $c_j=c(j)$, and its weight is written $\mathrm{weight}(c)$; this is the function $\mathrm{wt}$ of Definition~\ref{def:r-counter}. Ports $(w,\sigma)\in\mathbb N\times\{0,1\}$, mates and pairedness there are those of Definition~\ref{def:r-net} with symbol set $W=\mathbb N$.
\item For a weighting (Definition~\ref{hd-def:machines}) and a spin $a\in\mathbb N$, $\mathrm{wt}(a)=(-1)^{\mathrm{sign}(a)}2^{-\mathrm{share}(a)}$. It is applied only to $a\in\mathbb N$, never to counters, so it does not clash with $\mathrm{wt}$ on counters.
\item In this subsection $p,q$ may denote positions or indices. A modulus is indicated by the congruence symbol or the phrase \emph{modulo $p$}.
\item Put $\mathrm{in}_x(i)=(i+2^hx(i))\bmod2^{h^3}$ and $\mathrm{nb}(i,r)=(i+2^r)\bmod2^h$. For $i<2^h$, $\mathrm{in}_x(i)\bmod2^h=i$. For $k<h^3$, the value $\xi_{x,y,i}(k)$ of Definition~\ref{def:r-value} is $\mathrm{bit}_k(\mathrm{in}_x(i))$.
\item Indicator values and the auxiliary value $\mathrm{more}$ lie in $\{0,1\}$.
\item For reals $a,b$ and $\varepsilon\ge0$, $a\approx_\varepsilon b$ means $|a-b-z|\le\varepsilon$ for some $z\in\Z$. This occurs only in the second halves of Theorems~\ref{hd-thm:packvalue} and~\ref{hd-thm:packclaim}, which are unnecessary for the integral case.
\item The three closure rules for $\mathrm{Plane}_m(k,\ell,F)$ of Definition~\ref{def:planeR} are exactly those for $F\in\mathrm{Plane}_m(k,\ell)$ of Definition~\ref{def:plane}. Patches of type $(m,Q,\ell)$ in Definition~\ref{def:patchR} are those with parameters $(m,Q,\ell)$ in Definition~\ref{def:patch}. Thus $\mathrm{TC}(q)$ in Definition~\ref{def:treesclaim} is the trees claim modulo $q$ of Definition~\ref{def:r-trees}.
\item \emph{For all sufficiently large $t$} means: for all $t\ge t_0$, where $t_0$ depends only on parameters quantified before $t$.
\end{enumerate}

\subsubsection{Batcher's bitonic sorter}\label{hd-sec:batcher}

To compare multisets of exchanged values in Theorem~\ref{hd-thm:sort} we use Batcher's bitonic sorter \cite[pp.~309--310 and Appendix B, pp.~313--314]{Batcher}. We give a proof by thresholds for the precise layer order needed here.

Functions are $f:\mathbb N\to\mathbb N$, of which only the values on $[2^H)=\{0,\dots,2^H-1\}$ matter. Write $\mathrm{bit}_j(p)\in\{0,1\}$ for the $j$-th binary digit of $p$. For $d\in\{0,1\}$ put $\mathrm{pick}(1,x,y)=\max(x,y)$ and $\mathrm{pick}(0,x,y)=\min(x,y)$.

\begin{definition}\label{hd-def:layer}
The \emph{layer} $\Lambda_{j,k}$ acts on functions as follows. If $\mathrm{bit}_j(p)=0$, then
\begin{align*}
\Lambda_{j,k}f(p)&=\mathrm{pick}\bigl(\mathrm{bit}_k(p),f(p),f(p+2^j)\bigr),\\
\Lambda_{j,k}f(p+2^j)&=\mathrm{pick}\bigl(1-\mathrm{bit}_k(p),f(p),f(p+2^j)\bigr).
\end{align*}
(Thus $\Lambda_{j,k}$ arranges the two values at $p$ and $p+2^j$ in increasing order if $\mathrm{bit}_k(p)=0$, and in decreasing order otherwise.) For a list $\ell=((j_1,k_1),\dots,(j_s,k_s))$, $\mathrm{run}(\ell)f=\Lambda_{j_s,k_s}\cdots\Lambda_{j_1,k_1}f$; the first pair is applied first.

Define the \emph{merger} by
\[
 \mathrm{mer}(k,0)=(),\qquad
 \mathrm{mer}(k,j+1)=((j,k))\,\mathrm{mer}(k,j).
\]
Thus $\mathrm{mer}(k,j+1)$ applies $\Lambda_{j,k},\Lambda_{j-1,k},\dots,\Lambda_{0,k}$ in that order.
For the \emph{sorter} put $\mathrm{sort}(0)=()$ and
\[
    \mathrm{sort}(k+1)=\mathrm{sort}(k)\,\mathrm{mer}(k+1,k+1).
\]

\end{definition}

\begin{lemma}\label{hd-lem:layerbasic}
Let $j<H$.
\begin{enumerate}
\item If $p<2^H$ and $\mathrm{bit}_j(p)=0$, then $p+2^j<2^H$ and $\mathrm{bit}_j(p+2^j)=1$. Every $p<2^H$ with $\mathrm{bit}_j(p)=1$ is $q+2^j$ for a unique $q<2^H$ with $\mathrm{bit}_j(q)=0$.
\item The multiset $\{\!\{f(p):p<2^H\}\!\}$ is unchanged by $\Lambda_{j,k}$, and hence by $\mathrm{run}(\ell)$ whenever all layers of $\ell$ have $j<H$.
\item If $f<m$ everywhere, then $\Lambda_{j,k}f<m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $\mathrm{bit}_j(p)=0$, then $p+2^j$ differs from $p$ only in $\mathrm{bit}_j$, so $\mathrm{bit}_j(p+2^j)=1$ and $p+2^j<2^H$ as $j<H$. Conversely, if $\mathrm{bit}_j(p)=1$, then $q=p-2^j$ differs from $p$ only in $\mathrm{bit}_j$, so $q<2^H$, $\mathrm{bit}_j(q)=0$, and $q$ is the only solution of $q+2^j=p$.

(2) By (1), $[2^H)=\bigcup_{p<2^H,\ \mathrm{bit}_j(p)=0}\{p,p+2^j\}$, a disjoint union, and on each pair the layer replaces the two values by their minimum and maximum.

(3) The values of $\Lambda_{j,k}f$ are values of $f$.
\end{proof}

For a condition $S$ on $[n)$:
\begin{itemize}
\item $S$ is \emph{bitonic} if, for some $l,r$, either $S(i)\Leftrightarrow l\le i<r$ for all $i<n$, or $S(i)\Leftrightarrow(i<l\text{ or }r\le i)$ for all $i<n$;
\item $S$ is \emph{rising} if $S(i)$ and $i\le i'<n$ imply $S(i')$. Equivalently, $S(i)\Leftrightarrow m\le i$ for some $m\le n$.
\end{itemize}
Bitonic conditions are closed under negation.

\begin{lemma}[Halving]\label{hd-lem:halving}
Let $S$ be bitonic on $[2n)$, and put $A(i)=S(i)\wedge S(i+n)$ and $B(i)=S(i)\vee S(i+n)$ for $i<n$. Then $A$ and $B$ are bitonic on $[n)$, and $(\exists i<n:\ A(i))\Rightarrow(\forall i'<n:\ B(i'))$.
\end{lemma}

\begin{proof}
First let $S(i)\Leftrightarrow l\le i<r$. For $i<n$:
\begin{itemize}
\item $A(i)\Leftrightarrow l\le i<r-n$, an interval.
\item If $r\le n$, then $B(i)\Leftrightarrow l\le i<r$.
\item If $n\le l$, then $B(i)\Leftrightarrow l-n\le i<r-n$.
\item Otherwise $l<n<r$, and $B(i)\Leftrightarrow(i<r-n\text{ or }l\le i)$.
\end{itemize}
If $A(i)$, then $l\le i<\min(n,r-n)$, so $l<n<r$ and $l<r-n$; the last case gives $B$ on all of $[n)$.

If $S$ is a co-interval, let $A',B'$ be formed from the interval $\neg S$; then $\neg A=B'$ and $\neg B=A'$, so $A,B$ are bitonic. If $A(i)$ and $\neg B(i')$, then $A'(i')$, so by the first case $B'$ holds everywhere; in particular $\neg A(i)$, a contradiction.
\end{proof}

For a threshold $c$ and $d\in\{0,1\}$, let $\beta_{c,d}(x)$ mean $x<c$ if $d=1$, and $c\le x$ if $d=0$. Then:
\begin{itemize}
\item $\beta_{c,d}(\mathrm{pick}(d,x,y))\Leftrightarrow\beta_{c,d}(x)\wedge\beta_{c,d}(y)$;
\item $\beta_{c,d}(\mathrm{pick}(1-d,x,y))\Leftrightarrow\beta_{c,d}(x)\vee\beta_{c,d}(y)$.
\end{itemize}
Indeed $\max(x,y)<c\Leftrightarrow x<c\wedge y<c$ and $c\le\min(x,y)\Leftrightarrow c\le x\wedge c\le y$; dually for $\mathrm{pick}(1-d,x,y)$.

\begin{lemma}[Merger]\label{hd-lem:merger}
Let $j,k,u\in\mathbb N$, $d\in\{0,1\}$ and $c\in\mathbb N$. Suppose $\mathrm{bit}_k(2^ju+i)=d$ for all $i<2^j$, and that $i\mapsto\beta_{c,d}(f(2^ju+i))$ is bitonic on $[2^j)$. Put $g=\mathrm{run}(\mathrm{mer}(k,j))f$. Then:
\begin{enumerate}
\item $i\mapsto\beta_{c,d}(g(2^ju+i))$ is rising on $[2^j)$;
\item for every $i<2^j$ there is $i'<2^j$ with $\beta_{c,d}(g(2^ju+i))\Leftrightarrow\beta_{c,d}(f(2^ju+i'))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Induction on $j$. For $j=0$, $g=f$ and both claims are trivial.

For $j+1$, put $a=2^{j+1}u=2^j(2u)$. For $i<2^j$, $\mathrm{bit}_j(a+i)=0$. The first layer is $\Lambda_{j,k}$, and $\mathrm{bit}_k(a+i)=d$, so for $f_1=\Lambda_{j,k}f$:
\begin{align*}
\beta(f_1(a+i))&\Leftrightarrow\beta(f(a+i))\wedge\beta(f(a+i+2^j)),\\
\beta(f_1(a+i+2^j))&\Leftrightarrow\beta(f(a+i))\vee\beta(f(a+i+2^j)),
\end{align*}
writing $\beta=\beta_{c,d}$. Thus, by Lemma~\ref{hd-lem:halving} for $S(i)=\beta(f(a+i))$ on $[2^{j+1})$, $i\mapsto\beta(f_1(a+i))$ is the bitonic $A$ on the lower half (block $2u$ at scale $2^j$) and $i\mapsto\beta(f_1(a+2^j+i))$ is the bitonic $B$ on the upper half (block $2u+1$), and $(\exists x\ A(x))\Rightarrow(\forall i'<2^j\ B(i'))$.

The remaining layers $\mathrm{mer}(k,j)$ act on each half separately, and $\mathrm{bit}_k=d$ on both halves, so the induction hypothesis applies to $f_1$ there.
\begin{itemize}
\item \emph{Rising.} Let $i\le i'<2^{j+1}$ with $\beta(g(a+i))$. If both lie in the same half, use the induction hypothesis. Otherwise $i<2^j\le i'$. Part (2) for the lower half gives $x$ with $A(x)$, so $B$ holds everywhere. Part (2) for the upper half gives $y$ with $\beta(g(a+i'))\Leftrightarrow B(y)$, so $\beta(g(a+i'))$ holds.
\item \emph{Part (2).} If $i$ is in the lower half, part (2) gives $x$ with $\beta(g(a+i))\Leftrightarrow A(x)$. Then $A(x)\Leftrightarrow\beta(f(a+x))\wedge\beta(f(a+x+2^j))\Leftrightarrow\beta(f(a+i'))$, with $i'=x+2^j$ if $\beta(f(a+x))$ and $i'=x$ otherwise. The upper half is symmetric, with $B$ and the opposite choice.\qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Batcher]\label{hd-thm:batcher}
Let $H\in\mathbb N$.
\begin{enumerate}
\item The layers of $\mathrm{sort}(H)$ have $j<H$ and $k\le H$, and there are at most $H^2$ of them.
\item $\mathrm{run}(\mathrm{sort}(H))f$ is nondecreasing on $[2^H)$.
\item For $f,g:\mathbb N\to\mathbb N$, the multisets $\{\!\{f(p):p<2^H\}\!\}$ and $\{\!\{g(p):p<2^H\}\!\}$ are equal if and only if $\mathrm{run}(\mathrm{sort}(H))f=\mathrm{run}(\mathrm{sort}(H))g$ on $[2^H)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $\mathrm{mer}(k,j)$ consists of $j$ layers $(j',k)$ with $j'<j$. Hence $\mathrm{sort}(H)$ has $\sum_{k\le H}k\le H^2$ layers, all with $j<H$ and $k\le H$.

(2) We show by induction on $k$ that, for all $c$ and $u$, writing $F_k=\mathrm{run}(\mathrm{sort}(k))f$, the condition $i\mapsto\beta_{c,u\bmod2}(F_k(2^ku+i))$ is rising on $[2^k)$.
\begin{itemize}
\item For $k=0$ this is trivial.
\item For $k+1$: by induction, on block $2u$ (direction $0$) the set $\{i:c\le F_k(2^k(2u)+i)\}$ is $[l,2^k)$ for some $l$. On block $2u+1$ (direction $1$) the set $\{i:F_k<c\}$ is $[r,2^k)$, so $\{i:c\le F_k\}=[0,r)$. Hence on block $u$ at scale $2^{k+1}$, $\{i:c\le F_k(2^{k+1}u+i)\}=[l,2^k+r)$, an interval. Thus $\beta_{c,u\bmod2}$ is bitonic there: it is this interval if $u$ is even, and its complement if $u$ is odd.

Since $\mathrm{bit}_{k+1}(2^{k+1}u+i)=u\bmod2$ for $i<2^{k+1}$, Lemma~\ref{hd-lem:merger}(1) applied to $\mathrm{mer}(k+1,k+1)$ gives the claim.
\end{itemize}
For $p\le q<2^H$, apply this with $k=H$, $u=0$ and $c=F_H(p)$: as $\beta_{c,0}(F_H(p))$ holds, risingness gives $F_H(p)\le F_H(q)$.

(3) By (1) and Lemma~\ref{hd-lem:layerbasic}(2), $\mathrm{run}(\mathrm{sort}(H))$ preserves the multiset of values on $[2^H)$; this gives ``if''. Conversely, if the multisets agree, then $\mathrm{run}(\mathrm{sort}(H))f$ and $\mathrm{run}(\mathrm{sort}(H))g$ are nondecreasing on $[2^H)$ by (2) with equal multisets of values, hence coincide.
\end{proof}

\emph{Relational form of a layer.} $\mathrm{Step}(H,j,k,f,g)$ means: for every $p<2^H$ with $\mathrm{bit}_j(p)=0$,
\[
g(p)=\mathrm{pick}(\mathrm{bit}_k(p),f(p),f(p+2^j))\quad\text{and}\quad g(p+2^j)=\mathrm{pick}(1-\mathrm{bit}_k(p),f(p),f(p+2^j)).
\]
By Lemma~\ref{hd-lem:layerbasic}(1): if $j<H$ and $f=f'$ on $[2^H)$, then $\mathrm{Step}(H,j,k,f,g)$ holds if and only if $g=\Lambda_{j,k}f'$ on $[2^H)$.

\subsubsection{Vertex models, matching models and multiset equality by sorting}\label{hd-sec:routing}

A matching model imposes equality of two multisets globally; a vertex model replaces this by local conditions on auxiliary intermediate values of a Batcher sorter.

Fix $h\in\mathbb N$. Nodes are $i\in[2^h)$, with $\mathrm{nb}(i,r)$ and $\mathrm{in}_x(i)$ ($x:\mathbb N\to\mathbb N$) as in (N5); thus $\mathrm{in}_x(i)\bmod2^h=i$.

\begin{definition}\label{hd-def:machines}
\begin{enumerate}
\item A \emph{weighting} consists of $\mathrm{len}\in\mathbb N$ and maps $\mathrm{sign},\mathrm{share}:\mathbb N\to\mathbb N$. The weight of a \emph{spin} $a\in\mathbb N$ is $\mathrm{wt}(a)=(-1)^{\mathrm{sign}(a)}2^{-\mathrm{share}(a)}$.
\item A \emph{vertex model} is a weighting together with a condition $\mathrm{ok}(u,a,z)$. For $w\in\mathbb N$ its value is
\[
M(h,w;x)=\sum_{a:[2^h)\to[2^{\mathrm{len}})}\Bigl[\forall i:\ \mathrm{ok}\bigl(\mathrm{in}_x(i),a_i,\textstyle\sum_{r<h}(a_{\mathrm{nb}(i,r)}\bmod2^w)\,2^{wr}\bigr)\Bigr]\prod_i\mathrm{wt}(a_i).
\]
\item A \emph{matching model} is a weighting together with a condition $\mathrm{ok}(u,a)$ and maps $\mathrm{send},\mathrm{recv}:\mathbb N^3\to\mathbb N$. For $V\in\mathbb N$ its value is
\[
\begin{aligned}M(h,V;x)=\sum_{a:[2^h)\to[2^{\mathrm{len}})}&\bigl[\forall i:\ \mathrm{ok}(\mathrm{in}_x(i),a_i)\bigr]\\&\cdot\bigl[\{\!\{\mathrm{send}(\mathrm{in}_x(i),a_i,j)\}\!\}=\{\!\{\mathrm{recv}(\mathrm{in}_x(i),a_i,j)\}\!\}\bigr]\prod_i\mathrm{wt}(a_i),\end{aligned}
\]
both multisets being indexed by $i<2^h$, $j<V$.
\end{enumerate}
\end{definition}

\paragraph{Digits.}
For $s,x,e\in\mathbb N$ let $\mathrm{dig}_s(x,e)=\lfloor x/2^{se}\rfloor\bmod2^s$ be the $e$-th digit of $x$ in base $2^s$ for $s>0$. For $s=0$ all digits and remainders are zero. If $f_e<2^s$ for all $e$, then
\[
\sum_{e<n}f_e2^{se}<2^{sn}\qquad\text{and}\qquad\mathrm{dig}_s\Bigl(\sum_{e<n}f_e2^{se},e\Bigr)=f_e\ \ (e<n).
\]
Moreover $x\bmod2^{sn}=\sum_{e<n}\mathrm{dig}_s(x,e)2^{se}$ and $\mathrm{dig}_s(x\bmod2^{sn},e)=\mathrm{dig}_s(x,e)$ for $e<n$.

\paragraph{Successive stages of the sorter.}
Let $H\ge1$ and let $(j_1,k_1),\dots,(j_L,k_L)$ be the layers of $\mathrm{sort}(H)$ (Definition~\ref{hd-def:layer}), so $L\le H^2$. Put $\mathrm{ax}(m)=j_{\lfloor m/2\rfloor+1}$ and $\mathrm{se}(m)=k_{\lfloor m/2\rfloor+1}$, both taken to be $0$ when $\lfloor m/2\rfloor\ge L$. Then $\mathrm{ax}(m)<H$ by Theorem~\ref{hd-thm:batcher}(1). For $f,g:\mathbb N\to\mathbb N$ define the functions $\rho_m$ by
\[
\rho_0=f,\qquad\rho_1=g,\qquad\rho_{m+2}=\Lambda_{\mathrm{ax}(m),\mathrm{se}(m)}\rho_m .
\]
Thus, for $D\le L$, $\rho_{2D}=\mathrm{run}((j_1,k_1),\dots,(j_D,k_D))f$ and $\rho_{2D+1}=\mathrm{run}((j_1,k_1),\dots,(j_D,k_D))g$. If $f,g<b$, then $\rho_m<b$ for every $m$ (Lemma~\ref{hd-lem:layerbasic}(3)).

\begin{lemma}\label{hd-lem:passes}
Let $H\ge1$ and $R\ge2H^2+2$. For a family of functions $F_m$ ($m<R$), the following are equivalent:
\begin{enumerate}
\item[(a)] on $[2^H)$: $F_0=f$, $F_1=g$ and $F_{2L}=F_{2L+1}$; and $\mathrm{Step}(H,\mathrm{ax}(m),\mathrm{se}(m),F_m,F_{m+2})$ for all $m<R-2$;
\item[(b)] the multisets of $f$ and $g$ on $[2^H)$ coincide, and $F_m=\rho_m$ on $[2^H)$ for all $m<R$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $L\le H^2$, $2L+1<R$. Assume (a). By induction on $m$ in steps of $2$ and the relational form of layers (end of \S\ref{hd-sec:batcher}), $F_m=\rho_m$ on $[2^H)$ for all $m<R$; so $\rho_{2L}=F_{2L}=F_{2L+1}=\rho_{2L+1}$ on $[2^H)$, and Theorem~\ref{hd-thm:batcher}(3) gives equality of the multisets. Conversely, assume (b). Then Theorem~\ref{hd-thm:batcher}(3) gives $\rho_{2L}=\rho_{2L+1}$ on $[2^H)$, and the steps hold by the relational form of layers.
\end{proof}

\paragraph{The sorting model.}
Let $M$ be a matching model and $\beta,s,R\in\mathbb N$, and put $S=s\,2^\beta R$. A spin $a$ of the new vertex model is regarded as a pair: $\bar a=\lfloor a/2^S\rfloor$, a spin of $M$, and the $2^\beta R$ base-$2^s$ digits of $a\bmod2^S$. Digit $q+2^\beta m$ ($q<2^\beta$, $m<R$) is the candidate value of $\rho_m$ at the global position $p=i+2^hq$. Put $H=h+\beta$ and let $L$ be the number of layers of $\mathrm{sort}(H)$.

Define the vertex model $\Delta=\Delta(M,\beta,s,R)$ as follows.
\begin{itemize}
\item $\mathrm{len}=S+\mathrm{len}_M$, $\mathrm{sign}(a)=\mathrm{sign}_M(\bar a)$ and $\mathrm{share}(a)=\mathrm{share}_M(\bar a)$.
\item $\mathrm{ok}(u,a,z)$ holds if $\mathrm{ok}_M(u,\bar a)$ holds and, for every $q<2^\beta$, the following two conditions hold.
\end{itemize}
\begin{enumerate}
\item[(i)] \emph{Ends.} $\mathrm{dig}_s(a,q)=\mathrm{send}_M(u,\bar a,q)$, $\mathrm{dig}_s(a,q+2^\beta)=\mathrm{recv}_M(u,\bar a,q)$, and $\mathrm{dig}_s(a,q+2^\beta\cdot2L)=\mathrm{dig}_s(a,q+2^\beta(2L+1))$.
\item[(ii)] \emph{Steps.} Let $m<R-2$, $p=(u\bmod2^h)+2^hq$, $j=\mathrm{ax}(m)$ and $d=\mathrm{bit}_{\mathrm{se}(m)}(p)$. Let $a'=\mathrm{dig}_S(z,j)$ if $j<h$ and $a'=a$ otherwise, and $q'=\lfloor(p+2^j)/2^h\rfloor$. If $\mathrm{bit}_j(p)=0$, then
\begin{align*}
\mathrm{dig}_s(a,q+2^\beta(m+2))&=\mathrm{pick}\bigl(d,\mathrm{dig}_s(a,q+2^\beta m),\mathrm{dig}_s(a',q'+2^\beta m)\bigr),\\
\mathrm{dig}_s(a',q'+2^\beta(m+2))&=\mathrm{pick}\bigl(1-d,\mathrm{dig}_s(a,q+2^\beta m),\mathrm{dig}_s(a',q'+2^\beta m)\bigr).
\end{align*}
\end{enumerate}
Node $i$ carries the positions $i+2^hq$. The pair $\{p,p+2^j\}$ involves node $i$ and node $\mathrm{nb}(i,j)$ if $j<h$ (the spin at $\mathrm{nb}(i,j)$, reduced modulo $2^S$, is the $j$-th base-$2^S$ digit of $z$), and node $i$ alone if $j\ge h$.

\begin{theorem}[Sorting identity]\label{hd-thm:routing}
Let $h\ge1$, $R\ge2(h+\beta)^2+2$, and suppose $\mathrm{send}_M,\mathrm{recv}_M<2^s$. Then, for all $x$,
\[
\Delta(h,S;x)=M(h,2^\beta;x).
\]
\end{theorem}

\begin{proof}
For a spin configuration $a=(a_i)$ of $\Delta$, put $F_m(p)=\mathrm{dig}_s(a_{p\bmod2^h},\lfloor p/2^h\rfloor+2^\beta m)$ for $p<2^H$ (and $F_m(p)=0$ otherwise; only $[2^H)$ matters). For a function $\varphi(i,q)$, its spread is
\[
    \mathrm{spr}\varphi(p)=\varphi(p\bmod2^h,\lfloor p/2^h\rfloor).
\]
Since $(i,q)\mapsto i+2^hq$ is a bijection $[2^h)\times[2^\beta)\to[2^H)$, the multiset of $\mathrm{spr}\varphi$ on $[2^H)$ is $\{\!\{\varphi(i,q):i<2^h,q<2^\beta\}\!\}$.

\emph{Step 1: local conditions are global steps.} The conditions of the vertex model hold at all nodes if and only if $\mathrm{ok}_M(\mathrm{in}_x(i),\bar a_i)$ for all $i$ and (a) of Lemma~\ref{hd-lem:passes} holds, with $H=h+\beta$,
\[
    f=\mathrm{spr}\,\mathrm{send}_M(\mathrm{in}_x(i),\bar a_i,q),
\]
$g=\mathrm{spr}\,\mathrm{recv}_M(\cdots)$ and the $F_m$ above.
\begin{itemize}
\item Condition (i) at node $i$ and all $q$ is the statement $F_0=f$, $F_1=g$ and $F_{2L}=F_{2L+1}$ at the positions $i+2^hq$.
\item For (ii), let $p=i+2^hq$ with $\mathrm{bit}_j(p)=0$. By this bijection, these $p$ range once over $\{p<2^H:\mathrm{bit}_j(p)=0\}$, and $\mathrm{Step}$ is the conjunction over them. By Lemma~\ref{hd-lem:layerbasic}(1), $p+2^j<2^H$, so $q'<2^\beta$ and the digit index $q'+2^\beta m$ is $<2^\beta R$.
\begin{itemize}
\item If $j<h$, then $\mathrm{dig}_S(z,j)=a_{\mathrm{nb}(i,j)}\bmod2^S$ by the digit facts, whose digit $q'+2^\beta m$ is that of $a_{\mathrm{nb}(i,j)}$. Also $(p+2^j)\bmod2^h=\mathrm{nb}(i,j)$ and $\lfloor(p+2^j)/2^h\rfloor=q'$.
\item If $j\ge h$, then $p+2^j=i+2^h(q+2^{j-h})$ lies at node $i$ and $a'=a_i$.
\end{itemize}
In both cases the two equations of (ii) say $F_{m+2}(p)=\mathrm{pick}(d,F_m(p),F_m(p+2^j))$ and $F_{m+2}(p+2^j)=\mathrm{pick}(1-d,\dots)$. Here $d=\mathrm{bit}_{\mathrm{se}(m)}(p)$ because $u\bmod2^h=i$ for $u=\mathrm{in}_x(i)$.
\end{itemize}

\emph{Step 2: bijection.} By Step 1 and Lemma~\ref{hd-lem:passes}, $a$ is \emph{compatible} with $\Delta$ (all bracketed conditions in Definition~\ref{hd-def:machines} hold) if and only if $\bar a$ is compatible with $M$ (with $V=2^\beta$, using the spread multisets) and $F_m=\rho_m$ on $[2^H)$ for $m<R$. Since $\mathrm{wt}_\Delta(a_i)=\mathrm{wt}_M(\bar a_i)$, it suffices that $a\mapsto\bar a$ be a bijection from compatible $a$ to compatible $\bar a$.
\begin{itemize}
\item \emph{Injective.} If $\bar a=\bar b$ and both are compatible, every digit $q+2^\beta m$ of $a_i\bmod2^S$ equals $\rho_m(i+2^hq)$, which depends only on $\bar a$. So $a_i\bmod2^S=b_i\bmod2^S$ and $a=b$.
\item \emph{Surjective.} For a compatible $\bar a$ we have $f,g<2^s$, so $\rho_m<2^s$ for every $m$. Put
\[
c_i=\sum_{e<2^\beta R}\rho_{\lfloor e/2^\beta\rfloor}\bigl(i+2^h(e\bmod2^\beta)\bigr)2^{se}<2^S
\]
and $a_i=c_i+2^S\bar a_i<2^{S+\mathrm{len}_M}$. Then $\lfloor a_i/2^S\rfloor=\bar a_i$, and the digits of $a_i$ realize $F_m=\rho_m$. So $a$ is compatible.\qedhere
\end{itemize}
\end{proof}

\subsubsection{Circuit bounds and the sort statement}\label{hd-sec:sortclaim}

We bound the sizes, measured by Boolean circuits of bounded fan-in, of the vertex models that realize sorting.

\begin{definition}\label{hd-def:circuit}
Let $L\ge2$ and $n\in\mathbb N$. Write $v=(v_0,v_1,v_2)$ for an element of $D_L=[2^L)^3$. The \emph{coordinate functions} $v\mapsto\mathrm{bit}_k(v_i)$, $i<3$, $k\in\mathbb N$, vanish for $k\ge L$. A \emph{circuit of fan-in $n$ and size $N$} consists of functions $g_1,\ldots,g_N:D_L\to\{0,1\}$. Each $g_r$ is a coordinate function or a \emph{gate} of the form
\[
 g_r(v)=b\bigl(g_{r_1}(v),\ldots,g_{r_c}(v)\bigr),
 \qquad c\le n,\quad 1\le r_i<r,
\]
where $b:\{0,1\}^c\to\{0,1\}$ is arbitrary. Equivalently, $g_r$ is constant on each fiber of $(g_{r_1},\ldots,g_{r_c})$, since $b$ can be extended arbitrarily off the image. For $c=0$ the gate is constant. A function has \emph{circuit size at most $N$} if it occurs in such a circuit.

For $h,n,K\in\mathbb N$ and $f:\mathbb N^3\to\mathbb N$, say that $f$ is \emph{of polynomial size}, written $\mathrm{Fast}(h,n,K;f)$, if for every $L\ge\max(h,2)$:
\begin{itemize}
\item $f(v)<2^{L^K}$ for all $v\in D_L$;
\item for every $j$, the function $v\mapsto\mathrm{bit}_j f(v)$ on $D_L$ has circuit size at most $L^K$ with fan-in $n$.
\end{itemize}
For a relation, $\mathrm{Fast}$ refers to its indicator $[\,\cdot\,]\in\{0,1\}$. Functions of fewer variables are viewed as functions of three, occupying the leading variables and ignoring the others.
\end{definition}

\begin{definition}\label{hd-def:mpfits}
Let $h,n,K\in\mathbb N$. A weighting (Definition~\ref{hd-def:machines}) \emph{fits} $(h,n,K)$ if:
\begin{itemize}
\item $\mathrm{len}\le h^K$ and $\mathrm{share}(a)\le h^K$ for all $a$;
\item $\mathrm{sign}$ and $\mathrm{share}$, as functions of $a$, are of polynomial size with $(h,n,K)$.
\end{itemize}
A vertex model satisfies $\mathrm{Fits}(M;h,n,K)$ if its weighting fits and $(u,a,z)\mapsto[\mathrm{ok}(u,a,z)]$ is of polynomial size with $(h,n,K)$. A matching model satisfies $\mathrm{Fits}(M;h,n,K)$ if:
\begin{itemize}
\item its weighting fits;
\item $(u,a)\mapsto[\mathrm{ok}(u,a)]$, $\mathrm{send}$ and $\mathrm{recv}$ are of polynomial size with $(h,n,K)$;
\item $\mathrm{send},\mathrm{recv}<2^{h^6}$ everywhere.
\end{itemize}
For $h\ge1$ these conditions are monotone in $K$, as $h^K$ and $L^K$ ($L\ge2$) increase with $K$.
\end{definition}

\begin{lemma}\label{hd-lem:circ}
Fix $L\ge2$ and $n\ge2$.
\begin{enumerate}
\item \emph{(Combination.)} Let $g_\iota$ have circuit size at most $N_\iota$ ($1\le\iota\le r$), and let $g$ be obtained from them by a sequence of $N$ steps, each a map $\{0,1\}^c\to\{0,1\}$ with $c\le2$ applied to values among the $g_\iota$, earlier steps, coordinate functions and constants, with $g$ one of the $g_\iota$ or a step (taking a fresh constant or coordinate function counts as a step, even for an otherwise empty sequence). Then $g$ has circuit size at most $N_1+\dots+N_r+3N$.
\item \emph{(Substitution.)} Let $\varphi:D_L\to D_L$ be such that each function $v\mapsto\mathrm{bit}_k(\varphi_i(v))$ is a coordinate function or constant. If $g$ has circuit size at most $N$, then so has $g\circ\varphi$.
\item \emph{(Comparison.)} Let $s\ge1$ and let $x_0,\dots,x_{s-1}$ and $y_0,\dots,y_{s-1}$ be entries of a circuit, regarded as the binary digits of numbers $x,y<2^s$. Then $[x=y]$ is obtained by at most $2s$ further steps of fan-in at most $2$, and $[x<y]$ by at most $4s$. Given a further entry $d$, all digits of $\mathrm{pick}(d,x,y)$ are obtained by at most $7s+1$ further steps.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Concatenate the circuits for $g_1,\dots,g_r$. Then append, for each step, the at most two coordinate functions or constants it uses (each a single entry), followed by the step itself as a gate with at most $2\le n$ arguments.

(2) Replace each entry $g_r$ of a circuit for $g$ by $g_r\circ\varphi$. A coordinate entry becomes a coordinate function or a constant (a gate with no arguments). A gate stays a gate on the same indices, because agreement of $g_{r_\iota}\circ\varphi$ at $v,v'$ is agreement of $g_{r_\iota}$ at $\varphi(v),\varphi(v')$.

(3) Put $E_k=[x_k=y_k]$ and $G_k=[x_k<y_k]$. Equality takes at most $2s-1$ steps including the comparisons $E_k$. For strict comparison put
\[
 T_0=G_0,\qquad T_k=G_k\vee(E_k\wedge T_{k-1})\quad(1\le k<s).
\]
Then $T_k=[(x\bmod 2^{k+1})<(y\bmod 2^{k+1})]$, since a discrepancy at digit $k$ outweighs all lower digits and equal digits preserve the lower comparison. Thus $T_{s-1}=[x<y]$, using $2s+2(s-1)\le4s$ steps including both families of comparisons.

For pick, put $e=[d=[x<y]]$, one step. Then
\[
    \mathrm{pick}(d,x,y)_k=(e\wedge y_k)\vee(\neg e\wedge x_k),
\]
three steps per digit, since $(e,x_k)\mapsto\neg e\wedge x_k$ is a single binary gate. This is correct: if $x<y$, then $\mathrm{pick}(1,x,y)=\max(x,y)=y$ and $\mathrm{pick}(0,x,y)=\min(x,y)=x$; if $x\ge y$, then $\max(x,y)=x$ and $\min(x,y)=y$. Altogether at most $4s+1+3s\le7s+1$ steps, and the comparison can be shared between two picks of the same $x,y$.
\end{proof}

\begin{theorem}[Sort]\label{hd-thm:sortclaim}
Let $K\in\mathbb N$ and $K'=2K+15$. Let $t>K$, $h=16^t$, $n\ge2$ and $B\le K$, and let $M$ be a matching model with $\mathrm{Fits}(M;h,n,K)$. Then there is a vertex model $M'$ with $\mathrm{Fits}(M';h,n,K')$ and
\[
M'(h,h^{B+10};x)=M(h,h^B;x)\qquad\text{for all }x.
\]

\end{theorem}

\begin{proof}
Put $\beta=4tB$, so that $2^\beta=h^B\le h^K$. Put $s=h^6$, $R=h^4$ and $M'=\Delta(M,\beta,s,R)$ (\S\ref{hd-sec:routing}). Then $S=s\,2^\beta R=h^{B+10}$.

\emph{Value.} Since $B<t$ and $2t\le2^t$, we get $\beta\le4t^2\le4^t\le h$. Hence $2(h+\beta)^2+2\le8h^2+2\le h^4=R$, as $h\ge16$. Also $\mathrm{send}_M,\mathrm{recv}_M<2^s$. Theorem~\ref{hd-thm:routing} gives $M'(h,S;x)=M(h,2^\beta;x)$, which is the claim.

\emph{Weighting.} We have
\[
\mathrm{len}=h^{B+10}+\mathrm{len}_M\le2h^{K+10}\le h^{K'}
\]
and $\mathrm{share}\le h^K\le h^{K'}$. Let $L\ge\max(h,2)$. On $D_L$,
\[
    \mathrm{sign}_{M'}(v_0)=\mathrm{sign}_M(\lfloor v_0/2^S\rfloor).
\]
The map $\varphi(v)=(\lfloor v_0/2^S\rfloor,0,0)$ sends $D_L$ to $D_L$, and the digits of $\varphi_0(v)$ are the coordinate functions $\mathrm{bit}_{k+S}(v_0)$. So Lemma~\ref{hd-lem:circ}(2) and the circuits of polynomial size for $\mathrm{sign}_M$ at the same $L$ give size $\le L^K$, and the values are $<2^{L^K}$. The same holds for $\mathrm{share}$. Since $K\le K'$, both are of polynomial size with $K'$.

\emph{The condition $\mathrm{ok}$.} Fix $L\ge\max(h,2)$, and write $v=(u,a,z)\in D_L$. The indicator of $\mathrm{ok}_{M'}$ is $<2$, and its digits $j\ge1$ are constant. We build a circuit for digit $0$, using $h\le L$, $s\le L^6$, $2^\beta\le L^K$, $R\le L^4$, and $\beta\le h\le L$. Write $\bar a=\lfloor a/2^S\rfloor$; its digits are coordinate functions.
\begin{itemize}
\item[(A)] $[\mathrm{ok}_M(u,\bar a)]$: substitute $\varphi(v)=(u,\bar a,0)$; size $\le L^K$.
\item[(B)] For each $q<2^\beta$, substitute $\varphi_q(v)=(u,\bar a,q)$; this lies in $D_L$ as $q<2^\beta\le2^L$, and the digits of $q$ are constants. This gives the $s$ digits of $\mathrm{send}_M(u,\bar a,q)$ and of $\mathrm{recv}_M(u,\bar a,q)$ in size $\le2sL^K$; since both are $<2^s$, these digits determine them. The digits of $\mathrm{dig}_s(a,e)$ are the coordinate functions $\mathrm{bit}_{es+k}(a)$, $k<s$.

The three equalities in condition (i) then require at most $6s$ steps by Lemma~\ref{hd-lem:circ}(3); their digit indices, including $q+2^\beta\cdot2\ell$ and $q+2^\beta(2\ell+1)$ with $\ell$ the number of layers of $\mathrm{sort}(h+\beta)$, are constants.
\item[(C)] For each $q<2^\beta$ and $m<R-2$, the numbers $j=\mathrm{ax}(m)$ and $\sigma=\mathrm{se}(m)$ are constants. With $p=(u\bmod2^h)+2^hq$, the digit $\mathrm{bit}_j(p)$ is the coordinate function $\mathrm{bit}_j(u)$ if $j<h$ and the constant $\mathrm{bit}_{j-h}(q)$ if $j\ge h$. The same holds for $d=\mathrm{bit}_\sigma(p)$.

Put $q^*=q$ if $j<h$ and $q^*=q+2^{j-h}$ if $j\ge h$, a constant. If $\mathrm{bit}_j(p)=0$, then $q'=q^*$: for $j<h$, $\mathrm{bit}_j(u\bmod2^h)=0$ gives $(u\bmod2^h)+2^j<2^h$; for $j\ge h$, $p+2^j=(u\bmod2^h)+2^h(q+2^{j-h})$. If $j\ge h$ and $\mathrm{bit}_{j-h}(q)=1$, condition (ii) for $(q,m)$ holds identically and needs no circuit. Otherwise $\mathrm{bit}_j(p)=0$ is possible, and then $p<2^{h+\beta}$, $j<h+\beta$ and Lemma~\ref{hd-lem:layerbasic}(1) give $q^*<2^\beta$.

As both hold trivially when $\mathrm{bit}_j(p)=1$, condition (ii) for $(q,m)$ is equivalent to the condition obtained by replacing $q'$ with $q^*$. In the latter, the digit indices are constants $e<2^\beta R$. Hence the digits of $\mathrm{dig}_s(a',e)$ are coordinate functions: $\mathrm{bit}_{jS+es+k}(z)$ if $j<h$, because $es+s\le S$, and $\mathrm{bit}_{es+k}(a)$ otherwise.

The two picks with a shared comparison, the two equalities, and the final implication and conjunction require at most $4s+2+6s+4s+3\le16s$ steps (as $s\ge16$).
\end{itemize}
Finally, $[\mathrm{ok}_{M'}]$ is the conjunction of (A) and, over all $q$, of (B) and of (C) over all $m$. This takes at most $2^\beta(R+3)$ further steps. By Lemma~\ref{hd-lem:circ}(1) the total size is at most
\[
L^K+2^\beta\bigl(2sL^K+3(6s+16sR+R+3)\bigr)\le(1+2+18+48+3+9)L^{2K+10}<16^5L^{2K+10}\le L^{2K+15},
\]
using $L\ge h\ge16$; the factor $3$ accounts for the coordinate and constant entries used by the steps. All gates have fan-in $\le2\le n$, except those inside the substituted circuits of $M$, which have fan-in $\le n$. Hence $\mathrm{Fits}(M';h,n,K')$.
\end{proof}

\subsubsection{Systems and packing them into matching models: the value identity}\label{hd-sec:packvalue}

For a system we build a matching model whose value is $\approx_{1/10}$ that of the system, with equality for whole counters; its circuit bounds are treated separately.

\paragraph{Ports, port data and systems.}
A \emph{port} is a pair $(w,\sigma)\in\mathbb N\times\{0,1\}$, and its \emph{mate} is $(w,1-\sigma)$. A finite multiset of ports is \emph{paired} if it is invariant under taking mates, i.e.\ contains $(w,1)$ and $(w,0)$ equally often for every $w$.

A \emph{counter} is a map $c:\mathbb N\to\Z$; write $c\ge0$ if all $c_j\ge0$. Its \emph{weight} is
\[
\mathrm{weight}(c)=(-1)^{c_1}2^{-c_0}\ \text{ if }c\ge0,\qquad \mathrm{weight}(c)=0\ \text{ otherwise}.
\]

\begin{definition}\label{hd-def:systems}
Fix $h$.
\begin{enumerate}
\item A \emph{port datum} $\mathcal R$ consists of maps $\mathrm{deg}:\mathbb N\to\mathbb N$, $\mathrm{word},\mathrm{plus},\mathrm{minus}:\mathbb N^2\to\mathbb N$ and $\mathrm{side}:\mathbb N^2\to\{0,1\}$. The ports of $a$ are $(\mathrm{word}(a,j),\mathrm{side}(a,j))$ for $j<\mathrm{deg}(a)$. Its counter is
\[
\mathrm{count}(a)_j=\mathrm{plus}(a,j)-\mathrm{minus}(a,j)\ \text{ for }j<h,\qquad \mathrm{count}(a)_j=0\ \text{ for }j\ge h.
\]
\item A \emph{system} $S$ consists of a property $\mathrm{valid}$ of natural numbers, a map $\mathrm{key}:\mathbb N\to\mathbb N$, and two port data, $\mathrm{item}$ and $\mathrm{node}$.
\item For $x:\mathbb N\to\mathbb N$ and a finite set $R\subset\mathbb N$, put
\[
\Sigma_x(R)=\sum_{i<2^h}\mathrm{count}_{\mathrm{node}}(\mathrm{in}_x(i))+\sum_{a\in R}\mathrm{count}_{\mathrm{item}}(a).
\]
$R$ is a \emph{solution} if every $a\in R$ is valid, $\Sigma_x(R)\ge0$, and the multiset of all ports of the nodes $\mathrm{in}_x(i)$ ($i<2^h$) and the items $a\in R$ is paired.
\item When there are finitely many solutions, the \emph{value} of $S$ is
\[
S(h;x)=\sum_{R\text{ solution}}\mathrm{weight}(\Sigma_x(R)).
\]
Otherwise $S(h;x)=0$; in all uses below there are finitely many solutions by the stated size or validity bounds.
\item $\mathrm{Small}(S;h,V,x)$ means: for every solution $R$, $\mathrm{key}|_R$ is injective and $\sum_{a\in R}(\mathrm{deg}_{\mathrm{item}}(a)+1)\le2^hV$.
\item $\mathrm{Fits}(S;h,n,K,V)$ means the following.
\begin{itemize}
\item $[\mathrm{valid}(a)]$ and $\mathrm{key}(a)$ are of polynomial size with $(h,n,K)$ (Definition~\ref{hd-def:circuit}).
\item For both port data, $\mathrm{deg}(a)$, $\mathrm{word}(a,j)$, $[\mathrm{side}(a,j)]$, $\mathrm{plus}(a,j)$ and $\mathrm{minus}(a,j)$ are of polynomial size with $(h,n,K)$.
\item On the domain of each port datum, which is the valid $a$ for $\mathrm{item}$ and the $a<2^{h^3}$ for $\mathrm{node}$: $\mathrm{deg}(a)\le V$, $\mathrm{word}(a,j)<2^{h^4}$ for $j<\mathrm{deg}(a)$, and $\mathrm{plus}(a,j),\mathrm{minus}(a,j)<2^{h^2}$ for $j<h$.
\item If $a$ is valid, then $a<2^{h^K}$ and $\mathrm{key}(a)<2^{h^4}$.
\end{itemize}
Under $\mathrm{Fits}$ every solution is a subset of $[2^{h^K})$, so the value is defined. $\mathrm{Fits}$ is monotone in $K$ for $h\ge1$.
\end{enumerate}
\end{definition}

\paragraph{Setup.}
Throughout this subsection fix $K$, $h\ge16$ and $1\le V\le\min(h^K,2^h)$, and a system $S$ with $\mathrm{Fits}(S;h,n,K,V)$. Put
\[
W=h^K+h^4+1,\qquad T=V(h^K+1)+4,\qquad N=2^hV .
\]
Write $\mathrm{fld}(a,c)=\lfloor a/2^{Wc}\rfloor\bmod2^W$ for the base-$2^W$ digits, and $\mathrm{enc}_{s,m}(g)=\sum_{j<m}g(j)2^{sj}$. The digit facts of \S\ref{hd-sec:routing} apply. In addition, $\mathrm{enc}_{s,m}(g)+\mathrm{enc}_{s,m}(g')=\mathrm{enc}_{s,m}(g+g')$ with no bound on the digits.

Use $\max\emptyset=0$ for subsets of the natural numbers. For $g:\mathbb N\to M$ into an additive commutative monoid, put $\mathrm{opt}(g)(0)=0$ and $\mathrm{opt}(g)(v)=g(v-1)$ for $v\ge1$. (The value $0$ is an empty position; $v\ge1$ is the item $v-1$.) Let
\[
\mathrm{size}=\mathrm{opt}(\mathrm{deg}_{\mathrm{item}}+1),\qquad\mathrm{rank}=\mathrm{opt}(\mathrm{key}+1).
\]

\paragraph{Packings.}
A map $f:\mathbb N\to\mathbb N$ is \emph{packed} if, for every $o<N$ with $f(o)\ne0$,
\[
\mathrm{valid}(f(o)-1),\qquad\sum_{p<o}\mathrm{size}(f(p))=o,\qquad\max_{p<o}\mathrm{rank}(f(p))\le\mathrm{key}(f(o)-1).
\]
Its \emph{items} are $\mathrm{items}(f)=\{f(o)-1:o<N,\ f(o)\ne0\}$. For a finite $R$ and $a\in\mathbb N$, put
\[
\mathrm{off}_R(a)=\sum_{b\in R,\ \mathrm{key}\,b<\mathrm{key}\,a}(\mathrm{deg}(b)+1).
\]
Let $\mathrm{place}_R(o)=a+1$ if $a\in R$ and $\mathrm{off}_R(a)=o$, and $\mathrm{place}_R(o)=0$ if $o\notin\mathrm{off}_R(R)$. (If $\mathrm{key}|_R$ is injective, such $a$ is unique by the first sentence of the proof of Lemma~\ref{hd-lem:packing}(2), which uses only this injectivity; $\mathrm{place}_R$ is used only in that case. Here and in $\mathrm{off}_R$ and $\mathrm{size}$, $\mathrm{deg}=\mathrm{deg}_{\mathrm{item}}$.)

\begin{lemma}\label{hd-lem:packing}
\begin{enumerate}
\item Let $f$ be packed. If $p<o<N$ and $f(p),f(o)\ne0$, then $\mathrm{key}(f(p)-1)<\mathrm{key}(f(o)-1)$. Hence $o\mapsto f(o)-1$ is injective on the positions $o<N$ with $f(o)\ne0$, and $\sum_{a\in\mathrm{items}(f)}g(a)=\sum_{o<N}\mathrm{opt}(g)(f(o))$ for all $g$. Moreover $\mathrm{off}_{\mathrm{items}(f)}(f(o)-1)=o$ for $o<N$ with $f(o)\ne0$. If also $f=0$ outside $[N)$, then $\mathrm{place}_{\mathrm{items}(f)}=f$.
\item Let $R$ be a finite set of valid elements on which $\mathrm{key}$ is injective, with $\sum_{a\in R}(\mathrm{deg}(a)+1)\le N$. Then $\mathrm{off}_R$ is strictly increasing in $\mathrm{key}$ on $R$ and takes values $<N$. Also $\mathrm{place}_R(\mathrm{off}_R(a))=a+1$ for $a\in R$, $\mathrm{place}_R$ is packed, and $\mathrm{items}(\mathrm{place}_R)=R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $p<o$, the packing condition at $o$ gives
\[
\mathrm{key}(f(p)-1)+1=\mathrm{rank}(f(p))\le\mathrm{key}(f(o)-1).
\]
Injectivity follows, and with it the sum identity. For $o<N$ with $f(o)\ne0$ put $a=f(o)-1$. By the key inequality, $\{b\in\mathrm{items}(f):\mathrm{key}\,b<\mathrm{key}\,a\}=\{f(p)-1:p<o,\ f(p)\ne0\}$. Hence
\[
\mathrm{off}(a)=\sum_{p<o}\mathrm{size}(f(p))=o.
\]
For the last claim: each $b=f(p)-1\in\mathrm{items}(f)$ has offset $p$, so for $o\in\mathbb N$ the unique item with offset $o$ is $f(o)-1$ if $f(o)\ne0$ (then $o<N$), and there is none if $f(o)=0$.

(2) If $a,b\in R$ and $\mathrm{key}\,a<\mathrm{key}\,b$, then $\mathrm{off}(b)\ge\mathrm{off}(a)+\mathrm{deg}(a)+1>\mathrm{off}(a)$, as the sum defining $\mathrm{off}(b)$ contains that for $\mathrm{off}(a)$ and the term of $a$. Similarly
\[
    \mathrm{off}(a)<\sum_R(\mathrm{deg}+1)\le N.
\]
Offsets of distinct elements of $R$ are distinct, so $\mathrm{place}_R(\mathrm{off}(a))=a+1$. Hence $\mathrm{items}(\mathrm{place}_R)=R$.

For packedness, let $\mathrm{place}_R(o)=a+1$, so $o=\mathrm{off}(a)$. As $\mathrm{off}$ is strictly increasing in $\mathrm{key}$ on $R$, $\{p<o:\mathrm{place}_R(p)\ne0\}=\{\mathrm{off}(b):b\in R,\ \mathrm{key}\,b<\mathrm{key}\,a\}$. So
\[
    \sum_{p<o}\mathrm{size}(\mathrm{place}_R(p))=\mathrm{off}(a)=o,
\]
and each such $b$ has $\mathrm{rank}=\mathrm{key}\,b+1\le\mathrm{key}\,a$. Validity holds by assumption.
\end{proof}

\paragraph{The states.}
Node $i<2^h$ carries the positions $iV+j$, $j<V$, together with six state fields. For a node input $u$, write $i=u\bmod2^h$. For a field vector $g:\mathbb N\to\mathbb N$, whose fields $g(6+j)$ are the entries at the node's positions, define the following.
\begin{itemize}
\item $\mathrm{load}^\pm(u,g)=\mathrm{enc}_{h^3,h}\bigl(j\mapsto\mathrm{node}^\pm(u,j)+\sum_{p<V}\mathrm{opt}(\mathrm{item}^\pm(\cdot,j))(g(6+p))\bigr)$, where $\mathrm{node}^+=\mathrm{plus}_{\mathrm{node}}$, and so on.
\item $\mathrm{increase}(u,g)=g(2)+\mathrm{load}^+(u,g)$ and $\mathrm{loss}(u,g)=g(3)+\mathrm{load}^-(u,g)$.
\item $\mathrm{dif}(a,b,j)=\mathrm{fld}_{h^3}(a,j)\dot-\mathrm{fld}_{h^3}(b,j)$, where $\mathrm{fld}_{h^3}$ denotes base-$2^{h^3}$ digits and $\dot-$ is truncated subtraction.
\item $\mathrm{Final}(a,b)$ means: $\mathrm{fld}_{h^3}(b,j)\le\mathrm{fld}_{h^3}(a,j)$ for $j<h$, and $\mathrm{dif}(a,b,0)\le2^hT$.
\item $\mathrm{next}(u,g,c)$ for $c<6$. If $i=2^h-1$, it is $\mathrm{dif}(\mathrm{increase},\mathrm{loss},0)$ for $c=4$, $\mathrm{dif}(\mathrm{increase},\mathrm{loss},1)$ for $c=5$, and $0$ for $c<4$. Otherwise it is, for $c=0,\dots,5$ respectively,
\[
g(0)+\sum_{p<V}\mathrm{size}(g(6+p)),\quad \max\bigl(g(1),\max_{p<V}\mathrm{rank}(g(6+p))\bigr),\quad \mathrm{increase},\quad \mathrm{loss},\quad g(4)\dot-T,\quad 0.
\]
\item $\mathrm{Ord}(u,g)$ means: for every $j<V$ with $g(6+j)\ne0$, $\mathrm{valid}(g(6+j)-1)$ holds,
\[
g(0)+\sum_{p<j}\mathrm{size}(g(6+p))=iV+j,\quad\text{and}\quad\max\bigl(g(1),\max_{p<j}\mathrm{rank}(g(6+p))\bigr)\le\mathrm{key}(g(6+j)-1).
\]
\end{itemize}
For a global position map $f$ and $i\le2^h$, put
\[
\mathrm{raw}^\pm(i,j)=\sum_{k<i}\mathrm{node}^\pm(\mathrm{in}_x(k),j)+\sum_{p<iV}\mathrm{opt}(\mathrm{item}^\pm(\cdot,j))(f(p)),
\]
$\mathrm{up}(i)=\mathrm{enc}_{h^3,h}(\mathrm{raw}^+(i,\cdot))$ and
\[
    \mathrm{down}(i)=\mathrm{enc}_{h^3,h}(\mathrm{raw}^-(i,\cdot)).
\]
Write $d_j=\mathrm{dif}(\mathrm{up}(2^h),\mathrm{down}(2^h),j)$. The \emph{states} $\mathrm{st}(i,c)$, for $c=0,\dots,5$, are
\[
\sum_{p<iV}\mathrm{size}(f(p)),\quad\max_{p<iV}\mathrm{rank}(f(p)),\quad\mathrm{up}(i),\quad\mathrm{down}(i),\quad d_0\dot-iT,\quad [i=0]\,d_1 .
\]

\begin{lemma}\label{hd-lem:states}
Let $G_i:\mathbb N\to\mathbb N$ for $i<2^h$, with $G_i(6+j)=f(iV+j)$ for $j<V$.
\begin{enumerate}
\item (Chain.) $G_{(i+1)\bmod2^h}(c)=\mathrm{next}(\mathrm{in}_x(i),G_i,c)$ for all $i<2^h$, $c<6$ if and only if $G_i(c)=\mathrm{st}(i,c)$ for all $i<2^h$, $c<6$.
\item If $G_i(c)=\mathrm{st}(i,c)$ for all $i$ and $c<6$, then:
\begin{itemize}
\item $\mathrm{Ord}(\mathrm{in}_x(i),G_i)$ holds for all $i$ if and only if $f$ is packed;
\item $\mathrm{Final}(\mathrm{increase},\mathrm{loss})$ at node $2^h-1$ is $\mathrm{Final}(\mathrm{up}(2^h),\mathrm{down}(2^h))$.
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
Throughout, $\mathrm{in}_x(i)\bmod2^h=i$. Suppose $G_i(c)=\mathrm{st}(i,c)$ for $c<4$. Then:
\begin{itemize}
\item additivity of $\mathrm{enc}$ gives $\mathrm{increase}(\mathrm{in}_x(i),G_i)=\mathrm{up}(i+1)$ and $\mathrm{loss}=\mathrm{down}(i+1)$;
\item for $j\le V$, $G_i(0)+\sum_{p<j}\mathrm{size}(G_i(6+p))=\sum_{p<iV+j}\mathrm{size}(f(p))$, and likewise for $\max$ and rank.
\end{itemize}
Hence $\mathrm{next}(\mathrm{in}_x(i),G_i,c)=\mathrm{st}((i+1)\bmod2^h,c)$ for every $c<6$, provided $G_i(4)=\mathrm{st}(i,4)$ when $c=4$ and $i+1<2^h$.
\begin{itemize}
\item For $i+1<2^h$: $(d_0\dot-iT)\dot-T=d_0\dot-(i+1)T$, and $\mathrm{st}(i+1,5)=0$.
\item For $i+1=2^h$: $\mathrm{st}(0,c)=0$ for $c<4$ (empty sums, $\mathrm{enc}$ of zero), $\mathrm{st}(0,4)=d_0$ and $\mathrm{st}(0,5)=d_1$.
\end{itemize}
This proves ``if'' in (1). For ``only if'', let $l=2^h-1$. First, by induction on $i$, $G_i(c)=\mathrm{st}(i,c)$ for $c<4$. At $i=0$, both $\mathrm{next}(\mathrm{in}_x(l),G_l,c)$ and $\mathrm{st}(0,c)$ vanish. At non-final nodes, $\mathrm{next}(\cdot,\cdot,c)$ for $c<4$ involves only $G_i(0),\dots,G_i(3)$ and the fields $G_i(6+j)$, $j<V$. Then, by induction on $i$, the claim holds for all $c<6$: at $i=0$ the values at node $l$ for $c=4,5$ involve only $\mathrm{increase}$ and $\mathrm{loss}$, and the step uses the claim for $G_i(4)$.

(2) The positions $o<N$ are uniquely $iV+j$ with $i<2^h$, $j<V$. By the preceding identities for partial sums and maxima, $\mathrm{Ord}(\mathrm{in}_x(i),G_i)$ at $j$ is the packing condition at $o=iV+j$. The second claim is $\mathrm{increase}=\mathrm{up}(2^h)$ and $\mathrm{loss}=\mathrm{down}(2^h)$ at $i=2^h-1$.
\end{proof}

\begin{lemma}\label{hd-lem:tally}
Let $f$ be packed, and put $R=\mathrm{items}(f)$.
\begin{enumerate}
\item $\mathrm{raw}^\pm(i,j)<2^{h^3}$ for $i\le2^h$ and $j<h$. Hence $\Sigma_x(R)_j=\mathrm{fld}_{h^3}(\mathrm{up}(2^h),j)-\mathrm{fld}_{h^3}(\mathrm{down}(2^h),j)$ for $j<h$, and $\Sigma_x(R)_j=0$ for $j\ge h$.
\item $\mathrm{Final}(\mathrm{up}(2^h),\mathrm{down}(2^h))$ holds if and only if $\Sigma_x(R)\ge0$ and $\Sigma_x(R)_0\le2^hT$. In that case $\Sigma_x(R)_j=d_j$ for $j<h$.
\item $\mathrm{st}(i,c)\le2^{h^4}$ for $i\le2^h$ and $c<6$.
\item If $\mathrm{Final}(\mathrm{up}(2^h),\mathrm{down}(2^h))$ holds, then
\[
\prod_{i<2^h}\bigl((-1)^{\mathrm{st}(i,5)}2^{-\min(T,\mathrm{st}(i,4))}\bigr)=\mathrm{weight}(\Sigma_x(R)).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Positions $p$ with $f(p)\ne0$ carry valid items, so each term of $\mathrm{raw}^\pm(i,j)$ is $<2^{h^2}$. There are at most $i+iV\le2^{2h+1}$ terms, so the total is $<2^{h^2+2h+1}\le2^{h^3}$. By the digit facts, $\mathrm{fld}_{h^3}(\mathrm{up}(2^h),j)=\mathrm{raw}^+(2^h,j)$ for $j<h$. By Lemma~\ref{hd-lem:packing}(1),
\[
    \sum_{p<N}\mathrm{opt}(\mathrm{item}^\pm(\cdot,j))(f(p))=\sum_{a\in R}\mathrm{item}^\pm(a,j).
\]
The formula follows from the definition of counters.

(2) This follows from (1), as $d_j$ is the truncated difference.

(3) We have $\mathrm{size}\le V+1\le2^{h+1}$, so $\mathrm{st}(i,0)\le2^{2h}\cdot2^{h+1}\le2^{h^4}$. Also $\mathrm{rank}\le\mathrm{key}+1\le2^{h^4}$. Next, $\mathrm{up},\mathrm{down}<2^{h^3\cdot h}$ by (1). Finally $\mathrm{st}(i,4),\mathrm{st}(i,5)\le2^{h^3}$.

(4) By induction on $J$, $\sum_{i<J}\min(T,e\dot-iT)=\min(JT,e)$. With $J=2^h$ and $e=d_0=\Sigma_x(R)_0\le2^hT$, and as $\sum_i\mathrm{st}(i,5)=d_1=\Sigma_x(R)_1$, the left side is $(-1)^{\Sigma_x(R)_1}2^{-\Sigma_x(R)_0}$. Moreover $\Sigma_x(R)\ge0$ by (2), so $\mathrm{weight}(\Sigma_x(R))=(-1)^{\Sigma_x(R)_1}2^{-\Sigma_x(R)_0}$.
\end{proof}

\paragraph{Exchanged values.}
For a port datum $\mathcal R$, $\sigma\in\{0,1\}$ and $g:\mathbb N\to\mathbb N$, put
\begin{align*}
\mathrm{emit}^\sigma_{\mathcal R}(a,p)&=\mathrm{word}(a,p)+1\ \text{ if }p<\mathrm{deg}(a)\text{ and }\mathrm{side}(a,p)=\sigma,\quad\text{and }0\text{ otherwise};\\
\mathrm{spr}^\sigma(g)(p)&=\sum_{j<V,\ g(j)\ne0,\ j\le p}\mathrm{emit}^\sigma_{\mathrm{item}}(g(j)-1,p-j).
\end{align*}
For $i<2^h$, a state $s:\mathbb N\to\mathbb N$, a node input $u$ and position entries $g$, the \emph{exchanged values} are
\[
\mathrm{msg}^\sigma(i,s,u,g)(j)=\begin{cases}2\bigl(j+6(i+2^hs(j))\bigr)+1,& j<6,\\ 2\,\mathrm{emit}^\sigma_{\mathrm{node}}(u,j-6),&6\le j<6+V,\\ 2\,\mathrm{spr}^\sigma(g)(j-6-V),&j\ge6+V.\end{cases}
\]
Let $\mathrm{np}^\sigma_{\mathcal R}(w,a)$ be the number of ports of $a$ equal to $(w,\sigma)$.

\begin{lemma}\label{hd-lem:messages}
Let $M'\ge0$, and let $u_i,s_i,s'_i,g_i$ be given for $i<2^h$. Assume:
\begin{itemize}
\item $\mathrm{deg}_{\mathrm{node}}(u_i)\le V$;
\item for $j<V$ with $g_i(j)\ne0$, $j+\mathrm{deg}(g_i(j)-1)\le M'$;
\item for $k<j<V$ with $g_i(j),g_i(k)\ne0$, $k+\mathrm{deg}(g_i(k)-1)\le j$.
\end{itemize}
Then the multisets
\[
\{\!\{\mathrm{msg}^1((i+1)\bmod2^h,s'_i,u_i,g_i)(j)\}\!\}\quad\text{and}\quad\{\!\{\mathrm{msg}^0(i,s_i,u_i,g_i)(j)\}\!\},
\]
both over $i<2^h$ and $j<6+V+M'$, are equal if and only if both of the following hold:
\begin{itemize}
\item $s_{(i+1)\bmod2^h}(c)=s'_i(c)$ for all $i<2^h$, $c<6$;
\item for every $w$,
\[
\sum_i\Bigl(\mathrm{np}^1_{\mathrm{node}}(w,u_i)+\sum_{j<V}\mathrm{opt}(\mathrm{np}^1_{\mathrm{item}}(w,\cdot))(g_i(j))\Bigr)
\]
equals the same expression with $0$ in place of $1$.
\end{itemize}
\end{lemma}

\begin{proof}
A multiset $\{2z+1\}_{z\in A}+\{2z\}_{z\in B}$ determines $A$ and $B$, so equality splits into an odd part and an even part.

\emph{Odd part.} The number $c+6(i+2^hs)$ with $c<6$ and $i<2^h$ determines $c$, $i$ and $s$. If the two multisets agree, then $c+6((i+1)\bmod2^h+2^hs'_i(c))$ occurs among the elements $c'+6(k+2^hs_k(c'))$ of the second multiset. Hence $c'=c$, $k=(i+1)\bmod2^h$ and $s_k(c)=s'_i(c)$. Conversely, the chain identities and reindexing by the bijection $i\mapsto(i+1)\bmod2^h$ give equality of the odd parts.

\emph{Even part.} Both sides have $2^h(V+M')$ elements, so they agree if and only if every value $w+1\ge1$ occurs equally often. In $\{\!\{\mathrm{emit}^\sigma_{\mathrm{node}}(u,p):p<V\}\!\}$ the value $w+1$ occurs $\mathrm{np}^\sigma_{\mathrm{node}}(w,u)$ times, since $\mathrm{deg}\le V$. In $\{\!\{\mathrm{spr}^\sigma(g)(p):p<M'\}\!\}$ it occurs $\sum_{j<V}\mathrm{opt}(\mathrm{np}^\sigma_{\mathrm{item}}(w,\cdot))(g(j))$ times.

Indeed, for each $p$ at most one $j$ contributes a nonzero term: if $k<j$ both did, then $p<k+\mathrm{deg}(g(k)-1)\le j\le p$. The item at position $j$ contributes at the indices $p=j+q$, $q<\mathrm{deg}$, all of which are $<M'$.
\end{proof}

\paragraph{The packing model.}
Write $G=\mathrm{fld}(a,\cdot)$ for the fields of a spin $a$. Define the matching model $\Pi=\Pi(S)$ by:
\begin{itemize}
\item $\mathrm{len}=W(6+V)$, $\mathrm{sign}(a)=G(5)$ and $\mathrm{share}(a)=\min(T,G(4))$;
\item $\mathrm{ok}(u,a)$ holds if $\mathrm{Ord}(u,G)$ holds, $\mathrm{Final}(\mathrm{increase}(u,G),\mathrm{loss}(u,G))$ holds when $u\bmod2^h=2^h-1$, and $G(c),\mathrm{next}(u,G,c)\le2^{h^4}$ for all $c<6$;
\item $\mathrm{send}(u,a,j)=\mathrm{msg}^1\bigl((i+1)\bmod2^h,\mathrm{next}(u,G,\cdot),u,G(6+\cdot)\bigr)(j)\bmod2^{h^6}$;
\item $\mathrm{recv}(u,a,j)=\mathrm{msg}^0\bigl(i,G,u,G(6+\cdot)\bigr)(j)\bmod2^{h^6}$,
\end{itemize}
where $i=u\bmod2^h$. Its value is taken with $Vh$ exchanged values per node (the parameter $V$ of Definition~\ref{hd-def:machines} is $Vh$). Below, $\mathrm{fld}=\mathrm{fld}_W$ always denotes base-$2^W$ digits.

\begin{lemma}\label{hd-lem:accepts}
Let $a=(a_i)_{i<2^h}$ be a spin configuration of $\Pi$ with fields $G_i$. Put $f(iV+j)=G_i(6+j)$ for $i<2^h$, $j<V$, and $f=0$ outside $[N)$. Then $a$ is compatible with $\Pi$ (with $Vh$ exchanged values per node) if and only if:
\begin{itemize}
\item $G_i(c)=\mathrm{st}(i,c)$ for all $i$ and $c<6$;
\item $f$ is packed;
\item $\mathrm{items}(f)$ is a solution;
\item $\Sigma_x(\mathrm{items}(f))_0\le2^hT$.
\end{itemize}
\end{lemma}

\begin{proof}
Write $Vh=6+V+M'$ with $M'=Vh-6-V\ge2V$, using $h\ge16$ and $V\ge1$. Assume $\mathrm{ok}$ at every node. Then:
\begin{itemize}
\item $\mathrm{Ord}$ gives the hypotheses of Lemma~\ref{hd-lem:messages}: $\mathrm{deg}_{\mathrm{node}}(\mathrm{in}_x(i))\le V$ by $\mathrm{Fits}$, as $\mathrm{in}_x(i)<2^{h^3}$; valid items have $\mathrm{deg}\le V$, so $j+\mathrm{deg}\le2V\le M'$. For $k<j$ with $g(k),g(j)\ne0$, the identities for the partial sums give $(iV+j)-(iV+k)\ge\mathrm{size}(g(k))=\mathrm{deg}+1$.
\item All exchanged values are $<2^{h^6}$, so reduction modulo $2^{h^6}$ changes nothing. The odd ones are $<64\cdot2^h2^{h^4}$, because the states are $\le2^{h^4}$. The even ones are $\le2\cdot2^h2^{h^4}$, because words are $<2^{h^4}$ and there are $\le V\le2^h$ summands. Finally $2^{h^4+h+6}<2^{h^6}$.
\end{itemize}
Now suppose $a$ is compatible. Lemma~\ref{hd-lem:messages} gives the chain identities, so $G_i(c)=\mathrm{st}(i,c)$ for $c<6$ by Lemma~\ref{hd-lem:states}(1); then $f$ is packed and $\mathrm{Final}(\mathrm{up}(2^h),\mathrm{down}(2^h))$ holds by Lemma~\ref{hd-lem:states}(2), and Lemma~\ref{hd-lem:tally}(2) gives $\Sigma\ge0$ and $\Sigma_0\le2^hT$.

The port identities of Lemma~\ref{hd-lem:messages}, rewritten with Lemma~\ref{hd-lem:packing}(1) (summing over blocks $o=iV+j$), say that the ports of the nodes and of $\mathrm{items}(f)$ are paired. Validity holds by packedness. So $\mathrm{items}(f)$ is a solution.

Conversely, the states give the chain identities, packedness gives $\mathrm{Ord}$, and Lemma~\ref{hd-lem:tally}(2) gives $\mathrm{Final}$. Lemma~\ref{hd-lem:tally}(3) bounds the states, including $\mathrm{next}=\mathrm{st}((i+1)\bmod2^h,\cdot)$. So $\mathrm{ok}$ holds everywhere, and Lemma~\ref{hd-lem:messages} gives equality of the multisets of exchanged values.
\end{proof}

\begin{theorem}\label{hd-thm:packvalue}
In the setup above, if $\mathrm{Small}(S;h,V,x)$, then
\[
\Pi(h,Vh;x)=\sum_{R\text{ solution},\ \Sigma_x(R)_0\le2^hT}\mathrm{weight}(\Sigma_x(R)),\qquad\text{and hence}\qquad\Pi(h,Vh;x)\approx_{1/10}S(h;x).
\]
\end{theorem}

\begin{proof}
For a solution $R$ put $\mathrm{can}_R(i,c)=\mathrm{st}(i,c)$ (with $f=\mathrm{place}_R$) for $c<6$, and $\mathrm{can}_R(i,c)=\mathrm{place}_R(iV+c-6)$ for $6\le c<6+V$. These are $<2^W$: states are $\le2^{h^4}$ by Lemmas~\ref{hd-lem:packing}(2) and~\ref{hd-lem:tally}(3), and $\mathrm{place}_R\le2^{h^K}$ because valid items are $<2^{h^K}$. Put
\[
    \mathrm{code}(R)_i=\mathrm{enc}_{W,6+V}(\mathrm{can}_R(i,\cdot))<2^{\mathrm{len}}.
\]

By $\mathrm{Small}$, Lemma~\ref{hd-lem:packing}(2) applies to every solution $R$. With $f$ as in Lemma~\ref{hd-lem:accepts} for $\mathrm{code}(R)$, $f=\mathrm{place}_R$ on $[N)$ and $\mathrm{items}(f)=R$. The states depend only on $f$ on $[N)$. So $\mathrm{code}(R)$ is compatible if and only if $\Sigma_x(R)_0\le2^hT$.

The map $R\mapsto\mathrm{code}(R)$ is injective: the fields $6,\dots,5+V$ of $\mathrm{code}(R)$ determine $\mathrm{place}_R$ on $[N)$, and $R=\mathrm{items}(\mathrm{place}_R)$ depends only on $[N)$. It is onto the compatible configurations: given a compatible $a$, Lemma~\ref{hd-lem:accepts} makes $R=\mathrm{items}(f)$ a solution with the bound. By Lemma~\ref{hd-lem:packing}(1), $\mathrm{place}_R=f$, so the fields of $\mathrm{code}(R)$ and $a$ agree, and $a_i<2^{W(6+V)}$ gives $\mathrm{code}(R)=a$. The weights match by Lemma~\ref{hd-lem:tally}(4):
\[
\prod_i\mathrm{wt}(a_i)=\prod_i\bigl((-1)^{G_i(5)}2^{-\min(T,G_i(4))}\bigr)=\mathrm{weight}(\Sigma_x(R)).
\]

For the agreement,
\[
S(h;x)-\Pi(h,Vh;x)=\sum_{R\text{ solution},\ \Sigma_x(R)_0>2^hT}\mathrm{weight}(\Sigma_x(R)).
\]
Each such term has absolute value $\le2^{-2^hT}$. By $\mathrm{Small}$, $R\mapsto\mathrm{place}_R|_{[N)}$ is injective with values in $[2^{h^K+1})$. So there are at most $2^{(h^K+1)N}$ solutions. Since $2^hT=(h^K+1)N+4\cdot2^h$, the difference is at most $2^{-4\cdot2^h}<\tfrac1{10}$ in absolute value.
\end{proof}

\subsubsection{A circuit calculus and the pack statement}\label{hd-sec:packfits}

The matching model $\Pi$ of Section~\ref{hd-sec:packvalue} applies functions of polynomial size to intermediate numbers whose binary expansions may be much longer than $L$. We derive the required composition bounds from Definition~\ref{hd-def:circuit}.

Fix $n\ge2$ and $L\ge2$; all circuits have fan-in $n$.

\begin{definition}\label{hd-def:easy}
Let $A\in\mathbb N$, $A\ge1$. A function $F:D_L\to\mathbb N$ is \emph{$A$-bounded} if $F(v)<2^{L^A}$ for all $v$, and every function $v\mapsto\mathrm{bit}_jF(v)$ has circuit size at most $L^A$. A condition is $A$-bounded if its indicator is.
\end{definition}

Since $L^A$ increases with $A$, an $A$-bounded function is $A'$-bounded for all $A'\ge A$. For $j\ge L^A$, $\mathrm{bit}_jF$ is the constant $0$.

\begin{lemma}[Composition]\label{hd-lem:compose}
Let $L'\ge2$, and let $g$ have circuit size at most $N$ on $D_{L'}$. Let $\Phi:D_L\to D_{L'}$, and suppose every function $v\mapsto\mathrm{bit}_k(\Phi_i(v))$ with $k<L'$ has circuit size at most $N'$ on $D_L$. Then $g\circ\Phi$ has circuit size at most $N(N'+1)$ on $D_L$.
\end{lemma}

\begin{proof}
Take a circuit $g_1,\dots,g_N$ for $g$, and form the sequence of the functions $g_r\circ\Phi$. Each coordinate entry $\mathrm{bit}_k(v'_i)$ of the circuit becomes either the constant $0$ (if $k\ge L'$) or $\mathrm{bit}_k\circ\Phi_i$; in the latter case, insert a circuit of size $\le N'$ for it in front, replace the entry by the identity gate on the entry of that circuit equal to $\mathrm{bit}_k\circ\Phi_i$, and renumber subsequent arguments.

A gate stays a gate on the same indices, because agreement of the arguments $g_{r_\iota}\circ\Phi$ at $v,v'$ is agreement of the $g_{r_\iota}$ at $\Phi(v),\Phi(v')$.
\end{proof}

\begin{lemma}[Closure]\label{hd-lem:closure}
Let $A\in\mathbb N$, $A\ge1$, let $F,G,F_0,F_1,\dots$ be $A$-bounded functions and $Q,Q_0,Q_1,\dots$ $A$-bounded conditions on $D_L$, and let $c<2^{L^A}$ be a constant. Then the following are bounded with the stated exponents.
\begin{enumerate}
\item The coordinates $v_i$ are $1$-bounded, and $c$ is $A$-bounded.
\item $\neg Q$, $Q_0\wedge Q_1$, $Q_0\vee Q_1$, $[F=G]$, $[F<G]$, $[F\le G]$, $\min(F,G)$, $\max(F,G)$ and $(\text{if }Q\text{ then }F\text{ else }G)$ are $(2A+4)$-bounded.
\item $F+G$, $F\dot-G$ and $F\cdot G$ are $(2A+6)$-bounded.
\item If $P\le L^A$ is a constant, then $\sum_{p<P}F_p$, $\max_{p<P}F_p$, $\bigwedge_{p<P}Q_p$ and $\bigvee_{p<P}Q_p$ are $(3A+9)$-bounded.
\item If $e\le L^A$ is a constant, then $\lfloor F/2^e\rfloor$, $F\bmod2^e$ and $F\cdot2^e$ are $(A+1)$-bounded. Each of their digits is a digit of $F$ or the constant $0$.
\item If $h\le L$ and $f$ is of polynomial size with $(h,n,K)$ (Definition~\ref{hd-def:circuit}), then $f(F_0,F_1,F_2)$ is $(AK+A+1)$-bounded.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $m=L^A$. We use Lemma~\ref{hd-lem:circ}(1): concatenating the digit circuits of the arguments and appending $N$ steps of fan-in $\le2$ (applied to arguments, coordinate functions or constants) requires $3N$ more entries. Throughout we use $L\ge2$ freely, for instance $4\le L^2$.

(1) Immediate from the definitions.

(2) A Boolean combination requires at most $2m+3\le L^{2A+4}$ entries. A comparison of two numbers below $2^m$ uses the $m$ digit circuits of each and at most $4m$ steps (Lemma~\ref{hd-lem:circ}(3)), so at most $2m^2+12m\le14m^2\le L^{2A+4}$ entries. Each digit of the value of $\min$, $\max$ or a selection uses one comparison (or $Q$), the two digits at that position, and three more steps, so again at most $2m^2+12m+2m+9\le16m^2\le L^{2A+4}$ entries. The value bounds are inherited.

(3) For the sum, the digits $s_j$ come from the ripple-carry recursion $c_0=0$, $s_j=F_j\oplus G_j\oplus c_j$,
\[
    c_{j+1}=(F_j\wedge G_j)\vee(c_j\wedge(F_j\oplus G_j)).
\]
This uses at most $6(m+1)$ steps on the $2m$ digit circuits, so at most $2m^2+18(m+1)\le L^{2A+6}$ entries, and $F+G<2^{m+1}\le2^{L^{A+1}}$. For $F\dot-G$ form $[F<G]$, put $b_0=0$ and use
\[
 u_j=F_j\oplus G_j,\qquad
 b_{j+1}=(\neg F_j\wedge G_j)\vee(b_j\wedge\neg u_j),\qquad
 D_j=(u_j\oplus b_j)\wedge\neg[F<G].
\]
Equal digits propagate the borrow and unequal digits determine it, so $\sum_jD_j2^j=F\dot-G$. Including the initial constant and the comparison this takes at most $1+4m+6m\le11m$ steps, so at most $2m^2+33m\le L^{2A+6}$ entries. For $F\cdot G=\sum_{k<m}[G_k]\,2^kF$, perform $m$ successive ripple-carry additions of numbers below $2^{2m}$ (each partial product digit is one step). This takes at most $m(13m+6)$ steps, so at most $41m^2+18m\le L^{2A+6}$ entries, and $F\cdot G<2^{2m}\le2^{L^{A+1}}$.

(4) If $P=0$, the sum, maximum and disjunction are zero and the conjunction is one, each given by a single constant gate. For $P\ge1$ iterate the step counts of (2) and (3) $P-1\le m$ times on numbers below $2^{2m}$; each addition, comparison or selection then requires at most $40m$ steps. With the $Pm$ digit circuits of the summands, the total is at most $Pm\cdot m+3\cdot40m\cdot P\le L^{3A}+120L^{2A}\le L^{3A+9}$ entries. The values stay below $P\,2^m\le2^{2m}\le2^{L^{A+1}}$.

(5) Digits shift by the constant $e$; the values are below $2^{2m}\le2^{L^{A+1}}$.

(6) Put $L'=L^A$, so $L'\ge L\ge\max(h,2)$, and $\Phi=(F_0,F_1,F_2):D_L\to D_{L'}$. Since $f$ is of polynomial size, each digit of $f$ on $D_{L'}$ has circuit size $\le L'^K=L^{AK}$, and $f<2^{L'^K}$. Lemma~\ref{hd-lem:compose} with $N'=L^A$ gives size $\le L^{AK}(L^A+1)\le L^{AK+A+1}$.
\end{proof}

All exponents in Lemma~\ref{hd-lem:closure} are explicit functions of $A$ and $K$ alone, independent of $L$, $h$, $n$ and of the functions involved.

\begin{theorem}[Pack]\label{hd-thm:packclaim}
For every $K$ there is $K'$ such that for all sufficiently large $t$ the following holds. Let $h=16^t$, $2^t\le n\le h$, $B\le K$, and let $S$ be a system with $\mathrm{Fits}(S;h,n,K,h^B)$. Then the matching model $\Pi=\Pi(S)$ of \S\ref{hd-sec:packvalue} with $V=h^B$ satisfies $\mathrm{Fits}(\Pi;h,n,K')$, and
\[
\Pi(h,h^{B+1};x)\approx_{1/10}S(h;x)\qquad\text{for every $x$ with }\mathrm{Small}(S;h,h^B,x).
\]

\end{theorem}

\begin{proof}
Take $t$ so large that $h\ge16$ and $h^K\le2^h$. Then $1\le V=h^B\le\min(h^K,2^h)$, so the setup of \S\ref{hd-sec:packvalue} holds and $Vh=h^{B+1}$. Theorem~\ref{hd-thm:packvalue} gives the agreement.

\emph{Weighting.} We have $\mathrm{len}=W(6+V)\le3h^{K+4}\cdot7h^K\le h^{2K+6}$ and $\mathrm{share}\le T\le h^{2K+6}$. Also $\mathrm{send},\mathrm{recv}<2^{h^6}$ by the reduction modulo $2^{h^6}$.

\emph{Circuits.} Fix $L\ge\max(h,2)$. Every constant occurring in the definitions is less than $2^{h^6}\le2^{L^{K+6}}$. These constants are $0,1,2$, $\sigma$, $h$, $V$, $6+V$, $W$, $T$, $h^3$, $h^4$, $h^6$, $2^h$, $2^h-1$, $2^{h^4}$, $2^hT$, $6$, $c<6+V$ and $j<h$; the number $2^{h^6}$ itself enters only as a modulus. Each constant is therefore $(K+6)$-bounded, and the index ranges $6$, $h$ and $V$ are at most $L^{K+6}$.

A field $\mathrm{fld}(a,c)$ with constant $c<6+V$ has as digits the digits $Wc+k$ ($k<W$) of the argument $a$, and its value is $<2^W\le2^{L^{K+6}}$; so it is $(K+6)$-bounded directly from Definition~\ref{hd-def:easy}. The functions $\mathrm{valid}$, $\mathrm{key}$ and the components of both port data are of polynomial size with $(h,n,K)$. Now inspect the definitions:
\begin{itemize}
\item $\mathrm{size}$, $\mathrm{rank}$, $\mathrm{opt}$, $\mathrm{emit}$ and $\mathrm{spr}$;
\item $\mathrm{load}^\pm$ (with $\mathrm{enc}_{h^3,h}=\sum_{j<h}(\cdot)\,2^{h^3j}$), $\mathrm{increase}$, $\mathrm{loss}$, $\mathrm{dif}$ and $\mathrm{Final}$;
\item $\mathrm{next}$ (for a variable component $c$, as the selection $\text{if }c=0\text{ then}\dots\text{ else if }c=1\dots$), $\mathrm{Ord}$ and $\mathrm{msg}^\sigma$;
\item the components of $\Pi$.
\end{itemize}
Each is obtained from the arguments, the fields and these constants by a fixed finite sequence of the operations of Lemma~\ref{hd-lem:closure}: Boolean operations, comparisons, selection, $+$, $\dot-$ and $\cdot$; sums, maxima and conjunctions over the constant ranges $j<V$, $p<V$, $j<h$ and $c<6$; shifts and reductions by the constants $h^3j$, $h$, $h^3$ and $h^6$ (as in $u\bmod2^h$, $\mathrm{fld}_{h^3}$ and the reduction modulo $2^{h^6}$ in $\mathrm{send}$ and $\mathrm{recv}$); the six-way selection for a state component with variable index, in $\mathrm{next}$ and in $\mathrm{recv}$; and applications of the functions of polynomial size defining $S$ to arguments obtained in this way.

Here $\mathrm{send}$ and $\mathrm{recv}$ are functions of $(u,a,j)=(v_0,v_1,v_2)$, $[\mathrm{ok}]$ of $(v_0,v_1)$, and $\mathrm{sign}$, $\mathrm{share}$ of $a=v_0$.

These functions are thus given by a fixed expression, the same for all $h,n,S,L$; only the values of the constants change. In it, each sum, maximum or conjunction over a range of at most $L^{K+6}$ terms, whose summands are given by one expression with the index as a constant, counts as a single application of Lemma~\ref{hd-lem:closure}(4). So the nesting depth is fixed, and each application raises the exponent by an explicit function of the previous exponents and $K$ (all exponents being taken $\ge K+6$).

Hence there is $K'\ge2K+6$, depending only on $K$, such that $\mathrm{sign}$, $\mathrm{share}$, $[\mathrm{ok}]$, $\mathrm{send}$ and $\mathrm{recv}$ are $K'$-bounded on $D_L$ for every $L\ge\max(h,2)$. This is $\mathrm{Fast}(h,n,K';\cdot)$ for each of them. All added gates have fan-in $\le2\le n$, and the substituted circuits of $S$ have fan-in $\le n$. With the bounds on the weighting, $\mathrm{Fits}(\Pi;h,n,K')$ follows.
\end{proof}

\subsubsection{Surfaces of a counted tile set}\label{hd-sec:surface}

A single multiset of placed tiles with a global pairing condition determines a setting and all $2^h$ local diagrams. This reformulation will be used in the universal system and in narrowing.

Fix a counted tile set $P$ and $h,w\in\mathbb N$, put $b=b_{h,w}=h^3+2hw$, and let $x:\mathbb N\to\mathbb N$. For a setting $y$ write $\xi_i=\xi_{x,y,i}$. Put $\mathrm{nb}(i,\rho)=(i+2^\rho)\bmod2^h$; for each $\rho$, $i\mapsto\mathrm{nb}(i,\rho)$ is a bijection of $[2^h)$. For $\rho<h$ and $q\le2w$ put $\mathrm{pos}(\rho,q)=h^3+2w\rho+q\le b$.

\begin{lemma}\label{hd-lem:positions}
Every $k<b$ is either $<h^3$, or of the form $\mathrm{pos}(\rho,q)$ or $\mathrm{pos}(\rho,2w-1-q)$ with $\rho<h$ and $q<w$. For every setting $y$, $i<2^h$, $\rho<h$ and $q<w$:
\begin{gather*}
\xi_i(k)=\mathrm{bit}_k(\mathrm{in}_x(i))\ (k<h^3),\qquad\xi_i(\mathrm{pos}(\rho,q))=y(i,\rho,q),\\
\xi_i(\mathrm{pos}(\rho,2w-1-q))=y(\mathrm{nb}(i,\rho),\rho,q).
\end{gather*}
\end{lemma}

\begin{proof}
For $h^3\le k<b$ we have $w>0$; write $k-h^3=2w\rho+q'$ with $q'<2w$ (uniquely); then $\rho<h$. Put $q=q'$ if $q'<w$, and $q=2w-1-q'$ otherwise. The values of $\xi_i$ are given by Definition~\ref{def:r-value}.
\end{proof}

\paragraph{Placed tiles and global ports.}
A \emph{placed tile} is a pair $(i,t)$ with $i<2^h$ and $t\in T_P$, such that every leg port $((k,y),\epsilon)$ of $t$ has $k<b$ and $y<2$. The \emph{global symbols} are of three kinds: $\mathrm{inp}(i,k,y)$, $\mathrm{rib}(i,k,y)$ and $\mathrm{inn}(i,e)$ with $i<2^h$, $k,y\in\mathbb N$ and $e\in E_P$. A port of a tile at node $i$ is mapped to a global port $g_i(d)$ as follows:
\begin{itemize}
\item $g_i((e,\epsilon))=(\mathrm{inn}(i,e),\epsilon)$ for an edge symbol $e$;
\item $g_i(((k,y),\epsilon))=(\mathrm{inp}(i,k,y),1)$ if $k<h^3$;
\item $g_i(((\mathrm{pos}(\rho,q),y),\epsilon))=(\mathrm{rib}(i,\mathrm{pos}(\rho,q),y),1)$ for $q<w$;
\item $g_i(((\mathrm{pos}(\rho,2w-1-q),y),\epsilon))=(\mathrm{rib}(\mathrm{nb}(i,\rho),\mathrm{pos}(\rho,q),y),0)$ for $q<w$.
\end{itemize}
The \emph{ports} of a placed tile $(i,t)$ are the list $g_i(\pi_P(t))$. A \emph{surface} is a multiset $R$ of placed tiles such that the net
\[
o(\mathrm{in}_x)+\{g_i(\pi_P(t))\}_{(i,t)\in R}
\]
is paired. Here $o(\mathrm{in}_x)$ is the outer vertex of the list of symbols $\mathrm{inp}(i,k,\mathrm{bit}_k(\mathrm{in}_x(i)))$ over $i<2^h$ and $k<h^3$, which has no repeated entry. For every finite multiset $R$ of placed tiles, paired or not, write $G_R=\{g_i(\pi_P(t))\}_{(i,t)\in R}$. The \emph{total counter} of $R$ is
\[
    \kappa^{\mathrm{fr}}(R)=2^h\sigma_P+\sum_{(i,t)\in R}\kappa_P(t).
\]
For $i<2^h$, the \emph{part} of $R$ at $i$ is $R_i=\{t\}_{(i,t)\in R}$.

A net $G$ over a set $\mathcal W$ \emph{has $\gamma$ handles} if there is an $\mathbb F_2$-linear map $\Lambda:\mathbb F_2^{\mathcal W}\to\mathbb F_2^\gamma$ such that every cycle $f$ of $G$ with $\Lambda f=0$ is a boundary of $G$ (Definition~\ref{def:r-disc}).

\begin{theorem}[Surfaces]\label{hd-thm:surface}
Let $h\ge1$ and $M\in\mathbb N$, and assume that $\mathrm{Good}_P(\mathrm{lw}_b(z),M)$ for every $z:\mathbb N\to\{0,1\}$ and $\mathrm{Tight}_P(\mathrm{pr}_1,b)$. Then
\[
\mathrm{val}_P(h,w,x)={\textstyle\sum^{\mathrm f}_{R\text{ surface}}}\,\mathrm{wt}(\kappa^{\mathrm{fr}}(R)).
\]
Moreover, for every surface $R$, with $G_R=\{g_i(\pi_P(t))\}_{(i,t)\in R}$:
\begin{enumerate}
\item $\partial G_R$ has no repeated element;
\item $G_R$ has $2^hh$ handles;
\item if $R'\le R$ and $G_{R'}$ is paired, then $R'=0$;
\item if $\mathrm{Size}_P(h,w,V)$ and $\kappa^{\mathrm{fr}}(R)\ge0$, then $|R|\le2^hV$.
\end{enumerate}
\end{theorem}

\begin{lemma}\label{hd-lem:gpinj}
Call a port $d$ of $P$ \emph{admissible} if it is an edge port, or a leg port $((k,y),1)$ with $k<b$. Every port of a placed tile is admissible. For admissible $d,d'$ and $i,j<2^h$, if $g_i(d)=g_j(d')$ then $i=j$ and $d=d'$. Consequently, for every multiset $R$ of placed tiles, the multiplicity of $g_i(d)$ in $\partial G_R$ equals the multiplicity of $d$ in the ports of $R_i$.
\end{lemma}

\begin{proof}
Boxes have no ports $(l,0)$ with $l$ a leg symbol, so ports of placed tiles are admissible. The kind of symbol and the side separate the four cases of the definition of $g_i$, so it suffices to compare within a case. The first three cases are injective by inspection. In the fourth case, $\mathrm{pos}(\rho,q)=\mathrm{pos}(\rho',q')$ with $q,q'<w$ forces $\rho=\rho'$ and $q=q'$ (Lemma~\ref{hd-lem:positions}); then $\mathrm{nb}(i,\rho)=\mathrm{nb}(j,\rho)$ forces $i=j$. The last claim follows by counting.
\end{proof}

\begin{lemma}\label{hd-lem:localdiag}
\begin{enumerate}
\item A multiset $D$ of tiles lies in $\mathcal D_P(\mathrm{lw}_b(z))$ if and only if, counting occurrences in the ports of $D$, $((k,y),1)$ occurs $[k<b,\ z(k)=y]$ times for all $(k,y)$, and $(e,1)$ and $(e,0)$ occur equally often for every edge symbol $e$.
\item Assume $\mathrm{Tight}_P(\mathrm{pr}_1,b)$. Let $D$ be a multiset of tiles such that:
\begin{itemize}
\item for some $\beta$, the port $((0,y),1)$ occurs exactly $[y=\beta]$ times, for every $y$;
\item every leg port $((k,y),1)$ of $D$ has $y<2$;
\item edge ports are balanced as in (1).
\end{itemize}
Then $D\in\mathcal D_P(\mathrm{lw}_b(z))$ for some $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The outer vertex of $\mathrm{lw}_b(z)$ consists of the distinct ports $((k,z(k)),0)$, $k<b$, and the tiles have no ports $(l,0)$ with $l$ a leg symbol. Pairedness is therefore exactly the stated count conditions.

(2) Let $\lambda$ list the symbols $l$ of the leg ports $(l,1)$ of $D$, with multiplicity. Then $D\in\mathcal D_P(\lambda)$ by the same count argument, and $\mathrm{pr}_1(\lambda)$ contains $0$ exactly once. By tightness, $\mathrm{pr}_1(\lambda)$ is a permutation of $\mathrm{range}(b)$, so $\lambda$ consists of symbols $(k,y_k)$, $k<b$, each once, with $y_k<2$. With $z(k)=y_k$, $\lambda$ is a permutation of $\mathrm{lw}_b(z)$, and pairedness depends only on the multiset of ports.
\end{proof}

\begin{lemma}\label{hd-lem:surfacefill}
Assume $h\ge1$ and $\mathrm{Tight}_P(\mathrm{pr}_1,b)$, and let $R$ be a multiset of placed tiles.
\begin{enumerate}
\item If $R$ is a surface, there is a setting $y$ with $(y,(R_i)_i)\in\mathrm{Fill}_P(h,w,x)$.
\item If $(y,(R_i)_i)\in\mathrm{Fill}_P(h,w,x)$ for some $y$, then $R$ is a surface.
\item The map $R\mapsto(R_i)_i$ is injective. Every family $D$ occurring in a filling is $(R_i)_i$ for some $R$. The setting of a filling is determined by its family of multisets.
\item $\sum_i\overline\kappa_P(R_i)=\kappa^{\mathrm{fr}}(R)$ and $\sum_i|R_i|=|R|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $i$. By Lemma~\ref{hd-lem:gpinj} and global pairedness:
\begin{itemize}
\item for $k<h^3$, the port $((k,y),1)$ occurs in the ports of $R_i$ as often as $(\mathrm{inp}(i,k,y),1)$ occurs globally, which is $[y=\mathrm{bit}_k(\mathrm{in}_x(i))]$, the count of $(\mathrm{inp}(i,k,y),0)$ in the outer vertex;
\item edge ports $(e,\epsilon)$ of $R_i$ correspond to $(\mathrm{inn}(i,e),\epsilon)$ and are balanced.
\end{itemize}
As $0<h^3$ ($h\ge1$) and placed tiles have $y<2$, Lemma~\ref{hd-lem:localdiag}(2) gives $z_i$ with $R_i\in\mathcal D_P(\mathrm{lw}_b(z_i))$. Put $y(i,\rho,q)=z_i(\mathrm{pos}(\rho,q))$. We check $z_i(k)=\xi_i(k)$ for $k<b$, using Lemma~\ref{hd-lem:positions}.
\begin{itemize}
\item For $k<h^3$ this is the count above.
\item For $k=\mathrm{pos}(\rho,q)$ it is the definition of $y$.
\item Let $k=\mathrm{pos}(\rho,2w-1-q)$. The port $((k,z_i(k)),1)$ of $R_i$ has, with $j=\mathrm{nb}(i,\rho)$, the global image
\[
    (\mathrm{rib}(j,\mathrm{pos}(\rho,q),z_i(k)),0).
\]
Its mate occurs globally. By Lemma~\ref{hd-lem:gpinj} it is the image of the port $((\mathrm{pos}(\rho,q),z_i(k)),1)$ of $R_j$, so $z_j(\mathrm{pos}(\rho,q))=z_i(k)$ by Lemma~\ref{hd-lem:localdiag}(1). That is, $\xi_i(k)=y(j,\rho,q)=z_i(k)$.
\end{itemize}

(2) It suffices to check, for every global port $d'$, that $d'$ and its mate occur equally often in the net. Using Lemma~\ref{hd-lem:gpinj}, Lemma~\ref{hd-lem:localdiag}(1) and Lemma~\ref{hd-lem:positions}:
\begin{itemize}
\item Symbols $\mathrm{inp}$: the count of $(\mathrm{inp}(i,k,y),1)$ is $[\xi_i(k)=y]=[\mathrm{bit}_k(\mathrm{in}_x(i))=y]$, the count of $(\mathrm{inp}(i,k,y),0)$ in the outer vertex.
\item Symbols $\mathrm{inn}$ are balanced locally.
\item For $q<w$, the count of $(\mathrm{rib}(j,\mathrm{pos}(\rho,q),y'),1)$ is $[y(j,\rho,q)=y']$. With $j=\mathrm{nb}(i,\rho)$, the count of $(\mathrm{rib}(j,\mathrm{pos}(\rho,q),y'),0)$ is that of $((\mathrm{pos}(\rho,2w-1-q),y'),1)$ in $R_i$, namely $[\xi_i(\mathrm{pos}(\rho,2w-1-q))=y']=[y(j,\rho,q)=y']$.
\end{itemize}
All other global ports (for instance $\mathrm{inp}(i,k,y)$ with $k\ge h^3$, or $\mathrm{rib}(j,k',y')$ with $k'$ not of the form $\mathrm{pos}(\rho,q)$, $q<w$) occur on neither side.

(3) A placed tile is $(i,t)$, so $R$ is determined by its parts. Given a filling $(y,D)$, every tile of $D_i$ has leg ports $((k,y'),1)$ with $k<b$ and $y'=\xi_i(k)<2$ by Lemma~\ref{hd-lem:localdiag}(1), so $(i,t)$ is placed. The setting is determined by the leg ports at the positions $\mathrm{pos}(\rho,q)$ of $D_i$, by Lemma~\ref{hd-lem:positions}.

(4) This is immediate.
\end{proof}

\begin{lemma}[Colourings of a disc]\label{hd-lem:colours}
Let $\lambda=(l_0,\dots,l_{b-1})$ be a list of leg symbols, and let $G$ be a net with $\mathrm{Disc}(\lambda,G)$. Let $f$ be a map from symbols to $\mathbb F_2$ whose sum over the entries of each vertex of $G$ is $0$. Then there is $\varphi$ from ports to $\mathbb F_2$ such that:
\begin{itemize}
\item $f(e)=\varphi(d)+\varphi(d^\vee)$ for every $d=(e,\epsilon)\in\partial G$;
\item every vertex of $G$ turns under $\varphi$;
\item for $k<b$, $\varphi((l_k,1))=\sum_{j<k}f(l_j)$ and $\varphi((l_k,0))=\sum_{j\le k}f(l_j)$.
\end{itemize}
\end{lemma}

\begin{proof}
Put $G'=o(\lambda)+G$, which is paired. Let $f'(e)=f(e)$ if $(e,1)\in\partial G'$, and $f'(e)=0$ otherwise; by pairedness, $f'=f$ on all symbols of $\partial G'$. We show that $f'$ is a cycle of $G'$.
\begin{itemize}
\item The support condition holds by pairedness.
\item The vertices of $G$ have even sums by hypothesis.
\item For the outer vertex, write $\sum_{d\in\partial G'}f(\text{symbol of }d)=\sum_{d}\bigl(u(d)+u(d^\vee)\bigr)$, where $u(d)=f(\text{symbol of }d)$ if $d$ has side $1$ and $u(d)=0$ otherwise. Since $\partial G'$ is invariant under mates, this equals $2\sum_du(d)=0$. Subtracting the sums over the vertices of $G$ leaves the sum over $o(\lambda)$, which is therefore $0$.
\end{itemize}
By condition (v) of $\mathrm{Disc}$, $f'$ is a boundary of $G'$: there is $\varphi$ with $f'(e)=\varphi(d)+\varphi(d^\vee)$ on $\partial G'$ such that all vertices of $G'$ turn.

If $b=0$ this already suffices. Assume $b>0$. At $d=(l_k,0)$ this gives $\varphi((l_k,0))=\varphi((l_k,1))+f(l_k)$. The outer vertex $((l_{b-1},0),\dots,(l_0,0))$ turns, which means $\varphi((l_{k-1},0))=\varphi((l_k,1))$ for $1\le k<b$, and $\varphi((l_0,1))=\varphi((l_{b-1},0))=:c$. By induction on $k$,
\[
\varphi((l_k,1))=c+\sum_{j<k}f(l_j)\quad\text{and}\quad\varphi((l_k,0))=c+\sum_{j\le k}f(l_j).
\]
Replacing $\varphi$ by $\varphi+c$ preserves $f(e)=\varphi(d)+\varphi(d^\vee)$ and the turning of vertices (characteristic $2$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hd-thm:surface}]
\emph{Value.} By Lemma~\ref{hd-lem:surfacefill}, $R\mapsto(y_R,(R_i)_i)$ is a bijection from surfaces to $\mathrm{Fill}_P(h,w,x)$, where $y_R$ is the setting of (1), unique by (3). Under this bijection the weights $\mathrm{wt}(\sum_i\overline\kappa_P(R_i))=\mathrm{wt}(\kappa^{\mathrm{fr}}(R))$ agree. Finitary sums are invariant under bijections of the index sets.

Now let $R$ be a surface, and fix a setting $y$ with $(y,(R_i))\in\mathrm{Fill}_P(h,w,x)$. By goodness, for each $i$ we have $|R_i|\le M$ and
\[
    \mathrm{Disc}(\mathrm{lw}_b(\xi_i),\{\pi_P(t)\}_{t\in R_i}).
\]

(1) Every element of $\partial G_R$ is some $g_i(d)$. By Lemma~\ref{hd-lem:gpinj} its multiplicity is that of $d$ in the ports of $R_i$, which is at most $1$ by condition (ii) of $\mathrm{Disc}$.

(3) If $R'\le R$, $R'\ne0$ and $G_{R'}$ is paired, then $R+mR'$ is a surface for every $m$, because pairedness is additive. By Lemma~\ref{hd-lem:surfacefill}(1),(4) and goodness, $|R+mR'|=\sum_i|(R+mR')_i|\le2^hM$, which fails for $m=2^hM+1$ as $|R+mR'|\ge m$.

(4) Lemma~\ref{hd-lem:surfacefill}(4) and $\mathrm{Size}_P(h,w,V)$ give $|R|=\sum_i|R_i|\le2^hV$.

(2) For $i<2^h$ and $k<b$ let $\omega_i(k)$ be the global symbol of $g_i(((k,\xi_i(k)),1))$, and for $k\le b$ let
\[
S_{i,k}(f)=\sum_{j<k}f(\omega_i(j)),
\]
a linear form on $\mathbb F_2^{\mathcal W}$. Define $\Lambda$ with the $2^hh$ coordinates
\[
\Lambda_{i,\rho}(f)=S_{\mathrm{nb}(i,\rho),\mathrm{pos}(\rho,0)}(f)-S_{i,\mathrm{pos}(\rho,2w)}(f)\qquad(i<2^h,\ \rho<h).
\]
Let $f$ be a cycle of $G_R$ with $\Lambda f=0$, and write $j=\mathrm{nb}(i,\rho)$.

\emph{Step 1.} For $\rho<h$ and $p\le w$,
\[
    S_{j,\mathrm{pos}(\rho,p)}(f)=S_{i,\mathrm{pos}(\rho,2w-p)}(f).
\]
For $p=0$ this is $\Lambda f=0$. For the step from $p<w$ to $p+1$, Lemma~\ref{hd-lem:positions} gives
\[
\omega_j(\mathrm{pos}(\rho,p))=\mathrm{rib}(j,\mathrm{pos}(\rho,p),y(j,\rho,p))=\omega_i(\mathrm{pos}(\rho,2w-1-p)).
\]
As $\mathrm{pos}(\rho,2w-p)=\mathrm{pos}(\rho,2w-1-p)+1$, this gives
\[
S_{j,\mathrm{pos}(\rho,p+1)}(f)-S_{j,\mathrm{pos}(\rho,p)}(f)=S_{i,\mathrm{pos}(\rho,2w-p)}(f)-S_{i,\mathrm{pos}(\rho,2w-1-p)}(f).
\]

\emph{Step 2.} For each $i$, let $f_i(l)$ be $f$ of the global symbol of $g_i((l,1))$, and $f_i(l)=0$ for leg symbols $l=(k,y)$ with $k\ge b$ (no tile of $R_i$ has such ports). For a placed tile $(i,t)\in R$, the symbols of $g_i(d)$ and $g_i((\text{symbol of }d,1))$ agree, so the sum of $f_i$ over $\pi_P(t)$ is that of $f$ over $g_i(\pi_P(t))$, which is $0$. Lemma~\ref{hd-lem:colours}, applied to $R_i$ with $\lambda=\mathrm{lw}_b(\xi_i)$, gives $\varphi_i$ with
\[
\varphi_i(((k,\xi_i(k)),1))=S_{i,k}(f)\quad\text{and}\quad\varphi_i(((k,\xi_i(k)),0))=S_{i,k+1}(f)\qquad(k<b).
\]

\emph{Step 3.} Define $\psi$ on global ports by
\begin{gather*}
\psi((\mathrm{inp}(i,k,y),\epsilon))=\psi((\mathrm{rib}(i,k,y),\epsilon))=\varphi_i(((k,y),\epsilon)),\\
\psi((\mathrm{inn}(i,e),\epsilon))=\varphi_i((e,\epsilon)).
\end{gather*}
We claim $\psi(g_i(d))=\varphi_i(d)$ and $\psi(g_i(d)^\vee)=\varphi_i(d^\vee)$ for every port $d$ of a tile of $R_i$. This is clear in the first three cases of the definition of $g_i$.

In the fourth case, $d=((k,\beta),1)$ with $k=\mathrm{pos}(\rho,2w-1-p)$, $p<w$, and
\[
    \beta=\xi_i(k)=y(j,\rho,p)=\xi_j(\mathrm{pos}(\rho,p)).
\]
Then $g_i(d)=(\mathrm{rib}(j,\mathrm{pos}(\rho,p),\beta),0)$, and by Steps 2 and 1:
\begin{align*}
\psi(g_i(d))&=\varphi_j(((\mathrm{pos}(\rho,p),\beta),0))=S_{j,\mathrm{pos}(\rho,p+1)}(f)=S_{i,k}(f)=\varphi_i(d),\\
\psi(g_i(d)^\vee)&=S_{j,\mathrm{pos}(\rho,p)}(f)=S_{i,\mathrm{pos}(\rho,2w-p)}(f)=S_{i,k+1}(f)=\varphi_i(d^\vee).
\end{align*}

Hence, for $d'=g_i(d)\in\partial G_R$,
\[
    f(\text{symbol of }d')=f_i(\text{symbol of }d)=\varphi_i(d)+\varphi_i(d^\vee)=\psi(d')+\psi(d'^\vee).
\]
Each vertex $g_i(\pi_P(t))$ turns under $\psi$, because $\pi_P(t)$ turns under $\varphi_i$, and $\psi\circ g_i=\varphi_i$ and $\psi\circ{}^\vee\circ g_i=\varphi_i\circ{}^\vee$ on its entries. So $f$ is a boundary of $G_R$.
\end{proof}

\subsubsection{A universal system}\label{hd-sec:universal}

For each $h$ we build a single system $U_h$. Its node inputs $\mathrm{in}_x(i)$ can be chosen to describe an arbitrary counted tile set of the relevant size, and its solutions are then exactly the surfaces of that tile set (\S\ref{hd-sec:surface}). Throughout, $h\ge25$; ports, pairedness, counters and weights are as in \S\ref{hd-sec:packvalue} and Definition~\ref{def:r-counter}, and the two notions of weight agree.

\paragraph{Fields and codes.}
For $u,c,j\in\mathbb N$ put
\[
\mathrm{fd}(u,c,j)=\bigl\lfloor u/2^{\,h+3h(8j+c)}\bigr\rfloor\bmod2^{3h}.
\]
For $a\in\mathbb N$ write $a=\mathrm{nd}(a)+2^{3h}\mathrm{pv}(a)+2^{6h}\mathrm{rw}(a)$ with $\mathrm{nd}(a),\mathrm{pv}(a)<2^{3h}$ (respectively the node number, the preceding index and the value of the node input). Put
\[
\mathrm{it}(u,p,i)=i+2^{3h}p+2^{6h}u,\qquad\mathrm{lk}(u,n)=2(n+2^{3h}u),\qquad\mathrm{sh}(i,c)=\bigl((i+c)\bmod2^h\bigr)+2^h\lfloor c/2^h\rfloor .
\]
Since $2^h+1<2^{3h}$, the map $(u,p,i)\mapsto\mathrm{it}(u,p,i)$ on triples with $p,i\le2^h$ is injective and inverted by $(\mathrm{rw},\mathrm{pv},\mathrm{nd})$. The map $(u,n)\mapsto\mathrm{lk}(u,n)$ on pairs with $n\le2^h+1$ is injective, and its values are even. Put
\begin{gather*}
\mathrm{td}(u,i)=\min(3,\mathrm{fd}(u,0,1))\text{ if }i<2^h,\qquad\mathrm{td}(u,i)=0\text{ otherwise};\\
\mathrm{iw}(u,k)=(u\bmod2^h)+2^h\cdot3\bigl(2k+\mathrm{bit}_k(u)\bigr).
\end{gather*}

\begin{definition}\label{hd-def:universal}
The system $U_h$ is given as follows.
\begin{itemize}
\item $a$ is \emph{valid} if $\mathrm{rw}(a)<2^{h^3}$, $\mathrm{pv}(a)\le\mathrm{nd}(a)$, and either $\mathrm{nd}(a)=2^h$, or $\mathrm{nd}(a)<2^h$ and $\mathrm{fd}(\mathrm{rw}(a),0,0)=1$.
\item $\mathrm{key}(a)=a$.
\end{itemize}
The item port datum is as follows. Write $u=\mathrm{rw}(a)$ and $i=\mathrm{nd}(a)$.
\begin{itemize}
\item $\mathrm{deg}(a)=\mathrm{td}(u,i)+2$.
\item $\mathrm{word}(a,0)=\mathrm{lk}(u,\mathrm{pv}(a))$, with side $0$; $\mathrm{word}(a,1)=\mathrm{lk}(u,i+1)$, with side $1$.
\item For $j\ge2$: $\mathrm{word}(a,j)=2\,\mathrm{sh}(i,\mathrm{fd}(u,1,j-2))+1$, with side $[\mathrm{fd}(u,2,j-2)=1]$.
\item $\mathrm{plus}(a,j)=\mathrm{fd}(u,3,j)$ and $\mathrm{minus}(a,j)=\mathrm{fd}(u,4,j)$ if $i<2^h$; both are $0$ otherwise.
\end{itemize}
The node port datum of $u$ is as follows.
\begin{itemize}
\item $\mathrm{deg}(u)=h^3+2$.
\item $\mathrm{word}(u,0)=\mathrm{lk}(u,2^h+1)$, with side $0$; $\mathrm{word}(u,1)=\mathrm{lk}(u,0)$, with side $1$.
\item For $j\ge2$: $\mathrm{word}(u,j)=2\,\mathrm{iw}(u,j-2)+1$, with side $0$.
\item $\mathrm{plus}(u,j)=\mathrm{fd}(u,5,j)$ and $\mathrm{minus}(u,j)=\mathrm{fd}(u,6,j)$.
\end{itemize}
\end{definition}

Write $\mathrm{cn}(u,c)$ for the counter with $\mathrm{cn}(u,c)_j=\mathrm{fd}(u,c,j)-\mathrm{fd}(u,c+1,j)$ for $j<h$ and $0$ for $j\ge h$. Then:
\begin{itemize}
\item the node counter of $u$ is $\mathrm{cn}(u,5)$;
\item the item counter of $a$ is $\mathrm{cn}(\mathrm{rw}(a),3)$ if $\mathrm{nd}(a)<2^h$, and $0$ otherwise.
\end{itemize}
Fix $x$ and put $\mathcal T=\{\mathrm{in}_x(i):i<2^h\}$. Since $\mathrm{in}_x(i)\bmod2^h=i$, we have $|\mathcal T|=2^h$, and $\mathcal T\subseteq[2^{h^3})$.

\begin{lemma}[Fits]\label{hd-lem:ufits}
There is $K_0\ge4$ such that $\mathrm{Fits}(U_h;h,n,K_0,V)$ holds for all $h\ge25$, $n\ge2$ and $V\ge h^4$.
\end{lemma}

\begin{proof}
\proofstep{Bounds}
\begin{itemize}
\item Item degrees are $\le5\le V$, and node degrees are $h^3+2\le V$.
\item All fields are $<2^{3h}\le2^{h^2}$, which bounds $\mathrm{plus}$ and $\mathrm{minus}$.
\item Let $a$ be valid. Then $\mathrm{nd}(a)\le2^h$, $\mathrm{pv}(a)\le2^h$ and $\mathrm{rw}(a)<2^{h^3}$. So $a<2^{6h+h^3}\le2^{h^4}$, and $\mathrm{key}(a)=a<2^{h^4}\le2^{h^{K_0}}$.
\item The words $\mathrm{lk}(u,n)$ with $u<2^{h^3}$ and $n\le2^h+1$ are $<2^{3h+h^3+1}$.
\item $\mathrm{sh}(i,c)\le2^h+c<2^{3h+1}$ for $c<2^{3h}$.
\item $\mathrm{iw}(u,k)<2^h(6h^3+4)$ for $k<h^3$.
\end{itemize}
All these are $<2^{h^4}$.

\emph{Circuits.} Fix $L\ge\max(h,2)$. The parameters $0,1,2,3,4,5,6,8$, $h$, $3h$, $6h$, $h^3+2$, $2^h$, $2^h+1$, $2^{3h}$, $2^{6h}$, $2^{h^3}$ are $\le2^{h^3}<2^{L^4}$, hence $4$-bounded. We use the operations of Lemma~\ref{hd-lem:closure}:
\begin{itemize}
\item $\mathrm{nd},\mathrm{pv},\mathrm{rw}$, $u\bmod2^h$ and $\lfloor c/2^h\rfloor$ are constant shifts and reductions;
\item $\mathrm{it}$, $\mathrm{lk}$, $\mathrm{sh}$ and the case distinctions on $j\in\{0,1\}$ use $+$, $\dot-$, $\cdot$, comparisons and selection.
\end{itemize}
Each summation index $p<L$ is a $1$-bounded constant and a permitted shift. Lemma~\ref{hd-lem:closure}(4) with $P=L$ gives the two operations with variable position
\begin{gather*}
\mathrm{bit}_k(u)=\bigvee_{p<L}\bigl([p=k]\wedge[\lfloor u/2^p\rfloor\bmod2=1]\bigr),\\
\mathrm{fd}(u,c,j)=\sum_{p<L}[p=h+3h(8j+c)]\cdot\bigl(\lfloor u/2^p\rfloor\bmod2^{3h}\bigr),
\end{gather*}
valid for $u<2^L$. Indeed, for $p\ge L$ both $\mathrm{bit}_p(u)$ and $\lfloor u/2^p\rfloor$ vanish. So every component of $U_h$ is given by one fixed expression in the arguments and these constants, the same for all $h,n,L$, of fixed nesting depth. As in the proof of Theorem~\ref{hd-thm:packclaim}, there is an absolute $K_0\ge4$ such that every component is $K_0$-bounded on $D_L$ for all $L\ge\max(h,2)$. All gates have fan-in $\le2\le n$. This is $\mathrm{Fast}(h,n,K_0;\cdot)$.
\end{proof}

\begin{lemma}[Solutions are chains]\label{hd-lem:chains}
For a set $X$ of pairs $(u,i)$ with $u\in\mathcal T$, $i<2^h$ and $\mathrm{fd}(u,0,0)=1$, put
\[
X^+=X\cup\{(u,2^h):u\in\mathcal T\},\qquad \mathrm{run}(X)=\{\mathrm{it}(u,\mathrm{pr}_X(u,i),i):(u,i)\in X^+\}.
\]
Here $\mathrm{pr}_X(u,i)=1+\max\{m<i:(u,m)\in X\}$, and $\mathrm{pr}_X(u,i)=0$ if this set is empty.
\begin{enumerate}
\item $\mathrm{run}(X)$ consists of valid elements, $X\mapsto\mathrm{run}(X)$ is injective, and $|\mathrm{run}(X)|=|X|+2^h$.
\item Let $R$ be a finite set of valid elements. Then the ports of the nodes $\mathrm{in}_x(i)$ ($i<2^h$) and of the items of $R$ with even words are paired if and only if $R=\mathrm{run}(X)$ for some $X$ as above.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $(u,i)\in X^+$ and $p=\mathrm{pr}_X(u,i)\le i\le2^h$. Then $a=\mathrm{it}(u,p,i)$ has $(\mathrm{rw},\mathrm{pv},\mathrm{nd})(a)=(u,p,i)$, and it is valid by the hypotheses on $X$. Since $(\mathrm{rw},\mathrm{nd})$ recovers $(u,i)$, the map $(u,i)\mapsto a$ is injective. Moreover
\[
    X=\{(\mathrm{rw}(a),\mathrm{nd}(a)):a\in\mathrm{run}(X),\ \mathrm{nd}(a)<2^h\}.
\]

(2) The ports with even words are $(\mathrm{lk}(u,\mathrm{pv}(a)),0)$ and $(\mathrm{lk}(u,\mathrm{nd}(a)+1),1)$ for $a\in R$ with $u=\mathrm{rw}(a)$, and $(\mathrm{lk}(u,2^h+1),0)$ and $(\mathrm{lk}(u,0),1)$ for $u\in\mathcal T$. Since valid $a$ have $\mathrm{pv}(a)\le\mathrm{nd}(a)\le2^h$, and $\mathrm{lk}$ is injective on pairs with second entry $\le2^h+1$, pairedness means the following.

Fix $u$ and consider the directed graph $\Gamma_u$ on $\{0,\dots,2^h+1\}$ with one edge $\mathrm{pv}(a)\to\mathrm{nd}(a)+1$ for each $a\in R$ with $\mathrm{rw}(a)=u$. Distinct such $a$ give distinct edges, by injectivity of $\mathrm{it}$. Then, for every $u$ and every vertex $m$,
\[
\mathrm{in}_{\Gamma_u}(m)+[u\in\mathcal T,\ m=0]=\mathrm{out}_{\Gamma_u}(m)+[u\in\mathcal T,\ m=2^h+1].\tag{$*$}
\]
Every edge goes from a smaller to a larger vertex.
\begin{itemize}
\item If $u\notin\mathcal T$ and $\Gamma_u$ has an edge, the smallest vertex with an edge has out-degree $>0$ and in-degree $0$, contradicting $(*)$.
\item Let $u\in\mathcal T$. The vertex $0$ has in-degree $0$, so out-degree $1$ by $(*)$. Starting at $0$, follow edges: every vertex $m\ne2^h+1$ reached along an edge has in-degree $\ge1$, hence out-degree $\ge1$ by $(*)$. Since edges increase, this traces a path $0=m_0<m_1<\dots<m_r=2^h+1$. Removing the path edges and the two bracket terms lowers in- and out-degree by $1$ at each internal vertex, and at $0$ and $2^h+1$ the lost out- resp.\ in-degree offsets the dropped bracket; so the remaining graph has $\mathrm{in}=\mathrm{out}$ everywhere, hence no edges by the previous item. Thus the edges of $\Gamma_u$ are exactly the path.
\end{itemize}
The corresponding items are $\mathrm{it}(u,m_s,m_{s+1}-1)$. Validity forces $m_{s+1}-1<2^h$, with $\mathrm{fd}(u,0,0)=1$, for $s<r-1$. Put $X=\{(u,m_{s+1}-1):u\in\mathcal T,\ s<r-1\}$; then $R=\mathrm{run}(X)$, because $m_s=\mathrm{pr}_X(u,m_{s+1}-1)$. Conversely, for $R=\mathrm{run}(X)$ each $\Gamma_u$ ($u\in\mathcal T$) is the path through $0$, the $i+1$ with $(u,i)\in X$, and $2^h+1$, and $\Gamma_u$ is empty for $u\notin\mathcal T$. So $(*)$ holds.
\end{proof}

\paragraph{Numbering a tile set.}
Let $w\in\mathbb N$ with $b=b_{h,w}\le2^h$, and let $P$ be a counted tile set with $\mathrm{Fits}_P(b,h,h)$. Call a tile $t$ \emph{placeable} if every leg port $((k,y),\epsilon)$ of $t$ has $k<b$ and $y<2$, so that the placed tiles of \S\ref{hd-sec:surface} are the $(i,t)$ with $t$ placeable. Since $|T_P|\le2^h$, there is an injection $\iota$ from the placeable tiles to $[2^h)$.

The set $E^\circ$ of edge symbols occurring in ports of tiles has $|E^\circ|\le3|T_P|\le3\cdot2^h$. Fix $\nu:E_P\to[3\cdot2^h)$ injective on $E^\circ$ and zero outside it. Assign to global symbols with $i<2^h$ the numbers
\begin{gather*}
\mathrm{enc}(\mathrm{inp}(i,k,y))=i+2^h\cdot3(2k+y),\qquad\mathrm{enc}(\mathrm{rib}(i,k,y))=i+2^h(3(2k+y)+1),\\
\mathrm{enc}(\mathrm{inn}(i,e))=i+2^h(3\nu(e)+2).
\end{gather*}
Restricted to symbols with $k<2^h$, $y<2$ and $e\in E^\circ$, this is injective: reduce modulo $2^h$, then modulo $3$, then use $y<2$ and $\nu$ injective. Its values are then below $2^h\cdot2^{h+4}\le2^{3h}$. All symbols of ports of placed tiles and of $o(\mathrm{in}_x)$ are of this kind, since $h^3\le b\le2^h$. For a placeable $t$ and a port $d$ of $t$, the symbol of $g_0(d)$ is of this kind, and for every $i<2^h$:
\[
\bigl(\mathrm{sh}(i,\mathrm{enc}(\text{symbol of }g_0(d))),\ \text{side of }g_0(d)\bigr)=\bigl(\mathrm{enc}(\text{symbol of }g_i(d)),\ \text{side of }g_i(d)\bigr).\tag{$\dagger$}
\]
Indeed, the side of $g_i(d)$ does not depend on $i$. In the first three cases of the definition of $g_i$ the symbol has node coordinate $i$, so its code is $i+2^hz$ with $z$ independent of $i$, and $\mathrm{sh}(i,2^hz)=i+2^hz$. In the fourth case the code of $g_0(d)$ is $(2^\rho\bmod2^h)+2^hz$, and $\mathrm{sh}(i,\cdot)$ of it is $\mathrm{nb}(i,\rho)+2^hz$.

\begin{lemma}[Input]\label{hd-lem:uinput}
There is $x$ such that, for all $i<2^h$, $u_i=\mathrm{in}_x(i)$ satisfies the following.
\begin{itemize}
\item $\mathrm{fd}(u_i,0,0)=1$ if and only if $i=\iota(t)$ for some placeable $t$.
\item $\mathrm{cn}(u_i,5)=\sigma_P$.
\item If $i=\iota(t)$, with $\pi_P(t)=(d_0,\dots,d_{m-1})$, then:
\begin{itemize}
\item $\mathrm{fd}(u_i,0,1)=m$;
\item for $j<m$, $\mathrm{fd}(u_i,1,j)$ is the code of the symbol of $g_0(d_j)$, and $\mathrm{fd}(u_i,2,j)$ is its side;
\item $\mathrm{cn}(u_i,3)=\kappa_P(t)$.
\end{itemize}
\end{itemize}
\end{lemma}

\begin{proof}
Let $F(i,c,j)<2^{3h}$ ($c<8$, $j<h$) be the prescribed values:
\begin{itemize}
\item $F(i,0,0)=[i=\iota(t)\text{ for some placeable }t]$; and, if $i=\iota(t)$, $F(i,0,1)=m$, and $F(i,1,j)$, $F(i,2,j)$ for $j<m$ are the code of the symbol and the side of $g_0(d_j)$;
\item when $i=\iota(t)$, $F(i,3,j),F(i,4,j)$ are the positive and negative parts of $\kappa_P(t)(j)$;
\item $F(i,5,j),F(i,6,j)$ are those of $\sigma_P(j)$;
\item the unspecified values are $0$.
\end{itemize}
These are $<2^{3h}$ because $m\le3$, codes are $<2^{3h}$, and $|\kappa_P(t)(j)|,|\sigma_P(j)|\le2^h$. Put
\[
    x(i)=\sum_{c<8,\,j<h}F(i,c,j)\,2^{3h(8j+c)}<2^{24h^2}.
\]
Then $i+2^hx(i)<2^{h+24h^2}\le2^{h^3}$ as $h\ge25$, so $\mathrm{in}_x(i)=i+2^hx(i)$ and $\mathrm{fd}(\mathrm{in}_x(i),c,j)=F(i,c,j)$. The counter identities use $\kappa_P(t)(j)=\sigma_P(j)=0$ for $j\ge h$ (Definition~\ref{def:r-fits}). Extend $x$ by zero for $i\ge2^h$.
\end{proof}

\begin{theorem}[Universal system]\label{hd-thm:universal}
Let $h\ge25$, $w\in\mathbb N$ with $b_{h,w}\le2^h$, $V\in\mathbb N$, and let $P$ be a counted tile set with $\mathrm{Fits}_P(b_{h,w},h,h)$ and $\mathrm{Size}_P(h,w,V)$. For $x$ as in Lemma~\ref{hd-lem:uinput}:
\begin{enumerate}
\item $U_h(h;x)=\mathrm{val}_P(h,w,x)$;
\item every solution $R$ of $U_h$ has $|R|\le2^h(V+1)$.
\end{enumerate}
Moreover, with $C=4$, for every $B$ there is $K$ such that for all sufficiently large $t$, with $h=16^t$, for every $w\le h^B$ there is a system $U$ with $\mathrm{Fits}(U;h,2^t,K,h^{B+C})$ such that, for every counted tile set $P$ with $\mathrm{Fits}_P(b_{h,w},h,h)$ and $\mathrm{Size}_P(h,w,h^B)$, there is $x$ with $\mathrm{Small}(U;h,h^{B+C},x)$ and $U(h;x)=\mathrm{val}_P(h,w,x)$.
\end{theorem}

\begin{proof}
Let $e(i,t)=(\mathrm{in}_x(\iota(t)),i)$ for placed tiles $(i,t)$. By Lemma~\ref{hd-lem:uinput}, $e$ is a bijection from placed tiles onto the pairs $(u,i)$ with $u\in\mathcal T$, $i<2^h$ and $\mathrm{fd}(u,0,0)=1$. Injectivity uses $\mathrm{in}_x(j)\bmod2^h=j$. For a finite set $Y$ of placed tiles put $\mathrm{run}(Y)=\mathrm{run}(e(Y))$.

\emph{Ports.} Let $Y$ be such a set, and $a=\mathrm{it}(u,p,i)\in\mathrm{run}(Y)$.
\begin{itemize}
\item If $i=2^h$, then $a$ has no odd words and counter $0$.
\item If $i<2^h$, then $(u,i)=e(i,t)$ with $(i,t)\in Y$. By Lemma~\ref{hd-lem:uinput} and $(\dagger)$, the ports of $a$ with odd words are the $(2\,\mathrm{enc}(\text{symbol of }d')+1,\text{side of }d')$ for $d'\in g_i(\pi_P(t))$, and its counter is $\kappa_P(t)$.
\end{itemize}
The ports of the node $\mathrm{in}_x(i)$ with odd words are $(2\,\mathrm{enc}(\mathrm{inp}(i,k,\mathrm{bit}_k\mathrm{in}_x(i)))+1,0)$ for $k<h^3$, as $\mathrm{in}_x(i)\bmod2^h=i$. These are the ports of $o(\mathrm{in}_x)$ at node $i$, numbered via $\mathrm{enc}$. The counter of every node is $\sigma_P$.

Pairedness can be checked separately on even and on odd words. Since $\mathrm{enc}$ is injective on the symbols involved, the odd part is paired if and only if $o(\mathrm{in}_x)+G_Y$ is paired, that is, if and only if $Y$ (as a multiset) is a surface. Also
\[
    \Sigma_x(\mathrm{run}(Y))=2^h\sigma_P+\sum_{(i,t)\in Y}\kappa_P(t)=\kappa^{\mathrm{fr}}(Y).
\]

With Lemma~\ref{hd-lem:chains}, the solutions of $U_h$ are exactly the sets $\mathrm{run}(Y)$ with $Y$ a surface that is a set and $\kappa^{\mathrm{fr}}(Y)\ge0$, and $Y\mapsto\mathrm{run}(Y)$ is injective.

\emph{Surfaces are sets.} The hypotheses of Theorem~\ref{hd-thm:surface} hold with $M=2^h$ (Definition~\ref{def:r-fits}). Suppose a surface $R$ contains $(i,t)$ twice. If $\pi_P(t)$ is empty, then $\{(i,t)\}\le R$ is paired, contradicting Theorem~\ref{hd-thm:surface}(3). Otherwise $g_i$ of its first port occurs twice in $\partial G_R$, contradicting Theorem~\ref{hd-thm:surface}(1). So surfaces are sets of placed tiles, of which there are finitely many.

(1) As $\mathrm{weight}(\kappa^{\mathrm{fr}}(Y))=0$ unless $\kappa^{\mathrm{fr}}(Y)\ge0$, the above and Theorem~\ref{hd-thm:surface} give
\[
U_h(h;x)=\sum_{\substack{Y\text{ surface}\\\kappa^{\mathrm{fr}}(Y)\ge0}}\mathrm{weight}(\kappa^{\mathrm{fr}}(Y))=\textstyle\sum^{\mathrm f}_{Y\text{ surface}}\mathrm{wt}(\kappa^{\mathrm{fr}}(Y))=\mathrm{val}_P(h,w,x).
\]

(2) A solution is $\mathrm{run}(Y)$ with $\kappa^{\mathrm{fr}}(Y)\ge0$, so $|\mathrm{run}(Y)|=|Y|+2^h\le2^hV+2^h$ by Theorem~\ref{hd-thm:surface}(4).

\emph{(Univ).} Take $C=4$; given $B$, take $K=K_0$ from Lemma~\ref{hd-lem:ufits}. Let $t$ be so large that $h=16^t\ge25$ and $h^{B+4}\le2^h$. Let $w\le h^B$. Then
\[
b_{h,w}=h^3+2hw\le3h^{B+3}\le h^{B+4}\le2^h .
\]
Lemma~\ref{hd-lem:ufits} with $n=2^t\ge2$ and $V=h^{B+4}\ge h^4$ gives $\mathrm{Fits}(U_h;h,2^t,K,h^{B+4})$. For $P$ with $\mathrm{Fits}_P(b_{h,w},h,h)$ and $\mathrm{Size}_P(h,w,h^B)$, take $x$ as in Lemma~\ref{hd-lem:uinput}. Then $U_h(h;x)=\mathrm{val}_P(h,w,x)$. For every solution $R$, $\mathrm{key}$ is injective on $R$, and every item has degree $\le5$, so
\[
\sum_{a\in R}(\mathrm{deg}(a)+1)\le6\cdot2^h(h^B+1)\le2^hh^{B+4}.
\]
This is $\mathrm{Small}(U_h;h,h^{B+4},x)$.
\end{proof}

\subsubsection{Narrowing a tile set to a system}\label{hd-sec:narrow}

A surface of a counted tile set is divided into pieces by Proposition~\ref{prop:dv-pieces}. Each piece, together with the list of its loose ports, becomes one item of a system, whose ports are the loose ports. Ports, nets, pairedness and loose ports are as in \S\ref{sec:r-round} and Definition~\ref{def:dv-rename}.

\paragraph{Setup.}
Fix $h,w,n,k\in\mathbb N$ and a counted tile set $P$ with
\[
2\le n\le h,\qquad b=b_{h,w}\le2^h,\qquad 69(k+2)+2\le h,\qquad\mathrm{Fits}_P(b,h,n).
\]
Use the parameter $(k,a)$ with $a=2h$ in Definition~\ref{def:dv-par}, and write $s,Q=Q_k,d$ as there, and $H=d(s+1)$ (the number called $h$ in Definition~\ref{def:dv-par}). Then
\[
d\le3h,\qquad s+1\le h/4,\qquad H\le h^2,\qquad 4Q\le2^h ,
\]
since $69(k+2)+2\le h$. In particular $h\ge140$. Write $D_j(y)=\mathrm{dig}_H(y,j)$, so that $\mathrm{vt}(y)=D_4(y)$.

Enumerate the placeable tiles (\S\ref{hd-sec:universal}) as $t_0,\dots,t_{m-1}$; then $m\le|T_P|\le2^n\le2^h$. Put $\mathrm{raw}(\tau)=\pi_P(t_\tau)$ and $\mathrm{ct}(\tau)=\kappa_P(t_\tau)$ for $\tau<m$, and $\mathrm{raw}(\tau)=()$, $\mathrm{ct}(\tau)=0$ for $\tau\ge m$.

Let $L^\circ$ be the set of global symbols $\mathrm{inp}(i,k',y)$, and $E^\bullet$ the set of the global symbols $\mathrm{rib}(i,k',y)$ and $\mathrm{inn}(i,e)$ (\S\ref{hd-sec:surface}). For $v\in\mathbb N$ write $v=i_v+2^h\tau_v$ with $i_v<2^h$, and put
\[
\beta(v)=g_{i_v}(\mathrm{raw}(\tau_v)),
\]
a list of ports over $L^\circ\sqcup E^\bullet$, with legs in $L^\circ$. Let $\lambda_x$ be the list of the symbols $\mathrm{inp}(i,k',\mathrm{bit}_{k'}\mathrm{in}_x(i))$ ($i<2^h$, $k'<h^3$), so that $o(\lambda_x)=o(\mathrm{in}_x)$ and $|\lambda_x|=2^hh^3$. A \emph{graph} for $x$ is a finite multiset $G$ of $v$ with $\tau_v<m$ for all $v\in G$, such that $o(\lambda_x)+\beta[G]$ is paired. Here $\beta[G]$ retains multiplicities. For every finite multiset $G$ of natural numbers define the counter by
\[
\kappa^{\mathrm{gr}}(G)=2^h\sigma_P+\sum_{v\in G}\mathrm{ct}(\tau_v).
\]

\begin{lemma}[Graphs]\label{hd-lem:graphs}
Let $M=2^h$ and $\gamma=2^hh$.
\begin{enumerate}
\item $\mathrm{val}_P(h,w,x)=\sum^{\mathrm f}_{G\text{ graph}}\mathrm{wt}(\kappa^{\mathrm{gr}}(G))$.
\item Every graph $G$ is a set, and $\mathrm{Surf}(\beta,G,\lambda_x,\gamma)$ holds (Definition~\ref{def:dv-surface}), with $v<2^a$ for $v\in G$.
\item If $G$ is a graph, $G'\le G$ and $\beta[G']$ is paired, then $G'=0$.
\item Assume $\mathrm{Size}_P(h,w,V)$. If $G$ is a graph with $\kappa^{\mathrm{gr}}(G)\ge0$, then $|G|\le2^hV$.
\end{enumerate}
\end{lemma}

\begin{proof}
The map $(i,t_\tau)\mapsto i+2^h\tau$ is a bijection from placed tiles onto the $v$ with $\tau_v<m$. It satisfies $\beta(i+2^h\tau)=g_i(\pi_P(t_\tau))$ and $\mathrm{ct}(\tau)=\kappa_P(t_\tau)$. Applied to multisets, it is therefore a bijection from surfaces onto graphs that carries $\kappa^{\mathrm{fr}}$ to $\kappa^{\mathrm{gr}}$. The hypotheses of Theorem~\ref{hd-thm:surface} hold with $M=2^h$, since $\mathrm{Fits}_P(b,h,n)$ includes goodness and tightness.

Now Theorem~\ref{hd-thm:surface} gives (1), (3) and (4), and the following properties of $\beta[G]$: no repeated port, and $\gamma$ handles.

A graph is a set, by the argument of the proof of Theorem~\ref{hd-thm:universal}. The remaining conditions of $\mathrm{Surf}$ hold: tiles have at most $3$ ports, ports with symbols in $L^\circ$ have side $1$, and $o(\lambda_x)+\beta[G]$ is paired.
Finally $v=i_v+2^h\tau_v<2^h\cdot2^h=2^a$.
\end{proof}

\paragraph{Codes of ports and of sets.}
Put $W=2h^2+2$ and
\[
    \langle c_0,c_1,c_2,c_3\rangle=c_0+2^Wc_1+2^{2W}c_2+2^{3W}c_3.
\]
Fix $\nu:E_P\to[3\cdot2^h)$ injective on the symbols occurring as edges in tiles of $P$ and zero on all other edge symbols. This is possible because there are at most $3|T_P|\le3\cdot2^h$ occurring edge symbols. For symbols of decorated ports (over $L^\circ\sqcup(E^\bullet\times\mathbb N\times\mathbb N)$) put
\begin{align*}
\mathrm c(\mathrm{inp}(i,k',y))&=\langle0,i,k',y\rangle,\\
\mathrm c((\mathrm{rib}(i,k',y),\alpha,\alpha'))&=\langle1+2(\alpha+2^H\alpha'),i,k',y\rangle,\\
\mathrm c((\mathrm{inn}(i,e),\alpha,\alpha'))&=\langle2+2(\alpha+2^H\alpha'),i,\nu(e),0\rangle.
\end{align*}
Call a symbol \emph{admissible} if, where applicable, $i<2^h$, $k'<2^{h+2}$, $y<2$, $\alpha,\alpha'<2^H$, and $e$ occurs in a tile.
The four base-$2^W$ digits of $\mathrm c(l)<2^{4W}$ determine every admissible symbol $l$: the least digit is zero, odd or positive even in the three cases, and in the last two it recovers $\alpha+2^H\alpha'$, hence $\alpha,\alpha'$; injectivity of $\nu$ on occurring edge symbols recovers $e$ when present. For $p=(l,\epsilon)$ with $l$ admissible put $\hat p=2\mathrm c(l)+\epsilon<2^{4W+1}\le2^{h^4}$. For $c\in\mathbb N$ let $\check c=(\lfloor c/2\rfloor,c\bmod2)$, a port over $\mathbb N$. Then $\check{\hat p}=(\mathrm c(l),\epsilon)$ and $(\check c)^\vee=\check{c'}$ for $c'=c+1-2(c\bmod2)$.

For $y\in\mathbb N$, every symbol of $\beta^\sharp(y)$ is admissible when $\tau_{\mathrm{vt}(y)}<m$ and $y<2^{5H}$. Indeed, legs of placeable tiles have $k'<b\le2^h$, and $D_j(y)<2^H$. For a finite multiset $Y$ of such $y$ let $\mathrm{net}(Y)$ be the net over $\mathbb N$ with vertices $(\check{\hat p})_{p\in\beta^\sharp(y)}$, $y\in Y$. Since renaming along an injective map preserves and reflects pairedness, repeated elements and loose ports, $\mathrm{net}(Y)$ is paired, or has no repeated port, if and only if $\beta^\sharp[Y]$ does, and
\[
    |\mathrm{loose}(\mathrm{net}(Y))|=|\mathrm{loose}(\beta^\sharp[Y])|.
\]

Put $\Omega=3Q$ and $\omega=h^4$. A number $c$ is a \emph{set code} if all of the following hold:
\begin{itemize}
\item $c<2^{\omega(\Omega+1)}$;
\item $\mathrm{dig}_\omega(c,0)\le\Omega$;
\item the digits $\mathrm{dig}_\omega(c,i+1)$, $i<\mathrm{dig}_\omega(c,0)$, are strictly increasing;
\item $\mathrm{dig}_\omega(c,i+1)=0$ for $\mathrm{dig}_\omega(c,0)\le i<\Omega$.
\end{itemize}
Its set is $\mathrm{dec}(c)=\{\mathrm{dig}_\omega(c,i+1):i<\mathrm{dig}_\omega(c,0)\}$; put $\mathrm{dec}(c)=\emptyset$ if $c$ is not a set code. By Lemma~\ref{lem:dv-digits}, $\mathrm{dec}$ is injective on set codes, and every set of at most $\Omega$ numbers $<2^\omega$ is $\mathrm{dec}(c)$ for a set code $c$ (list it increasingly; $\Omega<2^\omega$).

\begin{definition}\label{hd-def:narrowsys}
For $a'\in\mathbb N$ and $\iota<2$ let
\[
    \mathrm{hf}(a',\iota)=\mathrm{dig}_{\omega(\Omega+1)}(a',\iota).
\]
Put $X_{a'}=\mathrm{dec}(\mathrm{hf}(a',0))$ and $Z_{a'}=\mathrm{dec}(\mathrm{hf}(a',1))$. A finite set $X$ is \emph{sound} if $X$ is consistent (Definition~\ref{def:dv-codes}), $|X|\le Q$, $\tau_{\mathrm{vt}(y)}<m$ for $y\in X$, and $\mathrm{net}(X)$ has no repeated port.
The system $S=S_P$ is defined as follows.
\begin{itemize}
\item $a'$ is \emph{valid} if $a'<2^{2\omega(\Omega+1)}$, both $\mathrm{hf}(a',\iota)$ are set codes, $X_{a'}$ is sound, and $Z_{a'}=\{c:\check c\in\mathrm{loose}(\mathrm{net}(X_{a'}))\}$.
\item $\mathrm{key}(a')=\mathrm{dig}_\omega(\mathrm{hf}(a',1),1)$.
\end{itemize}
The item port datum is as follows. Write $z_j=\mathrm{dig}_\omega(\mathrm{hf}(a',1),j+1)$.
\begin{itemize}
\item $\mathrm{deg}(a')=\mathrm{dig}_\omega(\mathrm{hf}(a',1),0)$.
\item $\mathrm{word}(a',j)=\lfloor z_j/2\rfloor$ and $\mathrm{side}(a',j)=z_j\bmod2$.
\item $\mathrm{plus}(a',j)=\sum_{y\in X_{a'}}\mathrm{ct}(\tau_{\mathrm{vt}(y)})(j)^+$ and $\mathrm{minus}(a',j)=\sum_{y\in X_{a'}}\mathrm{ct}(\tau_{\mathrm{vt}(y)})(j)^-$.
\end{itemize}
The node port datum of $u$ is as follows.
\begin{itemize}
\item $\mathrm{deg}(u)=h^3$.
\item $\mathrm{word}(u,k')=\mathrm c(\mathrm{inp}(u\bmod2^h,k',\mathrm{bit}_{k'}u))$, with side $0$.
\item $\mathrm{plus}(u,j)=\sigma_P(j)^+$ and $\mathrm{minus}(u,j)=\sigma_P(j)^-$.
\end{itemize}
\end{definition}

For valid $a'$ the ports of the item $a'$ are the $\check z$, $z\in Z_{a'}$. So, as multisets,
\[
\{\text{ports of }a'\}=\mathrm{loose}(\mathrm{net}(X_{a'})),\tag{$\ddagger$}
\]
because $\mathrm{loose}(\mathrm{net}(X_{a'}))$ has no repeated element. Since $\mathrm{ct}(\tau)(j)=\sigma_P(j)=0$ for $j\ge h$ (Definition~\ref{def:r-fits}), the item counter of a valid $a'$ is $\sum_{y\in X_{a'}}\mathrm{ct}(\tau_{\mathrm{vt}(y)})$, and every node counter is $\sigma_P$. The ports of the nodes $\mathrm{in}_x(i)$ are the $\check{\hat p}$ for $p\in o(\lambda_x)$, because $\mathrm{in}_x(i)\bmod2^h=i$.

\begin{lemma}[Items are pieces]\label{hd-lem:itempieces}
The map $a'\mapsto X_{a'}$ is a bijection from valid numbers onto sound sets. For valid $a'$, $\mathrm{deg}(a')\le3|X_{a'}|\le\Omega$.
\end{lemma}

\begin{proof}
\emph{Injective.} If $X_{a'}=X_{a''}$ for valid $a',a''$, then $Z_{a'}=Z_{a''}$ by the last condition of validity, so $\mathrm{hf}(a',\iota)=\mathrm{hf}(a'',\iota)$ for $\iota<2$, as $\mathrm{dec}$ is injective on set codes, and $a'=a''$ by Lemma~\ref{lem:dv-digits}(a).

\emph{Surjective.} Let $X$ be sound. Its elements are $<2^{5H}\le2^\omega$ by (P2), and $|X|\le Q\le\Omega$. The set $\{\hat p:\check{\hat p}\in\mathrm{loose}(\mathrm{net}(X))\}$ has at most $3|X|\le\Omega$ elements, all $<2^\omega$. Choose set codes for both sets and combine them by Lemma~\ref{lem:dv-digits}(b). The degree bound follows from $(\ddagger)$.
\end{proof}

For a finite set $R$ of valid numbers put $Y_R=\sum_{a'\in R}X_{a'}$ (a multiset) and $\mathrm{gr}(R)=\mathrm{vt}(Y_R)$.

\begin{lemma}[Solutions and graphs]\label{hd-lem:rungraphs}
Let $R$ be a finite set of valid numbers.
\begin{enumerate}
\item The ports of the nodes $\mathrm{in}_x(i)$, $i<2^h$, and of the items of $R$ form a paired multiset if and only if $o(\lambda_x)+\beta^\sharp[Y_R]$ is paired. In that case $\mathrm{gr}(R)$ is a graph.
\item $\Sigma_x(R)=\kappa^{\mathrm{gr}}(\mathrm{gr}(R))$.
\item The map $\mathrm{gr}$ is a bijection from the sets $R$ satisfying the condition of (1) onto the graphs.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $X$ be sound. Since $\mathrm{net}(X)$ has no repeated port, the ports of $\partial\,\mathrm{net}(X)$ whose mate also lies in $\partial\,\mathrm{net}(X)$ form a sub-multiset $B_X$ that is invariant under mates, and
\[
    \partial\,\mathrm{net}(X)=\mathrm{loose}(\mathrm{net}(X))+B_X.
\]
Summing over $a'\in R$ and using $(\ddagger)$:
\[
\partial\,\mathrm{net}(Y_R)=\{\text{ports of the items of }R\}+B,\qquad B=\textstyle\sum_{a'\in R}B_{X_{a'}}\text{ invariant under mates}.
\]
Adding the node ports (the ports of $o(\lambda_x)$, numbered via $\mathrm c$) and using that $\mathrm c$ is injective on admissible symbols gives the first assertion. If it holds, renaming along $\mathrm{pr}_1$ shows that $o(\lambda_x)+\beta[\mathrm{vt}(Y_R)]$ is paired, since $(\mathrm{pr}_1)_*\beta^\sharp(y)=\beta(\mathrm{vt}(y))$ and $\mathrm{pr}_1$ fixes $L^\circ$. Soundness gives $\tau_v<m$ for $v\in\mathrm{vt}(Y_R)$.

(2) By the description of the counters.

(3) \emph{Injective.} Let $R,R'$ satisfy the condition of (1), with $\mathrm{gr}(R)=\mathrm{gr}(R')=G$. By Lemma~\ref{hd-lem:graphs}(2), Proposition~\ref{prop:dv-pieces} applies to $(\beta,G,\lambda_x,\gamma)$ and gives $H_0$. The multisets $\{X_{a'}\}_{a'\in R}$ and $\{X_{a'}\}_{a'\in R'}$ both satisfy the bracket of Proposition~\ref{prop:dv-pieces}(i), by (1) and soundness, so both equal $H_0$. As $a'\mapsto X_{a'}$ is injective on valid numbers, $R=R'$.

\emph{Surjective.} Let $G$ be a graph and $H_0$ as in Proposition~\ref{prop:dv-pieces}. Put $Y=\sum_{X\in H_0}X$. Then $\mathrm{vt}(Y)=G$, and $o(\lambda_x)+\beta^\sharp[Y]$ is paired. Since $(\mathrm{pr}_1)_*\beta^\sharp[Y]=\beta[G]$ has no repeated port, neither does $\beta^\sharp[Y]$, nor $\mathrm{net}(X)$ for $X\in H_0$. Each $X\in H_0$ is consistent, has $|X|\le Q$, and has $\tau_{\mathrm{vt}(y)}<m$ for $y\in X$ (as $\mathrm{vt}(y)\in G$).

So each $X\in H_0$ is sound, and by Lemma~\ref{hd-lem:itempieces} equals $X_{a'}$ for a unique valid $a'$. Let $R$ be the set of these $a'$. Then $Y_R=Y$, $R$ satisfies the condition of (1), and $\mathrm{gr}(R)=G$.
\end{proof}

\begin{lemma}[Values and smallness]\label{hd-lem:narrowvalue}
Assume $\mathrm{Size}_P(h,w,2^kV)$ with $V\in\mathbb N$. For every $x$:
\begin{enumerate}
\item $S(h;x)=\mathrm{val}_P(h,w,x)$;
\item $\mathrm{Small}(S;h,V',x)$ for every $V'\ge2(2V+hQ+h^3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{hd-lem:rungraphs}, the solutions of $S$ are exactly the sets $R$ satisfying the condition of Lemma~\ref{hd-lem:rungraphs}(1) with $\kappa^{\mathrm{gr}}(\mathrm{gr}(R))\ge0$; elements of solutions are valid by definition.

(1) Since $\mathrm{weight}=\mathrm{wt}$ vanishes off counters $\ge0$, Lemma~\ref{hd-lem:rungraphs}(3) and Lemma~\ref{hd-lem:graphs}(1) give
\[
    S(h;x)=\sum^{\mathrm f}_{G}\mathrm{wt}(\kappa^{\mathrm{gr}}(G))=\mathrm{val}_P(h,w,x).
\]
All index sets are finite: solutions consist of valid numbers, which are bounded, and graphs are sets of $v<2^{2h}$.

(2) Let $R$ be a solution of $S$ and $G=\mathrm{gr}(R)$. The following claims hold for $a'\in R$.
\begin{itemize}
\item \emph{Port data are nonempty.} If $\mathrm{deg}(a')=0$ for some $a'\in R$, then $\mathrm{loose}(\mathrm{net}(X_{a'}))=0$ by $(\ddagger)$; having no repeated port (soundness), $\mathrm{net}(X_{a'})$ is paired, hence so is $\beta[\mathrm{vt}(X_{a'})]$. But $\mathrm{vt}(X_{a'})\le G$ is nonzero by (P1), contradicting Lemma~\ref{hd-lem:graphs}(3).
\item \emph{Keys are distinct.} The key of $a'$ is the code $z$ of its first port $\check z$. The ports of distinct items of $R$ are disjoint sub-multisets of $\partial\,\mathrm{net}(Y_R)$, which has no repeated element (proof of Lemma~\ref{hd-lem:rungraphs}(3)). So $\mathrm{key}|_R$ is injective.
\item \emph{Degree sum.} By $(\ddagger)$, the renaming remark and Proposition~\ref{prop:dv-pieces}(iii) for $H_0=\{X_{a'}\}_{a'\in R}$:
\[
2^k\textstyle\sum_{a'\in R}\mathrm{deg}(a')\le2|G|+\gamma Q+2^k|\lambda_x|\le2\cdot2^h\,2^kV+2^hhQ+2^k2^hh^3,
\]
using Lemma~\ref{hd-lem:graphs}(4) with $\kappa^{\mathrm{gr}}(G)=\Sigma_x(R)\ge0$. So $\sum_{a'\in R}\mathrm{deg}(a')\le2^h(2V+hQ+h^3)$.
\end{itemize}
Hence $\sum_{a'\in R}(\mathrm{deg}(a')+1)\le2\sum_{a'\in R}\mathrm{deg}(a')\le2^hV'$.
\end{proof}

\paragraph{Circuits.}
Besides Lemma~\ref{hd-lem:closure} we need the evaluation of fixed finitely supported functions, which is the only place where fan-in $n$ is used.

\begin{lemma}[Fixed finitely supported functions]\label{hd-lem:lookup}
Let $n\ge2$, $A\in\mathbb N$, $A\ge1$, $L\ge\max(n,2)$, $J\le L^A$, and $T:\mathbb N^2\to\mathbb N$ with $T(\tau,j)<2^{L^A}$ for all $\tau,j$, and $T(\tau,j)=0$ unless $\tau<2^n$ and $j<J$. If $F,G$ are $A$-bounded on $D_L$, then $T(F,G)$ is $(3A+6)$-bounded, with fan-in $n$.
\end{lemma}

\begin{proof}
If $J=0$ then $T(F,G)=0$; let $J>0$. Take the circuits of the digits $F_0,\dots,F_{L^A-1}$ of $F$ (at most $L^{2A}$ entries), and obtain $[F<2^n]=\neg\bigvee_{n\le\mu<L^A}F_\mu$ with at most $L^A$ further steps, using the constant $1$ when the disjunction is empty. For $j'<J$ and $\mu<L^A$, the function $\mathrm{bit}_\mu T(F\bmod2^n,j')$ depends only on $F_0,\dots,F_{n-1}$, so it is a single gate of fan-in $n$ (the Boolean function of a gate is arbitrary and does not count toward the size). Then
\[
\mathrm{bit}_\mu T(F,G)=[F<2^n]\wedge\bigvee_{j'<J}\bigl([G=j']\wedge\mathrm{bit}_\mu T(F\bmod2^n,j')\bigr).
\]
With Lemma~\ref{hd-lem:closure}(2) for $[G=j']$, the number of entries is $\le L^{2A}+3L^A+J(L^{2A+4}+3)+J\le L^{3A+6}$.
\end{proof}

\begin{lemma}[Fits]\label{hd-lem:narrowfits}
For every $D$ there is $K$ such that the following holds. If, in the setup, $w\le h^D$, $Q\le h^D$, $V\ge3Q$ and $V\ge h^3$, then $\mathrm{Fits}(S_P;h,n,K,V)$.
\end{lemma}

\begin{proof}
\proofstep{Bounds}
\begin{itemize}
\item Item degrees of valid $a'$ are $\le\Omega=3Q\le V$ by Lemma~\ref{hd-lem:itempieces}, and node degrees are $h^3\le V$.
\item Item words are $<2^\omega=2^{h^4}$, and node words are $\mathrm c$ of admissible symbols for $k'<h^3$, so also $<2^{h^4}$.
\item For valid $a'$, $\mathrm{plus}$ and $\mathrm{minus}$ are sums of at most $Q$ terms $\le2^h$, so they are $<2^{2h}\le2^{h^2}$. Node $\mathrm{plus}$ and $\mathrm{minus}$ are $\le2^h$.
\item A valid $a'$ satisfies $a'<2^{2h^4(3Q+1)}\le2^{h^{D+6}}$, and $\mathrm{key}(a')<2^{h^4}$.
\end{itemize}
So the bounds hold once $K\ge D+6$.

\emph{Circuits.} Fix $L\ge\max(h,2)$. The parameters are
\[
h,\ w,\ k,\ a,\ s,\ Q,\ \Omega,\ d,\ H,\ W,\ \omega,\ m,\ 2^h,\ 2^H,\ 2^W,\ 2^\omega,\ h^3 .
\]
We add the powers of two with exponents $5H,2W,3W,\omega(\Omega+1),2\omega(\Omega+1)$. All these constants are $<2^{h^{D+6}}\le2^{L^{D+6}}$, since $H\le h^2$, $Q\le h^D$, $h\ge140$ and $2\omega(\Omega+1)\le2h^4(3h^D+1)<h^{D+6}$; the outer index ranges (over entries, times and digits of the arguments) are $\le\max(\Omega+3,L)\le L^{D+1}$.

We use truncated subtraction for all nonnegative differences, including in intermediate expressions on invalid codes. Using Lemma~\ref{hd-lem:closure} and Lemma~\ref{hd-lem:lookup}:
\begin{itemize}
\item Digits $\mathrm{dig}_e(y,j)$ with constant $e$ and variable $j$ on $y<2^L$ are $\sum_{p<L}[p=ej]\,(\lfloor y/2^p\rfloor\bmod2^e)$, as in the proof of Lemma~\ref{hd-lem:ufits}; the same holds for $\mathrm{bit}_{k'}u$. This applies to the arguments themselves and to iterated digit extractions (which do not increase the argument). For an intermediate number known only to be $A$-bounded, sum over $p<L^A$ instead; each such index is $A$-bounded as $p<L^A<2^{L^A}$.
\item $\mathrm{raw}$ enters only through the finitely supported functions $\mathrm{len}(\tau)=|\mathrm{raw}(\tau)|$, $\mathrm{pl}(\tau,j)$ and $\mathrm{kd}(\tau,j)$. Here, for the $j$-th entry of $\mathrm{raw}(\tau)$:
\begin{itemize}
\item $\mathrm{pl}(\tau,j)$ is $k'$ for a leg $((k',y),\epsilon)$, and $\nu(e)$ for an edge port $(e,\epsilon)$;
\item $\mathrm{kd}(\tau,j)$ is $y$, resp.\ $2+\epsilon$;
\item both are $0$ for $j\ge\mathrm{len}(\tau)$.
\end{itemize}
These functions and $\mathrm{ct}(\tau)(j)^\pm$ vanish for $\tau\ge m$ (so for $\tau\ge2^n$), and for $j\ge3$, resp.\ $j\ge h$; their values are $<2^{h+3}$, so Lemma~\ref{hd-lem:lookup} applies. For the length and the node counter use the functions $[j=0]\mathrm{len}(\tau)$ at $(\tau,0)$ and $[\tau=0]\sigma_P(j)^\pm$ at $(0,j)$; the latter vanish for $j\ge h$.
\item The code $\hat p$ of the $j$-th entry $p$ of $\beta^\sharp(y)$ is a fixed expression in $i=\mathrm{vt}(y)\bmod2^h$, $\mathrm{pl}$, $\mathrm{kd}$ (at $\tau=\lfloor\mathrm{vt}(y)/2^h\rfloor$, $j$), $D_3(y)$ and $D_j(y)$. It follows the four cases of $g_i$, which are distinguished by $\mathrm{kd}\ge2$, by $\mathrm{pl}<h^3$, and by the comparison of $q$ with $w$.

Here $\rho=\sum_{\rho'<h}\rho'\,[2w\rho'\le\mathrm{pl}-h^3<2w(\rho'+1)]$ and $q=\mathrm{pl}-h^3-2w\rho$. Also
\[
    \mathrm{nb}(i,\rho)=(i+\sum_{\rho'<h}[\rho=\rho']2^{\rho'})\bmod2^h,
\]
and $\mathrm{pos}(\rho,2w-1-q)$ is given by $+$ and $\dot-$. The side is the side of $g_i$, and the coordinates $(\alpha,\alpha')$ are $(D_3,D_j)$ or $(D_j,D_3)$ according to the side. At $w=0$ all actual leg positions have $\mathrm{pl}<h^3$, so the ribbon cases do not occur.
\item Membership in $X_{a'}$, $Z_{a'}$, and finite conjunctions, disjunctions and sums over these sets, become conjunctions, disjunctions and sums over $i<\Omega$ of $[\text{set code}\wedge i<\mathrm{dig}_\omega(\cdot,0)]$ applied to the digits.
\item The condition ``the $j$-th entry of $\beta(\mathrm{vt}(y))$ is not an edge port'' has indicator $[\mathrm{kd}<2\wedge\mathrm{pl}<h^3]$. An absent entry ($j\ge\mathrm{len}(\tau)$) has both values zero, so it is treated as a non-edge position.
\item Validity is a fixed Boolean combination, with finite conjunctions and disjunctions, of the following conditions.
\begin{itemize}
\item Check $a'<2^{2\omega(\Omega+1)}$ and all four set-code conditions on each half, including the strict ordering and the zero padding. For every $y\in X$ check $\lfloor D_4(y)/2^h\rfloor<m$ separately. A tile index $\tau\ge m$ has empty list $\mathrm{raw}(\tau)$, so the conditions on ports alone would not exclude it.
\item (P1)--(P8): masses and pulls are sums over $y\in X$ and $j<3$. In (P5) it suffices to let $B$ range over $B\in\{\eta(y,j,t):y\in X,\ j<3\}\cup\{o(x,t)\}$. Indeed, if $\mathrm{Ch}_t(x,B)$ and $B\ne o(x,t)$, then $\mathrm m_t(o(x,t)\bmod N)\ge1$ (the summand of $x$), so $\mathrm p_t(\cdot,B)>0$ and $B=\eta(y,j,t)$ for some $y,j$. Likewise the $B'$ in the condition for all $B'$ in Step~(ii) range over this finite set. The candidates are checked via the case $o(x,t)$ and nested finite conjunctions and disjunctions over $y\in X$, $j<3$.
\item The size bound $\sum_{y\in X}1\le Q$.
\item Absence of repeated ports: for $y,y'\in X$, $j<\mathrm{len}$, $j'<\mathrm{len}'$, equal codes imply $(y,j)=(y',j')$.
\item The description of $Z_{a'}$: every $c\in Z_{a'}$ is a code of some entry, while its mate code $c+1-2(c\bmod2)$ is not; and every entry whose mate code is not a code of an entry has its code in $Z_{a'}$.
\end{itemize}
\item $\mathrm{key}$, the item words, sides and degrees are digits; $\mathrm{plus}$ and $\mathrm{minus}$ are sums of values of these functions; the node port datum uses $\mathrm{bit}_{k'}u$ and $\mathrm c$.
\end{itemize}
This is one fixed expression for all $P,h,w,n,k,L$; only constants and these functions change, and Lemma~\ref{hd-lem:lookup} is uniform in the function $T$. As in the proof of Theorem~\ref{hd-thm:packclaim}, there is $K\ge D+6$, depending only on $D$, such that every component of $S_P$ is $K$-bounded on $D_L$ for every $L\ge\max(h,2)$, with fan-in $\le n$, i.e.\ $\mathrm{Fast}(h,n,K;\cdot)$.
\end{proof}

\begin{theorem}[Narrow]\label{hd-thm:narrow}
For every $C$ there are $B,K$ such that for all sufficiently large $t$ the following holds. Let $h=16^t$, $2^t\le n\le h$, $w\le h^{B+C}$, and let $P$ be a counted tile set with $\mathrm{Fits}_P(b_{h,w},h,n)$ and $\mathrm{Size}_P(h,w,h^{B+C})$. Then there is a system $S$ with $\mathrm{Fits}(S;h,n,K,h^B)$ such that, for every $x$, $\mathrm{Small}(S;h,h^B,x)$ and $S(h;x)=\mathrm{val}_P(h,w,x)$.
\end{theorem}

\begin{proof}
Let $C$ be given. Put $A=69(C+1)+3$ and $B=A+1$, and let $K$ come from Lemma~\ref{hd-lem:narrowfits} with $D=A+C+1$. Let $t$ be so large that, with $h=16^t$ and $k=4t(C+1)$ (so $2^k=h^{C+1}$), we have:
\[
t\ge1,\qquad 69(k+2)+2\le h,\qquad h\ge2^{138},\qquad 3h^{A+C+2}\le2^h .
\]
This is possible, as the left sides are polynomial in $t$, resp.\ $h$. Let $2^t\le n\le h$, $w\le h^{B+C}$, $\mathrm{Fits}_P(b_{h,w},h,n)$ and $\mathrm{Size}_P(h,w,h^{B+C})$. Then $n\ge2$, and $b_{h,w}\le h^3+2h^{B+C+1}\le2^h$, so the setup holds. Moreover:
\begin{itemize}
\item $Q=2^{69(k+2)}=h^{69(C+1)}2^{138}\le h^{69(C+1)+1}$, so $hQ\le h^A$ and $3Q\le h^B$;
\item $w\le h^D$ and $Q\le h^D$;
\item $h^{B+C}=2^kh^A$.
\end{itemize}
Lemma~\ref{hd-lem:narrowfits} with $V=h^B$ gives $\mathrm{Fits}(S_P;h,n,K,h^B)$. Lemma~\ref{hd-lem:narrowvalue} with $V=h^A$ gives $S_P(h;x)=\mathrm{val}_P(h,w,x)$ and, as $2(2h^A+hQ+h^3)\le8h^A\le h^B$, also $\mathrm{Small}(S_P;h,h^B,x)$, for every $x$.
\end{proof}

\subsubsection{Wholeness and integer weights}\label{hd-sec:whole}
From here on, $p\in\mathbb N$ denotes the modulus, as in \S\ref{sec:r-round}. Recall (Definition~\ref{def:r-cts}) that a counted tile set $P$ is \emph{whole} if $\kappa_P(t)(0)=0$ for every tile $t$ and $\sigma_P(0)=0$.

\begin{definition}[Whole systems]\label{hd-def:wholeat}
Let $S$ be a system (Definition~\ref{hd-def:systems}), $h\in\mathbb N$ and $x:\mathbb N\to\mathbb N$. Then $S$ is \emph{whole at $x$}, written $\mathrm{WholeAt}(S,h,x)$, if $\Sigma_x(R)(0)=0$ for every solution $R$ of $S$ at $x$, with $\Sigma_x(R)$ the counter of Definition~\ref{hd-def:systems}(3).
\end{definition}

\begin{lemma}[Vanishing of the zeroth component of the total counter]\label{hd-lem:wholeframe}
Let $P$ be a whole counted tile set and $h,w\in\mathbb N$. Then $\kappa^{\mathrm{fr}}(R)(0)=0$ for every multiset $R$ of placed tiles (\S\ref{hd-sec:surface}).
\end{lemma}
\begin{proof}
By wholeness,
\[
\kappa^{\mathrm{fr}}(R)(0)=2^h\sigma_P(0)+\sum_{(i,t)\in R}\kappa_P(t)(0)=2^h\cdot0+0=0.\qedhere
\]
\end{proof}

\begin{remark}[where integrality enters]\label{hd-rem:integral}
(1) Lemma~\ref{lem:r-weightint} gives $\mathrm{wt}(c)\in\{-1,0,1\}$ if $c(0)=0$, which holds for $c=\sum_i\overline\kappa_P(R_i)$ when $P$ is whole. Thus each term of $\mathrm{val}_P$ is integral, so congruences of multiplicities modulo $p$ give congruences of values in Lemma~\ref{lem:r-modeqframe}, the round claim and Proposition~\ref{prop:r-compress}. All counted tile sets constructed below are whole, and we apply the round claim only to such sets.

(2) Wholeness of tile sets is carried through systems by $\mathrm{WholeAt}$. It also removes the only two places where a weight $2^{-c(0)}$ with $c(0)>0$ could arise in the comparisons: the truncation $\Sigma_x(R)_0\le2^hT$ in the packing model (Theorem~\ref{hd-thm:packvalue}) becomes vacuous, and the share of every spin in a compatible configuration of the packing model is $0$ (Lemma~\ref{hd-lem:valueroute}). Correspondingly all matching models and vertex models below have share $0$, so their spin weights are $\pm1$.

(3) In the final step (Theorem~\ref{hd-thm:diagonal}) no integrality is needed: the contradiction is a congruence $u\equiv u+1\pmod{(p:\R)}$ for a real number $u$, which forces $1\in p\Z$.
\end{remark}

\subsubsection{Packing and sorting with share zero}\label{hd-sec:share}
A matching model (or vertex model) $M$ has \emph{share zero} if $\mathrm{share}_M(a)=0$ for all $a\in\mathbb N$. For a matching model $M$, let $M^0$ be the matching model with the same $\mathrm{len}$, $\mathrm{sign}$, $\mathrm{ok}$, $\mathrm{send}$ and $\mathrm{recv}$ as $M$ and $\mathrm{share}_{M^0}\equiv0$.

\begin{lemma}\label{hd-lem:zerofast}
For all $h,n,K\in\mathbb N$, the constant function $(v_0,v_1,v_2)\mapsto0$ is of polynomial size with $(h,n,K)$ (Definition~\ref{hd-def:circuit}).
\end{lemma}
\begin{proof}
Let $L\ge\max(h,2)$. Then $0<2^{L^K}$, and for every $j$ the constant $v\mapsto\mathrm{bit}_j(0)=0$ is a gate with $c=0$ arguments, which alone forms a circuit of fan-in $n$ and size $1\le L^K$.
\end{proof}

A \emph{packing setup} for $K\in\mathbb N$ consists of a system $S$ and $h,n,V\in\mathbb N$ with
\[
\mathrm{Fits}(S;h,n,K,V),\qquad16\le h,\qquad16\le n\le h,\qquad0<V\le h^K,\qquad V\le2^h .
\]
It satisfies the hypotheses of the setup of \S\ref{hd-sec:packvalue} ($h\ge16$, $1\le V\le\min(h^K,2^h)$, $\mathrm{Fits}(S;h,n,K,V)$); the conditions on $n$ are not used below. Let $\Pi=\Pi(S)$ be the packing model of \S\ref{hd-sec:packvalue}.

\begin{lemma}[Exact packing value]\label{hd-lem:valueroute}
Let $(S,h,n,V)$ be a packing setup for $K$, and let $x:\mathbb N\to\mathbb N$ satisfy $\mathrm{Small}(S;h,V,x)$ and $\mathrm{WholeAt}(S,h,x)$. Then
\[
\Pi^0(h,Vh;x)=S(h;x).
\]
\end{lemma}
\begin{proof}
\emph{Step 1: $\Pi(h,Vh;x)=S(h;x)$.} By the identity of Theorem~\ref{hd-thm:packvalue} (which uses $\mathrm{Small}(S;h,V,x)$),
\[
\Pi(h,Vh;x)=\sum_{R\text{ solution},\ \Sigma_x(R)_0\le2^hT}\mathrm{wt}(\Sigma_x(R)).
\]
By $\mathrm{WholeAt}(S,h,x)$, $\Sigma_x(R)_0=0\le2^hT$ for every solution $R$, so the restriction is vacuous. The set of solutions is finite, since under $\mathrm{Fits}$ every solution is a subset of $[2^{h^K})$ (Definition~\ref{hd-def:systems}); hence the right side is the finitary sum defining $S(h;x)$.

\emph{Step 2: $\Pi^0(h,Vh;x)=\Pi(h,Vh;x)$.} The matching models $\Pi$ and $\Pi^0$ have the same $\mathrm{len}$, $\mathrm{sign}$, $\mathrm{ok}$, $\mathrm{send}$ and $\mathrm{recv}$, so by Definition~\ref{hd-def:machines}(3) both values are sums over the same compatible spin configurations $a=(a_i)_{i<2^h}$ (with $Vh$ exchanged values per node), with spin weights $(-1)^{\mathrm{sign}(a_i)}2^{-\mathrm{share}(a_i)}$. So it suffices that $\mathrm{share}_\Pi(a_i)=0$ for every compatible $a$ and $i<2^h$.

Fix a compatible $a$, with fields $G_i=\mathrm{fld}(a_i,\cdot)$, and let $f(iV+j)=G_i(6+j)$ ($i<2^h$, $j<V$), $f=0$ outside $[N)$. By Lemma~\ref{hd-lem:accepts}, $G_i(c)=\mathrm{st}(i,c)$ for all $i$ and $c<6$, $f$ is packed, $R=\mathrm{items}(f)$ is a solution, and $\Sigma_x(R)_0\le2^hT$. As $R$ is a solution, $\Sigma_x(R)\ge0$, so Lemma~\ref{hd-lem:tally}(2) (with $0<h$) gives $\mathrm{Final}(\mathrm{up}(2^h),\mathrm{down}(2^h))$ and $d_0=\Sigma_x(R)_0=0$, the last by $\mathrm{WholeAt}(S,h,x)$. Hence
\[
G_i(4)=\mathrm{st}(i,4)=d_0\dot-iT=0,\qquad\mathrm{share}_\Pi(a_i)=\min(T,G_i(4))=0.\qedhere
\]
\end{proof}

\begin{theorem}[Exact packing]\label{hd-thm:pack}
For every $K\in\mathbb N$ there is $K'\in\mathbb N$ such that for all sufficiently large $t$ the following holds. Let $h,n,B\in\mathbb N$ and let $S$ be a system with
\[
h=16^t,\qquad2^t\le n,\qquad n\le h,\qquad B\le K,\qquad\mathrm{Fits}(S;h,n,K,h^B).
\]
Then there is a matching model $M$ with $\mathrm{Fits}(M;h,n,K')$ and share zero, such that for every $x$ with $\mathrm{Small}(S;h,h^B,x)$ and $\mathrm{WholeAt}(S,h,x)$,
\[
M(h,h^{B+1};x)=S(h;x).
\]
\end{theorem}
\begin{proof}
Let $K'$ be given by Theorem~\ref{hd-thm:packclaim} for $K$. Let $t$ be so large that Theorem~\ref{hd-thm:packclaim} applies at $t$, that $t\ge4$, and that $h^K\le2^h$ for $h=16^t$ (possible by Lemma~\ref{lem:r-twopow}, applied with the constants $1,K$ and the variable $h=16^t\to\infty$). Let $h,n,B,S$ be as in the statement and put $V=h^B$. Then $16=2^4\le2^t\le n\le h$, $0<V\le h^K$ (as $B\le K$ and $h\ge1$) and $V\le h^K\le2^h$. So $(S,h,n,V)$ is a packing setup for $K$, and Theorem~\ref{hd-thm:packclaim} gives $\mathrm{Fits}(\Pi;h,n,K')$ for $\Pi=\Pi(S)$.

Put $M=\Pi^0$; it has share zero. It satisfies $\mathrm{Fits}(M;h,n,K')$ (Definition~\ref{hd-def:mpfits}): $\mathrm{len}_M=\mathrm{len}_\Pi\le h^{K'}$; $\mathrm{share}_M=0\le h^{K'}$; $\mathrm{sign}_M=\mathrm{sign}_\Pi$ is of polynomial size with $(h,n,K')$; $\mathrm{share}_M$ is of polynomial size with $(h,n,K')$ by Lemma~\ref{hd-lem:zerofast}; and $\mathrm{ok}$, $\mathrm{send}$, $\mathrm{recv}$, together with the bounds $\mathrm{send},\mathrm{recv}<2^{h^6}$, are those of $\Pi$.

If $\mathrm{Small}(S;h,h^B,x)$ and $\mathrm{WholeAt}(S,h,x)$, then Lemma~\ref{hd-lem:valueroute} and $Vh=h^{B+1}$ give $M(h,h^{B+1};x)=\Pi^0(h,Vh;x)=S(h;x)$.
\end{proof}

\begin{theorem}[Exact sorting]\label{hd-thm:sort}
For every $K\in\mathbb N$ there is $K'\in\mathbb N$ such that for all sufficiently large $t$ the following holds. Let $h,n,B\in\mathbb N$ and let $M$ be a matching model with
\[
h=16^t,\qquad2^t\le n,\qquad B\le K,\qquad\mathrm{Fits}(M;h,n,K),\qquad M\text{ has share zero}.
\]
Then there is a vertex model $M'$ with $\mathrm{Fits}(M';h,n,K')$ and share zero, such that $M'(h,h^{B+10};x)=M(h,h^B;x)$ for all $x$.
\end{theorem}
\begin{proof}
Take $K'=2K+15$ and $t\ge K+1$. Then $t>K$, $t\ge1$ and $n\ge2^t\ge2$, so Theorem~\ref{hd-thm:sortclaim} gives the vertex model $M'=\Delta(M,\beta,s,R)$ of \S\ref{hd-sec:routing} with $\mathrm{Fits}(M';h,n,K')$ and the value identity. By definition of $\Delta$, $\mathrm{share}_{M'}(a)=\mathrm{share}_M(\lfloor a/2^S\rfloor)=0$ for all $a$.
\end{proof}

\subsubsection{Vertex models to counted tile sets with exponent zero}\label{hd-sec:mach}
We convert a vertex model with share zero into a whole counted tile set. A second branch, selected by a $\{0,1\}$-valued variable forced to be constant around the cycle of nodes, adds a prescribed $\mathrm{more}\in\{0,1\}$ to the value; this is the unit displacement of the diagonal argument.

\begin{definition}[Local conditions and weights]\label{hd-def:frame}
Let $h,w,w'\in\mathbb N$, let $M$ be a vertex model and $\mathrm{more}\in\{0,1\}$. The dependence on $(M,h,w,w',\mathrm{more})$ is suppressed from the notation. For $X,a,f\in\mathbb N$:
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Says}(X,a,f)$ holds if for all $r<h$ and $q<w'$:\ $\mathrm{bit}_{h^3+2w'r+q}(X)=\mathrm{bit}_q(a)$ if $q<w$, and $\mathrm{bit}_{h^3+2w'r+q}(X)=[f=1]$ if $q\ge w$.
\item $\mathrm{NA}(X,a,f)$ holds if (i) $\mathrm{bit}_{h^3+(2w'\dot-1\dot-w)}(X)=[f=1]$; and (ii) if $f=1$ then $\mathrm{more}=1$ and $a=0$, while if $f\ne1$ then $\mathrm{ok}_M\bigl(X\bmod2^{h^3},a,z(X)\bigr)$ holds, where
\[
z(X)=\sum_{r<h}\Bigl(\sum_{q<w}2^q\,\mathrm{bit}_{h^3+2w'r+(2w'\dot-1\dot-q)}(X)\Bigr)2^{wr}.
\]
\item $\mathrm{expo}(X,a,f)=[\,(X\bmod2^{h^3})\bmod2^h=0\,]$ if $f=1$, and $\mathrm{expo}(X,a,f)=\mathrm{share}_M(a)$ if $f\ne1$.
\item $\mathrm{par}(a,f)=0$ if $f=1$, and $\mathrm{par}(a,f)=\mathrm{sign}_M(a)\bmod2$ if $f\ne1$.
\item $\mathrm{nw}(X,a,f)=(-1)^{\mathrm{par}(a,f)}2^{-\mathrm{expo}(X,a,f)}$ if $\mathrm{Says}(X,a,f)$ and $\mathrm{NA}(X,a,f)$ hold, and $\mathrm{nw}(X,a,f)=0$ otherwise (a real number).
\item For $x:\mathbb N\to\mathbb N$, a setting $y:[2^h]\times[h]\times[w']\to\{0,1\}$ and $i<2^h$, put $\mathrm{ln}_{x,y}(i)=\sum_{k<b_{h,w'}}\xi_{x,y,i}(k)\,2^k$, where $\xi_{x,y,i}$ is formed with $(h,w')$ (Definition~\ref{def:r-value}).
\item For $e,s\in\mathbb N$, $\mathrm{Acc}(e,s;X,a,f)$ holds if $X<2^{b_{h,w'}}$, $\mathrm{expo}(X,a,f)=e$, $\mathrm{par}(a,f)=s$, $f<2$, $a<2^{\mathrm{len}_M}$, $\mathrm{Says}(X,a,f)$ and $\mathrm{NA}(X,a,f)$.
\item For $e,s\in\mathbb N$, $\mathrm{tag}(e,s)$ is the counter with $\mathrm{tag}(e,s)(0)=e$, $\mathrm{tag}(e,s)(1)=s$ and $\mathrm{tag}(e,s)(j)=0$ for $j\ge2$.
\item For $b\in\mathbb N$, $\mathrm{Single}_b$ is the box over $\mathbb N$ with no edge symbols, one tile $\ast$, and $\pi(\ast)=((0,1),(1,1),\ldots,(b-1,1))$. (No port $(l,0)$ occurs, so this is a box.)
\end{enumerate}
\end{definition}

\begin{lemma}[Summing the settings]\label{hd-hyp:settings}
Let $h\ge1$ and $w<w'$, let $M$ be a vertex model, $\mathrm{more}\in\{0,1\}$, $x:\mathbb N\to\mathbb N$, and $a,f:[2^h)\to\mathbb N$. Then
\[
\sum_y\prod_{i<2^h}\mathrm{nw}\bigl(\mathrm{ln}_{x,y}(i),a_i,f_i\bigr)=\prod_{i<2^h}\Psi_i ,
\]
the sum running over all settings $y:[2^h]\times[h]\times[w']\to\{0,1\}$, where $\Psi_i=0$ unless $f_{\mathrm{nb}(i,0)}=1\Leftrightarrow f_i=1$, and in that case
\[
\Psi_i=\begin{cases}[\mathrm{more}=1\text{ and }a_i=0]\cdot\bigl(\tfrac12\text{ if }i=0,\ 1\text{ if }i\ne0\bigr)&\text{if }f_i=1,\\[2pt]
\bigl[\mathrm{ok}_M\bigl(\mathrm{in}_x(i),a_i,\sum_{r<h}(a_{\mathrm{nb}(i,r)}\bmod2^w)\,2^{wr}\bigr)\bigr]\cdot\mathrm{wt}_M(a_i)&\text{if }f_i\ne1,\end{cases}
\]
with $\mathrm{wt}_M(a)=(-1)^{\mathrm{sign}_M(a)}2^{-\mathrm{share}_M(a)}$.
\end{lemma}
\begin{proof}
For $r<h$ and $q<w'$ set $j(r,q)=h^3+2w'r+q$ and
$j'(r,q)=h^3+2w'r+2w'-1-q$. Both are $<b_{h,w'}$, with $j(r,q)-h^3=2w'r+q$ and $j'(r,q)-h^3=2w'r+(2w'-1-q)$, where $q,\,2w'-1-q<2w'$. Thus for $X_i=\mathrm{ln}_{x,y}(i)$, Definition~\ref{def:r-value} gives
\[
  \mathrm{bit}_{j(r,q)}(X_i)=y(i,r,q),\qquad
  \mathrm{bit}_{j'(r,q)}(X_i)=y(\mathrm{nb}(i,r),r,q).
\]
By the first identities, the only setting at which every $\mathrm{Says}$ condition holds is
\[
 y_0(i,r,q)=
 \begin{cases}\mathrm{bit}_q(a_i)&q<w,\\ [f_i=1]&w\le q<w'.\end{cases}
\]
All other products vanish. At $y_0$ the second identities with $(r,q)=(0,w)$ give exactly the agreement condition in the statement. With $q<w$ they give
\[
 z(X_i)=\sum_{r<h}2^{wr}\bigl(a_{\mathrm{nb}(i,r)}\bmod 2^w\bigr)
\]
by binary expansion (an empty sum if $w=0$). The first $h^3$ digits give $X_i\bmod 2^{h^3}=\mathrm{in}_x(i)\equiv i\pmod{2^h}$, as $h\le h^3$. If the agreement condition holds and $f_i=1$, the remaining conditions are $\mathrm{more}=1$ and $a_i=0$, with exponent $[i=0]$ and even sign. If $f_i\ne1$, they are the condition $\mathrm{ok}_M$ with the displayed neighbour word, and $(-1)^{\mathrm{sign}_M(a_i)\bmod2}=(-1)^{\mathrm{sign}_M(a_i)}$. So each factor equals $\Psi_i$.
\end{proof}

\begin{lemma}[From circuits to plane networks]\label{hd-hyp:plane}
Let $h,n,A,L,b\in\mathbb N$ and let $\mathrm{ok}\subseteq\mathbb N^3$ be a relation such that $(X,a,f)\mapsto[\mathrm{ok}(X,a,f)]$ is of polynomial size with $(h,n,A)$ (Definition~\ref{hd-def:circuit}), $h\le L$, $2\le L$, $1\le b\le L$, and $\mathrm{ok}(X,a,f)$ implies $X<2^b$. Then there is $F:\bigcup_j\mathbb N^j\to\mathbb N$ with $\mathrm{Plane}_{2^{n+3}}\bigl(4(4L+L^A+2)^2,b,F\bigr)$ such that for every $z:\mathbb N\to\{0,1\}$
\[
F\bigl((z(0),\ldots,z(b-1))\bigr)=\#\Bigl\{(f,a)\in[2^L)^2:\ \mathrm{ok}\Bigl(\sum_{k<b}2^kz(k),a,f\Bigr)\Bigr\}.
\]
\end{lemma}
\begin{proof}
Take $d\ge b\ge1$ binary variables in a fixed order, the first $b$ of which are external. Let there be $s$ conditions, each a relation among at most $r=n+2$ of the variables. Set $m=2^{r+1}$. We count the assignments of the last $d-b$ variables satisfying all conditions, using at most
\[
 d+(2d+2)s+(d-b)\ \le\ 4(d+1)(s+1)
\]
steps of Definition~\ref{def:planeR}. The condition $b\ge1$ lets us keep at least one position throughout.

Start with the cap $[x<2]$. By $d-1$ merges on the last position form the indicator of a binary word of length $d$. At a merge from $c$ to $a,b'$ take $\tau(a,b',c)=[a=c<2][b'<2]$. To impose a condition, number its distinct argument positions from $0$ through $u-1$, $u\le r$. An auxiliary entry $R<2^r$, initially zero, has as binary digits the values at the argument positions met so far. At position $i$ let $T_i(R,x)$ replace the digit of $R$ for that position by $x$ if the position is an argument, leaving the other digits unchanged. At a position outside the argument list take $T_i(R,x)=R$.

One merge at the first position inserts an auxiliary entry equal to zero immediately to its left, using the relation $(0,x,x)$ for $x<2$. Proceed from left to right. At each step the adjacent entries $R,x$ are replaced by $x,T_i(R,x)$ by two operations. In the split rule take the allowed triples
\[
 (2R+x,R,x)\qquad(R<2^r,\ x<2).
\]
In the merge rule take
\[
 (x,T_i(R,x),2R+x)\qquad(R<2^r,\ x<2).
\]
The number $2R+x\in[m]$ determines both entries, so each list with its auxiliary entry contributes its old coefficient exactly once, to the new list; coefficients of old lists with the same image add, as in the sum of the merge rule. Starting from a fixed binary word, its digits stay in order and determine all successive values of the auxiliary entry.

After $d$ such steps the auxiliary entry is at the right end. A split with triples $(x,x,R)$, $x<2$, $R<2^r$, allowed exactly when its designated digits satisfy the condition, removes the auxiliary entry. The result is the old function times the indicator of the condition, and still vanishes off binary words; this also covers a constant condition.

Repeat for each condition. Finally apply $d-b$ splits on the last two positions with triples $(x,x,y)$, $x,y<2$, each summing over the last binary variable. Positions outside an operation are unchanged; the functions are given by these formulas on lists of the required length below $m$, and are zero elsewhere. This proves the count and the bound.

Now take the circuit for digit zero of $[\mathrm{ok}]$ on $D_L$ (Definition~\ref{hd-def:circuit}), of size $N\le L^A$, with a chosen final entry. After the $b$ external variables place the $3L$ binary digits of $(X,a,f)$ and $N$ further variables, one for each circuit entry. Thus $d=b+3L+N$. For each coordinate entry impose equality with its designated digit, or with zero when its digit index is at least $L$.

For a gate, impose that its variable is the value of a Boolean function of the variables of its arguments. Such a function exists since equality of the arguments forces equality of the gate; extend it arbitrarily on tuples that never occur. Impose also that the variable of the chosen entry is one, and that each of the first $b$ digits of $X$ equals the corresponding external variable in order of increasing significance. This gives $s=N+1+b$ conditions on at most $\max(n+1,2)\le r$ positions each.

Given the digits of $(X,a,f)$, induction through the entries determines all circuit variables uniquely, as the actual values of the entries. Conversely those values satisfy all gate and coordinate-entry conditions. If $\mathrm{ok}(X,a,f)$ then $X<2^b$, so the conditions on the low digits force $X=\sum_{k<b}2^kz(k)$, an allowed value since $b\le L$. So exactly the pairs in the statement are counted. As $d+1,s+1\le4L+L^A+2$, Lemma~\ref{lem:planemono} gives the stated bound.
\end{proof}

\begin{lemma}[Circuit bound for $\mathrm{Acc}$]\label{hd-hyp:accfast}
For every $K\in\mathbb N$ there is $A_0\in\mathbb N$ such that for every $A\ge A_0$ the following holds. For all $h,n,w,w',e,s\in\mathbb N$, every vertex model $M$ and every $\mathrm{more}\in\{0,1\}$ with $2\le n$, $\mathrm{Fits}(M;h,n,K)$ and $w,w',e,s\le h^K$, the function $(X,a,f)\mapsto[\mathrm{Acc}(e,s;X,a,f)]$ (formed with $M,h,w,w',\mathrm{more}$) is of polynomial size with $(h,n,A)$.
\end{lemma}
\begin{proof}
Fix $L\ge\max(2,h)$; we use the circuit bounds of Lemma~\ref{hd-lem:closure} on $D_L$ with fan-in $n$. Put $B=K+2$. A digit of $X,a$ or $f$ in a prescribed constant position needs one coordinate entry (giving zero for positions $\ge L$). The two functions
\[
 u=X\bmod2^{h^3},\qquad z=z(X)
\]
are $B$-bounded. Each digit of $u$ is a digit of $X$ or zero, and $u<2^L$. If $w>0$, the target positions $wr+q$ ($r<h,\ q<w$) are distinct, so the sum defining $z$ has no carries and each digit of $z$ is a digit of $X$ or zero (one entry per digit, even if two target positions use the same digit of $X$); and $z<2^{wh}\le2^{L^{K+1}}$. For $w=0$, $z=0$. This argument uses the truncated indices in Definition~\ref{hd-def:frame} and works also for $w\ge w'$.

The constants $e,s,0,1,2,\mathrm{more}$ are $B$-bounded. Each of the conditions $X<2^{b_{h,w'}}$, $a<2^{\mathrm{len}_M}$, $f<2$ has the form $[\lfloor\cdot/2^c\rfloor=0]$ for a constant $c$, and such quotients are $B$-bounded by digit selection, for every $c$. The same bound holds for $u\bmod2^h$. Use the three functions of polynomial size
\[
 \mathrm{share}_M(a),\qquad \mathrm{sign}_M(a),\qquad
 [\mathrm{ok}_M(u,a,z)]
\]
with unused arguments set to zero. By Lemma~\ref{hd-lem:closure}(6) they are $(BK+B+1)$-bounded; reduce the sign modulo two by Lemma~\ref{hd-lem:closure}(5). Select the two branches of $\mathrm{par}$ and $\mathrm{expo}$ by $[f=1]$, using $[u\bmod2^h=0]$ in the exceptional branch of $\mathrm{expo}$, and compare the resulting values with $s,e$.

For $\mathrm{NA}$ compare the indicated digit of $X$ with $[f=1]$ and select between $[\mathrm{more}=1]\wedge[a=0]$ and the third function. For $\mathrm{Says}$ each of the $hw'\le L^{K+1}$ conditions compares a single digit with a digit of $a$ or with $[f=1]$. Which comparison is needed depends only on the constant index $q$. Take their conjunction by part (4), with the empty conjunction equal to one, and then take the conjunction of the seven conditions in $\mathrm{Acc}$.

A uniform exponent is obtained by setting $B_0=B$, $B_{j+1}=(K+12)B_j$ and $A_0=B_{16}$. For any argument bound $B_j\ge1$ all the exponents in parts (2)--(6) used here are at most $B_{j+1}$. Treat the prescribed digits, quotients, $u,z$ and constants above as depth zero. The three functions of polynomial size, basic comparisons and the indicator $[f=1]$ have depth at most one.

Taking parity, forming the exceptional branch of $\mathrm{NA}$ and comparing a digit with $[f=1]$ have depth at most two. The branch selections and the conjunction over $\mathrm{Says}$ have depth at most three. The two final comparisons and the conjunction in $\mathrm{NA}$ have depth at most four. Six more binary conjunctions suffice, so $A_0$ works independently of $L$ and of the allowed parameters. Increasing the exponent preserves both bounds defining functions of polynomial size.
\end{proof}

\begin{lemma}[A box with one tile]\label{hd-hyp:single}
Let $b\ge1$. Then $\mathrm{Good}_{\mathrm{Single}_b}(\mathrm{range}(b),1)$ and $\mathrm{Tight}_{\mathrm{Single}_b}(\mathrm{id},b)$ (Definition~\ref{def:r-box}). Moreover, for every commutative semiring $A$, every map $\Phi:\{\ast\}\times\bigcup_k\mathbb N^k\to A$ and every $z:\mathbb N\to\{0,1\}$,
\[
\mathrm{con}_{\mathrm{Single}_b}(2,\Phi,b,z)=\Phi\bigl(\ast,(z(0),\ldots,z(b-1))\bigr)\qquad\text{(Definition~\ref{def:r-expand})}.
\]
\end{lemma}
\begin{proof}
With $j$ copies of the tile, pairedness says that each $l$ has multiplicity $j[l<b]$ in the boundary list; so a boundary containing $0$ exactly once forces $j=1$ and has entries exactly $0,\ldots,b-1$. This proves tightness. For $\mathrm{range}(b)$ the unique diagram has one nonempty vertex with distinct symbols, all ports of sign one. It is linked because all its ports are at the same vertex.

To verify the remaining disc condition, let $f$ be a cycle after adjoining the outer vertex. Put $S(k)=\sum_{i<k} f(i)$ in $\mathbb F_2$, so $S(0)=S(b)=0$ by the vertex condition. Define
\[
 \varphi(k,1)=S(k),\qquad \varphi(k,0)=S(k+1).
\]
Then $\varphi(k,1)+\varphi(k,0)=f(k)$. On the inner vertex the turn condition reads $\varphi(k+1,1)=\varphi(k,0)$, and on the reversed outer vertex it reads $\varphi(k,0)=\varphi(k+1,1)$. At both ends it reads $S(b)=S(0)$. Thus every cycle is a boundary, proving goodness by Definition~\ref{def:r-disc}.

In the expansion every diagram over $\mathrm{lw}_b(z)$ projects to the unique one-tile diagram by Lemma~\ref{lem:r-expand}. If its tile is $(\ast,u)$, pairedness forces the decoration at the port $(k,1)$ to equal $z(k)$ for $0\le k<b$, and this choice works. So the total is the asserted summand, over any commutative semiring.
\end{proof}

\begin{lemma}\label{hd-lem:elem}
Let $h,w'\in\mathbb N$, $x:\mathbb N\to\mathbb N$, $y$ a setting for $(h,w')$ and $i<2^h$.
\begin{enumerate}[label=(\alph*)]
\item If $c_1,\ldots,c_m$ are counters with $c_\mu\ge0$ for all $\mu$, then $\mathrm{wt}(\sum_\mu c_\mu)=\prod_\mu\mathrm{wt}(c_\mu)$.
\item For $s\in\{0,1\}$: $\mathrm{tag}(0,s)\ge0$, $\mathrm{tag}(0,s)(0)=0$, and $\mathrm{wt}(\mathrm{tag}(0,s))=(-1)^s$.
\item $\mathrm{ln}_{x,y}(i)<2^{b_{h,w'}}$ and $\mathrm{ln}_{x,y}(i)\bmod2^{h^3}=\mathrm{in}_x(i)$.
\item $\mathrm{in}_x(i)\bmod2^h=i$.
\item If $M$ has share zero, then for all $a$ and all $f\in\{0,1\}$: $2^{\mathrm{expo}(\mathrm{ln}_{x,y}(i),a,f)}=2$ if $f=1$ and $i=0$, and $=1$ otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The sum $c=\sum_\mu c_\mu$ is $\ge0$, so
\[
\mathrm{wt}(c)=(-1)^{\sum_\mu c_\mu(1)}2^{-\sum_\mu c_\mu(0)}=\prod_\mu\bigl((-1)^{c_\mu(1)}2^{-c_\mu(0)}\bigr)=\prod_\mu\mathrm{wt}(c_\mu)
\]
(for $m=0$ both sides are $\mathrm{wt}(0)=1$). (b) By definition. (c) $\mathrm{ln}_{x,y}(i)=\sum_{k<b_{h,w'}}\xi_{x,y,i}(k)2^k<2^{b_{h,w'}}$, as $\xi_{x,y,i}(k)\in\{0,1\}$.

Since $h^3\le b_{h,w'}$, its residue modulo $2^{h^3}$ is
\[
    \sum_{k<h^3}\xi_{x,y,i}(k)2^k=\sum_{k<h^3}\mathrm{bit}_k(\mathrm{in}_x(i))2^k=\mathrm{in}_x(i),
\]
because $\mathrm{in}_x(i)<2^{h^3}$. (d) Since $h\le h^3$, $2^h$ divides $2^{h^3}$, so
\[
    \mathrm{in}_x(i)\bmod2^h=(i+2^hx(i))\bmod2^h=i.
\]
(e) For $f=1$, (c) and (d) give $\mathrm{expo}=[\,i=0\,]$; for $f=0$, $\mathrm{expo}=\mathrm{share}_M(a)=0$.
\end{proof}

\begin{lemma}[The sum of the node weights]\label{hd-lem:sumnode}
Let $h\ge1$, $w<w'$, let $M$ be a vertex model with share zero, $\mathrm{more}\in\{0,1\}$ and $x:\mathbb N\to\mathbb N$. Then
\[
\sum_y\ \prod_{i<2^h}\Bigl(\ \sum_{f<2}\ \sum_{a<2^{\mathrm{len}_M}}2^{\mathrm{expo}(\mathrm{ln}_{x,y}(i),a,f)}\,\mathrm{nw}\bigl(\mathrm{ln}_{x,y}(i),a,f\bigr)\Bigr)=M(h,w;x)+\mathrm{more},
\]
the outer sum running over all settings $y$ for $(h,w')$.
\end{lemma}
\begin{proof}
Write $\varepsilon_i(f)=2^{[f=1,\ i=0]}$. By Lemma~\ref{hd-lem:elem}(e), $2^{\mathrm{expo}}=\varepsilon_i(f)$ for all $y,a$. Expanding the product and exchanging finite sums, the left side is
\[
\sum_{f:[2^h)\to[2)}\ \sum_{a:[2^h)\to[2^{\mathrm{len}_M})}\Bigl(\prod_i\varepsilon_i(f_i)\Bigr)\sum_y\prod_i\mathrm{nw}\bigl(\mathrm{ln}_{x,y}(i),a_i,f_i\bigr)=\sum_f\sum_a\prod_i\bigl(\varepsilon_i(f_i)\Psi_i\bigr)
\]
by Lemma~\ref{hd-hyp:settings}, with $\Psi_i=\Psi_i(a,f)$ as there.

\emph{$f\equiv0$.} Then every agreement condition holds and $\varepsilon_i(0)=1$. Hence
\[
 \prod_i\Psi_i=\prod_i\left(\left[
  \mathrm{ok}_M\Big(\mathrm{in}_x(i),a_i,\sum_{r<h}(a_{\mathrm{nb}(i,r)}\bmod2^w)2^{wr}\Big)
 \right]\mathrm{wt}_M(a_i)\right).
\]
Summing over $a$ gives $M(h,w;x)$ by Definition~\ref{hd-def:machines}(2).

\emph{$f\equiv1$.} Then all neighbour agreement conditions hold and
\[
    \prod_i\bigl(\varepsilon_i(1)\Psi_i\bigr)=\prod_i[\mathrm{more}=1\text{ and }a_i=0],
\]
because the factor $\tfrac12$ at $i=0$ is cancelled by $\varepsilon_0(1)=2$. Summing over $a$: for $\mathrm{more}=1$ only $a\equiv0$ (admissible as $0<2^{\mathrm{len}_M}$) contributes, with value $1$; for $\mathrm{more}=0$ every term vanishes ($[2^h)\ne\emptyset$). So the sum is $\mathrm{more}$.

\emph{$f$ not constant.} As $\mathrm{nb}(k,0)=k+1$ for $k+1<2^h$, there is $i$ with $f_{\mathrm{nb}(i,0)}\ne f_i$ (otherwise $f\equiv f_0$ by induction). As $f_i,f_{\mathrm{nb}(i,0)}\in\{0,1\}$, exactly one is $1$, so the agreement condition fails, $\Psi_i=0$, and all terms with this $f$ vanish.

As $2^h\ge1$, the constant maps $0,1$ are distinct, so the total is $M(h,w;x)+\mathrm{more}$.
\end{proof}

\begin{lemma}[Counting the pairs satisfying $\mathrm{Acc}$]\label{hd-lem:sumacc}
Let $h,w,w'\in\mathbb N$, let $M$ be a vertex model with share zero, $\mathrm{more}\in\{0,1\}$, and let $L,X\in\mathbb N$ with $1\le L$, $\mathrm{len}_M\le L$ and $X<2^{b_{h,w'}}$. Then
\[
\sum_{(e,s)\in\{0,1\}^2}\#\bigl\{(f,a)\in[2^L)^2:\mathrm{Acc}(e,s;X,a,f)\bigr\}\cdot\mathrm{wt}(\mathrm{tag}(0,s))=\sum_{f<2}\ \sum_{a<2^{\mathrm{len}_M}}2^{\mathrm{expo}(X,a,f)}\,\mathrm{nw}(X,a,f).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{hd-lem:elem}(b), $\mathrm{wt}(\mathrm{tag}(0,s))=(-1)^s$. If $\mathrm{Acc}(e,s;X,a,f)$ holds then $f<2$ and $a<2^{\mathrm{len}_M}$; conversely $[2)\subseteq[2^L)$ as $L\ge1$, and $[2^{\mathrm{len}_M})\subseteq[2^L)$ as $\mathrm{len}_M\le L$. Using also $X<2^{b_{h,w'}}$, the left side equals
\[
\sum_{f<2}\ \sum_{a<2^{\mathrm{len}_M}}\ \sum_{(e,s)\in\{0,1\}^2}\bigl[\mathrm{expo}(X,a,f)=e,\ \mathrm{par}(a,f)=s,\ \mathrm{Says}(X,a,f),\ \mathrm{NA}(X,a,f)\bigr](-1)^s .
\]
Fix $f<2$ and $a$. Since $M$ has share zero, $\mathrm{expo}(X,a,f)\in\{0,1\}$ (it is a bracket if $f=1$, and $\mathrm{share}_M(a)=0$ if $f=0$), and $\mathrm{par}(a,f)\in\{0,1\}$. So exactly one pair $(e,s)\in\{0,1\}^2$ satisfies the first two conditions, and the inner sum is $[\mathrm{Says}\wedge\mathrm{NA}](-1)^{\mathrm{par}(a,f)}$. On the right, $2^{\mathrm{expo}}\mathrm{nw}=2^{\mathrm{expo}}[\mathrm{Says}\wedge\mathrm{NA}](-1)^{\mathrm{par}}2^{-\mathrm{expo}}$ is the same number.
\end{proof}

\begin{proposition}[Drawing a family of networks]\label{hd-prop:planes}
Let $h,w\in\mathbb N$ and $b=b_{h,w}$, let $\Theta$ be a finite set, $s:\Theta\to\{0,1\}$, and $N_\theta:\bigcup_j\mathbb N^j\to\mathbb N$ ($\theta\in\Theta$). Let $r,n,m,k\in\mathbb N$ with
\[
1\le b,\qquad2\le m,\qquad\mathrm{Plane}_m(k,b,N_\theta)\ \text{for all }\theta,\qquad k\le2^r,\qquad|\Theta|\,k\,m^3\le2^n,\qquad2\le r.
\]
Then there is a counted tile set $P$ with $\mathrm{Fits}_P(b,r,n)$, $P$ whole, and for every $x:\mathbb N\to\mathbb N$
\[
\mathrm{val}_P(h,w,x)=\sum_y\ \prod_{i<2^h}\Bigl(\ \sum_{\theta\in\Theta}N_\theta\bigl((\xi_{x,y,i}(0),\ldots,\xi_{x,y,i}(b-1))\bigr)\,\mathrm{wt}\bigl(\mathrm{tag}(0,s(\theta))\bigr)\Bigr),
\]
the outer sum running over all settings $y$ for $(h,w)$.
\end{proposition}
\begin{proof}
\emph{Drawing.} Apply the draw claim, which holds by Proposition~\ref{prop:d-draw}, to $S=\mathrm{Single}_b$, $b$, $M=1$, $m:=2$, $m':=m$, $K:=k$, the tag set $\Theta$, $\mathrm{sh}(\theta)=\ast$, $\mathrm{ct}(\theta)=\mathrm{tag}(0,s(\theta))$, $k(\theta)=k$ and the $N_\theta$. Its hypotheses hold: $b\ge1$; $2\le2\le m$; $\mathrm{Good}_S(\mathrm{range}(b),1)$ and $\mathrm{Tight}_S(\mathrm{id},b)$ by Lemma~\ref{hd-hyp:single}; and $k(\theta)=k\le k$ and $\mathrm{Plane}_m(k,|\pi_S(\ast)|,N_\theta)$ with $|\pi_S(\ast)|=b$.

We obtain a box $P'$ over $\mathbb N\times\mathbb N$ and $c:T_{P'}\to\mathcal C$ with \ref{it:r-d1}--\ref{it:r-d5}. Let $P$ be the counted tile set with box $P'$, count $\kappa_P=c$ and start $\sigma_P=0$.

\emph{Coordinates of $c$.} By \ref{it:r-d3}, each $c(t)$ is $0$ or some $\mathrm{tag}(0,s(\theta))$. Hence $c(t)(j)\in\{0,1\}$ for all $j$, $c(t)(0)=0$, and $c(t)(j)=0$ for $j\ge2$.

\emph{Fits and wholeness.} (F1): by \ref{it:r-d1}, $\mathrm{Good}_{P'}(\mathrm{lw}_b(x),k\cdot1)$ for all $x$, and $k\le2^r$, so every diagram has at most $2^r$ tiles; the disc condition is part of \ref{it:r-d1}. (F2): \ref{it:r-d1}. (F3): \ref{it:r-d3}. (F4): $|T_{P'}|\le|\Theta|\,k\,m^3\le2^n$ by \ref{it:r-d2}. (F5): $|c(t)(j)|\le1\le2^r$. (F6), (F8): $\sigma_P=0$. (F7): for $j\ge r\ge2$, $c(t)(j)=0$. Wholeness: $c(t)(0)=0$ and $\sigma_P(0)=0$.

\emph{Value.} By (F1) and Lemma~\ref{lem:r-framesum}(b), with $\sigma_P=0$,
\[
\mathrm{val}_P(h,w,x)=\mathrm{ev}_0\Bigl(\sum_y\prod_{i<2^h}\mathrm{tot}_{P'}\bigl(\mathrm{lw}_b(\xi_{x,y,i}),t\mapsto[c(t)]\bigr)\Bigr).
\]
For $\eta=\xi_{x,y,i}:\mathbb N\to\{0,1\}$, \ref{it:r-d5} and Lemma~\ref{hd-hyp:single} (all tags have shape $\ast$) give
\[
\mathrm{tot}_{P'}(\mathrm{lw}_b(\eta),[c])=\mathrm{con}_S\Bigl(2,(\ast,ys)\mapsto\sum_\theta N_\theta(ys)[\mathrm{ct}(\theta)],b,\eta\Bigr)=\sum_\theta N_\theta(\eta_{<b})\,[\mathrm{tag}(0,s(\theta))],
\]
where $\eta_{<b}=(\eta(0),\ldots,\eta(b-1))$. Expanding the product over $i$ and using $[c][c']=[c+c']$,
\[
\prod_{i<2^h}\Bigl(\sum_\theta N_\theta(\eta^{(i)}_{<b})[\mathrm{tag}(0,s(\theta))]\Bigr)=\sum_{\vartheta:[2^h)\to\Theta}\Bigl(\prod_iN_{\vartheta_i}(\eta^{(i)}_{<b})\Bigr)\Bigl[\sum_i\mathrm{tag}(0,s(\vartheta_i))\Bigr],
\]
with $\eta^{(i)}=\xi_{x,y,i}$. The additive map $\mathrm{ev}_0$ sends $n[c]$ to $n\,\mathrm{wt}(c)$, and by Lemma~\ref{hd-lem:elem}(a),(b),
\[
    \mathrm{wt}(\sum_i\mathrm{tag}(0,s(\vartheta_i)))=\prod_i\mathrm{wt}(\mathrm{tag}(0,s(\vartheta_i))).
\]
Re-collecting the sum over $\vartheta$ into a product of sums gives the formula.
\end{proof}

\begin{theorem}[From vertex models to counted tile sets]\label{hd-thm:machine}
For every $K\in\mathbb N$ there is $K'\in\mathbb N$ such that for all sufficiently large $t$ the following holds. Let $h,n,w,w'\in\mathbb N$, let $M$ be a vertex model and $\mathrm{more}\in\{0,1\}$, with
\[
h=16^t,\qquad2^t\le n,\qquad w<w',\qquad w'\le h^K,\qquad\mathrm{Fits}(M;h,n,K),\qquad M\text{ has share zero}.
\]
Then there is a whole counted tile set $P$ with $\mathrm{Fits}_P(b_{h,w'},K't,K'n)$ and
\[
\mathrm{val}_P(h,w',x)=M(h,w;x)+\mathrm{more}\qquad\text{for all }x:\mathbb N\to\mathbb N.
\]
One may take $K'=8(K+4)A+22$, where $A=\max(A_0,1)$ with $A_0$ as in Lemma~\ref{hd-hyp:accfast} for $K$, and ``sufficiently large'' means $t\ge1$.
\end{theorem}
\begin{proof}
Let $t\ge1$ and $h,n,w,w',M,\mathrm{more}$ be as stated. Put $L=h^{K+4}$, $b=b_{h,w'}$ and $C=8(K+4)A$.

\emph{Elementary bounds.} $h=16^t\ge16$; $n\ge2^t\ge2$; $1\le h^K$; $2\le h\le L$. Next, $b=h^3+2hw'\ge1$, and
\[
b\le h^3+h\cdot h\cdot h^K\le h^{K+3}+h^{K+3}=2h^{K+3}\le h^{K+4}=L .
\]
Finally $h=2^{4t}$, so $L=2^{4t(K+4)}$ and $L^{2A}=2^{Ct}$.

\emph{Plane networks.} For $(e,s)\in\{0,1\}^2$ we have $e,s\le1\le h^K$, $w<w'\le h^K$, $n\ge2$ and $\mathrm{Fits}(M;h,n,K)$, so by Lemma~\ref{hd-hyp:accfast} (with $A\ge A_0$) the indicator of $\mathrm{Acc}(e,s;\cdot)$ is of polynomial size with $(h,n,A)$. Since $\mathrm{Acc}(e,s;X,a,f)$ implies $X<2^b$, Lemma~\ref{hd-hyp:plane} gives $N_{e,s}$ with $\mathrm{Plane}_{2^{n+3}}(k_0,b,N_{e,s})$, $k_0=4(4L+L^A+2)^2$, and
\[
N_{e,s}\bigl((z(0),\ldots,z(b-1))\bigr)=\#\Bigl\{(f,a)\in[2^L)^2:\mathrm{Acc}\Bigl(e,s;\sum_{k<b}2^kz(k),a,f\Bigr)\Bigr\}.
\]
As $A\ge1$ and $L\ge2$, $4L+L^A+2\le4L^A+L^A+2L^A\le8L^A$, hence
\[
k_0\le4\cdot64\,L^{2A}=2^{Ct+8}.
\]

\emph{Drawing.} Apply Proposition~\ref{hd-prop:planes} with $(h,w')$ in place of $(h,w)$, $\Theta=\{0,1\}^2$, $s(e,s)=s$, $m=2^{n+3}$, $k=k_0$, $r=(C+22)t$ and $n$ replaced by $(C+22)n$. Its hypotheses hold: $1\le b$; $2\le2^{n+3}$; the plane relations above; $k_0\le2^{Ct+8}\le2^{(C+22)t}$ as $8\le22t$;
\[
|\Theta|\,k_0\,m^3\le4\cdot2^{Ct+8}\cdot2^{3n+9}=2^{Ct+3n+19}\le2^{(C+22)n},
\]
because $Ct\le Cn$ and $3n+19\le22n$ (as $n\ge1$); and $2\le(C+22)t$. We obtain a whole $P$ with $\mathrm{Fits}_P(b,(C+22)t,(C+22)n)$, which is $\mathrm{Fits}_P(b_{h,w'},K't,K'n)$ for $K'=C+22$, and for every $x$
\[
\mathrm{val}_P(h,w',x)=\sum_y\prod_{i<2^h}\Bigl(\sum_{(e,s)\in\{0,1\}^2}N_{e,s}\bigl((\xi_{x,y,i}(k))_{k<b}\bigr)\,\mathrm{wt}(\mathrm{tag}(0,s))\Bigr).
\]

\emph{Value.} As $\sum_{k<b}2^k\xi_{x,y,i}(k)=\mathrm{ln}_{x,y}(i)$,
\[
    N_{e,s}(\ldots)=\#\{(f,a)\in[2^L)^2:\mathrm{Acc}(e,s;\mathrm{ln}_{x,y}(i),a,f)\}.
\]
Lemma~\ref{hd-lem:sumacc}, with $L\ge1$, $\mathrm{len}_M\le h^K\le L$ (by $\mathrm{Fits}(M;h,n,K)$) and $\mathrm{ln}_{x,y}(i)<2^b$ (Lemma~\ref{hd-lem:elem}(c)), turns the inner sum over $(e,s)$ into $\sum_{f<2}\sum_{a<2^{\mathrm{len}_M}}2^{\mathrm{expo}}\mathrm{nw}$ at $X=\mathrm{ln}_{x,y}(i)$. Lemma~\ref{hd-lem:sumnode}, with $h\ge1$, $w<w'$ and share zero, gives $\mathrm{val}_P(h,w',x)=M(h,w;x)+\mathrm{more}$.
\end{proof}

\subsubsection{The universal and narrowing systems are whole}\label{hd-sec:univwhole}

\begin{lemma}[Node inputs for a tile set]\label{hd-lem:input}
Let $h,w,V\in\mathbb N$ and let $P$ be a counted tile set with
\[
25\le h,\qquad b_{h,w}\le2^h,\qquad\mathrm{Fits}_P(b_{h,w},h,h),\qquad\mathrm{Size}_P(h,w,V),\qquad P\text{ whole}.
\]
Then there is $x:\mathbb N\to\mathbb N$ such that every solution $R$ of the universal system $U_h$ (Definition~\ref{hd-def:universal}) at $x$ has $|R|\le2^h(V+1)$, $\mathrm{WholeAt}(U_h,h,x)$ holds, and $U_h(h;x)=\mathrm{val}_P(h,w,x)$.
\end{lemma}
\begin{proof}
Take $x$ as in Lemma~\ref{hd-lem:uinput}. Theorem~\ref{hd-thm:universal}(1),(2) gives the value identity and the bound on solutions. For wholeness, the proof of Theorem~\ref{hd-thm:universal} (paragraphs \emph{Ports} and \emph{Surfaces are sets}) shows that every solution $R$ of $U_h$ at $x$ is $\mathrm{run}(Y)$ for a surface $Y$ of $P$ which is a set of placed tiles, and that $\Sigma_x(\mathrm{run}(Y))=\kappa^{\mathrm{fr}}(Y)$. By Lemma~\ref{hd-lem:wholeframe},
\[
    \Sigma_x(R)(0)=\kappa^{\mathrm{fr}}(Y)(0)=0.
\]
\end{proof}

\begin{theorem}[The universal system with whole counters]\label{hd-thm:univ}
There is $K\in\mathbb N$ such that for every $B\in\mathbb N$ and all sufficiently large $t$ the following holds. Let $h,w\in\mathbb N$ with $h=16^t$ and $w\le h^B$. Then there is a system $S$ with $\mathrm{Fits}(S;h,2^t,K,h^{B+4})$ such that for every whole counted tile set $P$ with $\mathrm{Fits}_P(b_{h,w},h,h)$ and $\mathrm{Size}_P(h,w,h^B)$ there is $x$ with
\[
\mathrm{Small}(S;h,h^{B+4},x),\qquad\mathrm{WholeAt}(S,h,x),\qquad S(h;x)=\mathrm{val}_P(h,w,x).
\]
\end{theorem}
\begin{proof}
Let $K=K_0$ be the constant of Lemma~\ref{hd-lem:ufits}. Given $B$, let $t$ be so large that $t\ge1$, $h=16^t\ge25$ and $h^{B+4}\le2^h$ (Lemma~\ref{lem:r-twopow}). Let $w\le h^B$ and put $S=U_h$. Lemma~\ref{hd-lem:ufits}, with $n=2^t\ge2$ and $V=h^{B+4}\ge h^4$, gives $\mathrm{Fits}(U_h;h,2^t,K_0,h^{B+4})$. Let $P$ be whole with $\mathrm{Fits}_P(b_{h,w},h,h)$ and $\mathrm{Size}_P(h,w,h^B)$. Then
\[
b_{h,w}=h^3+2hw\le h^{B+3}+2h^{B+3}=3h^{B+3}\le h^{B+4}\le2^h,
\]
so Lemma~\ref{hd-lem:input} with $V=h^B$ gives $x$ with $\mathrm{WholeAt}(U_h,h,x)$, $U_h(h;x)=\mathrm{val}_P(h,w,x)$, and $|R|\le2^h(h^B+1)$ for every solution $R$. For $\mathrm{Small}(U_h;h,h^{B+4},x)$: $\mathrm{key}(a)=a$ is injective on every solution, and every item has degree $\mathrm{td}+2\le5$, so
\[
\sum_{a\in R}(\mathrm{deg}(a)+1)\le6|R|\le6\cdot2^h(h^B+1)\le2^h\cdot12h^B\le2^hh^{B+4},
\]
using $h^B\ge1$ and $12\le h^4$.
\end{proof}

\begin{theorem}[Narrowing with whole counters]\label{hd-thm:narrowwhole}
For every $C\in\mathbb N$ there are $B,K\in\mathbb N$ such that for all sufficiently large $t$ the following holds. Let $h,n,w\in\mathbb N$ and let $P$ be a counted tile set with
\[
h=16^t,\quad2^t\le n,\quad n\le h,\quad w\le h^{B+C},\quad\mathrm{Fits}_P(b_{h,w},h,n),\quad\mathrm{Size}_P(h,w,h^{B+C}),\quad P\text{ whole}.
\]
Then there is a system $S$ with $\mathrm{Fits}(S;h,n,K,h^B)$ such that for every $x$:\ $\mathrm{Small}(S;h,h^B,x)$, $\mathrm{WholeAt}(S,h,x)$ and $S(h;x)=\mathrm{val}_P(h,w,x)$.
\end{theorem}
\begin{proof}
Take $B,K$ and the threshold for $t$ from Theorem~\ref{hd-thm:narrow} (there $B=A+1$ with $A=69(C+1)+3$), and $S=S_P$ as in its proof. Theorem~\ref{hd-thm:narrow} gives $\mathrm{Fits}(S;h,n,K,h^B)$, and $\mathrm{Small}(S;h,h^B,x)$ and $S(h;x)=\mathrm{val}_P(h,w,x)$ for every $x$. It remains to show $\mathrm{WholeAt}(S,h,x)$. Let $R$ be a solution of $S_P$ at $x$; its elements are valid.

Since $h>0$, the zeroth component of the counter of a port datum is $\mathrm{plus}(\cdot,0)-\mathrm{minus}(\cdot,0)$ (Definition~\ref{hd-def:systems}(1)). By Definition~\ref{hd-def:narrowsys} and $c^+-c^-=c$ for the positive and negative parts of integers, the node contributes $\sigma_P(0)=0$ and each valid item $a'$ contributes
\[
 \sum_{y\in X_{a'}}\mathrm{ct}(\tau_{\mathrm{vt}(y)})(0)=0,
\]
since $\mathrm{ct}(\tau)$ is either zero or $\kappa_P(t_\tau)$ and $P$ is whole. Summing gives $\Sigma_x(R)(0)=0$.
\end{proof}

\subsubsection{The diagonal argument}\label{hd-sec:diag}

\begin{proposition}[Comparison modulo the prescribed integer]\label{hd-prop:modeq}
Let $p\in\mathbb N$ and assume the round claim modulo $p$ (Definition~\ref{def:r-round}). For all $K,B\in\mathbb N$ there is $K'\ge1$ such that for all sufficiently large $t$ the following holds. Let $h,n\in\mathbb N$, let $S$ be a system and $\mathrm{more}\in\{0,1\}$, with
\[
h=16^t,\qquad2^t\le n,\qquad K'n\le h,\qquad\mathrm{Fits}(S;h,n,K,h^B).
\]
Then there is a whole counted tile set $P$ with
\[
\mathrm{Fits}_P\bigl(b_{h,h^{B+12}},h,2^t(K'n)\bigr),\qquad\mathrm{Size}_P(h,h^{B+12},h^{B+15}),
\]
such that for every $x$ with $\mathrm{Small}(S;h,h^B,x)$ and $\mathrm{WholeAt}(S,h,x)$,
\[
\mathrm{val}_P(h,h^{B+12},x)\equiv S(h;x)+\mathrm{more}\pmod{(p:\R)}.
\]
\end{proposition}
\begin{proof}
\emph{Constants.} Let $K_1$ be given by Theorem~\ref{hd-thm:pack} for $K+B$, $K_2$ by Theorem~\ref{hd-thm:sort} for $K_1+B+1$, and $K_3$ by Theorem~\ref{hd-thm:machine} for $K_2+B+12$. Put $K'=K_3+1\ge1$ and $K^\ast=K_3+4(B+14)$. Let $t\ge1$ be so large that Theorems~\ref{hd-thm:pack}, \ref{hd-thm:sort} and~\ref{hd-thm:machine} apply at $t$ with these constants, and Proposition~\ref{prop:r-compress} (which uses the round claim modulo $p$) applies at $t$ with the constant $K^\ast$. Let $h,n,S,\mathrm{more}$ be as stated and put $w'=h^{B+12}$, $b=b_{h,w'}$, $n'=(K_3+1)n=K'n$.

\emph{Elementary bounds.} $h\ge16$; $n\le n'\le h$; $2^t\le n\le n'$. Since $h^3\le h^{B+13}$,
\[
b=h^3+2h^{B+13}\le3h^{B+13}\le h^{B+14}=2^{4(B+14)t}\le2^{K^\ast t}.
\]
Monotonicity in $K$ of $\mathrm{Fits}$ for systems, matching models and vertex models ($h\ge1$; Definitions~\ref{hd-def:systems} and~\ref{hd-def:mpfits}) is used without comment.

\emph{Pack.} $\mathrm{Fits}(S;h,n,K+B,h^B)$ and $B\le K+B$, and $n\le h$. Theorem~\ref{hd-thm:pack} gives a matching model $M_1$ with share zero and $\mathrm{Fits}(M_1;h,n,K_1)$, and $M_1(h,h^{B+1};x)=S(h;x)$ whenever $\mathrm{Small}(S;h,h^B,x)$ and $\mathrm{WholeAt}(S,h,x)$.

\emph{Sort.} $\mathrm{Fits}(M_1;h,n,K_1+B+1)$ and $B+1\le K_1+B+1$. Theorem~\ref{hd-thm:sort} gives a vertex model $M_2$ with share zero, $\mathrm{Fits}(M_2;h,n,K_2)$ and $M_2(h,h^{B+11};x)=M_1(h,h^{B+1};x)$ for all $x$.

\emph{Vertex model.} $h^{B+11}<h^{B+12}=w'\le h^{K_2+B+12}$ (as $h\ge2$), and $\mathrm{Fits}(M_2;h,n,K_2+B+12)$. Theorem~\ref{hd-thm:machine} with $w=h^{B+11}$, $w'$ and $\mathrm{more}$ gives a whole $P_3$ with $\mathrm{Fits}_{P_3}(b,K_3t,K_3n)$ and $\mathrm{val}_{P_3}(h,w',x)=M_2(h,h^{B+11};x)+\mathrm{more}$ for all $x$.

\emph{Compress.} By Lemma~\ref{lem:r-mono}(a), $\mathrm{Fits}_{P_3}(b,K^\ast t,n')$, as $K_3t\le K^\ast t$ and $K_3n\le n'$. With $h=16^t$, $2^t\le n'\le h$, $b\le2^{K^\ast t}$ and $P_3$ whole, Proposition~\ref{prop:r-compress} gives a whole $P$ with $\mathrm{Fits}_P(b,h,2^tn')$, $\mathrm{Size}_P(h,w',hb)$ and $\mathrm{val}_P(h,w',x)\equiv\mathrm{val}_{P_3}(h,w',x)\pmod{(p:\R)}$ for all $x$.

Since $hb\le h\cdot h^{B+14}=h^{B+15}$, Lemma~\ref{lem:r-mono}(b) gives $\mathrm{Size}_P(h,w',h^{B+15})$; and $2^tn'=2^t(K'n)$.

\emph{Value.} For $x$ with $\mathrm{Small}(S;h,h^B,x)$ and $\mathrm{WholeAt}(S,h,x)$,
\begin{align*}
\mathrm{val}_P(h,w',x)&\equiv\mathrm{val}_{P_3}(h,w',x)
 =M_2(h,h^{B+11};x)+\mathrm{more}\\
 &=M_1(h,h^{B+1};x)+\mathrm{more}
 =S(h;x)+\mathrm{more}\pmod{(p:\R)}.\qedhere
\end{align*}
\end{proof}

\begin{theorem}[Diagonal contradiction]\label{hd-thm:diagonal}
Let $p\in\mathbb N$. If the round claim modulo $p$ holds, then $p=1$.
\end{theorem}
\begin{proof}
\emph{Constants.} Let $K_U$ be the constant of Theorem~\ref{hd-thm:univ}, and $B,K_N$ the constants of Theorem~\ref{hd-thm:narrowwhole} for $C=34$. Let $A_1\ge1$ be the constant of Proposition~\ref{hd-prop:modeq} for $(K,B):=(K_U,B+19)$, and $A_2\ge1$ that for $(K,B):=(K_N,B)$. Choose $t$ such that Theorem~\ref{hd-thm:univ} with $B+15$ in place of $B$, Theorem~\ref{hd-thm:narrowwhole}, and both instances of Proposition~\ref{hd-prop:modeq} apply at $t$, and $t\ge A_1A_2$. Put $h=16^t$ and $n_1=2^t(A_1\,2^t)$.

\emph{Elementary bounds.} Since $A_1,A_2\ge1$ and $A_1A_2\le t<2^t$,
\[
A_1\,2^t\le n_1\le A_2n_1\le2^tA_2n_1=A_1A_2\,(2^t)^3\le2^t(2^t)^3=16^t=h,
\]
and $2^t\le n_1$.

\emph{Step 1 (universal system).} Theorem~\ref{hd-thm:univ} (with $B+15$) applied to $w=h^{B+12}\le h^{B+15}$ gives a system $U$ with $\mathrm{Fits}(U;h,2^t,K_U,h^{B+19})$ and the universal property for whole $P$ with $\mathrm{Fits}_P(b_{h,h^{B+12}},h,h)$ and $\mathrm{Size}_P(h,h^{B+12},h^{B+15})$.

\emph{Step 2 (shift by one).} Since $A_1\,2^t\le h$, apply Proposition~\ref{hd-prop:modeq} with constant $A_1$ to $U$ at $n=2^t$ and $\mathrm{more}=1$. We obtain a whole $P_1$ satisfying $\mathrm{Fits}_{P_1}(b_{h,h^{B+31}},h,n_1)$ and $\mathrm{Size}_{P_1}(h,h^{B+31},h^{B+34})$. For every $x$ satisfying $\mathrm{Small}(U;h,h^{B+19},x)$ and $\mathrm{WholeAt}(U,h,x)$ we have
\begin{equation}\label{hd-eq:shift}
\mathrm{val}_{P_1}(h,h^{B+31},x)\equiv U(h;x)+1\pmod{(p:\R)}.
\end{equation}

\emph{Step 3 (narrowing).} Theorem~\ref{hd-thm:narrowwhole} ($C=34$) applies to $P_1$ with $n=n_1$ and $w=h^{B+31}$: $2^t\le n_1\le h$, $h^{B+31}\le h^{B+34}$, and the fits, size and wholeness conditions hold. It gives a system $S$ with $\mathrm{Fits}(S;h,n_1,K_N,h^B)$ and, for every $x$, $\mathrm{Small}(S;h,h^B,x)$, $\mathrm{WholeAt}(S,h,x)$ and $S(h;x)=\mathrm{val}_{P_1}(h,h^{B+31},x)$.

\emph{Step 4 (no shift).} Since $2^t\le n_1$ and $A_2n_1\le h$, apply Proposition~\ref{hd-prop:modeq} with constant $A_2$ to $S$ at $n=n_1$ and $\mathrm{more}=0$. We obtain a whole $P_2$ satisfying $\mathrm{Fits}_{P_2}(b_{h,h^{B+12}},h,2^tA_2n_1)$ and $\mathrm{Size}_{P_2}(h,h^{B+12},h^{B+15})$. By Step 3 the conditions $\mathrm{Small}$ and $\mathrm{WholeAt}$ hold for every $x$, so
\[
 \mathrm{val}_{P_2}(h,h^{B+12},x)\equiv S(h;x)\pmod{(p:\R)}
 \qquad\text{for every }x.
\]

\emph{Step 5 (diagonal input).} By Lemma~\ref{lem:r-mono}(a) and $2^tA_2n_1\le h$, $\mathrm{Fits}_{P_2}(b_{h,h^{B+12}},h,h)$. The universal property of $U$ (Step 1) gives $x$ with $\mathrm{Small}(U;h,h^{B+19},x)$, $\mathrm{WholeAt}(U,h,x)$ and $U(h;x)=\mathrm{val}_{P_2}(h,h^{B+12},x)$.

\emph{Step 6 (contradiction modulo $p$).} At this $x$, Steps 5, 4 and 3 give
\[
U(h;x)=\mathrm{val}_{P_2}(h,h^{B+12},x)\equiv S(h;x)=\mathrm{val}_{P_1}(h,h^{B+31},x)\pmod{(p:\R)},
\]
whereas \eqref{hd-eq:shift} gives
\[
    \mathrm{val}_{P_1}(h,h^{B+31},x)\equiv U(h;x)+1\pmod{(p:\R)}.
\]
Subtracting, $1=zp$ for some $z\in\Z$; as $p\in\mathbb N$, $p=1$.
\end{proof}

\begin{theorem}[Conclusion of Theorem~\ref{thm:crossingclaim}]\label{hd-thm:crossing}
For every prime $p$, crossings do not have subexponential thin rank modulo $p$.
\end{theorem}
\begin{proof}
Let $p$ be prime and suppose that crossings have subexponential thin rank modulo $p$ (Definition~\ref{def:crossingbuilt}). Since $p\ge1$, Proposition~\ref{prop:treesclaim} gives $\mathrm{TC}(p)$, which is the trees claim modulo $p$ of Definition~\ref{def:r-trees} (see (N8) in \S\ref{hd-sec:conv}). The cut claim holds by Corollary~\ref{thm:ct-cut-holds} and the draw claim by Proposition~\ref{prop:d-draw}.

By Proposition~\ref{prop:r-round} the round claim modulo $p$ holds, and Theorem~\ref{hd-thm:diagonal} gives $p=1$, contradicting primality.
\end{proof}

\paragraph{Why the shift is one.}
The tiles in Theorem~\ref{hd-thm:machine} carry counters $\mathrm{tag}(0,s)$ with zero in coordinate $0$. By Lemmas~\ref{hd-lem:sumnode} and~\ref{hd-lem:sumacc} this removes the factor $2^{-\mathrm{expo}}$ from the node weights. The branch $f\equiv1$ therefore contributes $\prod_i[\mathrm{more}=1,\ a_i=0]$ before summing over $a$, and contributes exactly $\mathrm{more}$ afterwards.

So the shift is a unit even at $p=2$. Wholeness is needed to pass congruences through the compression; in the last comparison $1\in p\Z$ is forced even for real values.

\subsection{From crossing lower bounds to far matrices}\label{sw:sec}

\sectionopening{In this subsection, we deduce from Theorem~\ref{thm:crossingclaim} a polynomial separating the exchange matrix from sums of Kronecker products with a perturbation of small rank.}

We use the crossing lower bound to separate a matrix over $\overline{\mathbb F_p}$ from a family of approximants by a polynomial, which excludes it even from the Zariski closure of that family.

\emph{Conventions.} $\log_2$ is the base-$2$ logarithm, with the convention $\log_2 0=0$. For a finite nonempty set $I$ and $g:I\to\mathbb R$, $\mathbb E_{i\in I}\,g(i)=|I|^{-1}\sum_{i\in I}g(i)$. For a statement $S$, $\mathbf 1[S]\in\{0,1\}$ is its indicator, viewed in whichever ring is relevant. For sets $\alpha,P$, $\alpha^P$ is the set of maps $P\to\alpha$, and $x_v$ is the value of $x\in\alpha^P$ at $v\in P$. A \emph{finite set} may be empty unless we say otherwise.

\subsubsection{The statement}

\begin{definition}\label{sw:def-far}
Let $K$ be a field and $\iota$, $d$ finite sets.
\begin{enumerate}[label=(\alph*)]
\item The \emph{exchange matrix} $X_{\iota,d}$ on $\iota\times\iota\times d$ has entries
\[
 X_{\iota,d}((i,j,k),(i',j',k'))=\delta_{i,j'}\delta_{j,i'}\delta_{k,k'}.
\]
\item For $w\in K^{\iota\times\iota}$ and a square matrix $a$ indexed by $\iota\times d$, the Kronecker product $w\otimes a$ is the matrix indexed by $\iota\times(\iota\times d)=\iota\times\iota\times d$ with entries $(w\otimes a)((i,y),(i',y'))=w(i,i')\,a(y,y')$. An integer matrix $w\in\mathbb Z^{\iota\times\iota}$ is mapped to $K^{\iota\times\iota}$ entrywise.
\item Let $\varepsilon\in\mathbb R$ and let $\mathcal L$ be a finite set of matrices in $\mathbb Z^{\iota\times\iota}$. Then $\mathcal L$ is \emph{$\varepsilon$-far over $K$} if for every nonempty finite set $d$ there is a polynomial $f$ over $K$ in variables $z_{r,s}$, $r,s\in\iota\times\iota\times d$, such that $f(X_{\iota,d})\ne0$ and
\[
f\Big(\bigl(\sum_{w\in\mathcal L}w\otimes\alpha(w)\bigr)+E\Big)=0
\]
for every map $\alpha$ from $\mathbb Z^{\iota\times\iota}$ to the $(\iota\times d)\times(\iota\times d)$ matrices over $K$ and every matrix $E$ over $K$ indexed by $\iota\times\iota\times d$ with
\[
    \operatorname{rank}E\le\varepsilon\,|\iota\times\iota\times d|.
\]
Here a polynomial is evaluated at a matrix by substituting its $(r,s)$ entry for $z_{r,s}$.
\end{enumerate}
\end{definition}

Equivalently, $\mathcal L$ is $\varepsilon$-far if, for every nonempty finite $d$, $X_{\iota,d}$ lies outside the Zariski closure (on $K$-points, defined by polynomials over $K$) of the set of matrices $\bigl(\sum_{w\in\mathcal L}w\otimes\alpha(w)\bigr)+E$ with $\operatorname{rank}E\le\varepsilon|\iota|^2|d|$.

\begin{definition}\label{sw:def-shortwords}
A field $K$ has the \emph{short words property} if there is a real $c>0$ such that for infinitely many $n\in\mathbb N$ the following holds: for every finite set $\iota$, every $q\in\mathbb N$ and every finite set $\mathcal L\subseteq\mathbb Z^{\iota\times\iota}$ with $|\iota|=2^q$, $n\le q\le2n$ and $|\mathcal L|\le2^{c\sqrt n}$, $\mathcal L$ is $c$-far over $K$.
\end{definition}

\begin{theorem}\label{sw:main}
Let $p$ be a prime. If crossings do not have subexponential thin rank modulo $p$ (Definition~\ref{def:crossingbuilt}), then $\overline{\mathbb F_p}$ has the short words property.
\end{theorem}

The proof is completed in~\S\ref{sw:sec-main}.

\begin{remark}\label{sw:rem-signif}
Theorems~\ref{thm:crossingclaim} and~\ref{sw:main} together supply for each prime $p$ a constant $c>0$ and infinitely many $n$ for which the following holds simultaneously for $n\le q\le2n$, $|\iota|=2^q$, $|\mathcal L|\le2^{c\sqrt n}$ and every nonempty finite $d$. With $N=2^{2q}|d|$, the exchange matrix $X_{\iota,d}$ lies outside the Zariski closure of
\[
 \Bigl\{\bigl(\textstyle\sum_{w\in\mathcal L}w\otimes\alpha(w)\bigr)+E:\ \alpha\text{ as in Definition~\ref{sw:def-far}},\ \operatorname{rank}E\le cN\Bigr\}.
\]

Definition~\ref{sw:def-far} fixes the left factors over $\mathbb F_p$. Corollary~\ref{sw:univpoly} below will allow them to vary. The distinction from perturbations supported on few entries is essential, since setting the unique nonzero entry in each column to zero annihilates this permutation matrix. If $\gamma=\mu(\omega_{02})+\mu(\omega_{13})-1>0$ for the price $\mu$ of Proposition~\ref{sw:exists-square}, the construction takes $c_0=\gamma^3/8$ and $c=\min(\gamma^{3/2}/8,2^{-864})$. The argument gives no numerical value for $\gamma$.
\end{remark}

\begin{remark}[dependencies]\label{sw:rem-deps}
Section~\ref{sw:sec-abs} constructs prices from rules for building tensors. Lemma~\ref{sw:isthin} controls the squares. We use the following elementary or foundational facts.
\begin{enumerate}[label=(F\arabic*)]
\item\label{sw:F1} Zorn's lemma.
\item\label{sw:F2} Linear algebra over a field. (a) If $S$ is a subset of a finite-dimensional vector space, then $\operatorname{span}S$ is spanned by $\dim\operatorname{span}S$ elements of $S$. (b) If $v\notin W$ for a subspace $W$ of a finite-dimensional space $V$, there is a linear form vanishing on $W$ and not at $v$. (c) The rank of a matrix is the dimension of its column space. (d) If $K\supseteq\mathbb F_p$ is a field, there is an $\mathbb F_p$-linear map $\varphi:K\to\mathbb F_p$ with $\varphi(1)=1$.
\item\label{sw:F3} If $K$ is an algebraic extension of $\mathbb F_p$ and $S\subseteq K$ is finite, then the $\mathbb F_p$-subalgebra generated by $S$ is finite-dimensional over $\mathbb F_p$, hence a finite set.
\end{enumerate}
\end{remark}

\subsubsection{Abstract prices}\label{sw:sec-abs}
In this subsubsection $M$ is a commutative monoid, and $B$ is a relation between elements $T\in M$ and subsets $\mathcal H\subseteq M$; read $B(T,\mathcal H)$ as ``$T$ is built from $\mathcal H$''. For $U\in M$ and $\mathcal H\subseteq M$ write $U\mathcal H=\{UR:R\in\mathcal H\}$ and $\mathcal H^{(n)}=\{R^n:R\in\mathcal H\}$.

\begin{definition}\label{sw:def-rules}
$B$ \emph{satisfies the rules} if for all $T,U\in M$ and $\mathcal H,\mathcal G\subseteq M$:
(R1) if $T\in\mathcal H$ then $B(T,\mathcal H)$;
(R2) if $B(T,\mathcal H)$ and $B(R,\mathcal G)$ for all $R\in\mathcal H$, then $B(T,\mathcal G)$;
(R3) if $B(T,\mathcal H)$ then $B(UT,U\mathcal H)$;
(R4) if $n\ge1$ and $B(T,\mathcal H)$ then $B(T^n,\mathcal H^{(n)})$;
(R5) $B(1,\{T\})$;
(R6) if $B(T,\mathcal H)$ then $B(T,\mathcal F)$ for some finite $\mathcal F\subseteq\mathcal H$.
\end{definition}

\begin{definition}\label{sw:def-good}
A function $f:M\to\mathbb R$ is \emph{good} if
(G1) $f\ge0$;
(G2) $f(TU)\le f(T)+f(U)$;
(G3) $f(T^n)=nf(T)$ for $n\in\mathbb N$;
(G4) if $x\ge0$, $B(T,\mathcal H)$, $U\in M$ and $f(UR)\le x$ for all $R\in\mathcal H$, then $f(UT)\le x$.
A function $\mu:M\to\mathbb R$ is a \emph{price} if
(P1) $\mu\ge0$;
(P2) $\mu(TU)=\mu(T)+\mu(U)$;
(P3) if $x\ge0$, $B(T,\mathcal H)$ and $\mu(R)\le x$ for all $R\in\mathcal H$, then $\mu(T)\le x$.
\end{definition}

\begin{lemma}\label{sw:marginal}
Assume $B$ satisfies the rules, and let $f$ be good and $V\in M$. For $T\in M$ and $n\in\mathbb N$ put $a_n(T)=f(TV^n)-nf(V)$.
\begin{enumerate}[label=(\alph*)]
\item $a_n(T)$ is nonincreasing in $n$ and nonnegative. Hence $m_V(T):=\inf_na_n(T)=\lim_na_n(T)$ exists and $0\le m_V(T)\le f(T)$.
\item $m_V(UV)=m_V(U)+f(V)$ for all $U$.
\item If $W\in M$ and $c\in\mathbb R$ satisfy $f(UW)=f(U)+c$ for all $U$, then $m_V(UW)=m_V(U)+c$ for all $U$.
\item $f(1)=0$.
\item $m_V$ is good.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By (G2), $a_{n+1}(T)=f(TV^n\cdot V)-(n+1)f(V)\le a_n(T)$. For $a_n(T)\ge0$, apply (G4) to $B(1,\{T\})$ (R5) with $U=V^n$ and $x=f(TV^n)\ge0$: as $f(V^nT)\le x$, we get $f(V^n)\le f(TV^n)$, and $f(V^n)=nf(V)$ by (G3). A nonincreasing sequence bounded below converges to its infimum, and $a_0(T)=f(T)$.
(b) $a_n(UV)=a_{n+1}(U)+f(V)$; let $n\to\infty$.
(c) $a_n(UW)=f(UV^nW)-nf(V)=a_n(U)+c$.
(d) (G3) with $n=0$.
(e) (G1) holds by (a). (G2): $a_{2n}(TU)=f(TV^n\cdot UV^n)-2nf(V)\le a_n(T)+a_n(U)$; the left side tends to $m_V(TU)$. (G3): for $n=0$, $m_V(1)=\inf_k(f(V^k)-kf(V))=0$ by (G3) for $f$. For $n\ge1$, $a_{nk}(T^n)=f((TV^k)^n)-nkf(V)=n\,a_k(T)$; let $k\to\infty$. (G4): let $x\ge0$, $B(T,\mathcal H)$, and $m_V(UR)\le x$ for $R\in\mathcal H$. By (R6) choose a finite $\mathcal F\subseteq\mathcal H$ with $B(T,\mathcal F)$.

Let $y>x$. Since $\mathcal F$ is finite and $a_n(UR)\to m_V(UR)<y$, there is $n$ with $a_n(UR)\le y$ for all $R\in\mathcal F$, that is, $f(UV^n\cdot R)\le y+nf(V)$. As $y+nf(V)\ge0$, (G4) for $f$ gives $f(UV^nT)\le y+nf(V)$, so $m_V(UT)\le a_n(UT)\le y$. Since $y>x$ was arbitrary, $m_V(UT)\le x$.
\end{proof}

\begin{lemma}\label{sw:inf}
Assume $B$ satisfies the rules. Let $(g_i)_{i\in J}$ be a nonempty family of good functions that is downward directed: for all $i,j$ there is $k$ with $g_k\le g_i$ and $g_k\le g_j$ pointwise. Then $g=\inf_ig_i$ (pointwise) is good.
\end{lemma}
\begin{proof}
The infimum exists by (G1), and $g\ge0$. (G2): for $i,j$ take $k$ as above; then
\[
    g(TU)\le g_k(TU)\le g_k(T)+g_k(U)\le g_i(T)+g_j(U),
\]
and we take the infimum over $i$ and $j$. (G3): $\inf_i ng_i(T)=n\inf_ig_i(T)$ for $n\ge0$. (G4): let $x\ge0$, $B(T,\mathcal H)$, and $g(UR)\le x$ for $R\in\mathcal H$. Choose $\mathcal F$ by (R6), and let $y>x$. For each $R\in\mathcal F$ pick $i_R$ with $g_{i_R}(UR)<y$.

By directedness and finiteness there is $k$ with $g_k\le g_{i_R}$ for all $R\in\mathcal F$ (any $k$ if $\mathcal F=\emptyset$). Then $g_k(UR)\le y$ on $\mathcal F$, so $g(UT)\le g_k(UT)\le y$ by (G4) for $g_k$.
\end{proof}

\begin{proposition}\label{sw:zorn}
Assume $B$ satisfies the rules and $f$ is good. Then there is a price $\mu\le f$ such that $\mu(W)=c$ whenever $W\in M$ and $c\in\mathbb R$ satisfy $f(UW)=f(U)+c$ for all $U\in M$.
\end{proposition}
\begin{proof}
Let $\mathcal S$ be the set of good $g$ such that $(\ast)$: whenever $f(UW)=f(U)+c$ for all $U$, also $g(UW)=g(U)+c$ for all $U$. Order $\mathcal S$ pointwise. Then $f\in\mathcal S$. If $\mathcal C\subseteq\mathcal S$ is a nonempty chain, then $g_*=\inf_{g\in\mathcal C}g$ is good by Lemma~\ref{sw:inf}, since a chain is directed. It satisfies $(\ast)$, because $\inf_g(g(U)+c)=g_*(U)+c$.

So $g_*\in\mathcal S$ is a lower bound of $\mathcal C$, and if $\mathcal C\subseteq\{g\in\mathcal S:g\le f\}$ then also $g_*\le f$. By Zorn's lemma \ref{sw:F1}, applied to the reverse order on $\{g\in\mathcal S:g\le f\}$, there is a minimal element $\mu$ of this set, and $\mu$ is then minimal in $\mathcal S$. Let $V\in M$. The function $m_V$ formed from $\mu$ as in Lemma~\ref{sw:marginal} is good, satisfies $(\ast)$ by Lemma~\ref{sw:marginal}(c) (as $\mu$ satisfies $(\ast)$), and $m_V\le\mu$. By minimality $m_V=\mu$, so Lemma~\ref{sw:marginal}(b) gives $\mu(TV)=m_V(TV)=m_V(T)+\mu(V)=\mu(T)+\mu(V)$. This is (P2). (P1) is (G1), and (P3) is (G4) with $U=1$. Finally, if $f(UW)=f(U)+c$ for all $U$, then $\mu(W)=\mu(1\cdot W)=\mu(1)+c=c$ by $(\ast)$ and Lemma~\ref{sw:marginal}(d).
\end{proof}

\begin{definition}\label{sw:def-tariff}
A relation $\Psi$ between $M$ and $\mathbb R$ is a \emph{tariff} if
(T1) $\Psi(1,0)$;
(T2) $\Psi(R,x)$ and $\Psi(S,y)$ imply $\Psi(RS,x+y)$;
(T3) $\Psi(R,x)$ and $x\le y$ imply $\Psi(R,y)$;
(T4) for every $R$ there is $x$ with $\Psi(R,x)$.
Say that \emph{$T$ affords $x$} (relative to $B,\Psi$) if there is $n\ge1$ with $B(T^n,\{R:\Psi(R,nx)\})$.
\end{definition}

By (T1), (T2) and induction, $\Psi(R,x)$ implies $\Psi(R^n,nx)$ for all $n\in\mathbb N$.

\begin{lemma}\label{sw:eventually}
Assume $B$ satisfies the rules and $\Psi$ is a tariff. If $T$ affords $x$ and $x\le y$, then there is $j_0$ such that $B(T^{mj!},\{R:\Psi(R,mj!\,y)\})$ for all $j\ge j_0$ and all $m\ge1$.
\end{lemma}
\begin{proof}
Let $n\ge1$ be as in the definition and $j\ge n$, $m\ge1$. Then $n\mid j!$, so $mj!=nd$ with $d\ge1$. By (R4), $B(T^{nd},\{R^d:\Psi(R,nx)\})$. Each such $R^d$ satisfies $\Psi(R^d,dnx)$, hence $\Psi(R^d,mj!\,y)$ by (T3), since $dn=mj!$ and $x\le y$. So $B(R^d,\{R':\Psi(R',mj!\,y)\})$ by (R1), and (R2) concludes.
\end{proof}

\begin{proposition}\label{sw:exists-good}
Assume $B$ satisfies the rules and $\Psi$ is a tariff. There is a good $f$ such that $f(R)\le x$ whenever $x\ge0$ and $\Psi(R,x)$, and such that $T$ affords $x$ whenever $f(T)<x$.
\end{proposition}
\begin{proof}
Put $f(T)=\inf\{x\ge0:T\text{ affords }x\}$. The set is nonempty: by (T4) and (T3), $\Psi(T,|z|)$ for some $z$, and then $T$ affords $|z|$ with $n=1$ by (R1). So $f(T)\ge0$ is defined. If $x\ge0$ and $\Psi(R,x)$, then $R$ affords $x$ with $n=1$, so $f(R)\le x$. If $f(T)<y$, then $T$ affords some $x\in[0,y)$. Lemma~\ref{sw:eventually} then gives:
\begin{equation}\label{sw:eq-h3}
f(T)<y\ \Longrightarrow\ \exists j_0\ \forall j\ge j_0\ \forall m\ge1:\ B(T^{mj!},\{R:\Psi(R,mj!\,y)\}).
\end{equation}
With $m=1$ this shows that $T$ affords $y$ (take $n=j!$), which is the last assertion.
(G2) Let $x>f(T)$ and $y>f(U)$, and take $j$ large enough for both in~\eqref{sw:eq-h3}, with $m=1$. By (R3) applied to $B(U^{j!},\{S:\Psi(S,j!y)\})$, we get $B(T^{j!}U^{j!},\{T^{j!}S:\Psi(S,j!y)\})$. For each such $S$, (R3) applied to $B(T^{j!},\{R:\Psi(R,j!x)\})$ gives $B(ST^{j!},\{SR:\Psi(R,j!x)\})$. Each $SR$ satisfies $\Psi(SR,j!(x+y))$ by (T2), so (R1) and (R2) give $B((TU)^{j!},\{Q:\Psi(Q,j!(x+y))\})$. Thus $TU$ affords $x+y$, so $f(TU)\le x+y$. Letting $x\downarrow f(T)$ and $y\downarrow f(U)$ gives (G2).
(G3) For $n=0$: $1$ affords $0$ by (T1), so $f(1)=0$. Let $n\ge1$. If $y>f(T)$, then~\eqref{sw:eq-h3} with $m=n$ gives $B((T^n)^{j!},\{R:\Psi(R,j!\cdot ny)\})$, so $T^n$ affords $ny$ and $f(T^n)\le nf(T)$. If $y>f(T^n)$, then~\eqref{sw:eq-h3} for $T^n$ with $m=1$ gives $B(T^{nj!},\{R:\Psi(R,nj!\cdot y/n)\})$. So $T$ affords $y/n\ge0$, and $f(T)\le f(T^n)/n$.
(G4) Let $x\ge0$, $B(T,\mathcal H)$, and $f(UR)\le x$ for $R\in\mathcal H$. Take $\mathcal F$ by (R6), and let $y>x$. By~\eqref{sw:eq-h3}, applied to the finitely many $UR$ with $R\in\mathcal F$, there is $j$ with $B((UR)^{j!},\{Q:\Psi(Q,j!y)\})$ for all $R\in\mathcal F$. By (R3) and (R4), $B((UT)^{j!},\{(UR)^{j!}:R\in\mathcal F\})$, and (R2) gives that $UT$ affords $y$. So $f(UT)\le y$ for every $y>x$.
\end{proof}

\begin{proposition}\label{sw:affords}
Assume $B$ satisfies the rules and $\Psi$ is a tariff. Let $V,T\in M$ and $c,x\in\mathbb R$ with $c\ge0$ and $\Psi(V,c)$. Suppose that every price $\mu$ with ($\mu(R)\le y$ whenever $y\ge0$ and $\Psi(R,y)$) and with $c\le\mu(V)$ satisfies $\mu(T)<x$. Then there is $l\in\mathbb N$ such that $TV^l$ affords $x+lc$.
\end{proposition}
\begin{proof}
Let $f$ be as in Proposition~\ref{sw:exists-good}. It suffices to find $l$ with $f(TV^l)<x+lc$. We have $f(V)\le c$, as $c\ge0$ and $\Psi(V,c)$.
If $f(V)<c$, choose $l$ with $l(c-f(V))>f(T)-x$. Then $f(TV^l)\le f(T)+lf(V)<x+lc$ by (G2) and (G3).
If $f(V)=c$, let $g=m_V$ be formed from $f$ as in Lemma~\ref{sw:marginal}; $g$ is good. Let $h$ be formed from $g$ and the element $T$ in the same way; $h$ is good. Let $\mu\le h$ be the price of Proposition~\ref{sw:zorn} for $h$. Then, whenever $y\ge0$ and $\Psi(R,y)$, $\mu(R)\le h(R)\le g(R)\le f(R)\le y$. By Lemma~\ref{sw:marginal}(b), $g(UV)=g(U)+f(V)$ for all $U$.

Hence, by Lemma~\ref{sw:marginal}(c) for $g$, $h(UV)=h(U)+f(V)$, and so $\mu(V)=f(V)=c$. By hypothesis $\mu(T)<x$. By Lemma~\ref{sw:marginal}(b) for $g$, $h(UT)=h(U)+g(T)$, so $\mu(T)=g(T)=\inf_l(f(TV^l)-lc)$. Hence some $l$ has $f(TV^l)-lc<x$.
\end{proof}

\subsubsection{Tensors and tensor classes}\label{sw:sec-stocks}
Fix a field $K$. Throughout, $P,Q,R$ are nonempty finite sets of \emph{vertices}; $\alpha,\beta,\gamma,X,Y$ are finite sets (\emph{value sets}). For $x\in(\alpha\times\beta)^P$ write $x^{(1)}\in\alpha^P$ and $x^{(2)}\in\beta^P$ for its components.

\begin{definition}\label{sw:def-res}
For $f:\alpha^P\to K$ and $g:\beta^P\to K$ write $f\preceq g$ if there are $M_v:\alpha\times\beta\to K$ ($v\in P$) with
\[
f(x)=\sum_{y\in\beta^P}\bigl(\prod_{v\in P}M_v(x_v,y_v)\bigr)\,g(y)\qquad(x\in\alpha^P).
\]
The \emph{tensor product} $f\otimes g:(\alpha\times\beta)^P\to K$ is $(f\otimes g)(x)=f(x^{(1)})g(x^{(2)})$. For $k\in\mathbb N$, the \emph{power} $f^{\boxtimes k}:(\alpha^{[k]})^P\to K$ is $f^{\boxtimes k}(x)=\prod_{i\in[k]}f((x_v(i))_v)$.
\end{definition}

\begin{lemma}\label{sw:res}
Let $f:\alpha^P\to K$, $g:\beta^P\to K$, $h:\gamma^P\to K$.
\begin{enumerate}[label=(\alph*)]
\item $f\preceq f$; if $f\preceq g\preceq h$ then $f\preceq h$; if $f=0$ then $f\preceq g$.
\item (\emph{pullback}) If $h_v:\alpha\to\beta$ and $f(x)=g((h_v(x_v))_v)$ for all $x$, then $f\preceq g$.
\item (\emph{contraction}) Let $m_v:\alpha\times\gamma\to K$ and $h_v:\alpha\times\gamma\to\beta$. Then $f\preceq g$ whenever
\[
 f(x)=\sum_{y\in\gamma^P}\Big(\prod_vm_v(x_v,y_v)\Big)\,g((h_v(x_v,y_v))_v).
\]
\item (\emph{local factor}) If $a\in P$, $\varphi:\alpha\to K$, $h_v:\alpha\to\beta$ and $f(x)=\varphi(x_a)\,g((h_v(x_v))_v)$, then $f\preceq g$.
\item If $f\preceq g$ and $f\ne0$ then $g\ne0$. If $f,g\ne0$ then $f\otimes g\ne0$.
\item If $f\preceq g$ and $f'\preceq g'$ then $f\otimes f'\preceq g\otimes g'$.
\item (\emph{pushing}) Let $\pi:P\to Q$ and $h_v:\gamma\to\alpha$ ($v\in P$). If $f\preceq g$, then $f^\natural\preceq g^\sharp$, where $f^\natural:\gamma^Q\to K$, $f^\natural(x)=f((h_v(x_{\pi v}))_v)$, and $g^\sharp:(\beta^P)^Q\to K$, $g^\sharp(y)=g((y_{\pi v}(v))_v)$.
\item If $u:\alpha\to\beta$ is surjective and $f(x)=g(u\circ x)$ for all $x$, then $f\preceq g$ and $g\preceq f$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $M_v(a,b)=\mathbf 1[a=b]$ for reflexivity, and $M=0$ when $f=0$. For transitivity substitute $g(y)=\sum_z\bigl(\prod_vN_v(y_v,z_v)\bigr)h(z)$ and use
\[
 \sum_y\prod_v\bigl(M_v(x_v,y_v)N_v(y_v,z_v)\bigr)
    =\prod_v\Bigl(\sum_b M_v(x_v,b)N_v(b,z_v)\Bigr).
\]
(b) Take $M_v(a,b)=\mathbf 1[h_v(a)=b]$.
(c) Take $M_v(a,b)=\sum_{c\in\gamma}m_v(a,c)\mathbf 1[h_v(a,c)=b]$ and expand the product of sums.
(d) Apply (c) with $\gamma$ a singleton, $m_a=\varphi$ and $m_v=1$ for $v\ne a$.
(e) If $g=0$ the defining formula gives $f=0$. If $f(x)\ne0\ne g(y)$ then $(f\otimes g)(x,y)\ne0$.
(f) Expanding,
\[
    (f\otimes f')(x,x')=\sum_{(y,y')}\Bigl(\prod_v\bigl(M_v(x_v,y_v)M'_v(x'_v,y'_v)\bigr)\Bigr)\,(g\otimes g')(y,y'),
\]
which is the required form with matrices $M_v\otimes M'_v$.
(g) If $f=0$ then $f^\natural=0$ and (a) applies. Otherwise $g\ne0$ by (e), so $\beta^P\neq\emptyset$; fix $d\in\beta^P$. For $q\in Q$, $c\in\gamma$ and $z\in\beta^P$ put $N_q(c,z)=\prod_{v\in P}N_{q,v}(c,z(v))$, where $N_{q,v}(c,b)=M_v(h_v(c),b)$ if $\pi v=q$ and $N_{q,v}(c,b)=\mathbf 1[b=d(v)]$ otherwise. In $\sum_{y\in(\beta^P)^Q}\bigl(\prod_qN_q(x_q,y_q)\bigr)\,g^\sharp(y)$ only the $y$ with $y_q(v)=d(v)$ for all $\pi v\ne q$ contribute.

These $y$ correspond bijectively to $z\in\beta^P$ via $z(v)=y_{\pi v}(v)$, and for them the product equals $\prod_vM_v(h_v(x_{\pi v}),z(v))$. So the sum is
\[
    \sum_z\bigl(\prod_vM_v(h_v(x_{\pi v}),z_v)\bigr)g(z)=f^\natural(x).
\]

(h) $f\preceq g$ by (b). If $s$ is a section of $u$, then $g(y)=g(u\circ s\circ y)=f(s\circ y)$, so $g\preceq f$ by (b).
\end{proof}

\begin{definition}\label{sw:def-stock}
A \emph{tensor} on $P$ is a nonzero function $f:\alpha^P\to K$ for some value set $\alpha$. Tensors $f,g$ are \emph{equivalent} if $f\preceq g\preceq f$. The set $\mathcal S(P)=\mathcal S_K(P)$ of \emph{tensor classes} is the set of equivalence classes of tensors whose value set is one of the sets $[n]$, $n\ge1$, partially ordered by $[f]\le[g]$ iff $f\preceq g$.

An arbitrary tensor $f:\alpha^P\to K$ is equivalent to $f\circ\beta^{-1}$ for any bijection $\beta:\alpha\to[|\alpha|]$, by Lemma~\ref{sw:res}(h); we write $[f]$ for this class. For any $f:\alpha^P\to K$ put $\langle f\rangle=[f]$ if $f\ne0$ and $\langle f\rangle=1$ (defined below) if $f=0$.
\end{definition}

Restricting value sets to the sets $[n]$ only serves to make $\mathcal S(P)$ a set; by Lemma~\ref{sw:res}(h), statements below about tensors with arbitrary finite value sets transfer to these representatives.

\begin{lemma}\label{sw:stock}
With $[f][g]=[f\otimes g]$ and $1=[\text{the constant }1\text{ on }\{\ast\}^P]$, $\mathcal S(P)$ is a commutative monoid, and $s\le t$ implies $su\le tu$.
\end{lemma}
\begin{proof}
The product is well defined and monotone by Lemma~\ref{sw:res}(e),(f). Associativity, unit and commutativity follow from Lemma~\ref{sw:res}(h), using the bijections
\[
    (\alpha\times\beta)\times\gamma\to\alpha\times(\beta\times\gamma),
\]
$\{\ast\}\times\alpha\to\alpha$ and $\alpha\times\beta\to\beta\times\alpha$, under which the relevant functions correspond.
\end{proof}

\begin{lemma}\label{sw:st}
Let $P\ne\emptyset$, $a\in P$, and $f:\alpha^P\to K$, $f':\alpha^P\to K$, $g:\beta^P\to K$.
\begin{enumerate}[label=(\alph*)]
\item Every tensor class is $\langle f\rangle$ for some finite value set and some nonzero $f$ on that value set, and $\langle f\otimes g\rangle=\langle f\rangle\langle g\rangle$ if $f,g\ne0$.
\item $1\le t$ for every tensor class $t$. Consequently $t^m\le t^n$ for $m\le n$.
\item If $f\preceq g$ then $\langle f\rangle\le\langle g\rangle$. If $\langle f\rangle\le\langle g\rangle$ and $g\ne0$ then $f\preceq g$.
\item If $f(x)=g((h_v(x_v))_v)$ for maps $h_v:\alpha\to\beta$, then $\langle f\rangle\le\langle g\rangle$.
\item $\langle x\mapsto\varphi(x_a)\rangle=1$ for every $\varphi:\alpha\to K$; in particular constant functions have tensor class $1$.
\item If $\langle f\rangle\le s$ and $\langle f'\rangle\le t$, then $\langle x\mapsto f(x)f'(x)\rangle\le st$. More generally, $\langle x\mapsto\prod_{i\in S}f_i(x)\rangle\le\prod_{i\in S}t_i$ if $\langle f_i\rangle\le t_i$ for all $i$ in the finite set $S$.
\item $\langle f^{\boxtimes k}\rangle=\langle f\rangle^k$ for $k\in\mathbb N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By definition.
(b) Let $t=[T]$ and pick $x$ with $T(x)\ne0$. The constant $1$ on $\{\ast\}^P$ equals $T(x)^{-1}\cdot T((x_v)_v)$, which is of the form in Lemma~\ref{sw:res}(d), with $\varphi=T(x)^{-1}$ and $h_v$ the constant map $x_v$. So $1\le t$, and then $t^m\le t^mt^{n-m}$.
(c) If $f=0$ use (b). Otherwise $g\ne0$ by Lemma~\ref{sw:res}(e) and this is the definition. The converse is the definition when $f\ne0$, and Lemma~\ref{sw:res}(a) when $f=0$.
(d) Lemma~\ref{sw:res}(b) and (c).
(e) $\le1$ by Lemma~\ref{sw:res}(d) with $g=1$; $\ge1$ by (b). For the zero function both sides are $1$ by definition.
(f) If $ff'=0$ the left side is $1\le st$ by (b). Otherwise $f,f'\ne0$, and $ff'$ is the pullback of $f\otimes f'$ along the diagonal maps $a\mapsto(a,a)$, so $\langle ff'\rangle\le\langle f\rangle\langle f'\rangle\le st$ by (d), (a) and Lemma~\ref{sw:stock}. The general case follows by induction on $|S|$, the empty product having tensor class $1$.
(g) If $f=0$ then $f^{\boxtimes k}$ is $0$ for $k\ge1$ and the constant $1$ for $k=0$; both sides are $1$. If $f\ne0$, then under the bijection $\alpha^{[k]}\to\alpha\times\cdots\times\alpha$ the function $f^{\boxtimes k}$ corresponds to the $k$-fold tensor product of $f$, so (a) and Lemma~\ref{sw:res}(h) apply.
\end{proof}

\begin{definition}\label{sw:def-push}
Let $\pi:P\to Q$ with $P,Q\neq\emptyset$. For $f:\alpha^P\to K$ define $\pi_*f:(\alpha^P)^Q\to K$ by $\pi_*f(x)=f((x_{\pi v}(v))_{v\in P})$.
\end{definition}

\begin{lemma}\label{sw:push}
\begin{enumerate}[label=(\alph*)]
\item If $f\ne0$ then $\pi_*f\ne0$, and $f\preceq g$ implies $\pi_*f\preceq\pi_*g$. Hence $\pi_*[f]=[\pi_*f]$ is a well-defined monotone map $\mathcal S(P)\to\mathcal S(Q)$.
\item $\pi_*$ is a monoid homomorphism, and $\pi_*\langle f\rangle=\langle\pi_*f\rangle$ for all $f$.
\item $(\mathrm{id}_P)_*t=t$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $f(y)\ne0$, put $x_q=y$ for all $q$; then $\pi_*f(x)=f(y)$. Monotonicity is Lemma~\ref{sw:res}(g) with $\gamma=\alpha^P$ and $h_v(z)=z(v)$, for which $f^\natural=\pi_*f$ and $g^\sharp=\pi_*g$.
(b) Under the bijection $((\alpha\times\beta)^P)^Q\to(\alpha^P)^Q\times(\beta^P)^Q$ the function $\pi_*(f\otimes g)$ corresponds to $\pi_*f\otimes\pi_*g$. Also, $\pi_*$ of the unit is the constant $1$ on a singleton value set. The last claim holds since $\pi_*0=0$.
(c) For $f:\alpha^P\to K$, $f(y)=(\mathrm{id})_*f((c(y_v))_v)$ with $c(a)\in\alpha^P$ the constant map $a$, and $(\mathrm{id})_*f(x)=f((h_v(x_v))_v)$ with $h_v(z)=z(v)$. Apply Lemma~\ref{sw:res}(b) both ways.
\end{proof}

\subsubsection{Edge tensors}\label{sw:sec-wires}
Let $P\ne\emptyset$ and $a,b,c\in P$.

\begin{definition}\label{sw:def-link}
For a value set $X$ put $\lambda_{ab}(X)=\langle x\mapsto\mathbf 1[x_a=x_b]\rangle$ ($x\in X^P$), $\omega_{ab}=\lambda_{ab}(\{0,1\})$ (the \emph{binary edge tensor}), and $\mathrm{Star}_a=\prod_{v\in P}\omega_{av}$.
\end{definition}

\begin{lemma}\label{sw:link}
\begin{enumerate}[label=(\alph*)]
\item $\lambda_{aa}(X)=1$ and $\lambda_{ab}(X)=\lambda_{ba}(X)$.
\item If $|X|\le|Y|$ then $\lambda_{ab}(X)\le\lambda_{ab}(Y)$.
\item $\lambda_{ab}(X)^k=\lambda_{ab}(X^{[k]})$ for $k\in\mathbb N$.
\item If $|X|\le2^k$ then $\lambda_{ab}(X)\le\omega_{ab}^k$; if $2^k\le|X|$ then $\omega_{ab}^k\le\lambda_{ab}(X)$.
\item If $X\ne\emptyset$, the function $x\mapsto\mathbf 1[x_a=x_b]$ is nonzero.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Lemma~\ref{sw:st}(e), and symmetry of equality. (b) Pull back along an injection $X\to Y$ (Lemma~\ref{sw:st}(d)). (c) By Lemma~\ref{sw:st}(g), since
\[
    \prod_{i\in[k]}\mathbf 1[x_a(i)=x_b(i)]=\mathbf 1[x_a=x_b].
\]
(d) By (c) and (b), as $|\{0,1\}^{[k]}|=2^k$. (e) Evaluate at a constant map.
\end{proof}

\begin{lemma}\label{sw:share}
Let $S\subseteq P$ with $a\in S$, and let $h_v:\alpha\times Y\to\beta$ ($v\in P$) be maps such that $h_v(z,y)$ does not depend on $y$ for $v\notin S$. If $f:\alpha^P\to K$ and $g:\beta^P\to K$ satisfy $f(x)=\sum_{y\in Y}g((h_v(x_v,y))_v)$ for all $x$, then
\[
    \langle f\rangle\le\big(\prod_{v\in S}\lambda_{av}(Y)\big)\langle g\rangle.
\]

\end{lemma}
\begin{proof}
If $Y=\emptyset$ then $f=0$ and Lemma~\ref{sw:st}(b) applies. Otherwise fix $d\in Y$. Define $G:(\alpha\times Y)^P\to K$ by
\[
    G(x)=\bigl(\prod_{v\in S}\mathbf 1[x^{(2)}_a=x^{(2)}_v]\bigr)\cdot g((h_v(x_v))_v).
\]
By Lemma~\ref{sw:st}(f),(d),
\[
    \langle G\rangle\le\bigl(\prod_{v\in S}\lambda_{av}(Y)\bigr)\cdot\langle g\rangle.
\]
We show $f\preceq G$ by Lemma~\ref{sw:res}(c), with $\gamma=Y$, $m_v(z,y)=\mathbf 1[v\in S\text{ or }y=d]$ and $h'_v(z,y)=(z,y)$.

In $\sum_{y\in Y^P}\bigl(\prod_vm_v(x_v,y_v)\bigr)G((x_v,y_v)_v)$ only the $y$ with $y_v=d$ ($v\notin S$) and $y_v=y_0$ ($v\in S$) for some $y_0\in Y$ contribute, and their term is $g((h_v(x_v,y_0))_v)$ since $h_v(x_v,d)=h_v(x_v,y_0)$ for $v\notin S$. So the sum is $f(x)$, and Lemma~\ref{sw:st}(c) concludes.
\end{proof}

\begin{lemma}\label{sw:join}
Let $G:\alpha^P\times Y\times Y\to K$, let $f(x)=\sum_{y\in Y}G(x,y,y)$, and let $t$ be a tensor class with
\[
    \langle x\mapsto G(x^{(1)},x^{(2)}_a,x^{(2)}_b)\rangle\le t,
\]
where $x\in(\alpha\times Y)^P$. Then $\langle f\rangle\le\lambda_{ab}(Y)\,t$.
\end{lemma}
\begin{proof}
If $Y=\emptyset$ then $f=0$. Otherwise fix $d\in Y$, and apply Lemma~\ref{sw:share} with $S=\{a,b\}$, $h_v(z,y)=(z,y)$ for $v\in\{a,b\}$, $h_v(z,y)=(z,d)$ otherwise, and $g(x)=G(x^{(1)},x^{(2)}_a,x^{(2)}_b)$. Then
\[
    \sum_yg((h_v(x_v,y))_v)=\sum_yG(x,y,y)=f(x),
\]
and $\prod_{v\in S}\lambda_{av}(Y)=\lambda_{ab}(Y)$ by Lemma~\ref{sw:link}(a); this holds also if $a=b$.
\end{proof}

\begin{lemma}\label{sw:fork}
Let $u:\alpha\to X$ and $u':\alpha\to Y$.
\begin{enumerate}[label=(\alph*)]
\item (\emph{substitution}) Let $Z$ be a value set, $h:\alpha\to Z$, and $G:\alpha^P\times Z\to K$ with $\langle x\mapsto G(x^{(1)},x^{(2)}_b)\rangle\le t$ (where $x\in(\alpha\times Z)^P$). Then $\langle x\mapsto G(x,h(x_a))\rangle\le\lambda_{ab}(Z)\,t$.
\item (\emph{fork}) For $\varphi:X\times Y\times\alpha\to K$: $\langle x\mapsto\varphi(u(x_a),u'(x_b),x_c)\rangle\le\lambda_{ac}(X)\lambda_{bc}(Y)$.
\item (\emph{pair}) For $\varphi:X\times\alpha\to K$: $\langle x\mapsto\varphi(u(x_a),x_b)\rangle\le\lambda_{ab}(X)$.
\item (\emph{triangle}) $\lambda_{ac}(X)\le\lambda_{ab}(X)\lambda_{bc}(X)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Apply Lemma~\ref{sw:join} (with $Z$ in place of $Y$) to $G'(x,y,z)=\mathbf 1[h(x_a)=y]G(x,z)$. Then $\sum_yG'(x,y,y)=G(x,h(x_a))$, and $\langle x\mapsto\mathbf 1[h(x^{(1)}_a)=x^{(2)}_a]G(x^{(1)},x^{(2)}_b)\rangle\le1\cdot t$ by Lemma~\ref{sw:st}(e),(f), since the first factor depends only on $x_a$.
(b) Apply (a) with vertices $(a,c)$, $Z=X$, $h=u$ and $G(x,y)=\varphi(y,u'(x_b),x_c)$. It then suffices that $\langle x\mapsto\varphi(x^{(2)}_c,u'(x^{(1)}_b),x^{(1)}_c)\rangle\le\lambda_{bc}(Y)$ for $x\in(\alpha\times X)^P$. This is (a) again, on the value set $\alpha\times X$, with vertices $(b,c)$, $Z=Y$, $h=u'\circ\mathrm{pr}_1$, $G'(x',y)=\varphi((x'_c)^{(2)},y,(x'_c)^{(1)})$ and $t=1$. The function to be bounded in that application depends only on the value at $c$, so its tensor class is $1$ (Lemma~\ref{sw:st}(e)).
(c) By (b) with $(a,b,b)$, $u'=u$ and $\varphi'(x,y,z)=\varphi(x,z)$; and $\lambda_{bb}=1$.
(d) By (b) with $(a,c,b)$, $u=u'=\mathrm{id}$, $\varphi(x,y,z)=\mathbf 1[x=y]$; then use $\lambda_{cb}=\lambda_{bc}$.
\end{proof}

\begin{lemma}\label{sw:stsum}
Let $(f_y)_{y\in Y}$ be functions $\alpha^P\to K$ with $\langle f_y\rangle\le t$ for all $y$, and let $|Y|\le2^k$. Then
\[
    \langle\sum_yf_y\rangle\le\mathrm{Star}_a^k\,t.
\]
\end{lemma}
\begin{proof}
Write $t=\langle g\rangle$ with $g:\beta^P\to K$ nonzero, and choose $M^y_v$ exhibiting $f_y\preceq g$ (Lemma~\ref{sw:st}(c)). Define $g':(\alpha\times Y)^P\to K$ by
\[
    g'(x)=\sum_{z\in\beta^P}\bigl(\prod_vM^{x^{(2)}_v}_v(x^{(1)}_v,z_v)\bigr)\,g(z).
\]
Then $\sum_yg'((x_v,y)_v)=\sum_yf_y(x)$. Lemma~\ref{sw:share} with $S=P$ and $h_v(z,y)=(z,y)$ gives
\[
    \langle\sum_yf_y\rangle\le\bigl(\prod_v\lambda_{av}(Y)\bigr)\cdot\langle g'\rangle.
\]

Moreover $g'\preceq g$ with matrices $((z,y),b)\mapsto M^y_v(z,b)$, and $\lambda_{av}(Y)\le\omega_{av}^k$ by Lemma~\ref{sw:link}(d).
\end{proof}

\begin{lemma}\label{sw:lestar}
For every tensor class $t$ there is $n\in\mathbb N$ with $t\le\mathrm{Star}_a^n$.
\end{lemma}
\begin{proof}
Let $t=\langle f\rangle$ with $f:\alpha^P\to K$. Then
\[
    f(x)=\sum_{y\in\alpha^P}f(y)\prod_v\mathbf 1[x_v=y_v],
\]
and each summand has tensor class $\le1$ by Lemma~\ref{sw:st}(e),(f). Since $|\alpha^P|<2^{|\alpha^P|}$, Lemma~\ref{sw:stsum} gives $t\le\mathrm{Star}_a^{|\alpha^P|}$.
\end{proof}

\begin{lemma}\label{sw:pushlink}
For $\pi:P\to Q$: $\pi_*\lambda_{ab}(X)=\lambda_{\pi a,\pi b}(X)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{sw:push}(b), the left side is $\langle x\mapsto\mathbf 1[x_{\pi a}(a)=x_{\pi b}(b)]\rangle$ with $x\in(X^P)^Q$. This is $\le\lambda_{\pi a,\pi b}(X)$ by Lemma~\ref{sw:fork}(c), with $u(z)=z(a)$ and $\varphi(y,z)=\mathbf 1[y=z(b)]$. Conversely, $\mathbf 1[y_{\pi a}=y_{\pi b}]$ for $y\in X^Q$ is the pullback along $X\to X^P$, $c\mapsto$ (the constant map $c$).
\end{proof}

\subsubsection{Building and prices on tensor classes}\label{sw:sec-build}

\begin{definition}\label{sw:def-builds}
Let $t\in\mathcal S(P)$ and $r=(r_i)_{i\in I}$ a finite family of tensor classes. $t$ \emph{splits} into $r$ if for every value set $\alpha$ and every $f:\alpha^P\to K$ with $\langle f\rangle\le t$ there are $g_i:\alpha^P\to K$ with $\langle g_i\rangle\le r_i$ and $f=\sum_ig_i$. For $\mathcal H\subseteq\mathcal S(P)$, $t$ is \emph{built from} $\mathcal H$, written $\mathrm{B}(t,\mathcal H)$, if there are a finite set $I$ and $r_i\in\mathcal H$ ($i\in I$) such that $t^k$ splits into $(r_i^k)_i$ for every $k\in\mathbb N$.
\end{definition}

\begin{lemma}\label{sw:splits}
\begin{enumerate}[label=(\alph*)]
\item If $f\ne0$, $f=\sum_ig_i$ and $\langle g_i\rangle\le r_i$, then $\langle f\rangle$ splits into $r$.
\item If $t$ splits into $r$, then $st$ splits into $(sr_i)_i$.
\item Let $\iota:Q\to P$, $t\in\mathcal S(Q)$, and suppose $\iota_*t$ splits into $(r_i)_{i\in I}\subseteq\mathcal S(P)$. Let $\pi_i:P\to R$ and $\sigma:Q\to R$ with $\pi_i\circ\iota=\sigma$ for all $i$. Then $\sigma_*t$ splits into $(\pi_{i*}r_i)_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\langle f'\rangle\le\langle f\rangle$ then $f'\preceq f$ via some $M$ (Lemma~\ref{sw:st}(c)). Put
\[
    g'_i(x)=\sum_y\bigl(\prod_vM_v(x_v,y_v)\bigr)g_i(y).
\]
Then $g'_i\preceq g_i$, so $\langle g'_i\rangle\le r_i$, and $f'=\sum_ig'_i$ by linearity.
(b) Write $t=\langle f\rangle$ and $s=\langle u\rangle$ with $f,u\ne0$. Splitting $f$ itself gives $f=\sum_ig_i$ with $\langle g_i\rangle\le r_i$. Then $u\otimes f=\sum_iu\otimes g_i$, and $u\otimes g_i$ is the product of the pullbacks of $u$ and $g_i$ along the two projections, so $\langle u\otimes g_i\rangle\le sr_i$ by Lemma~\ref{sw:st}(d),(f). Apply (a) to $u\otimes f\neq0$, whose tensor class is $st$.
(c) Write $t=\langle f\rangle$ with $f:\alpha^Q\to K$ nonzero, and fix $d\in\alpha^Q$. The function $F=\iota_*f:(\alpha^Q)^P\to K$ is nonzero with $\langle F\rangle=\iota_*t$, so $F=\sum_ig_i$ with $\langle g_i\rangle\le r_i$. For $x\in(\alpha^Q)^R$ define $z(x)\in(\alpha^Q)^P$ by $z(x)_v(q)=x_{\sigma q}(q)$ if $\iota q=v$ and $=d(q)$ otherwise, and put $G_i(x)=g_i(z(x))$.

Then
\[
    \sum_iG_i(x)=F(z(x))=f((x_{\sigma q}(q))_q)=\sigma_*f(x).
\]
Moreover $G_i$ is the pullback of $\pi_{i*}g_i$ along $h_r:\alpha^Q\to(\alpha^Q)^P$, $h_r(w)_v(q)=w(q)$ if $\iota q=v$ and $d(q)$ otherwise. Indeed, if $\iota q=v$ then
\[
    h_{\pi_iv}(x_{\pi_iv})_v(q)=x_{\pi_i\iota q}(q)=x_{\sigma q}(q).
\]
Hence $\langle G_i\rangle\le\pi_{i*}\langle g_i\rangle\le\pi_{i*}r_i$, by Lemmas~\ref{sw:st}(d) and~\ref{sw:push}. Apply (a) to $\sigma_*f\ne0$.
\end{proof}

\begin{lemma}\label{sw:rules}
\begin{enumerate}[label=(\alph*)]
\item If $s\le t\in\mathcal H$ then $\mathrm B(s,\mathcal H)$.
\item The relation $\mathrm B$ on $\mathcal S(P)$ satisfies the rules (R1)--(R6).
\item Let $\iota:Q\to P$, $t\in\mathcal S(Q)$, $\mathrm B(\iota_*t,\mathcal H)$ and $\sigma:Q\to R$. Suppose that for every $r\in\mathcal H$ there is $\pi:P\to R$ with $\pi\circ\iota=\sigma$ and $\pi_*r\in\mathcal G$. Then $\mathrm B(\sigma_*t,\mathcal G)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $I$ a singleton and $r=t$: if $\langle f\rangle\le s^k$ then $\langle f\rangle\le t^k$.
(b) (R1) and (R5) follow from (a), using $1\le T$ (Lemma~\ref{sw:st}(b)). (R2): if $\mathrm B(T,\mathcal H)$ via $(r_i)_{i\in I}$, and each $r_i$ is built from $\mathcal G$ via $(s_{ij})_{j\in J_i}$, use the family $(s_{ij})$ indexed by $\bigsqcup_iJ_i$. Split $f$ into $g_i$, and then each $g_i$ into $G_{ij}$. (R3): $(UT)^k=U^kT^k$ splits into $(U^kr_i^k)$ by Lemma~\ref{sw:splits}(b). (R4): use $(r_i^n)$, since $T^{nk}$ splits into $(r_i^{nk})$. (R6): take $\mathcal F=\{r_i\}$.
(c) Let $(r_i)$ exhibit $\mathrm B(\iota_*t,\mathcal H)$ and choose $\pi_i$ for $r_i$. Since $\iota_*$ and $\sigma_*$ are homomorphisms, $\iota_*(t^k)=(\iota_*t)^k$ splits into $(r_i^k)$. So $\sigma_*(t^k)=(\sigma_*t)^k$ splits into $(\pi_{i*}r_i^k)=((\pi_{i*}r_i)^k)$ by Lemma~\ref{sw:splits}(c).
\end{proof}

\begin{definition}\label{sw:def-price}
A \emph{price} on $\mathcal S(P)$ is a price (Definition~\ref{sw:def-good}) for $M=\mathcal S(P)$ and the relation $\mathrm B$.
\end{definition}

\begin{lemma}\label{sw:price}
Let $\mu$ be a price on $\mathcal S(P)$.
\begin{enumerate}[label=(\alph*)]
\item $\mu(1)=0$, $\mu(\prod_{i\in S}r_i)=\sum_{i\in S}\mu(r_i)$, and $\mu(t^n)=n\mu(t)$.
\item If $s\le t$ then $\mu(s)\le\mu(t)$.
\item For $\pi:Q\to P$, $t\mapsto\mu(\pi_*t)$ is a price on $\mathcal S(Q)$. For $c>0$, $\mu/c$ is a price.
\item $\mu(\lambda_{ab}(X))=\log_2|X|\cdot\mu(\omega_{ab})$ for every value set $X$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) From (P2). (b) (P3) with $\mathcal H=\{t\}$, $x=\mu(t)$, and Lemma~\ref{sw:rules}(a).
(c) (P1) is clear, and (P2) holds since $\pi_*$ is a homomorphism. (P3): let $\mathrm B(t,\mathcal H)$ with $\mu(\pi_*r)\le x$ for $r\in\mathcal H$. Since $(\mathrm{id}_Q)_*t=t$, Lemma~\ref{sw:rules}(c) with $\iota=\mathrm{id}_Q$, $\sigma=\pi$ and the map $\pi$ for every $r$ gives $\mathrm B(\pi_*t,\{r':\mu(r')\le x\})$, so $\mu(\pi_*t)\le x$. For $\mu/c$ all three properties scale.
(d) If $X=\emptyset$, then $1\le\lambda_{ab}(X)\le\omega_{ab}^0=1$ by Lemma~\ref{sw:link}(d), so both sides are $0$. Let $X\ne\emptyset$, $w=\mu(\omega_{ab})\ge0$ and $L=\log_2|X|$. For $k\ge1$ let $n=\lfloor kL\rfloor$, so $2^n\le|X|^k<2^{n+1}$. By Lemma~\ref{sw:link}(c),(d),
\[
    \omega_{ab}^n\le\lambda_{ab}(X)^k\le\omega_{ab}^{n+1},
\]
so $nw\le k\mu(\lambda_{ab}(X))\le(n+1)w$ by (a),(b). Since also $n\le kL<n+1$, we get $k\,|\mu(\lambda_{ab}(X))-Lw|\le w$ for all $k$, whence equality.
\end{proof}

\begin{proposition}\label{sw:extend}
Let $\mu$ be a price on $\mathcal S(P)$, $I$ a nonempty finite set, $\iota:P\to Q$ and $\pi_i:Q\to P$ ($i\in I$) with $\pi_i\circ\iota=\mathrm{id}_P$, and $H\in\mathcal S(P)$. There is a price $\mu'$ on $\mathcal S(Q)$ with $\mu(H)\le\mu'(\iota_*H)$ and $\mu'(t)\le\mathbb E_{i\in I}\,\mu(\pi_{i*}t)$ for all $t\in\mathcal S(Q)$.
\end{proposition}
\begin{proof}
Let $\Psi(t,x)$ mean $\mathbb E_i\mu(\pi_{i*}t)\le x$. This is a tariff on $\mathcal S(Q)$: (T1) holds since $\pi_{i*}1=1$ and $\mu(1)=0$; (T2) holds since $\pi_{i*}$ is a homomorphism and $\mu$ is additive; (T3) and (T4) are clear. Let $f$ be as in Proposition~\ref{sw:exists-good} (with $\mathrm B$ on $\mathcal S(Q)$, which satisfies the rules), put $V=\iota_*H$, let $g=m_V$ be formed from $f$ (Lemma~\ref{sw:marginal}), and let $\mu'\le g$ be the price of Proposition~\ref{sw:zorn} for $g$.

For every $t$, $\mu'(t)\le g(t)\le f(t)\le\mathbb E_i\mu(\pi_{i*}t)$, since $\Psi(t,\mathbb E_i\mu(\pi_{i*}t))$ holds and the right side is $\ge0$. Since $g(UV)=g(U)+f(V)$ for all $U$ (Lemma~\ref{sw:marginal}(b)), $\mu'(V)=f(V)$. It remains to show $\mu(H)\le f(V)$. Let $x>f(V)$. Then $V$ affords $x$: there is $n\ge1$ with $\mathrm B(\iota_*(H^n),\{R:\Psi(R,nx)\})$, using $V^n=\iota_*(H^n)$.

For $R$ with $\Psi(R,nx)$ some $i$ has $\mu(\pi_{i*}R)\le nx$, and $\pi_i\circ\iota=\mathrm{id}_P$. Lemma~\ref{sw:rules}(c), with $\sigma=\mathrm{id}_P$, gives $\mathrm B(H^n,\{r:\mu(r)\le nx\})$, using $(\mathrm{id}_P)_*H^n=H^n$. As $nx\ge0$, (P3) gives $n\mu(H)\le nx$.
\end{proof}

\subsubsection{Sums and separation}\label{sw:sec-sums}
Let $P\ne\emptyset$, $a\in P$, and $\mu$ a price on $\mathcal S(P)$.

\begin{lemma}\label{sw:builds-add}
Let $f,g:\alpha^P\to K$ with $f+g\ne0$, and $m\in\mathbb N$. Then $\langle f+g\rangle^m$ is built from
\[
    \mathcal H_m=\{\mathrm{Star}_a^m\langle f\rangle^{j+1}\langle g\rangle^{m-j}:0\le j\le m\}.
\]

\end{lemma}
\begin{proof}
Take $I=\{0,\dots,m\}$ and
\[
    r_j=\mathrm{Star}_a^m\langle f\rangle^{j+1}\langle g\rangle^{m-j}.
\]
Fix $k$. By Lemma~\ref{sw:st}(g), $\langle f+g\rangle^{mk}=\langle(f+g)^{\boxtimes mk}\rangle$, and $(f+g)^{\boxtimes mk}\neq0$ (evaluate at $x$ with $x_v(i)=y_v$ where $(f+g)(y)\ne0$). Expanding,
\[
(f+g)^{\boxtimes mk}(x)=\sum_{S\subseteq[mk]}\tau_S(x),\qquad\tau_S(x)=\prod_{i\in S}f((x_v(i))_v)\prod_{i\notin S}g((x_v(i))_v).
\]
For $S\subseteq[mk]$ put $J(S)=0$ if $k=0$ and $J(S)=\lfloor|S|/k\rfloor\in\{0,\dots,m\}$ otherwise. Put $G_j=\sum_{S:J(S)=j}\tau_S$; by Lemma~\ref{sw:splits}(a) it suffices that
\[
    \langle G_j\rangle\le r_j^k=\mathrm{Star}_a^{mk}\langle f\rangle^{(j+1)k}\langle g\rangle^{(m-j)k}.
\]
Write $G_j=\sum_{S\subseteq[mk]}\tau'_S$ with $\tau'_S=\tau_S$ if $J(S)=j$ and $0$ otherwise.

There are $2^{mk}$ summands, so by Lemma~\ref{sw:stsum} it suffices that
\[
    \langle\tau'_S\rangle\le\langle f\rangle^{(j+1)k}\langle g\rangle^{(m-j)k}.
\]
This holds for $\tau'_S=0$ by Lemma~\ref{sw:st}(b). If $J(S)=j$, Lemma~\ref{sw:st}(f),(d) give
\[
    \langle\tau_S\rangle\le\langle f\rangle^{|S|}\langle g\rangle^{mk-|S|}.
\]
Moreover $|S|\le(j+1)k$ (as $|S|<(j+1)k$ for $k\ge1$, and $|S|=0$ for $k=0$) and $mk-|S|\le(m-j)k$ (as $|S|\ge jk$). Lemma~\ref{sw:st}(b) concludes.
\end{proof}

\begin{proposition}\label{sw:add}
If $f,g:\alpha^P\to K$, $\mu(\langle f\rangle)\le x$ and $\mu(\langle g\rangle)\le x$, then
\[
    \mu(\langle f+g\rangle)\le x+\mu(\mathrm{Star}_a).
\]
\end{proposition}
\begin{proof}
Here $x\ge\mu(\langle f\rangle)\ge0$ and $s:=\mu(\mathrm{Star}_a)\ge0$. If $f+g=0$ the left side is $0$. Otherwise suppose $\mu(\langle f+g\rangle)>x+s$, and choose $m\in\mathbb N$ with $m(\mu(\langle f+g\rangle)-x-s)>x$. Every element of $\mathcal H_m$ has price
\[
    ms+(j+1)\mu(\langle f\rangle)+(m-j)\mu(\langle g\rangle)\le m(x+s)+x,
\]
and $m(x+s)+x\ge0$. Lemma~\ref{sw:builds-add} and (P3) give $m\mu(\langle f+g\rangle)\le m(x+s)+x$, a contradiction.
\end{proof}

\begin{corollary}\label{sw:sum}
Let $x\ge0$, let $f_i:\alpha^P\to K$ with $\mu(\langle f_i\rangle)\le x$ for $i\in S$, and let $|S|\le2^j$. Then
\[
    \mu(\langle\sum_{i\in S}f_i\rangle)\le x+j\mu(\mathrm{Star}_a).
\]

\end{corollary}
\begin{proof}
Induction on $j$. For $j=0$, $|S|\le1$: the empty sum has tensor class $1$ and price $0\le x$, and a single term is the hypothesis. For $j+1$, split $S=S_1\sqcup S_2$ with $|S_1|=\lfloor|S|/2\rfloor$, so $|S_1|,|S_2|\le2^j$, and apply the induction hypothesis and Proposition~\ref{sw:add}.
\end{proof}

\begin{proposition}\label{sw:separate}
Let $I$ be a finite set, $T:\alpha^P\to I$, $t\in K^I$, and $x\ge0$ with $x<\mu(\langle t\circ T\rangle)$. There is a polynomial $F\in K[z_i:i\in I]$ with $F(t)\ne0$ and $F(s)=0$ for every $s\in K^I$ with $\mu(\langle s\circ T\rangle)\le x$.
\end{proposition}
\begin{proof}
Put $D=\mu(\langle t\circ T\rangle)-x>0$ and $C=|I|\mu(\mathrm{Star}_a)\ge0$. Since $(j+1)/2^j\to0$, choose $j$ with $(j+1)C<2^jD$. Let $\Lambda=[2^{j+1}]^I$ and $\nu(s)\in K^\Lambda$, $\nu(s)(m)=\prod_is_i^{m_i}$. Let
\[
    \Sigma=\{s:\mu(\langle s\circ T\rangle)\le x\}.
\]
Suppose first that $\nu(t)\notin W:=\operatorname{span}\nu(\Sigma)$. By \ref{sw:F2}(b) there is a linear form $\phi(v)=\sum_m\phi_mv_m$ vanishing on $W$ with $\phi(\nu(t))\ne0$. Then $F=\sum_m\phi_m\prod_iz_i^{m_i}$ satisfies $F(s)=\phi(\nu(s))$, as required.

It remains to exclude $\nu(t)\in W$. By \ref{sw:F2}(a) there are $s_1,\dots,s_r\in\Sigma$, with $r=\dim W\le|\Lambda|=2^{(j+1)|I|}$, and $c_l\in K$ with $\nu(t)=\sum_lc_l\nu(s_l)$. For $y\in(\alpha^{[2^j]})^P$ let
\[
    m(y)_i=\#\{k\in[2^j]:T((y_v(k))_v)=i\}\le2^j<2^{j+1}.
\]
Then $(s\circ T)^{\boxtimes2^j}(y)=\prod_{k}s(T((y_v(k))_v))=\nu(s)(m(y))$ for every $s$, so
\[
    \sum_lc_l(s_l\circ T)^{\boxtimes2^j}=(t\circ T)^{\boxtimes2^j}.
\]

By Lemma~\ref{sw:st}(e),(f),(g), $\mu(\langle c_l(s_l\circ T)^{\boxtimes2^j}\rangle)\le2^j\mu(\langle s_l\circ T\rangle)\le2^jx$. Corollary~\ref{sw:sum}, with $2^jx\ge0$ and $(j+1)|I|$ in place of $j$, gives $2^j\mu(\langle t\circ T\rangle)\le2^jx+(j+1)C$, that is, $2^jD\le(j+1)C$, contradicting the choice of $j$.
\end{proof}

\subsubsection{Cycle networks and the crossing square}\label{sw:sec-cyc}
Here $P=\{0,1,2,3\}$ and the vertices are $\ell\in P$.

\begin{definition}\label{sw:def-cyc}
The parameter order of $\mathrm{cyc}$ below is reversed from the earlier multigraph convention: the first parameter is attached to the sides $03,12$. For vertex weights $m_\ell:\alpha\times U\times V\to K$ ($\ell\in P$, $U,V$ finite) put
\[
\mathrm{net}(m)(x)=\sum_{i,k\in V}\sum_{j,l\in U}m_0(x_0,l,i)\,m_1(x_1,j,i)\,m_2(x_2,j,k)\,m_3(x_3,l,k)\qquad(x\in\alpha^P).
\]
For $F\subseteq K$ and $x\in\mathbb R$, a function $f:\alpha^P\to K$ is in $\mathrm{Cyc}(F,x)$ if $f=\mathrm{net}(m)$ for some $u,v\in\mathbb N$ with $u+v\le x$ and vertex weights $m_\ell:\alpha\times[2^u]\times[2^v]\to F$. Put
\[
    \mathrm{cyc}(u,v)=(\omega_{03}\omega_{12})^u(\omega_{01}\omega_{32})^v\in\mathcal S(P).
\]

\end{definition}

\begin{lemma}\label{sw:exists-net}
If $f:\alpha^P\to K$ and $\langle f\rangle\le\mathrm{cyc}(u,v)$, then $f=\mathrm{net}(m)$ for some vertex weights $m_\ell:\alpha\times[2^u]\times[2^v]\to K$.
\end{lemma}
\begin{proof}
Let $U=[2^u]$, $V=[2^v]$. By Lemma~\ref{sw:link}(d),
\[
    \mathrm{cyc}(u,v)\le\lambda_{03}(U)\lambda_{12}(U)\lambda_{01}(V)\lambda_{32}(V)=\langle h\rangle,
\]
with $h$ on the value set $(U\times U)\times(V\times V)$,
\[
h(y)=\mathbf 1[y_0^{11}=y_3^{11}]\,\mathbf 1[y_1^{12}=y_2^{12}]\,\mathbf 1[y_0^{21}=y_1^{21}]\,\mathbf 1[y_3^{22}=y_2^{22}],
\]
where
\[
    y_\ell=((y_\ell^{11},y_\ell^{12}),(y_\ell^{21},y_\ell^{22})).
\]
So $f\preceq h$. Moreover $h$ is the pullback of $\mathrm{net}(m^0)$, $m^0_\ell(b,j,i)=\mathbf 1[b=(j,i)]$ on the value set $U\times V$, along $w_0(y)=(y^{11},y^{21})$, $w_1(y)=(y^{12},y^{21})$, $w_2(y)=(y^{12},y^{22})$, $w_3(y)=(y^{11},y^{22})$. Indeed, $\mathrm{net}(m^0)((w_\ell(y_\ell))_\ell)$ counts the $(i,j,k,l)$ with $(l,i)=w_0(y_0)$, $(j,i)=w_1(y_1)$, $(j,k)=w_2(y_2)$, $(l,k)=w_3(y_3)$; there is at most one, and one exists if and only if the four equalities in $h$ hold.

Hence $f\preceq\mathrm{net}(m^0)$ via some $M_\ell$. Since $\mathrm{net}$ is linear in each vertex weight, $f=\mathrm{net}(m)$ with $m_\ell(a,j,i)=\sum_bM_\ell(a,b)m^0_\ell(b,j,i)$.
\end{proof}

\begin{lemma}\label{sw:cycprod}
Let $F$ be a multiplicatively closed subset of $K$ containing $1$, $n\in\mathbb N$, $f_t\in\mathrm{Cyc}(F,x)$ ($t\in[n]$, all on $\alpha^P$), $e:\beta\to\alpha^{[n]}$ and $nx\le y$. Then $z\mapsto\prod_{t\in[n]}f_t((e(z_\ell)_t)_\ell)$ lies in $\mathrm{Cyc}(F,y)$.
\end{lemma}
\begin{proof}
Let $f_t=\mathrm{net}(m^t)$ with parameters $u_t,v_t$, and put $u=\sum_tu_t$, $v=\sum_tv_t$. Then $u+v\le nx\le y$. Fix bijections $[2^u]\cong\prod_t[2^{u_t}]$ and $[2^v]\cong\prod_t[2^{v_t}]$, written $j\mapsto(j_t)$ and $i\mapsto(i_t)$ respectively, and set
\[
    m_\ell(b,j,i)=\prod_tm^t_\ell(e(b)_t,j_t,i_t)\in F.
\]
A product over $t$ of sums over $(i_t,j_t,k_t,l_t)$ is the sum over the tuples, so
\[
    \mathrm{net}(m)(z)=\prod_t\mathrm{net}(m^t)((e(z_\ell)_t)_\ell).
\]

\end{proof}

\begin{lemma}\label{sw:isthin}
Let $k\ge1$, $u,v\in\mathbb N$, $\delta\ge0$ and $u+v\le(1+\delta)k$. Every square $[2^k]^4\to\mathbb Z$ with bond sizes $a_{01}=a_{23}=2^v$, $a_{12}=a_{30}=2^u$ and $a_{02}=a_{13}=1$ is $\delta$-thin.
\end{lemma}
\begin{proof}
Set $\theta=\min(v/k,1)$. If $v\le k$, then $v=\theta k$ and $u\le(1+\delta)k-v=(1-\theta+\delta)k$. Otherwise $\theta=1$, $v\le(1+\delta)k$ and $u\le(1+\delta)k-v<\delta k$. Exponentiating gives both bounds on the sides, and the diagonal sizes satisfy $1\le2^{\delta k}$.
\end{proof}

\begin{lemma}\label{sw:squares}
Let $F\subseteq K$ be finite, $k\ge1$, $\delta\ge0$, and $f\in\mathrm{Cyc}(F,(1+\delta)k)$ with $f:[2^k]^P\to K$. There are $\delta$-thin functions $G_c:[2^k]^4\to\mathbb Z$, $c\in F^P$, with $f(x)=\sum_{c\in F^P}G_c(x)\cdot c_0c_1c_2c_3$ for all $x$.
\end{lemma}
\begin{proof}
Let $f=\mathrm{net}(m)$ with parameters $u,v$. Put
\begin{multline*}
G_c(x)=\#\{(i,j,k',l)\in[2^v]\times[2^u]\times[2^v]\times[2^u]:\\
m_0(x_0,l,i)=c_0,\ m_1(x_1,j,i)=c_1,\ m_2(x_2,j,k')=c_2,\ m_3(x_3,l,k')=c_3\}.
\end{multline*}
This is the square of Definition~\ref{def:square} with $a_{01}=a_{23}=2^v$, $a_{12}=a_{30}=2^u$, $a_{02}=a_{13}=1$ and relations $A=\{(x,l,i,0):m_0(x,l,i)=c_0\}$, $B=\{(x,i,j,0):m_1(x,j,i)=c_1\}$, $C=\{(x,j,k',0):m_2(x,j,k')=c_2\}$, $D=\{(x,k',l,0):m_3(x,l,k')=c_3\}$. It is $\delta$-thin by Lemma~\ref{sw:isthin}. Each tuple $(i,j,k',l)$ in the sum defining $\mathrm{net}(m)(x)$ is counted by exactly one $G_c$, namely $c=(m_0(x_0,l,i),m_1(x_1,j,i),m_2(x_2,j,k'),m_3(x_3,l,k'))$, and contributes $c_0c_1c_2c_3$.
\end{proof}

\begin{definition}\label{sw:def-thin}
For $R\in\mathcal S(P)$ and $x\in\mathbb R$ let $\mathrm{Thin}(R,x)$ mean: there are $u,v\in\mathbb N$ with $R\le\mathrm{cyc}(u,v)$ and $u+v\le x$.
\end{definition}

\begin{lemma}\label{sw:thin}
$\mathrm{Thin}$ is a tariff on $\mathcal S(P)$.
\end{lemma}
\begin{proof}
(T1): $1=\mathrm{cyc}(0,0)$. (T2):
\[
    \mathrm{cyc}(u,v)\mathrm{cyc}(u',v')=\mathrm{cyc}(u+u',v+v').
\]
(T3) is clear. (T4): by Lemma~\ref{sw:lestar}, $R\le\mathrm{Star}_0^n$ for some $n$. Let
\[
    Z=\omega_{03}\omega_{12}\omega_{01}\omega_{32},
\]
so that $\mathrm{cyc}(4n,4n)=(Z^4)^n$. Every $\omega_{0\ell}$ is $\le Z$: $\omega_{00}=1$; $\omega_{01},\omega_{03}$ are factors of $Z$ (the other factors being $\ge1$); and $\omega_{02}\le\omega_{03}\omega_{32}\le Z$ by Lemma~\ref{sw:fork}(d). Hence $\mathrm{Star}_0\le Z^4$ and $\mathrm{Thin}(R,8n)$.
\end{proof}

\emph{Through Proposition~\ref{sw:exists-square} and again in Propositions~\ref{sw:exists-quad} and~\ref{sw:exists-strip}, $p$ is a prime and $K$ is an algebraic extension of $\mathbb F_p$} (for instance $K=\overline{\mathbb F_p}$). Affording is relative to $\mathrm B$ and $\mathrm{Thin}$.

\begin{lemma}\label{sw:one-size}
Let $x\in\mathbb R$, suppose $\omega_{02}\omega_{13}$ affords $x$, and let $\delta>0$. There are $n\ge1$, a finite set $I$, a finite multiplicatively closed subset $F\ni1$ of $K$ and functions $g_i:[2^n]^P\to K$ ($i\in I$) with $|I|\le2^{\delta n}$, $g_i\in\mathrm{Cyc}(F,nx)$ for all $i$, and $\mathbf 1[z_0=z_2\wedge z_1=z_3]=\sum_ig_i(z)$ for all $z\in[2^n]^P$.
\end{lemma}
\begin{proof}
Let $n_0\ge1$ with $\mathrm B((\omega_{02}\omega_{13})^{n_0},\{R:\mathrm{Thin}(R,n_0x)\})$, via $(r_i)_{i\in I}$ with $r_i\le\mathrm{cyc}(u_i,v_i)$ and $u_i+v_i\le n_0x$. As $2^{\delta n_0}>1$, choose $k\ge1$ with $|I|\le2^{\delta n_0k}$, and put $n=n_0k$. The function $\chi(z)=\mathbf 1[z_0=z_2]\mathbf 1[z_1=z_3]$ on $[2^n]^P$ satisfies $\langle\chi\rangle\le\lambda_{02}([2^n])\lambda_{13}([2^n])\le(\omega_{02}\omega_{13})^n$ by Lemma~\ref{sw:st}(f) and Lemma~\ref{sw:link}(d).

Splitting gives $\chi=\sum_ig_i$ with
\[
    \langle g_i\rangle\le r_i^k\le\mathrm{cyc}(u_ik,v_ik).
\]
By Lemma~\ref{sw:exists-net}, $g_i=\mathrm{net}(m^i)$ with $K$-valued vertex weights. Let $F$ be the $\mathbb F_p$-subalgebra of $K$ generated by all values of the vertex weights; it is finite by \ref{sw:F3} and multiplicatively closed. Then $g_i\in\mathrm{Cyc}(F,nx)$, as $u_ik+v_ik\le n_0kx$.
\end{proof}

\begin{proposition}\label{sw:not-affords}
If crossings do not have subexponential thin rank modulo $p$, there is $\gamma>0$ such that $\omega_{02}\omega_{13}$ does not afford $1+\gamma$.
\end{proposition}
\begin{proof}
We prove the contrapositive. Suppose $\omega_{02}\omega_{13}$ affords $1+\gamma$ for every $\gamma>0$, and let $\delta>0$. Lemma~\ref{sw:one-size}, with $x=1+\delta/2$ and $\delta/2$ in place of $\delta$, gives $n,I,F,(g_i)$. Choose $D\in\mathbb N$ with $|F|^4<2^D$. Let $k\ge1$ be any integer with $\delta k/2\ge n(1+\delta/2)+D$. Put $j=\lfloor k/n\rfloor+1$, so $k\le nj\le k+n$, and fix an injection $e:[2^k]\to[2^n]^{[j]}$.

For $\sigma\in I^{[j]}$, the function $z\mapsto\prod_{t\in[j]}g_{\sigma_t}((e(z_\ell)_t)_\ell)$ lies in $\mathrm{Cyc}(F,(1+\delta)k)$ by Lemma~\ref{sw:cycprod}, because
\[
jn(1+\tfrac\delta2)\le(k+n)(1+\tfrac\delta2)=k+\tfrac{\delta k}2+n(1+\tfrac\delta2)\le k+\delta k-D\le(1+\delta)k.
\]
Lemma~\ref{sw:squares} gives $\delta$-thin $G_{\sigma,c}:[2^k]^4\to\mathbb Z$ ($c\in F^P$) with
\[
    \prod_tg_{\sigma_t}((e(z_\ell)_t)_\ell)=\sum_cG_{\sigma,c}(z)c_0c_1c_2c_3.
\]
Let $\mathcal F=\{G_{\sigma,c}\}$. Then
\[
|\mathcal F|\le|I|^j|F|^4\le2^{\delta nj/2+D}\le2^{\delta(k+n)/2+D}\le2^{\delta k},
\]
since $\delta n/2+D\le n(1+\delta/2)+D\le\delta k/2$. Since $e$ is injective,
\[
    \chi_{2^k}(z)=\prod_t\mathbf 1[e(z_0)_t=e(z_2)_t\wedge e(z_1)_t=e(z_3)_t]=\prod_t\sum_ig_i((e(z_\ell)_t)_\ell),
\]
and expanding the product,
\[
\chi_{2^k}(z)\cdot1_K=\sum_{\sigma\in I^{[j]}}\sum_{c\in F^P}G_{\sigma,c}(z)\,c_0c_1c_2c_3 .
\]
Let $\varphi:K\to\mathbb F_p$ be $\mathbb F_p$-linear with $\varphi(1)=1$ \ref{sw:F2}(d). Applying $\varphi$ and using $\varphi(N\kappa)=N\varphi(\kappa)$ for $N\in\mathbb Z$, we get $\chi_{2^k}\equiv\sum_{\sigma,c}\varphi(c_0c_1c_2c_3)\,G_{\sigma,c}\pmod p$ pointwise. So the reduction of $\chi_{2^k}$ lies in the $\mathbb Z/p$-span of the reductions of elements of $\mathcal F$. This holds for all sufficiently large $k$, so crossings have subexponential thin rank modulo $p$.
\end{proof}

\begin{proposition}\label{sw:exists-square}
If crossings do not have subexponential thin rank modulo $p$, there is a price $\mu$ on $\mathcal S(\{0,1,2,3\})$ with $\mu(\omega_{03})+\mu(\omega_{12})\le1$, $\mu(\omega_{01})+\mu(\omega_{32})\le1$ and $\mu(\omega_{02})+\mu(\omega_{13})>1$.
\end{proposition}
\begin{proof}
Let $\gamma$ be as in Proposition~\ref{sw:not-affords}, and suppose no such $\mu$ exists. Apply Proposition~\ref{sw:affords} with $B=\mathrm B$ (Lemma~\ref{sw:rules}(b)), $\Psi=\mathrm{Thin}$ (Lemma~\ref{sw:thin}), $T=\omega_{02}\omega_{13}$, $x=1+\gamma$, $V=1$ and $c=0$; note $\mathrm{Thin}(1,0)$. Let $\mu$ be a price with $\mu(R)\le y$ whenever $y\ge0$ and $\mathrm{Thin}(R,y)$.

Since $\mathrm{Thin}(\mathrm{cyc}(1,0),1)$ and $\mathrm{Thin}(\mathrm{cyc}(0,1),1)$, we get $\mu(\omega_{03})+\mu(\omega_{12})\le1$ and $\mu(\omega_{01})+\mu(\omega_{32})\le1$. Hence by assumption
\[
    \mu(T)=\mu(\omega_{02})+\mu(\omega_{13})\le1<1+\gamma.
\]
So the hypothesis of Proposition~\ref{sw:affords} holds, and $T\cdot1^l$ affords $1+\gamma+l\cdot0$ for some $l$, i.e.\ $T$ affords $1+\gamma$, contradicting the choice of $\gamma$.
\end{proof}

\subsubsection{Lengths, quadrilaterals and strips}\label{sw:sec-length}

\begin{definition}\label{sw:def-length}
The elementary statements about lengths work over any field $K$. Let $X$ be a set. A function $d:X\times X\to\mathbb R$ is a \emph{length} if for every nonempty finite set $P$ and every map $\pi:P\to X$ there is a price $\mu$ on $\mathcal S(P)$ with $\mu(\omega_{vw})=d(\pi v,\pi w)$ for all $v,w\in P$. For $\rho,e\in\mathbb R$:
\begin{itemize}
\item $\mathrm{Quad}(\rho,e)$ means: there are a length $d$ on some set $X$ and $a,b,a',b'\in X$ with $d(a,a')=1$, $d(a,b)\le\rho$, $d(a',b')\le\rho$ and $e\le d(a,b')+d(b,a')-d(a,a')-d(b,b')$;
\item $\mathrm{Strip}(\rho,e)$ means: there are a length $d$ on some $X$ and $a,b,a',b',c,c'\in X$ with $d(a,a')=1$, $d(a,c)=d(c,c')=d(a',c')=\frac13$, $d(a,b)\le\rho$, $d(a',b')\le\rho$, $e\le d(a,b')+d(b,a')-d(a,a')-d(b,b')$ and $d(b,c)+\frac13+d(b',c')\le d(b,b')+18e$.
\end{itemize}
\end{definition}

\begin{lemma}\label{sw:length}
\begin{enumerate}[label=(\alph*)]
\item If $X$ is finite and nonempty and $\mu$ is a price on $\mathcal S(X)$, then $(x,y)\mapsto\mu(\omega_{xy})$ is a length.
\item A length is a pseudometric: $d\ge0$, $d(a,a)=0$, $d(a,b)=d(b,a)$ and $d(a,c)\le d(a,b)+d(b,c)$. Hence $d(a,z)\le d(a,b)+d(b,c)+d(c,z)$.
\item (\emph{quad}) If $d$ is a length and $a,b,a',b'$ satisfy $d(a,a')>0$, $d(a,b)\le\rho\,d(a,a')$, $d(a',b')\le\rho\,d(a,a')$ and $e\,d(a,a')\le d(a,b')+d(b,a')-d(a,a')-d(b,b')$, then $\mathrm{Quad}(\rho,e)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $\pi:P\to X$, the price $t\mapsto\mu(\pi_*t)$ (Lemma~\ref{sw:price}(c)) has $\mu(\pi_*\omega_{vw})=\mu(\omega_{\pi v,\pi w})$ by Lemma~\ref{sw:pushlink}.
(b) Take $P=\{0,1,2\}$, $\pi=(a,b,c)$ and the corresponding $\mu$. Then $d(a,b)=\mu(\omega_{01})\ge0$, $d(a,a)=\mu(\omega_{00})=\mu(1)=0$, symmetry follows from $\omega_{01}=\omega_{10}$, and the triangle inequality from $\omega_{02}\le\omega_{01}\omega_{12}$ (Lemma~\ref{sw:fork}(d)) together with Lemma~\ref{sw:price}(a),(b).
(c) $d/d(a,a')$ is a length by Lemma~\ref{sw:price}(c), and with it $a,b,a',b'$ satisfy the conditions of $\mathrm{Quad}(\rho,e)$.
\end{proof}

\begin{lemma}[Simultaneous subdivision of two segments]\label{sw:rows}
Let $d$ be a length on $X$, $a,b,a',b'\in X$ and $n\ge1$. There are a length $D$ on a set $Y$ and $x,y:\mathbb N\to Y$ with
\begin{enumerate}[label=(\roman*)]
\item $D(x_0,y_0)=d(a,b)$, $D(x_n,y_n)=d(a',b')$, $D(x_0,x_n)=d(a,a')$, $D(y_0,y_n)=d(b,b')$, $D(x_0,y_n)=d(a,b')$, $D(y_0,x_n)=d(b,a')$;
\item $D(x_i,y_i)\le\max(d(a,b),d(a',b'))$ for all $i$;
\item $D(x_i,x_j)\le(j-i)\,d(a,a')/n$ and $D(y_i,y_j)\le(j-i)\,d(b,b')/n$ for all $i\le j$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $P_0=\{0,1\}^2$ and $\pi_{\rm old}(0,0)=a$, $\pi_{\rm old}(0,1)=a'$, $\pi_{\rm old}(1,0)=b$, $\pi_{\rm old}(1,1)=b'$, and let $\mu$ be a price on $\mathcal S(P_0)$ with $\mu(\omega_{vw})=d(\pi_{\rm old} v,\pi_{\rm old} w)$. Let $Q=\{0,1\}\times[n+1]$ and $z(s,i)=(s,\min(i,n))$. Define $\iota:P_0\to Q$ by $\iota(s,0)=z(s,0)$ and $\iota(s,1)=z(s,n)$.

For $c\in[n]$ define $\pi_c:Q\to P_0$ by $\pi_c(s,i)=(s,\mathbf 1[c<i])$. Then $\pi_c(z(s,i))=(s,\mathbf 1[c<i])$ (as $c<n$), and $\pi_c\circ\iota=\mathrm{id}$. Let $H=\prod_{v,w\in P_0}\omega_{vw}$, and let $\mu'$ be given by Proposition~\ref{sw:extend} with $I=[n]$. By Lemma~\ref{sw:pushlink},
\[
\mu'(\omega_{\iota v,\iota w})\le\mathbb E_c\,\mu(\omega_{\pi_c\iota v,\pi_c\iota w})=\mu(\omega_{vw}).
\]
Also
\[
    \sum_{v,w}\mu(\omega_{vw})=\mu(H)\le\mu'(\iota_*H)=\sum_{v,w}\mu'(\omega_{\iota v,\iota w}).
\]
Hence all these inequalities are equalities:
\[
    \mu'(\omega_{\iota v,\iota w})=d(\pi_{\rm old} v,\pi_{\rm old} w).
\]
Put $Y=Q$, $D(q,q')=\mu'(\omega_{qq'})$ (a length by Lemma~\ref{sw:length}(a)), $x_i=z(0,i)$ and $y_i=z(1,i)$. Then $x_0=\iota(0,0)$, $x_n=\iota(0,1)$, $y_0=\iota(1,0)$, $y_n=\iota(1,1)$, and (i) follows.
For (iii), let $i\le j$ and $s\in\{0,1\}$. Then
\[
    D(z(s,i),z(s,j))\le\mathbb E_c\,\mu(\omega_{(s,\mathbf 1[c<i]),(s,\mathbf 1[c<j])}).
\]
The term is $\mu(\omega_{(s,0),(s,1)})$ if $i\le c<j$, and $\mu(1)=0$ otherwise, and $\#\{c\in[n]:i\le c<j\}\le j-i$. As $\mu(\omega_{(0,0),(0,1)})=d(a,a')\ge0$ and $\mu(\omega_{(1,0),(1,1)})=d(b,b')\ge0$, (iii) follows.
For (ii),
\[
    D(x_i,y_i)\le\mathbb E_c\,\mu(\omega_{(0,\mathbf 1[c<i]),(1,\mathbf 1[c<i])})\le\max(d(a,b),d(a',b')),
\]
as each term is $d(a',b')$ (if $c<i$) or $d(a,b)$.
\end{proof}

\begin{lemma}\label{sw:quad-step}
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{Quad}(\rho,e)$ implies $e\le2\rho$.
\item $\mathrm{Quad}(\rho,e)$ and not $\mathrm{Quad}(3\rho,27e)$ imply $\mathrm{Strip}(\rho,e)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By the triangle inequality, $d(a,b')\le d(a,b)+d(b,b')$ and $d(b,a')\le d(b,a)+d(a,a')$. Hence $e\le2d(a,b)\le2\rho$.
(b) Choose $d,a,b,a',b'$ as in the definition of $\mathrm{Quad}(\rho,e)$, and let $D,x,y$ be as in Lemma~\ref{sw:rows} with $n=3$. Then $D(x_i,y_i)\le\rho$, $D(x_i,x_{i+1})\le\frac13$ and $D(y_i,y_{i+1})\le\frac13D(y_0,y_3)$. Since
\[
    1=D(x_0,x_3)\le D(x_0,x_1)+D(x_1,x_2)+D(x_2,x_3),
\]
all three terms equal $\frac13$.
\emph{Claim}: if $D(x_i,x_j)=\frac13$ then $D(x_i,y_j)+D(y_i,x_j)-D(y_i,y_j)<\frac13+9e$. Otherwise Lemma~\ref{sw:length}(c), applied to $(x_i,y_i,x_j,y_j)$ with $3\rho,27e$, would give $\mathrm{Quad}(3\rho,27e)$. Indeed $D(x_i,y_i),D(x_j,y_j)\le\rho=3\rho\cdot\frac13$ and $27e\cdot\frac13=9e$.
We verify $\mathrm{Strip}(\rho,e)$ for $D$ and the points $(x_0,y_0,x_3,y_3,x_1,x_2)$: $D(x_0,x_3)=1$, $D(x_0,x_1)=D(x_1,x_2)=D(x_3,x_2)=\frac13$, $D(x_0,y_0),D(x_3,y_3)\le\rho$, and the fourth-difference inequality is that of $d$ by Lemma~\ref{sw:rows}(i). Adding the Claim for $(0,1)$ and $(2,3)$,
\[
D(y_0,x_1)+D(x_2,y_3)<\tfrac23+18e+D(y_0,y_1)+D(y_2,y_3)-D(x_0,y_1)-D(y_2,x_3).
\]
Since $1=D(x_0,x_3)\le D(x_0,y_1)+D(y_1,y_2)+D(y_2,x_3)$ and, by the bound on $D(y_i,y_{i+1})$, $D(y_0,y_1)+D(y_1,y_2)+D(y_2,y_3)\le D(y_0,y_3)$, the right side is at most $-\frac13+18e+D(y_0,y_3)$. So
\[
    D(y_0,x_1)+\frac13+D(y_3,x_2)\le D(y_0,y_3)+18e.
\]
\end{proof}

\begin{proposition}\label{sw:exists-quad}
If crossings do not have subexponential thin rank modulo $p$, there is $c>0$ such that for every $\rho_0>0$ there is $\rho$ with $0<\rho<\rho_0$ and $\mathrm{Quad}(\rho,c\rho^2)$.
\end{proposition}
\begin{proof}
Let $\mu$ be as in Proposition~\ref{sw:exists-square}, and write $w_{\ell\ell'}=\mu(\omega_{\ell\ell'})$; by Lemma~\ref{sw:length}(a) $w$ is a length on $\{0,1,2,3\}$. Write $w_{02}+w_{13}=1+\gamma$ with $\gamma>0$, and put $c=\gamma^3/8$. Given $\rho_0$, choose $n\ge1$ with $\rho:=2/(\gamma n)<\rho_0$. Apply Lemma~\ref{sw:rows} to $w$ with $(a,b,a',b')=(0,3,1,2)$: $D(x_0,y_0)=w_{03}$, $D(x_n,y_n)=w_{12}$, $D(x_0,y_n)=w_{02}$, $D(y_0,x_n)=w_{31}=w_{13}$, $D(x_i,x_j)\le(j-i)w_{01}/n$ and $D(y_i,y_j)\le(j-i)w_{32}/n$ for $i\le j$. For $i,j\in[n]$ put
\[
g(i,j)=D(x_i,y_{j+1})-D(x_i,y_j)-D(x_{i+1},y_{j+1})+D(x_{i+1},y_j).
\]
Telescoping in $j$ and then in $i$,
\[
    \sum_{i,j\in[n]}g(i,j)=D(x_0,y_n)-D(x_0,y_0)-D(x_n,y_n)+D(x_n,y_0)=w_{02}+w_{13}-w_{03}-w_{12}\ge\gamma.
\]
Hence some $(i,j)$ has $g(i,j)\ge\gamma/n^2$. Next,
\[
D(x_0,x_i)+D(x_i,x_n)+D(y_0,y_j)+D(y_j,y_n)\le w_{01}+w_{32}\le1 .
\]
By the triangle inequality, $w_{02}\le D(x_0,x_i)+D(x_i,y_j)+D(y_j,y_n)$ and
\[
    w_{13}=D(y_0,x_n)\le D(y_0,y_j)+D(y_j,x_i)+D(x_i,x_n).
\]
Put $L=D(x_i,y_j)$. Adding the last two inequalities gives $1+\gamma\le1+2L$; the path through $x_0,y_0$ gives $L\le1+w_{03}\le2$, as $w_{03}+w_{12}\le1$. Thus $L\ge\gamma/2>0$ and, as $w_{01}+w_{32}\le1$,
\[
 \max\{D(x_i,x_{i+1}),D(y_j,y_{j+1})\}\le1/n\le\rho L.
\]
Moreover
\[
    c\rho^2L\le(\gamma^3/8)\cdot4/(\gamma^2n^2)\cdot2=\gamma/n^2\le g(i,j).
\]
Applying Lemma~\ref{sw:length}(c) to $(x_i,x_{i+1},y_j,y_{j+1})$ gives $\mathrm{Quad}(\rho,c\rho^2)$ with $0<\rho<\rho_0$.
\end{proof}

\begin{proposition}\label{sw:exists-strip}
If crossings do not have subexponential thin rank modulo $p$, there is $c>0$ such that for every $\rho_0>0$ there are $\rho,e$ with $0<\rho<\rho_0$, $c\rho^2\le e\le2\rho$ and $\mathrm{Strip}(\rho,e)$.
\end{proposition}
\begin{proof}
Take $c$ from Proposition~\ref{sw:exists-quad}. Given $\rho_0>0$, choose $0<r<c\rho_0^2/2$ with $\mathrm{Quad}(r,cr^2)$. For $j\ge0$ put $r_j=3^jr$ and $e_j=3^jc r_j^2$. Whenever $\mathrm{Quad}(r_j,e_j)$ holds, Lemma~\ref{sw:quad-step}(a) gives
\[
 3^jc r_j^2=e_j\le2r_j=2\cdot3^jr,\qquad
 c r_j^2\le2r<c\rho_0^2 .
\]
Thus $r_j<\rho_0$. Since $r_j\to\infty$ and $\mathrm{Quad}(r_0,e_0)=\mathrm{Quad}(r,cr^2)$ holds, there is a largest $j$ with $\mathrm{Quad}(r_j,e_j)$. Now $(r_{j+1},e_{j+1})=(3r_j,27e_j)$, so Lemma~\ref{sw:quad-step}(b) gives $\mathrm{Strip}(r_j,e_j)$. Taking $\rho=r_j$ and $e=e_j$ yields $0<\rho<\rho_0$ and $c\rho^2\le e\le2\rho$.
\end{proof}

\subsubsection{Corners, and the proof of Theorem~\ref{sw:main}}\label{sw:sec-main}
Let $P$ be a nonempty finite set, $a,b,a',b'\in P$, and $A,B$ finite sets. For a square matrix $N$ indexed by $B\times A$, define $\mathrm{cor}(N)\in\mathcal S(P)$ as $\langle\kappa_N\rangle$, where $\kappa_N$ has value set $(B\times A)\times(B\times A)$, with
\[
\kappa_N(x)=N\big((\beta(x_{b'}^{\mathrm{r}}),\alpha(x_{a'}^{\mathrm{r}})),(\beta(x_b^{\mathrm{c}}),\alpha(x_a^{\mathrm{c}}))\big).
\]
Here $x_v=(x_v^{\mathrm r},x_v^{\mathrm c})$, and $\beta,\alpha$ are the projections of $B\times A$ onto $B$ and $A$.

\begin{lemma}\label{sw:corners}
\begin{enumerate}[label=(\alph*)]
\item If $A,B\ne\emptyset$ and $X_{B,A}$ is the exchange matrix indexed by $B\times(B\times A)$, then $\lambda_{ab'}(B)\lambda_{ba'}(B)\lambda_{aa'}(A)\le\mathrm{cor}(X_{B,A})$, where $\mathrm{cor}$ is formed with $B$ and $A'=B\times A$.
\item For a finite set $\mathcal L$ and matrices $W_w\in K^{B\times B}$, $\alpha_w\in K^{A\times A}$ ($w\in\mathcal L$): $\mathrm{cor}(\sum_{w\in\mathcal L}W_w\otimes\alpha_w)\le\lambda_{ab}(\mathcal L)\lambda_{bb'}(B)\lambda_{aa'}(A)$.
\item For $c,c'\in P$ and every matrix $E$: $\mathrm{cor}(E)\le\lambda_{cc'}([\operatorname{rank}E])\,\lambda_{bc}(B)\lambda_{ac}(A)\lambda_{b'c'}(B)\lambda_{a'c'}(A)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The three indicator functions are nonzero (Lemma~\ref{sw:link}(e)). Their tensor product, on the value set $B\times B\times A$, is
\[
    \phi(x)=\mathbf 1[x_a^1=x_{b'}^1]\mathbf 1[x_b^2=x_{a'}^2]\mathbf 1[x_a^3=x_{a'}^3].
\]
Let $h(z_1,z_2,z_3)=((z_1,(z_2,z_3)),(z_2,(z_1,z_3)))$. By definition of $X_{B,A}$,
\[
\begin{aligned}
 \kappa_{X}((h(x_v))_v)
 &=X((x_{b'}^1,(x_{a'}^2,x_{a'}^3)),(x_b^2,(x_a^1,x_a^3)))\\
 &=\mathbf 1[x_{b'}^1=x_a^1]\,\mathbf 1[x_{a'}^2=x_b^2]\,\mathbf 1[x_{a'}^3=x_a^3]=\phi(x).
\end{aligned}
\]
Apply Lemma~\ref{sw:st}(a),(d).
\par (b) Write
\[
 G(x,y,z)=W_z(\beta(x_{b'}^{\mathrm r}),\beta(x_b^{\mathrm c}))\,
 \alpha_y(\alpha(x_{a'}^{\mathrm r}),\alpha(x_a^{\mathrm c})).
\]
Then $\kappa(x)=\sum_wG(x,w,w)$. By Lemma~\ref{sw:join} at $(a,b)$ it suffices to bound the tensor class of
\[
 x\mapsto W_{x_b^{(2)}}\big(\beta(x_{b'}^{(1)\mathrm r}),\beta(x_b^{(1)\mathrm c})\big)
 \cdot\alpha_{x_a^{(2)}}\big(\alpha(x_{a'}^{(1)\mathrm r}),\alpha(x_a^{(1)\mathrm c})\big).
\]
By Lemma~\ref{sw:fork}(c) the two factors have tensor classes $\le\lambda_{b'b}(B)$ and $\le\lambda_{a'a}(A)$, respectively. Apply Lemmas~\ref{sw:st}(f) and~\ref{sw:link}(a).
\par (c) Put $r=\operatorname{rank}E$. In a column basis $(U_y)_{y\in[r]}$ as in \ref{sw:F2}(c), write
\[
    E(\cdot,\kappa)=\sum_{y\in[r]}V(\kappa,y)U_y.
\]
Set
\[
 s(x)=(\beta(x_b^{\mathrm c}),\alpha(x_a^{\mathrm c})),\qquad
 t(x)=(\beta(x_{b'}^{\mathrm r}),\alpha(x_{a'}^{\mathrm r})).
\]
Then $\kappa_E(x)=\sum_y V(s(x),y)U_y(t(x))$. By Lemma~\ref{sw:join} at $(c,c')$ it suffices to bound the tensor class of
\[
 V(s(x^{(1)}),x_c^{(2)})\,U_{x_{c'}^{(2)}}(t(x^{(1)})).
\]

By Lemma~\ref{sw:fork}(b), the first factor has tensor class $\le\lambda_{bc}(B)\lambda_{ac}(A)$ and the second $\le\lambda_{b'c'}(B)\lambda_{a'c'}(A)$.
\end{proof}

\begin{proposition}\label{sw:isfar}
Let $K$ be any field. Assume $\mathrm{Strip}(\rho,e)$ holds for prices on tensor classes over $K$. Let $\iota$ be a finite set with $|\iota|=2^q$, $\mathcal L\subseteq\mathbb Z^{\iota\times\iota}$ finite, and $\varepsilon\in\mathbb R$, with $\rho\le1$, $7\le qe\le16$, $\rho\log_2|\mathcal L|\le1$ and $\varepsilon\le2^{-864}$. Then $\mathcal L$ is $\varepsilon$-far over $K$.
\end{proposition}
\begin{proof}
Let $A$ be a nonempty finite set. Choose $\mathrm{d},a,b,a',b',c,c'$ as in the definition of $\mathrm{Strip}(\rho,e)$, and let $\mu$ be a price on $\mathcal S(\{0,\dots,5\})$ with $\mu(\omega_{vw})=\mathrm d(\pi v,\pi w)$ for $\pi=(a,b,a',b',c,c')$. By Lemma~\ref{sw:price}(d),
\[
    \mu(\lambda_{vw}(Y))=\log_2|Y|\,\mathrm d(\pi v,\pi w),
\]
with $\log_2|\iota|=q$ and $\log_2|\iota\times A|=q+\log_2|A|$. Put
\[
x=q\,\mathrm d(b,b')+q+\log_2|A|+1\ \ge0.
\]
We use corners with $(a,b,a',b')=(0,1,2,3)$, $B=\iota$, and $A$ replaced by $\iota\times A$. Let $\mathcal I=(\iota\times\iota\times A)^2$ be the index set of matrix entries, and let $T:((\iota\times\iota\times A)^2)^{[6]}\to\mathcal I$ be the map with $\kappa_N=N\circ T$, where a matrix $N$ is viewed as a function on $\mathcal I$.
\emph{Exchange.} By Lemma~\ref{sw:corners}(a) and Lemma~\ref{sw:price},
\[
\mu(\mathrm{cor}(X_{\iota,A}))\ge q\,\mathrm d(a,b')+q\,\mathrm d(b,a')+\log_2|A|\cdot\mathrm d(a,a').
\]
Here $\mathrm d(a,a')=1$, and the Strip inequality gives
\[
    \mathrm d(a,b')+\mathrm d(b,a')\ge e+1+\mathrm d(b,b').
\]
Multiplying by $q\ge0$ and using $qe\ge7$, the right side is $\ge7+q+q\,\mathrm d(b,b')+\log_2|A|=x+6>x+5$. Proposition~\ref{sw:separate} (with $x+5\ge0$) gives a polynomial $F$ with $F(X_{\iota,A})\ne0$ and $F(N)=0$ whenever $\mu(\mathrm{cor}(N))\le x+5$.
\emph{Words.} Let $\alpha$ be any map as in Definition~\ref{sw:def-far} and $N_1=\sum_{w\in\mathcal L}w\otimes\alpha(w)$. By Lemma~\ref{sw:corners}(b),
\[
\mu(\mathrm{cor}(N_1))\le\log_2|\mathcal L|\,\mathrm d(a,b)+q\,\mathrm d(b,b')+(q+\log_2|A|)\,\mathrm d(a,a')\le1+q\,\mathrm d(b,b')+q+\log_2|A|=x,
\]
using $\mathrm d(a,b)\le\rho$, $\log_2|\mathcal L|\ge0$ and $\rho\log_2|\mathcal L|\le1$.
\emph{Low rank.} Let $E$ have $r=\operatorname{rank}E\le\varepsilon\,2^{2q}|A|$. If $r=0$ then $E=0$, so $\mathrm{cor}(E)=\langle0\rangle=1$ and $\mu(\mathrm{cor}(E))=0\le x$. Otherwise $\log_2r\le-864+2q+\log_2|A|$. Lemma~\ref{sw:corners}(c) with $(c,c')=(4,5)$ gives, using
\[
    \mathrm d(c,c')=\mathrm d(a,c)=\mathrm d(a',c')=\frac13,
\]

\begin{align*}
\mu(\mathrm{cor}(E))&\le\tfrac13\log_2r+q\,\mathrm d(b,c)+\tfrac13(q+\log_2|A|)+q\,\mathrm d(b',c')+\tfrac13(q+\log_2|A|)\\
&\le q(\mathrm d(b,c)+\mathrm d(b',c'))+\tfrac43q+\log_2|A|-288 .
\end{align*}
By the last Strip inequality multiplied by $q\ge0$, together with $18qe\le288$,
\[
    q(\mathrm d(b,c)+\mathrm d(b',c'))\le q\,\mathrm d(b,b')+288-\frac q3.
\]
So $\mu(\mathrm{cor}(E))\le q\,\mathrm d(b,b')+q+\log_2|A|=x-1\le x$.
\emph{Sum.} With $N=N_1+E$ we have $\kappa_N=\kappa_{N_1}+\kappa_E$. Proposition~\ref{sw:add} (with vertex $0$) gives $\mu(\mathrm{cor}(N))\le x+\mu(\mathrm{Star}_0)$, where
\[
    \mu(\mathrm{Star}_0)=\sum_{v\in[6]}\mathrm d(a,\pi v)=0+\mathrm d(a,b)+1+\mathrm d(a,b')+\frac13+\mathrm d(a,c').
\]
Now $\mathrm d(a,b)\le\rho\le1$, $\mathrm d(a,b')\le\mathrm d(a,a')+\mathrm d(a',b')\le1+\rho\le2$ and $\mathrm d(a,c')\le\mathrm d(a,c)+\mathrm d(c,c')=\frac23$. So $\mu(\mathrm{Star}_0)\le5$, $\mu(\mathrm{cor}(N))\le x+5$, and $F(N)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sw:main}]
Let $K=\overline{\mathbb F_p}$ and let $c_0>0$ be the constant of Proposition~\ref{sw:exists-strip}. Put $c=\min(\sqrt{c_0/8},2^{-864})>0$. Given $N_0\in\mathbb N$, apply Proposition~\ref{sw:exists-strip} with $\rho_0=1/(N_0+2)$. This gives $\rho,e$ with $0<\rho$, $\rho(N_0+2)<1$, $c_0\rho^2\le e\le2\rho$ and $\mathrm{Strip}(\rho,e)$; in particular $e>0$.

For $n=\lceil7/e\rceil$ we have
\[
 N_0e\le2\rho N_0<2(1-2\rho)<2<7\le ne<7+e\le7+2\rho<8.
\]
Thus $n>N_0$ and $7\le qe<16$ throughout $n\le q\le2n$. Fix any such $q$ and any $\iota,\mathcal L$ with $|\iota|=2^q$ and $|\mathcal L|\le2^{c\sqrt n}$. We have $\rho<1$. If $\mathcal L=\emptyset$, then $\rho\log_2|\mathcal L|=0$ by convention; otherwise $\log_2|\mathcal L|\le c\sqrt n\le\sqrt{c_0n/8}$, so
\[
    (\rho\log_2|\mathcal L|)^2\le c_0\rho^2n/8\le en/8\le1.
\]
Proposition~\ref{sw:isfar} shows that $\mathcal L$ is $c$-far. As $N_0$ was arbitrary, this holds for infinitely many $n$.
\end{proof}

\begin{corollary}\label{sw:finished}
For every prime $p$ the field $\overline{\mathbb F_p}$ has the short words property.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{sw:main} to Theorem~\ref{thm:crossingclaim} (with $\log_2 0=0$, also when the set of words is empty).
\end{proof}

\begin{corollary}[One polynomial for all factors]\label{sw:univpoly}
For each prime $p$ there is $c>0$ and there are arbitrarily large $n$ with the following property. Fix $n\le q\le2n$, $|\iota|=2^q$ and any finite nonempty set $d$. Set
\[
 N=|\iota|^2|d|,\qquad m=\lfloor 2^{c\sqrt n}\rfloor,\qquad
 r=\lfloor 2^{-864}N\rfloor .
\]
There is a polynomial $F$ with coefficients in $\mathbb F_p$ in the entries of an $N$ by $N$ matrix such that
\[
 F(X_{\iota,d})=1,\qquad
 F\left(\bigl(\sum_{j=1}^m W_j\otimes V_j\bigr)+E\right)=0
\]
over every field of characteristic $p$, for arbitrary square matrices $W_j,V_j$ on $\iota,\iota\times d$, respectively, and every $E$ of rank at most $r$.
\end{corollary}

\begin{proof}
Take $n,c$ as in the proof of Theorem~\ref{sw:main}. Over $K=\overline{\mathbb F_p}$ the price, threshold $x+5$ and polynomial of Proposition~\ref{sw:isfar} with $A=d$ depend only on the strip and the exchange matrix. Lemma~\ref{sw:corners}(b) permits arbitrary factors over $K$ in each of the $m$ terms, and $\rho\log_2m\le1$. The estimate for the low-rank term requires only $\operatorname{rank}E\le2^{-864}N$. So one polynomial works for all these choices; dividing it by its nonzero value at $X_{\iota,d}$ gives $F$.

Write $E=LR$ with $L$ of size $N\times r$ and $R$ of size $r\times N$. A basis of the column space and the coordinates of the columns give such a factorization after padding with zeros, including $E=0$ when $r=0$. Hence
\[
 F\left(\sum_{j=1}^m W_j\otimes V_j+LR\right)=0
\]
identically in the entries of $W_j,V_j,L,R$. Indeed it holds at every point over the infinite field $K$, so the univariate root bound, applied variable by variable, gives the polynomial identity.

On the $\mathbb F_p$-span of $1$ and the coefficients of $F$, extend the identity on $\mathbb F_p$ to an $\mathbb F_p$-linear functional with values in $\mathbb F_p$. Apply it coefficientwise to $F$. Evaluation at $X_{\iota,d}$ and the displayed substitution are linear in the coefficients over $\mathbb F_p$, so the resulting polynomial retains both the value $1$ and the identity. The identity persists over every extension of $\mathbb F_p$.
\end{proof}

\section{From exchange matrices to flags}\label{apb:flags}

\sectionopening{In this section, we use the obstruction of Section~\ref{app:crossing} to construct flags with displacement at most $C/\sqrt n$ under a prescribed permutation and mean width at least $\sqrt n/C$ against the associated random sign functions.}

We construct flags that a controlled permutation of coordinates moves very little but that have large average width against random diagonal functions built from the same permutations. First we turn the polynomial obstruction of Appendix~\ref{app:crossing} into a dimension inequality.

The obstruction holds with an extra index of \emph{every} size; this supplies an additive dimension although the initial weight on matrices is only subadditive.

We follow the wide-flag construction of \textit{constantterm} \cite{GLN}. We give the complete arguments with the characteristic and quantifiers required here.

\subsection{Linear systems with a dimension}\label{apb:rank}

\sectionopening{In this subsection, we pass from the matrix inequalities of Section~\ref{app:crossing} to an additive dimension on systems of linear subspaces over $\mathbb F_p$.}

Fix a prime $p$ and put $k=\mathbb F_p$, $K=\overline{k}$. All coordinate sets are finite. By a \emph{ranked system} over $k$ we mean a nonzero $k$-vector space $H$ and, for each finite $I$, a collection of distinguished linear subspaces of $H^I$ containing $H^I$ and closed under binary intersections and under direct and inverse images by matrices over $k$ acting on the coordinates.

Such matrices are called \emph{scalar matrices} in this appendix; they are exactly the reductions of integer matrices. We require a real dimension $\delta$ on distinguished spaces with $U\subsetneq V\Rightarrow\delta U<\delta V$ in each arity, $\delta(H)=1$ and
\begin{equation}\label{apb:exact}
 \delta(U)=\delta(U\cap\ker f)+\delta(fU)
\end{equation}
for every distinguished $U$ and every scalar matrix $f$ with the right domain. No ordering of $I$ is fixed: a coordinate bijection and its inverse respect the collections and preserve dimensions by \eqref{apb:exact}. $H$ need not be finite-dimensional over $k$.

The zero space $0=\im 0$ is distinguished, and $\delta(0)=0$ by \eqref{apb:exact} with $f$ an identity. For the coordinate projections, $U\times V=\operatorname{pr}_1^{-1}U\cap\operatorname{pr}_2^{-1}V$, and $\delta(U\times V)=\delta U+\delta V$ by \eqref{apb:exact} with $f=\operatorname{pr}_1$. Sums are images of products under $(x,y)\mapsto x+y$, whose kernel on $U\times V$ is $\{(x,-x):x\in U\cap V\}$, so
\begin{equation}\label{apb:mod}
 \delta(U+V)+\delta(U\cap V)=\delta(U)+\delta(V).
\end{equation}
In particular $\delta(H^I)=|I|$. We use the distance
\begin{equation}\label{apb:d1}
 d_1(U,V)=\delta(U)+\delta(V)-2\delta(U\cap V).
\end{equation}
Strict increase gives separation, and \eqref{apb:mod} applied to $U\cap V,V\cap W$ inside $V$ gives the triangle inequality. Moreover $|\delta U-\delta V|\le d_1(U,V)$, and the operations $U\mapsto U\cap A$, $U\mapsto U+A$, $U\mapsto fU$ and $U\mapsto f^{-1}U$ are nonexpanding. For nested $U\subseteq V$, intersection and sum follow from modularity, and images from \eqref{apb:exact}: $\delta(fV)-\delta(fU)=\delta V-\delta U-\delta(V\cap\ker f)+\delta(U\cap\ker f)\le\delta V-\delta U$. For inverse images use
\[
 \delta(f^{-1}U)=\delta(\ker f)+\delta(U\cap\im f).
\]
For two arbitrary spaces pass through their intersection. We will also use the same identities with a different normalization $\delta(H)>0$, or with weak monotonicity before a quotient.

\begin{proposition}[Conditions on the two coordinates]\label{apb:row}
Let $c>0$, $N\ge1$ and let $\mathcal L$ be a finite set of integer matrices on $[N]$ that is $c$-far over $K$ in the sense of Definition~\ref{sw:def-far}. There exist a ranked system over $k$ and distinguished $S,S'\subset H^{[N]}$ with
\begin{equation}\label{apb:excess}
 wS\subseteq S'\quad(w\in\mathcal L),\qquad
 \delta(\mathcal A)-\delta(\mathcal A\cap\mathcal B)\ge cN^2 ,
\end{equation}
where
\[
 \mathcal A=\{v\in H^{[N]\times[N]}:(v_{ij})_{j\in[N]}\in S\ (i\in[N])\},\qquad
 \mathcal B=\{v\in H^{[N]\times[N]}:(v_{ij})_{i\in[N]}\in S'\ (j\in[N])\}.
\]
\end{proposition}

The system may depend on $\mathcal L$. We construct a rank on a ring with a square-zero ideal and realize it by subspaces; once \eqref{apb:excess} is proved, the ring action is forgotten.

\subsubsection{An additive matrix rank}\label{apb:ring}

Write $m=N^2$ and
\[
 X=X_{[N],\{*\}},\qquad
 V=\sum_{w\in\mathcal L} w\otimes M_N(K)\ \subseteq M_m(K).
\]
Here $M_N(K)$ is the space of $N\times N$ matrices and $X_{(i,j),(a,b)}=[i=b,\ j=a]$. For rectangular arrays of $m\times m$ blocks put
\[
 \mathcal Z_j=\overline{\{B+E:\ \text{every block of $B$ lies in $V$},\ \operatorname{rank}E\le j\}},
\]
the Zariski closure over $K$, with rank taken after expansion. We have
\begin{equation}\label{apb:Zplus}
 \mathcal Z_i+\mathcal Z_j\subseteq\mathcal Z_{i+j},
 \qquad X^{\oplus d}\notin\mathcal Z_{\lfloor cmd\rfloor}\quad(d\ge1).
\end{equation}
The inclusion holds before closure by subadditivity of rank. For a fixed second summand the inverse image of $\mathcal Z_{i+j}$ under translation is closed, so the first set may be closed; then reverse the roles. For the exclusion, ordering the indices of $X_{[N],[d]}$ with the $d$-coordinate first turns it into $X^{\oplus d}$.

In this ordering a term $w\otimes\alpha(w)$ has $(r,s)$-block $w\otimes\alpha(w)_{rs}$ with $\alpha(w)_{rs}\in M_N(K)$ arbitrary, and every array of $V$-blocks arises by independent choices of these coefficients. Relabelling entries is an invertible linear change of variables preserving the error rank, which proves the exclusion in \eqref{apb:Zplus}.

Set
\[
 R=K\oplus M_m(K),\quad (a,B)(a',B')=(aa',aB'+a'B),
 \qquad \tau(B)=(0,B).
\]
This is a countable commutative unital ring ($K$ is the union of the finite root sets of the nonzero polynomials over $k$), and $0\oplus M_m(K)$ is an ideal with $(0\oplus M_m(K))^2=0$. Apply $\tau$ blockwise to arrays, and for an $R$-matrix $A$ let $A'$ denote the array of scalar blocks $aI_m$ and $A''$ the array of blocks $B$, both viewed as expanded matrices. Then $(AB)''=A'B''+A''B'$. Write $Z=\tau(X)\in M_1(R)$.

\begin{lemma}\label{apb:rho}
There is a nonnegative real function $\rho$ on finite rectangular $R$-matrices with
\begin{align}
 \rho(0)&=0,\qquad \rho(PAQ)\le\rho(A),\qquad
 \rho(A\oplus B)=\rho(A)+\rho(B),\label{apb:sylv}\\
 \rho\begin{pmatrix}A&D\\0&B\end{pmatrix}&\ge\rho(A)+\rho(B),\label{apb:tria}\\
 \rho(Z)&\ge cm,\qquad
 \rho(\tau(B))\le\operatorname{rank}(B-B_0)
 \quad\text{if every block of $B_0$ lies in $V$}.\label{apb:zlarge}
\end{align}
Here all compatible sizes are allowed, and the last rank is the rank over $K$ after expansion.
\end{lemma}

\begin{proof}
Define
\[
 h(A)=\min\{j\ge0:(PAQ)''\in\mathcal Z_j
                      \text{ for all compatible }P,Q\}.
\]
If $A$ has $b$ columns then $h(A)\le2bm<\infty$: write
$(PAQ)''=(PA)'Q''+(PA)''Q'$ and factor both terms through $K^{bm}$. Also $h(0)=0$ and $h(PAQ)\le h(A)$, so $h$ is invariant under invertible changes of basis. For $A=\tau(B)$ one has $(PAQ)''=P'BQ'$, and multiplication by scalar matrices on the block indices preserves the condition on $B_0$; hence $h(\tau(B))\le\operatorname{rank}(B-B_0)$. Identity multipliers in \eqref{apb:Zplus} give $h(Z^{\oplus d})>cmd$.

Partitioning the outer multipliers at the direct sum writes the radical array in the definition of $h$ as a sum of two, so $h(A\oplus B)\le h(A)+h(B)$ by \eqref{apb:Zplus}. Also
\begin{equation}\label{apb:degenerate}
 h(A\oplus B)\le h\begin{pmatrix} A&D\\0&B \end{pmatrix}.
\end{equation}
For $z\in K^\times$, left multiplication by $\operatorname{diag}(zI,I)$ and right multiplication by $\operatorname{diag}(z^{-1}I,I)$ replace $D$ by $zD$ without changing $h$. For fixed outer multipliers the radical array in the definition of $h$ is polynomial in $z$ and lies in the required closed set for all $z\in K^\times$, hence also at $z=0$, since $K$ is infinite. This holds for all multipliers, and also with a further direct summand adjoined; likewise $h(PAQ)\le h(A)$ persists upon adjoining a common summand.

To enforce additivity put $\Delta_A(Y)=h(Y\oplus A)-h(Y)\in[0,h(A)]$, the lower bound by projection and inclusion. Enumerate all matrices other than $Z$ as $A_1,A_2,\ldots$, with first and second indices standardized. For each $j\ge1$ choose an integer $D_j\ge j^2(1+\sum_{i\le j}h(A_i))$. Form the random direct sum
\[
 Y=Y_0\oplus Z^{\oplus t},\qquad
 Y_0=\bigoplus_{i=1}^j A_i^{\oplus t_i},
\]
where $t$ is uniform on $[D_j]$, the $t_i$ are uniform on $[j]$, and the choices are independent. Take
\[
 \rho(A)=\lim_{\mathcal U}\mathbb E\Delta_A(Y)
\]
along any nonprincipal ultrafilter on the positive integers. Here and later, a family of sets with the finite intersection property (here the cofinite sets) lies in a maximal proper filter by Zorn's lemma; this is an ultrafilter, since adjoining a set whose complement is missing cannot produce $\varnothing$. Bounded real sequences have unique limits along an ultrafilter, by successive bisection of a compact interval, and finite sums, products and inequalities pass to these limits.

For fixed $B$, eventually the law of $Y\oplus B$, up to simultaneous relabelling of summands on the two sides, is obtained by increasing one uniform coordinate by one. Conditional on the others, $\mathbb E\Delta_A$ changes by at most $h(A)/j$ in absolute value, since the middle terms cancel. In particular
\[
 \Delta_{A\oplus B}(Y)=\Delta_B(Y)+\Delta_A(Y\oplus B)
\]
gives additivity in the limit. The stable comparisons above give \eqref{apb:sylv} and \eqref{apb:tria}, and $\rho\le h$ gives the upper bound in \eqref{apb:zlarge}. For the lower bound, averaging first over $t$ gives
\[
 \frac{h(Y_0\oplus Z^{\oplus D_j})-h(Y_0)}{D_j}
 \ \ge\ cm-\frac{j\sum_{i\le j}h(A_i)}{D_j}
 \ \ge\ cm-\frac1j,
\]
whence $\rho(Z)\ge cm$.
\end{proof}

\subsubsection{Realization by linear equations}\label{apb:realize}

The following realization argument lets us take limits later without assuming that a quotient of a lattice of subspaces has a linear representation.

Let $R_0$ be a countable commutative ring with identity. Along with an $R_0$-module $M$ one may specify a set of named submodules of finite powers of $M$. Initially we use no names. A \emph{linear condition} $U$ in $a$ free coordinates is a finite system of homogeneous linear equations over $R_0$ and assertions that a linear tuple belongs to a named submodule.

Auxiliary coordinates are existentially quantified, so $U(M)$ is a submodule of $M^a$. An inclusion is universal if it holds for every module and every interpretation of the names. The free coordinates may be arbitrary linear combinations of the variables. Introducing variables and equating tuples in a conjunction gives conditions for intersections, sums, products, images and inverse images.

\begin{lemma}[Realizing a dimension]\label{apb:realization}
Let $d_0(U)\in[0,\infty)$ be assigned to each condition $U$, monotone under universal inclusion, additive on products, zero on zero spaces, and satisfying \eqref{apb:exact} with $d_0$ in place of $\delta$ for all matrices over $R_0$. Then there is a module with interpretations of all names such that, simultaneously in all arities,
\begin{equation}\label{apb:preceq}
 U(M)\subseteq V(M)\quad\Longleftrightarrow\quad
 U\preceq V,\qquad
 U\preceq V\ \text{meaning}\ d_0(U\cap V)=d_0(U).
\end{equation}
In particular the assignment descends to the realized conditions and becomes strictly increasing under proper inclusion.
\end{lemma}

\begin{proof}
First assume the collection of names countable. Formula \eqref{apb:mod} holds for $d_0$ by the sum-map argument. If $U'\subseteq U$ universally, then for every condition $C$ and linear map $f$
\[
 d_0(U\cap C)-d_0(U'\cap C)\le d_0(U)-d_0(U'),\qquad
 d_0(fU)-d_0(fU')\le d_0(U)-d_0(U'),
\]
by modularity and monotonicity, respectively by exactness.

Fix $U\not\preceq V$. Start with the module on generators for all the variables of a presentation of $U$, modulo the given equations, interpreting each name by the span of the finitely many tuples required to lie in it. The tuple $w$ of generators satisfies the condition $T$ on \emph{all} these variables, without existential quantifiers.

Each solution of $T$ in another module is the image of $w$ under a homomorphism preserving the named submodules. Hence $fw\in P$ in this presented module implies $fT\subseteq P$ universally, also when $P$ has extra variables.

We make successive finite additions of generators, equations and membership assertions, and let $T$ denote the conjunction of all of them so far, on the current tuple $w$ of generators. We maintain that the image of $T$ on the original free coordinates has dimension $d_0(U)$. Consider a requirement
\[
 fw\in P,\qquad P\preceq Q
 \quad\Longrightarrow\quad fw\in Q.
\]
If the antecedent holds in the current presented module, add the variables and assertions giving $Q$ at this tuple; the enlarged condition projects to $T'=T\cap f^{-1}Q$ on the previous coordinates. As $fT\subseteq P$ universally and $d_0(P)=d_0(P\cap Q)$, intersecting with $fT$ gives $d_0(fT)=d_0(fT\cap Q)$. Since $fT'=fT\cap Q$ and $T'\cap\ker f=T\cap\ker f$, exactness gives
\[
 d_0(T')=d_0(T\cap\ker f)+d_0(fT\cap Q)=d_0(T\cap\ker f)+d_0(fT)=d_0(T),
\]
and the image on the free coordinates retains its dimension. Hence at no finite stage does the tuple of free coordinates lie in $V$ in the presented module: otherwise every solution would have free coordinates in $U\cap V$, contradicting $d_0(U\cap V)<d_0(U)$.

The requirements are indexed by conditions and finite lists of linear expressions in generators with natural-number indices, hence form a countable list. At stage $j$ treat those among the first $j$ entries of this list that use only available indices. Form the module on all generators modulo all equations, with each name interpreted as the span of all tuples asserted to lie in it.

A membership in a condition valid there is valid at a finite stage, since solutions, consequences of the relations and memberships in named spans each involve only finite linear combinations. Hence every applicable requirement is met, while the failure persists.

Take the direct sum of these modules over all failed pairs, with named submodules summed componentwise. Conditions commute with this direct sum, since a tuple has finitely many nonzero components and solutions on them combine with zero solutions elsewhere. This proves \eqref{apb:preceq} for countably many names, including none.

For arbitrary sets of names, use the module $M_\Phi$ just constructed for each finite subcollection $\Phi$, interpreting omitted names by zero. Take an ultrafilter $\mathcal V$ on the finite subcollections containing $\{\Phi:\Phi\supseteq\Phi_0\}$ for every finite $\Phi_0$, form the module ultraproduct $\prod_\Phi M_\Phi/\mathcal V$ (sequences agreeing on a set of $\mathcal V$ identified), and interpret a name by membership on a set of $\mathcal V$.

A condition holds of a tuple iff it holds coordinatewise on a set of $\mathcal V$: first for equations and membership assertions, then for their finite conjunctions, and finally for the existential quantifiers by choosing solutions on that set. Thus each desired inclusion holds, and each failed inclusion still fails on some tuple, since both conditions use only finitely many names.

Finally, by \eqref{apb:preceq}, $U(M)=V(M)$ implies $d_0(U)=d_0(U\cap V)=d_0(V)$, and $U(M)\subsetneq V(M)$ implies $V\not\preceq U$, i.e.\ $d_0(U)=d_0(U\cap V)<d_0(V)$.
\end{proof}

\begin{lemma}\label{apb:dim}
Over $R$ with no names, write a linear condition as
\[
 U(M)=\{Au:Bu=0\}.
\]
Then
\begin{equation}\label{apb:d0}
 d_0(U)=\rho\binom AB-\rho(B)
\end{equation}
is independent of its presentation and satisfies the assumptions of Lemma~\ref{apb:realization}.
\end{lemma}

\begin{proof}
Such a presentation exists: take for $u$ the entire variable tuple and for $A$ the projection to the free coordinates. Nonnegativity, $\rho\binom AB\ge\rho(B)$, follows from \eqref{apb:sylv} by projecting the stacked matrix to the bottom block. Suppose $U\subseteq\{Cx:Dx=0\}$ universally. In the module on the generators $u_j$ with relations $Bu=0$, the tuple $Au$ satisfies the second condition, so $Au=C(Pu)$ and $D(Pu)=0$ for some matrix $P$. Consequently there exist matrices $L,J$ with
\[
 A=CP+LB,\qquad DP=JB .
\]
Indeed, each component of $(A-CP)u$ and of $DPu$ vanishes in the presented module, hence is a linear combination of the relations $Bu=0$. We claim that
\[
 \rho\binom AB+\rho(D)
 \ \le\
 \rho\begin{pmatrix} CP&C\\ B&0\\0&D\end{pmatrix}
 \ \le\ \rho\binom CD+\rho(B).
\]
For the first inequality add $L(B,0)$ to $(CP,C)$ and use \eqref{apb:tria}. For the second add $J(B,0)$ to $(0,D)$ and interchange the last two block equations, obtaining
\[
 \begin{pmatrix}C&0\\D&0\\0&B\end{pmatrix}
 \begin{pmatrix}P&I\\I&0\end{pmatrix},
\]
and apply \eqref{apb:sylv}. This proves monotonicity, hence independence of the presentation. Products correspond to direct sums of presentations, and $A=0$ gives $d_0=0$. For exactness present $fU$ by $fA$ with the equations $Bu=0$, and $U\cap\ker f$ by $A$ with $fA$ appended to $B$; in the sum of the two values \eqref{apb:d0} the common stacked term cancels, and the block $fA$ is redundant beside $A$ by \eqref{apb:sylv}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{apb:row}]
Let $M,d_0$ be the module and dimension given by Lemmas~\ref{apb:realization} and~\ref{apb:dim}. In particular
\[
 d_0(BM^a)=\rho(B)
\]
for every matrix $B$ with $a$ columns; thus $BM^a=0$ if $\rho(B)=0$. For $a,b\in[N]\times[N]$ put $T_{ab}=\tau(E_{ab})$, using the ordinary matrix units of $M_m(K)$. Put $H=T(M^m)\subseteq M^m$. We have
\[
 d_0(H)=\rho(T)\le 1,
\]
since the expanded matrix of the blocks $E_{ab}$ has entry $[a=c'][b=e]$ in position $((a,c'),(b,e))$, hence rank one, and \eqref{apb:zlarge} applies with $B_0=0$.

Index the entries of an element of $H$ by $(i,k')\in[N]^2$, and consider the following conditions on $N$-tuples in $H$.
\begin{align*}
 S&=\left\{s:\ s_j(i,k')=\sum_l T_{(i,k'),(j,l)}u_l
                        \quad\text{for some }u\in M^N\right\},\\
 S'&=\left\{t\in H^N:\ \sum_i t_i(i,k')=0\quad(k'\in[N])\right\}.
\end{align*}
Each $s_j$ belongs to $H$ by applying $T$ to a vector supported on pairs $(j,l)$. For a word $w\in\mathcal L$ we have
\[
 \sum_i(ws)_i(i,k')=\sum_l \tau(w\otimes E_{k'l})u_l=0.
\]
Indeed $w\otimes E_{k'l}\in V$, so $\rho(\tau(w\otimes E_{k'l}))=0$ by \eqref{apb:zlarge}.

With $\mathcal A,\mathcal B$ as in the proposition, the $M$-valued linear function
\[
 \lambda(v)=\sum_{k',j}v_{k'j}(k',j)
\]
satisfies $\lambda\mathcal B=0$, by summing the column equations with second index $j$, and $\lambda\mathcal A\supseteq ZM$: for $u\in M$, taking $u_l=[l=k']u$ in the formula for $(v_{k'j})_{j\in[N]}$ gives
\[
 \lambda(v)=\sum_{k',j}\tau(E_{(k',j),(j,k')})u=Zu .
\]
By monotonicity and exactness we obtain
\[
 N^2d_0(H)\ \ge\ d_0(\mathcal A)-d_0(\mathcal A\cap\mathcal B)
 \ \ge\ d_0(\lambda\mathcal A)\ \ge\ \rho(Z)\ \ge\ cN^2 .
\]
In particular $c\le d_0(H)\le1$. In $H^I$ take as distinguished the subspaces defined by conditions in the ambient powers of $M$, with $\delta=d_0/d_0(H)$; they are closed under images and inverse images by $k$-scalar matrices, expanded in blocks and restricted to the corresponding powers of $H$. The displayed estimate yields \eqref{apb:excess}.
\end{proof}

\subsection{Completion, flags and their joint distributions}\label{apb:metric}

\sectionopening{In this subsection, we complete the systems of Section~\ref{apb:rank} in the rank metric and express the distance between two flags in terms of the joint distribution of their scores.}

\begin{lemma}[Metric limits of systems]\label{apb:ultra}
Let $(H_j)_{j\in J}$ be ranked systems over $k$ and let $\mathcal U$ be an ultrafilter on $J$. In each fixed arity take sequences of distinguished spaces modulo $d_1$ tending to zero along $\mathcal U$. Coordinatewise operations and the ultralimit dimensions give a ranked system. It is complete for $d_1$ if $\mathcal U$ contains a decreasing sequence of sets with empty intersection.

In particular every ranked system embeds at the level of distinguished spaces, preserving operations and dimensions, into a complete one; no embedding of the ambient vector spaces is asserted.
\end{lemma}

\begin{proof}
The estimates following \eqref{apb:d1} give well-defined operations on the metric quotients. To realize them, take a name for every sequence of spaces in each standard arity. In each component interpret its name by the corresponding space, and assign to each linear condition the ultralimit of the dimensions of its realizations in the components. These realizations are distinguished, since simultaneous constraints are intersections of inverse images and eliminating auxiliary variables is an image. The numbers are bounded by the number of free coordinates and monotone under universal inclusion, and additivity on products and exactness pass to the limit. Lemma~\ref{apb:realization} with $R_0=k$ gives a module in which the named subspaces have exactly the required order.

Thus two names coincide exactly when their limiting distance is zero, and each condition equals the name of the sequence of its realizations in the components. This realizes the quotient with its prescribed operations and dimensions.

For completeness pass to a subsequence $(x_i)_{i\ge1}$ of a Cauchy sequence with $d_1(x_i,x_{i+1})<2^{-i}$, choose representatives, and let $A_i\in\mathcal U$ be the intersection of the $i$-th member of the given decreasing sequence with the set on which the first $i$ bounds hold for the representatives. Then $A_i\downarrow\varnothing$. At a coordinate in $A_i\setminus A_{i+1}$ take the representative of $x_{i+1}$, and that of $x_1$ off $A_1$. The class of this sequence is within $\sum_{j\ge i}2^{-j}$ of $x_i$, hence is the limit. For the final assertion take a constant family over the positive integers with a nonprincipal ultrafilter, and use constant sequences.
\end{proof}

In a complete system monotone sequences of distinguished subspaces converge, since dimensions are bounded and $d_1(U,V)=\delta V-\delta U$ for $U\subseteq V$; the limits are the least upper, respectively greatest lower, bounds since inclusion is closed under limits. We will use these lattice limits, without identifying them with algebraic unions or intersections in a particular realization.

Let $I$ be nonempty with $a=|I|$. A \emph{bounded flag} $F$ on $H^I$ is a decreasing family of distinguished subspaces $F(t)$, $t\in\R$, left continuous for $d_1$, with $F(t)=H^I$ for $t<-B$ and $F(t)=0$ for $t>B$ for some $B$. Its cuts are the $F(t)$. $F$ is \emph{finite} if it has finitely many distinct cuts; its scores are then the $u$ with $F(t)\ne F(u)$ for all $t>u$.

The flag with constant score $b$ has $F(t)=H^I$ for $t\le b$ and $F(t)=0$ for $t>b$; for $b=0$ it is denoted $0$. For a function $f:I\to\R$ let $O_f(t)$ be the coordinate subspace supported on $\{i:f(i)\ge t\}$.

\begin{lemma}[Joint scores]\label{apb:law}
For bounded flags $F,G$ there are bounded random variables $u,v$ with
\begin{equation}\label{apb:joint}
 \Pr(u\ge s,\ v\ge t)=a^{-1}\delta(F(s)\cap G(t))\qquad(s,t\in\R).
\end{equation}
Their joint law is unique. Set
\[
 \langle F,G\rangle=\mathbb E(uv),\qquad
 d(F,G)^2=\mathbb E[(u-v)^2],\qquad \|F\|=d(F,0).
\]
These quantities are invariant under simultaneous invertible scalar changes of coordinates and simultaneous independent repetition on an extra nonempty finite index. If $F(t)\subseteq G(t-b)$ for all $t$, then $u\le v+b$ almost surely. In particular, if $b\ge0$ and also $G(t)\subseteq F(t-b)$ for all $t$, then $d(F,G)\le b$.
\end{lemma}

\begin{proof}
For finite flags let $F(u+)$ denote the cut immediately after score $u$. At a pair of scores $u,v$ assign the mass
\begin{equation}\label{apb:increment}
 \frac{\delta(F(u)\cap G(v))-
 \delta\big((F(u+)\cap G(v))+(F(u)\cap G(v+))\big)}{a}.
\end{equation}
This is nonnegative by inclusion, and by \eqref{apb:mod} it is the double difference of the right side of \eqref{apb:joint}. Telescoping proves \eqref{apb:joint} for finite flags.

For $\eta=2^{-j}$ put $F_j(t)=F(\eta\lceil t/\eta\rceil)$ and $G_j(t)=G(\eta\lceil t/\eta\rceil)$, which are finite. Rounding both scores at level $j+1$ down to multiples of $\eta$ gives the law at level $j$, since the joint upper probabilities agree on the coarser grid. Realize all levels on $[0,1]$ by subdividing each interval for a pair of scores according to the masses of its refinements.

Off the countable set of endpoints, each coordinate increases to a bounded limit and its error at level $j$ is at most $2^{-j}$. For real $s,t$ put
\[
 s_j=\eta\lfloor s/\eta\rfloor-\eta,\qquad
 t_j=\eta\lfloor t/\eta\rfloor-\eta ,
\]
and let $(u_j,v_j)$ be the rounded pair at level $j$ and $(u,v)$ its limit. Then
\[
 \{u\ge s,\ v\ge t\}\subseteq\{u_j\ge s_j,\ v_j\ge t_j\}\subseteq\{u\ge s-2\eta,\ v\ge t-2\eta\}.
\]
By left continuity the probability of the middle event tends to $a^{-1}\delta(F(s)\cap G(t))$, and by continuity under decreasing intersections the two bounding probabilities have the same limit. This proves \eqref{apb:joint}, including at atoms. Rectangular differences determine the law, for instance by rounding on each mesh.

A simultaneous change of coordinates preserves intersection dimensions, and independent repetition over an extra index set $E$ replaces $F(s),G(t),a$ by $F(s)^E,G(t)^E,|E|a$, with $\delta(F(s)^E\cap G(t)^E)=|E|\,\delta(F(s)\cap G(t))$. Finally, for $t\in\mathbb Q$ the inclusion gives $\Pr(u\ge t,\ v<t-b)=0$ by \eqref{apb:joint}, and the union over $t\in\mathbb Q$ gives $u\le v+b$ almost surely.
\end{proof}

Write $\bar F=\mathbb E u$ for the mean score and put, for any distinguished $U\subset H^I$,
\begin{equation}\label{apb:degree}
 \deg_F U=\int_{-B}^B\delta(F(t)\cap U)\,dt-B\delta(U)
\end{equation}
with $B$ strictly larger than an absolute score bound; the value is independent of $B$. It is the sum of the scores on $U$ weighted by unnormalized dimensions; in particular $\deg_F(H^I)=a\bar F$. By integration of the tails in \eqref{apb:joint} we have, using the same bound for both flags,
\begin{align}
 a\langle F,G\rangle
 &=\int_{-B}^B\deg_F G(t)\,dt-B\deg_F(H^I),\label{apb:pair}\\
 a\|G\|^2&=a B^2+\int_{-B}^B 2t\,\delta(G(t))\,dt .\label{apb:square}
\end{align}
Indeed $\deg_F G(t)=a\mathbb E[u\,\mathbf 1_{v\ge t}]$ and $v+B=\int_{-B}^B\mathbf 1_{v\ge t}\,dt$, while $v^2=B^2+\int_{-B}^v2t\,dt$.

\begin{lemma}[Distance inequalities]\label{apb:metriclaw}
The function $d$ is a metric on bounded flags. Given finite flags $F,G$ and $0<\lambda<1$, let
\[
 M(t)=\sum_{\lambda u+(1-\lambda)v\ge t} F(u)\cap G(v)
\]
with the sum over their respective scores. For every bounded flag $J$ one has
\begin{equation}\label{apb:cn}
 d(M,J)^2\le\lambda d(F,J)^2+(1-\lambda)d(G,J)^2
                  -\lambda(1-\lambda)d(F,G)^2 .
\end{equation}
For any four bounded flags one has
\begin{equation}\label{apb:quad}
 d(A,C)^2+d(B,D)^2
 \le d(A,B)^2+d(B,C)^2+d(C,D)^2+d(D,A)^2 .
\end{equation}
For commuting isometric involutions $g_1,\ldots,g_m$ of the flags,
\begin{equation}\label{apb:commute}
 d(F,g_1\cdots g_m F)^2\le\sum_{i=1}^m d(F,g_i F)^2 .
\end{equation}
\end{lemma}

\begin{proof}
The score of $M$ has the law of $\lambda u+(1-\lambda)v$ with the joint scores of $F,G$. Indeed, order the pairs of scores by decreasing $\lambda u+(1-\lambda)v$, ties broken arbitrarily, so that every strictly dominating pair comes first. When adding $F(u)\cap G(v)$ the previous sum contains
\[
 (F(u+)\cap G(v))+(F(u)\cap G(v+))
\]
and lies in $F(u+)+G(v+)$, whose intersection with $F(u)\cap G(v)$ is the displayed sum: if $x+y\in F(u)\cap G(v)$ with $x\in F(u+)$, $y\in G(v+)$, then $x\in G(v)$ and $y\in F(u)$ by subtraction. Hence the increment of dimension divided by $a$ is \eqref{apb:increment}, and summing proves the claim.

Apply this calculation inside $U$ to the cuts restricted by intersection, using $\delta(U)$ as the total mass. Their interpolation is contained in $M(t)\cap U$ at every $t$, so
\[
 \deg_M U\ \ge\ \lambda\deg_F U+(1-\lambda)\deg_G U ,
\]
with equality for $U=H^I$ (only finite sums and modularity are used, also for $U=0$). By \eqref{apb:pair}, $\langle M,J\rangle\ge\lambda\langle F,J\rangle+(1-\lambda)\langle G,J\rangle$, and the score law gives
\[
 \|M\|^2=\lambda\|F\|^2+(1-\lambda)\|G\|^2
                       -\lambda(1-\lambda)d(F,G)^2.
\]
Expanding $\mathbb E[(u-v)^2]$ proves \eqref{apb:cn}.

Since the left side of \eqref{apb:cn} is nonnegative,
\[
 d(F,G)^2\le\inf_{0<\lambda<1}\left(\frac{d(F,J)^2}{1-\lambda}+\frac{d(G,J)^2}{\lambda}\right)
 =\big(d(F,J)+d(G,J)\big)^2 .
\]
Rounding all scores on the same mesh as in Lemma~\ref{apb:law} gives this inequality for arbitrary bounded flags by convergence of every pairwise distance.

If $d(F,G)=0$ then $u=v$ almost surely, so $\delta F(t)=\delta G(t)=\delta(F(t)\cap G(t))$ for all $t$ by \eqref{apb:joint}, and strict monotonicity gives $F=G$.

For finite $A,C$ let $M$ be their interpolation at $\lambda=1/2$. Use the triangle inequality in the form
\[
 d(B,D)^2\le2d(B,M)^2+2d(D,M)^2
\]
and apply \eqref{apb:cn} twice. This gives \eqref{apb:quad}, which passes to mesh limits. For commuting isometric involutions $g,h$ apply it to $F,gF,ghF,hF$: both diagonals equal $d(F,ghF)$ and the sides are $d(F,gF)$, $d(F,hF)$, each twice, so $d(F,ghF)^2\le d(F,gF)^2+d(F,hF)^2$. Induction proves \eqref{apb:commute}.
\end{proof}

\begin{lemma}[Limits of flags]\label{apb:flaglim}
In the complete ultraproduct of Lemma~\ref{apb:ultra}, flags of fixed arity with a common score bound admit a limit with the same bound. Means, pairings, squared distances and degrees against sequences of distinguished spaces pass to their ultralimits. Taking limits commutes with permutations, repetition and fixed score changes $u\mapsto au+c$ with $a>0$. For a fixed scalar matrix $f$, the inclusions $fF_j(t)\subseteq G_j(t-b)$ for all $j,t$ imply $fF(t)\subseteq G(t-b)$ for every $t$.
\end{lemma}
\begin{proof}
Let $E(t)$ be the class of $(F_j(t))_j$; it decreases in $t$. Put $F(t)=\inf_{s<t}E(s)$, taken along any increasing sequence of rationals converging to $t$. This infimum exists by completeness, is independent of the sequence, and gives a left continuous flag. Indeed the two inequalities follow by inserting intermediate rational thresholds, and convergence in $d_1$ follows by monotonicity.

Using all real $s<t$ gives the same flag. It commutes with the indicated operations by continuity on nested limits, which also gives the last assertion upon taking $s\uparrow t$ in $fE(s)\subseteq E_G(s-b)$.

For the numerical assertions use uniform partitions of a fixed common interval $[-B,B]$ of mesh $\eta$. A monotone function of variation $\le a$ has upper and lower sums differing by at most $a\eta$. For the intersection of two cuts the function is monotone in both variables with this variation bound, so the corresponding two-dimensional error is at most $4Ba\eta$ by changing one variable at a time.

Ultralimits commute with the finite sums for the uncorrected cuts $E$. At any threshold $E(t)\subseteq F(t)\subseteq E(t-\eta)$. Consequently the corrected sums lie between the same lower and upper sums, using right endpoints for the corrected sums. This proves transfer of the integrals of cut dimensions and pairwise intersection dimensions. The same one-variable argument works with an extra fixed subspace in each component.

Equations~\eqref{apb:degree} and~\eqref{apb:pair} give the conclusions on degrees, means and pairings, and the squared distances then follow by expansion.
\end{proof}

\subsection{Projection onto repeated flags}\label{apb:projection}

\sectionopening{In this subsection, we use the distance of Section~\ref{apb:metric} to project a flag onto the flags obtained by repeating one flag in a given coordinate.}

Suppose a finite nonempty coordinate set is given as a product of finite nonempty factors. We call a factor a position, and temporarily write the product as $I=D\times J$ to single out one position $s$ with index set $D$. A space is \emph{repeated at $s$} if it equals $V^D=\{(v_d)_{d\in D}:v_d\in V\ (d\in D)\}$ for a distinguished $V\subseteq H^J$.

Equivalently it is preserved by every matrix unit $E_{dd'}\otimes I$ $(d,d'\in D)$ on the $D$-index: $E_{dd'}\otimes I$ puts slice $d'$ in place $d$ with zeros elsewhere, and summing independent choices gives the converse. Since the slice image is distinguished, this equivalence also proves closure under limits. Intersections and sums preserve repetition by the same criterion. A flag is repeated if every cut is.

We say that a scalar map $f$ lowers $F$ to $G$ by at most $b\in\R$ if
\[
 f F(t)\subseteq G(t-b)\qquad(t\in\R).
\]
For $G=F$ we omit $G$. Maps acting outside position $s$ are of the form $I_D\otimes f_0$ on the scalar coordinates, allowing a change of the remaining coordinate set.

\begin{proposition}\label{apb:project}
In a complete ranked system, for every bounded flag $F$ there exists a unique closest bounded flag $P_sF$ repeated at $s$. Projection preserves the mean, is nonexpanding and satisfies
\begin{equation}\label{apb:pyth}
 d(F,G)^2\ge d(F,P_sF)^2+d(P_sF,G)^2
 \qquad(G\text{ repeated at }s).
\end{equation}
If $f$ acts outside $s$ and lowers $F$ to $G$ by at most $b$, it lowers $P_sF$ to $P_sG$ by at most $b$. In particular $P_s$ preserves repetition at any other position. If every matrix unit at $s$ lowers $F$ by at most $l\ge0$, then
\begin{equation}\label{apb:projcut}
 F(t+l)\subseteq(P_sF)(t)\subseteq F(t-l)\qquad(t\in\R).
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{Constructing the cuts}
For each $t$ maximize
\[
 h_t(U)=\deg_F U-t\delta(U)
\]
over the spaces repeated at $s$. It is bounded and continuous by \eqref{apb:degree} and the metric estimates for intersection, and supermodular:
\[
 h_t(U+V)+h_t(U\cap V)\ge h_t(U)+h_t(V),
\]
since $(U\cap V)\cap F(z)=(U\cap F(z))\cap(V\cap F(z))$ and $(U+V)\cap F(z)\supseteq U\cap F(z)+V\cap F(z)$; apply \eqref{apb:mod} and integrate.

Let $\alpha$ be the supremum, and choose $U_i$ with $h_t(U_i)\ge\alpha-2^{-i}$. Successive use of supermodularity and the upper bound $\alpha$ for intersections gives
\[
 h_t(U_j+\cdots+U_m)\ge\alpha-\sum_{i=j}^m2^{-i}.
\]
Letting $m\to\infty$ and then $j\to\infty$ (monotone limits, which exist by completeness and stay repeated) gives a maximizer. A sum of maximizers is a maximizer, so increasing sums of maximizers with dimensions tending to the supremum over maximizers converge to a maximizer $X_t$ of largest dimension. By strict monotonicity $X_t+X=X_t$, i.e.\ $X\subseteq X_t$, for every maximizer $X$.

For $t<u$ consider the two increases
\[
 h_t(X_t+X_u)-h_t(X_t),\qquad
 h_u(X_t\cap X_u)-h_u(X_u).
\]
Both are nonpositive, and their sum is at least $(u-t)(\delta X_u-\delta(X_t\cap X_u))\ge0$ by supermodularity and modularity. Hence $\delta X_u=\delta(X_t\cap X_u)$, i.e.\ $X_u\subseteq X_t$. As $v\uparrow t$ the limit of $X_v$ is a maximizer at $t$ by continuity and bounded dimension; it contains $X_t$, hence equals $X_t$. For an absolute score bound $B$ and $V\subseteq U$,
\[
 |\deg_F U-\deg_F V|\le B(\delta U-\delta V)
\]
by \eqref{apb:degree} and the corresponding intersection bound, so the unique maximizers are $H^I$ for $t<-B$ and $0$ for $t>B$. Thus $X$ is a bounded flag.

\proofstep{The metric assertions}
For a common strict bound $B$ on $F,X,G$, equations~\eqref{apb:pair} and~\eqref{apb:square} give
\[
 a d(F,G)^2=a\|F\|^2+aB^2+2B\deg_F(H^I)
                     -2\int_{-B}^B h_t(G(t))\,dt .
\]
Maximizing pointwise proves minimality. Interpolate rounded approximations to $X,G$ with weights $1-\lambda,\lambda$. Every cut of the interpolation is repeated, so its squared distance to $F$ is at least $d(F,X)^2$. By \eqref{apb:cn} and passage to the mesh limit,
\[
 d(F,X)^2\le (1-\lambda)d(F,X)^2+\lambda d(F,G)^2
                    -\lambda(1-\lambda)d(X,G)^2.
\]
Subtract the first term on the right, divide by $\lambda$, and let $\lambda\downarrow0$. This gives \eqref{apb:pyth} and uniqueness.

For a second flag $F'$ let $X'=P_sF'$. In \eqref{apb:quad} use the order $F,F',X',X$. The diagonal terms $d(F,X')^2+d(F',X)^2$ are at least $d(F,X)^2+d(F',X')^2+2d(X,X')^2$ by \eqref{apb:pyth}, giving $d(X,X')\le d(F,F')$. The flag $t\mapsto X(t-c)$ is repeated with score shifted by $c$, and its squared distance to $F$ is $d(F,X)^2+2c(\bar X-\bar F)+c^2$; minimality at $c=0$ gives $\bar X=\bar F$.

\proofstep{Maps on the other positions}
Suppose $fF(z)\subseteq G(z-b)$ at every threshold, with $f$ acting outside $s$. Fix $t$ and take
\[
 U=X_t,\qquad V=(P_sG)(t-b),\qquad
 U'=U\cap f^{-1}V,\qquad V'=V+fU.
\]
Both competitors are repeated, with common dimension change
\[
 e=\delta U-\delta U'=\delta V'-\delta V
\]
by exactness on $fU$ and modularity. At any threshold $z$,
\[
 \delta(U\cap F(z))-\delta(U'\cap F(z))
 \le\delta\big(V'\cap G(z-b)\big)-\delta\big(V\cap G(z-b)\big).
\]
Indeed, with $A_z=f(U\cap F(z))\subseteq V'\cap G(z-b)$, the left side is
\[
 \delta(A_z+V)-\delta V
 =\delta\big(A_z+V\cap G(z-b)\big)-\delta\big(V\cap G(z-b)\big)
 \le\delta\big(V'\cap G(z-b)\big)-\delta\big(V\cap G(z-b)\big)
\]
by modularity, since $A_z\cap V=A_z\cap V\cap G(z-b)$. Integrate this inequality on $[-B,B]$ with $B$ larger than both score bounds plus $|b|$. In the right integral translating the interval by $-b$ adds $be$, since the increase is $e$ far below and zero far above. Therefore
\[
 \deg_F U-\deg_F U'\le \deg_G V'-\deg_G V+be .
\]
Thus the changes of the maximized functionals (for $F$ at $t$ and for $G$ at $t-b$) have nonnegative sum; both are $\le0$, so both vanish, and $V'=V$ by greatest maximality, i.e.\ $fU\subseteq V$. Applying this result to the matrix units of a different position with $b=0$ proves the assertion on preserving repetition.

\proofstep{Bounds at the projected position}
Put $J(A)=\sum_{d,d'\in D}(E_{dd'}\otimes I)A$. It contains $A$ by summing the diagonal units, and is the smallest repeated space containing $A$ because products of units are units or zero. Under the lowering assumption
\[
 F(z)\subseteq J(F(z))\subseteq F(z-l).
\]
Let $A=J(F(t+l))\subseteq F(t)$. By modularity,
\[
 \delta((X_t+A)\cap F(z))-\delta(X_t\cap F(z))\ \begin{cases}=\delta(X_t+A)-\delta X_t,&z\le t,\\ \ge0,&z>t.\end{cases}
\]
Hence $h_t(X_t+A)\ge h_t(X_t)$, and greatest maximality gives $A\subseteq X_t$.

For the other direction let $e=\delta X_t-\delta(X_t\cap J(F(t)))$ and $e(z)=\delta(X_t\cap F(z))-\delta(X_t\cap J(F(t))\cap F(z))$. Then $0\le e(z)\le e$, $e(z)=0$ for $z\ge t$, and $e(z)$ is left continuous in $z$. If $e>0$, then $e(z)<e$ on an interval just below $t$, and integrating with a bound $B>|t|$ larger than all scores gives $\deg_FX_t-\deg_F(X_t\cap J(F(t)))<te$, i.e.\ $h_t(X_t\cap J(F(t)))>h_t(X_t)$, contradicting maximality. Hence $e=0$ and $X_t\subseteq J(F(t))\subseteq F(t-l)$.
\end{proof}

\subsection{Getting a displacement at every large size}\label{apb:displace}

\sectionopening{In this subsection, we apply the exchange inequality of Section~\ref{app:crossing} to obtain a lower bound for the displacement of a flag for every sufficiently large number of binary coordinates.}

For a set $P$ of binary coordinates let $B_P=\{0,1\}^P$. A scalar matrix on $B_T$ for $T\subseteq P$ acts on $B_P$ by the same matrix on each slice with the remaining coordinates fixed. For a flag $Y$ on $H^{B_P}$ write $\widehat Y$ for the flag on $H^{B_P\times B_P}$ obtained by repeating $Y$ independently over the second copy of $B_P$, $\widehat Y(t)=Y(t)^{B_P}$. Let $\sigma_T$ exchange the coordinates in $T$ between the two copies of $B_P$ and write
\[
 D_T(Y)=d(\widehat Y,\sigma_T\widehat Y),\qquad D_*(Y)=D_P(Y).
\]
These functions are $2$-Lipschitz, $|D_T(Y)-D_T(Y')|\le2d(Y,Y')$, by the triangle inequality and invariance under repetition. The exchanges are commuting involutions with $\sigma_T\sigma_U=\sigma_{T\triangle U}$, hence
\begin{equation}\label{apb:subd}
 D_{T\triangle U}(Y)^2\le D_T(Y)^2+D_U(Y)^2
\end{equation}
by \eqref{apb:commute}. We use the same notation when grouping the coordinates in $P$ into blocks, with an exchanged block meaning all of its positions.

\begin{proposition}\label{apb:allsize}
There exists $c_1>0$, depending only on $p$, such that for every sufficiently large $n$ the following holds. Put $b=2^n$ and $l=2n+9$. Choose any sequence $s_0,s_1,\ldots$ of scalar matrices on $\{0,1\}^n$, and any $M\ge1$. There exist a complete ranked system over $k$ and a finite flag $Y$ on $M$ blocks of $n$ binary coordinates, thus of arity $b^M$, such that
\begin{enumerate}[label=(\roman*)]
\item at each block $s_t$ lowers $Y$ by at most $t+3$, for all $t\ge0$,
\item at each block every matrix unit lowers $Y$ by at most $l$,
\item $D_*(Y)^2\ge c_1 nM$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose $0<c\le1$ as in Corollary~\ref{sw:finished} and Definition~\ref{sw:def-shortwords}, decreasing it if needed. Take $c_1=c^3/32$. Choose a good integer $r$ for that definition with
\[
 r\ge Mn,\qquad M+1\le c\sqrt r/2.
\]
This choice is made after $M$. Take the least $a\ge0$ with $q=2^aMn\ge r$. Then $q\le2r$, so the short words assertion applies at $q$. On the $q$ binary coordinates use $M$ blocks, each consisting of $2^a$ groups of $n$ coordinates indexed by addresses in $\{0,1\}^{[a]}$.

\proofstep{The word list}
Within each block use the following letters and integer weights.
\begin{itemize}
\item On the group at address zero, give $s_t$ weight $t+3$ and each matrix unit weight $l$.
\item For $0\le t<a$, permute the groups in that block by toggling digit $t$ in their addresses. The weight is $h_t=t+3+[t\ge6]$.
\end{itemize}
Use integer lifts of the small matrices, extended by the identity to the remaining coordinates. At each block $\sum_{\text{letters}}2^{-\mathrm{weight}}\le1/2$: the two series $\sum_{t\ge0}2^{-t-3}$ give $1/2$, raising the weights for $t\ge6$ in the second saves $\sum_{t\ge6}2^{-t-4}=2^{-9}$, the $2^{2n}$ matrix units contribute exactly $2^{2n-l}=2^{-9}$, and truncation only helps. By the geometric series, the words $w$ in a fixed block (including the empty word), with weights added under concatenation, have total mass $\sum_w2^{-\mathrm{weight}(w)}\le\sum_{k\ge0}2^{-k}=2$.

Different blocks commute even over the integers. Thus global words of weight at most
$W=\lceil c\sqrt r/2\rceil$ give at most $2^{M+W}\le2^{c\sqrt r}$ different products: such a product is given by a tuple of words, one per block, the tuples have total mass at most $2^M$, and each allowed tuple has mass at least $2^{-W}$. Use these products as $\mathcal L$ with $N=2^q$ in Proposition~\ref{apb:row}.

\proofstep{A flag with a large exchange distance}
For $0\le j\le W$ let $V_j$ be the sum of the $wS$ for products of weight at most $j$, taking $V_j=0$ for $j<0$ and the full space for $j>W$. Define
\[
 F(t)=V_{\lfloor -t\rfloor}.
\]
The flag is finite and left continuous. A letter $x$ of weight $h$ satisfies $xV_j\subseteq V_{j+h}$ for all $j$ (including the conventions for $j<0$ and $j>W$), i.e.\ lowers $F$ by at most $h$. Positivity of the weights gives $F(0)=V_0=S$, and $F(-W)=V_W\subseteq S'$. Index the array by $(v,u)$ with $u$ in the first copy of $B_P$ and $v$ in the second. For the set $P$ of all $q$ positions we obtain $\widehat F(0)=\mathcal A$ and $\sigma_P\widehat F(-W)\subseteq\mathcal B$. By \eqref{apb:excess} and \eqref{apb:joint}, the joint scores satisfy
\[
 \Pr(u\ge0,\ v<-W)\ge c,\qquad D_*(F)\ge\sqrt c\,W .
\]

\proofstep{Removing the auxiliary addresses}
For $0\le j\le a$ let $P_j$ comprise in every block the groups whose address digits beyond the first $j$ are all zero. Write $D_j=D_{P_j}(F)$, so $D_a=D_*(F)$. Let $g_j$ toggle digit $j$ in every block, for $0\le j<a$. A single block toggle $g$ is an involution lowering $F$ by at most $h_j$, so $gF(t)\subseteq F(t-h_j)$ and $F(t)=g(gF(t))\subseteq gF(t-h_j)$, whence $d(F,gF)\le h_j$ by Lemma~\ref{apb:law}. The toggles in different blocks commute, whence $d(F,g_jF)\le h_j\sqrt M$ by \eqref{apb:commute}. With $g_j$ acting on both copies of $B_P$, $d(\widehat F,g_j\widehat F)=d(F,g_jF)$, since the second copy of $B_P$ only indexes the repetitions of $F$. Conjugation carries the exchange on $P_j$ to the one on $P_{j+1}\setminus P_j$. Therefore \eqref{apb:subd} and the Lipschitz bound give
\[
 D_{j+1}^2\le D_j^2+(D_j+2h_j\sqrt M)^2
 \le 2(D_j+2h_j\sqrt M)^2 .
\]
With $z=2^{-1/2}$ this gives $z^{j+1}D_{j+1}\le z^jD_j+2h_jz^j\sqrt M$. Summing over $j<a$, the loss constant obeys
\[
 2\sum_{j\ge0}h_j z^j=\frac{2z}{(1-z)^2}+\frac{6+2z^6}{1-z}<38,
\]
where the weight formula is extended to all $j\ge0$. Since $r\ge q/2$ we conclude
\[
 D_0\ge 2^{-a/2}\sqrt c\, W-38\sqrt M
 \ \ge\ \left(\frac{c^{3/2}}{2\sqrt2}\sqrt n-38\right)\sqrt M
 \ \ge\ \sqrt{c_1 nM}
\]
for every sufficiently large $n$, independently of $M$ and the sequence.

Finally put the complementary $q-Mn$ binary coordinates into the coefficients, replacing $H$ by $H^{2^{q-Mn}}$ and dividing dimensions by $2^{q-Mn}$. Keep the distinguished subspaces of the corresponding expanded powers. Scalar matrices on the new indices expand by the identity on the complementary coordinates, so the new system satisfies \eqref{apb:exact}. Read $F$ in these coordinates as $Y$.

Only the coordinates in $P_0$ remain active. Outside $P_0$ the second copy gives identical repetitions and the first enters the coefficients. Thus normalization gives $D_*(Y)=D_0$, and the active matrices retain their lowering bounds. Completion by Lemma~\ref{apb:ultra}, if needed, preserves the finite cuts, their intersection dimensions and these bounds.
\end{proof}

\subsection{Many centered flags}\label{apb:center}

\sectionopening{In this subsection, we use the projections of Section~\ref{apb:projection} to obtain many nearly centred flags from the displacement estimate of Proposition~\ref{apb:allsize}.}

Keep $n,b,l,s_t$ from Proposition~\ref{apb:allsize} fixed, and write $D=c_1n$. For a flag $F$ on $H^b$ write $F^{(1)},F^{(2)}$ for its repetitions on $H^{b\times b}$ with the first or second coordinate active, respectively. For a flag $R$ on $H$ use $R^b$ for its repetition on all $b$ coordinates. We use the superscript $b$ on a coefficient subspace in the same sense.

\begin{proposition}\label{apb:centered}
Given any integer $r\ge1$ and $\epsilon>0$, one can find in a single ranked system flags $G_1,\ldots,G_r$ on $H^b$ with absolute scores at most $l+1$, satisfying the one-block bounds (i) and (ii) of Proposition~\ref{apb:allsize}, such that
\begin{align}
 \|G_i\|^2&\ge D/100,\qquad
 |\deg_{G_i} H^b|\le\epsilon,\qquad
 \deg_{G_i} U^b\le\epsilon \quad(U\subseteq H),\label{apb:centernorm}\\
 \langle G_i^{(1)},G_j^{(2)}\rangle&\ge-\epsilon\quad(i\ne j).\label{apb:centerpair}
\end{align}
Here and below a subspace on which dimension or degree is evaluated is understood to be distinguished.
\end{proposition}

\begin{proof}
\proofstep{Choice of blocks}
Fix $0<\eta<1$ with $\eta^2<D/100$, to be taken small in terms of $r,b,\epsilon$ at the end. For a flag $Y$ as in Proposition~\ref{apb:allsize} and any subsequent flag obtained by projections set
\[
 a_s(Y)=d(Y,P_sY)^2
\]
for each of the $M$ blocks. All the lowering bounds persist: at the projected block the matrix units, hence all scalar endomorphisms, preserve the cuts, and at other blocks use Proposition~\ref{apb:project}. By \eqref{apb:projcut}, $a_s\le l^2$. For all $s,t$ (including $s=t$)
\[
 a_s(P_tY)\le d(P_tY,P_tP_sY)^2\le a_s(Y),
\]
since $P_tP_sY$ is repeated at $s$ and $P_t$ is nonexpanding.

A swap at $s$ fixes the repetition of $P_sY$, hence moves $\widehat Y$ by at most $2\sqrt{a_s(Y)}$. By \eqref{apb:commute},
\[
 D_*(Y)^2\le4\sum_s a_s(Y).
\]
By the $2$-Lipschitz bound and $a_s\le l^2$, $|D_*(P_sY)-D_*(Y)|\le2\sqrt{a_s(Y)}\le2l$.

Put $\gamma=D/(32l^2)$, which is at most $1$ by the preceding estimates on the initial flag. Choose $\kappa>0$ and then $M$ so that
\[
 r\left(\sum_{j=0}^r r^j\right)\kappa<\gamma\eta^2,\qquad
 2Jl\le\sqrt{DM}/2,\qquad J=r\lceil l^2/\kappa\rceil .
\]
Start with the flag supplied for this $M$. Whenever a sequence of at most $r$ projections decreases $M^{-1}\sum_sa_s$ by more than $\kappa$, perform that sequence. This takes at most $J$ individual projections, since initially $M^{-1}\sum_sa_s\le l^2$. At the stopping flag, still denoted $Y$, we have $D_*(Y)\ge\sqrt{DM}-2Jl\ge\sqrt{DM}/2$, so $M^{-1}\sum_sa_s(Y)\ge D/16$; as $a_s\le l^2$, this gives $|\{s:a_s(Y)\ge D/32\}|\ge\gamma M$.

Select $r$ indices independently and uniformly among these latter blocks. Fix a selected position $i$ and a word of length at most $r$ in the other selected positions, and condition on their choices. The decrease of $a_s$ on a uniformly random block of the full set under that word has mean at most $\kappa$, by the stopping rule. As each decrease is nonnegative, the conditional mean at the block selected in position $i$ is at most $\kappa/\gamma$.

By Markov's inequality a decrease exceeds $\eta^2$ with probability at most $\kappa/(\gamma\eta^2)$; as there are at most $r\sum_{j=0}^r r^j$ such events, the choice of $\kappa$ and the union bound give a selection for which none of them occurs. The selected blocks are distinct, since projecting at a duplicate would decrease the corresponding quantity by at least $D/32>\eta^2$. Index these blocks by $1,\ldots,r$.

\proofstep{Omitting one or two projections}
Project the selected blocks in this order and denote the result by $A_0$. Let $B_i$ denote the result of omitting $i$, and $C_{ij}$ that of omitting the distinct $i,j$. The selection gives
\[
 e_i:=a_i(B_i)\ge a_i(Y)-\eta^2\ge D/32-\eta^2 .
\]
Since the subsequent projections are nonexpanding, omitting $P_i$, where it is applied to the intermediate flag $Y'$, changes the final flag by at most $d(Y',P_iY')=\sqrt{a_i(Y')}\le\sqrt{a_i(Y)}$. In particular
\[
 d(B_i,A_0)^2\le a_i(Y),\qquad d(C_{ij},B_i)^2\le a_j(Y).
\]

Since $A_0$ is repeated at both blocks, two applications of \eqref{apb:pyth} give
\[
 d(C_{ij},A_0)^2\ge a_i(C_{ij})+a_j(P_i C_{ij})
 \ge a_i(Y)+a_j(Y)-2\eta^2 .
\]
Here $P_iC_{ij}$ is a word of length $r-1$ omitting $j$. Apply \eqref{apb:quad} in the order $C_{ij},B_i,A_0,B_j$. Subtract the last displayed lower bound from the sum of the four side bounds to get
\[
 d(B_i,B_j)^2\le a_i(Y)+a_j(Y)+2\eta^2\le e_i+e_j+4\eta^2 .
\]

Put the unselected blocks into the coefficients as in Proposition~\ref{apb:allsize}, keeping the name $H$ for the new space. The new system stays complete since each arity has the same spaces with distances rescaled. Repetition at several positions is joint repetition over their product, since products of matrix units at these positions give all the matrix units on the product.

Remove the repeated indices in $A_0$ to obtain a flag $A$ on $H$, and in $B_i$ to obtain $F_i$ on $H^b$. Then $\bar F_i=\bar A$ by Proposition~\ref{apb:project}, and
\[
 F_i(t+l)\subseteq A^b(t)\subseteq F_i(t-l)\qquad(t\in\R):
\]
by \eqref{apb:projcut} these inclusions hold immediately before and after the omitted projection, and each subsequent common projection preserves them. Since $P_iB_i$ is repeated at all the selected positions and, conversely, every flag on $H$ repeated at all of them is an admissible competitor, invariance of normalized quantities under repetition gives
\begin{align}
 e_i&=\min_R d(F_i,R^b)^2,\qquad
 d(F_i,A^b)^2\le e_i+\eta^2,\label{apb:defect}\\
 d(F_i^{(1)},F_j^{(2)})^2&\le e_i+e_j+4\eta^2\quad(i\ne j),\label{apb:crosspair}
\end{align}
where $R$ ranges over bounded flags on $H$.

\proofstep{One rounding for all the flags}
For a single random $u$ uniform on $[0,\eta)$ round a score $x$ of $A$ to $\eta\lfloor(x+u)/\eta\rfloor$. This gives the flag whose cut at $t$ is $A(\eta\lceil t/\eta\rceil-u)$. For fixed $x$ the error $\eta\lfloor(x+u)/\eta\rfloor-x$ lies in $(-\eta,\eta)$ and has mean zero, by separating its two possible values at the fractional part of $x/\eta$. The joint law with each $F_i$ is obtained by the same rounding in the second score, as follows from the cut formula.

Thus the random rounded flag $R$ satisfies $\mathbb E\,d(F_i,R^b)^2\le d(F_i,A^b)^2+\eta^2$. These expectations are well defined by integrating bounded measurable functions of the old scores and $u$. By \eqref{apb:defect} there is one choice of the rounded flag $R$ with
\begin{equation}\label{apb:rounded}
 d(F_i,R^b)^2\ge e_i,\qquad
 \sum_i\bigl(d(F_i,R^b)^2-e_i\bigr)\le2r\eta^2.
\end{equation}

\proofstep{The associated graded space}
Put $R_j=R(j\eta)$ and
\[
 E=\bigoplus_j R_j,\qquad E_0=\bigoplus_j R_{j+1},\qquad
 H'=E/E_0=\bigoplus_j R_j/R_{j+1}.
\]
Use a finite interval of integers containing all nonzero successive quotients, with $R_j$ initially full and $R_{j+1}$ finally zero. A subspace of $(H')^h$ is distinguished when its preimage $\widetilde U$ in $E^h$ is distinguished in the ambient system. Set
\[
 \delta'(U)=\delta(\widetilde U)-h\delta(E_0).
\]
By telescoping, $\delta'(H')=\sum_j(\delta R_j-\delta R_{j+1})=1$. More generally this construction on any pair $E_0\subseteq E$ of distinguished spaces gives a ranked system upon division by $\delta E-\delta E_0>0$. Indeed the preimages of an intersection and of an inverse image are the corresponding intersection and inverse image within the powers of $E$. For $f$ from arity $h$ to $h'$ the image of $U$ has preimage $f\widetilde U+E_0^{h'}$, and $U\cap\ker f$ has preimage $\widetilde U\cap f^{-1}E_0^{h'}$. The latter has dimension
\[
 \delta(\widetilde U)-\delta(f\widetilde U)+\delta(f\widetilde U\cap E_0^{h'})
\]
by exactness. Subtraction of the kernel dimensions and \eqref{apb:mod} prove \eqref{apb:exact} on the quotient. Strict increase follows from that on preimages, and completeness passes because each interval of preimages is closed.

In the summand $R_j/R_{j+1}$ take for the new cut at $t$ the image
\[
 G_{ij}(t)=
 \big((F_i(t+j\eta)\cap R_j^b)+R_{j+1}^b\big)/R_{j+1}^b,
 \qquad G_i(t)=\bigoplus_j G_{ij}(t).
\]
The preimages are distinguished, and left continuity follows from continuity of intersection and sum. Every scalar map on the $b$ coordinates preserves both powers $R_j^b,R_{j+1}^b$, so the lowering bounds descend. By \eqref{apb:joint}, if $(u,v)$ are the scores of $F_i,R^b$, then
\begin{align*}
 \delta' G_{ij}(t)
 &=\delta(F_i(t+j\eta)\cap R_j^b)
   -\delta(F_i(t+j\eta)\cap R_{j+1}^b)\\
 &= b\Pr(u-v\ge t,\ v=j\eta).
\end{align*}
In the first line a single summand is placed in $H'$ with zeros in the other summands. Hence the score of $G_i$ has the law of $u-v$, where $|u-v|\le l+\eta$ by the mutual shifts between $F_i$ and $A^b$ and the rounding, and $|\mathbb E(u-v)|\le\eta$ since $\bar F_i=\bar A$. In particular
\[
 \|G_i\|^2=d(F_i,R^b)^2\ge e_i\ge D/32-\eta^2 .
\]

For two flags in the same arity, first perform this passage to the graded space without the shifts in threshold. Marginal upper probabilities are unchanged by telescoping, and joint upper probabilities can only increase: on each summand the intersection of two images contains the image of the intersection, and the latter dimensions telescope to the old intersection dimension.

This weakly increases the pairing, by \eqref{apb:degree} and \eqref{apb:pair}, and weakly decreases the squared distance. Applying the common shifts on each summand now leaves the distance unchanged. The joint law is a mixture of the summand laws with weights $\delta R_j-\delta R_{j+1}$, and on each summand both scores are translated by $-j\eta$. The whole procedure commutes with repetition. Consequently \eqref{apb:crosspair} implies
\[
 2\langle G_i^{(1)},G_j^{(2)}\rangle
 \ge e_i+e_j-d(F_i^{(1)},F_j^{(2)})^2\ge-4\eta^2 .
\]

\proofstep{A uniform bound over coefficient subspaces}
Given $U\subseteq H'$, put $U_j=\operatorname{pr}_j\big(U\cap\bigoplus_{i\le j}R_i/R_{i+1}\big)$, where $\operatorname{pr}_j$ projects onto summand $j$. These are distinguished by the preimage formulas, since the coordinate restrictions and projections used here operate on the old powers. The exactness formula gives
\[
 \sum_j\delta' U_j=\delta' U,\qquad
 \deg_{G_i}U^b\le\deg_{G_i}\left(\bigoplus_j U_j\right)^b .
\]
For the inequality, apply the same successive projections to $U^b\cap G_i(t)$. Each image is contained in $U_j^b\cap G_{ij}(t)$, and the subtracted terms in \eqref{apb:degree} agree.

Let $Y_j$ be the preimage of $U_j$ in $R_j$, so $R_{j+1}\subseteq Y_j\subseteq R_j$. Replace $R$ on each interval $(j\eta,(j+1)\eta]$ in use by the cut $Y_j$. This defines a flag $R'$ by nesting, including at the two ends. Restricting $G_{ij}(t)$ to $U_j^b$ gives the image of $F_i(t+j\eta)\cap Y_j^b$ with kernel $F_i(t+j\eta)\cap R_{j+1}^b$. Thus the contribution to the new degree on this summand is
\[
 \deg_{F_i}Y_j^b-\deg_{F_i}R_{j+1}^b-j\eta b\,\delta' U_j ,
\]
where the last term accounts for the shift of score. On the other hand changing $R$ to $R'$ in \eqref{apb:square} and \eqref{apb:pair} gives
\begin{align*}
 &d(F_i,(R')^b)^2-d(F_i,R^b)^2\\
 &\quad=\sum_j\left((2j+1)\eta^2\,\delta' U_j
   -\frac{2\eta}{b}\big(\deg_{F_i}Y_j^b-\deg_{F_i}R_{j+1}^b\big)\right)\\
 &\quad=\eta^2\,\delta' U-\frac{2\eta}{b}\deg_{G_i}\left(\bigoplus_j U_j\right)^b.
\end{align*}
The left side is at least $-2r\eta^2$ by \eqref{apb:defect} and \eqref{apb:rounded}. We obtain
\[
 \deg_{G_i}U^b\le b(r+1/2)\eta .
\]
Taking $b(r+1/2)\eta,\ b\eta,\ 2\eta^2\le\epsilon$ proves both assertions.
\end{proof}

\subsection{Independent sites}\label{apb:sites}

\sectionopening{In this subsection, we pass to a limit in Proposition~\ref{apb:centered} to obtain centred semistable flags at independent sites.}

We specify the extra structure needed on the system. For $X\subseteq H^I$ and $Y\subseteq H^J$ write
\[
 X\boxtimes Y=X^J\cap Y^I\subseteq H^{I\times J}.
\]
Thus $(v_{ij})\in X\boxtimes Y\iff(v_{ij})_{i\in I}\in X\ (j\in J)\text{ and }(v_{ij})_{j\in J}\in Y\ (i\in I)$. A \emph{site} will be an element of $\R$. An action of the group of all permutations of the sites on our distinguished spaces is required to preserve arities, dimensions, intersections, scalar direct and inverse images and the whole spaces. A \emph{support} of a distinguished space $X$ is a set of sites such that permutations fixing it pointwise fix $X$.

We say $X$ is supported in $S$ if it has a countable support contained in $S$. The action is on distinguished spaces only, not on the vectors of $H$.

\begin{definition}\label{apb:rich}
A \emph{rich tensor system} is a complete ranked system with this action such that every distinguished space has a countable support and the following hold.
\begin{enumerate}[label=(\roman*)]
\item For $X,Y$ with disjoint countable supports one has
\begin{equation}\label{apb:product}
 \delta(X\boxtimes Y)=\delta X\,\delta Y .
\end{equation}
\item For each $h\ge1$ there is a distinguished $Q\subseteq H$ and an isomorphism $Q^h\to H$ with distinguished graph.
\item For countable $R\subset\R$, any permutation $g$ fixing $R$ pointwise, any distinguished $X$ and $\epsilon>0$, there is a linear automorphism $\theta$ of $H$ with distinguished graph supported in $\R\setminus R$ and $d_1(\theta X,g X)<\epsilon$. Here $\theta$ acts on each coordinate.
\end{enumerate}
\end{definition}

No multiplication on $H$ is prescribed. A linear map is \emph{distinguished} if its graph is. By linear equations and projections of graphs, distinguished maps are closed under sums and composition, and their images and inverse images of distinguished spaces are distinguished. Over a distinguished subspace of the source the first projection of the graph preserves dimension by \eqref{apb:exact}, and \eqref{apb:exact} for the second projection gives \eqref{apb:exact} for the map. In particular distinguished isomorphisms preserve dimensions, intersections and distances, also for maps on distinguished subspaces.

\subsubsection{The zero degree condition}

For $G$ a bounded flag on $H^b$ and $U\subseteq H^m$ put
\begin{equation}\label{apb:bias}
 B_G(U)=\deg_{G^m} U^b=\int_{-L}^L\delta(G(t)^m\cap U^b)\,dt-Lb\delta(U)
\end{equation}
where $G^m$ imposes $G$ independently on each of the $m$ copies of $H^b$ and $L$ exceeds the absolute score bound. For $m=0$ set $B_G(0)=0$ as given by the integral. Call $G$ \emph{centered semistable} if $\bar G=0$ and $B_G(U)\le0$ for all $U\subseteq H$.

\begin{lemma}\label{apb:unbiased}
For centered semistable $G$ one has $B_G(U)\le0$ in every arity. The spaces of degree zero in \eqref{apb:bias}, called unbiased for $G$, include the zero and whole spaces and are closed under products, sums, intersections, scalar images and inverse images. A distinguished endomorphism of $H$ that preserves every $G(t)$ componentwise has unbiased graph. Furthermore,
\begin{equation}\label{apb:opp}
 \langle G^{(1)},G^{(2)}\rangle\le0,\qquad D_*(G)^2\ge2\|G\|^2 ,
\end{equation}
where $D_*$ here means exchange of the two complete $b$-element indices.
\end{lemma}

\begin{proof}
The function $B_G$ is continuous by the $d_1$ estimates and is additive under products. It satisfies
\begin{align}
 B_G(U)+B_G(V)&\le B_G(U\cap V)+B_G(U+V),\label{apb:super}\\
 B_G(U)&\le B_G(U\cap\ker f)+B_G(fU)\label{apb:rowexact}
\end{align}
for $U,V$ of the same arity and any scalar matrix $f$ on the first index, allowing a different target size. Indeed for \eqref{apb:super} apply modularity to the two intersections in the integrand, whose sum lies in $G(t)^m\cap(U+V)^b$. For \eqref{apb:rowexact} the image of the intersection lies in $G(t)^{m'}\cap(fU)^b$, where $m'$ is the target size, since $G(t)$ is closed under scalar linear combinations.

Apply exactness, noting that the kernel intersection is exactly the one imposed by $U\cap\ker f$. The subtracted terms obey equalities in both cases. Projecting to one coordinate and removing the corresponding zero coordinate on the kernel now proves the nonpositive bound by induction.

Full spaces have zero degree: $B_G(H^m)=mb\bar G=0$. By \eqref{apb:super}, \eqref{apb:rowexact} and $B_G\le0$, the zero condition is stable under sums, intersections and images. For inverse images take the scalar graph, which is the image of a whole space, intersect it with the desired condition on the target coordinates and project to the source coordinates. For a distinguished endomorphism preserving the cuts, intersecting the graph of its $b$-fold product with $G(t)\times G(t)$ leaves a space isomorphic by first projection to $G(t)$. Its graph has dimension one and therefore degree zero.

Finally, by \eqref{apb:pair} and mean zero,
\[
 b^2\langle G^{(1)},G^{(2)}\rangle
    =\int_{-L}^L B_G(G(v))\,dv\le0 .
\]
Expansion of the squared distance proves \eqref{apb:opp}.
\end{proof}

\subsubsection{A symmetric family and its operators}

Fix $n,b,l,D$ and the sequence of scalar matrices $s_t$ as in Proposition~\ref{apb:centered}. Use the algebra
\[
 \mathcal M=\left(\prod_{m\ge1} M_{m!}(k)\right)\Big/
                 \left(\bigoplus_{m\ge1} M_{m!}(k)\right).
\]
Let $\mathfrak S_{\rm fin}$ be the finite-support permutation group of the sites.

\begin{proposition}\label{apb:independent}
There is a rich tensor system over $k$ with, at each site $s$, a centered semistable flag $G_s$ on $H^b$ supported at $s$, of absolute scores at most $l+1$ and squared norm at least $D/100$, satisfying the one-block lowering bounds of Proposition~\ref{apb:allsize}. There is also at each site a unital $k$-algebra action $u_s$ of $\mathcal M$ on $H$ by distinguished endomorphisms with graphs supported at $s$.

These actions commute at distinct sites, preserve all cuts of all $G_t$, and both families are carried to themselves by relabeling the sites.
\end{proposition}

\begin{proof}
We construct the symmetric family first and then enforce \eqref{apb:product}, which does not follow from invariance under relabeling.

\proofstep{Finite sets of sites}
For every finite nonempty $I\subset\R$, $|I|=m$, use Proposition~\ref{apb:centered} for $m$ flags $F_s$ indexed by $s\in I$ with error $1/m$. Denote their common coefficient space by $H_0$. Replace it by $H_0^\Omega$, where
\[
 \Omega=\operatorname{Sym}(I)\times\{1,\ldots,m!\}^I ,
\]
using the original distinguished subspaces in the resulting powers and dividing dimension by $|\Omega|$. On this coefficient space let $G_s$ in copy $(\pi,j)$ equal $F_{\pi^{-1}s}$, independently over the copies. Its score law and the joint laws for $G_s^{(1)},G_t^{(2)}$ are averages of the respective old laws. The inequalities of \eqref{apb:centernorm} and \eqref{apb:centerpair} persist with the same error.

For the upper bound on the degree of an arbitrary coefficient subspace, order the copies, intersect the subspace with the first $h$ copies and project onto the $h$-th. The successive images have old degrees at most $1/m$ for the corresponding flags, and, exactly as at the end of the proof of Proposition~\ref{apb:centered}, their sum bounds the old degree from above before division by $|\Omega|$.

For $\sigma\in\operatorname{Sym}(I)$ and a matrix sequence $a=(a_m)$ before taking the quotient define
\begin{align*}
 (\theta_\sigma v)(\pi,j)&=v(\sigma^{-1}\pi,j\circ\sigma),\\
 (u_s(a)v)(\pi,j)&=\sum_{h=1}^{m!}(a_m)_{j_s h}\,v(\pi,j[s\leftarrow h]).
\end{align*}
Here $j[s\leftarrow h]$ replaces the $s$-coordinate of $j$ by $h$. After writing out copies these are scalar matrices over $k$, hence distinguished, and direct substitution gives
\begin{equation}\label{apb:covar}
 \theta_\sigma\theta_\tau=\theta_{\sigma\tau},\qquad
 \theta_\sigma G_s=G_{\sigma s},\qquad
 \theta_\sigma u_s(a)\theta_\sigma^{-1}=u_{\sigma s}(a).
\end{equation}
Before the quotient each $u_s$ is a unital algebra action, $u_s,u_t$ commute for $s\ne t$ since they sum over the different coordinates $j_s,j_t$, and they preserve all the cuts since those in a fixed $\pi$ copy are independent of $j$.

\proofstep{Passage to all sites}
Take an ultrafilter on the finite nonempty $I$ containing every tail $\{I:I\supseteq I_0\}$ for finite $I_0$. The sets $|I|\ge m$ give the decreasing sequence of Lemma~\ref{apb:ultra}, so the limit is complete. For each prescribed site and each $\sigma\in\mathfrak S_{\rm fin}$ the corresponding operations are defined on a tail. Values off the tail may be filled in arbitrarily, for example by zero scores and identity operators.

The limiting graphs define operators, since the first projection (for $\theta$ also the second) has full image and zero kernel by the limiting dimensions and strict monotonicity. Composition, addition and application to subspaces use only scalar equations, intersections and projections of graphs, so the operator identities pass to the limit. In particular $u_s$ factors through $\mathcal M$, and \eqref{apb:covar} holds for $\mathfrak S_{\rm fin}$.

Apply Lemma~\ref{apb:flaglim}. Images under a fixed distinguished endomorphism commute with left limits by the distance bound for images, which follows by exactness on restricted graphs as for scalar maps. Using representatives of each coefficient subspace in the degree bound proves that every $G_s$ is centered semistable. The norm, score and lowering bounds persist. For $s\ne t$,
\[
 0\le b^2\langle G_s^{(1)},G_t^{(2)}\rangle
     =\int_{-L}^L B_{G_s}(G_t(v))\,dv\le0
\]
by \eqref{apb:centerpair} and Lemma~\ref{apb:unbiased}, with $L>l+1$. The integrand is nonpositive, left continuous and zero outside $[-L,L]$, so $B_{G_s}(G_t(v))=0$ for \emph{every} $v$, i.e.\ every cut of $G_t$ is unbiased for $G_s$.

\proofstep{Choosing extremal dimensions}
Consider all complete ranked systems with flags and distinguished operators having the properties just obtained, with two changes. Drop the lower bound on the squared norm. Also keep the cuts $G_s(v)$ only at rational thresholds, requiring nesting and the same outside bounds, but allowing a discrepancy between a rational cut and its left limit. Thus $G_s(v)=H^b$ for $v<-(l+1)$ and $G_s(v)=0$ for $v>l+1$.

Impose the lowering conditions at rational thresholds, the weights being integers, and the operator identities on all the raw rational cuts. Use rational grid integrals in the mean, squared norm and $B_G$, for example
\[
 \|G_s\|^2=L^2+\frac{1}{b}\int_{-L}^L 2v\,\delta G_s(v)\,dv
\]
with $L=l+2$. Keep mean zero, nonpositive $B_{G_s}$ in all arities and zero $B_{G_s}$ for all rational cuts of $G_t$ with $t\ne s$. The identities and inequalities of Lemma~\ref{apb:unbiased} for $B_G$ apply directly to the integrals of the raw cuts. All the integrals exist by monotonicity and the grid estimates in Lemma~\ref{apb:flaglim}. For the extra factor $2v$ the additional error on an interval of mesh $\eta$ is bounded by $2\eta$ times the integral of the constant dimension bound.

Call a \emph{term} an expression starting from the zero and full spaces in finite arities, the raw cuts, and the graphs of $u_s(a)$ and $\theta_\sigma$, using binary intersections, scalar direct images and scalar inverse images. Use standard ordered coordinate sets, so the collection of terms is a set. Its marked sites are the sites of the cuts and $u_s$ used and the sites moved by each $\sigma$ used.

Dimensions of terms are unchanged by finite relabeling of sites. Indeed \eqref{apb:covar} and conjugation of $\theta$ by $\theta$ realize the relabeling componentwise on the underlying spaces, and the action preserves dimensions and commutes with scalar operations. The squared norm is common to the sites by the same argument.

Compactness: any coordinatewise ultralimit of the vectors (common squared norm, dimensions of all terms) is realized by such a system. Apply Lemma~\ref{apb:ultra} with the rational cuts kept at their given thresholds. The dimensions of terms pass to the limit because all term operations do. Graphs remain graphs and retain their identities as before.

The uniform grid estimates pass the integral conditions to the limit, including the inequalities for arbitrary subspaces by using representatives. If the ultraproduct used here is incomplete, take a further constant ultrapower over a free ultrafilter on the integers. The same argument applies to this last step. This compactness argument only needs a set of systems at a time.

When choosing representatives of a set of realizable numerical vectors, one may first bound the set-theoretic ranks of the representatives by taking the least possible rank for each vector.

First maximize the common squared norm, so its value is at least $D/100$. Next order the terms lexicographically by
\begin{enumerate}[label=(\arabic*)]
\item total number of scalar direct image operations,
\item total number of symbols in the expression tree, counting each initial space or operator index as one symbol,
\item a fixed well-order within each of these classes.
\end{enumerate}
Maximize the dimension of each term subject to all the preceding equalities. To justify this procedure, the coordinates are bounded, and the compactness property gives a common realization of any family of closed coordinate conditions having the finite intersection property. Choose a system for each finite subfamily and take an ultrafilter containing the tails of this directed set.

At a successor step impose lower bounds tending to the supremum of the next coordinate. At a limit step use the preceding equalities. This also gives a single system attaining all the maxima in the specified order. Fix one.

\proofstep{Restriction and quotient}
Take a term $Y\subseteq H^m$ with finite set of marks $J$ and $m\ge1$. Put $a=\delta Y$. For the moment discard the sites of $J$, using only permutations supported outside $J$. All remaining operators preserve $Y$ componentwise. They preserve its initial cuts and commute with all operators used in it, so preserve their graphs. This property passes to intersections, scalar images and scalar inverse images because a componentwise operator commutes with all scalar matrices.

Also $Y$ is unbiased for each remaining flag. Indeed the initial cuts in $Y$ are unbiased by the cross-site condition. Each graph in $Y$ is unbiased by Lemma~\ref{apb:unbiased}, since its operator preserves the cuts at the remaining site. Now use closure under the term operations.

Form systems on the two coefficient spaces
\[
 H_-=Y,\qquad H_+=H^m/Y ,
\]
omitting a branch when its coefficient dimension is zero. As in the grading argument of Proposition~\ref{apb:centered}, use distinguished subspaces within $Y^h$ in arity $h$ on the first branch, and subspaces with distinguished preimages containing $Y^h$ on the second. Divide dimensions by $a$ and $m-a$, respectively, after subtracting the kernel dimension on the quotient.

Both systems are complete. Each remaining operator restricts or descends with distinguished graph, and the inverse operators of the $\theta$ do so too. In each remaining flag put
\[
 G_-(v)=G(v)^m\cap Y^b,\qquad
 G_+(v)=(G(v)^m+Y^b)/Y^b .
\]
All operator and lowering conditions persist. For subspaces of arity $h$ the new values of \eqref{apb:bias} are
\begin{equation}\label{apb:branches}
 B_{G_-}(U)=\frac{B_G(U)}{a},\qquad
 B_{G_+}(U)=\frac{B_G(\widetilde U)-B_G(Y^h)}{m-a},
\end{equation}
with $U$ on the right of the first formula viewed in the old $mh$ coordinates and $\widetilde U$ the preimage on the second. In the second formula the intersection with the quotient cut is the image of the old intersection with the preimage, which contains the kernel, and its dimension drops by exactly that of the intersection with the kernel. This gives \eqref{apb:branches}, subtracted terms included. Since $Y$ is unbiased, $B_G(Y^h)=0$, so semistability persists, and taking whole spaces for $U$ gives zero means. The new cuts of any other remaining flag are still unbiased, using closure under products and intersections for the first branch, and under products and sums for the preimages in the second.

Choose any bijection $\lambda:\R\to\R\setminus J$. This can be made to fix any prescribed finite set outside $J$, by moving each removed point down a separate infinite chain of new sites. Use it to index both systems again by $\R$, sending a finite permutation to its conjugate on the remaining sites extended by the identity on $J$. Thus they are admissible competitors for the maximizations.

Write $X^\lambda$ for the evaluation in the old system of a term $X$ relabeled by $\lambda$. It has dimension $\delta X$, since the restriction of $\lambda$ to any finite set of marks extends to a finite permutation. For an old space $Z\subseteq H^i$ define
\[
 R(Z)=Z^m\cap Y^i,\qquad P(Z)=(Z^m+Y^i)/Y^i .
\]
By exactness on $Z^m$,
\begin{equation}\label{apb:average}
 \frac{a}{m}\delta_- R(Z)+\frac{m-a}{m}\delta_+P(Z)=\delta Z ,
\end{equation}
where a term of weight zero is omitted (its unnormalized space is zero). Applied to cuts and integrated, \eqref{apb:average} gives $\frac am\|G_-\|^2+\frac{m-a}m\|G_+\|^2=\|G\|^2$, the old maximum, so every branch of positive weight attains it.

\proofstep{Equality for every term}
We prove by induction in the chosen order that in the two new systems the value of each term $X$ has dimension $\delta X$ and is exactly
\begin{equation}\label{apb:prediction}
 X_-=R(X^\lambda),\qquad X_+=P(X^\lambda),
\end{equation}
respectively. At the current step the earlier dimension equalities put each new system in the class over which the current maximum was taken. Thus each actual dimension is at most $\delta X$. This comparison is at the original term $X$, regardless of where the relabeled expression occurs in the order.

For initial terms \eqref{apb:prediction} holds by construction. In the case of a graph, the restriction is the restricted graph because the operator preserves $Y$, and the projection is the graph of the induced quotient operator. Formula~\eqref{apb:average} forces both dimension equalities.

For $X=U\cap V$, restriction commutes with intersection by induction, and $P(X^\lambda)\subseteq X_+$. The same holds for $X=f^{-1}U$, since $f$ maps the source power of $Y$ into the target power. Thus \eqref{apb:average} bounds the weighted mean of the actual dimensions below by $\delta X$. Both upper bounds are attained on the branches of positive weight, and strict monotonicity gives $P(X^\lambda)=X_+$ on the quotient branch when present.

For $X=fU$, the terms $U$ and $U\cap\ker f$ involve fewer direct images than $X$, regardless of length. Subtract their dimensions in each branch by \eqref{apb:exact} to obtain $\delta X$. Projection commutes with $f$, so $X_+=P(X^\lambda)$. Since $X_-\subseteq R(X^\lambda)$, equality of the weighted means in \eqref{apb:average} forces equality on the restriction branch as well. This completes the induction.

In particular when $X,Y$ have disjoint marks, take $\lambda$ fixing those of $X$. For $a>0$, the first branch gives
\[
 \delta X=\frac{\delta(X^m\cap Y^i)}{\delta Y}.
\]
For $a=0$ we have $Y=0$. This proves \eqref{apb:product} for terms with disjoint marks, including the immediate case of zero arity.

\proofstep{Completion and the action of all permutations}
Retain only the $d_1$-closures of the terms in each arity. They are complete and are closed under all required operations by continuity. Replace the rational cuts by their left limits, as in Lemma~\ref{apb:flaglim}. They are limits of terms. The integral conditions and squared norms are unchanged by the grid bounds, preserving semistability, and the lowering bounds and the operator relations pass by continuity.

For the unbiasedness of another flag's cuts, first keep its raw rational cut fixed and then pass to its left limit by continuity of $B_G$.

Any permutation of $\R$ acts by relabeling terms. On the union of the marks of any two terms it agrees with a finite permutation. Consequently the action preserves distances, is well defined on the subspaces given by terms and extends isometrically to their closures. It respects the group law and all the required operations. Each closure element has a countable support, the union of the marks of any sequence of approximating terms. In particular each $G_s$ and every graph of $u_s$ is supported at $s$.

Let $S,T$ be given disjoint countable supports of $X,Y$. Choose approximating terms for $X,Y$. By transpositions fixing $S$, move the first term's marks outside $S$ to new sites avoiding $S\cup T$ and all current marks. Do the same for the second term outside $T$, fixing $T$ and avoiding the new marks as well. These moves preserve both approximation errors and leave disjoint sets of marks. Since for arities $i,m$,
\[
 d_1(X\boxtimes Y,X'\boxtimes Y')
 \le m\,d_1(X,X')+i\,d_1(Y,Y'),
\]
the product formula passes to the limit.

\proofstep{Richness}
Given $R,g,X,\epsilon$ as in Definition~\ref{apb:rich}, choose a term within $\epsilon/2$ of $X$. Extend the action of $g$ on its marks to a finite permutation $\tau$ fixing $R$, by closing each finite noncyclic chain outside $R$. The graph of $\theta_\tau$ is supported on the sites moved by $\tau$, since relabeling conjugates its index. The two isometries $\theta_\tau$ and $g$ agree on the approximant, giving the required inequality.

For each $h\ge1$ use the matrix units in $M_h(k)$ tensored with the identity of size $m!/h$ at coordinates $m\ge h$ of $\mathcal M$. Fill the finitely many smaller coordinates arbitrarily. At any site their images $e_{ij}$ under $u_s$ satisfy $e_{ij}e_{kl}=\mathbf 1_{j=k}e_{il}$ and $\sum_{i=1}^h e_{ii}=1$. The space $Q=e_{11}H$ is distinguished and
\begin{equation}\label{apb:pack}
 Q^h\longrightarrow H,\qquad
 (v_i)\longmapsto\sum_{i=1}^h e_{i1}v_i,\qquad
 w\longmapsto(e_{1i}w)_{i=1}^h
\end{equation}
are inverse distinguished maps by these identities.
\end{proof}

\subsection{One system for many sizes}\label{apb:common}

\sectionopening{In this subsection, we use the independent sites of Section~\ref{apb:sites} to realize the flags for all sufficiently large powers of two in one coefficient system.}

To vary the number of binary coordinates within one coefficient system, we first absorb indices into the system and split finite gradings there.

\begin{lemma}\label{apb:fresh}
In a rich tensor system furnished with the actions $u_s$ of Proposition~\ref{apb:independent}, fix a countable set of sites $S$ and a site $s$ outside $S$. Every distinguished endomorphism whose graph is supported at $s$ preserves every space supported in $S$, acting componentwise. For each $j\ge1$ there are operations
\[
 X\subseteq H^{j\times d}\ \longmapsto\ \mathcal P(X)\subseteq H^d
\]
on spaces supported in $S$, dividing dimensions by $j$, commuting with intersections, repetitions and scalar images and inverse images on the $d$-index. They take $U^j$ to $U$ whenever $U\subseteq H^d$ is supported in $S$. Each $x\in[0,1]$ is the dimension of a distinguished subspace of $H$ supported at $s$.
\end{lemma}

\begin{proof}
For the first assertion let $T$ be such an endomorphism. Projection to the first column maps $X\boxtimes\operatorname{graph}(T)$ injectively into $X$, and $\delta(X\boxtimes\operatorname{graph}(T))=\delta X$ by \eqref{apb:product}, since $\delta\operatorname{graph}(T)=1$. Hence the projection is onto $X$, i.e.\ $T$ preserves $X$ componentwise.

Use the units of \eqref{apb:pack} with $h=j$ at $s$. Then $H=\bigoplus_{i=1}^je_{ii}H$ with all summands isomorphic by off-diagonal units, so $Q=e_{11}H$ has $\delta Q=1/j$. Put
\begin{equation}\label{apb:absorb}
 \mathcal P(X)=
 \left\{\left(\sum_{i=1}^j e_{i1} v_{ih}\right)_{h=1}^d:
                v\in X\cap Q^{j\times d}\right\}.
\end{equation}
Here $Q$ is the image of a distinguished operator with graph supported at $s$, hence has the same support bound. By \eqref{apb:product}, $\delta(X\cap Q^{j\times d})=\delta X/j$, and columnwise packing is a distinguished isomorphism; this gives $\delta\mathcal P(X)=\delta X/j$ and, packing every column alike, the intersection and repetition assertions. For a direct image on the $d$-index note
\[
 X\cap Q^{j\times d}=e_{11}X
\]
by the first assertion and idempotence. Taking this image commutes with the scalar map, as does packing. For inverse images restrict the scalar map to powers of $Q$, where after packing it is the same scalar map on powers of $H$. Finally $\mathcal P(U^j)\subseteq U$ since all $e_{i1}$ preserve $U$, with equality by dimension.

For $x\in[0,1]$ take the range of the image under $u_s$ of the sequence of diagonal projections onto the first $\lfloor x m!\rfloor$ axes. For $x=a/h$ these projections are eventually the sums of the first $a$ diagonal units in \eqref{apb:pack} (blocks of size $m!/h$ taken consecutive), so the dimension is $a/h$. The product of two such projections is the smaller one, so the ranges are nested, and approximation of $x$ by rationals from both sides proves the assertion.
\end{proof}

The rational cuts of countably many bounded flags have a common countable support, which supports every cut by left continuity. Apply \eqref{apb:absorb} to all cuts at any site outside this support. Both arities and intersection dimensions are divided by $j$, preserving \eqref{apb:joint}. Division of $d_1$ by $j$ preserves left continuity.

\begin{lemma}\label{apb:complements}
A metric ultraproduct over a free ultrafilter on the positive integers of rich tensor systems with the single-site actions of Proposition~\ref{apb:independent} is a rich tensor system with these actions. In the ultraproduct every distinguished $X\subseteq H$ admits a distinguished complement.
\end{lemma}

\begin{proof}
Use Lemma~\ref{apb:ultra}. Permutations act componentwise since they preserve distances and operations. Every space has a countable support by taking the union of supports of its representatives. If $X,Y$ have given disjoint countable supports $S,T$, the two unions for their representatives may overlap. Move all elements of the first union outside $S$ to distinct fresh sites outside both unions and $S\cup T$, fixing $S$; a simultaneous product of disjoint transpositions does this. Move the second union outside $T$ in the same manner to further fresh sites avoiding the new first union. The represented spaces are unchanged. Now \eqref{apb:product} applies in each factor, and passes to the limit.

The single-site actions and their graph identities pass to the limit as in Proposition~\ref{apb:independent}, giving packings. Given a permutation $g$ fixing $R$ and a space represented by $X_i$, in component $i$ implement $g$ on $X_i$ to within $1/i$ by a distinguished automorphism with graph supported in $\R\setminus R$. Its limiting graph still has a countable support there.

Both projections are bijective, by exactness and strict increase. Since the action on a subspace is expressed by intersections and projections, the resulting automorphism implements $g$ exactly on $X$. The same works for a countable list at once by applying the approximation to the product of the first $i$ representatives, since $d_1$ adds on products.

We construct approximate complements in a single factor first. For $x=\delta X$ take $C\subseteq H$ of dimension $1-x$ by Lemma~\ref{apb:fresh}. Write
\[
 A=X\cap C,\qquad a=\delta A,\qquad B=X+C,\qquad \delta B=1-a .
\]
Permute a countable support of $B$ off one of $A$. Take a distinguished automorphism $T$ whose inverse acts on $B$ within $\eta>0$ of this permutation, using Definition~\ref{apb:rich} with empty fixed set and then taking the inverse. In arity one \eqref{apb:product} describes intersections, so
\[
 \delta(A\cap T^{-1}B)\le a(1-a)+\eta.
\]
The distinguished subspace
\[
 U=\{(u,v+Tu): u,v\in C\}\subseteq H^2
\]
has dimension $2(1-x)$ by the invertible shear. The first projection on $U\cap X^2$ has kernel of dimension $a$ and image in $A\cap T^{-1}B$. Apply \eqref{apb:absorb} with $j=2,d=1$ at a site fresh for $U,X$. The resulting spaces $\mathcal P(U)=C'$ and $\mathcal P(X^2)=X$ obey
\[
 \delta C'=1-x,\qquad \delta(X\cap C')\le a-a^2/2+\eta/2 .
\]
While $a\ge\epsilon>0$, taking $\eta=a^2/2$ gives $\delta(X\cap C')\le a-a^2/4\le a-\epsilon^2/4$. After finitely many iterations $\delta(X\cap C')<\epsilon$. Apply this construction with $\epsilon=1/i$ to each representative $X_i$. The limiting space $C$ has dimension $1-\delta X$ and zero intersection with $X$. Modularity and strict increase give $H=X\oplus C$.
\end{proof}

In the system of Lemma~\ref{apb:complements}, every finite descending chain $R_j$ from $H$ to zero admits a splitting within the distinguished spaces. Indeed for a distinguished complement $C_j$ of $R_{j+1}$ we have
\[
 R_j=R_{j+1}\oplus(R_j\cap C_j)
\]
by subtracting the $R_{j+1}$-component. Hence the map $(v_j)_j\mapsto\sum_jw_j$, where $w_j\in R_j\cap C_j$ and $v_j-w_j\in R_{j+1}$, is a distinguished surjection $\bigoplus_jR_j\to H$ with kernel $\bigoplus_jR_{j+1}$, and $\bigoplus_j R_j/R_{j+1}$ identifies with $H$. Direct and inverse images show that the quotient family used in Proposition~\ref{apb:centered} and the original family correspond exactly in each power.

Dimensions agree by exactness. In particular a degree inequality valid for every subspace in that quotient is valid for every subspace of the original system after the identification.

Number the binary coordinates starting at zero. Write $D[h]=D_{\{0,\ldots,h-1\}}$ and let $p_i$ exchange positions $j$ and $j+2^i$ for $0\le j<2^i$. It acts on $B_P$ and hence on flags on $H^{B_P}$. Acting simultaneously on both copies of $B_P$ in the definition of $D[h]$, it satisfies $p_i\widehat F=\widehat{p_iF}$.

\begin{lemma}\label{apb:dyadic}
Let $F$ be a bounded flag on $H^{\{0,1\}^q}$, $q=2^a$, with
\[
 D[1](F)\le W,\qquad d(F,p_iF)\le(i+1)W\qquad (0\le i<a).
\]
Set
\[
 S=\sum_{i\ge0}(i+1)2^{-i/2},\qquad M_0=1+2S,\qquad
 M_1=(M_0+2S)/(1-2^{-1/2}).
\]
For $0\le h\le t\le a$ one has
\begin{equation}\label{apb:double}
 \frac{D[2^t](F)}{\sqrt{2^t}}\le
 \frac{D[2^h](F)}{\sqrt{2^h}}+
             2W\sum_{i=h}^{t-1}(i+1)2^{-i/2}.
\end{equation}
In particular $D[2^t](F)\le M_0 W\sqrt{2^t}$, and $D[z](F)\le M_1W\sqrt z$ for every integer $0\le z\le q$.
\end{lemma}

\begin{proof}
Conjugating the first $2^i$ exchange by $p_i$ on both copies of $B_P$ gives the next $2^i$ exchange. Its displacement is therefore at most $D[2^i](F)+2(i+1)W$ by the triangle inequality, and \eqref{apb:subd} gives
\[
 D[2^{i+1}](F)^2\le D[2^i](F)^2+\big(D[2^i](F)+2(i+1)W\big)^2
 \le2\big(D[2^i](F)+2(i+1)W\big)^2 .
\]
Taking square roots, dividing by $\sqrt{2^{i+1}}$ and summing over $h\le i<t$ gives \eqref{apb:double}.

For $2^i<z<2^{i+1}$ use the same conjugation for the remaining $z-2^i$ positions and the ordinary triangle inequality to obtain
\[
 D[z](F)\le D[2^i](F)+D[z-2^i](F)+2(i+1)W .
\]
Remove binary digits from the highest down. Each digit contributes at most $(M_0+2S)W 2^{i/2}$ since $(i+1)2^{-i/2}\le S$. Summing the geometric series downwards gives the second bound, with $z=0$ immediate.
\end{proof}

Sufficient conditions for this lemma are that all four matrix units on the first binary coordinate lower $F$ by at most $W$ and $p_i$ lowers it by at most $(i+1)W$. Indeed exchange on the first pair of binary coordinates is $\sum_{u,v=0}^1 E_{uv}\otimes E_{vu}$, acting by the identity on the remaining positions. On $\widehat F$ each term lowers the cuts by at most $W$: the factor on the second copy preserves the repetitions, and the factor on the first copy lowers $F$ by at most $W$.

A sum with a common lowering bound retains it since the target cut is a subspace. For an involution, applying the same inclusion with the roles of the flags interchanged by that involution gives reciprocal shift bounds. Lemma~\ref{apb:law} therefore bounds the absolute difference of the joint scores by the same shift.

\begin{proposition}\label{apb:onesystem}
Fix an integer $r\ge0$ and prescribe for each $i\ge0$ at most $r$ scalar matrices acting on $\{0,1\}^{2^{i+1}}$. Put
\[
 W=r+8,\qquad c_0=\sqrt{c_1}/10,\qquad c_* = c_0/4
\]
with $c_1$ as in Proposition~\ref{apb:allsize}. There exists one rich tensor system over $k$ with the single-site actions of Proposition~\ref{apb:independent} and, for every sufficiently large $a$, a bounded centered semistable flag $F_a$ on $H^{\{0,1\}^{2^a}}$ such that
\begin{enumerate}[label=(\roman*)]
\item the four matrix units on the first binary coordinate lower $F_a$ by at most $W$,
\item for $0\le i<a$, the permutation $p_i$ and the prescribed matrices at $i$ on the first $2^{i+1}$ positions lower $F_a$ by at most $(i+1)W$,
\item $D_*(F_a)\ge c_*\sqrt{2^a}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a large upper level $b$ use $n=2^b$ binary coordinates, hence $2^{2^b}$ points of $\{0,1\}^n$, in Proposition~\ref{apb:independent}. At stage $i$ of its sequence put the four units on the first binary coordinate, $p_i$ and the prescribed matrices at $i$, extending them by the identity on all other positions and using identities for missing or oversized matrices. The stages have length $r+5$. The largest index $t$ through stage $i$ has
\[
 t+3=(i+1)(r+5)+2\le(i+1)W.
\]
Take one of the flags $Y$ there. Its norm lower bound and \eqref{apb:opp} imply
\[
 D[2^b](Y)\ge c_0\sqrt{2^b}.
\]
Choose $a_0$ independently of $b$ so that $2W\sum_{i\ge a_0}(i+1)2^{-i/2}\le c_0/2$. By \eqref{apb:double},
\begin{equation}\label{apb:segment}
 D[2^a](Y)\ge(c_0/2)\sqrt{2^a}\qquad(a_0\le a\le b).
\end{equation}
Pass to a constant ultrapower over a free ultrafilter on the positive integers to have the splitting in Lemma~\ref{apb:complements}. The old subspaces represented by constant sequences preserve all the calculations, including the left continuity of the old cuts by isometry.

Fix $a$ in this interval. Retain the first $2^a$ positions, giving $m=2^{2^a}$ points of $\{0,1\}^{2^a}$. Absorb the index set $\{0,1\}^{2^b-2^a}$ of the remaining positions, of cardinality $j=2^{2^b-2^a}$, by \eqref{apb:absorb}, using a site fresh for all cuts of $Y$. We have a flag $Z$ in the same system on the retained positions. The bounds (i) and (ii) persist because their matrices act on retained positions. Also
\[
 D_*(Z)=D[2^a](Y).
\]
Indeed the unused positions of the second copy in the latter expression merely repeat both flags. After deleting them, repetition over the remaining second copy and exchange of the retained positions commute with absorption, and normalized joint laws are unchanged.

Every matrix unit on the $m$ points lowers $Z$ by at most
\[
 l_a=2^a W(1+a(a+1)).
\]
Indeed, reach any position from zero by using $p_i$ for its nonzero binary digits in increasing order. Just before the step for digit $i$, the position is less than $2^i$, so $p_i$ adds $2^i$. Conjugate a first-position unit by this word, using both directions at total weight at most $2\sum_{i<a}(i+1)W$. Then multiply one such unit per position to obtain a matrix unit on $\{0,1\}^{2^a}$. Lowering weights add under composition.

We still need a score bound independent of $b$ and semistability for the new coefficients. Project $Z$ to a nearest repeated flag $A^m$ at the whole retained index by Proposition~\ref{apb:project}. By \eqref{apb:projcut}, $Z(t+l_a)\subseteq A^m(t)\subseteq Z(t-l_a)$ for all $t$, and
\[
 e=d(Z,A^m)^2\ge D_*(Z)^2/4 ,
\]
since exchange fixes the repetition of $A^m$. Repeat the rounding and grading in the proof of Proposition~\ref{apb:centered} with this single flag and mesh $\eta=1/(b+2)$. Here the starting competitor is an exact minimizer, so the rounded distance squared is between $e$ and $e+\eta^2$. Identify the graded coefficient space with the original one by the splitting above. We obtain in the same system a flag $V_{a,b}$ satisfying (i), (ii) and
\begin{align*}
 |\mathrm{score}|&\le l_a+1,\qquad \|V_{a,b}\|^2\ge e,\\
 |\deg_{V_{a,b}} H^m|&\le m\eta,\qquad
 \deg_{V_{a,b}} U^m\le 2m\eta\qquad(U\subseteq H).
\end{align*}
For the last inequality the distance change in the competitor argument is at least $-\eta^2$. The estimate holds for every $U$ by the exact correspondence of distinguished spaces under the splitting.

For each $b$ this procedure provides all $V_{a,b}$ with $a_0\le a\le b$ inside \emph{one} rich tensor system, which can depend on $b$. Take the ultraproduct of these systems over a free ultrafilter in $b$, as in Lemma~\ref{apb:complements}. For each fixed $a\ge a_0$ the flags exist on a tail and have a common score bound $l_a+1$, so Lemma~\ref{apb:flaglim} gives $F_a$ satisfying (i) and (ii).

Since $m$ is now fixed, both degree errors tend to zero, and the degree bound for every limiting coefficient subspace is checked using its representatives. Thus $F_a$ is centered semistable and \eqref{apb:segment} gives $\|F_a\|\ge(c_0/4)\sqrt{2^a}$. Now apply \eqref{apb:opp}.
\end{proof}

\subsection{Clipping and auxiliary positions}\label{apb:clip}

\sectionopening{In this subsection, we estimate the tails of the scores in Proposition~\ref{apb:onesystem} and truncate the scores while retaining a positive lower bound for the displacement.}

The bound $l_a+1$ obtained in the construction is too large for a uniform rescaling. We prove a tail estimate using semistability and then clip the scores before absorbing the unused binary coordinates.

\begin{lemma}\label{apb:pairlip}
For any bounded flags of the same arity,
\begin{equation}\label{apb:lip}
 \big|\langle U,J\rangle-\langle V,J\rangle-
        \langle U,O\rangle+\langle V,O\rangle\big|
 \le d(U,V)d(J,O).
\end{equation}
\end{lemma}

\begin{proof}
Twice the expression inside absolute values is
\[
 d(V,J)^2+d(U,O)^2-d(U,J)^2-d(V,O)^2.
\]
The quadrilateral inequality \eqref{apb:quad} in the two relevant orders bounds its absolute value by $d(U,V)^2+d(J,O)^2$. For finite flags subdivide the first pair into $m$ equal successive steps, and the second into $n$. Such a subdivision exists because the interpolant $M$ in \eqref{apb:cn} has $d(M,F)=(1-\lambda)d(F,G)$ and $d(M,G)=\lambda d(F,G)$: the upper bounds are \eqref{apb:cn} with $J=F$ and $J=G$, and equality follows by the triangle inequality. Starting from one endpoint, move $1/m$ of the way towards the other, then $1/(m-1)$ of the remaining distance, and so on.

Sum the estimate for the signed expression over the $mn$ rectangles. The left side telescopes, and using either sign gives the bound
\[
 \frac{n}{m}d(U,V)^2+\frac{m}{n}d(J,O)^2
\]
on twice the absolute value in \eqref{apb:lip}. The infimum over positive rational ratios is $2d(U,V)d(J,O)$, including when one factor is zero. Rounding as in Lemma~\ref{apb:law} gives the result for bounded flags.
\end{proof}

A continuous nondecreasing function $\psi$ transforms the scores of a bounded flag $F$: for each $t$ use the cut corresponding to the closed upper set $\{u:\psi(u)\ge t\}$, with full and empty cuts for the two constant possibilities. One may restrict $u$ to a fixed closed score interval. These cuts are left continuous by nesting and left continuity of $F$, since the upper sets for thresholds increasing to $t$ decrease to the specified set.

Joint laws transform by the same rule, by \eqref{apb:joint}, so $d(\psi(F),\psi(G))\le d(F,G)$ for $1$-Lipschitz $\psi$. Denote by $F^{[A]}$ the flag obtained by clipping to $[-A,A]$. Clipping preserves every nonnegative lowering bound: $F^{[A]}(t)$ is full for $t\le-A$, equals $F(t)$ for $-A<t\le A$ and is zero for $t>A$, so $F^{[A]}(s)\supseteq F(s)$ for $s\le A$, and $fF(t)\subseteq G(t-b)$ with $b\ge0$ gives $fF^{[A]}(t)\subseteq G^{[A]}(t-b)$.

\begin{lemma}\label{apb:tail}
Suppose $F$ is centered semistable on $H^{\{0,1\}^q}$, $q=2^a$, satisfying the first-coordinate unit and $p_i$ lowering bounds of Proposition~\ref{apb:onesystem}. With $C_0=M_0 W$ we have for $A>0$
\begin{equation}\label{apb:tailbound}
 d(F,F^{[A]})^2\le \sqrt{2}\, C_0^3 q^{3/2}/A .
\end{equation}
\end{lemma}

\begin{proof}
Put $\psi(u)=\operatorname{sgn}(u)(|u|-A)_+$, let $Z=\psi(F)$ and let $\beta=\Pr(|u|>A)$ for the score of $F$. For the exchange of the first coordinate on the repetition or a $p_i$ on $F$, the joint scores $u,v$ before transformation have the same distribution and satisfy $|u-v|\le w$ with $w=W$ or $w=(i+1)W$, respectively. Since $\psi$ is $1$-Lipschitz and $\psi(u)=\psi(v)=0$ when $|u|,|v|\le A$,
\[
 \mathbb E\big[(\psi(u)-\psi(v))^2\big]\le2\beta w^2.
\]
Use Lemma~\ref{apb:dyadic} first for $Z$ with parameter $\sqrt{2\beta}W$ and then for $F$ with parameter $W$. By \eqref{apb:opp},
\[
 D_*(Z)\le C_0\sqrt{2\beta q},\qquad
 \|F\|\le D_*(F)\le C_0\sqrt q .
\]

For every flag $J$ on the same coordinates, $\langle J^{(1)},F^{(2)}\rangle\le0$ by integrating $B_F(J(t))$ and using the zero mean of $F$ as in Lemma~\ref{apb:unbiased}. Together with $\psi(u)^2\le u\psi(u)$ this gives
\begin{align*}
 d(F,F^{[A]})^2=\|Z\|^2
 &\le\langle Z^{(2)},F^{(2)}\rangle-\langle Z^{(1)},F^{(2)}\rangle\\
 &\le D_*(Z)\|F\|
\end{align*}
by \eqref{apb:lip} with fourth flag $0$. Substitute the two bounds just obtained and $\beta\le\|F\|^2/A^2$ to conclude.
\end{proof}

For an invertible scalar matrix $g$ on $\{0,1\}^{q+h_g}$, with $q$ active and $h_g$ auxiliary binary coordinates, let $\operatorname{mov}(V,g)=d(V',gV')$, where $V'$ is the repetition of the flag $V$ on $H^{\{0,1\}^q}$ independently over $\{0,1\}^{h_g}$.

\begin{proposition}\label{apb:aux}
Fix $r\ge1$. For every $i\ge0$ prescribe at most $r$ invertible matrices $g$ as above with $q=2^i$ and $0\le h_g\le q$. There exist constants $\gamma,C_1>0$ depending only on $p,r$, one rich tensor system over $k$ and, for all sufficiently large $i$, flags $V_i$ on $H^{\{0,1\}^q}$, $q=2^i$, with scores in $[-1,1]$ satisfying
\begin{equation}\label{apb:auxtest}
 D_*(V_i)\ge\gamma,\qquad
 \operatorname{mov}(V_i,g)\le C_1\frac{\sqrt{h_g}+i+1}{\sqrt q}
\end{equation}
for every prescribed matrix at $i$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{apb:onesystem} with list length $2r$, so now $W=2r+8$. At $i$ use $g$ and $g^{-1}$ in $k$, lifting these separately for integer words. Place the active coordinates in the last half $A$ of the $2q$ positions and the auxiliary coordinates in the first $h_g$ positions of the first half $A'$. Extend by identities on the rest. For large $i$ let $F=F_{i+1}$. Conjugating by $p_i$ on both copies of $B_P$ gives
\[
 D_{A'}(F)\le D_A(F)+2(i+1)W .
\]
By \eqref{apb:subd},
\[
 c_*\sqrt{2q}\le D_*(F)\le\sqrt2\big(D_A(F)+2(i+1)W\big).
\]
Thus $D_A(F)\ge(c_*/2)\sqrt q$ for all sufficiently large $i$.

Choose $B>0$ with $4(M_0 W)^3/B\le c_*^2/64$, and put $J=F^{[B\sqrt q]}$. Using $2q$ for the number of binary coordinates in \eqref{apb:tailbound} gives
\[
 d(F,J)^2\le c_*^2 q/64,\qquad D_A(J)\ge(c_*/4)\sqrt q
\]
by the $2$-Lipschitz estimate. Absorb the index set $\{0,1\}^{A'}$ by \eqref{apb:absorb} to get a flag $Y$ on $A$ with $D_*(Y)=D_A(J)$.

For a given matrix $g$, add $h_g$ new auxiliary positions before this absorption. The displacement of repeated $J$ under $g$ on the new positions and $A$ equals $\operatorname{mov}(Y,g)$ by Lemma~\ref{apb:fresh}. Indeed $g$ now acts solely on indices retained after absorption. Conjugate by swapping the new positions with the first $h_g$ positions in $A'$.

This swap moves repeated $J$ by $D[h_g](J)$, since any remaining unused coordinates of the second copy in that expression amount to repetition. This is at most $D[h_g](F)\le M_1W\sqrt{h_g}$. The conjugated matrix acts on the original prescribed positions and moves repeated $J$ by at most $(i+1)W$, by the two lowering bounds on $g,g^{-1}$ and preservation under clipping. Consequently
\[
 \operatorname{mov}(Y,g)\le 2M_1W\sqrt{h_g}+(i+1)W.
\]
Scale all scores of $Y$ by $1/(B\sqrt q)$ to obtain $V_i$. This proves \eqref{apb:auxtest} with $\gamma=c_*/(4B)$ and $C_1=(2M_1+1)W/B$.
\end{proof}

\subsection{Width and two shears}\label{apb:width}

\sectionopening{In this subsection, we factor an exchange into elementary matrices and use two shears to bound its displacement in terms of the width of the flags of Section~\ref{apb:clip}.}

Let $\alpha$ be a nonempty finite index set, $d_0=|\alpha|$, and $F$ a bounded flag on $H^\alpha$. For a real function $f$ on $\alpha$ define the \emph{width}
\begin{equation}\label{apb:defwidth}
 W_F(f)=-\langle F,O_f\rangle-\langle F,O_{-f}\rangle .
\end{equation}
Here the coordinate flags $O_f$ use threshold $f(a)\ge t$. For $S\subseteq\alpha$ identify $H^S$ with its coordinate space in $H^\alpha$. Put
\begin{align}
 u_X(S)&=\delta X-\delta(X\cap H^S)-\delta(X\cap H^{S^c}),\label{apb:u}\\
 M_F(S)&=\frac1{d_0}\int_{\R} u_{F(t)}(S)\,dt .\label{apb:M}
\end{align}
Since $u_0=u_{H^\alpha}=0$, the integrand has compact support.

\begin{lemma}\label{apb:seminorm}
$M_F$ is nonnegative and submodular, satisfies $M_F(S^c)=M_F(S)$ and vanishes on $\varnothing,\alpha$. The width is a seminorm invariant under addition of constants and satisfies
\begin{align}
 W_F(f)&=\int_{\R}M_F(\{a:f(a)\ge z\})\,dz,\label{apb:layer}\\
 W_F(f)&\le 2\|F\|\left(\frac1{d_0}\sum_{a\in\alpha}f(a)^2\right)^{1/2},\label{apb:widthnorm}\\
 W_F(f\wedge g)+W_F(f\vee g)&\le W_F(f)+W_F(g).\label{apb:wsub}
\end{align}
Here $\wedge,\vee$ are pointwise minimum and maximum. In particular $W_F(1_S)=M_F(S)$.
\end{lemma}

\begin{proof}
The two intersections in \eqref{apb:u} form a direct sum inside $X$, so $u_X\ge0$. The function $S\mapsto\delta(X\cap H^S)$ is supermodular, since
\[
 (X\cap H^S)+(X\cap H^T)\subseteq X\cap H^{S\cup T},\qquad
 (X\cap H^S)\cap(X\cap H^T)=X\cap H^{S\cap T}.
\]
The same holds for $S\mapsto\delta(X\cap H^{S^c})$. Thus
\[
 M_F(S\cap T)+M_F(S\cup T)\le M_F(S)+M_F(T),
\]
and symmetry and vanishing on $\varnothing,\alpha$ are immediate.

Apply \eqref{apb:pair} to both pairings in \eqref{apb:defwidth} on $[-L,L]$ for $L$ sufficiently large. In the second reverse the sign of the integration variable. Away from the finitely many values of $f$, the two coordinate sets are complementary. For $S=\{f\ge z\}$ the combined integrand after multiplying by $d_0$ and distributing the two boundary terms is
\[
 \deg_F H^\alpha-\deg_F H^S-\deg_F H^{S^c}
   =\int_{\R}u_{F(t)}(S)\,dt .
\]
This gives \eqref{apb:layer}. Translation invariance and \eqref{apb:wsub} follow by shifting the threshold and by submodularity at each threshold, respectively. Cauchy--Schwarz on each joint law gives \eqref{apb:widthnorm}.

For convexity we use the greedy description of the Lov\'asz extension, as in \cite[Propositions~3.2 and 3.6]{Bach}; we include ties. For any ordering $a_1,\ldots,a_{d_0}$ with initial segments $S_i$, $S_0=\varnothing$, put
\[
 v_{a_i}=M_F(S_i)-M_F(S_{i-1}).
\]
Then $\sum_a v_a=0$ and $\sum_{a\in S}v_a\le M_F(S)$ for every $S$. Indeed, for $a_i\in S$ submodularity and $S\cap S_{i-1}\subseteq S_{i-1}$ give
\[
 M_F(S\cap S_i)-M_F(S\cap S_{i-1})\ge M_F(S_i)-M_F(S_{i-1})=v_{a_i},
\]
and the sum over $a_i\in S$ telescopes to $M_F(S)$. Integrating over the level sets of $f$ gives $\sum_a v_a f(a)\le W_F(f)$ by the zero sum and \eqref{apb:layer}.

Equality holds for an ordering with $f$ nonincreasing because every level set is then an initial segment. Thus $W_F$ is the maximum of finitely many linear functionals, and so is positively homogeneous and subadditive. It is even by definition, proving the seminorm assertion.
\end{proof}

The next lemma converts a small average in \eqref{apb:u} into approximation by a coordinate decomposition. We work throughout in a complete ranked system. A uniform subset $S\subseteq\alpha$ has $\Pr(S=S_0)=2^{-d_0}$ for every $S_0\subseteq\alpha$.

\begin{lemma}\label{apb:decomp}
For every distinguished $X\subseteq H^\alpha$ there is a distinguished direct sum $Z=\bigoplus_{a\in\alpha} Z_a$ of subspaces of the separate coordinates with
\begin{equation}\label{apb:decomperr}
 d_1(X,Z)\le2\mathbb E_S u_X(S).
\end{equation}
\end{lemma}

\begin{proof}
On $(H^\alpha)^2$ let $\tau_S$ exchange the two copies at each coordinate of $S$. For $x,y\in X$, $\tau_S(x,y)\in X^2$ iff $(y-x)\mathbf 1_S\in X$, where $\mathbf 1_S$ restricts to $S$ and extends by zero. Thus $(x,y)\mapsto(x,y-x)$ identifies $X^2\cap\tau_S X^2$ with
\[
 X\times\big((X\cap H^S)+(X\cap H^{S^c})\big).
\]
Hence $d_1(X^2,\tau_S X^2)=2u_X(S)$.

Minimize $\mathbb E_S d_1(Y,\tau_S X^2)$ over distinguished spaces of doubled arity. By \eqref{apb:d1} and modularity, the negative objective is bounded, continuous and supermodular. The argument with sums of tails in Proposition~\ref{apb:project} gives a greatest minimizer $Y$. Each toggle preserves inclusion and the objective, since symmetric difference preserves the uniform law. Hence it fixes $Y$, so
\[
 d_1(Y,X^2)=\mathbb E_S d_1(Y,\tau_S X^2)
 \le\mathbb E_S d_1(X^2,\tau_S X^2).
\]
For the second projection $p_2$ and $j(x)=(x,0)$ put
\[
 Z=\{x\in H^\alpha: e_a x_a\in p_2Y\ \text{for every }a\},
\]
where $e_a$ inserts in coordinate $a$. The single-coordinate toggles show $j^{-1}Y\subseteq Z$, and addition gives $Z\subseteq p_2Y$. This $Z$ is distinguished and has the required direct sum form.

Write $e(V,W)=\delta V-\delta(V\cap W)$. For a scalar map $f$, $e(fV,fW)\le e(V,W)$ and $e(f^{-1}V,f^{-1}W)\le e(V,W)$. Indeed $f(V\cap W)\subseteq fV\cap fW$, and for the nested pair $V\cap W\subseteq V$ the dimension difference cannot increase by the estimates after \eqref{apb:d1}. The inverse image argument uses equality for intersections. Hence
\[
 e(X,Z)\le e(X,j^{-1}Y)\le e(X^2,Y),\qquad
 e(Z,X)\le e(p_2Y,X)\le e(Y,X^2),
\]
using modularity for monotonicity in the first argument. Adding proves \eqref{apb:decomperr}.
\end{proof}

For $\alpha=\{0,1\}^q$ let
\[
 U=I+E_{01},\quad L=I+E_{10},\qquad
 S_+=U^{\otimes q},\quad S_-=L^{\otimes q}.
\]
These are invertible over $k$ for every prime $p$.

\begin{proposition}\label{apb:shear}
Suppose $F$ has scores in $[-1,1]$ and $d(F,S_\pm F)\le\epsilon$ for both signs. Then
\begin{equation}\label{apb:shearwidth}
 D_*(F)^2\le 48\mathbb E_S M_F(S)+12\epsilon .
\end{equation}
\end{proposition}

\begin{proof}
First factor exchange on a single pair of binary coordinates. Use the auxiliary coordinate first and the flag coordinate second. Put
\[
 D(C,D')=C\otimes E_{00}+D'\otimes E_{11},
 \quad A=D(I+E_{10},I),\quad B=D(I,I-E_{01}),
\]
and $U'=I\otimes U,\ L'=I\otimes L$. Then
\begin{align*}
 P&=AU'A^{-1}(U')^{-1}=I+E_{10}\otimes E_{01},\\
 R&=BL'B^{-1}(L')^{-1}=I-E_{01}\otimes E_{10}.
\end{align*}
Indeed conjugation changes the off-diagonal identity block of $U'$ to $I+E_{10}$ and that of $L'$ to $I-E_{01}$, and multiplying by the inverse subtracts the identity block. Moreover $PRP$ fixes $e_{00},e_{11}$, and $PRP\,e_{10}=-e_{01}$, $PRP\,e_{01}=e_{10}$, so exchange is
\begin{equation}\label{apb:swapfactor}
 D(I,\operatorname{diag}(-1,1))\,PRP .
\end{equation}
The identities hold over the integers, including after reduction modulo two.

Tensor this identity $q$ times and regroup all auxiliary coordinates together. In the expansion of \eqref{apb:swapfactor} combine the first factor with the adjacent $A$. Products and inverses of invertible $D(C,D')$ retain that form. Thus there are six factors that act on the auxiliary coordinates separately at each point of $\alpha$, four factors acting by $S_+$ or its inverse on $\alpha$ and two by $S_-$ or its inverse. This count is independent of $q$ because the tensor power is applied to the product as a whole.

Let $X\subseteq H^\alpha$, $d_0=2^q$, and choose $Z$ from Lemma~\ref{apb:decomp}. Each of the six factors acting separately preserves $Z^{d_0}$, so it moves $X^{d_0}$ by at most $2d_0 d_1(X,Z)$ in $d_1$. Each shear factor moves it by $d_0 d_1(X,S_\pm X)$, also for the inverse by isometry. By the triangle inequality along the product and \eqref{apb:decomperr}, the full exchange $\tau$ satisfies
\begin{align*}
 d_1(X^{d_0},\tau X^{d_0})
 &\le d_0\big(24\mathbb E_S u_X(S)\\
 &\hspace{42pt}{}+4d_1(X,S_+X)+2d_1(X,S_-X)\big).
\end{align*}

For any pair of flags $J,K$ of arity $m$ with joint scores $u,v$ in $[-1,1]$, we have
\[
 \tfrac12 d(J,K)^2\le \mathbb E|u-v|
   =m^{-1}\int_{-1}^1 d_1(J(t),K(t))\,dt\le d(J,K).
\]
The equality integrates the probability that exactly one score is at least $t$, and the bounds use $|u-v|\le2$ and Cauchy--Schwarz. Put $X=F(t)$ in the preceding estimate, integrate and divide by $d_0^2$. On the left we get at least $D_*(F)^2/2$, and on the right at most $24\mathbb E_S M_F(S)+6\epsilon$. 
\end{proof}

\subsection{From a set of positive width to random sign functions}\label{apb:observations}

\sectionopening{In this subsection, we use Gaussian interpolation to pass from the width estimate of Proposition~\ref{apb:shear} to the lower bound for random signs in Theorem~\ref{apb:hard}.}

We will use a comparison by Gaussian interpolation of the kind appearing in the proof of the Sudakov--Fernique inequality for maxima. Compare Chatterjee \cite[proof of Theorem~1.2, pp.~2--3]{Chatterjee}, where one interpolates two finite Gaussian vectors with matching means and uses a smooth approximation to the maximum. We give the comparison for the width functional itself.

\begin{lemma}\label{apb:gc}
Let $X,Y$ be centered real Gaussian vectors indexed by $\alpha$, possibly with singular covariance matrices, and suppose
\[
 \mathbb E[(X_a-X_b)^2]\ge\mathbb E[(Y_a-Y_b)^2]
 \qquad(a,b\in\alpha).
\]
Then $\mathbb E W_F(X)\ge\mathbb E W_F(Y)$.
\end{lemma}

\begin{proof}
Convolve $W_F$ on $\R^\alpha$ with a smooth nonnegative probability density supported in the closed ball of radius $\eta$. For example normalize $\exp(-1/(\eta^2-|x|^2))$ inside that ball and set it to zero outside. By Lemma~\ref{apb:seminorm}, the smoothed function $w$ converges uniformly to $W_F$ as $\eta\downarrow0$, and for fixed $\eta$ its first and second derivatives are bounded: the derivatives of the kernel have integral zero, so one may subtract the value at the center before integrating against them and apply \eqref{apb:widthnorm} to the difference via the seminorm inequality.

The smoothed function retains invariance under addition of a common constant and satisfies \eqref{apb:wsub} by applying the inequality to translates and averaging. Differentiating translation invariance gives $\sum_b H_{ab}=0$ for every $a$, where $H$ is the Hessian. For $a\ne b$ we have $H_{ab}\le0$: apply \eqref{apb:wsub} to $x+h e_a,x+h e_b$ with $h>0$, divide the mixed difference by $h^2$, and let $h\downarrow0$.

We may use independent realizations $X=Ag$, $Y=Bh$ with $g,h$ standard normal vectors with independent entries and $A,B$ possibly rectangular. Write $X_t=\sqrt t X+\sqrt{1-t}Y$ and $\Delta=AA^{\mathsf T}-BB^{\mathsf T}$. For $0<t<1$ differentiation under the expectation is justified on each compact subinterval by the bounded first derivatives and finite first moments.

Integration by parts in a standard normal coordinate gives $\mathbb E[g_i f(g)]=\mathbb E[\partial_i f(g)]$ for bounded smooth $f$ with bounded first derivatives, by differentiating the normal density. Thus
\[
 \mathbb E[X_a\,\partial_a w(X_t)]
   =\sqrt t\sum_b(AA^{\mathsf T})_{ab}\,\mathbb E H_{ab}(X_t)
\]
and likewise for $Y$. Combining the derivatives gives, for any ordering of the indices,
\begin{align*}
 \frac{d}{dt}\mathbb E w(X_t)
 &=\frac12\sum_{a,b}\Delta_{ab}\mathbb E H_{ab}(X_t)\\
 &=-\frac12\sum_{a<b}(\Delta_{aa}+\Delta_{bb}-2\Delta_{ab})\,
                   \mathbb E H_{ab}(X_t)\ge0.
\end{align*}
The second line uses $\sum_b H_{ab}=0$ and the symmetry of $H$, and the parentheses are the prescribed differences of increment variances. The expectation is continuous up to the endpoints by the Lipschitz bound and convergence in first moment. Comparing endpoints and letting $\eta\downarrow0$ proves the lemma.
\end{proof}

Let $\Sigma,\alpha$ be nonempty finite sets and $\pi_a$ a permutation of $\Sigma$ for each $a\in\alpha$. For a flag $F$ on $H^\alpha$ write $F^{\Sigma,\mathrm{bit}}$ for its repetition over $\{0,1\}^{\Sigma}$. Define
\begin{align}
 Q(x,a)&=(x\circ\pi_a,a),\label{apb:question}\\
 f_{\xi,y}(a)&=\frac1{\sqrt{|\Sigma|}}
       \sum_{i\in\Sigma}\sum_{h=1}^n \xi_{ih} y_{\pi_a(i),h},\label{apb:match}
\end{align}
where $\xi,y$ are signs on $\Sigma\times\{1,\ldots,n\}$. Either direction of reindexing by $Q$ has the same displacement, by isometry.

\begin{theorem}[Wide flags]\label{apb:hard}
For every prime $p$ there exist a rich tensor system over $\mathbb F_p$ and $C\ge1$ such that for every positive integer $n$ one can choose $\Sigma,\alpha,(\pi_a),y$ as above and a bounded flag $F$ on $H^\alpha$ with scores in $[-1,1]$ satisfying
\begin{align}
 \|F\|&\le1,\qquad
 d(F^{\Sigma,\mathrm{bit}},Q F^{\Sigma,\mathrm{bit}})\le C/\sqrt n,\label{apb:still}\\
 \mathbb E_\xi W_F(f_{\xi,y})&\ge\sqrt n/C,\label{apb:wide}
\end{align}
where the $\xi_{ih}$ are independent uniform signs. In particular one system and one $C$ serve all $n$.
\end{theorem}

\begin{proof}
\proofstep{Choice of all the prescribed matrices before constructing the system}
First take $n=2^j\ge4$, and put
\[
 m=2^{4n},\qquad N=j+4n,\qquad q=mn=2^N,\qquad
 \Sigma=\{1,\ldots,m\},\qquad\alpha=\{0,1\}^q .
\]
There are $|\alpha|$ permutations of $\Sigma$ with pairwise Hamming distances $>m/2$. Indeed, at most $2^m m^{m/2}$ permutations lie within Hamming distance $m/2$ of any given one, by choosing the exceptional positions and their images. Successively choose a permutation and delete that ball about it. Since $\log(m!)\ge\int_1^m\log x\,dx$, we can choose at least
\[
 \frac{m!}{2^m m^{m/2}}\ge
      \left(\frac{\sqrt m}{2e}\right)^m\ge 2^{nm}
\]
permutations, where $\sqrt m=2^{2n}$ and $2^n\ge 2e$.

For each such $j$, prescribe at level $N$ of Proposition~\ref{apb:aux} the permutation $Q$ of \eqref{apb:question} with $m$ auxiliary binary coordinates and the two shears $S_+,S_-$ with no auxiliary coordinates. The levels $N=j+4\cdot 2^j$ are distinct; all other lists are empty. Apply that proposition once with $r=3$ and work in its system. For all sufficiently large $j$, the flag $F=V_N$ satisfies
\begin{align*}
 D_*(F)&\ge\gamma,\qquad
 d(F,S_\pm F)\le C_1(N+1)/\sqrt{mn}\le\gamma^2/24,\\
 d(F^{\Sigma,\mathrm{bit}},Q F^{\Sigma,\mathrm{bit}})
 &\le C_1(\sqrt m+N+1)/\sqrt{mn}\le2C_1/\sqrt n ,
\end{align*}
since $(N+1)/\sqrt m$ tends to zero. Also $\|F\|\le1$. By \eqref{apb:shearwidth} we can fix a subset $S\subseteq\alpha$ with
\begin{equation}\label{apb:bigcut}
 M_F(S)\ge\gamma^2/96 .
\end{equation}

\proofstep{Separation by real vectors}
Choose $m$ vectors $v_i\in[-1,1]^n$ at mutual Euclidean distances at least $\sqrt n/255$. Use the set of $256$ equally spaced points of $[-1,1]$ including the endpoints. Each Hamming ball of radius $\lfloor n/4\rfloor$ has size at most $2^n256^{n/4}=2^{3n}$. Greedy deletion supplies at least $2^{5n}$ vectors differing pairwise on more than $n/4$ coordinates, each difference of magnitude at least $2/255$.

For independent standard normals $g_{ih}$ define the Gaussian vector
\[
 X_a=(mn)^{-1/2}\sum_{i,h}g_{ih}v_{\pi_a(i),h}.
\]
For $a\ne b$, the separation of permutations and vectors gives
\[
 \mathbb E[(X_a-X_b)^2]
   =\frac1{mn}\sum_i |v_{\pi_a(i)}-v_{\pi_b(i)}|^2
   \ge\frac1{2\cdot255^2}>\frac1{512^2}.
\]
Compare $X$ with $Y=512^{-1}g\,1_S$ for a single standard normal $g$. Lemma~\ref{apb:gc}, the seminorm property and \eqref{apb:bigcut} give
\[
 \mathbb E W_F(X)\ge \mathbb E W_F(Y)\ge
        \lambda,\qquad
 \lambda=\frac{\sqrt{2/\pi}}{512}\frac{\gamma^2}{96}>0 .
\]
Here $\mathbb E|g|=\sqrt{2/\pi}$ by integrating the standard density.

\proofstep{Conversion to two arrays of signs}
Clip the coordinates $g_{ih}$ to $[-B_0,B_0]$ with $B_0=4\sqrt3/\lambda$, obtaining $g'_{ih}$ and the corresponding vector $X'$. The errors $g_{ih}-g'_{ih}$ are independent, centered by symmetry, and have second moments at most
\[
 \mathbb E[g^2\mathbf 1_{|g|>B_0}]\le
     \mathbb E[g^4]/B_0^2=3/B_0^2
\]
by integration by parts against the normal density. Since $|v_{ih}|\le1$, we have $\mathbb E[(X_a-X'_a)^2]\le3/B_0^2$. The seminorm inequality, \eqref{apb:widthnorm} and Cauchy--Schwarz therefore give
\[
 \mathbb E W_F(X')\ge\mathbb E W_F(X)-2\sqrt3/B_0\ge\lambda/2 .
\]

Given the normals, choose conditionally independent signs $\xi_{ih},y_{ih}$ with respective means $g'_{ih}/B_0,v_{ih}$, i.e.\ the conditional probability of signs $s_{ih},t_{ih}$ is
\[
                 \prod_{i,h}\frac{1+s_{ih}g'_{ih}/B_0}{2}
                                \frac{1+t_{ih}v_{ih}}{2}.
\]
Unconditionally the $\xi_{ih}$ are independent uniform signs by independence and symmetry of the normals. The array $y$ is independent of them since its conditional law is fixed and it is conditionally independent of $\xi$. Coordinate by coordinate,
\[
 \mathbb E[n^{-1/2} f_{\xi,y}\mid (g_{ih})]=X'/B_0.
\]
The factor $n^{-1/2}$ is needed because \eqref{apb:match} divides only by $\sqrt m$. Convexity gives
\[
 \mathbb E_{\xi,y} W_F(n^{-1/2} f_{\xi,y})\ge\lambda/(2B_0).
\]
Hence some fixed $y$ satisfies $\mathbb E_\xi W_F(n^{-1/2}f_{\xi,y})\ge\lambda/(2B_0)$, and both estimates hold for every sufficiently large power of two with
\[
 C'= \max(1,2C_1,2B_0/\lambda).
\]

\proofstep{All positive lengths}
Append columns of fixed signs. Conditional on the old random signs the new summands have mean zero, so convexity preserves the lower bound for expected width before division by $\sqrt n$. The flag and permutation are unchanged. Choose a power of two $n_0$ such that the estimates hold for all powers of two at least $n_0$. For $n\ge n_0$ pad from the largest power of two $m\le n$. Since $m\le n<2m$, both estimates hold with $\sqrt2 C'$.

For $1\le n<n_0$, use the flag and permutations at $n_0$. The function in \eqref{apb:match} is the sum of its $n_0$ one-column summands. By subadditivity one of those columns has expected width at least $1/(C'\sqrt{n_0})$. Retain it and pad to $n$ columns. This gives both estimates, for all positive $n$, with $C=C'\max(\sqrt2,n_0)$. The construction through \eqref{apb:auxtest} used Corollary~\ref{sw:finished}, so applies for every prime $p$.
\end{proof}

\begin{corollary}\label{apb:transport}
The same constant, index sets, permutations and words in Theorem~\ref{apb:hard} work after any embedding of ranked systems preserving whole spaces, dimensions, intersections and scalar direct and inverse images. In a rich tensor system the cuts can also be taken with supports disjoint from any prescribed countable set of sites.
\end{corollary}

\begin{proof}
The indicated operations preserve coordinate spaces, repetitions and permutations. The $d_1$-isometry preserves left continuity, and \eqref{apb:joint} gives the same joint laws. For all lengths together the rational cuts have a common countable support. One permutation moves it off the prescribed set and preserves the estimates, since it acts by an isomorphism.
\end{proof}

\section{Entropy and weighted Hall inequalities}\label{apc:both}

\sectionopening{In this section, we use the flags of Theorem~\ref{apb:hard} to approximate entropy differences by squared distances and to prove two weighted forms of Hall's inequality.}

This appendix proves two consequences of Theorem~\ref{apb:hard}: the same flags approximate entropy differences between finite partitions and give inequalities for assigning indices to subspaces with prescribed symmetries. We follow the two constructions of \textit{constantterm} \cite{GLN}. In the second we keep track of the error from approximating permutations of sites, so that Definition~\ref{apb:rich} suffices.

We work in an arbitrary rich tensor system with a fixed $C\ge1$ for which \eqref{apb:still} and \eqref{apb:wide} hold for unbounded positive integers $n$. The flags in these hypotheses are bounded, with absolute score bounds that may vary with $n$. We call such a system \emph{wide} with constant $C$. This formulation allows any further rich tensor system into which the given one embeds as in Corollary~\ref{apb:transport}.

Unless otherwise specified, all spaces in finite powers are distinguished, all maps between them have distinguished graphs and all flags are bounded.

\subsection{Splitting a flag along a map}\label{apc:split}

\sectionopening{In this subsection, we bound the distance from a flag of Theorem~\ref{apb:hard} to a flag that splits over the fibres of a map to a finite set.}

Let $I$ be finite and nonempty. A space $X\subseteq H^I$ \emph{splits} by a map $f:I\to A$ if $e_cX\subseteq X$ for every $c\in A$, where $e_c$ is the coordinate idempotent of $H^I$ that is the identity on the coordinates in $f^{-1}(c)$ and zero on the others; equivalently $X=\bigoplus_c(X\cap e_cH^I)$. A flag splits by $f$ if every cut does. All target sets may be taken finite.

\begin{lemma}\label{apc:sproj}
There is a unique closest flag $P_fY$ splitting by $f$. This projection is nonexpanding, preserves means and any closed interval of scores, commutes with repetition, and satisfies
\begin{equation}\label{apc:pyth}
 d(Y,Z)^2\ge d(Y,P_fY)^2+d(P_fY,Z)^2
        \qquad(Z\text{ split by } f).
\end{equation}
It preserves splitting by any other map $g$, and commutes with isometries carrying the class of split flags onto itself. Write $\phi_f(Y)=d(Y,P_fY)$. Then
\begin{equation}\label{apc:pair}
 \phi_g(P_fY)\le\phi_g(Y),\qquad
 \phi_{(f,g)}(Y)\le\phi_f(Y)+\phi_g(Y).
\end{equation}
If $g$ is a function of $f$, then $\phi_g(Y)\le\phi_f(Y)$.
\end{lemma}

\begin{proof}
Stability under each fibre projection is closed and preserved by sums and intersections. Thus the split spaces form a closed sublattice containing zero and the whole space. The first two steps of Proposition~\ref{apb:project} apply. Nested limits of sums of tails of a maximizing sequence for $\deg_Y U-t\delta U$ stay in this sublattice, and comparison with sums and intersections gives decreasing, left continuous greatest maximizers.

The sublattice is also stable under interpolation of rounded flags and under translation of scores, so the same calculations give existence, \eqref{apc:pyth}, uniqueness, nonexpansion and equality of means. If all scores lie in $[c,d]$, a nested dimension increase $h$ has degree increase in $[ch,dh]$ by \eqref{apb:degree}, so the greatest maximizer is full for $t\le c$ and zero for $t>d$. Equivariance under isometries follows from uniqueness.

If a scalar map $L$ commutes with the fibre projections, images and inverse images of split spaces are split, so the map argument of Proposition~\ref{apb:project} applies verbatim. Suppose $LY(z)\subseteq Y(z)$ for all $z$ and let $U=(P_fY)(t)$. The competitors $U\cap L^{-1}U$ and $U+LU$ have equal dimension loss and increase, and on intersection with $Y(z)$ the loss is at most the increase (map $U\cap Y(z)$ by $L$ modulo $U$). Hence their two objective values sum to at least twice the maximum, and greatest maximality gives $LU\subseteq U$. Taking for $L$ the fibre projections of $g$ proves preservation of splitting.

On a repetition use the lift of $f$ ignoring the extra coordinate. The matrix units on the extra index commute with its fibre projections, so the projection of a repetition is repeated, and comparison with repeated competitors identifies it with the repetition of $P_fY$. In \eqref{apc:pair} the first inequality follows with the $g$-split competitor $P_fP_gY$. For the second, $P_gP_fY$ is split by $f$ and $g$, hence by $(f,g)$ since the fibre projections multiply, and
\[
 \phi_{(f,g)}(Y)\le d(Y,P_fY)+d(P_fY,P_gP_fY)\le\phi_f(Y)+\phi_g(Y).
\]
The last assertion holds since every $f$-split flag is $g$-split.
\end{proof}

Let $A$ be a finite binary vector space and $f:I\to A$. Define $m_f(Y)$ to be the distance from $Y^A$, the repetition indexed by $A$, to its translate under the coordinate permutation $(u,i)\mapsto (u+f(i),i)$. Then
\begin{equation}\label{apc:motion}
 \phi_f(Y)\le m_f(Y)\le 2\phi_f(Y).
\end{equation}
Indeed $Y^A$ splits by $(u,i)\mapsto u$ and its translate by $(u,i)\mapsto u+f(i)$; this pair of maps determines $f(i)$, so \eqref{apc:pair}, coarsening and repetition give the lower bound. The upper bound follows from the triangle inequality, since $(P_fY)^A$ is fixed by the translation. For maps $f_j$ into finite binary vector spaces $A_j$, use $\prod_jA_j$ as repeat index.

The separate translations are commuting involutions, whose displacements are unchanged by the other repeats. Hence \eqref{apb:commute} and \eqref{apc:motion} give
\begin{equation}\label{apc:many}
 \phi_{(f_1,\ldots,f_k)}(Y)^2\le 4\sum_{j=1}^k\phi_{f_j}(Y)^2 .
\end{equation}

For now fix $\Sigma,\alpha,(\pi_a)_{a\in\alpha}$ as in \eqref{apb:question} and a flag $Y$ on $H^\alpha$. Denote this quadruple by $s$. For a positive integer $b$ write $\mathcal A_b=\{1,\ldots,b\}$ and define
\begin{align}
 R_b(x,a)&=x\circ\pi_a,\qquad x\in \mathcal A_b^\Sigma,\label{apc:read}\\
 p_s(b)&=\phi_{R_b}(Y^{\mathcal A_b^\Sigma}).\label{apc:ps}
\end{align}
By reindexing, $\mathcal A_b$ may be replaced by any $b$-element set. The quadruple $s^b$ has index $(x,a)\in\mathcal A_b^\Sigma\times\alpha$, flag $P_{R_b}(Y^{\mathcal A_b^\Sigma})$ and permutation $\pi_a$ at $(x,a)$.

\begin{lemma}\label{apc:reading}
For any finite nonempty $D$, a finite set $A$ with $|A|\le 2^k$ and any $\ell:D\times\Sigma\to A$, put
\[
 f(d,a)=\big(\ell(d,\pi_a(i))\big)_{i\in\Sigma}.
\]
Then
\begin{equation}\label{apc:readcost}
 \phi_f(Y^D)\le4\sqrt k\,p_s(2).
\end{equation}
For $|A|=2$ the sharper bound $\phi_f(Y^D)\le2p_s(2)$ holds. If $Y=F$ as in \eqref{apb:still}, then $p_s(2)\le C/\sqrt n$.
\end{lemma}

\begin{proof}
Let first $A=\mathbb F_2$ (used solely for indexing) and repeat also over all $x\in\mathbb F_2^\Sigma$. The map $(x,a)\mapsto x\circ\pi_a$ has $\phi=p_s(2)$, since the $D$-index just repeats the old flag and is ignored; so does $(x+\ell(d,\cdot))\circ\pi_a$, by the permutation $x\mapsto x+\ell(d,\cdot)$ of repeats at each $d$. This pair determines $f$, so \eqref{apc:pair} and deletion of the $x$-repeat give $\phi_f(Y^D)\le2p_s(2)$. For $k\ge1$ embed $A$ in $\mathbb F_2^k$; then $f$ is equivalent to the $k$-tuple of its coordinate maps, with values in $\mathbb F_2^\Sigma$, and \eqref{apc:many} applies. For $k=0$, $f$ is constant and $\phi_f(Y^D)=0$.

Finally $F^{\Sigma,\mathrm{bit}}$ splits by $x$. Pulling its cuts back under $Q$ gives a competitor split by $x\circ\pi_a$. Its distance is the one bounded in \eqref{apb:still}, by isometry.
\end{proof}

By \eqref{apb:lip} and \eqref{apb:layer},
\begin{align}
 |W_Z(h)-W_Y(h)|&\le2d(Z,Y)\|h\|_{2,I},\quad
 \|h\|_{2,I}^2=|I|^{-1}\sum_{i\in I} h(i)^2,\label{apc:wlip}\\
 W_Z(h)&=0\quad\text{if $Z$ splits by $h$.}\label{apc:wzero}
\end{align}
Here $I$ is the common coordinate set. For \eqref{apc:wlip} apply \eqref{apb:lip} with fourth flag $0$ to each term of \eqref{apb:defwidth}. For \eqref{apc:wzero}, every cut of $Z$ splits by every level set $S=\{h\ge z\}$, so $Z(t)=(Z(t)\cap H^S)\oplus(Z(t)\cap H^{S^c})$, i.e.\ $u_{Z(t)}(S)=0$ in \eqref{apb:u}; now apply \eqref{apb:layer}.

\subsection{A function of large width with bounded coefficients}\label{apc:block}

\sectionopening{In this subsection, we show that the width bound of Theorem~\ref{apb:hard} gives a function of large width with bounded coefficients, even after a small change of the flag.}

We may arrange that $\pi_a$, for uniform $a\in\alpha$, is uniform on $\operatorname{Sym}(\Sigma)$. Replace $\alpha$ by $\operatorname{Sym}(\Sigma)\times\alpha$, repeat $F$ over the new index and use
\[
 \pi'_{(\rho,a)}=\pi_a\circ\rho .
\]
For fixed $a$ this is uniform in $\rho$. In the block of fixed $\rho$, \eqref{apb:question} is followed by the reindexing $x\mapsto x\circ\rho$, independent of $a$ and preserving the repeated flag, so the displacement is unchanged. Joint laws on a direct sum of equally sized blocks are the averages of the blockwise laws. In the width estimate on each block reindex the independent signs by $i\mapsto\rho(i)$; this preserves the expectation with the same word $y$. Thus both estimates hold with the same constant, and all cuts can still be supported off any given countable set of sites.

\begin{lemma}\label{apc:bounded}
Let $F$ satisfy \eqref{apb:still}--\eqref{apb:wide} at length $n$, let $D$ be a finite nonempty set, and let $Z$ on $H^{D\times\alpha}$ satisfy $d(F^D,Z)\le1/(8C)$. For every integer $b\ge1$ with $4b\le n$ and every finite set $A$ with $|A|\ge2^b$ there are a map $p_0:\Sigma\to A$ and functions $f_i:A\to\R$ for $i\in\Sigma$ such that, for $m=|\Sigma|$,
\begin{equation}\label{apc:boundedtest}
 |f_i(u)|\le\frac{8C\sqrt b}{\sqrt m},\qquad
 W_Z\left((d,a)\mapsto\sum_{i\in\Sigma} f_i(p_0(\pi_a(i)))\right)
 \ge\frac{b}{2C\sqrt n}.
\end{equation}
\end{lemma}

\begin{proof}
Partition the $n$ columns into at most $n/b+1$ blocks of size at most $b$. For each $i\in\Sigma$, block $B$ and coordinate $a$, clip
\[
 T=\sum_{h\in B}\xi_{ih}y_{\pi_a(i),h}
\]
to the interval $[-\tau,\tau]$, $\tau=8C\sqrt b$. For fixed $a$ the variables for different pairs $(i,B)$ are independent symmetric sums of uniform signs. If $s=|B|$, expansion gives
\[
 \mathbb E T^2=s,\qquad
 \mathbb E T^4=s+6\binom{s}{2}=3s^2-2s .
\]
The clipped value and its residual are odd in $T$, hence centered, with second moments at most $s$ and $\mathbb E[(|T|-\tau)_+^2]$ respectively; since $4\tau(t-\tau)\le t^2$ for $t\ge\tau$,
\[
 \mathbb E[(|T|-\tau)_+^2]
 \le\frac{\mathbb E T^4}{16\tau^2}
 \le\frac{3s^2}{1024 C^2 b}\le\frac{s}{(16C)^2}.
\]

Write $h'$ and $h''$ for the sums of all clipped values and all residuals, respectively, each divided by $\sqrt m$ and viewed on $I=D\times\alpha$. Independence at each coordinate and then Cauchy--Schwarz give
\[
 \mathbb E\|h'\|_{2,I}\le\sqrt n,\qquad
 \mathbb E\|h''\|_{2,I}\le\sqrt n/(16C).
\]
Here $h'+h''$ is the repeated function of \eqref{apb:match}, so $\mathbb E W_{F^D}(h'+h'')\ge\sqrt n/C$. Discarding $h''$ by the seminorm inequality and \eqref{apb:widthnorm}, and replacing $F^D$ by $Z$ on $h'$ by \eqref{apc:wlip}, we obtain
\[
 \mathbb E W_Z(h')\ge
 \frac{\sqrt n}C-\frac{2\sqrt n}{16C}-\frac{2\sqrt n}{8C}
 =\frac{5\sqrt n}{8C}.
\]

Choose signs attaining at least the mean. Since there are at most $5n/(4b)$ blocks, subadditivity gives a block $B$ of width at least $b/(2C\sqrt n)$. Choose an injection $\iota:\{-1,1\}^B\to A$ and put $p_0(j)=\iota((y_{jh})_{h\in B})$. Set $f_i(\iota(z))=m^{-1/2}\max(-\tau,\min(\tau,\sum_{h\in B}\xi_{ih}z_h))$ for $i\in\Sigma$, and $f_i=0$ off the image. This gives \eqref{apc:boundedtest}.
\end{proof}

In particular, for a given finite nonempty set $E$ we may take $D=E^\Sigma$ and $Z$ the projection of $F^D$ to flags split by $(x,a)\mapsto x\circ\pi_a$. Choose $n$ among the available lengths large enough to have $4b\le n$ and $4C\sqrt{|E|/n}\le1/(8C)$. Then \eqref{apc:readcost} with $k=|E|$ (as $|E|\le 2^{|E|}$) gives $d(F^D,Z)\le4C\sqrt{|E|/n}\le1/(8C)$. The choice of $n$ may follow that of $E$; the bounds in \eqref{apc:boundedtest} do not otherwise depend on $E$.

\subsection{Approximating entropy by distances}\label{apc:entropy}

\sectionopening{In this subsection, we use the splitting estimates of Section~\ref{apc:split} to approximate $H(Q)-H(P)$ by $d(Z_P,Z_Q)^2$ simultaneously for all refinements $P\le Q$.}

For two partitions $P,Q$ of a finite nonempty uniformly weighted set $\Omega$, write $P\le Q$ when $Q$ refines $P$ and $P\vee Q=\{D\cap D':D\in P,\ D'\in Q\}\setminus\{\varnothing\}$ for their common refinement. Use base-two entropy
\[
 H(P)=-\sum_{D\in P}\frac{|D|}{|\Omega|}\log_2\frac{|D|}{|\Omega|}.
\]
Here $H(P)$ is a number and $H$ by itself still denotes the coefficient space.

\begin{theorem}\label{apc:entropyflags}
For every $\epsilon>0$ there are bounded mean-zero flags $Z_P$ on $H$, one for each partition of $\Omega$, such that simultaneously
\begin{align}
 d(Z_P,Z_Q)^2&\ge 2H(P\vee Q)-H(P)-H(Q)-\epsilon ,
                                                    \label{apc:entlower}\\
 d(Z_P,Z_Q)^2&\le H(Q)-H(P)+\epsilon\quad(P\le Q).\label{apc:entupper}
\end{align}
Their supports may be taken disjoint from any given countable set.
\end{theorem}

Retain the notation $s,p_s,s^a$ of \eqref{apc:read}--\eqref{apc:ps}. For all positive integers $a,b$,
\begin{align}
 p_{s^a}(b)&\le p_s(b),\label{apc:less}\\
 p_s(a)^2+p_{s^a}(b)^2&\le p_s(ab)^2,\label{apc:more}\\
 p_s(a)&\le p_s(b)+2p_s(2)\qquad(a\le b).\label{apc:almost}
\end{align}
For \eqref{apc:less}--\eqref{apc:more} take independent words on sets of sizes $a,b$, with corresponding maps $f,g$ on the common repetition $Y'$ of $Y$. By repetition and relabeling
\[
 p_s(a)=\phi_f(Y'),\quad p_s(b)=\phi_g(Y'),\quad
 p_s(ab)=\phi_{(f,g)}(Y'),\quad p_{s^a}(b)=\phi_g(P_f Y').
\]
Now \eqref{apc:less} follows from \eqref{apc:pair}, and \eqref{apc:more} from \eqref{apc:pyth} with the competitor $P_{(f,g)}Y'$, which is split by $f$ and by $g$.

For \eqref{apc:almost} use a uniform word with letters $x\in\{0,\ldots,ab-1\}$. The coarsenings $\lfloor x/b\rfloor$ and $\lfloor x/a\rfloor$ take $a$ and $b$ values with equal fibre sizes, so the corresponding maps have $\phi=p_s(a)$ and $\phi=p_s(b)$ (a uniform word on the coarser set with an ignored repeat). On each fibre of $\lfloor x/a\rfloor$ the coarsening $\lfloor x/b\rfloor$ takes at most two consecutive values, so it is determined by $\lfloor x/a\rfloor$ and the parity of $\lfloor x/b\rfloor$. Apply \eqref{apc:pair} and the binary bound of Lemma~\ref{apc:reading}.

Fix now a length $n$ and a word $y$, keeping them unchanged in passing from $s$ to $s^a$. Put $w_s=\mathbb E_\xi W_Y(f_{\xi,y})$ with the function \eqref{apb:match} formed with the permutations of the current quadruple. Then
\begin{equation}\label{apc:ws}
 w_s\le w_{s^a}+2\sqrt n\,p_s(a),\qquad
 w_s\le 4n\,p_s(2).
\end{equation}
Indeed this function has second moment $n$ at each index, so the first bound follows from \eqref{apc:wlip}, repetition and Cauchy--Schwarz. For the second, split it into its $n$ one-column parts by subadditivity. The part of column $h$ has second moment one at each index and factors through the map $f$ of Lemma~\ref{apc:reading} attached to the binary word $(y_{ih})_i$. By Lemma~\ref{apc:reading} the corresponding split projection is within $2p_s(2)$, and the width vanishes there by \eqref{apc:wzero}; so \eqref{apc:wlip} bounds the width of each part by $4p_s(2)$.

\begin{lemma}\label{apc:log}
For every $0<\eta<1$ there exists $B\ge0$ such that for every $N\ge1$ there are a quadruple $s$ and $c>0$ with
\begin{align}
 (1-\eta)\log_2 m-B&\le c\,p_s(m)^2\le\log_2 m+1
                                     &&(1\le m\le N),\label{apc:logs}\\
 c\,p_{s^a}(b)^2&\ge c\,p_s(b)^2-1
                                     &&(1\le a,b\le N).\label{apc:logstab}
\end{align}
\end{lemma}

\begin{proof}
First we show that for every $N\ge1$ and $\delta_0>0$ we can find $s$ and $t>0$ such that
\begin{align}
 t\,p_s(2)&\ge1/(8C),\qquad
 t\,p_s(m)\le 4C\sqrt k\quad(k\ge0,\ 1\le m\le 2^k),\label{apc:preserve}\\
 t^2p_{s^a}(b)^2&\ge t^2p_s(b)^2-\delta_0
                           \qquad(1\le a,b\le N).\label{apc:stability}
\end{align}
Start at a wide flag of large available length $n$, with $t=\sqrt n$; Lemma~\ref{apc:reading} gives the upper bounds. While \eqref{apc:stability} fails for some $a,b$, replace $s$ by $s^a$. The upper bounds persist by \eqref{apc:less}, and $\sum_{b\le N}t^2p_s(b)^2$, initially at most $16 C^2 N^2$ (take $k=N$), decreases by more than $\delta_0$ at each step. So there are at most $16C^2N^2/\delta_0$ steps, independently of $n$. By \eqref{apc:ws} each step decreases the width by at most $8C\sqrt N$, so for $n$ large $w_s\ge\sqrt n/(2C)$ when the replacements stop, and the second inequality of \eqref{apc:ws} gives the lower bound in \eqref{apc:preserve}.

Let $N\to\infty$ and $\delta_0\to0$. By \eqref{apc:preserve} and diagonalization there is a subsequence along which $t\,p_s(m)\to L(m)$ for every $m\ge1$. By \eqref{apc:more}, \eqref{apc:almost} and \eqref{apc:stability} we have
\[
 L(ab)^2\ge L(a)^2+L(b)^2,\qquad L(a)\le L(b)+2L(2)\quad(a\le b).
\]
Also $L(1)=0$ and $0<r_0=\sup_{m\ge2} L(m)^2/\log_2 m<\infty$ by using $k=\lceil\log_2 m\rceil$ in \eqref{apc:preserve} and the lower bound at two. For fixed $a\ge2$ and $j=\lfloor\log_a m\rfloor$ we have
\[
 L(m)\ge L(a^j)-2L(2)\ge\sqrt j\,L(a)-2L(2).
\]
Dividing by $\sqrt{\log_2 m}$, taking $\liminf_{m\to\infty}$ and then $\sup_a$ gives $L(m)^2/\log_2m\to r_0$.

Consequently there is $B_0\ge0$ such that for every $m\ge1$,
\[
 (1-\eta)\log_2 m-B_0\le L(m)^2/r_0\le\log_2 m .
\]
For the prescribed $N$ now return to a member of the sequence with $\delta_0\le r_0$, range at least $N$, and $|t^2p_s(m)^2-L(m)^2|\le r_0$ for every $m\le N$. Then $c=t^2/r_0$ and $B=B_0+1$ satisfy \eqref{apc:logs}--\eqref{apc:logstab}, with $B$ independent of $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{apc:entropyflags}]
Let $d=|\Omega|$. Choose $0<\eta<1$ with $\eta(1+\log_2 d)\le\epsilon/16$ and choose $B$ as in Lemma~\ref{apc:log} \emph{before} taking a large multiple $M$ of $d$. Give each point $M/d$ distinct copies and let $X$ be the permutations of the $M$ resulting objects, viewed as ordered lists. Each $P$ induces a partition $\widetilde P$ of $X$ according to the sequence of $P$-classes in the list.

Then $P\le Q\Rightarrow\widetilde P\le\widetilde Q$ and $\widetilde{P\vee Q}=\widetilde P\vee\widetilde Q$, both being checked coordinatewise on these sequences. The number $a_P$ of classes and their common cardinality are
\[
 a_P=\frac{M!}{\prod_{D\in P}(M|D|/d)!},\qquad
 |\text{one class}|=\prod_{D\in P}(M|D|/d)! .
\]
Indeed after specifying the class sequence, permute the objects freely within their classes. From the bounds
\[
 \int_1^h\log u\,du\le\log(h!)\le\int_1^h\log u\,du+\log h
 \quad(h\ge1)
\]
we obtain $\log_2 a_P=MH(P)+O_d(\log(M+1))$. Take $M$ large enough that the error is at most $M\epsilon/16$ for all $P$ and $(B+1)/M\le\epsilon/16$. Also $a_P\le d^M$ by counting class sequences.

Apply Lemma~\ref{apc:log} with $N=|X|$. On the common repetition $Y'=Y^{X^\Sigma}$, let $f_P$ be the map giving the permuted $\widetilde P$-indices of the word, and put $Y_P=P_{f_P}Y'$. All the means are equal and
\[
 d(Y',Y_P)=p_s(a_P)
\]
by the equal fibre sizes. If $P\le R$, each $\widetilde P$-class is the union of $b=a_R/a_P$ equally sized $\widetilde R$-classes, so $X$ identifies with a product of the coarse index set, a $b$-element set and an ignored factor, and $f_R$ determines both the coarse and the additional maps. By repetition and coarsening,
\[
 \phi_{f_R}(Y_P)\ge p_{s^{a_P}}(b).
\]

For $R=P\vee Q$, use \eqref{apc:pyth} on $Y_P$ with projection by $f_Q$ and competitor $Y_Q$. The projected flag $P_{f_Q}Y_P$ splits by both $f_P,f_Q$, hence by $f_R$. Thus
\[
 d(Y_P,Y_Q)^2\ge\phi_{f_R}(Y_P)^2+\phi_{f_R}(Y_Q)^2 .
\]
The first term multiplied by $c/M$ is at least
\[
 \frac{(1-\eta)\log_2(a_R/a_P)-B-1}{M}
 \ge H(R)-H(P)-\epsilon/4
\]
by \eqref{apc:logs}--\eqref{apc:logstab} and the choices of $\eta,M$. The other term has the corresponding lower bound with $Q$. For $P\le Q$, using \eqref{apc:pyth} on $Y'$ with competitor $Y_Q$ gives
\begin{align*}
 \frac cM d(Y_P,Y_Q)^2
 &\le\frac cM\big(p_s(a_Q)^2-p_s(a_P)^2\big)\\
 &\le\frac{\log_2 a_Q-(1-\eta)\log_2 a_P+B+1}{M}\\
 &\le H(Q)-H(P)+\epsilon/4 .
\end{align*}

It remains to move the flags to $H$ in arity one. Let $h$ be their common arity and choose a packing $Q_0^h\to H$ as in Definition~\ref{apb:rich}. A permutation of sites applied to its graph moves its countable support off a common countable support of all cuts; the graph, projection and kernel conditions are preserved, so this is a packing, whose domain factor $Q_0$ has $\delta Q_0=1/h$ and is supported on the moved set. Intersect every cut with $Q_0^h$ and apply the packing. By injectivity and \eqref{apb:product}, intersections are preserved and all cut and intersection dimensions are divided by $h$, so normalized joint laws and left continuity are preserved. Subtracting the common mean and multiplying scores by $\sqrt{c/M}$ gives $Z_P$ satisfying \eqref{apc:entlower}--\eqref{apc:entupper}. Finally permute all supports off the prescribed countable set.
\end{proof}

\subsection{Two weighted Hall inequalities}\label{apc:hall}

\sectionopening{In this subsection, we apply the function with bounded coefficients of Lemma~\ref{apc:bounded} to construct two systems of Hall weights of equal total mass on a nearly invariant space.}

Let $J,A,E$ be finite nonempty sets with $r=|J|$. Think of $A$ as indices and $E$ as colours. For every $\ell\in J$ let $\tau_\ell$ be an involution of $E$. Suppose given automorphisms $u_{\ell,a,v}$ of $H$ for $a\in A,v\in E$ with graphs supported in a fixed countable set $S_0$ and satisfying
\begin{equation}\label{apc:letters}
 u_{\ell,a,v}u_{\ell,a,\tau_\ell v}=1 .
\end{equation}
For a finite nonempty set $\beta$ and $\lambda:\beta\to A$ these give involutions on $H^{E\times\beta}$ by
\[
 (U_\ell y)_{v,h}=u_{\ell,\lambda(h),v}\,y_{\tau_\ell v,h}.
\]
Write $[X:Y]=\delta X-\delta(X\cap Y)$ when the ambient arities agree. This is the directed loss $e(X,Y)$ used in the proof of Lemma~\ref{apb:decomp}.

\begin{theorem}\label{apc:hallthm}
Let $b\ge1$ be an integer with $2^b\le|A|$, and put
\[
 L=\frac{200r^2 C^3}{\sqrt b}.
\]
There exist $\beta,\lambda$ as above, a countable set $S$ disjoint from $S_0$, a space $U\subseteq H^{E\times\beta}$ split by the $E$-coordinate, two weights $w^\pm:A\to\R$ and $\epsilon\ge0$ with the following properties.
\begin{align}
 0\le w_a^\pm&\le |E|\,|\lambda^{-1}(a)|,\qquad
 \sum_a w_a^\pm=\delta U,\label{apc:weight}\\
 [U:U_\ell U]&\le\epsilon\quad(\ell\in J),\qquad
 \epsilon<L\sum_a|w_a^+-w_a^-|.\label{apc:smalldiff}
\end{align}
For all spaces $X_{a,v}\subseteq H$ supported in $\R\setminus S$ we have, for each sign,
\begin{equation}\label{apc:hallineq}
 \delta\left(U\cap\prod_{(v,h)\in E\times\beta} X_{\lambda(h),v}\right)
    \le\sum_a w_a^\pm\,\mathbb E_{v\in E}\delta X_{a,v}+\epsilon .
\end{equation}
\end{theorem}

The same $U$ serves both signs in \eqref{apc:hallineq}, and \eqref{apc:smalldiff} compares $\epsilon$ with the \emph{difference} $\sum_a|w_a^+-w_a^-|$, with a coefficient independent of $|E|$. The space $U$ need not be supported in $S$; this allows approximate realizations of the permutations of sites.

\subsubsection{Midpoints}

For use with involutions we extend the midpoint case of \eqref{apb:cn} to bounded flags in a complete ranked system. For $A_1,A_2$ in the same arity there is a unique midpoint $M$ and
\begin{equation}\label{apc:mid}
 d(M,J')^2\le\tfrac12\big(d(A_1,J')^2+d(A_2,J')^2\big)
                         -\tfrac14 d(A_1,A_2)^2
\end{equation}
for every comparison flag $J'$. To see this, round both flags down on nested dyadic grids as in Lemma~\ref{apb:law} and take the finite midpoints. Their cuts at fixed thresholds increase with refinement. Indeed every intersection of two cuts at grid scores used in an earlier sum is available also at the finer grid, where the same old cuts occur at those thresholds.

Including redundant thresholds does not affect the sum because a nonzero cut occurs at a score at least as high. Take the increasing lattice limits at rational thresholds, then their left limits. This gives a bounded flag. The means and pairings against any fixed bounded flag converge by the mesh estimates of Lemma~\ref{apb:flaglim}, now using ordinary convergence of each cut in $d_1$ at the rational grid points before left correction.

The same argument applies to second moments. Thus \eqref{apc:mid} holds and the mean of $M$ is the average of the means of $A_1,A_2$. A common score interval is preserved, since at worst the lower endpoint decreases by the mesh before passage to the limit. Any common condition on the cuts given by a closed sublattice containing zero and the whole space is also preserved.

Taking $J'=A_1,A_2$ in \eqref{apc:mid} and the triangle inequality give $d(M,A_1)=d(M,A_2)=\tfrac12d(A_1,A_2)$; taking $J'$ another midpoint gives uniqueness, hence equivariance under all isometries.

Writing the midpoint as $\operatorname{mid}(A,B)$, we have
\begin{equation}\label{apc:midlip}
 d(\operatorname{mid}(A,B),\operatorname{mid}(C',D))
       \le \tfrac12\big(d(A,C')+d(B,D)\big).
\end{equation}
Indeed two applications of \eqref{apc:mid} bound four times the squared distance by
\begin{align*}
 &d(A,C')^2+d(B,D)^2\\
 &\quad{}+d(A,D)^2+d(B,C')^2-d(A,B)^2-d(C',D)^2 .
\end{align*}
Expansion of the last four terms and \eqref{apb:lip} bound their sum by $2d(A,C')d(B,D)$, proving \eqref{apc:midlip}. For any isometric involution $g$, the step
\[
 Z\mapsto M_g Z=\operatorname{mid}(Z,gZ)
\]
is consequently nonexpanding, with $gM_gZ=M_gZ$ and step length $d(Z,M_gZ)=d(Z,gZ)/2$. By \eqref{apc:mid}, $d(M_gZ,K)^2\le d(Z,K)^2-d(Z,M_gZ)^2$ for every $g$-fixed flag $K$. For every isometry $h$ commuting with $g$, equivariance and nonexpansion give $d(M_gZ,hM_gZ)=d(M_gZ,M_ghZ)\le d(Z,hZ)$.

\subsubsection{Controlling the actions at all positions}

\emph{Proof of Theorem~\ref{apc:hallthm}.}
Choose $n$ and a wide flag $F$ with uniform permutation distribution as in the application of Lemma~\ref{apc:bounded} at the end of \S\ref{apc:block}. Choose its countable support $T$ disjoint from $S_0$. For this proof use $a\in\alpha$ and $u\in A$. Write
\[
 m=|\Sigma|,\qquad P=E^\Sigma\times\alpha,\qquad N=|P|,
 \qquad R(x,a)=x\circ\pi_a,\quad Y_0=F^{E^\Sigma},\quad Y=P_R Y_0.
\]
By uniqueness of projection, $Y$ is supported in $T$ and invariant under simultaneous permutations of the letters of $E$: site permutations fixing $T$ fix $Y_0$, and letter permutations permute the repeats and the fibres of $R$. Choose $p_0:\Sigma\to A$ and $f_i$ as in \eqref{apc:boundedtest}, for $Y$ in the role of the perturbed flag.

Take disjoint copies $S_j$ of $S_0$ outside $S_0\cup T$, one for each $j\in\Sigma$. Write $\sigma_j$ for a permutation interchanging $S_0,S_j$ by a fixed bijection and fixing their complement. Put
\[
 V=T\cup\bigcup_{j\in\Sigma} S_j.
\]
Transport the graphs of the given operators by $\sigma_j$, obtaining $u^{(j)}_{\ell,u,v}$ supported in $S_j$. These still represent invertible maps satisfying \eqref{apc:letters}, since the action preserves scalar operations, intersections and dimensions. A distinguished endomorphism whose graph has support disjoint from that of a space preserves the space componentwise, by the first argument of Lemma~\ref{apb:fresh}, which uses only \eqref{apb:product} and allows any disjoint countable supports; applied to another graph it shows that operators on disjoint supports commute.

For $\ell\in J$ and $j\in\Sigma$ define on word coordinates
\[
 (B_{\ell j} z)_x
  =u^{(j)}_{\ell,p_0(j),x_j}\,z_{x[j\leftarrow\tau_\ell x_j]} .
\]
Here $x[j\leftarrow v]$ replaces $x_j$ by $v$. Each $B_{\ell j}$ is an involution, and $B_{\ell j}B_{\ell'j'}=B_{\ell'j'}B_{\ell j}$ for $j\ne j'$ (disjoint positions, commuting coefficients). Applied identically in every column $a$, they preserve $Y_0$: the substitution in the word coordinate permutes the repeats and the coefficient preserves $F$ by disjointness from $T$.

Let $A_{\ell i}$ act separately in each column $a$ by $B_{\ell,\pi_a(i)}$. These are distinguished involutions of $H^P$, commuting at distinct $i$ since $i\mapsto\pi_a(i)$ is bijective in each column. The substitution in the word applies $\tau_\ell$ at position $i$ of $R$ and fixes the other positions, so $A_{\ell i}$ permutes the fibre blocks of $R$, preserves the class of $R$-split flags and, being isometric, commutes with $P_R$.

Fix $\ell$. Repeat $Y_0$ over binary words $w$ on $\Sigma$, obtaining a flag $L_0$. In block $w$ apply $\prod_j B_{\ell j}^{w_j}$ identically over the columns $a$. This gives an involution $B'$ fixing $L_0$. Act by the permutation $Q$ of \eqref{apb:question} on $w,a$ and leave $x$ alone, using the linear map taking each coordinate to its image coordinate. Then
\[
 d(L_0,Q B' Q^{-1}L_0)
 \le d(L_0,QL_0)+d(B'L_0,B'Q^{-1}L_0)\le 2C/\sqrt n
\]
by \eqref{apb:still} and repetition.

In block $w$ and column $a$ the conjugate uses the entries of $w\circ\pi_a^{-1}$, so in that block it acts by $\prod_i A_{\ell i}^{w_i}$. The squared distance between two block sums with corresponding equal-sized blocks is the average of the squared block distances by \eqref{apb:joint}. Nonexpansion and equivariance of $P_R$ on each block now give
\begin{equation}\label{apc:average}
 \mathbb E_w\,d\left(Y,\prod_i A_{\ell i}^{w_i}Y\right)^2
       \le d_*^2,\qquad d_*=\frac{2C}{\sqrt n}.
\end{equation}

For each fixed $\ell$, start at $Y$ and perform one midpoint step $M_{A_{\ell i}}$ at each position $i$, in order. The result $X_\ell$ is fixed by all these involutions by commutation. Also $d(Y,X_\ell)\le d_*$, since for any comparison flag $K$ we have
\[
 d(M_g Z,K)^2\le\big(d(Z,K)^2+d(Z,gK)^2\big)/2
\]
by \eqref{apc:mid}. Applying this to the successive steps, backwards from $K=Y$, bounds $d(X_\ell,Y)^2$ by the average over all binary choices of the commuting generators in \eqref{apc:average}.

Starting again at $Y$, take the letters $\ell_1,\ldots,\ell_r$ in order. In stage $h$ perform one midpoint step at each position $i$, with step length $l_{hi}$. Inductively the initial distances to $Y$ and $X_{\ell_h}$ are at most $2(h-1)d_*$ and $(2h-1)d_*$, respectively. Each step decreases squared distance to $X_{\ell_h}$ by at least $l_{hi}^2$. Returning via $X_{\ell_h}$ bounds the final distance to $Y$ by $2hd_*$, proving the induction and giving
\[
 \sum_i l_{hi}^2\le (2h-1)^2 d_*^2 .
\]

The final flag $Z$ is supported in $V$, split by $R$, and has the mean and score bounds of $Y$, since the automorphisms used are supported in $V$ and midpoint steps preserve these properties. Put $m_i=\max_{\ell}d(Z,A_{\ell i}Z)$. We have
\begin{equation}\label{apc:control}
 d(Y,Z)\le2r d_*,\qquad
 \sum_i m_i\le 2\sum_{h,i}l_{hi}\le 2r^2\sqrt m\,d_*.
\end{equation}
Each generator has zero displacement just after its step. Later steps at other positions cannot increase it, and each later step at the same position increases it by at most twice the step length by the triangle inequality. Thus $m_i\le2\sum_h l_{hi}$ without commutation at $i$. Sum over $i$ and apply Cauchy--Schwarz in each stage, using $\sum_{h=1}^r(2h-1)=r^2$.

\subsubsection{Two orders on the coordinates}

Order $P$ linearly and put $P_{\le q}=\{q'\in P:q'\le q\}$, $P_{<q}=\{q'\in P:q'<q\}$. Put $Y_q(t)=\operatorname{pr}_q\big(Y(t)\cap H^{P_{\le q}}\big)$, with $\operatorname{pr}_q$ the coordinate projection. This defines a bounded flag on $H$, since the operations are continuous. Write $\omega(q)=\deg_{Y_q}H$, the mean of this flag. By exactness
\[
 \delta Y_q(t)=\delta(Y(t)\cap H^{P_{\le q}})
                       -\delta(Y(t)\cap H^{P_{<q}}).
\]
Consequently $\sum_q\omega(q)=\deg_Y H^P$, and all the $\omega(q)$ lie in the score interval of $Y$.

If $W$ is diagonal, that is, split by all individual coordinates with component flags $W_q$, then
\begin{equation}\label{apc:grade}
 N\langle Y,W\rangle\le\sum_q\langle Y_q,W_q\rangle .
\end{equation}
Indeed the successive coordinate projections map $Y(t)\cap W(v)$ into $Y_q(t)\cap W_q(v)$, so joint upper probabilities can only increase on passing to the direct sum of the graded flags, while the marginals are unchanged by telescoping; integrate as in \eqref{apb:pair}. For $W=O_g$ this yields
\[
 N\langle Y,O_g\rangle\le\sum_q\omega(q)g(q).
\]
Equality holds for decreasing order of $g$ since every upper level set of $g$ is then an initial segment and the dimension identity telescopes on it.

Put $j_i(q)=\pi_a(i)$ for $q=(x,a)$ and
\[
 g(q)=\sum_i f_i(p_0(j_i(q))).
\]
Use decreasing orders for $g$ and $-g$, with corresponding levels $\omega^+,\omega^-$. Put
\[
 \Delta_i=\sum_{u\in A}
 \left|\sum_{q:\,p_0(j_i(q))=u}
                  (\omega^+(q)-\omega^-(q))\right|.
\]

By equality for the two orders,
\[
 N W_Y(g)=\sum_q(\omega^-(q)-\omega^+(q))g(q)
        \le\frac{8C\sqrt b}{\sqrt m}\sum_i\Delta_i
\]
upon collecting the coefficients of $f_i(u)$ and using \eqref{apc:boundedtest}. The lower bound in \eqref{apc:boundedtest} therefore gives
\begin{equation}\label{apc:delta}
 \sum_i\Delta_i\ge \frac{N\sqrt{mb}}{16C^2\sqrt n}.
\end{equation}

\subsubsection{Uniformity over the product spaces}

For \emph{each} order on $P$ we claim that there are $e_i\ge0$ with
\begin{equation}\label{apc:eerr}
 \sum_i e_i\le N\sqrt m\,d(Y,Z)
\end{equation}
such that for every $i$ and all $X_{jv}\subseteq H$ supported in $S_j\cup V^c$ one has
\begin{equation}\label{apc:degree}
 D_i=\prod_{q=(x,a)} X_{j_i(q),\,x_{j_i(q)}},\qquad
 \deg_Z D_i\le \sum_q\omega(q)\mathbb E_v\delta X_{j_i(q),v}+e_i .
\end{equation}
Here $V^c=\R\setminus V$ and the expectation is uniform over $E$. The $e_i$ are chosen before the spaces $X_{jv}$.

To prove the claim choose spaces $X_{ijv}$ separately for each $i$, with $D_i$ built from them. By a permutation fixing $V$, move the sites of their chosen supports outside $V$ to fresh sites, disjoint for different $i$. This changes neither $\deg_Z D_i$, as $Z$ is supported in $V$, nor the dimensions of the spaces.

At any fixed $q=(x,a)$ the $m$ resulting factors at that coordinate have pairwise disjoint supports, all disjoint from $T$, since $i\mapsto j_i(q)$ is a bijection. Put
\[
 s_i(q)=\delta X_{i,j_i(q),x_{j_i(q)}} .
\]

The indicator flag of $D\subseteq H^P$ has cut $H^P$ for $t\le0$, $D$ for $0<t\le1$ and $0$ for $t>1$; its pairing with $Z$ is $\deg_Z D/N$ by \eqref{apb:pair}. Let $W$ be obtained by adding the indicator flags of the $D_i$ successively, each addition taking the midpoint and doubling its scores; all flags involved are finite.

The inequality for the degree of an interpolant in Lemma~\ref{apb:metriclaw}, integrated against $Z$ with equality for total degree, implies
\begin{equation}\label{apc:add}
 \sum_i \deg_Z D_i\le N\langle Z,W\rangle .
\end{equation}
All flags in this construction are diagonal, and their sums and intersections in the cut formula for interpolation are computed separately in each coordinate.

At $q$, the score of $W_q$ has the law of a sum of independent Bernoulli variables with parameters $s_i(q)$. Indeed, by induction using only pairwise flag comparisons, the preceding sum has cuts supported on the union of the preceding supports at $q$, so \eqref{apb:product} in arity one factors its joint upper probabilities with the next indicator, and by Lemma~\ref{apb:metriclaw} doubling their midpoint gives the law of their sum. Since $W_q$ is supported off $T$ and $Y_q$ in $T$, the same independence makes their pairing the product of the means. By \eqref{apc:grade},
\begin{equation}\label{apc:pairing}
 N\langle Y,W\rangle\le \sum_q\omega(q)\sum_i s_i(q).
\end{equation}

Take $q$ uniform and, conditionally on $q$, independent Bernoulli variables $I_i$ with parameters $s_i(q)$; then $\sum_iI_i$ has the law of the score of $W$, and we bound its variance. Put
\[
 \mu_i(j)=\mathbb E_v\delta X_{ijv},\qquad
 b_i(j)=\mu_i(j)-\mathbb E_{j'}\mu_i(j').
\]
For $m\ge2$ and $i\ne h$ the pair $j_i(q),j_h(q)$ is uniform on ordered pairs of distinct elements of $\Sigma$ by uniformity of $\pi_a$. Conditional on the pair, the two indicated letters of the uniform word $x$ are independent. Consequently
\[
 \operatorname{Cov}(I_i,I_h)
   =\frac{\sum_{j\ne k}b_i(j)b_h(k)}{m(m-1)}
   =-\frac{\mathbb E_j b_i(j)b_h(j)}{m-1}.
\]
Summing over ordered unequal pairs gives
\[
 \frac{\sum_i\mathbb E_j b_i(j)^2-\mathbb E_j(\sum_i b_i(j))^2}{m-1}
 \le\frac m{4(m-1)},
\]
since $\mu_i\in[0,1]$ gives $\mathbb E_jb_i(j)^2\le\mathbb E_j(\mu_i(j)-\tfrac12)^2\le\tfrac14$. Also $\sum_i\operatorname{Var}(I_i)\le m/4$. Hence $\operatorname{Var}(\sum_iI_i)\le m$, also for $m=1$ by the Bernoulli bound alone.

Translate the scores of $W$ by their negative mean, obtaining a flag of norm at most $\sqrt m$. The difference of its pairings with $Y,Z$ is unchanged by the translation since their means agree. Thus by \eqref{apb:lip}, \eqref{apc:add} and \eqref{apc:pairing},
\[
 \sum_i\deg_Z D_i\le\sum_{q,i}\omega(q)s_i(q)+N\sqrt m\,d(Y,Z).
\]

Transport only the order on $P$ by $x\mapsto\rho\circ x$, $\rho\in\operatorname{Sym}(E)$; by invariance of $Y$ the levels are carried along. The left side of the last estimate does not involve the order, so averaging over $\rho$ replaces $s_i(q)$ by $\mu_i(j_i(q))$, since $\rho(x_{j_i(q)})$ is uniform. No invariance of $Z$ is used.

Let $e_i$ be the supremum over admissible families $(X_{jv})$ of the excess of $\deg_Z D_i$ over the main term in \eqref{apc:degree}. The zero family and boundedness give $0\le e_i<\infty$. Choose families within total error $\varepsilon$ of these finitely many suprema. Moving their supports to fresh sites preserves both sides of each inequality, so the summed estimate bounds $\sum_i e_i-\varepsilon$. Letting $\varepsilon\downarrow0$ proves \eqref{apc:eerr} and \eqref{apc:degree}.

\subsubsection{One position and finitely many thresholds}

Apply \eqref{apc:eerr}--\eqref{apc:degree} to the two orders producing $\omega^\pm$ and denote the errors by $e_i^\pm$. Set $E_i=e_i^++e_i^-+Nm_i$. By \eqref{apc:control} and \eqref{apc:delta},
\begin{align*}
 \sum_i E_i&\le2N\sqrt m\,d(Y,Z)+N\sum_i m_i
 \le(8r+4r^2)CN\sqrt{m/n}\\
 &\le \frac{192r^2 C^3}{\sqrt b}\sum_i\Delta_i .
\end{align*}
Since $192<200$ and $\sum_i\Delta_i>0$, fix $i$ with
\begin{equation}\label{apc:slack}
 E_i<L\Delta_i .
\end{equation}
For this position write
\[
 j(q)=j_i(q),\qquad a(q)=p_0(j(q)),\qquad
 n_u=|\{q\in P:a(q)=u\}| \quad (u\in A).
\]
Let $B\ge1$ bound the absolute scores of $Y,Z$. Choose an integer $M\ge4$ so large that, with $\kappa=M/(4B)$, we have $\kappa E_i+N<\kappa L\Delta_i$. Then choose $\xi>0$ so small that
\begin{equation}\label{apc:allow}
 \epsilon=\kappa E_i+N+MN\xi<\kappa L\Delta_i .
\end{equation}
These choices are possible by the strict inequality \eqref{apc:slack}.

Form the subspace
\[
 U_*=\bigoplus_{h=0}^{M-1} Z(t_h),\qquad
 t_h=-2B+4Bh/M .
\]
For every $D\subseteq H^P$,
\begin{equation}\label{apc:stack}
 0\le\delta(U_*\cap D^M)-\kappa(\deg_Z D+2B\delta D)\le N .
\end{equation}
The sum uses the left endpoints of the uniform partition of $[-2B,2B]$, and $\delta(Z(t)\cap D)$ is decreasing with variation at most $N$. Write $e$ for the middle quantity with $D=H^P$, and define
\[
 w_u^\pm=\kappa\sum_{q:\,a(q)=u}\big(\omega^\pm(q)+2B\big)
                     +e n_u/N .
\]
Then $0\le w_u^\pm\le(3M/4+1)n_u\le M n_u$, $\sum_u w_u^\pm=\delta U_*$ by \eqref{apc:stack} and equality of the means of $Y,Z$, and $\sum_u|w_u^+-w_u^-|=\kappa\Delta_i$.

For the space $D_i$ of \eqref{apc:degree}, $\delta D_i=\sum_q\mathbb E_v\delta X_{j(q),v}$, since for each fixed column the indicated letter ranges uniformly over $E$. Thus \eqref{apc:degree} and \eqref{apc:stack} give
\begin{equation}\label{apc:stacktest}
 \delta(U_*\cap D_i^M)
 \le\kappa\sum_q\big(\omega^\pm(q)+2B\big)
                  \mathbb E_v\delta X_{j(q),v}+\kappa E_i+N.
\end{equation}

For each $\ell$ write $\widetilde A_\ell$ for the action of $A_{\ell i}$ in every copy of $H^P$. Then
\begin{equation}\label{apc:stackmove}
 [U_*:\widetilde A_\ell U_*]\le\kappa E_i+N .
\end{equation}
In fact apply left endpoint sums separately to $\delta Z(t)$ and $\delta(Z(t)\cap A_{\ell i} Z(t))$, keeping the upper error $N$ only for the first. Their integrated difference is bounded by
\[
 \int_{-2B}^{2B} d_1(Z(t),A_{\ell i}Z(t))\,dt
       \le N d(Z,A_{\ell i}Z)\le N m_i ,
\]
by the integrated cut distance identity in the proof of Proposition~\ref{apb:shear}. The identity applies on any interval containing all scores, using only the first absolute moment there. This proves \eqref{apc:stackmove}.

\subsubsection{Returning to the original operators}

For each $j\in\Sigma$, apply Definition~\ref{apb:rich}(iii) to the permutation $\sigma_j$ with prescribed fixed set $V\setminus S_j$ and to the product of the finitely many original graphs of $u_{\ell,u,v}$. Since $d_1$ adds on products, there is an automorphism $\theta_j$ with graph supported in $S_j\cup V^c$ such that for all $\ell,u,v$,
\[
 d_1\big(\operatorname{graph}(\theta_j u_{\ell,u,v}\theta_j^{-1}),
         \operatorname{graph}(u^{(j)}_{\ell,u,v})\big)<\xi .
\]
Here applying $\theta_j$ to both coordinates of a graph implements conjugation. The two maps agree on a subspace of codimension at most $\xi$, since first projection identifies the intersection of their graphs with the equalizer. Reversing the graph gives the support bound for $\theta_j^{-1}$.

Let $\Theta$ act by $\theta_{j(q)}$ in coordinate $q$ of every copy. Set $U=\Theta^{-1}U_*$ and $S=V$. Reindex by displaying $v=x_{\pi_a(i)}$ first and using
\[
 \beta=\{(h,a,z):0\le h<M,\ a\in\alpha,\
                  z\in E^{\Sigma\setminus\{\pi_a(i)\}}\},
 \qquad \lambda(h,a,z)=p_0(\pi_a(i)).
\]
Then $M n_u=|E|\,|\lambda^{-1}(u)|$. The map $R$ determines $v$ and $\Theta$ acts separately on the coefficients, so $U$ splits by $v$. Since $\Theta$ preserves dimensions, the weights satisfy \eqref{apc:weight}, and their difference norm and \eqref{apc:allow} give the strict inequality in \eqref{apc:smalldiff}.

Replacing $x_{\pi_a(i)}$ by $\tau_\ell x_{\pi_a(i)}$ leaves $j(q)=\pi_a(i)$ unchanged. Hence $\Theta U_\ell\Theta^{-1}$ acts by exactly the same coordinate permutation as $\widetilde A_\ell$, with coefficient maps compared by the graph estimate above. Intersecting the equalizer conditions on the source coordinates shows that the two operators agree on a space of codimension at most $MN\xi$.

Hence their images of $U_*$ contain a common subspace of dimension at least $\delta U_*-MN\xi$. The directed loss satisfies $[X:Z']\le[X:Y']+[Y':Z']$ by applying modularity to $X\cap Y'$ and $Y'\cap Z'$ inside $Y'$. Thus \eqref{apc:stackmove} yields
\[
 [U:U_\ell U]=[U_*:\Theta U_\ell\Theta^{-1}U_*]
        \le\kappa E_i+N+MN\xi=\epsilon .
\]

Finally, given the spaces $X_{u,v}$ in \eqref{apc:hallineq}, apply \eqref{apc:stacktest} with the family indexed by $j,v$ there taken to be $\theta_j X_{p_0(j),v}$. Then $\delta(\theta_jX_{p_0(j),v})=\delta X_{p_0(j),v}$, and these spaces are supported in $S_j\cup V^c$ since the given spaces are supported off $V$. The resulting $D_i^M$ is exactly the image by $\Theta$ of the product in \eqref{apc:hallineq}.

Grouping the terms on the right of \eqref{apc:stacktest} by index and adding the nonnegative weight corrections gives \eqref{apc:hallineq} for both signs. This completes the proof of Theorem~\ref{apc:hallthm}.
\hfill$\square$

\subsection{Compression and complements}\label{apc:compression}

\sectionopening{In this subsection, we construct complements in the given coefficient system and compress the two inequalities of Theorem~\ref{apc:hallthm} to the spaces used in the selection argument.}

In an arbitrary rich tensor system, complements must be found inside that system, since the operators are already prescribed.

Say that a space or an operator is \emph{off} a set of sites if it has a countable support disjoint from the set. Constructions using fresh packings may avoid any countable set of sites: a permutation of sites moves the graph of a packing $Q^h\to H$ off all prescribed sites and gives a packing, as in the last step of Theorem~\ref{apc:entropyflags}.

Conjugating the usual matrix units on $Q^h$ by this packing gives distinguished endomorphisms $E_{ij}$ of $H$ supported on the new set, with
\[
 E_{ij}E_{kl}=\mathbf 1_{j=k}E_{il},\qquad
 \sum_i E_{ii}=1,\qquad\delta(E_{ii}H)=1/h.
\]
Each graph is obtained from the packing graph by scalar operations and projections. By these identities $H=\bigoplus_iE_{ii}H$, with summands isomorphic via the $E_{ij}$. A space with disjoint support is preserved by every unit, and an endomorphism with disjoint support commutes with every unit by \eqref{apb:product} applied to its graph. Thus the operation of Lemma~\ref{apb:fresh} applies in this generality. For $X\subseteq H^{h\times m}$ off the support of the units, let
\begin{equation}\label{apc:compress}
 J_h(X)=
 \left\{\left(\sum_i E_{i1}x_{ij}\right)_{j=1}^m:
      x\in X\cap(E_{11}H)^{h\times m}\right\}.
\end{equation}
As for \eqref{apb:absorb}, with fresh matrix units in place of a single-site algebra, $J_h$ divides dimensions by $h$, preserves intersections, and sends $Y^h$ to $Y$ for $Y$ off the units.

Compression satisfies $[J_h(X):J_h(Y)]=[X:Y]/h$ and intertwines any map acting identically on the $h$ copies of $H^m$ whose matrix entries are supported off the sites of the matrix units. Indeed the restriction before packing is $E_{11}X$ and the entries commute with every $E_{ij}$. For any distinguished linear map $f$ write $\operatorname{rk} f=\delta(\im f)$. We will use the identities
\begin{equation}\label{apc:loss}
 [fX:Y]=[X:f^{-1}Y],\qquad
 [f^{-1}X:f^{-1}Y]=[X\cap\im f:Y],
\end{equation}
immediate by exactness on the two nested subspaces. Here $f$ may have a distinguished graph and need not be a scalar matrix. Common intersection or sum with a space does not increase directed loss, by modularity as in Lemma~\ref{apb:decomp}.

\begin{lemma}\label{apc:complement}
Let $R$ be a countable set of sites and $B\subseteq D\subseteq H^a$ spaces off $R$.
\begin{enumerate}[label=(\roman*)]
\item For $\delta B\le t\le\delta D$ there is a space $B'$ off $R$ with $B\subseteq B'\subseteq D$ and $\delta B'=t$.
\item There is a complement of $B$ in $D$ off $R$.
\end{enumerate}
In particular for an idempotent $e$ of $H$ off $R$, $B\subseteq eH$ off $R$ and $\delta B\le t\le\operatorname{rk}e$, there is an idempotent $q$ off $R$ with
\begin{equation}\label{apc:subid}
 eq=qe=q,\qquad B\subseteq qH,\qquad \operatorname{rk}q=t .
\end{equation}
\end{lemma}

\begin{proof}
For (i), choose a dimension-$1/2$ space $Q$ by a fresh packing of two coordinates, avoiding the supports of $B,D$ and the set $R$. Then
\[
 \delta\big(B+(D\cap Q^a)\big)
     =\delta B+\tfrac12\delta D-\tfrac12\delta B
\]
by \eqref{apb:product} and modularity. Bisect repeatedly, keeping the interval containing $t$. Its endpoints converge to the same space of dimension $t$ by nesting and completeness. A countable union of the supports used is still countable and disjoint from $R$.

We first prove (ii) for $X\subseteq H^a$ with $D=H^a$, $a>0$, ignoring $R$: approximately, and then exactly by a convergence argument. Use (i) to take $C$ with $\delta C=a-\delta X$ and put $h=\delta(X\cap C)$. Let $\pi$ move a common countable support of $X,C$ off itself. For $\zeta>0$ choose a distinguished automorphism $L$ of $H$ such that
\[
 d_1(L(X+C),\pi(X+C))<\zeta
\]
by approximate implementation, using $L$ componentwise. On $a$-by-$a$ arrays let $T$ transpose and apply $L^{-1}$ entrywise. Write $D_X,D_C$ for arrays with columns in $X,C$ respectively. Consider
\[
 A=\{(v,Tv+w): v,w\in D_C\},
\]
regarded as arrays with $2a$ columns. It has dimension $2a\delta C$.

In $A\cap(D_X\oplus D_X)$ projection onto the first array $v$ has kernel of dimension $ah$. Its image consists of arrays $v$ with $(v_{ij})_i\in X\cap C$ for every $j$ and $(v_{ij})_j\in L(X+C)$ for every $i$. Indeed the requirement that $Tv+w$ have columns in $X$ for some $w\in D_C$ means that $Tv$ has columns in $X+C$. Replacing $L(X+C)$ in the second condition by $\pi(X+C)$ changes the dimension by at most $a\zeta$, by the intersection bound for $d_1$.

The new dimension is $h(a-h)$ by \eqref{apb:product}. Compress the $2a$ columns using fresh units, so that $D_X\oplus D_X$ compresses to $X$. For the compression $C'$ of $A$ we get
\[
 \delta C'=\delta C,\qquad
 \delta(C'\cap X)\le\frac{ah+h(a-h)+a\zeta}{2a}
      =h-\frac{h^2}{2a}+\frac{\zeta}2 .
\]
While $h>\xi>0$ choose $\zeta\le\xi^2/(2a)$ to decrease $h$ by at least $\xi^2/(4a)$. Thus for every $X$ we can make the defect
\[
 \mathcal D_X(C)=\delta(X\cap C)+a-\delta(X+C)
\]
arbitrarily small, since $\delta(X\cap C)=a-\delta(X+C)$ by \eqref{apb:mod} when $\delta C=a-\delta X$.

For convergence, allow arbitrary $C$ and put $h=\delta(X\cap C)$, $b=a-\delta(X+C)$. Given $\xi>0$, choose $U$ with $\mathcal D_{X\cap C}(U)\le\xi$, put $C_0=C\cap U$, and choose $V$ with $\mathcal D_{X+C_0}(V)\le\xi$. Put $C_1=C_0+V$. Since $a-\delta U\le h+\xi$, we have $\delta C-\delta C_0\le h+\xi$, and $\delta(X\cap C_0)\le\xi$. Subtracting the two modular identities for $X+C$ and $X+C_0$ gives $a-\delta(X+C_0)\le b+2\xi$, so $\delta V\le b+3\xi$. The increase of the intersection with $X$ upon adding $V$ to $C_0$ is
\[
 \delta(X\cap C_1)-\delta(X\cap C_0)
 =\delta(V\cap(X+C_0))-\delta(V\cap C_0)\le\xi.
\]
Since $a-\delta(X+C_1)\le\xi$, this proves
\[
 \mathcal D_X(C_1)\le3\xi,\qquad d_1(C_1,C)\le\mathcal D_X(C)+4\xi .
\]
Iterate with $\xi=2^{-j}$ for $j\ge1$. The distances are summable and all operations are continuous. The limit has defect zero and is a complement by strict increase of dimension.

If $X=B\subseteq D$, intersect the complement with $D$ to get a relative complement. Move any auxiliary support outside the chosen supports of $B,D$ away from $R$ by a permutation fixing those two supports, giving (ii). The zero arity case is immediate. For \eqref{apc:subid} interpolate first inside $eH$, then project there onto the interpolated space along a relative complement and extend the projection by zero on $\ker e$. Its graph is distinguished and off $R$ by the linear conditions for the decomposition.
\end{proof}

\begin{lemma}[Compression of the Hall inequalities]\label{apc:normal}
With $J,A,E,S_0,\tau_\ell,u_{\ell,a,v}$ as in Theorem~\ref{apc:hallthm} there exist a countable set $S$ disjoint from $S_0$, pairwise orthogonal idempotents $e_a$ supported in $S$ and summing to $1$, spaces $Y_v\subseteq H$, weights $w_a^\pm$ and $\epsilon\ge0$ as follows. Put
\[
 p_a=\operatorname{rk}e_a,\qquad
 V_{\ell v}=\sum_{a\in A} e_a u_{\ell,a,v}.
\]
Then $V_{\ell v}^{-1}=V_{\ell,\tau_\ell v}$, and
\begin{align}
 0\le w_a^\pm&\le p_a,\qquad
 \sum_a w_a^\pm=\mathbb E_v\delta Y_v,\label{apc:nrank}\\
 \epsilon&<L\sum_a|w_a^+-w_a^-|,\qquad
 \mathbb E_v[V_{\ell v}Y_{\tau_\ell v}:Y_v]\le\epsilon
                                 \quad(\ell\in J).\label{apc:nmove}
\end{align}
For arbitrary $X_{av}\subseteq H$ off $S$ and spaces $L_v$ containing $e_a X_{av}$ for all $a$ we have
\begin{equation}\label{apc:nhall}
 \sum_a(p_a-w_a^\pm)\mathbb E_v\delta X_{av}
           \le\mathbb E_v[L_v:Y_v]+\epsilon .
\end{equation}
\end{lemma}

\begin{proof}
Take $U,\beta,\lambda$ and the other objects provided by Theorem~\ref{apc:hallthm}. Write $U=\prod_v U_v$ by splitting and put $h=|\beta|$. Choose matrix units indexed by $\beta$, off $S_0$, the given exceptional set $S$ and a countable support of $U$. Enlarge $S$ by their common support, which remains disjoint from $S_0$. Put
\[
 e_a=\sum_{\lambda(j)=a} E_{jj},\qquad Y_v=J_h(U_v).
\]
In \eqref{apc:compress} let any fixed index of $\beta$ play the role of the index $1$. Divide the old weights and error by $|E|h$ to obtain those in the statement.

The $e_a$ have the asserted relations, including $p_a=|\lambda^{-1}(a)|/h$, and commute with all the $u_{\ell,a,v}$ by disjointness of supports. Thus $V_{\ell v}$ acts by $u_{\ell,a,v}$ on $e_aH$ and has the given inverse by \eqref{apc:letters}. In the compression, a coordinate $j$ acted on by $u_{\ell,\lambda(j),v}$ packs into $E_{jj}H$ with the same operator there, by commutation with the matrix units.

Hence compression takes the component of $U_\ell U$ at $v$ to $V_{\ell v}Y_{\tau_\ell v}$. Since $\delta U_\ell U=\delta U$, the two directed losses between these spaces agree before separating the components. Additivity on products and division by $h$ on compression prove \eqref{apc:nrank}--\eqref{apc:nmove}.

For each $v$ the product of the spaces $X_{\lambda(j),v}$ compresses to $\bigoplus_a e_a X_{av}$. Indeed packing the $j$-th component takes $X_{\lambda(j),v}\cap E_{11}H$ onto $E_{jj} X_{\lambda(j),v}$ since both $E_{j1}$ and $E_{1j}$ preserve $X_{\lambda(j),v}$. The compressed dimension is $\sum_a p_a\delta X_{av}$. Subtracting \eqref{apc:hallineq} divided by $|E|h$ from the average of these dimensions, using preservation of intersections, gives \eqref{apc:nhall} with $\bigoplus_a e_a X_{av}$ in place of $L_v$; enlarging the first argument of the directed loss to $L_v$ proves the assertion.
\end{proof}

\subsection{A simultaneous selection formula}\label{apc:minimax}

\sectionopening{In this subsection, we prove a minimax formula for intersections with subspaces of prescribed dimension and use it to make simultaneous selections for the inequalities of Section~\ref{apc:compression}.}

The weights in \eqref{apc:nhall} apply to every family $(X_{av})$ off $S$. We need one choice of spaces almost attaining independent optima for many target spaces, with real dimensions and approximately implemented permutations.

\begin{proposition}\label{apc:min}
Let $S,R$ be disjoint countable sets of sites. For a space $K\subseteq H^m$ supported in $S\cup R$ and $0\le t\le1$, put
\[
 f_K(A)=\delta(K\cap A)-(1-t)\delta A=t\delta A-[A:K].
\]
Then
\begin{equation}\label{apc:minid}
 B_K:=\sup_{A\subseteq H^m\ \mathrm{off}\ S} f_K(A)
 =\inf_{\substack{G\subseteq H\ \mathrm{off}\ R\\ \delta G=t}}
                  \delta(K\cap G^m)=:g_K .
\end{equation}
For finitely many such $K$ of possibly different arities, and any positive tolerance, the same $G$ can approximate all the infima within that tolerance.
\end{proposition}

\begin{proof}
Trial spaces $G$ exist by Lemma~\ref{apc:complement}(i), and both extrema are finite. For admissible $A,G$, a permutation fixing $S\cup R$ moves the support of $A$ outside $S\cup R$ off that of $G$, preserving $f_K(A)$; the moved $A$ is supported disjointly from $G$, as $A$ is off $S$ and $G$ off $R$. By \eqref{apb:product}, $\delta(A\cap G^m)=t\delta A$, hence
\[
 \delta(K\cap G^m)\ge\delta(K\cap A\cap G^m)\ge\delta(K\cap A)-(1-t)\delta A=f_K(A),
\]
so $B_K\le g_K$. When $t=0$ both are zero.

\proofstep{A bound in smaller ambient spaces}
For $U\subseteq H$ off $S\cup R$ and $Z\subseteq U^m$ off $S$, we have
\begin{equation}\label{apc:localized}
 f_K(Z)\le\delta U\, B_K.
\end{equation}
Take a complement $C_0$ of $U$ off $S\cup R$ by Lemma~\ref{apc:complement}. For any competitor $A$ in the supremum, move the exterior supports as above to ensure disjointness with $C_0$. Put $A'=A\cap C_0^m$. By independence with both $A$ and $K\cap A$,
\[
 f_K(A')=\delta C_0\,f_K(A).
\]
The spaces $A'$ and $Z$ are disjoint and off $S$. Their intersections with $K$ sum directly inside $K\cap(A'+Z)$. Hence
\[
 B_K\ge f_K(A'+Z)\ge\delta C_0\, f_K(A)+f_K(Z).
\]
Take the supremum in $A$ and use $\delta C_0=1-\delta U$.

\proofstep{The recursive construction}
Fix $t>0$, abbreviate $B=B_K$, $g=g_K$, and choose an admissible $G$ with $h=\delta(K\cap G^m)$. Let $n\ge1$ and $\zeta>0$. We construct the following objects for $0\le j\le n$.
\begin{itemize}
\item $W_j\subseteq H^j$ and $\lambda_j:H^j\to H$ off $R$, with $\delta W_j=jt$.
\item $U_j\subseteq H$ off $S\cup R$, with $\delta U_j=t^j$.
\item $D_j=W_j\boxtimes K\subseteq H^{j\times m}$, of dimension $d_j$. Write $O_j$ for its image under $\lambda_j$ applied to every column.
\item $Z_j\subseteq U_j^m$ off $S$, with $z_j=\delta Z_j$ and $a_j=[Z_j:O_j]\le j\zeta$.
\end{itemize}

Start with $U_0=H$, $\lambda_0=0$ and all other spaces zero; no disjointness of supports between $W_j$ and $K$ is required. In the step $j\to j+1$, replace $G$ by its image under a permutation fixing $S\cup R$, off the support of $U_j$ (possible as $U_j$ is off $S\cup R$); this preserves $h$ and admissibility. Write
\[
 V=G^m,\quad U=U_j^m,\quad Z=Z_j,\qquad
 r_j=[Z:K+V],\qquad P=V\cap\big((K\cap U)+Z\big).
\]
Choose a permutation $\pi$ exchanging $S$ with a set of fresh sites disjoint from all the supports in use and from $S\cup R$. It fixes $R$ and the chosen supports of $U_j,Z$. In particular $\pi P$ is off $S$ and $\pi(G\cap U_j)$ is off $S\cup R$. Use Definition~\ref{apb:rich}(iii) to find an automorphism $L'$ of $H$ off $R$ with $d_1(L'P,\pi P)<\zeta$, using $L'$ on each coordinate. Define
\begin{align*}
 W_{j+1}&=\{(w,x):w\in W_j,\ x+\lambda_j w\in G\},\\
 \lambda_{j+1}(w,x)&=L'(x+\lambda_j w),\\
 U_{j+1}&=\pi(G\cap U_j),\qquad Z_{j+1}=\pi P .
\end{align*}
These spaces and maps have the indicated supports and $Z_{j+1}\subseteq U_{j+1}^m$ since $P\subseteq V\cap U$. A triangular change of variables gives the dimension of $W_{j+1}$ and \eqref{apb:product} gives $\delta U_{j+1}=t\delta U_j$.

By the definition with one extra tuple in $K$,
\[
 O_{j+1}=L'\big(V\cap(K+O_j)\big).
\]
Since $P\subseteq V\cap(K+Z)$, we have $[P:V\cap(K+O_j)]\le a_j$, so the approximation and the triangle inequality give $a_{j+1}\le a_j+\zeta$. Forgetting the last tuple of $D_{j+1}$ gives kernel $K\cap V$ and image the part of $D_j$ whose $\lambda_j$-image belongs to $K+V$. Hence
\begin{equation}\label{apc:recd}
 d_{j+1}=d_j+h-[O_j:K+V]\le d_j+h-r_j+a_j ,
\end{equation}
by \eqref{apc:loss} and the triangle inequality for directed losses.

\proofstep{Size of the comparison spaces}
Put $A_0=K\cap U$ and $A_1=V\cap U$. Since $U_j$ has support disjoint from both $K$ and $G$, we have
\[
 (K+V)\cap U=A_0+A_1,\qquad \delta(A_0\cap A_1)=t^j h .
\]
In fact $A_0+A_1\subseteq(K+V)\cap U$, and independence gives $\delta(W\cap U)=t^j\delta W$ for $W=K,V,K+V,K\cap V$; modularity proves equality of dimensions. Because $Z\subseteq U$ and $P=A_1\cap(A_0+Z)$, it follows that
\begin{align}
 z_{j+1}
 &=\delta(A_1\cap A_0)+[Z:A_0]-[Z:A_0+A_1]\notag\\
 &=t^jh+[Z:K]-r_j\ge t z_j+t^j(h-B)-r_j .\label{apc:recz}
\end{align}
Indeed the first line subtracts the increase on adjoining $Z$ to $A_0+A_1$ from that on adjoining it to $A_0$. The last inequality uses \eqref{apc:localized} in $U_j$.

Iterating \eqref{apc:recz}, using $t\le1$ on the nonnegative losses and $Z_n\subseteq U_n^m$, yields
\[
 mt^n\ge n t^{n-1}(h-B)-\sum_{j<n}r_j .
\]
Compress the $n$ tuples using a packing fresh for all spaces and maps used and off $R$. The space $J_n(W_n)$ has dimension $t$ and is off $R$, and
\[
 J_n(D_n)=J_n(W_n)^m\cap K
\]
by preservation of intersections and repetitions. Hence $ng\le d_n$. Summing \eqref{apc:recd} gives
\[
 \sum_{j<n}r_j\le n(h-g)+\tfrac12 n(n-1)\zeta.
\]
Letting $\zeta\downarrow0$ and $h\to g$ at fixed $n$, and dividing by $nt^{n-1}>0$, gives $g-B\le mt/n$; letting $n\to\infty$ proves \eqref{apc:minid}.

\proofstep{Simultaneous choice}
For finitely many $K_i$ take $K=\bigoplus_i K_i$ in successive blocks. Then $B_K=\sum_i B_{K_i}$. The lower bound uses products of competitors. For the upper bound intersect a competitor $A$ with the initial segments of blocks and project each intersection onto its final block, obtaining spaces $A_i$ off $S$. Their dimensions sum to $\delta A$ by exactness.

The corresponding projections of $K\cap A$ lie in $K_i\cap A_i$, so $f_K(A)\le\sum_i f_{K_i}(A_i)$. For every trial $G$ the infimum objective for $K$ is the sum of those for the $K_i$, each at least $g_{K_i}$. Since $g_K=B_K=\sum_iB_{K_i}=\sum_ig_{K_i}$ by \eqref{apc:minid}, any $G$ approaching $g_K$ approaches every $g_{K_i}$ within the same tolerance.
\end{proof}

\begin{proposition}[Selection with real upper bounds]\label{apc:capacities}
Let $S,S_0$ be disjoint countable sets of sites, $I$ a finite set, $z_i$ endomorphisms of $H$ supported in $S$ and $r_i\ge0$ real numbers. For finitely many pairs $(I_j,Y_j)$ with $I_j\subseteq I$ and $Y_j\subseteq H$, and $\eta>0$, there exist
\[
 B_i\subseteq z_i H\ \text{off }S_0,\qquad\delta B_i\le r_i ,
\]
such that for each $j$ there are spaces $X_i\subseteq H$ off $S$ for $i\in I_j$, and $L'\subseteq H$, with
\begin{equation}\label{apc:cap}
 z_i X_i\subseteq L',\qquad
 \sum_{i\in I_j}r_i(1-\delta X_i)+[L':Y_j]
       \le \left[\sum_{i\in I_j}B_i:Y_j\right]+\eta .
\end{equation}
There are no support restrictions on $Y_j$ or $L'$. The $B_i$ are common to all $j$, while $X_i,L'$ can depend on $j$.
\end{proposition}

\begin{proof}
First suppose all upper bounds equal $\rho\in[0,1]$. Put $N=|I|+1$. Take fresh matrix units indexed by $I$ and one extra index $0$, avoiding $S,S_0$ and the supports of all $Y_j$. Adjoin their support to $S$ to form $S'$. Take $R$ to consist of $S_0$ and the parts of the supports of the $Y_j$ outside $S'$. Put
\[
 F:H^I\to E_{00}H,\qquad F(x)=\sum_i z_i E_{0i}x_i,\qquad
 K_j=H^{I_j}\cap F^{-1}(Y_j),
\]
using zero coordinates off $I_j$ and viewing $F$ also as a map into $H$. Its image lies in $E_{00}H$ by commutation. The $K_j$ are supported in $S'\cup R$.

Apply Proposition~\ref{apc:min} with $S',R$ and $t=\rho/N$. In computing $B_{K_j}$ we may intersect competitors with $H^{I_j}$, keeping the intersection term unchanged and weakly improving the penalty. For such $A$,
\[
 f_{K_j}(A)=t\delta A-[FA:Y_j],
\]
by \eqref{apc:loss}. For a trial $G$ the infimum objective is
\[
 \delta(K_j\cap G^I)=t|I_j|-[F(H^{I_j}\cap G^I):Y_j].
\]
Choose $G$ off $R$ of dimension $t$ approximating all infima to within $\eta/(2N)$ and, for each $j$, $A\subseteq H^{I_j}$ off $S'$ within $\eta/(2N)$ of the corresponding supremum. Therefore
\begin{equation}\label{apc:captrial}
 t(|I_j|-\delta A)+[FA:Y_j]
 \le [F(H^{I_j}\cap G^I):Y_j]+\eta/N .
\end{equation}

For $W\subseteq E_{00}H$ define $P(W)=\bigoplus_k E_{k0}W$, where $k$ ranges over all $N$ indices. Then
\[
 [P(W):Y_j]=N[W:Y_j].
\]
Indeed the units preserve $Y_j$, so $P(W)\cap Y_j=P(W\cap Y_j)$ by applying $E_{0k}$ to each component, and the $N$ summands are isomorphic to $W$. Put
\[
 B_i=\sum_k z_i E_{ki}G,\qquad X_i=\operatorname{pr}_i A,\qquad L'=P(FA).
\]
The common $B_i$ are off $S_0$ with dimension at most $Nt=\rho$ and the $X_i$ are off $S$. For $x\in A$ the vector $(E_{ik}x_{i'})_{i'}$ lies in $A$ by the support condition, and $F$ maps it to $z_iE_{0k}x_i$; applying $E_{k0}$ and summing over $k$ gives $z_i x_i\in L'$.

Finally
\[
 P(F(H^{I_j}\cap G^I))\subseteq\sum_{i\in I_j} B_i,\qquad
 \delta A\le\sum_{i\in I_j}\delta X_i .
\]
The first inclusion follows by applying $E_{k0}$ to the defining sum for $F$ and commuting it past the $z_i$. Multiplying \eqref{apc:captrial} by $N$ now proves \eqref{apc:cap}.

For arbitrary upper bounds choose $0<\rho\le1$ with $(1+|I|)\rho\le\eta$. Replace $i$ by $\lfloor r_i/\rho\rfloor$ copies with the same operator and upper bound $\rho$, including all these copies in each $I_j$ containing $i$. Apply the result just proved with tolerance $\rho$, and form $B_i$ and $X_i$ by summing their respective spaces over the copies, using zero for an empty sum.

The dimension bound on $B_i$ follows by subadditivity, and $z_i X_i\subseteq L'$ by linearity. The penalty $r_i(1-\delta X_i)$ is at most the sum of the copied penalties plus $\rho$, since $X_i$ contains each copied subspace. The total error is at most $(1+|I|)\rho$, proving the claim.
\end{proof}

\subsection{Disjoint indices and almost intertwining maps}\label{apc:maps}

\sectionopening{In this subsection, we use the selection formula of Proposition~\ref{apc:min} to construct almost intertwining maps between two sums of operators indexed by disjoint subsets of $A$.}

\begin{theorem}\label{apc:mapsresult}
Take the data $J,A,E,S_0,\tau_\ell,u_{\ell,a,v}$ of \eqref{apc:letters} and an integer $b\ge1$ with $2^b\le |A|$. Set
\[
 \eta_0=\frac{1600 r^2 C^3}{\sqrt b},\qquad r=|J| .
\]
There are two systems $q_a^+,q_a^-$ of idempotents of $H$ off $S_0$, pairwise orthogonal within each system, and a number $\sigma>0$ such that
\begin{equation}\label{apc:disj}
 Q^\pm=\sum_a q_a^\pm,\qquad
 \sum_a\operatorname{rk}q_a^\pm=\sigma,\qquad
 \text{for every $a$, either $q_a^+=0$ or $q_a^-=0$.}
\end{equation}
Put $U_{\ell v}^\pm=\sum_a u_{\ell,a,v}q_a^\pm$. There are endomorphisms $\varphi_v$ of $H$ satisfying
\begin{align}
 Q^-\varphi_v Q^+&=\varphi_v,\qquad
 2\big(\sigma-\mathbb E_v\operatorname{rk}\varphi_v\big)\le\eta_0\sigma ,
                                                     \label{apc:large}\\
 \mathbb E_v\operatorname{rk}
     \big(\varphi_v U_{\ell v}^+-U_{\ell v}^-\varphi_{\tau_\ell v}\big)
 &\le\eta_0\sigma\qquad (\ell\in J).\label{apc:comm}
\end{align}
\end{theorem}

By \eqref{apc:disj}, $(\operatorname{rk}q_a^\pm/\sigma)_{a\in A}$ are two probability distributions on $A$ with disjoint supports, the same for all $\ell\in J$ and all colours. Both estimates are relative to $\sigma$, of which only positivity is needed.

\begin{proof}
Use Lemma~\ref{apc:normal}, with $L=\eta_0/8$, and write
\[
 m_a=\max(w_a^+,w_a^-),\qquad
 \sigma=\sum_a(m_a-w_a^\pm)=\tfrac12\sum_a |w_a^+-w_a^-|.
\]
The two sums agree by \eqref{apc:nrank}, and \eqref{apc:nmove} gives $0\le\epsilon<2L\sigma$, so $\sigma>0$.

Use three copies of $e_a$ in Proposition~\ref{apc:capacities}, with upper bounds
\[
 p_a-m_a,\qquad m_a-w_a^+,\qquad m_a-w_a^- ,
\]
respectively, all nonnegative. The pairs $(I_j,Y_j)$ are indexed by $(\nu,v)$ with $\nu=+,-$ and $v\in E$. Each uses the common copy and the $\nu$-copy for each $a$, with $Y_j=Y_v$. Take tolerance $\eta=2L\sigma-\epsilon>0$. Denote the selected spaces by $B_a^0,B_a^+,B_a^-$. By \eqref{apc:subid}, applied off $S_0$ and inside $e_a H$, choose $q_a^\nu$ with
\[
 e_a q_a^\nu=q_a^\nu e_a=q_a^\nu,\qquad
 B_a^\nu\subseteq q_a^\nu H,\qquad
 \operatorname{rk}q_a^\nu=m_a-w_a^\nu .
\]
These choices give \eqref{apc:disj} by orthogonality of the $e_a$ and strict increase of dimension. Write
\[
 B=\sum_a B_a^0,\qquad Z_v=Y_v+B .
\]
Then
\begin{equation}\label{apc:sumupper}
 \mathbb E_v\delta Z_v\le
       \mathbb E_v\delta Y_v+\sum_a(p_a-m_a)=1-\sigma .
\end{equation}

Fix $\nu$. For the pair $(\nu,v)$ let $X_{av}$, off $S$, be the sum of the two subspaces $X_i$ given by \eqref{apc:cap} for the common copy and the $\nu$-copy of $e_a$. Then $e_a X_{av}\subseteq L_v$ for the space $L_v$ of \eqref{apc:cap}, and since $p_a-w_a^\nu=(p_a-m_a)+(m_a-w_a^\nu)$ and $X_{av}$ contains both of these subspaces, the penalty $(p_a-w_a^\nu)(1-\delta X_{av})$ is at most the sum of the two original penalties. Enlarging the selected sum to $B+Q^\nu H$ and averaging over $v$ gives
\begin{align*}
 1-\mathbb E_v\delta Y_v-\epsilon
 &\le\sum_a(p_a-w_a^\nu)(1-\mathbb E_v\delta X_{av})
                          +\mathbb E_v[L_v:Y_v]\\
 &\le\mathbb E_v[B+Q^\nu H:Y_v]+\eta\\
 &=\mathbb E_v\delta(Z_v+Q^\nu H)-\mathbb E_v\delta Y_v+\eta .
\end{align*}
The first inequality is \eqref{apc:nhall}. Consequently for
\[
 h_v^\nu=1-\delta(Z_v+Q^\nu H),\qquad
 k_v^\nu=\delta(Z_v\cap Q^\nu H)
\]
we have
\begin{equation}\label{apc:hksmall}
 \mathbb E_v h_v^\nu\le\epsilon+\eta=2L\sigma,\qquad
 \mathbb E_v k_v^\nu\le2L\sigma .
\end{equation}
For the second inequality use $k_v^\nu=h_v^\nu+\delta Z_v+\sigma-1$ and \eqref{apc:sumupper}.

Since $u_{\ell,a,v}$ is supported in $S_0$ and $B_a^0,q_a^\nu$ are off $S_0$, this automorphism preserves $B_a^0$ and commutes with $q_a^\nu$. Hence $V_{\ell v}$ preserves $B$, and
\[
 V_{\ell v}Q^\nu=Q^\nu V_{\ell v}=U_{\ell v}^\nu .
\]
By taking the common sum with $B$ in \eqref{apc:nmove},
\begin{equation}\label{apc:zmove}
 \mathbb E_v[V_{\ell v} Z_{\tau_\ell v}:Z_v]\le\epsilon .
\end{equation}

Let $\varphi_v$ be $Q^+$ followed by the projection of $Z_v+Q^-H$ along $Z_v$ onto a complement of $Z_v\cap Q^-H$ in $Q^-H$, extended by zero on a complement of $Z_v+Q^-H$ in $H$. It is distinguished by Lemma~\ref{apc:complement}, and $Q^-\varphi_v Q^+=\varphi_v$. Put $R_v=Q^+-\varphi_v$. Then
\begin{equation}\label{apc:residual}
 [\im R_v:Z_v]\le h_v^-,\qquad
 \sigma-\operatorname{rk}\varphi_v\le h_v^-+k_v^+.
\end{equation}
Indeed $R_v$ on $Q^+H$ sends its intersection with $Z_v+Q^-H$ into $Z_v$, and that intersection has codimension at most $h_v^-$ within $Q^+H$. Also $R_v$ is the identity on the kernel of $\varphi_v$ inside $Q^+H$, whose dimension is $\sigma-\operatorname{rk}\varphi_v$. Its intersection with $Z_v$ has dimension at most $k_v^+$, and its directed loss to $Z_v$ is bounded by that of $\im R_v$. Averaging proves \eqref{apc:large}.

Finally,
\[
 \varphi_v U_{\ell v}^+-U_{\ell v}^-\varphi_{\tau_\ell v}
       =V_{\ell v}R_{\tau_\ell v}-R_v U_{\ell v}^+ .
\]
Its image is in $Q^-H$ by the left side. By the right side, its directed loss to $Z_v$ is at most
\[
 h_{\tau_\ell v}^-+[V_{\ell v}Z_{\tau_\ell v}:Z_v]+h_v^- .
\]

Here the directed loss of a sum to a fixed space is subadditive by modularity, and for the first image use the triangle inequality through $V_{\ell v}Z_{\tau_\ell v}$ and \eqref{apc:residual}. The defect image lies in $Q^-H$, so it meets $Z_v$ in dimension at most $k_v^-$. Thus its average rank is at most $6L\sigma+\epsilon\le8L\sigma$ by \eqref{apc:hksmall}, \eqref{apc:zmove} and uniformity under $\tau_\ell$. This proves \eqref{apc:comm}.
\end{proof}

In particular, to ensure $\eta_0\le\eta$ for a prescribed $\eta>0$, it suffices to choose
\[
 b\ge \left(1600r^2 C^3/\eta\right)^2,\qquad |A|\ge2^b .
\]
This threshold does not involve the colour set, the automorphisms, or their supports. In a rich extension the argument can be repeated using the transported wide flags and the operators of that extension.

\section{Coefficient systems and disjoint means}\label{apd:means}

\sectionopening{In this section, we extend Theorem~\ref{apc:mapsresult} to finite diagrams by choosing two probability measures with disjoint supports that work at every vertex.}

We now replace the involutions in Theorem~\ref{apc:mapsresult} by arbitrary arrows of a finite diagram, with a bound independent of the number of vertices. A single pair of probability distributions will apply to every vertex and arrow. We also need linear operations realizing these distributions, since the result of one comparison will be used in the next.

We follow the method of \textit{constantterm} \cite{GLN}. We give a direct construction of the required extensions by working with graphs in the systems of Appendix~\ref{apb:flags}.

\subsection{Objects of real length}\label{apd:cat}

\sectionopening{In this subsection, we use the independent sites of Section~\ref{apb:sites} to show that the object of smaller length is isomorphic to a direct summand of the larger one in $\mathcal S(F)$.}

Keep $k=\F_p$. In this appendix $K$ can be any field of characteristic $p$. By a category with length over $K$ we mean a small $K$-linear abelian category with a function $X\mapsto\ell(X)\in[0,\infty)$ on objects, additive in short exact sequences, with $\ell(X)=0\iff X=0$. No discreteness of the values is assumed. For $f:X\to Y$ put
\begin{equation}\label{apd:rank}
 r(f)=\ell(\im f),\qquad
 e(f)=\ell(\ker f)+\ell(\operatorname{coker} f)
     =\ell(X)+\ell(Y)-2r(f).
\end{equation}
Thus $e(f)=0$ iff $f$ is an isomorphism. For $g:Y\to Z$ one has
\begin{equation}\label{apd:sylv}
 r(f)+r(g)-\ell(Y)\le r(gf)\le \min\{r(f),r(g)\}.
\end{equation}
Indeed $g$ on $\im f$ has kernel of length at most $\ell(Y)-r(g)$ and image contained in $\im g$. Since $\im(f+f')\subseteq\im f+\im f'$, ranks are subadditive and $|r(f)-r(f')|\le r(f-f')$ for parallel arrows; $r$ and $e$ are additive on direct sums. An additive exact $K$-linear functor $T$ has \emph{scale} $c\ge0$ if $\ell(TX)=c\,\ell(X)$ for all $X$; then $r(Tf)=c\,r(f)$ and $e(Tf)=c\,e(f)$, and for $c=0$, $TX=0$ for all $X$.

Let $F$ be a rich tensor system as in Definition~\ref{apb:rich}, with underlying space $H$. Write $\mathcal S(F)$ for the category of distinguished subspaces of standard finite powers of $H$ and maps with distinguished graphs. It has length $\delta$ over $k$ and every short exact sequence splits.

In detail, the coordinate products are biproducts, graphs give kernels and images, and Lemma~\ref{apc:complement} supplies complements. Projection onto a complement of the image is a cokernel, since a map killing the image factors by its restriction to the complement. The inverse to the map from a kernel complement onto the image has the transposed restricted graph.

These operations give the abelian category axioms and the splittings. Length additivity follows from \eqref{apb:exact} applied to graphs.

\begin{lemma}[Comparison]\label{apd:comp}
If $\delta X\le\delta Y$ then $X$ is isomorphic to a summand of $Y$ in $\mathcal S(F)$. For equal lengths this is an isomorphism onto $Y$.
\end{lemma}

\begin{proof}
Take $X\subseteq H^m$, $Y\subseteq H^n$ and write $x=\delta X$, $y=\delta Y$. If $x=0$ there is nothing to match. Otherwise $X\subseteq\prod_i\operatorname{pr}_iX$ and $Y\subseteq\prod_i\operatorname{pr}_iY$ give coordinate images $I,J\subseteq H$ with $\delta I\ge x/m$, $\delta J\ge y/n$. Each image is isomorphic to a summand. Move $J$ by a site permutation $\pi$ to have support disjoint from a support of $I$.

By \eqref{apb:product}, $\delta(I\cap\pi J)\ge xy/(mn)$. Choose a distinguished automorphism $u$ of $H$ with $d_1(uJ,\pi J)<xy/(2mn)$ by Definition~\ref{apb:rich}(iii). By the intersection bound for $d_1$, $\delta(I\cap uJ)\ge\delta(I\cap\pi J)-d_1(uJ,\pi J)>xy/(2mn)$. Pulling $I\cap uJ$ back to the two summands gives isomorphic pieces of length at least $xy/(2mn)$.

Remove these pieces by choosing complements in the same ambient powers, and repeat with the residual lengths $x_j\le y_j$. While $x_j>0$,
\[
 x_{j+1}\le x_j-x_j^2/(2mn),
\]
so $x_j\to0$ if the process does not terminate. The increasing graphs of the matched isomorphisms converge by completeness to a subspace $L\subseteq X\oplus Y$. By continuity,
\[
    \delta L=\delta(\operatorname{pr}_1L)=\delta(\operatorname{pr}_2L)=x.
\]
Thus the first projection identifies $L$ with $X$ and the second embeds it in $Y$. The image splits and equals $Y$ if $x=y$.
\end{proof}

\subsection{The rank of an action}\label{apd:actions}

\sectionopening{In this subsection, we use the comparison of Lemma~\ref{apd:comp} to show that a unital action on $V$ multiplies the rank of every matrix by $\ell(V)$.}

Put $B=\End_{\mathcal S(F)}H$. We compose in the order $ba=b\circ a$, acting on columns. For $x\in B$ write $N(x)=r(x)$. Every rectangular matrix $M$ over $B$ has an inner inverse $L$, $MLM=M$: invert $M$ from a kernel complement onto the image and extend by zero on an image complement. Thus $B$ is a von Neumann regular ring. The normalized rank $N$ is additive on orthogonal idempotents, since their images sum directly.

Taking corners and summing single-entry matrices give $\max_{i,j}N(M_{ij})\le r(M)\le\sum_{i,j}N(M_{ij})$ for nonempty matrices. Thus rank convergence in fixed size is entrywise rank convergence. By the kernel formula the graphs of $x,y$ have $d_1$-distance $2N(x-y)$. Their Cauchy limits remain graphs by first projection and \eqref{apb:exact}, proving completeness. The sum and product bounds give continuity of the ring operations.

Permutations act by rank preserving automorphisms on $B$ by transport of graphs. For disjointly supported $x,y$, they commute by the argument after \eqref{apc:letters}, and
\[
 N(xy)=\delta(yH)-\delta(yH\cap\ker x)=N(x)N(y)
\]
by \eqref{apb:product}. An operator with empty support preserves every distinguished space componentwise and commutes with every distinguished map in this sense. Conversely if $x$ is central, its graph is fixed by every distinguished automorphism acting on both coordinates. Definition~\ref{apb:rich}(iii), applied to this graph with arbitrarily small error, shows that every site permutation fixes it.

Thus the center consists exactly of the operators with empty support. A unital map $K\to Z(B)$ makes $\mathcal S(F)$ linear over $K$ by this componentwise action.

There is also a module description. For a projection $P$ of $H^m$ onto $X$, the columns $H\to X$ give the right $B$-module $PB^m$. All finitely generated submodules of $B^m$ occur this way. Indeed each is the image of a rectangular matrix $M$ and $ML$ is a projection onto it. Maps from $PB^m$ to $QB^n$ are the matrices $A=QAP$ by extension along $P$ and inclusion along $Q$.

Interpreting them on the powers of $H$ gives exactly the distinguished maps between the corresponding spaces. The construction is independent of the choice of projection, since two projections onto the same space satisfy $PP'=P'$ and $P'P=P$ in either description. This identifies $\mathcal S(F)$ with the category of these right modules, and transfers the length to the latter. In particular it assigns the known matrix rank to each free-module map.

\begin{proposition}\label{apd:action}
Suppose $V$ is an object of an abelian category with length, and $\rho:B\to\End V$ is a unital ring map. For every rectangular matrix over $B$,
\begin{equation}\label{apd:uni}
             r(\rho M)=\ell(V)\,r(M).
\end{equation}
The action defines an additive exact functor on $\mathcal S(F)$ of this scale, linear over $K$ if the action respects $K$.
\end{proposition}

\begin{proof}
Choose a projection $P$ for each $X$ and take $\im(\rho P)$ as its image. Idempotents split in an abelian category by their image and kernel. A matrix $A=QAP$ gives an arrow between these images by restriction. This respects addition, identities and composition by the corner identities and therefore gives an additive functor preserving splittings. Since $\mathcal S(F)$ is split it is exact. For $d(X)=\ell(\im\rho P)$, comparison applied to $j$ copies of $X$ and to powers of $H$ gives
\[
 \lfloor j\delta X\rfloor\,\ell(V)
      \le j d(X)\le \lceil j\delta X\rceil\,\ell(V).
\]
Here the value on $H$ is $\ell(V)$ since $\rho(1)=1$. Division by $j$ and passage to the limit prove the formula on objects. Using the identity projections on full powers, the formula on arrows follows by exactness. Equivalently $M$ and $ML$ have the same image both before and after applying $\rho$, since each factors through the other.
\end{proof}

The argument for \eqref{apd:uni} works verbatim for any split category with length having comparison and a generator $H$ of length one in the sense that all objects are summands of finite powers of $H$. In particular, for a natural action of $B$ on an additive exact functor $J$ of scale $c$ between categories with length, one has
\begin{equation}\label{apd:natural}
 r\big(\rho_Y(x)J(f)\big)=c N(x)\,r(f)\qquad(f:X\to Y).
\end{equation}
Indeed use naturality at $\im f\hookrightarrow Y$ and apply \eqref{apd:uni} to the unital action on $J(\im f)$. If $J$ has source $\mathcal S(F)$, a unital action of any ring on $J(H)$ commuting with $J(B)$ extends uniquely to a natural action. On powers use the diagonal action, then restrict along the projections defining the summands. It commutes with the transported matrices by the given commutation, and naturality at the summand maps forces this construction.

An \emph{embedding} of systems will preserve whole spaces, dimensions, intersections, scalar direct and inverse images and commute with site permutations. A unital equivariant homomorphism between operator rings gives such an embedding on the subspaces by Proposition~\ref{apd:action}. Indeed it preserves the images of projections, independently of choices.

Scalar matrices are preserved since they are over $k$. Intersections and inverse images are obtained as kernels of maps to quotients, so exactness gives the required assertions. Conversely graphs make any system embedding induce a unital equivariant homomorphism of operator rings.

We will use injections of sites, which need not be equivariant. For $i:\R\hookrightarrow\R$ relabel an object or a graph by extending $i$ on a countable support to a permutation. This is possible since the two complementary sets have cardinality $|\R|$. Different extensions agree in their action by the definition of support. Taking the union of two supports proves independence of the support chosen.

Taking finite unions proves that all finite expressions are respected, and the result has support in the image of the original support. Empty-support scalars are fixed.

\begin{lemma}[Change of scale]\label{apd:scale}
Suppose $K$ acts centrally. Given a countable set of sites $S$ and an idempotent $q$ off $S$, there is a $K$-linear functor $T_q$ of scale $N(q)$ on $\mathcal S(F)$ with $T_q H=qH$, taking each operator supported in $S$ to its restriction to $qH$. Every real scale $c\ge0$ occurs.
\end{lemma}

\begin{proof}
Choose an injection of sites fixing $S$ and avoiding a countable support of $q$ disjoint from $S$. The relabeled operators commute with $q$ and so act unitally on $qH$. They still act by the same scalars from $K$. Apply Proposition~\ref{apd:action}, taking the identity projection for $H$. For general $c$ take an integer $m\ge\max(1,c)$ and use Lemma~\ref{apc:complement} to obtain $q$ of rank $c/m$. Take the direct sum of $m$ copies of $T_q$.
\end{proof}

\subsection{A common extension for a family}\label{apd:common}

\sectionopening{In this subsection, we construct a common extension of a family of coefficient systems in which the matrix ranks of Section~\ref{apd:actions} are the prescribed ultralimits.}

We call a category $\mathcal C$ with length over $K$ \emph{over $F$} if there are an embedding $F\to T$ into a rich tensor system, a central action of $K$ in $T$ and a scale-one functor $\mathcal C\to\mathcal S(T)$ over $K$. Thus $\mathcal C$ may have nonsplit sequences. To realize any prescribed nonnegative real scale, compose this realization with the corresponding endofunctor of $\mathcal S(T)$ in Lemma~\ref{apd:scale}.

For a fixed finite list of scales the same target works throughout. The splitting property alone would be insufficient for arbitrary changes of scale within $\mathcal C$. For instance all lengths in the split category of finite-dimensional vector spaces with ordinary dimension are integers. A useful stronger version of Definition~\ref{apb:rich}(iii) asks for a single automorphism off the prescribed countable set implementing the permutation exactly on any given countable list of spaces. On a list of operator graphs this means simultaneous conjugacy.

If $\mathcal C$ is over $F$, we can choose a scale-one realization $J$ with a natural action of $B=\End_{\mathcal S(F)}H$ satisfying \eqref{apd:natural}. Indeed, for two injections of sites with disjoint images, postcompose a given realization in $\mathcal S(T)$ with the relabeling by the first, and embed $B$ in the operator ring of $T$ and relabel this copy by the second.

The two relabeled rings commute by disjointness. Applying the extension argument after \eqref{apd:natural} to the first relabeling functor, then composing with the given realization, gives the assertion. Both relabelings preserve dimensions and the central scalars of $T$.

\begin{theorem}\label{apd:family}
Let $\mathcal U$ be an ultrafilter on any set $I$, and $F_i$ rich tensor systems with embeddings $F\to F_i$. There is a rich tensor system $T$ satisfying the stronger countable condition above, with
\begin{enumerate}[label=(\roman*)]
\item an embedding $j:F\to T$,
\item a unital ring homomorphism $\Psi:\prod_{i\in I} B_i\to B_T$, with $B_i,B_T$ the respective operator rings, such that for all families of matrices of fixed rectangular size
\begin{equation}\label{apd:psi}
 r\big(\Psi((M_i)_i)\big)=\lim_{\mathcal U}r(M_i).
\end{equation}
\end{enumerate}
If $K$ acts centrally in all $F_i$, it acts centrally in $T$ and $\Psi$ respects these scalars. This action agrees via $j$ with any central scalars on $F$ which all given embeddings preserve.
\end{theorem}

\begin{proof}
We may assume positive integers $n_i\to\infty$ along $\mathcal U$. Indeed repeat the family $(F_i)$ over an extra index $n\in\Z_{>0}$ and use
\[
 \big\{S\subseteq I\times\Z_{>0}:\ \{n:\{i:(i,n)\in S\}\in\mathcal U\}\in\mathcal V\big\}
\]
for a free ultrafilter $\mathcal V$ on $\Z_{>0}$. This is an ultrafilter and leaves all the original limits unchanged; restrict the final homomorphism along the diagonal map $\prod_iB_i\to\prod_{(i,n)}B_i$.

In every factor identify the site set with $\R\times\R$ by a bijection, call the sets $D_s=\{s\}\times\R$ blocks, and let permutations of $\R$ act on the first coordinate only. In Lemma~\ref{apb:ultra} retain the classes of families $(X_i)_i$ admitting a countable set $L$ such that every $X_i$ has a countable support in $\bigcup_{s\in L}D_s$. The supports inside the blocks may depend on $i$.

Finite coordinate operations preserve this restriction, and every retained class has $L$ as a support for the new action. We keep the same underlying vector space as in that lemma. Completeness follows by its proof, since the representative of a Cauchy limit constructed there takes at each index a member of a countable list of representatives. The union of their countable lists of blocks is countable.

Suppose two retained classes have disjoint countable supports $S_1,S_2$ for this action. The two lists $L_1,L_2$ for their representatives can initially overlap. Move $L_1\setminus S_1$ by a block permutation fixing $S_1$ to fresh indices outside all four sets. Then move $L_2\setminus S_2$ by a permutation fixing $S_2$ to further fresh indices avoiding also the new first list.

Neither class changes. Now the representatives have disjoint supports at each index, so \eqref{apb:product} passes to the limit. For each fixed order of packing, move the graph of a packing at each index into a single common block by a permutation of the old sites. The limiting graph and its transpose give inverse maps of the required kind, since graph equations pass to the limit.

Let $\pi$ fix a countable set $S$ of block indices pointwise. Take representatives of countably many spaces and their translates under $\pi\times1$. At index $i$ let $A_i$ be the union of their chosen countable supports, lying within a common countable list of blocks. Apply Definition~\ref{apb:rich}(iii) to the product of the first $n_i$ of these spaces, with error $1/n_i$, protecting
\[
                       A_i\cap(S\times\R).
\]
This is countable and fixed pointwise. The distance adds on products, so the error bound holds for each of those spaces. Fixing $A_i$ pointwise, move the rest of the support of the implementing automorphism into one fixed fresh block outside $S$ and the common list. This preserves the errors since it fixes both the spaces and their translates. The new graph is supported in a common countable list of blocks off $S$, as is the inverse graph. Their classes give inverse automorphisms. Each particular space has zero limiting error, as required.

For (i) first embed in each $F_i$, then relabel by the injection $s\mapsto(s,t_0)$ for one fixed $t_0$. A support of an original object gives a common list of blocks for its images by equivariance. Since $(\pi\times1)(s,t_0)=(\pi s,t_0)$, this is equivariant also in the limit. All the required operations and dimensions are preserved.

For (ii) use the injection $s\mapsto(s_0,s)$ at every index for one fixed $s_0$. Every operator family now has graphs supported in one block. Taking their classes respects the ring operations by the graph expressions for them. For fixed matrix size the matrix graph and its image have the corresponding limiting descriptions, proving \eqref{apd:psi}.

Diagonal scalar actions have empty support and so remain central. Relabeling leaves them unchanged for both injections, proving the agreement assertion.
\end{proof}

\begin{example}\label{apd:wrongdiag}
Equivariance of $\Psi$ for the diagonal action could fail even for a constant family. Use Proposition~\ref{apb:independent} with first diagonal matrix units $e_s$ of size two, at sites $s\in\R$, as in Lemma~\ref{apb:fresh}. Write $X_s=e_sH$. Then $\delta X_s=1/2$ and $\delta(X_s\cap X_t)=1/4$ for sites $s\ne t$. In particular $N(e_s-e_t)\ge1/4$, by composing with $1-e_t$ on the left and using \eqref{apc:loss}.

Index the constant family by the sites, with an ultrafilter extending the cocountable filter. Suppose an equivariant $\Psi$ satisfied \eqref{apd:psi}. Choose a countable support of $\Psi((e_s)_s)$ and a permutation fixing this support pointwise but interchanging pairs on its complement. The image would be unchanged, whereas the difference before taking the image has limiting rank at least $1/4$. This explains the two injections in the proof.
\end{example}

\begin{corollary}[Simultaneous limits]\label{apd:limit}
Take any categories $\mathcal C_i$ over $F$, with coefficient field $K$, any ultrafilter $\mathcal U$ on their index set, and scales $c_i\ge0$. Form the category $\mathcal B$ of families $X=(X_i)$ with $\sup_{i\in U_X}c_i\ell X_i<\infty$ for some $U_X\in\mathcal U$, with all families of componentwise maps. There exists one exact $K$-linear functor $J$ into a split category over $F$ satisfying
\begin{equation}\label{apd:limitformula}
             r(Jf)=\lim_{\mathcal U}c_i r(f_i)
\end{equation}
for all its arrows. The category obtained by inverting the maps of limiting scaled error zero is abelian with length $\ell(X)=\lim_{\mathcal U}c_i\ell X_i$, and is over $F$.
\end{corollary}

\begin{proof}
The condition on families is stable under subquotients and finite sums, so $\mathcal B$ is abelian with termwise exactness. Choose realizations into $\mathcal S(F_i)$ as in the definition of being over $F$, followed by functors of scales $c_i$ from Lemma~\ref{apd:scale}. Apply Theorem~\ref{apd:family}. For each family choose an integer $m$ bounding the lengths of its resulting objects on a filter member.

There choose split embeddings into $H_i^m$ by Lemma~\ref{apd:comp}, and use zero objects elsewhere. Take the images of the resulting projections by $\Psi$. Map an arrow by applying $\Psi$ to its corner matrices, taken zero outside the intersection of the two chosen members. Identities, compositions, sums and scalar multiples hold on a common member for each particular verification, and so give the required functor identities by \eqref{apd:psi}.

The rank of a map between summands equals the rank of its corner on the full objects, proving \eqref{apd:limitformula}. Exactness follows, since a complex $X\xrightarrow{f}Y\xrightarrow{g}Z$ is exact at $Y$ iff $r(f)+r(g)=\ell(Y)$, a condition preserved in the limit. No intersection of infinitely many filter members is used.

Write $\Sigma$ for the maps sent by $J$ to isomorphisms, exactly those of limiting scaled error zero. Keep the objects of $\mathcal B$ and take as arrows the actual maps
\[
       Jg(Js)^{-1}:JX\to JY,\qquad X\xleftarrow{s}U\xrightarrow{g}Y,
                       \qquad s\in\Sigma.
\]
These form a $K$-linear additive category. For composition pull back the second denominator along the first numerator. For addition pull back the denominators over the common source. The new denominators are inverted since $J$ preserves finite limits. Scalar multiples can be taken on numerators and biproducts come from $\mathcal B$. Pushing out $s$ and $g$ gives the alternative expression $(Jt)^{-1}Jh$ with $t\in\Sigma$, since $J$ also preserves finite colimits.

If two fractions agree, pull back the denominators and restrict to the kernel of the difference of the new numerators. Its inclusion belongs to $\Sigma$ since $J$ kills the difference. Hence every functor inverting $\Sigma$ respects equality of the fractions, which gives the localization property.

For an arrow $f$ of $\mathcal B$ the old kernel is still a kernel after localization. Indeed a fraction $Jg(Js)^{-1}$ killed on the left by $Jf$ may be restricted to $\ker(fg)$ with denominator still in $\Sigma$. Its numerator now factors through $\ker f$. The kernel inclusion remains monic under $J$, giving uniqueness. Dually if $(Jt)^{-1}Jh$ kills $Jf$, quotient the common target of $h,t$ by $\im(hf)$, killed by $J$.

This leaves the new denominator in $\Sigma$ and gives a factorization through $\operatorname{coker} f$, unique by the epimorphism in the target. Thus the comparison of coimage to image remains an isomorphism, first for maps from $\mathcal B$, then for all fractions by invertibility of denominators. The localized category is abelian and its faithful realization in the split category is exact. The asserted length and the condition of being over $F$ follow.
\end{proof}

In particular if $X_i\xrightarrow{f_i}Y_i\xrightarrow{g_i}Z_i$ are bounded in the sense of this corollary and $\lim_{\mathcal U} c_i r(g_if_i)=0$, they give a complex in the localized category with middle homology of length
\[
        \lim_{\mathcal U} c_i\big(\ell Y_i-r(f_i)-r(g_i)\big);
\]
only the limit need be nonnegative.

\subsection{Extending central scalars}\label{apd:scalars}

\sectionopening{In this subsection, we use Theorem~\ref{apd:family} to extend the central action of a perfect field $k_0$ to an arbitrary field extension $K/k_0$.}

\begin{theorem}\label{apd:extend}
Let a perfect field $k_0$ of characteristic $p$ act centrally in $F$. Given any field extension $K/k_0$ there is an embedding $F\to T$ into a rich tensor system with the stronger countable condition of Theorem~\ref{apd:family}, with a central action of $K$ extending the given action through the embedding. In particular one may start with $k_0=k$ and give $\mathcal S(T)$ any prescribed coefficient field of characteristic $p$.
\end{theorem}

The proof has three steps; the main issue in the finite step is independence for subspaces available only after extending scalars.

\begin{proof}
\proofstep{One finite separable adjunction}
By Theorem~\ref{apd:family} applied to one system we can initially arrange the stronger countable condition, retaining the scalars. Its operator ring $B$ is simple: an ideal containing $x\ne0$ contains a nonzero idempotent $e=xy$ with $xyx=x$. By Lemma~\ref{apd:comp}, $H$ is a summand of a sufficiently large sum of copies of $eH$.

The section and retraction give $1=\sum_\nu a_\nu eb_\nu$, a finite sum with $a_\nu,b_\nu\in B$. Thus the center $Z$ of $B$ is a field, since a nonzero central element generates the unit ideal and hence has a central inverse.

Take a finite separable simple extension $L=Z[\alpha]$ with monic minimal polynomial $f$ of degree $d$. Put $A=B\otimes_Z L$. In a $Z$-basis of $L$ starting with $1$, regard $A^m$ as a free right $B$-module of rank $dm$. Use the finitely generated right $A$-submodules as distinguished spaces, with length over $B$ divided by $d$; each is finitely generated over $B$, by multiplying the generators over $A$ by the basis elements of $L$.

Each such submodule $U\subseteq A^m$ admits a right $A$-linear projection. Start with a right $B$-linear projection $P$ by the module description in Section~\ref{apd:actions}. In $L\otimes_Z L$ put $X=\alpha\otimes1$, $Y=1\otimes\alpha$ and
\[
 E=\left.\frac{f(x)-f(y)}{x-y}\right|_{x=X,y=Y}\,f'(Y)^{-1}
    =\sum_j \lambda_j\otimes\mu_j.
\]
The polynomial quotient is evaluated before substituting, and $f'(Y)$ is invertible by separability. Then $(X-Y)E=0$, and the multiplication map $L\otimes_ZL\to L$ sends $E\mapsto1$ by evaluation on the diagonal. Thus $(a\otimes1)E=(1\otimes a)E$ for all $a\in L$, and
\[
                       P'(v)=\sum_j P(v\lambda_j)\mu_j
\]
commutes with $L$, is $B$-linear, and satisfies $P'(A^m)\subseteq U$, $P'|_U=\mathrm{id}_U$. For maps between these summands the image is finitely generated and the projection to the image lifts through the map by lifting the images of the free basis vectors. Thus the map has a section on its image, and its kernel is the image of a projection on its source.

It follows as before that these objects form a split abelian category, with the asserted length by forgetting to $B$. In particular, intersections and all scalar operations are defined, and a map has distinguished graph iff it is right $A$-linear. We have a ranked system over $k$ on the underlying space of $A$.

For a matrix $M$ over $A$ its rank is
\[
 r_A(M)=d^{-1}r_B(m_M),
\]
where $m_M$ is the matrix acting on the underlying free right $B$-modules. Old matrices act as $d$ copies, preserving their ranks. The rank metric on $A$ is complete. In a Cauchy sequence the first column of each multiplication matrix gives the coefficients, with ranks of differences bounded by $d$ times the rank distances in $A$. The coefficient limits exist in $B$ and yield convergence of the entire matrix, since its other entries are fixed central linear combinations of these coefficients.

The metric on spaces is also complete. In each fixed power the distinguished spaces identify with the right $B$-submodules in the old system stable under the matrices for multiplication by the basis elements of $L$. Indeed a finite list of $B$-generators of such a stable module also generates it over $A$. These conditions are closed for $d_1$ by continuity of direct images and inclusion, and the distance is the old one divided by $d$.

\proofstep{Comparison and independence after the adjunction}
We prove comparison again without using \eqref{apb:product} for the enlarged system. First $A$ is simple. In a nonzero two-sided ideal take a nonzero element of least expression length
\[
                 \sum_{j=1}^m b_j\otimes\lambda_j,\qquad b_j\in B,\quad \lambda_j\in L .
\]
The $\lambda_j$ are linearly independent over $Z$. Since $B$ is simple, a sum of left and right multiples by elements of $B$ makes the first coefficient $1$, keeping the result nonzero by independence. Its commutator with any element of $B$ has a shorter expression and vanishes. Hence all its coefficients lie in $Z$, so it is a nonzero element of $L$, hence a unit. The same comparison of coefficients gives $Z(A)=L$.

For nonzero summands $P A^m,Q A^n$ there is a nonzero map $QMP$ between them. Otherwise multiplying by matrices with a single nonzero entry gives $q A p'=0$ for a nonzero entry $q$ of $Q$ and a nonzero entry $p'$ of $P$. This contradicts $A p'A=A$. Splitting the map gives a common nonzero summand. Remove common summands successively, at each stage choosing length at least half the supremum of the available common lengths.

In an infinite procedure the removed lengths go to zero. The two decreasing residual sequences have limits by completeness. Two nonzero limits would supply a common positive length available at every stage, which is impossible. Thus if the source is no longer than the target, the residual source lengths tend to zero. Taking the limit of the increasing partial graphs as in Lemma~\ref{apd:comp} proves comparison.

By the observation after its proof, \eqref{apd:uni} holds for the enlarged ring: the proof by integral multiples uses only comparison, splitting and generation by the length-one object, all now established.

Permutations act on the coefficients from $B$ and trivially on $L$, consistently since they fix $Z$. They preserve the new ranks by the multiplication matrices. A support of an element is exactly a common support of its coefficients, so disjointly supported elements commute. Every space admits a countable support by its projection. For the countable exchange apply the old condition to all graphs of the coefficients of the chosen projections.

The implementing unit $u\in B$ conjugates each projection to the prescribed translate, now also over $A$. Thus left multiplication by $u$ on columns effects this translate on the subspaces, with the required support restriction on its graph. The old inclusion gives an embedding on spaces by the matrix description and the old rank formula, and the old packing maps still give packings.

For $X\subseteq A^m$, $Y\subseteq A^n$ with disjoint countable supports choose projections $P,Q$ onto them with disjoint countable supports. To see this, move the extra support of $P$ outside the chosen support of $X$ to fresh sites avoiding the chosen support of $Y$, fixing $X$. Next move the extra support of $Q$ to further fresh sites avoiding the new support of $P$, fixing $Y$.

Choose an injection of sites fixing the support of $P$ and avoiding that of $Q$. The relabeled copy of $A$ commutes with every entry of $Q$ and acts unitally on $Y$ by left multiplication on each coordinate. For this action the image of $P$ on $Y^m$ is exactly the array space $X\boxtimes Y$. Indeed it applies $P$ to each column, and its fixed arrays are exactly those whose columns lie in $X$.

By \eqref{apd:uni}, $\delta(X\boxtimes Y)=\delta X\,\delta Y$, the missing independence. This finishes the finite step.

\proofstep{An arbitrary extension}
For a finite set $D\subset K$ take the $k_0$-algebra $k_0[D\cup\{a^{-1}:0\ne a\in D\}]\subseteq K$. Choose a maximal ideal by the maximal principle for chains of proper ideals. The residue field $l_D$ is a finite extension of $k_0$. Indeed, select a maximal algebraically independent sublist $t$ of its finite list of algebra generators.

After clearing denominators in the monic equations of the other generators over $k_0(t)$ these generators are integral over $R=k_0[t,1/g]$ for a nonzero polynomial $g$. By reducing powers, $l_D$ is a finite $R$-module. Every element of $l_D$ is integral over $R$ since the characteristic polynomial of any matrix describing its action on a finite list of generators annihilates all the generators, hence $1$.

Applying such a monic relation to $1/a$ for $0\ne a\in R$ gives $1/a\in R$. Thus $R$ is a field. If $t\ne\varnothing$, then $1+t_1g$ is nonconstant, so $k_0[t]/(1+t_1g)$ is nonzero and already has $g$ invertible. Hence $1+t_1g$ is a nonunit in the field $R$, a contradiction. So $t$ is empty and $l_D$ is finite over $k_0$.

Adjoin generators of $l_D$ successively over $k_0$. Embed each extension in a finite extension of the current center by taking any irreducible factor over the center of the transported minimal polynomial. Evaluation at the new root embeds the smaller field extension by irreducibility over the smaller field. The polynomials are separable since $k_0$ is perfect, and their factors remain separable after scalar extension by the identity expressing coprimality with the derivative. Thus the finite step applies each time. This gives a rich system over the original one with a central action of $l_D$.

Use Theorem~\ref{apd:family} for the family indexed by all finite $D\subset K$, with an ultrafilter containing every tail $\{D:D\supseteq D_0\}$ ($D_0\subset K$ finite); these tails have the finite intersection property. For $a\in K$ use the class of its residue operators where $a\in D$, taking zero elsewhere. Every term in each of these particular families is central or zero, with empty support.

Hence the operators are fixed by the block permutations in the construction of \eqref{apd:psi} and commute with any operator by disjointness. Each ring identity among finitely many elements of $K$ holds on a tail, so this gives a unital map of $K$ into the center. This uses no equivariance of $\Psi$ on arbitrary operator families.

On $k_0$ it agrees with the equivariant embedding, by the scalar compatibility in Theorem~\ref{apd:family}. 
\end{proof}

Theorem~\ref{apd:extend} supplies an initial category over $F$ with the desired scalars. A separate argument is required whenever lengths of particular complexes after scalar extension are prescribed. For example, for $a\in K\setminus k_0$ the multiplication map $K\otimes_{k_0}K\to K$ kills $a\otimes 1-1\otimes a$, which is nonzero: apply to the first factor a $k_0$-linear functional $\chi$ with $\chi(a)=1$, $\chi(1)=0$.

\subsection{A uniform comparison for finite diagrams}\label{apd:arrows}

\sectionopening{In this subsection, we apply Theorem~\ref{apc:mapsresult} to compare finite diagrams with a bound independent of the number of vertices.}

For the rest of this appendix let $F$ be wide with constant $C\ge1$ as in Appendix~\ref{apc:both}. For every embedding $F\to T$ the same flags, transported as in Corollary~\ref{apb:transport}, give the wide-flag property with this same constant. In particular the proof of Theorem~\ref{apc:mapsresult} applies in $T$, taking account of all the new spaces to which the Hall inequalities apply.

A \emph{mean} on a finite set $A$ from $\mathcal C$ to $\mathcal D$ over $K$ consists of functors $T_a:\mathcal C\to\mathcal D$ of scales $p_a\ge0$ with $\sum_a p_a=1$. It acts on $A$-tuples of objects and arrows by
\begin{equation}\label{apd:mean}
          M(X)=\bigoplus_a T_a(X_a),\qquad
          M(f)=\bigoplus_a T_a(f_a),\qquad
          r(M(f))=\sum_a p_a r(f_a).
\end{equation}
Two means $M^+,M^-$ with the same source and target are disjoint if $p_a^+p_a^-=0$ $(a\in A)$. We use the canonical isomorphisms for finite direct sums. For example, a mean of several means to a common target is a mean whose summands are the sums of the corresponding composite functors, with scales the weighted averages of the former weights.

Let $V$ be a finite set of vertices and $X$ a finite set of arrows with source and target maps $s,t:X\to V$. Loops and repeated arrows are allowed. For each $a\in A$ give a diagram in $\mathcal C$ consisting of
\[
            E_{va},\qquad f_{xa}:E_{s(x),a}\longrightarrow E_{t(x),a}.
\]
Write $E_v,f_x$ for the $A$-tuples. For maps $\phi_v:M^+E_v\to M^-E_v$ put
\begin{equation}\label{apd:error}
 \begin{aligned}
 \partial_x\phi&=\phi_{t(x)}M^+ f_x-M^- f_x\,\phi_{s(x)},\\
 \mathcal E(\phi)&=\sum_{v\in V} e(\phi_v)+\sum_{x\in X}r(\partial_x\phi).
 \end{aligned}
\end{equation}

\begin{theorem}\label{apd:graph}
Fix $d\in\Z_{\ge0}$, $c\ge0$ and $\eta>0$. Choose positive integers $n$, then $b$, with
\begin{equation}\label{apd:threshold}
 c\left(\frac{4d}n+(14+6d^2)2^{n+1}\theta\right)\le\eta,
              \qquad \theta=\frac{1600(2d^2+3)^2 C^3}{\sqrt b}.
\end{equation}
Let $\mathcal C$ be over $F$. Assume $\ell E_{va}\le m_v$ for all $a$, $\sum_v m_v\le c$, and $|s^{-1}(v)|,|t^{-1}(v)|\le d$ for all $v\in V$. If $|A|\ge2^b$, there exist a category $\mathcal D$ over $F$, disjoint means from $\mathcal C$ to $\mathcal D$, and maps $\phi_v$ with $\mathcal E(\phi)\le\eta$. The threshold is independent of the numbers of vertices and arrows.
\end{theorem}

\begin{proof}
By composing the functors to be constructed with a single scale-one realization of $\mathcal C$, we may work throughout in $\mathcal S(T)$ for a rich extension $T$ of $F$ with central $K$-action. Use $H$ for its generator, and choose the target to be this same split category.

\proofstep{Involutions}
For the data of \eqref{apc:letters} apply Theorem~\ref{apc:mapsresult} in $T$. For each $a$ and sign use $T_{q_a^\pm}$ of Lemma~\ref{apd:scale}, with the prescribed set $S_0$. On the constant $H$-tuple the sums of these functors give $Q^\pm H$, by orthogonality. Their values on the tuples $u_{\ell,a,v}$ are the restrictions of $U_{\ell v}^\pm$. Indeed $u_{\ell,a,v}$ acts on $q_a^\pm H$ by restriction, commuting with the corresponding projection.

Use the maps $\varphi_v:Q^+ H\to Q^-H$ from \eqref{apc:large}. Postcompose both sums and all comparison maps by one functor of scale $1/\sigma$. By \eqref{apc:disj} the resulting two means have disjoint probability weights $r(q_a^\pm)/\sigma$. With $\phi_v$ the resulting comparison maps and $u_{\ell,v}$ the tuples, \eqref{apc:large} and \eqref{apc:comm} give
\begin{equation}\label{apd:inv}
 \begin{aligned}
 \mathbb E_v e(\phi_v)&\le\theta_J,\\
 \mathbb E_v r\big(\phi_v M^+ u_{\ell,v}-
              M^- u_{\ell,v}\,\phi_{\tau_\ell v}\big)&\le\theta_J
               \quad(\ell\in J),\qquad
 \theta_J=\frac{1600|J|^2 C^3}{\sqrt b}.
 \end{aligned}
\end{equation}
The first line uses the lengths $\sigma$ on both sides before scaling. No uniform lower bound on $\sigma$ is needed.

\proofstep{Permutations}
Suppose first that $V$ is nonempty, all objects are $H$ and there are $j$ permutations of $V$, each carrying a tuple of arbitrary endomorphisms on each arrow $v\to\pi v$. Every endomorphism $x$ is a difference of two units. In fact take the size-two matrix units of Section~\ref{apc:compression} off a support of $x$. They identify $H$ with two copies of the first diagonal range, and commutation gives $x=\diag(x_0,x_0)$ on them. Now
\[
 \begin{pmatrix} x_0&0\\0&x_0\end{pmatrix}
 =
 \begin{pmatrix} x_0&1\\1&0\end{pmatrix}
 -
 \begin{pmatrix}0&1\\1&-x_0\end{pmatrix}.
\]
The two matrices on the right are mutually inverse, also in characteristic two. Make such choices for the finitely many entries and choose a common countable support for the units and inverses.

In \eqref{apd:inv} use as colours two copies of $V$, called left and right. For each permutation and each of the two unit terms take an involution pairing $v$ on the left with $\pi v$ on the right. Give the forward arrow the chosen unit and the return arrow its inverse, indexing the coefficient by the target as in \eqref{apc:letters}. Add one more involution pairing the copies of each vertex by the identity.

This uses $|J|=2j+1$. Retain the comparisons $\phi_v$ at the left vertices; then $\sum_v e(\phi_v)\le2\theta_J |V|$. For a fixed permutation the forward defects for either unit choice sum in rank to at most $2\theta_J|V|$. Taking their difference gives $4\theta_J|V|$ with the comparison at the right target. Replacing this by the comparison at the left target introduces a total error of at most $2\theta_J |V|$, by the identity involution, \eqref{apd:sylv} and the bijectivity of $\pi$. Thus each permutation contributes at most $6\theta_J |V|$ in arrow defects.

\proofstep{Objects of length at most one}
Assume now $\ell E_{va}\le1$. Choose split embeddings into $H$ by Lemma~\ref{apd:comp}, write $p_{va}$ for the resulting projections and extend every arrow by zero on the source complement, with image in the target summand. At each vertex number the outgoing arrows injectively in $\{1,\ldots,d\}$ and independently do the same for incoming arrows. Each pair of numbers gives a partial bijection between vertex subsets and can be completed to a permutation, using zero maps on added arrows. Take these $d^2$ permutations and one identity permutation with the operators $p_{va}$. Thus $j=d^2+1$ and $\theta_J=\theta$.

Compress the comparisons to the summands. For each original arrow the new defect is the old one composed with the source inclusion and the target retraction, hence has no greater rank. At a vertex put $P=M^+p_v$, $Q=M^-p_v$. For its uncompressed comparison $\phi$,
\begin{equation}\label{apd:corner}
 e\big(Q\phi|_{\im P}:\im P\to\im Q\big)
       \le e(\phi)+2r(\phi P-Q\phi).
\end{equation}
Indeed, in the direct sums given by $P$ and $Q$ the two off-diagonal blocks of $\phi$ are those of $\phi P-Q\phi$ up to sign. Their ranks add since the sources and targets are separate. Removing them from $\phi$ increases the error by at most twice this sum by \eqref{apd:rank} and subadditivity. The two diagonal errors add and are nonnegative. This proves \eqref{apd:corner}.

Hence the projection permutation contributes at most $12\theta |V|$ in additional vertex error, and for lengths at most one
\begin{equation}\label{apd:unit}
                     \mathcal E(\phi)\le(14+6d^2)\theta |V|.
\end{equation}

\proofstep{Removing the vertex count}
Discard vertices with $m_v=0$ and their incident arrows, which are zero. If no vertices remain (in particular if $c=0$), use point masses at two distinct elements of $A$ with the identity functor there and zero functors elsewhere. Otherwise rescale the diagram by $1/c$, keeping the notation $m_v$, so that $m_v>0$ and $\sum_v m_v\le1$; the scale is restored at the end.

Choose integers $l_v\ge0$ with $2^{-l_v-1}<m_v\le2^{-l_v}$. For $u$ uniform on $\{0,\ldots,n-1\}$ put $j_v=\lfloor(l_v+u)/n\rfloor$. If $l_w=l_v+h$ with $h\ge0$, then $\Pr(j_v\ne j_w)\le h/n$, by counting the residues at which a boundary is crossed. Hence for an arrow between them
\[
 \mathbb E\big[\min(m_v,m_w)\mathbf 1_{j_v\ne j_w}\big]
 \le\frac{h\,2^{-l_v-h}}{n}\le\frac{2m_v}{n}.
\]
Use this with the smaller level first, regardless of direction. By the two degree bounds some shift $u$ gives, over the separated arrows $x$ (those with $j_{s(x)}\ne j_{t(x)}$),
\[
 \sum_{x\text{ separated}}\min(m_{s(x)},m_{t(x)})\le\frac{4d}n .
\]

Fix it. For each occupied class $j$ put $N_j=2^{\max(0,jn-u)}$. Then
\[
           N_{j_v}m_v\le1,\qquad
           N_{j_v}^{-1}\le2^{n+1}m_v ,
\]
since $j_v n-u\le l_v<(j_v+1)n-u$. Take a common positive multiple $M$ of all $N_j$. Temporarily omit separated arrows. Within class $j$ replace each object and arrow by $N_j$ copies in direct sum, and take $M/N_j$ disjoint copies of this new diagram. Apply \eqref{apd:unit} \emph{once} to the union of these diagrams. Take the direct sum of the comparisons obtained at all copies of an original vertex.

Each side now consists of $M$ copies of the corresponding mean at this vertex. The identifications commute with every retained arrow, since its ends are in the same class.

Postcompose the $M$-fold means and comparison maps by one functor of scale $1/M$. This leaves the original probability weights unchanged. Additivity and \eqref{apd:unit} give total error for the retained vertices and arrows at most
\[
       (14+6d^2)\theta\sum_v N_{j_v}^{-1}
             \le (14+6d^2)\theta\,2^{n+1}.
\]
For a restored arrow $x$ the defect is a map between objects of lengths at most $m_{s(x)},m_{t(x)}$, so contributes at most $\min(m_{s(x)},m_{t(x)})$. Both means have been defined on all arrows, including these. The additional error is at most $4d/n$. Finally postcompose by a common functor of scale $c$ and include the initial functor of scale $1/c$ in each summand functor.

This gives means on the original category with the same disjoint probability weights and multiplies the error bound by $c$. Equation~\eqref{apd:threshold} proves the theorem.
\end{proof}

\begin{remark}[A polynomial bound for $b$]\label{apd:ratio}
The last step has a variant. Given an integer $R\ge1$, put $D=(R+1)d$. One may replace \eqref{apd:threshold} by
\begin{equation}\label{apd:bit}
 c\left(\frac{4d}{R}+2(14+6D^2)
               \frac{1600(2D^2+3)^2 C^3}{\sqrt b}\right)\le\eta .
\end{equation}
Thus $b$, with $|A|\ge2^b$, can be bounded polynomially in $d,c,C,\eta^{-1}$.
\end{remark}

\begin{proof}
After the same normalization put $L_v=\lfloor 1/m_v\rfloor\ge1$. Take $M$ divisible by every $L_v$. At each vertex separately partition $\{1,\ldots,M\}$ into consecutive intervals of size $L_v$. Give each interval its own vertex with the direct sum of its copies of $E_{va}$, of length at most one. There are
\[
          \sum_v M/L_v\le 2 M\sum_v m_v\le2M
\]
such vertices, since $1/L_v\le 2m_v$.

Omit arrows $x$ with $\max(L_{s(x)},L_{t(x)})>R\min(L_{s(x)},L_{t(x)})$. If $L_w>R L_v$, the error from restoring one such arrow after division by $M$ is at most $m_w\le1/L_w< 2m_v/R$. Thus all restorations contribute at most $4d/R$. For each retained arrow $x$ put a block arrow for every nonempty intersection of a source interval and a target interval.

Use $f_{xa}$ on the common indices and zero elsewhere, as a matrix between the indicated sums. An interval of length $L\le RL'$ meets at most $R+1$ of the intervals of length $L'$; this gives both degree bounds $D$.

Apply \eqref{apd:unit} with $d$ replaced by $D$ to this one diagram. Assemble the maps by direct sum in the original index order at each vertex. For a retained arrow these block arrows are precisely the potentially nonzero blocks of the $M$-fold arrow for the two interval partitions. Thus its assembled defect has the corresponding block defects as entries, and rank at most the sum of their ranks.

The comparison maps need not preserve the common indices inside each interval. Divide by $M$, restore the omitted arrows and restore scale $c$ as before, giving \eqref{apd:bit}.
\end{proof}

\subsection{Exact intertwining of colour projections}\label{apd:colour}

\sectionopening{In this subsection, we refine the diagrams of Theorem~\ref{apd:graph} along finite measurable partitions so that the comparison maps intertwine the colour projections exactly.}

Fix a group $\Gamma$ and a probability space $(\Omega,\mu)$ with a Boolean algebra $\mathcal B$ of measurable sets. The action of $\Gamma$ satisfies $\gamma\mathcal B=\mathcal B$ and $\mu(\gamma B)=\mu(B)$ $(\gamma\in\Gamma,\ B\in\mathcal B)$. We allow a family of such data $(\Omega,\mu,\mathcal B)$ with $\Gamma$-actions, with $\Gamma$ fixed. Assume the following uniform property of finite partitions: for each finite $G\subseteq\Gamma$ and $\epsilon>0$ there exists an integer $D_0$ such that for every member of the family, every finite $\mathcal B_0\subseteq\mathcal B$ and every $\xi>0$, there are finitely many pairwise disjoint cells $B_j\in\mathcal B$ with union $U$ satisfying
\begin{equation}\label{apd:cells}
 \begin{aligned}
 \mu(U^c)&\le\epsilon,\\
 \min_I\mu\left((B\cap U)\mathbin{\triangle}\bigcup_{j\in I} B_j\right)
     &\le\xi &&(B\in\mathcal B_0),\\
 \#\{k:\mu(\gamma B_j\cap B_k)>0\}&\le D_0
                      &&(j,\ \gamma\in G).
 \end{aligned}
\end{equation}
Here $I$ runs through subsets of the cell index set. Neither $\mathcal B_0$ nor the fine tolerance $\xi$ may enter $D_0$. There is no bound on the number of cells.

A coloured object $E$ is an object of a category with length, together with endomorphisms $p_E(B)$, $B\in\mathcal B$, with $p_E(\Omega)=1$, $p_E(B\cap B')=p_E(B)p_E(B')$, and $p_E(B\cup B')=p_E(B)+p_E(B')$ for disjoint $B,B'$. These are commuting idempotents, and $p_E(\varnothing)=0$. We use the bound $r(p_E(B))\le c\mu(B)$ for a fixed $c\ge0$. A map $f:E\to E'$ has index $\gamma$ if
\[
                 f p_E(B)=p_{E'}(\gamma B)f\qquad (B\in\mathcal B).
\]
By \eqref{apd:mean}, means of tuples preserve the colour rules and the bound. If all maps in a tuple have index $\gamma$, so does their mean.

\begin{theorem}\label{apd:colours}
For the fixed finite diagram shape $(V,X,s,t)$, indices $\gamma_x\in\Gamma$, bound $c$ and $\eta>0$, suppose \eqref{apd:cells} holds. There is a threshold for $|A|$, depending only on these data, the uniform cell bounds and $C$, with the following property. For every $A$-tuple of diagrams of coloured objects as above, over $F$, with $f_{xa}$ of index $\gamma_x$, we obtain disjoint means to a category over $F$ and maps $\phi_v$ with $\mathcal E(\phi)\le\eta$ and
\begin{equation}\label{apd:exactcolour}
 \phi_v M^+\big((p_{E_{va}}(B))_a\big)
      = M^-\big((p_{E_{va}}(B))_a\big)\phi_v
                         \qquad(v\in V,\ B\in\mathcal B).
\end{equation}
\end{theorem}

\begin{proof}
Choose $\epsilon>0$ with $(2|V|+4|X|)c\epsilon\le\eta/2$ and use $G$ consisting of the indices and their inverses. With the resulting $D_0$, fix the threshold of Theorem~\ref{apd:graph} for degree $|X|D_0$, total length bound $|V|c$ and tolerance $\eta/2$. This fixes the threshold before $\mathcal B_0$ and $\xi$ are chosen.

For a finite list $\mathcal B_0$ and $\xi>0$, split every object into the images of the cell idempotents of \eqref{apd:cells} and the remainder from $U^c$, of length at most $c\epsilon$. For an arrow $x$ the block from $j$ to $k$ comes from
\[
 p_{E_{t(x),a}}(B_k) f_{xa} p_{E_{s(x),a}}(B_j)
      =p_{E_{t(x),a}}(B_k\cap\gamma_x B_j) f_{xa}.
\]
This vanishes if $\mu(B_k\cap\gamma_xB_j)=0$. Use all blocks with $\mu(B_k\cap\gamma_xB_j)>0$ as arrows on the vertices $(v,j)$. Their outgoing degrees are at most $|X|D_0$, and the inverse indices and invariance give the same incoming bound. The length bounds satisfy $\sum_{v,j}c\mu(B_j)\le|V|c$.

Take the comparisons of Theorem~\ref{apd:graph}. Assemble them at each $v$ by direct sum, extended by zero on the two remainders. The extra vertex error is at most $2|V|c\epsilon$. On the covered blocks the rank of a defect is at most the sum of the block ranks. Cutting an original arrow to its covered part contributes at most $2c\epsilon$ in rank by removing the uncovered source and then the uncovered target.

By \eqref{apd:mean} restoring the two means of that arrow contributes at most $4c\epsilon$ in its comparison defect. Hence $\mathcal E(\phi)\le\eta/2+(2|V|+4|X|)c\epsilon\le\eta$.

The comparisons intertwine the cell idempotents and kill the remainders on both sides. The defect for $B$ in \eqref{apd:exactcolour} is therefore the defect for $B\cap U$. For $B,B'\in\mathcal B$ one has $p_E(B)-p_E(B')=p_E(B\mathbin\triangle B')\big(p_E(B)-p_E(B')\big)$, by splitting the sets into disjoint pieces. For $B$ on the list, replacing $B\cap U$ by an approximating union of cells contributes at most $c\xi$ on either side. Thus the defect has rank at most $2c\xi$.

Take an ultrafilter containing the tails of finite lists $\mathcal B_0$ ordered by inclusion and positive integers $j$ ordered by size, using $\xi=1/j$. Apply Corollary~\ref{apd:limit} with unit scales to the resulting target categories. For each fixed object, every summand functor of either mean gives a family of length bounded by the length of that object. Thus these families followed by $J$ give exact linear functors, of scales the ultralimits of their individual weights by \eqref{apd:limitformula}.

Finite sums and products of weights pass to the limit, leaving disjoint probability weights. The maps $\phi_v$ also give maps there, using the canonical direct sum identifications. All errors in \eqref{apd:error} pass to their limits. Every single $B$ lies in $\mathcal B_0$ on a tail, so the corresponding defect has rank zero. This proves \eqref{apd:exactcolour} for the entire algebra with one pair of means.
\end{proof}

\begin{corollary}\label{apd:local}
In Theorem~\ref{apd:colours} let each arrow be a sum of maps indexed by a fixed finite $\Delta\subseteq\Gamma$, where the summand indexed by $\gamma$ satisfies the colour identity for $\gamma$. At each object also fix a complete family of orthogonal idempotents $P_{vab}$ indexed by a fixed finite set $B_*$, commuting with the colours. Given $h>0$ one can choose a uniform threshold so that $\mathcal E(\phi)\le h$, with \eqref{apd:exactcolour} and exact intertwining of the $P_{vab}$ between the two means.
\end{corollary}

\begin{proof}
Use the vertices $(v,b)$ carrying the summands $\im P_{vab}$. The colours restrict to these objects with the same upper bound, by commutation and \eqref{apd:sylv}. For each $\gamma$-summand of an arrow, use all the blocks between these decompositions as separate arrows. Each still has index $\gamma$. Apply Theorem~\ref{apd:colours} once to this fixed enlarged shape, with $\eta=h$, and reassemble the comparisons by direct sum.

They intertwine the projections and the colours exactly. Vertex errors add, and the original arrow defect is the sum of the block defects extended by the canonical injections and projections, so its rank is at most the sum of their ranks. If $B_*$ is empty all objects are zero and two point masses suffice.
\end{proof}

\subsection{Cells on the adelic quotient}\label{apd:adelic}

\sectionopening{In this subsection, we verify the incidence hypothesis of Theorem~\ref{apd:colours} for cells in the adelic quotient $H_0/\Lambda$.}

Working on the quotient itself also separates the parameters allowed to grow in the diagram construction.

\begin{proposition}\label{apd:matrixcells}
Let $E$ be a number field, $H_0$ a closed subgroup of $\SL_m(\A_E)$ and $\Lambda$ a discrete subgroup of $H_0$. Use the Borel sets of $H_0/\Lambda$ with an invariant Borel probability. Then \eqref{apd:cells} holds for left translations, even with zero error on the sets of $\mathcal B_0$ inside $U$. For a fixed compact set of translations the same incidence bound works throughout that set.

It also works on the product with any nonempty finite set of sheets with uniform probability, allowing arbitrary permutations of the sheets with each translation.
\end{proposition}

\begin{proof}
The matrix space over the adeles has a countable base and an increasing compact exhaustion with interiors covering it. Indeed bound the archimedean coordinates by integers and prescribe integral entries outside finite lists of finite places, allowing finite denominator bounds inside the lists. At $w$ finite write $\varpi_w$ for a uniformizer, $\mathcal O_w$ for the valuation ring and $q_w$ for the residue size.

The valuation ring is compact by successive subsequence selection modulo every $\varpi_w^j$ and completeness. The countable products under the given bounds are compact metrizable by the corresponding diagonal argument and the product topology. These assertions pass to $H_0$, which is closed in the matrix space by the determinant condition. For rational entries discreteness follows directly: if $a\in E$ is integral at all finite places and $|\sigma(a)|<1$ for every embedding $\sigma:E\to\C$, then $N_{E/\Q}(a)\in\Z$ and $|N_{E/\Q}(a)|<1$, so $a=0$.

Take an open identity neighbourhood $W$ in $H_0$ with $W^{-1}W\cap\Lambda=\{1\}$. Each left translate of $W$ maps homeomorphically to an open set in the quotient, since the projection is open and injective on it. Use a countable cover by such translates. Taking the inverse in the first available chart gives a Borel section $s$ which also takes Borel sets to Borel sets. Compact sets meet $\Lambda$ in finite sets by the finite subcover property.

Choose a compact $K_1\subset H_0$ with $\mu(s^{-1}K_1)>1-\epsilon/2$, independently of $\mathcal B_0$. For translations $t$ in a compact set $T_1$ put
\[
                 L=\Lambda\cap K_1^{-1}T_1K_1.
\]
Whenever $s(x),s(tx)\in K_1$, one has $s(tx)=t\,s(x)\,d^{-1}$ for some $d\in L$. The maps $z\mapsto tzd^{-1}$ are linear in the matrix entries at each place. On the $m^2[E:\Q]$ real coordinates, using real and imaginary parts separately, choose $A\ge1$ bounding the sum of the absolute values of the coefficients in each coordinate of $tzd^{-1}$. At each finite $w$ let the coefficients belong to $\varpi_w^{-b_w}\mathcal O_w$ for integers $b_w\ge0$, zero for all but finitely many $w$.

These bounds exist simultaneously by compactness of $T_1$ and finiteness of $L$, using the compact exhaustion for the denominator bounds.

Use a common mesh $\delta>0$ of half-open intervals on the real coordinates and cosets of $\varpi_w^{j_w}\mathcal O_w$ in each entry at any finite list of finite places, with arbitrary integer precisions $j_w$. Only finitely many cells occur on $K_1$. For fixed $t,d$ each real coordinate of $tzd^{-1}$ ranges over an interval of length at most $A\delta$ on a cell.

Each entry of $tzd^{-1}$ at a listed finite place belongs to one coset modulo $\varpi_w^{j_w-b_w}\mathcal O_w$. This contains $q_w^{b_w}$ cosets at the original precision by successive residue quotients. Consequently
\begin{equation}\label{apd:incidence}
 D_0=\max(1,|L|)\,(\lceil A\rceil+2)^{m^2[E:\Q]}
                            \prod_{w<\infty} q_w^{b_wm^2}
\end{equation}
bounds the number of possible destinations in $K_1$ per cell and translation. It is unchanged on refining the mesh, adding places, or restricting all cells to a common Borel subset of $K_1$.

On $K_1$ use the finite pushforward measure under $s$, restricted to this compact set. The finitely many atoms of the Boolean algebra generated by $\mathcal B_0$, lifted to $K_1$, contain compact subsets losing less than $\epsilon/2$ in total. Indeed on a compact metric space each proper open set is exhausted by the compact sets at distance at least $1/j$ from its complement. The sets approximable between a compact set and an open set with arbitrarily small mass difference are closed under complementation and countable unions.

For a union take summably small errors on the open supersets and use a finite union of inner compacts, truncating by continuity from below. This proves the asserted approximation for all Borel sets.

Distinct compact subsets just chosen for different atoms can be separated by a single grid. For each pair of their points there is a coordinate with positive separation, which persists with half that separation on a neighbourhood of the pair. Use compactness of the products for a finite list of coordinates and positive thresholds. Take the common real mesh sufficiently small and the finite precisions sufficiently large.

Restrict the cells to the union of the chosen compact subsets and pull them back by $s$. They miss mass at most $\epsilon$, and each belongs to a single atom. This proves all the required assertions downstairs, including zero error on the covered part.

For the sheet product take all slices of all sets in $\mathcal B_0$ as one finite list downstairs. Use the products of the resulting cells with individual sheets. The uncovered mass is unchanged. Each move takes a given sheet to exactly one target sheet, so \eqref{apd:incidence} still applies. The sets in $\mathcal B_0$ can involve all sheets, however many there are.
\end{proof}

For a fixed finite product of such quotients with componentwise translations the same result follows either by block diagonal embedding over the same number field or by the same compact and grid argument on a product of sections. One may also use just the Boolean algebra generated by rectangles. More generally, consider a probability joining of finitely many factors satisfying \eqref{apd:cells}, preserved by the actions.

For $r$ factors take uncovered mass at most $\epsilon/r$ in each marginal and use the product cells. A positive mass intersection projects to positive mass in each marginal, giving the product of the incidence bounds. For finitely many Boolean combinations of rectangles, collect all factor sets occurring and choose the individual fine errors less than $\xi/(1+N)$, where $N$ is the total number of factor occurrences.

A discrepancy on the covered product requires a discrepancy of at least one factor, so the union bound gives \eqref{apd:cells}. This last argument applies to the rectangle algebra, with no assertion of uniformity in the number of factors.

\section{Gaussian flags from entropy}\label{ape:gauss}

\sectionopening{In this section, we pass from the entropy estimates of Theorem~\ref{apc:entropyflags} to flags whose increments along independent chains of refinements are independent normal variables.}

Returning to Theorem~\ref{apc:entropyflags}, we construct flags with exactly specified joint distributions on each list of independent refinements of a finite probability space. The construction follows the Gaussian argument of \textit{constantterm} \cite{GLN}. A common shift presents a difficulty. The entropy theorem bounds distances between the flags but gives no useful uniform bound on their distances to zero.

We retain a growing family of interpolations while removing the shift. This will determine a joint normal law from the one-dimensional estimates.

Let $F$ be a rich tensor system over $k=\F_p$. Throughout this appendix assume that the conclusion of Theorem~\ref{apc:entropyflags} holds for every finite nonempty uniform probability space, with no restriction on the supports. In particular this holds for the systems of Theorem~\ref{apb:hard} and their rich extensions. We continue to use $H$ for a generating space of dimension one. The flags constructed here can have unbounded scores.

A \emph{square integrable flag} on $H$ consists of decreasing, $d_1$-left-continuous distinguished cuts $Y(t)$, with $\lim_{t\to-\infty}\delta Y(t)=1$ and $\lim_{t\to+\infty}\delta Y(t)=0$, whose score $u$, $\Pr(u\ge t)=\delta Y(t)$, satisfies $\mathbb E u^2<\infty$. Equivalently the cuts clipped to $[-D,D]$ have bounded second moments uniformly in $D$. The joint scores of any two such flags are defined by \eqref{apb:joint} with $a=1$.

Indeed clipping commutes with the joint laws of Lemma~\ref{apb:law}, as seen on upper thresholds. The nested grids there, enlarged to exhaust the line, determine finite scores almost surely by the two tail conditions. This gives the joint law and the equivalence of the two moment conditions by monotone convergence. Define the pairing $\langle Y,Y'\rangle$, norm and distance as before using these scores.

Clipping converges in mean square in every pair law, so the triangle inequality, separation by distance and the quadrilateral inequality extend. For separation, $d(Y,Y')=0$ gives equal scores almost surely, so $\delta(Y(t)\cap Y'(t))=\delta Y(t)=\delta Y'(t)$ for all $t\in\R$.

A representation of events of a probability law in a system assigns to each Borel set $D$ a distinguished idempotent $p_D$ of $H$, with
\begin{equation}\label{ape:events}
 p_{\rm full}=1,\qquad p_{D^c}=1-p_D,\qquad
 p_{D\cap E}=p_Dp_E,\qquad r(p_D)=\Pr(D).
\end{equation}
The idempotents commute, so $p_{D\cap E}H=p_DH\cap p_EH$ and $p_{D\cup E}H=p_DH+p_EH$. Splitting by the four atoms of $D,E$ gives $r(p_D-p_E)=\Pr(D\mathbin\triangle E)$ in every characteristic. Hence countable unions are represented by rank limits of finite unions, and $\Pr(D\mathbin\triangle E)=0$ implies $p_D=p_E$. A real square integrable function $u$ of the coordinates gives the flag $Y_u:t\mapsto p_{\{u\ge t\}}H$, and for two such functions $u,u'$
\[
 \langle Y_u,Y_{u'}\rangle=\mathbb E uu',\qquad d(Y_u,Y_{u'})^2=\mathbb E(u-u')^2 .
\]

\begin{theorem}\label{ape:single}
There is one embedding of $F$ into a rich tensor system with the following property for every nonempty finite uniform probability space $\Omega$. Each partition $P$ has a square integrable flag $Y_P$ in arity one. Take any finite family of chains of refinements
\[
   P_{i,0}\le\cdots\le P_{i,n_i},\qquad
   P_{i,0}\text{ trivial},\qquad
   H\left(\bigvee_i P_{i,n_i}\right)=\sum_i H(P_{i,n_i}),
\]
with base-two entropy. There is a representation of events of independent centred real normals $G_{ij}$ of variances $H(P_{i,j})-H(P_{i,j-1})$ for $1\le j\le n_i$, for which simultaneously
\begin{equation}\label{ape:g2}
   Y_{\bigvee_i P_{i,k_i}}(t)
        =p_{\{\sum_i\sum_{1\le j\le k_i}G_{ij}\ge t\}}H
                  \qquad(0\le k_i\le n_i,\ t\in\R).
\end{equation}
A normal of variance zero is the constant $0$. The flags $Y_P$ are fixed before the chains; only the representation of events depends on them.
\end{theorem}

We give the proof in stages, using one ultrafilter on the positive integers. The point is that $Y_P$ depends only on $P$, even when $P$ occurs in different chains.

\subsection{The entropy cubes}\label{ape:cubes}

\sectionopening{In this subsection, we apply Theorem~\ref{apc:entropyflags} to products of a finite probability space to obtain cubes of flags with squared edge lengths approximating entropy increments.}

Fix $\Omega$ and put $h=\log_2|\Omega|$. When $h=0$ use the constant zero score and represent the deterministic law by zero and the identity. Suppose $h>0$. Use all increments $e=(P,Q)$ with $P<Q$, of lengths $h_e=H(Q)-H(P)>0$. Call an ordered list $E=((P_k,Q_k))_{1\le k\le|E|}$ of increments full if
\[
 P_k\le Q_1\vee\cdots\vee Q_{k-1}\quad(1\le k\le|E|),\qquad
 \bigvee_kQ_k=\text{point partition},\qquad
 \sum_{e\in E} h_e=h .
\]

The initial join is trivial. If $W$ is the previous join, then $P\le W$ and
\[
 H(W\vee Q)-H(W)\le H(P\vee Q)-H(P)=h_e .
\]
Indeed, expanding the logarithms, the left side is the average over the cells of $W$ of the entropies of $Q$ there, which decreases under finer conditioning by concavity of $-t\log_2t$.

In a full list $\sum_{e\in E}h_e=h$ forces equality at every step; hence no increment repeats and there are only finitely many full lists. Every collection of chains as in the theorem concatenates into such a list after deleting zero increments and, if necessary, appending the step from the final join to the point partition; the displayed hypothesis of the theorem gives $\sum_{e\in E}h_e=h$.

Take $m$ independent copies of $\Omega$ and let $P^m$ be the partition of $\Omega^m$ by the $m$ cells of $P$ containing the coordinates. For every $e=(P,Q)$ define the partition $R_e$ of $\Omega^m$ by the ordinal $j$ of the $Q^m$-cell of a point inside its $P^m$-cell. Sort the cells inside each such fibre by decreasing conditional probability, starting at one and resolving ties once for all lists. Then
\begin{equation}\label{ape:ordinal}
 P^m\vee R_e=Q^m,\qquad
 m h_e\le H(R_e)\le m h_e+\log_2(1+m\log|\Omega|).
\end{equation}
Here the final unmarked logarithm is natural. The lower bound is $H(R_e)\ge H(P^m\vee R_e)-H(P^m)=mh_e$. The ordinal satisfies $j\le1/q$ for the conditional probability $q$ of the $Q^m$-cell of the point in its $P^m$-cell, so $\mathbb E\log_2 j\le m h_e$. With $p_j$ the probability of ordinal $j$, concavity gives
\[
 H(R_e)-\mathbb E\log_2 j=\mathbb E\log_2(1/(jp_j))
        \le\log_2\sum_{j=1}^{|\Omega|^m}j^{-1}.
\]
Since $\sum_{j=1}^{|\Omega|^m}j^{-1}\le1+\log|\Omega|^m=1+m\log|\Omega|$, this proves \eqref{ape:ordinal}.

In a full list write $R_A=\bigvee_{e\in A}R_e$ and $h(A)=\sum_{e\in A}h_e$ for $A\subseteq E$. Call $A$ admissible if $P\le\bigvee_{(P',Q')}Q'$ for each $(P,Q)\in A$, the join over the steps of $A$ preceding $(P,Q)$. For such a sublist, $R_A=\big(\bigvee_{(P,Q)\in A}Q\big)^m$ by induction using \eqref{ape:ordinal}. In particular $E$ and every union of initial segments of the chains above are admissible. For arbitrary $A$,
\[
            m^{-1}H(R_A)\longrightarrow h(A).
\]
The upper bound is subadditivity with \eqref{ape:ordinal}. The lower bound follows from $mh=H(R_E)\le H(R_A)+H(R_{E\setminus A})$ and the upper bound for $E\setminus A$.

Use Theorem~\ref{apc:entropyflags} on $\Omega^m$ with error $1/2$; finite flags of mean zero then serve with error one. Indeed, rounding all scores down to a common mesh $\delta$ and subtracting each mean moves each flag by at most $2\delta$. With $D$ the maximal pair distance before this change, the squared distances change by at most $(2D+4\delta)4\delta=8D\delta+16\delta^2<1/2$ for small $\delta$.

Divide the new scores by $\sqrt m$ and denote by $x_A$ the flag associated to $R_A$, suppressing $m$ and the list. Equal partitions give identical flags even across different lists. By \eqref{apc:entlower}--\eqref{apc:entupper} and $R_A\vee R_B=R_{A\cup B}$ we have
\[
 \liminf_m d(x_A,x_B)^2\ge h(A\mathbin\triangle B),
\]
with convergence to the bound for nested pairs. Apply \eqref{apb:quad} with diagonals $(A,B)$ and $(A\cap B,A\cup B)$. The four side squares sum in the limit to $2h(A\mathbin\triangle B)$ and the second diagonal square tends to $h(A\mathbin\triangle B)$, so $\limsup_m d(x_A,x_B)^2\le h(A\mathbin\triangle B)$.

Let $M$ be the midpoint of $x_\varnothing,x_E$, which is the same across lists. We have shown the first of the limits
\begin{equation}\label{ape:cube}
 d(x_A,x_B)^2\longrightarrow h(A\mathbin\triangle B),\qquad
 d(x_A,M)^2\longrightarrow h/4 .
\end{equation}
For the second, \eqref{apb:cn} gives $\limsup d(x_A,M)^2\le h/4$, and likewise for $x_{E\setminus A}$, while $d(x_A,x_{E\setminus A})\to\sqrt h$. By the triangle inequality both distances to $M$ tend to $\sqrt h/2$. All these flags, including $M$, have mean zero.

\subsection{Independent copies of all interpolations}\label{ape:central}

\sectionopening{In this subsection, we take independent copies of the flags of Section~\ref{ape:cubes} together with their iterated midpoints and estimate the distributions of the resulting scores.}

For each list include the vertices, $M$ and all iterated midpoints of the vertices of depth at most $m$. This finite family consists of finite flags of mean zero. By \eqref{apb:cn} a midpoint $w$ of $x,y$ satisfies $d(w,M)\le\max(d(x,M),d(y,M))$. Thus \eqref{ape:cube} and finiteness of the lists bound all distances to $M$, hence all pair distances, uniformly in $m$ and the expression.

We take normalized sums of independent copies without presupposing a joint law for the entire family. Two finite flags $x,y$ can be split simultaneously. In decreasing order in both scores, choose a complement in each $x(u)\cap y(v)$ to
\[
          \big(x(>u)\cap y(v)\big)+\big(x(u)\cap y(>v)\big).
\]
Here a strict cut of a finite flag is the cut immediately above the indicated level. Existence follows from Lemma~\ref{apc:complement}. The complements for scores at least $(u,v)$ sum to the intersection by downward induction. Their dimensions sum to its dimension by the double difference computation in Lemma~\ref{apb:law}, so the sums are direct. Thus the whole space is split with block dimensions equal to the pair probabilities.

Choose such splittings for all pairs. Take $\ell$ copies of the entire family on mutually disjoint countable supports by site permutations, including the splitting projections in the support choices. Replace each flag by the flag of $\ell^{-1/2}\sum_{j=1}^\ell u_j$, the normalized sum of the scores of its copies; explicitly its cut at $t$ is
\begin{equation}\label{ape:repeat}
    \sum_{\sum_j u_j\ge t\sqrt\ell}\ \bigcap_{j=1}^\ell x_j(u_j),
\end{equation}
where $x_j$ is its $j$-th copy and $u_j$ runs over the scores of $x_j$. To evaluate this for any pair, use its particular splittings. The projections from different copies commute and products of projections across copies have ranks the products of the ranks by \eqref{apb:product} and the operator rule of Section~\ref{apd:actions}. Expanding the product of the decompositions of the identity gives a direct sum of joint blocks.

Formula~\eqref{ape:repeat} selects exactly the blocks with $\ell^{-1/2}\sum_j u_j\ge t$. Hence after replacement each pair law is the law of $\ell^{-1/2}\sum_{j\le\ell}(a_j,b_j)$ for independent copies $(a_j,b_j)$ of the original pair of scores; this holds for every pair since \eqref{ape:repeat} does not involve the splittings. By mean zero all distances are unchanged, and midpoint identities persist by uniqueness in \eqref{apb:cn}.

At stage $m$ choose $\ell\ge m$ so large that $\|D\|_\infty/\sqrt\ell\le1/m$ for every pair score difference $D$ before this replacement. Put $\sigma^2=\mathbb E D^2$ and $D'=\ell^{-1/2}\sum_{j=1}^\ell D_j$ for the new difference in law. Then
\begin{align}
 \mathbb E(D')^4
   &=\ell^{-1}\mathbb E D^4+3(1-\ell^{-1})\sigma^4
              \le \sigma^2/m^2+3\sigma^4, \label{ape:fourth}\\
 \mathbb E e^{isD'}
   &=\left(1-\frac{s^2\sigma^2}{2\ell}
           +O\left(\frac{|s|^3\sigma^2}{m\ell}\right)\right)^\ell
       =e^{-s^2\sigma^2/2}+o(1)\qquad(s\in\R\text{ fixed}).
       \label{ape:cf}
\end{align}
Only quadruples with one index four times or two indices twice survive in the fourth power. For the characteristic function the cubic remainder of the exponential is bounded by $|s|^3\mathbb E|D|^3/(6\ell^{3/2})$ before raising to the $\ell$-th power. The final estimate follows by expanding the logarithm near one, uniformly for the family since the variances are bounded. From now on $x_A,M$ and the expressions denote the replaced flags.

\subsection{Removing the common shift}\label{ape:grade}

\sectionopening{In this subsection, we estimate the change in distance between opposite vertices of the cubes of Section~\ref{ape:cubes} when we remove the common shift by passing to the associated graded spaces.}

A grading along $M$ is a contraction, so without further estimates the complementary vertices could approach each other. We estimate the loss through the degrees of the cuts of $M$.

For a complementary pair $x=x_A$, $y=x_{E\setminus A}$ in any list, write $w$ for its midpoint, using the same letter for its score inside expectations. Put
\begin{align*}
 L_t(U)&=\tfrac12(\deg_x U+\deg_y U)-t\delta U,\\
 \Delta_{x,y}(t)&=\mathbb E(w-t)_+-L_t(M(t)).
\end{align*}
For every distinguished $U$ the proof of Lemma~\ref{apb:metriclaw} gives
\[
 L_t(U)\le\deg_w U-t\delta U\le\mathbb E(w-t)_+ .
\]
Indeed $\deg_w U-t\delta U$ integrates $w-t$ against the score measure restricted to $U$, a submeasure of the full score measure (take the joint law with the indicator of $U$). Hence $\Delta_{x,y}\ge0$; it vanishes outside a bounded interval depending on $m$, and
\begin{equation}\label{ape:loss}
 \int_\R\Delta_{x,y}(t)\,dt
   =\frac12\left(\frac{d(x,M)^2+d(y,M)^2}{2}
                                     -\frac{d(x,y)^2}{4}\right).
\end{equation}
For the calculation choose $B$ greater than all absolute scores, so that $\int_{-B}^{B}\mathbb E(w-t)_+\,dt=\mathbb E(w+B)^2/2$. Formulas \eqref{apb:pair} and \eqref{apb:square} give $\langle x,M\rangle$ and $\langle y,M\rangle$ for the two integrated degrees and $(\|M\|^2-B^2)/2$ for the integral of $t\delta M(t)$. The means are zero and $\|w\|^2=(\|x\|^2+\|y\|^2)/2-d(x,y)^2/4$, giving \eqref{ape:loss}.

Let $a_m=\sum_{x,y}\int_\R\Delta_{x,y}(t)\,dt$, summed over all complementary pairs in all full lists. Then $a_m\to0$ by \eqref{ape:cube}. Put $\tau=\tau_m=\sqrt{a_m+1/m}$. Choose a grid $\mathcal T=\theta+\tau\mathbb Z$ so that
\begin{equation}\label{ape:offset}
        \sum_{x,y}\sum_{t\in\mathcal T}\Delta_{x,y}(t)
               \le a_m/\tau .
\end{equation}
This is possible since the left side has average $a_m/\tau$ over $\theta\in[0,\tau)$.

For each $t\in\mathcal T$ identify
\[
        L_t^0=M(t-\tau)/M(t)
\]
with a distinguished complement, so that $H=\bigoplus_{t\in\mathcal T}L_t^0$ with finitely many nonzero layers. Use this decomposition for the entire enlarged family: grade the cuts of each expression $x$ on the layers and subtract $t$ from its scores in layer $t$. Explicitly, with $\pi_t$ the projection on that layer from $M(t-\tau)$, set
\[
 z(x)(u)=\bigoplus_{t\in\mathcal T}
            \pi_t\big(x(t+u)\cap M(t-\tau)\big).
\]
Grading before the subtractions preserves the marginal law of every flag. Indeed the dimension of the graded cut at level $s$ in layer $t$ is
\[
         \delta(x(s)\cap M(t-\tau))-\delta(x(s)\cap M(t)),
\]
which telescopes in $t$. Since $\pi_t(X\cap X')\subseteq\pi_tX\cap\pi_tX'$, joint upper probabilities can only increase; with fixed marginals the double tail integral then increases weakly, so distances do not increase. Translating both scores equally on each layer preserves their difference and hence the sum of the squared distances weighted by layer masses.

The displayed difference shows more: if $(a,c)$ are the joint scores of $x$ and $M$, the score of $z(x)$ has the law of $a-t$, where $t\in\mathcal T$ is the \emph{strictly} next grid point above $c$, so that $c\in[t-\tau,t)$. It follows that
\begin{align}
 d(z(x),z(y))&\le d(x,y), \qquad
 |\overline{z(x)}|\le \tau,\qquad
 \big|\|z(x)\|-d(x,M)\big|\le\tau,\label{ape:contract}\\
 \mathbb E e^{is z(x)}
        &=e^{-s^2d(x,M)^2/2}+o(1)
                            \qquad(s\in\R\text{ fixed}).\label{ape:normal}
\end{align}
The last assertion follows from \eqref{ape:cf} with additional error at most $|s|\tau$. The scores have uniformly bounded fourth moments by \eqref{ape:fourth} and the rounding bound.

For a complementary pair and arbitrary real $u,v$ with $u+v>0$ we have
\begin{equation}\label{ape:opposite}
 (u+v)\,\delta\big(z(x)(u)\cap z(y)(v)\big)
                     \le 2a_m/\tau .
\end{equation}
In layer $t$ let $U$ be the inverse image of that layer's intersection under $\pi_t$. Then $M(t)\subseteq U\subseteq M(t-\tau)$, and
\[
       \deg_x U-\deg_x M(t)
                 \ge (t+u)\big(\delta U-\delta M(t)\big).
\]
Indeed the left side is the degree of the induced flag on $U/M(t)$, whose cut dimensions at $s$ are $\delta(x(s)\cap U)-\delta(x(s)\cap M(t))$. The cut at $t+u$ is full since $\pi_tU\subseteq\pi_t(x(t+u)\cap M(t-\tau))$ and $\ker\pi_t=M(t)\subseteq U$. Using $t+v$ for $y$ gives
\[
 \Delta_{x,y}(t)\ge L_t(U)-L_t(M(t))
      \ge \tfrac12(u+v)\big(\delta U-\delta M(t)\big).
\]
Here $\delta U-\delta M(t)$ is the dimension of the layer's intersection; sum over $t\in\mathcal T$ and apply \eqref{ape:offset}.

\subsection{Limit cuts and pair laws}\label{ape:limits}

\sectionopening{In this subsection, we use Theorem~\ref{apd:family} to take limits of the graded cuts of Section~\ref{ape:grade} and determine the joint law of each pair of limiting scores.}

Take a free ultrafilter $\mathcal U$ on the positive integers. Apply Theorem~\ref{apd:family} to the constant system $F$ and identity embeddings. In its construction use $j$ for the embedding of $F$, and use the relabeling for $\Psi$ to take limits of the graded cuts: at each $m$ relabel all sites by the injection $s\mapsto(s_0,s)$ into one fixed block.

For any sequence of distinguished spaces $U_m$ of the same arity we can then take the class $[U_m]$ of the relabeled spaces, supported on the single new site $s_0$. By Lemma~\ref{apb:ultra}, $[U_m\cap U'_m]=[U_m]\cap[U'_m]$, $[U_m+U'_m]=[U_m]+[U'_m]$, inclusions are preserved and $\delta[U_m]=\lim_{\mathcal U}\delta U_m$. This construction works in one rich extension for all the finite sets, taking one representative of each cardinality and then transporting partitions by bijections. No equivariance of this second operation is required.

For each fixed formal expression $T$ in a given list, write $x_T$ for its value before grading and $z_m=z(x_T)$ after grading. Ignore any finite initial segment where $T$ was absent. In the extension set
\begin{equation}\label{ape:close}
 Z_T(t)=\bigcap_{\mathbb Q\ni q<t}[z_m(q)] .
\end{equation}
This is the decreasing $d_1$-limit along any rational sequence $q_k\uparrow t$: it is Cauchy by monotonicity of dimensions, and by continuity of intersection it is the greatest distinguished lower bound, independent of the sequence; left continuity follows likewise. The direction matters even for the scores $-1/m$: their cuts at $0$ vanish, whereas the limiting score has full cut at $0$.

For any two expressions take nested finite grids of rational thresholds exhausting the rationals, of growing extent and vanishing mesh on bounded intervals. The joint bin probabilities at each grid have ultralimits which are consistent under refinement, since only finite sums are involved. Realize them by successive subdivisions of the unit interval, disregarding the countably many subdivision endpoints.

The supremum of the passed thresholds in each coordinate is a finite real score almost surely. Indeed $\Pr(|u|>D)=O(D^{-4})$ for each score $u$, by evaluating the cuts at rational thresholds and using the uniform fourth moment bound in Section~\ref{ape:grade}. For $u,v\in\R$ the event $\{\text{first score}\ge u,\ \text{second score}\ge v\}$ is the decreasing intersection of the corresponding joint events at rational levels increasing to $u,v$, so its probability is $\delta(Z_T(u)\cap Z_{T'}(v))$ for the cuts \eqref{ape:close} of the two expressions $T,T'$. This proves the tail conditions and identifies the pair law even at atoms.

Expectations of bounded continuous functions of the two scores pass to the ultralimit by uniform approximation on fine bins in a fixed square, including their boundaries, and the tail bound outside it. Applied to $|u|^4\wedge R$ with $R\to\infty$ by monotone convergence, this gives the same fourth moment bound for the limiting scores. Clipping $u$ to $[-D,D]$ gives squared $L^2$ error
\[
             \mathbb E (|u|-D)_+^2\le D^{-2}\mathbb E |u|^4 .
\]
Thus the flags are square integrable. Cauchy--Schwarz applied to the errors of clipping gives convergence of the means, pairings, squared norms and squared distances along $\mathcal U$.

Consequently \eqref{ape:contract} and \eqref{ape:normal} give for every expression, with $Z_T$ also denoting its score in expectations,
\begin{equation}\label{ape:char}
  \overline{Z_T}=0,\qquad
  \mathbb E e^{is Z_T}=\exp(-s^2\|Z_T\|^2/2)
                           \qquad(s\in\R).
\end{equation}
For vertices in a fixed full list we obtain
\begin{equation}\label{ape:boxes}
         \|Z_A\|^2=h/4,\qquad d(Z_A,Z_B)^2\le h(A\mathbin\triangle B).
\end{equation}
In the pair law of complementary vertices $Z_A,Z_{E\setminus A}$ we have $Z_A+Z_{E\setminus A}\le0$ almost surely. Indeed by \eqref{ape:opposite}, applied in \eqref{ape:close} at slightly lower rational levels still having positive sum, $\Pr(Z_A\ge q,\ Z_{E\setminus A}\ge q')=0$ for rational $q,q'$ with $q+q'>0$; take the countable union. Since both means are zero, $Z_A+Z_{E\setminus A}=0$ almost surely.

\subsection{Splitting every vertex of a list}\label{ape:split}

\sectionopening{In this subsection, we use the complementary pairs of Section~\ref{ape:limits} to split the cuts at all vertices of a fixed cube simultaneously.}

It remains to show that all the pair laws in a fixed full list can be realized simultaneously. Write $x=Z_A$, $x^-=Z_{E\setminus A}$ and $y=Z_B$. Let $x^-(>a)$ denote the increasing rank limit of cuts at levels decreasing strictly to $a$. By the complementary pair law we have
\[
                  H=x(s)\oplus x^-(>-s) \qquad(s\in\R),
\]
since $x(s)\cap x^-(>-s)=0$ and $\delta x(s)+\delta x^-(>-s)=1$. Write $\mathbf1_U$ for the indicator flag of $U$. For each distinguished $U\subseteq H$ we obtain
\begin{align}
 \langle x,\mathbf1_U\rangle+\langle x^-,\mathbf1_U\rangle
   &=-\int_\R C(s,U)\,ds\le0,\label{ape:jointdef}\\
 C(s,U)&=\delta U-\delta(x(s)\cap U)-\delta(x^-(>-s)\cap U).\notag
\end{align}
Here $C\ge0$ by directness. For the identity write a score $a$ as $\int_\R(\mathbf1_{a\ge s}-\mathbf1_{s<0})\,ds$ in each pair law with the indicator, and reverse the variable in the second integral. The subtractions combine to subtract $\delta U$ almost everywhere, and strict and closed cuts differ in dimension at at most countably many thresholds. The signed integrals converge absolutely since the scores are integrable.

Integrating \eqref{ape:jointdef} at $U=y(t)$ in $t$ gives $\langle x,y\rangle+\langle x^-,y\rangle$ on the left. Indeed for the first term we can subtract $\mathbf1_{t<0}\overline x=0$, after which the integral of the absolute value is at most $\mathbb E|ab|<\infty$ (Cauchy--Schwarz) in the pair law of the scores $a,b$ of $x,y$; the second term is treated in the same way.

The function $C(s,y(t))$ is measurable by approximation of $s,t$ by dyadics from below. The use of a strict cut in the reversed parameter gives continuity in precisely this direction.

On the other hand \eqref{ape:boxes} gives
\[
 \langle x,y\rangle\ge h/4-h(A\mathbin\triangle B)/2,\qquad
 \langle x^-,y\rangle\ge -h/4+h(A\mathbin\triangle B)/2.
\]
The lower bounds sum to zero, forcing equality in both, and thus
\begin{equation}\label{ape:gram}
       \langle Z_A,Z_B\rangle=h/4-h(A\mathbin\triangle B)/2 .
\end{equation}
Moreover $C(s,y(t))=0$ for almost every $(s,t)$, hence for all $(s,t)$ by approximation from below within this full-measure set and the same one-sided continuity.

Thus $y(t)=(y(t)\cap x(s))\oplus(y(t)\cap x^-(>-s))$, the dimensions adding to $\delta y(t)$. Projection $p$ onto $x(s)$ along $x^-(>-s)$ therefore preserves all vertex cuts and, by passage to limits, all strict cuts. Hence its graph $\{(v,v):v\in\im p\}+\big(\ker p\times\{0\}\big)$ is distinguished. These projections commute since each preserves the image and kernel of every other.

Enumerate the projections at rational thresholds over the finitely many vertices as $p_1,p_2,\ldots$. A pattern $\epsilon\in\{0,1\}^n$ on an initial segment has probability
\[
 r\Big(\prod_{k\le n}\big(\epsilon_kp_k+(1-\epsilon_k)(1-p_k)\big)\Big).
\] These numbers add to one because the products split the identity, and they refine consistently by the same argument.

Successive subdivisions of the unit interval realize the corresponding countable sequence of events. Almost surely the events for each vertex are nested, since the image inclusions give zero probability to any violation. Their thresholds again determine finite scores $S_A$ by the tails. At a rational level $q$ the event itself agrees almost surely with the closed event $\{S_A\ge q\}$, since it implies all events at lower levels and the dimensions are left continuous.

Finite Boolean combinations of these events give projections satisfying \eqref{ape:events}. By the symmetric difference formula, equality almost surely gives equal projections. Events approximable in symmetric difference by these combinations form a sigma algebra, since countable unions can first be truncated to finite unions. The events at rational levels generate the Borel sets of the score vector, so every Borel event is approximable.

The operator ring is complete in rank distance by Section~\ref{apd:actions}, and sums and products are continuous. Taking limits of the projections gives a representation of all events satisfying \eqref{ape:events}. Images converge as well, since for maps $f,g$ we have $f\ker(f-g)=g\ker(f-g)$ and $\delta\big(\im f/f\ker(f-g)\big),\ \delta\big(\im g/g\ker(f-g)\big)\le r(f-g)$.

Therefore $p_{\{S_A\ge t\}}H=Z_A(t)$ for all $t\in\R$, by approximation from below. All operations, including the rank limits, preserve the support $\{s_0\}$ used in Section~\ref{ape:limits}.

The scores $S_A$ now belong to one real $L^2$ space. Their Gram matrix \eqref{ape:gram} is that of the vectors
\[
             v_A=\sum_{e\in E}(\mathbf1_{e\in A}-1/2)b_e ,
       \qquad (b_e,b_f)=h_e\mathbf1_{e=f}.
\]
The rule $v_A\mapsto S_A$ extends to a linear isometry of their span because each relation has squared norm zero on both sides. Thus with $G_e=S_{\{e\}}-S_\varnothing$, the image of $b_e$, we have
\begin{equation}\label{ape:coordinates}
 S_A=\sum_{e\in E}(\mathbf1_{e\in A}-1/2)G_e
     \quad\text{almost surely},\qquad
 \mathbb E G_eG_f=h_e\mathbf1_{e=f}.
\end{equation}

\subsection{Joint normality}\label{ape:joint}

\sectionopening{In this subsection, we use the iterated midpoints of Section~\ref{ape:central} to prove joint normality of the increments obtained in Section~\ref{ape:split}.}

Knowing \eqref{ape:char} only for vertices would be insufficient. For instance let $U$ be standard normal, $\varepsilon$ an independent uniform sign and $V=\varepsilon U$. Set $G_1=U+V$, $G_2=U-V$. Then $\operatorname{Var}G_1=\operatorname{Var}G_2=2$ and $\mathbb E G_1G_2=0$. The four scores in \eqref{ape:coordinates} are $\pm U,\pm V$, all normal, although $G_1G_2=0$ almost surely. We use the whole family of midpoint expressions.

In any event representation, the flag of the arithmetic mean of two square integrable functions is their unique midpoint among all square integrable flags. Indeed truncate and round the functions on finite grids. For the resulting functions the common Boolean atoms split both flags, so the arithmetic midpoint agrees with the midpoint of Lemma~\ref{apb:metriclaw}.

Inequality \eqref{apb:cn} for this midpoint holds against any square integrable comparison flag by first clipping the latter. Taking $L^2$ limits of the functions and their means gives distance limits of the flags, so the inequality persists. Any flag at distance at most half the separation from each endpoint must then be at distance zero from this arithmetic midpoint, proving uniqueness.

Write $S_T$ for a midpoint expression evaluated by arithmetic means on the joint scores. We claim that for every expression and pair of expressions in this list,
\begin{equation}\label{ape:preserve}
 Z_T=\text{flag of }S_T,\qquad
       \lim_{\mathcal U} d(x_T,x_U)^2=\mathbb E(S_T-S_U)^2 .
\end{equation}
At height zero this follows from the representation of the vertices, \eqref{ape:cube} and \eqref{ape:gram}. Suppose the assertions hold through height $j$. For a new midpoint $T$ with parents $R,S$ of heights at most $j$, contraction gives
\[
 d(Z_T,Z_R)\le\tfrac12\lim_{\mathcal U}d(x_R,x_S)
             =\tfrac12 d(Z_R,Z_S)
\]
and likewise for $Z_S$. The uniqueness just proved gives the first assertion at height $j+1$.

For the second assertion, contraction gives the lower bound on the ungraded distances. For a new $T$ and an old $U$ the upper bound follows by applying \eqref{apb:cn} before grading and using the induction hypothesis, giving
\begin{align*}
 \lim_{\mathcal U} d(x_T,x_U)^2
     &\le\tfrac12\mathbb E(S_R-S_U)^2+\tfrac12\mathbb E(S_S-S_U)^2
                            -\tfrac14\mathbb E(S_R-S_S)^2\\
     &=\mathbb E(S_T-S_U)^2 .
\end{align*}
If both $T$ and $U$ are new, apply the same inequality using the old-to-new comparisons just established. This proves \eqref{ape:preserve} by induction; the upper bound before grading is needed at every step to control the distances to the next pair of parents.

By \eqref{ape:char}, $\mathbb E e^{isS_T}=\exp(-s^2\mathbb E S_T^2/2)$ for every $T$ and $s\in\R$. Equal-weight averages of $2^j$ vertices, with repetition, are midpoint expressions. In the $G_e$ coordinates of \eqref{ape:coordinates} the coefficient vectors of these averages are dense in $[-1/2,1/2]^E$. Indeed, for $c\in[-1/2,1/2]^E$ take independent Bernoulli variables $\epsilon_e$ with $\mathbb E\epsilon_e=c_e+1/2$; the weights $\Pr(\{e:\epsilon_e=1\}=A)$ exhibit $c$ as a convex combination of the vertex coefficient vectors. Approximate those weights by dyadic weights of total one by rounding down all but one and assigning the remainder to it. The scores vary continuously in $L^2$ under changes in coefficients, so $|e^{iu}-e^{iv}|\le|u-v|$ extends the characteristic formula to this whole box. Scaling and \eqref{ape:coordinates} give
\begin{equation}\label{ape:fourier}
 \mathbb E\exp\Big(i\sum_e t_eG_e\Big)
             =\exp\Big(-\tfrac12\sum_e h_e t_e^2\Big)
                       \qquad(t\in\R^E).
\end{equation}

For completeness \eqref{ape:fourier} identifies the law as that of independent centred normals of variances $h_e$. Squaring the integral and using polar coordinates normalizes the standard density $(2\pi)^{-1/2}e^{-u^2/2}$. Integration by parts gives $\varphi'(t)=-t\varphi(t)$ for its characteristic function and hence the stated formula after scaling and taking products. For uniqueness, convolve each of two laws in dimension $d$ having the same characteristic function with the density
\[
 (2\pi\eta^2)^{-d/2}e^{-|u|^2/(2\eta^2)}
  =(2\pi)^{-d}\int_{\R^d}e^{-it\cdot u-\eta^2|t|^2/2}\,dt
           \qquad(\eta>0).
\]
This identity follows from the same calculation. Absolute integrability allows exchange of integrals, so the resulting densities agree. Sending $\eta$ to zero gives agreement on bounded continuous functions by dominated convergence, by adding $\eta$ times an independent standard normal vector. Continuous distance cutoffs then give agreement on closed sets, hence by inclusion-exclusion on their finite Boolean combinations and by approximation in the sum of the two measures on all Borel sets.

\subsection{A common assignment}\label{ape:assignment}

\sectionopening{In this subsection, we show that the Gaussian sums in Theorem~\ref{ape:single} determine the same flag for a partition in every chain in which it occurs.}

The cut of a positively weighted sum of jointly represented scores is intrinsic to the cuts of the summands: for $S=\sum_ic_iS_i$ with $c_i>0$,
\[
 \{S>t\}=\bigcup_{(q_i)_i\text{ rational},\ \sum_ic_iq_i>t}\ \bigcap_i\{S_i\ge q_i\}.
\] The images are therefore determined by finite intersections, finite sums and increasing rank limits.

Closed upper events follow from $\{S\ge t\}=\bigcap_{\mathbb Q\ni s<t}\{S>s\}$. This determines the image, not a projection onto it.

\begin{proof}[Conclusion of the proof of Theorem~\ref{ape:single}]
Every partition $P$ occurs as the join for some admissible sublist $A$ of a full list $E$, by starting with the step to $P$ and then refining to points, omitting trivial steps. The corresponding $Z_A$ depends only on $P$. Indeed the partition on $\Omega^m$ was $P^m$ for every $m$ and all subsequent operations were common to all lists, including \eqref{ape:repeat}, the choice of grid and complements, and \eqref{ape:close}. Likewise $Z_E$ is common to all lists. Define $Y_P$ by the score
\[
               S_A+S_E=\sum_{e\in A}G_e ,
\]
using \eqref{ape:coordinates}. By the positive sum argument the flag is independent of the choices. For the chains in the theorem use their concatenation and any required final step to points, as in Section~\ref{ape:cubes}. All the unions of initial segments are admissible. Pull back the Borel events for the required normal coordinates under the map from the vector of vertex scores to those coordinates, forgetting the final step if added and inserting deterministic zeros for deleted steps.

The result satisfies \eqref{ape:events} and \eqref{ape:g2} by \eqref{ape:fourier} and the displayed formula. All flags and event projections for this $\Omega$ can be supported on $s_0$.
\end{proof}

\subsection{Signed scores and sets of increments}\label{ape:signed}

\sectionopening{In this subsection, we extend the construction of Theorem~\ref{ape:single} to sets of increments and represent a sum and its negative by complementary choices of increments.}

We also need a stronger compatibility later. Allow a step $e=(P,Q)$ with arbitrary second partition and put
\[
            \widehat e=(P,P\vee Q),\qquad h_e=H(P\vee Q)-H(P).
\]
Say a set of steps \emph{builds} $D$ if it equals $\{e_1,\ldots,e_r\}$ for a sequence of insertions $e_k=(P_k,Q_k)$, a \emph{building order}, and partitions $W_k$ with
\[
 W_0\text{ trivial},\qquad P_k\le W_{k-1},\qquad W_k=W_{k-1}\vee Q_k\quad(1\le k\le r),\qquad W_r=D;
\]
reinsertions $e_k=e_{k'}$ are allowed. Call a finite indexed family $(e_i)_{i\in I}$ a \emph{decomposition} of $D$ if $\{e_i:i\in I\}$ builds $D$ and $\sum_{i\in I}h_{e_i}=H(D)$.

\begin{proposition}\label{ape:frame}
In the same extension one can assign two flags $Y^+(A),Y^-(A)$ to each set of steps, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item If $A,B$ build the same partition, then for every set $C$
\[
             Y^\pm(C\cup A)=Y^\pm(C\cup B).
\]
For $A$ building $D$ one has $Y^+(A)=Y_D$.
\item For every such decomposition of the point partition there is a representation of events for independent centred normals $G_i$ of variances $h_{e_i}$ in which, simultaneously for $J\subseteq I$,
\begin{equation}\label{ape:bothsign}
 Y^+(\{e_i:i\in J\})=\text{flag of }\sum_{i\in J}G_i,\qquad
 Y^-(\{e_i:i\notin J\})=\text{flag of }-\sum_{i\in J}G_i.
\end{equation}
\end{enumerate}
All these flags and projections may be taken on the same site $s_0$.
\end{proposition}

\begin{proof}
When $h=0$ all scores may be taken zero. Otherwise let $R_m(A)$ be the join on $\Omega^m$ of the partitions $R_{\widehat e}$ of \eqref{ape:ordinal} for all $e\in A$, with the trivial partition when $h_e=0$. If $A$ builds $D$, then $R_m(A)=D^m$ by induction, since at each insertion the first partition is already determined. Hence $R_m(C\cup A)=R_m(C\cup B)$ for two such $A,B$ and every set $C$.

Define the two flags as functions of the sequence $(R_m(A))_{m\ge1}$. If this sequence is the one for a subset $B$ of some full strict list $E$, possibly an inadmissible subset, use the flags of
\[
             S_B+S_E,\qquad S_B+S_\varnothing ,
\]
respectively. As before $Z_B$ depends only on the sequence, the extreme flags are common and both sums have positive coefficients on the vertices. This gives a well-defined rule on such sequences. Assign two zero-score flags on all other sequences. Every sequence $D^m$ is covered by the first rule, proving (i).

For (ii), remove repeated insertions from a building order of the range, since they leave the current partition unchanged. Each increase in entropy is at most the weight of that step by the conditioning argument of Section~\ref{ape:cubes}. Summing gives
\[
          h\le \sum_{e\in\{e_i:i\in I\}} h_e
             \le\sum_{i\in I}h_{e_i}=h .
\]
Every increase equals its weight and no positive-weight step occurs twice among the indices. Two positive-weight steps cannot have the same $\widehat e$ either, because the second would give zero increase. Drop zero steps and replace the rest by $\widehat e$ in this order. This gives a full strict list in bijection with the positive-weight indices.

In its event representation insert zeros for the remaining indices. If $B$ corresponds to the positive indices in $J$, then $S_B+S_E=\sum_{i\in J}G_i$ and $S_{E\setminus B}+S_\varnothing=-\sum_{i\in J}G_i$ by \eqref{ape:coordinates}. This proves \eqref{ape:bothsign}, including repetitions of zero steps on the two sides.
\end{proof}

\subsection{Locality on a product}\label{ape:local}

\sectionopening{In this subsection, we refine Theorem~\ref{ape:single} on a product space so that the flag of a partition is supported on the sites of the coordinates that determine it.}

Theorem~\ref{ape:single} concerns all partitions of a single space at once. For a product we want every partition that does not depend on a coordinate to have a flag independent of the corresponding site, even if that partition mixes the other coordinates.

\begin{theorem}\label{ape:product}
In a further rich extension, common to all nonempty finite uniform spaces $\Omega_i$ and finite index sets $I$, the conclusion of Theorem~\ref{ape:single} holds on $\prod_{i\in I}\Omega_i$ with the following additional property. There are distinct sites $s_i$, $i\in I$, such that if $P$ is determined by the coordinates in $J\subseteq I$, each cut of $Y_P$ is supported on $\{s_i:i\in J\}$. The assertion holds for all such $J$ with the same assignment of flags.
\end{theorem}

Here we may choose new flags in the extension. The proof uses the signed vertex construction and an extremal argument for ranks. The additional ingredient in the Gaussian construction is that some projections agree, even though equality of flags alone gives only equality of images.

\begin{lemma}\label{ape:completion}
Fix a total product space and use Proposition~\ref{ape:frame} on it. On a subproduct take a decomposition $D$ of its point partition and pull its steps back by the coordinate projection. Complete it by any decomposition $D'$ pulled back from the complementary product and building the point partition there. The event projections for the vector $(G_i)_{i\in D}$ are independent of the completion and of the representation in \eqref{ape:bothsign}.

For decompositions on pairwise disjoint subproducts these marginal projections commute with one another, and the ranks of products of one projection from each decomposition are products of their ranks.
\end{lemma}

\begin{proof}
The concatenation is a decomposition of the point partition of the whole product because the two coordinate systems are independent and together determine the point. For indices $A$ in $D$ write $D[A]$ for the set of their pulled back steps, $D[A^c]$ for the set on the complementary indices within $D$, and $[D']$ for the set of completion steps. By \eqref{ape:bothsign} the projection for $\sum_{i\in A}G_i\ge t$ has image and kernel
\[
         Y^+(D[A])(t),\qquad
         Y^-(D[A^c]\cup[D'])(>-t),
\]
respectively. The second formula uses the strict cut for the complementary event. Every $[D']$ builds the same partition of the total product, so Proposition~\ref{ape:frame}(i) fixes the kernel even when $D[A^c]$ itself builds no partition. The image and kernel determine the projection. Applying this to singletons and rational thresholds then using finite Boolean operations and approximation in rank proves independence of completion for all Borel events. Empty decompositions use only zero and the identity.

For several disjoint subproducts put all the decompositions together to obtain a decomposition of the total point partition, adding a decomposition of any unused coordinates. For each chosen subproduct the other decompositions together form a completion. The first assertion identifies the marginal projections with the prescribed ones. They now belong to one event representation of independent normal variables. This proves the commutation and product identities.
\end{proof}

\subsubsection{A simultaneous family of operators}\label{ape:family}

Use $S=\R$ for the site set, and write $F_*$ for the extension used in Section~\ref{ape:limits}, $B_*=\End_{\mathcal S(F_*)}H$ for its operator ring. The strengthened exchange conclusion of Theorem~\ref{apd:family} applies here. In particular the relabeling of any given finite set of operators by a permutation of sites is implemented by simultaneous conjugation by a distinguished automorphism, by applying that conclusion to their graphs.

Use types $i=(n,j)$ with $n,j$ positive integers, with value set $\Omega_i=\{1,\ldots,n\}$. The extra index allows arbitrary repetitions of a value set. An event index $e=(J,a,D,U)$ consists of a finite set of types $J$, a placement $a:J\to S$, a full strict list $D$ on the product of their value sets and a Borel event $U$ of its independent normal coordinates.

Let $p_e=\Pr(U)$; its indicated support is $a(J)$. A site permutation $\sigma$ acts by $\sigma e=(J,\sigma\circ a,D,U)$. A type $i$ placed by $a$ refers to the coordinate $(a(i),i)$, so different types remain different coordinates even at the same site. Equality of the partitions determined by different placements can be checked on the product over the union of the coordinates used. Adding unused coordinates preserves and reflects equality, by surjectivity of the forgetting map.

For the moment use ambient ranked systems over $k$ on a space $V$, with distinguished complements for all distinguished subspaces of powers of $V$, normalized by $\delta V=1$. No site action, tensor structure or completeness is required yet. We impose the following conditions on distinguished operators.
\begin{enumerate}[label=(\roman*)]
\item There is a unital ring map $u:B_*\to\End V$. It automatically preserves all rectangular matrix ranks by Proposition~\ref{apd:action}, since the split ambient category has length as in Section~\ref{apd:cat}.
\item For each fixed $J,a,D$ there are projections $q_e$ giving a representation \eqref{ape:events} of the indicated normal law. Suppose the events of $e,f$ are the closed upper events, at the same threshold, of the sums over admissible sublists, and those sublists determine the same partition. Require
\begin{equation}\label{ape:eqrange}
                 q_eq_f=q_f,\qquad q_fq_e=q_e .
\end{equation}
That is, $q_eV=q_fV$.

\item For any finite family of event indices with pairwise disjoint indicated supports the projections commute and $r\big(\prod_eq_e\big)=\prod_ep_e$.
\item There is a representation $\sigma\mapsto h_\sigma$ of the group of finitely supported permutations of $S$ by automorphisms of $V$, with $h_\sigma q_e h_\sigma^{-1}=q_{\sigma e}$. Both the $q_e$ and the $h_\sigma$ commute with $u(B_*)$.
\end{enumerate}

To establish existence, first restrict to a finite set $K$ of types and a finite set $N$ of sites, using the permutations supported in $N$. In $F_*$ make the construction of Sections~\ref{ape:cubes}--\ref{ape:assignment} on the product over all $(s,i)\in N\times K$ with $\Omega_i$ at that coordinate. For every placed list use the projections of Lemma~\ref{ape:completion}, giving (iii).

For an admissible sublist its pulled back steps are admissible in the full list on this total product. Their sum has the flag of the pulled back partition, by Section~\ref{ape:assignment}. Hence (ii) holds, including \eqref{ape:eqrange}. All projections so chosen have support in $\{s_0\}$. Use as $u$ relabeling by one injection $S\to S\setminus\{s_0\}$ as in Section~\ref{apd:actions}.

It is a unital homomorphism and its range commutes with all the projections. This choice works for the entire old ring since each individual operator has countable support.

Now take a direct sum of copies indexed by $\pi\in\operatorname{Sym}(N)$, dividing all dimensions by $|\operatorname{Sym}(N)|$. The distinguished spaces are those on the corresponding enlarged powers in $F_*$. Let $u$ act diagonally and on copy $\pi$ use the projection indexed by $\pi^{-1}e$ for $e$. Left translation of copies by $\sigma$ implements (iv), since the new block at $\pi$ is the one previously at $\sigma^{-1}\pi$.

All ranks and identities hold on this sum. The division concerns real dimensions and is valid also when $p$ divides the group order.

Take the limit of Lemma~\ref{apb:ultra} over the finite pairs $(K,N)$ ordered by inclusion, using an ultrafilter containing every upper tail. Give symbols outside the finite stage arbitrary operator values there. Operator graphs give operators in the limit by projection onto the source and intersection with the vertical subspace. Each required identity or rank condition involves finitely many operators and holds on a tail.

This includes all of \eqref{ape:events}, since it suffices to verify the indicated Boolean identities and the ranks. Complements still exist by taking sequences of complements. Thus there is an ambient realization of all four conditions. We shall use the same argument to take ultralimits of other ambient realizations.

\subsubsection{Equations and restriction}\label{ape:condition}

In any ambient realization call the kernel of a matrix with entries formed from $k$, $u(z)$ for $z\in B_*$, $q_e$ and $h_\sigma$ by addition and multiplication an \emph{elementary space}. For now retain as descriptions all coordinate projections of such kernels. These include the elementary spaces themselves. Sums, intersections and direct and inverse images by scalar matrices on the retained coordinates have descriptions of the same kind.

For example take disjoint sets of auxiliary variables for the two original systems, then impose equality of the retained coordinates for intersection or add a variable for their sum. Forgetting variables is again a projection. The indicated support of a description is the union of chosen countable supports of its old coefficients $z$, the indicated event supports and the sets of points moved by its permutations.

A permutation $\pi$ of $S$ relabels the coefficients by
\[
         u(z)\mapsto u(\pi z),\qquad q_e\mapsto q_{\pi e},
                 \qquad h_\sigma\mapsto h_{\pi\sigma\pi^{-1}} .
\]
For any finite collection of descriptions this is implemented by conjugation by $h_\tau u(r_0)$. Choose $\tau$ finitely supported agreeing with $\pi$ on the union of the finite event and permutation supports, by completing the prescribed injection to a permutation of the union of the source and target sets. For $r_0$ take an automorphism in $B_*$ implementing $\pi$ on the finitely many old operator graphs.

The claim follows from (iv). Furthermore if $\pi$ fixes a countable set pointwise, the finite completion can be taken to move no point there and the strengthened exchange in $F_*$ allows $r_0$ supported off it.

Consequently descriptions have invariant dimensions under relabeling, also for their sums and intersections. The permutation action on described spaces is independent of description by the distance formula, and the group law follows by relabeling coefficients. Injections of sites preserve the same dimensions by extending to permutations on the indicated countable supports.

Here a relabeled permutation acts trivially outside the image of an injection. In particular the indicated support is a support of the described space.

Fix a described subspace $X\subseteq V^b$ with indicated support $C$ and write $x=\delta X$, with $0<x<b$. Relabel every generator by a bijection $\xi:S\to S\setminus C$. The relabeled operators act diagonally on $V^b$ and preserve $X$. In fact each commutes with every coefficient of the description of $X$, using disjointness in $F_*$ for old coefficients and (iii)--(iv) for new ones. Hence it preserves solutions and their projections. For automorphisms this applies to the inverses as well.

We obtain two new ambient realizations by acting on $X$ and on $Q=V^b/X$, normalizing by $x$ and $b-x$ respectively. To see this, represent the quotient by a distinguished complement of $X$, using the projection onto that complement. Use inherited distinguished subspaces in the powers of $X$ and $Q$. Relative complements are obtained by intersecting ambient complements with those powers.

The equations between operators pass both to the restriction and to the quotient, including \eqref{ape:eqrange}. In particular (i) holds since both actions of the old ring are unital. It remains to prove the rank requirements for (ii) and (iii).

Let $P$ be a relabeled event projection or the product of finitely many for disjoint indicated supports, of prescribed rank $a\in[0,1]$. For any $m$ take $m$ copies with pairwise disjoint indicated supports off $C$, including the given one. Discard factors of empty indicated support, since their events are deterministic. A zero factor or an entirely empty support gives the assertion immediately.

The copies $P_1,\ldots,P_m$ commute, with $r(P_k)=a$ and $r(P_kP_{k'})=a^2$ for $k\ne k'$. Each has the same unnormalized rank $\rho$ on $X$ because an $h_\tau$ for a finite permutation supported off $C$ takes the first copy to any other by conjugation and preserves $X$.

Give each joint Boolean atom $D$ of $V^b$ probability $\delta D/b$. For $T=|\{k:P_k|_D=1\}|$ the pairwise ranks give $\mathbb ET=ma$ and $\operatorname{Var}T=ma(1-a)$. Since the projections preserve $X$, it splits over these atoms. Put $w(D)=\delta(X\cap D)/\delta D$ on nonnull atoms and zero otherwise. Then $0\le w\le1$, $\mathbb Ew=x/b$ and $\mathbb E(wT)=m\rho/b$. Hence
\[
             m|\rho-ax|=b|\mathbb E(w(T-ma))|
                              \le b\sqrt{ma(1-a)} .
\]
Thus $|\rho-ax|\le b\sqrt{a(1-a)/m}$ for every $m$, so $\rho=ax$. Since $P(V^b)\cap X=P(X)$ by idempotence, the induced idempotent on $Q$ has rank $ba-ax=a(b-x)$. Both normalized ranks are therefore $a$.

\subsubsection{Maximizing a finite sum of squares}\label{ape:max}

We give a finite optimization argument to arrange, in one complete ambient realization, that whenever $X\subseteq V^b$ and $Y\subseteq V^a$ have descriptions with disjoint indicated supports,
\begin{equation}\label{ape:array}
       \delta\big(X^a\cap Y^b\big)=\delta X\,\delta Y
\end{equation}
on the $a\times b$ array, with the two conditions imposed along the two directions.

For a finite list $\mathcal L$ of elementary matrix expressions choose an ambient realization maximizing
\[
                         \sum_{L\in\mathcal L}(\delta L)^2 ,
\]
where $L$ denotes the corresponding kernel. The sum is at most $\sum_{L\in\mathcal L}d_L^2$, with $d_L$ the number of columns of the matrix expression $L$. A maximum is attained by taking a free ultralimit of a sequence approaching the supremum, as at the end of Section~\ref{ape:family}. For set-theoretic precision the symbols and all finite lists form sets. For solutions of any given approximation one may first restrict to solutions of least set-theoretic rank, then apply choice to sets.

Fix $X$ with indicated support $C$ in this realization, $x=\delta X$, $0<x<b$. Use the two realizations of Section~\ref{ape:condition} for a bijection $\xi:S\to S\setminus C$. For $L\in\mathcal L$ with $d$ columns let $L^\xi$ denote the relabeled kernel in $V^d$, and $L_X,L_Q$ the kernels of the original expression in the two new realizations. With $\pi:V^b\to Q$ we have
\[
              L_X=(L^\xi)^b\cap X^d,\qquad
              L_Q\supseteq\pi^d\big((L^\xi)^b\big).
\]
Indeed imposing an equation on the restricted space gives precisely the intersection of the full solution space with that domain. Passing to the quotient takes solutions to solutions.

Put $\lambda=x/b$, $c=\delta L=\delta L^\xi$, $y=\delta L_X/x$ and $z=\delta L_Q/(b-x)$, with ambient dimensions in the numerators. Rank-nullity gives $\lambda y+(1-\lambda)z\ge c$. Since $c\ge0$,
\[
 0\le\lambda(y-c)^2+(1-\lambda)(z-c)^2
                   \le\lambda y^2+(1-\lambda)z^2-c^2 .
\]
Summed over $\mathcal L$ the right side is $\le0$, since both new systems compete in the same maximization; hence $y=z=c$ for every $L\in\mathcal L$. In particular the quotient inclusion has equality of dimensions, so
\begin{equation}\label{ape:quot}
                   L_Q=\pi^d\big((L^\xi)^b\big).
\end{equation}

Now take $Y=fL$ in $V^a$ with indicated support disjoint from $C$, where $f$ projects onto $a$ of the $d$ coordinates, and assume both $L$ and $L\cap\ker f$ are among the expressions of $\mathcal L$. The latter kernel is elementary by stacking the equations. Choose $\xi$ fixing the indicated support of this description pointwise, possible because removing two countable sets leaves the same cardinality. Thus $L^\xi=L$. Since the two coordinate projections commute, \eqref{ape:quot} gives
\[
                    \pi^a(Y^b)=fL_Q .
\]
Its dimension is $(b-x)\delta Y$, by subtracting the quotient kernel dimension for $L\cap\ker f$ from that for $L$. Hence $\delta(Y^b\cap\ker\pi^a)=b\,\delta Y-(b-x)\delta Y=x\,\delta Y$. This proves \eqref{ape:array} in this realization for each such $Y$ against every such $X$. The cases $x=0,b$ follow by strict rank. The maximization had to retain the auxiliary variables until the quotient identity \eqref{ape:quot} furnished lifts of entire solutions.

Finally take a rank limit over finite sets $\mathcal L$ of elementary expressions and positive integers $j$, using a maximizing realization for $\mathcal L$ at each index and an ultrafilter containing all tails in both variables. Each fixed pair of disjointly indicated descriptions satisfies \eqref{ape:array} on a tail because only two elementary expressions need to be included for the second description.

The dimensions and array operations pass to the limit. The extra integer index ensures completeness by Lemma~\ref{apb:ultra}. This proves the required simultaneous assertion.

\subsubsection{Closing the family of spaces}\label{ape:closefamily}

In the complete ambient system retain the $d_1$-closure of the described spaces in each arity. This is again a complete ranked system since the lattice and scalar operations are continuous. The site action on descriptions extends isometrically. Each retained space has a countable support, obtained by taking the union of the indicated supports of a sequence of approximations.

To prove \eqref{apb:product} for two retained spaces with given disjoint countable supports $C_1,C_2$, those unions might be too large. First move the extra sites of the first sequence, fixing $C_1$, to fresh sites avoiding both given sets and both unions. Then move the extra sites of the second sequence, fixing $C_2$, to fresh sites avoiding the two given sets and all sites of the modified first sequence.

Each move extends to a permutation since the sets being moved are countable. The two limits are unchanged and the sequences now have disjoint indicated supports. Formula \eqref{ape:array} passes to the limits, proving the product rule.

For the exchange condition, let $\pi$ fix a countable set $R$ and approximate a given retained space by a described space to distance less than $\epsilon/3$. The conjugating operator $h_\tau u(r_0)$ of Section~\ref{ape:condition} and its inverse have described graphs supported off $R$. Acting on all coordinates this operator carries the approximation exactly to its relabeling. Both maps are isometries, so the error on the original space is at most $2\epsilon/3$.

The map $u$ first gives an embedding on old subspaces in the split ambient system by the exact functor in Proposition~\ref{apd:action}. The image of each old subspace is described, being the image of the matrix obtained by applying $u$ to a projection. This is independent of the projection by the identities for equal images. The embedding preserves dimensions and all the lattice and scalar operations by exactness, and it is equivariant by relabeling the entries.

Hence it takes values in the retained system without requiring any splitting assertion about this system in advance. In particular the packings in Definition~\ref{apb:rich}(ii) carry over by their graphs. We have now verified every part of richness, with an embedding of $F_*$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{ape:product}]
Choose distinct types for the factors, bijections with their value sets and placements at distinct sites. Every projection $q_e$ has a described graph on its indicated support, so its image is retained on that support. For a partition $P$ on the total product take an admissible sublist of a full strict list realizing it and define $Y_P$ by the images of the projections for the closed upper events of its sum.

This gives a square integrable flag by (ii), independent of all choices of sublists by \eqref{ape:eqrange}. As in Section~\ref{ape:assignment}, concatenating the given chains, then completing and inserting zeros, gives the event representation and the identities \eqref{ape:g2}.

If $P$ is determined by a subset $J$ of the coordinates, take the induced partition on that smaller product and an admissible sublist for it there. The projections for the closed upper events of its sum have the same images by \eqref{ape:eqrange}, and these images are now supported on the sites of $J$. This applies to every determining subset, including the empty one with deterministic events. It proves the assertion without requiring an intersection rule for supports.
\end{proof}

\section{Finite approximations to a probability preserving action}\label{apf:tower}

\sectionopening{In this section, we use the Gaussian flags of Theorem~\ref{ape:product} to approximate a probability preserving action by operators that also distinguish the sets of a given finite partition.}

We now use the Gaussian flags to construct operator approximations for an action described by local coordinates. The main difficulty is to distinguish measurable sets while changing the approximating operators very little under the action. The argument, including the use of a common logarithmic grid below, is due to \textit{constantterm} \cite{GLN}. We give the construction in forward order, from partitions defined by digits to a sequence of finite families of operators.

\subsection{The approximation theorem}\label{apf:target}

\sectionopening{In this subsection, we reduce the sequential assertion of Theorem~\ref{apf:ex} to approximation on finitely many group elements and measurable sets.}

Let $\Gamma$ be a countable group acting by Borel automorphisms on a standard Borel probability space $(\Omega,\mu)$ and preserving $\mu$. Assume there is a countable group $G$ and a measurable cocycle $a:\Gamma\times\Omega\to G$, with
\begin{equation}\label{apf:coc}
          a(\gamma\lambda,\omega)
            =a(\gamma,\lambda\omega)a(\lambda,\omega)
\end{equation}
pointwise. For each place $v$ of $\mathbb Q$ suppose we have a finite-dimensional Borel column $u_v:\Omega\to\mathbb Q_v^{d_v}$, where $\mathbb Q_\infty=\R$, and a representation $g\mapsto A_{g,v}$ by invertible rational matrices of size $d_v$, satisfying
\begin{equation}\label{apf:coords}
                 u_v(\gamma\omega)=A_{a(\gamma,\omega),v}u_v(\omega).
\end{equation}
Assume $\omega\mapsto(u_v(\omega))_v$ is injective; $d_v=0$ is permitted. We need only finitely many places for any one approximation, so no uniform condition on denominators across the places is needed here.

Take a rich tensor system $F$ in characteristic $p$ with the conclusion of Theorem~\ref{ape:product} available inside it. By the preceding appendices we can arrange this in a rich extension of a wide system. Use $H$ for the generating space and $B$ for its operator ring. Write $r$ for operator rank, and call a map simple if it is measurable with finite range given the discrete sigma algebra.

A \emph{rank function} $\nu$ on a ring is nonnegative, zero at zero, subadditive and satisfies $\nu(xy)\le\min(\nu(x),\nu(y))$. We impose no normalization at one. Say that $(R,N)$ admits \emph{commuting matrix rings} if for any finite subset of $R$ and $\xi>0$ there is a unital homomorphism $M_l(\mathbb Z)\to R$ for some $l\ge1$, with image commuting with that subset and $N(e)\le\xi$ for the image $e$ of the last diagonal unit.

\begin{definition}\label{apf:stage}
Given a finite $T\subseteq\Gamma$, a finite family $\mathcal D$ of Borel subsets of $\Omega$ and $\eta>0$, a \emph{stage} consists of the following objects.
\begin{enumerate}[label=(\roman*)]
\item Unital $k$-algebras $R,A$, $k=\F_p$, with $R$ von Neumann regular, unital ring maps $o:R\to B$, $\Phi:R\to A$ and a rank function $\nu$ on $A$. Put $N(x)=r(o(x))$ and require $(R,N)$ to admit commuting matrix rings.
\item A commutative additive monoid $J$ and a biadditive evaluation $\Pi:J\times A\to B$ with $r(\Pi(g,z))\le\nu(z)$. For any $g\in J$, $b_0\in B$ and $y\in A$, both $z\mapsto b_0\Pi(g,z)$ and $z\mapsto\Pi(g,yz)$ occur among the functions $z\mapsto\Pi(g',z)$, with $g'$ fixed as $z$ varies.
\item A simple map $b:\Omega\to A$ with $\nu(b)\le1$. For every $x\in R$ there is $g_x:A\to J$ such that
\begin{equation}\label{apf:spread}
        \int r\big(\Pi(g_x(b),\Phi(x)b)-1\big)\,d\mu
                       \le 1-N(x)+\eta .
\end{equation}
For each $C\in\mathcal D$ there are $x,y\in R$, $N(y)\le\eta$, with
\begin{equation}\label{apf:colour}
              \Phi(1-y)\big(\Phi(x)b-\mathbf1_C b\big)=0
                                \qquad\text{pointwise}.
\end{equation}

\item Maps $\rho:\Gamma\to R$ with $\rho(1)=1$, $\Theta:A\to B$ and simple $c_\gamma:\Omega\to A$ satisfying
\begin{equation}\label{apf:right}
 \Pi(g,z c_\gamma(\omega))=\Pi(g,z)\Theta(c_\gamma(\omega))
                              \qquad(g\in J,\ z\in A).
\end{equation}
For $\gamma,\lambda,\gamma\lambda\in T$ require some $y\in R$ with $N(y)\le\eta$ such that
\begin{equation}\label{apf:mul}
 \int\nu\big(\Phi(1-y)\Phi(\rho(\gamma\lambda)-\rho(\gamma)\rho(\lambda))b\big)
                       \,d\mu\le\eta .
\end{equation}
For $\gamma\in T$ require some $y\in R$ with $N(y)\le\eta$ such that
\begin{equation}\label{apf:move}
 \int\nu\big(\Phi(1-y)(\Phi(\rho(\gamma))b(\omega)
                   -b(\gamma\omega)c_\gamma(\omega))\big)\,d\mu(\omega)
                     \le\eta .
\end{equation}
\end{enumerate}
\end{definition}

The correction $y$ may depend on $C$, $\gamma$ and $\lambda$ but is fixed before varying $\omega$. We allow a kernel for $o$ and require no multiplicativity of $\Theta$. All integrals of the simple maps in the definition are finite sums.

\begin{theorem}\label{apf:ex}
For the action with coordinates \eqref{apf:coc}--\eqref{apf:coords} and the system just specified, a stage exists for all finite $T$ and $\mathcal D$ and every $\eta>0$. There is consequently a sequence of stages, called a tower, with tolerances $1/(j+1)$ for $j\ge0$, each $\gamma\in\Gamma$ in $T_j$ eventually, and for every Borel $C$ a sequence $C_j\in\mathcal D_j$ with $\mu(C\mathbin\triangle C_j)\to0$.
\end{theorem}

For the consequence take increasing finite sets $T_j$ exhausting $\Gamma$. A standard Borel space has a countable generating algebra, obtained from the trace of a countable base in a separable metric realization. Enumerate it, with repetitions if necessary, and take the first $j+1$ members for $\mathcal D_j$. The approximable sets in measure form a sigma algebra, by truncating countable unions to finite ones and adding the errors of finitely many approximations.

Hence choosing a nearest member of each list gives the asserted convergence. This works also for completed measurable sets by approximation modulo null sets. Choose each stage independently. Sections~\ref{apf:tests}--\ref{apf:choices} prove Proposition~\ref{apf:log} below, and the remaining sections of this appendix convert its conclusion into stages; the maps $o$ can all be chosen injective.

\subsection{Densities and logarithmic separation}\label{apf:tests}

\sectionopening{In this subsection, we introduce densities on the coefficient space and formulate the logarithmic separation property used to construct the finite approximations of Theorem~\ref{apf:ex}.}

Call a decreasing family $D(t)$ of distinguished subspaces of $H$, $t>0$, a \emph{density} if $\int_0^\infty\delta D(t)\,dt=1$. Define
\[
 f_D(X)=\int_0^\infty\delta(D(t)\cap X)\,dt,\qquad
 d_+(D,D')=\int_0^\infty d_1(D(t),D'(t))\,dt .
\]
The integrands are measurable by monotonicity of the dimensions of the individual spaces and intersections, and $d_+\le2$ by \eqref{apb:d1}. The triangle inequality holds by integration. A \emph{step indicator} consists of an increasing chain $0=X_0\subseteq\cdots\subseteq X_l=H$ and marks $\epsilon_i\in\{0,1\}$ for $1\le i\le l$. Its probability on $D$ is
\[
              \sum_i\epsilon_i\big(f_D(X_i)-f_D(X_{i-1})\big).
\]
For a fixed step indicator, its probabilities on $D$ and on $D'$ differ by at most $d_+(D,D')$. Indeed for each $t$ replace each cut by the common intersection. Every step contribution before integration decreases weakly since for $U\subseteq V$
\[
 \delta(Z\cap V)-\delta(Z\cap U)=\delta\big((Z\cap V+U)/U\big)
\]
increases with $Z$. Summing losses on all steps gives precisely the dimension lost from the cut; integrate the two bounds and use the definition of $d_1$.

\begin{proposition}[Logarithmic separation]\label{apf:log}
Let $S\subset G$ be finite, $P$ a finite measurable partition of $\Omega$ and $\xi>0$. There exist a measurable $\Omega_0$ of measure at least $1-\xi$, a finite measurable partition $Q$ and an integer $b_*\ge1$ with the following property for every $D_*>0$. There are finite nonempty sets $U,Y$, a simple map $\upsilon:\Omega\to U$, permutations $\pi_g$ of $Y$ with $\pi_g\pi_h=\pi_{gh}$ whenever $g,h,gh\in S$, and an integer
\begin{equation}\label{apf:length}
                         n\ge D_*(1+\log |U|) .
\end{equation}
For $y\in Y$, $u\in U$ there are densities $D_i(y,u)$ for $0\le i<n$ and $L_j(y,u)$ for $0\le j\le n$ satisfying the following conditions.
\begin{enumerate}[label=(\roman*)]
\item The cuts of $D_i(y,u)$ are supported in a countable set $S_i$ common to all $y,u$, the $S_i$ pairwise disjoint.
\item For each $y,u$, suppressing them from the notation,
\[
        L_0(1)=H,\qquad L_i(s)\cap D_i(t)\subseteq L_{i+1}(st)
                         \qquad(i<n,\ s,t>0).
\]
\item For $\omega,\gamma\omega\in\Omega_0$ with $g=a(\gamma,\omega)\in S$,
\begin{equation}\label{apf:prefix}
 d_+\big(L_j(y,\upsilon(\omega)),L_j(\pi_g y,\upsilon(\gamma\omega))\big)\le\xi
                                \qquad(j\le n,\ y\in Y).
\end{equation}

\item Suppose $\omega_1,\omega_2\in\Omega_0$ lie in different $P$-cells and let $C_1,C_2$ be their $Q$-cells intersected with $\Omega_0$. For each $y$ and each block of $b_*$ consecutive positions among $0,\ldots,n-1$ there are a position $i$ in the block and one step indicator supported on $S_i$ whose probability on $D_i(y,\upsilon(\omega))$ is at least $2/3$ for all $\omega\in C_1$ and at most $1/3$ for all $\omega\in C_2$.
\end{enumerate}
\end{proposition}

Throughout this appendix an unmarked logarithm is natural. The entropy of a function with finitely many values is taken in base two and refers to the partition by its fibres; we identify such a function with this partition. In \eqref{apf:length} it is crucial that $|U|$ is the size of a single finite set of values, even for arbitrarily large $n$. In particular $Q$ and the separating block length $b_*$ must be independent of $D_*$.

\subsection{Comparing Gaussian densities}\label{apf:normal}

\sectionopening{In this subsection, we use the joint normal laws of Theorem~\ref{ape:single} to bound the distance between two densities in terms of conditional entropies.}

On a finite nonempty uniform sample space write
\[
      H(A\mid C)=H(A\vee C)-H(C)
\]
for two partitions. By expansion of the logarithm this is the average of the entropies on the $C$-cells. It is nonnegative and decreases under finer conditioning by concavity. Adjoining further partitions and telescoping therefore give
\begin{equation}\label{apf:chain}
 H(A\mid C)\le H(B'\mid C)+H(A\mid B'),\qquad
 H\left(\bigvee_i A_i\,\middle|\,\bigvee_i C_i\right)
                  \le\sum_i H(A_i\mid C_i).
\end{equation}
For the second inequality adjoin the $A_i$ successively to the joint conditioning partition. Also $H(A)\le\log_2|\operatorname{range}A|$ by concavity of $\log_2$ applied to the reciprocal probabilities. If $A$ is determined by $C$ except on a set of probability $e$, adjoining the indicator of the exceptional set gives
\begin{equation}\label{apf:error}
       H(A\mid C)\le h_2(e)+e\log_2|\operatorname{range} A|,\qquad
       h_2(e)=-e\log_2 e-(1-e)\log_2(1-e)
\end{equation}
with the usual zero limits. On independent coordinates entropies add since the cell probabilities multiply.

For an increasing list $\mathcal A=(A_1,\ldots,A_w)$ in refinement order, $w\ge1$, prepend the trivial partition. Take the realization of Theorem~\ref{ape:single}, available by Theorem~\ref{ape:product}, and write $Y_i$ also for the score of $Y_{A_i}$ there. Thus $\mathbb E Y_iY_j=H(A_{\min(i,j)})$. Fix $\beta>0$ and put
\begin{equation}\label{apf:expon}
 Z_{\mathcal A}=\frac\beta w\sum_iY_i,\qquad
 F_{\mathcal A}=\exp(Z_{\mathcal A}-\mathbb E Z_{\mathcal A}^2/2),\qquad
 \mathcal E(\mathcal A)(t)=p_{\{F_{\mathcal A}\ge t\}}H .
\end{equation}

Thus $\mathbb E Z_{\mathcal A}^2=(\beta/w)^2\sum_{i,j}H(A_{\min(i,j)})$. Section~\ref{ape:assignment} applied to the positive sum shows that the cuts are intrinsic to the constituent flags and supported wherever those flags are supported. More generally the joint law of scores with given cuts in any common event representation is determined by the dimensions of intersections of their cuts. These give probabilities on finite grids by differences and then determine Borel probabilities by approximation.

For a linear form $Z=\sum_j a_jG_j$ in independent centred normal variables of variances $v_j$, multiplication of their product law by $\exp(Z-\mathbb E Z^2/2)$ gives a probability law of independent normals with the same variances and means $a_j v_j$. Indeed complete the square in each density, with a zero variance giving a constant. In particular $\mathbb E F_{\mathcal A}=1$, so integrating the dimensions of the cuts proves that $\mathcal E(\mathcal A)$ is a density.

Whenever two lists have a common realization by linear forms of independent centred normal variables, put $\sigma^2=\mathbb E(Z_{\mathcal A}-Z_{\mathcal B})^2$. Write $\Phi_0$ for the standard normal distribution function. Then
\begin{align}
 d_+(\mathcal E(\mathcal A),\mathcal E(\mathcal B))
     &=\mathbb E|F_{\mathcal A}-F_{\mathcal B}|\notag\\
     &=4\Phi_0(\sigma/2)-2
          \le \sqrt{2/\pi}\,\sigma\le\sigma .\label{apf:gaussdist}
\end{align}
For the first equality integrate the probabilities of symmetric differences. For the second, under the probability reweighted by the factor $F_{\mathcal A}$ the logarithm of $F_{\mathcal A}/F_{\mathcal B}$ is normal with variance $\sigma^2$ and mean $\sigma^2/2$, by the preceding completion of squares. Under the reweighting by $F_{\mathcal B}$ the variance is unchanged and the mean is $-\sigma^2/2$.

Since $\mathbb EF_{\mathcal A}=\mathbb EF_{\mathcal B}=1$, for $\sigma>0$
\[
 \mathbb E|F_{\mathcal A}-F_{\mathcal B}|
   =2\,\mathbb E\big((F_{\mathcal A}-F_{\mathcal B})\mathbf1_{F_{\mathcal A}\ge F_{\mathcal B}}\big)
   =2\big(\Phi_0(\sigma/2)-\Phi_0(-\sigma/2)\big),
\]
which is the identity; the case $\sigma=0$ is immediate. The bound follows from $\Phi_0'\le(2\pi)^{-1/2}$.

If the lists interlace, $A_i\le B_i\le A_{i+1}$ and $A_w\le B_w$, use one chain. The differences are disjoint increments in that chain, so \eqref{apf:gaussdist} gives
\begin{equation}\label{apf:interlace}
 d_+(\mathcal E(\mathcal A),\mathcal E(\mathcal B))
        \le\frac{\beta}{w}\sqrt{\sum_{i=1}^w (H(B_i)-H(A_i))}.
\end{equation}
If the lists merely increase and $H(B_i\mid A_i)\le\eta'$ for all $i$, change $A_i$ to $A_i\vee B_i$ successively from the last entry down to the first. At each change the lists interlace, since the next entry, if present, is already the corresponding join. By \eqref{apf:interlace} each step contributes at most $\beta\sqrt{\eta'}/w$, so $d_+(\mathcal E(\mathcal A),\mathcal E((A_i\vee B_i)_i))\le\beta\sqrt{\eta'}$. If also $H(A_i\mid B_i)\le\eta'$ for all $i$, then $d_+(\mathcal E(\mathcal A),\mathcal E(\mathcal B))\le2\beta\sqrt{\eta'}$.

Consider next two increasing lists indexed from $0$ to $2w$, with
\[
 H(B_i\mid A_{i+1}),\ H(A_i\mid B_{i+1})\le\eta'
      \quad(i<2w),\qquad H(B_{2w}\mid B_0)\le R .
\]
For the two lists of odd entries we claim
\begin{equation}\label{apf:ramp}
 d_+(\mathcal E(\mathcal A_{\rm odd}),\mathcal E(\mathcal B_{\rm odd}))
                    \le 2\beta\sqrt{\eta'}+\frac{2\beta}w\sqrt R .
\end{equation}
Use the five lists with entries, for $0\le j<w$,
\[
 A_{2j+1},\quad A_{2j+1}\vee B_{2j},\quad
 A_{2j+1}\vee B_{2j+2},\quad B_{2j+2},\quad B_{2j+1}.
\]

The first and third transitions each move the density by $d_+\le\beta\sqrt{\eta'}$, by the one-sided join bound. The second transition interlaces, since the next entry of the coarser list determines $A_{2j+1}$ and $B_{2j+2}$. Its entropy increases at each position by at most $H(B_{2j+2}\mid B_{2j})$ by conditioning. The last transition interlaces in the reverse direction with the same bounds on the absolute entropy differences.

Since the lists increase, these bounds telescope: $\sum_jH(B_{2j+2}\mid B_{2j})=H(B_{2w}\mid B_0)\le R$. Formula \eqref{apf:interlace} applied to each of these two transitions proves \eqref{apf:ramp}. This argument uses one joint representation for each interlacing pair and the intrinsic cuts to move between them.

\subsection{A step indicator common to different chains}\label{apf:binary}

\sectionopening{In this subsection, we use the flags of Theorem~\ref{ape:single} to construct a single step indicator that separates two classes of densities for every admissible choice of chains.}

Let $X$ be a nonempty finite uniform sample space, and fix pairs of partitions $A_i,B_i$ for $0\le i<m$, $m\ge1$. Consider descriptions by chains $(P_{\alpha,i})_{0\le i\le m}$ as in Theorem~\ref{ape:single} with a marked chain numbered zero. In each description assume
\[
 A_i=\bigvee_\alpha P_{\alpha,i},\qquad
 B_i=P_{0,i+1}\vee\bigvee_{\alpha\ne0}P_{\alpha,i},\qquad
 H(P_{0,m})=V,\qquad \beta^2 V\ge80 ,
\]
with $V$ fixed. A candidate is a partition $D=P_{e,m}$ from such a description, called positive if $e=0$ and negative if $e\ne0$. Its density is $\mathcal E((D))$ for the one-entry list.

\begin{lemma}\label{apf:onemark}
There is one finite step indicator, supported wherever all the flags of the $A_i,B_i$ are supported, with probability $>5/6$ on every positive candidate and $<1/6$ on every negative candidate. On densities at distance at most $1/6$ from those candidates the respective bounds are $2/3$ from below and $1/3$ from above.
\end{lemma}

\begin{proof}
Within each description write $Y_W$ for the real score of a partition $W$. Then
\[
                T_*=\sum_{i=0}^{m-1}(Y_{B_i}-Y_{A_i})
                       =\sum_{i=1}^m G_{0,i}.
\]
Reweighting the probability by the factor $\exp(\beta Y_D-\beta^2 H(D)/2)$ shifts the means of the increments of chain $e$ by $\beta$ times their variances. Thus under the reweighted probability $T_*$ has variance $V$, and mean $\beta V$ in the positive case and zero in the negative case.

A signed difference of represented scores need not be intrinsic to the individual flag images. To obtain a common step indicator, put $h_*=\log_2|X|$. Under each reweighted probability, each of the $2m$ scores $Y_{A_i},Y_{B_i}$ has variance at most $h_*$ and mean at most $\beta h_*$ in absolute value, by the covariance bound with $Y_D$. Choose a rational grid on $[-R,R]$ with rational endpoints and mesh $\tau$ such that
\[
               R>\beta h_*+\sqrt{40mh_*},\qquad
                         0<\tau<\beta V/(20m).
\]
Clip and round down each of these $2m$ scores on this grid. Under every reweighted probability,
\[\Pr(\text{some score is clipped})<1/20\]
by the second moment about the mean and a union bound over the $2m$ scores. When no score is clipped, rounding changes $T_*$ by at most $2m\tau<\beta V/10$. Let $\widetilde T$ be the sum defining $T_*$, formed with the clipped and rounded scores, and consider the event $\widetilde T\ge\beta V/2$. When no score is clipped, this event fails in the positive case, or holds in the negative case, only if $T_*$ deviates from its mean by at least $2\beta V/5$; by Chebyshev's inequality this has probability at most $25/(4\beta^2 V)\le5/64$. Since $1/20+5/64<1/6$, under every reweighted probability the event has probability $>5/6$ in the positive case and $<1/6$ in the negative case.

Let $c_b$, for $b$ in a finite index set, be the closed upper cuts of the flags of the $A_i,B_i$ at the grid levels. Order the subsets of this index set as $\Sigma_1,\Sigma_2,\ldots$ by decreasing cardinality, breaking ties arbitrarily once, and put
\[
 \Xi_j=\sum_{k\le j}\ \bigcap_{b\in\Sigma_k}c_b .
\]
With the empty sum and empty intersection conventions this is an increasing chain from $\Xi_0=0$ to $H$.

In every candidate realization $\Xi_j$ represents the event $\{b:\text{the event of }c_b\text{ occurs}\}\in\{\Sigma_1,\ldots,\Sigma_j\}$. In fact containing one of them is equivalent to being among them since every strict superset comes earlier. Intersecting with a density cut and integrating shows that its mass is the reweighted probability of this event. Thus successive increments give exactly the probabilities of individual patterns.

Mark with $1$ precisely the patterns on which $\widetilde T\ge\beta V/2$, with arbitrary marks on inconsistent patterns. This uses only the fixed cuts, proving the two bounds and the support assertion. The final transfer follows from Section~\ref{apf:tests}.
\end{proof}

\subsection{Places and digit partitions}\label{apf:digits}

\sectionopening{In this subsection, we begin the proof of Proposition~\ref{apf:log} by choosing finitely many places and forming partitions by successive digits of the local coordinates.}

We begin the proof of Proposition~\ref{apf:log}. We can suppose $0<\xi<1$. There is a compact $\Omega_0$ of measure at least $1-\xi$ in a metric realization of $\Omega$ on which all coordinate maps and $P$ are continuous, the finite set of $P$-values given the discrete topology. In detail, represent $\Omega$ as a Borel subset of a complete separable metric space and extend the measure by zero.

For a partition measurable in the completion, choose Borel versions of its cells and first remove from $\Omega$ a Borel null set containing all discrepancies. Every Borel set admits arbitrarily close closed inner and open outer approximations in measure. Open sets have closed inner approximations by taking positive lower bounds on distance to the complement, the whole space being immediate.

The approximation property passes to complements, and for countable unions one takes open outer approximations with summable errors and closed inner approximations to a sufficiently large finite partial union. This proves the property. For each $j\ge1$ take a finite union of closed balls of radius $1/j$ missing arbitrarily little measure, by using a countable dense set.

Intersect over $j$ with summable losses to obtain a closed totally bounded set, compact by completeness. Intersect with a large closed subset of $\Omega$. For the inverse images of all countably many basic opens of the individual coordinates and $P$ remove the open differences of the outer and inner approximations. The remainder is compact and all these inverse images are relatively open on it. Taking the losses to sum to at most $\xi$ proves the assertion.

If $P$ is constant there, take singletons $U,Y$, trivial permutations, $b_*=1$ and all densities from the constant weight one. Any sufficiently large length works. Otherwise the pairs in $\Omega_0^2$ with different $P$-values form a compact set. Each pair has a scalar coordinate at some place with strictly positive difference in local norm.

A finite subcover of the sets where such a difference exceeds $1/j$ gives $b_*\ge1$ distinct places of positive dimensions and a constant $\delta_0>0$ such that for every such pair at least one selected scalar difference exceeds $2\delta_0$. The selected coordinates on $\Omega_0$ have local norms bounded by some $K\ge1$.

Fix one selected place, of dimension $d$. At a prime $\ell$ use $|\ell|_\ell=\ell^{-1}$. Let $b\ge2$ be an integer, a power of $\ell$ at that prime. For $j\ge0$ define a level-$j$ cut of a scalar $z$ by
\[
 [z]_j=b^{-j}\lfloor b^j z\rfloor\ \text{ at infinity},\qquad
 [z]_j\in\mathbb Z[1/\ell]\cap[0,b^j),\quad z-[z]_j\in b^j\mathbb Z_\ell
                                      \ \text{ at }\ell .
\]
The interval for the rational representative is an ordinary real interval. At $\ell$ multiply by $\ell^a$ clearing the denominator of $z$, take the integer residue modulo $\ell^a b^j$, and divide back. The residue is obtained by approximating by a rational integral at $\ell$ and inverting its reduced denominator modulo that power. Uniqueness follows since $\mathbb Z[1/\ell]\cap b^j\mathbb Z_\ell=b^j\mathbb Z$.

These cuts have Borel fibres and satisfy
\begin{equation}\label{apf:digit}
 |z-[z]_j|_v\le b^{-j},\qquad
 [z]_{j+1}=[z]_j+d_j(z)h_j,\qquad
 h_j=\begin{cases} b^{-j-1}&v=\infty,\\ b^j&v=\ell,\end{cases}
\end{equation}
where $0\le d_j(z)<b$ is an integer. A finer cut determines each preceding cut and digit by subdivision or reduction. For $k\in\mathbb Z$, $d_j(z+kh_j)\equiv d_j(z)+k\pmod b$. A ball of radius $C b^{-j}$, $C\ge1$, has at most $2C+3$ possible level-$j$ cuts. On the line count the intervals of length $b^{-j}$. At $\ell$ the differences in the ball belong to $\ell^{-a}b^j\mathbb Z_\ell$ with $a=\lfloor\log_\ell C\rfloor$, giving at most $\ell^a$ cosets modulo $b^j\mathbb Z_\ell$.

Choose an integer $s\ge2$ divisible by $b$ and clearing every denominator of $A_g=A_{g,v}$ and $A_g^{-1}$ for $g\in S$. For an integer $N\ge2$ set
\[
          m=N^4,\qquad w=N^2,\qquad M=s^{2m}.
\]
Use the finite uniform box and the scalar function
\begin{equation}\label{apf:box}
 X_v=\{0,\ldots,M-1\}^{d+1},\qquad
 Z_z(x)=\lambda(x_0+\bar x z),\qquad
 \lambda=\begin{cases}1/M&v=\infty,\\ 1&v=\ell,\end{cases}
\end{equation}
where $\bar x=(x_1,\ldots,x_d)$ is a vector acting on the column $z$ by matrix multiplication. Define $\sigma_g$ for $g\in S$ to fix $x_0$ and to send a vector in $\{0,\ldots,M-2\}^d$ to the representative in that box of $\bar x A_g^{-1}$ modulo $M-1$. Fix every other vector. The denominators are units modulo $M-1$, so this is a permutation with inverse given by $A_g$ on the same smaller box. For $g,h,gh\in S$ we have $\sigma_g\sigma_h=\sigma_{gh}$ by $A_h^{-1}A_g^{-1}=A_{gh}^{-1}$. Use the identity outside $S$.

On $\Omega_0$ let $z(\omega)$ be the entrywise cut of $u_v(\omega)$ at level $2m$ and set it zero elsewhere. This is a simple map with finite range $U_v$, $|U_v|\le1+((2K+3)b^{2m})^d$ by the ball count. In particular for a constant independent of $N$,
\begin{equation}\label{apf:alphabet}
                          \log|U_v|\le C_{1,v} N^4 .
\end{equation}

For $0\le i\le 2w$ put $c=iN$ and let $P_{z,i}$ be the partition of $X_v$ by the function
\begin{equation}\label{apf:observ}
  \left(\big(x_j\bmod s^c,\ \lfloor x_j/s^{2m-c}\rfloor\big)_{1\le j\le d},
                                      [Z_z(x)]_{m+c}\right).
\end{equation}
These partitions are increasing, and $c\le 2N^3\le m$. At $i=0$ only the scalar cut occurs. Each of the $2d$ coordinate components of the final function has at most $s^{2N^3}$ values and at most $2N^3$ extra scalar digits occur. Hence
\begin{equation}\label{apf:cost}
 H(P_{z,2w}\mid P_{z,0})\le
          2N^3(2d\log_2 s+\log_2 b)=C_{2,v}N^3 .
\end{equation}
The constants depend on $b$ and $s$, both fixed before $N\to\infty$.

\subsection{Transport across one extra level}\label{apf:transport}

\sectionopening{In this subsection, we show that one additional digit level in the partitions of Section~\ref{apf:digits} suffices to make the conditional entropy after translation tend to zero.}

For $\omega,\gamma\omega\in\Omega_0$ and $g=a(\gamma,\omega)\in S$, write $z=z(\omega)$ and $z'=z(\gamma\omega)$. We claim, uniformly in these choices and $0\le i<2w$, that
\begin{equation}\label{apf:carry}
 H(P_{z',i}\circ\sigma_g\mid P_{z,i+1}),\quad
 H(P_{z,i}\mid P_{z',i+1}\circ\sigma_g)
                        \le\eta_N,\qquad\eta_N\longrightarrow0 .
\end{equation}

For the first assertion set $c=iN$, $t=2m-c-N\ge m$ and choose $C_3\ge1$ bounding the ordinary absolute column sums of the finitely many matrices $A_g$, $g\in S$, and their inverses. Two points in the same cell of the finer partition have difference vector $\Delta$ divisible by $s^{c+N}$, with ordinary absolute entries $<s^t$. Thus $\Delta A_g^{-1}$ is an integer vector divisible by $s^c$ with absolute entries at most $C_3s^t$.

Exclude a point if some vector entry is $M-1$ or if some transformed vector entry lies within ordinary distance $C_3s^t+2$ of a multiple of $s^{t+N}$. The transformed vector is uniform on the full box and $s^{t+N}$ divides $M$. Counting residues gives excluded probability at most
\[
                 d/M+d(2C_3s^t+6)/s^{t+N}=O(s^{-N}).
\]

For two retained points in the same finer fibre, the difference of their transformed vectors equals $\Delta A_g^{-1}$ as a vector over the integers. Indeed adding this vector to the first image cannot cross a boundary at a multiple of $s^{t+N}$ or reach the forbidden value $M-1$, since zero and $M$ are among those boundaries. The resulting vector has the required residue modulo $M-1$ and is its unique allowed representative. This gives the same high digits in the two transformed vectors, and divisibility gives the same low digits.

The difference between the two transformed scalar values differs from the original scalar difference by
\[
                    \lambda\Delta(A_g^{-1}z'-z) .
\]
The entries of $\lambda\Delta$ have local norms at most one by \eqref{apf:box}. By \eqref{apf:coords} and the truncation at $2m$, this correction has local norm at most $C_4 b^{-2m}$ with $C_4$ uniform. The original difference has norm at most $2b^{-(m+c+N)}$ by the finer cut. Since $m+c+N\le2m$, the transformed difference has norm at most $C_5 b^{-(m+c+N)}$, $C_5=2+C_4$. At $\ell$, once $C_5\le b^N$, this gives identical level-$(m+c)$ cuts by congruence modulo $b^{m+c}\mathbb Z_\ell$.

At infinity exclude also points where the transformed scalar is within $C_5 b^{-(m+c+N)}$ of a multiple of $b^{-(m+c)}$. Conditional on the transformed vector, the scalar is a translate of a uniform $1/M$-mesh of length one, since $x_0$ is unchanged and independent. Each period $b^{-(m+c)}$ contains an integral number of mesh steps. Counting points modulo the period, the additional excluded probability is at most
\[
                2 C_5 b^{-N}+2b^{m+c}/M=O(b^{-N})
\]
by $b^{m+c+N}\mid M$. On the remaining points the transformed coarse function is constant on each finer fibre in both cases.

We can sharpen the entropy bound by accounting separately for modular carries. This use of an exceptional indicator for a transported residue is suggested by the author's exposition of the argument of Alp\"oge, Anonymous and Claude \cite[Section~12, Lemma~12.1, pp.~72--73]{LiuResidue32}. There one compares the residue of a sum reduced to a box with the sum of the two residues.

We give the argument for rational matrix actions, on the finite probability space \eqref{apf:box} with base-two entropy, counting the possible values also on the exceptional set.

Call the vector active if $\bar x\in\{0,\ldots,M-2\}^d$. On the active part of each fibre of $P_{z,i+1}$ there are at most
\begin{equation}\label{apf:readings}
                                 2\cdot 6^d
\end{equation}
possible values of $P_{z',i}\circ\sigma_g$ for all sufficiently large $N$, including vectors excluded by the boundary conditions. Indeed choose one active vector on this fibre, if there is one, and write $y_*$ for its transformed vector. Every other transformed vector on the active part has the form
\[
                y=y_*+\Delta A_g^{-1}-(M-1)k,
                       \qquad k\in\{-1,0,1\}^d .
\]
Here $\Delta$ is the original difference vector. This follows by reduction modulo $M-1$ since the difference before reduction is integral and $C_3s^t<M-1$ for large $N$. For fixed $k$, the low digits of the coordinates are determined by divisibility of $\Delta A_g^{-1}$ by $s^c$. The possible ordinary values of each transformed coordinate have diameter at most $C_3s^t<s^{t+N}$, applying the difference estimate to any two such vectors with that $k$.

Thus there are at most two high digits per coordinate. For the same two points the common correction $(M-1)k$ cancels, so the scalar differences obey the preceding $C_5 b^{-(m+c+N)}$ estimate without any boundary restriction. This gives a single possible cut at $\ell$ and at most two cuts at infinity because $C_5<b^N$. Multiplying these counts proves \eqref{apf:readings}.

Put $\alpha=\Pr(\bar x\notin\{0,\ldots,M-2\}^d)$ and $\epsilon=\Pr(\text{active and excluded})$. Adjoin the two indicators to the target partition before conditioning. Their joint entropy is at most $h_2(\alpha)+h_2(\epsilon)$. When neither indicator equals one the target is determined by the finer partition, and on inactive vectors we may always use the full number $M^{d+1}$ of values. Consequently
\begin{align}
 H(P_{z',i}\circ\sigma_g\mid P_{z,i+1})
 &\le h_2(\alpha)+h_2(\epsilon)+\alpha(d+1)\log_2 M
                         +\epsilon\log_2(2\cdot6^d) \notag\\
 &\ll N2^{-N}. \label{apf:carrycost}
\end{align}
Indeed $\alpha\le d/M$, $\epsilon\le C_7 2^{-N}$, $M=s^{2N^4}$, and $h_2(u)\le u\log_2(e/u)$ by $-(1-u)\log(1-u)\le u$. The first inequality also holds for arbitrary weights on the finite box, with their own values of $\alpha,\epsilon$, since the fibre counts are deterministic. The numerical decay uses the uniform law.

For the second assertion apply the same calculation to the inverse permutation, using $A_g$ on the active vectors and $u_v(\omega)=A_g^{-1}u_v(\gamma\omega)$. Pull the partitions back by $\sigma_g$, preserving the uniform law. This uses no membership of $g^{-1}$ in $S$. Take a common bound over the finitely many selected places, proving \eqref{apf:carry}.

\subsection{A marked sequence of digits}\label{apf:string}

\sectionopening{In this subsection, we estimate the conditional entropy of a marked sequence of digits from Section~\ref{apf:digits} with a bound per digit independent of the base.}

At the same place fix a reference column $u_0=u_v(\omega_*)$, $\omega_*\in\Omega_0$. Put
\[
                 \zeta_0=Z_{u_0}(x),\qquad
                 \zeta_j=\lambda x_j\quad (1\le j\le d).
\]
The first $m$ digits, numbered from zero, of all $d+1$ quantities are independent uniform base-$b$ digits for uniform $x$. Number these digit sequences $0,\ldots,d$, sequence zero being that of $\zeta_0$. For the last $d$ sequences this follows from $b^m\mid M$ and independence of the vector entries. Conditional on the vector, the scalar at infinity runs through a translated mesh modulo one. Each half-open interval of length $b^{-m}$ contains exactly $M/b^m$ points of the mesh on the circle.

At $\ell$ adding the integer $x_0$ preserves the level-zero cut, and the integral part modulo $b^m$ runs over all residues with equal multiplicities. Thus in either case the conditional law of sequence zero is uniform for every vector.

For $0\le i<m$ let $A_i$ be the partition by the first $i$ digits of all sequences and $B_i$ the partition by those digits together with digit $i$ of sequence zero. We will use exactly these fixed partitions for Lemma~\ref{apf:onemark}. Suppose $|z_j|_v\le K+1$ and $1/b<\delta_0/2$. Consider the two cases
\begin{align*}
 (+)\quad &|z_j-u_{0,j}|_v\le1/b \quad\text{for every }j,\\
 (-)\quad &|z_j-u_{0,j}|_v\ge\delta_0/2 \quad\text{for some }j.
\end{align*}
Take $c_0=1$, $c_j=z_j-u_{0,j}$ for $j>0$. Use $e=0$ in the positive case and an index giving the inequality in the negative case. With $a_j=c_j/c_e$ we have
\[
                 a_e=1,\qquad Z_z/c_e=\sum_{j=0}^d a_j\zeta_j .
\]

There is a constant $C\ge1$ bounding the local norms of $\zeta_j,Z_z,a_j,1/c_e$ independently of $b,s,M,N$. Indeed the quantities $\zeta_j$ and $Z_z$ are bounded by $1+d(K+1)$, the $c_j$ by $2K+1$, and $1/c_e$ by $\max(1,2/\delta_0)$. In the positive case all $a_j$ with $j>0$ have norm at most $1/b$.

Change only sequence $e$. Using the original digits, replace its digit of index $i$ by
\begin{equation}\label{apf:triang}
 d_i\left(\sum_{j=0}^d a_j\big([\zeta_j]_{r_j(i)}-[\zeta_j]_0\big)\right),
 \qquad
 r_j(i)=\begin{cases}
             i & e=0,\ j\ne0,\\
             i+1 & \text{otherwise}.
         \end{cases}
\end{equation}
The argument uses only digits of index at most $i$ by \eqref{apf:digit}. Given all earlier digits and all other current digits the old digit in position $i$ of sequence $e$ enters with coefficient $h_i$, since $a_e=1$. The new digit is its translate modulo $b$. Thus this is a bijection, inverted successively from the first digit, so the new sequences are again independent uniform digit sequences.

All initial segments together of length $i$ give the same partition $A_i$. In the negative case the extra digit of sequence zero is untouched. In the positive case the new digit of sequence zero uses no other current digit, so it and the original one determine each other given $A_i$. In either case $B_i$ is also unchanged as a partition.

The initial segment chains of the new sequences give a description for Lemma~\ref{apf:onemark}. The candidate $D$ is the terminal partition of sequence $e$, with the required sign. Both this and the marked sequence zero have entropy $V=m\log_2 b$. We claim
\begin{align}
 H(D\mid P_{z,0}),\ H(P_{z,0}\mid D)&\le C_{6,v}m,\label{apf:digitcost}\\
 C_{6,v}&=(d+2)\log_2(2C+3)+\log_2(2(d+2)C+3).\notag
\end{align}

For the first bound start from the initial partition by $[Z_z]_m$. By the ball count, adjoining all $[\zeta_j]_0$ adds at most $(d+1)\log_2(2C+3)$ to the entropy. The argument of $d_i$ in \eqref{apf:triang} differs from the now known quantity
\[
                   [Z_z]_m/c_e-\sum_j a_j[\zeta_j]_0
\]
by at most $(d+2)C b^{-i-1}$ in local norm. In fact terms truncated at $i+1$ each contribute at most $Cb^{-i-1}$, and for terms truncated at $i$ the coefficient has norm at most $1/b$. The scalar truncation contributes at most $C b^{-m}$. Hence the level-$(i+1)$ cut of the argument, and therefore its digit, has at most $2(d+2)C+3$ possible values given the adjoined quantities.

Sum the entropy bounds over the $m$ digits. For the reverse bound observe that $H(P_{z,0})\le m\log_2 b+\log_2(2C+3)$ by separating the level-zero cut and the $m$ digits. Thus $H(P_{z,0}\mid D)-H(D\mid P_{z,0})=H(P_{z,0})-H(D)$ adds at most $\log_2(2C+3)$. This proves \eqref{apf:digitcost}. In particular its constant is fixed before the choice of $b$.

\subsection{The order of choices}\label{apf:choices}

\sectionopening{In this subsection, we complete the proof of Proposition~\ref{apf:log} by choosing the bases and the partition before prescribing the length of the family of densities.}

\begin{proof}[Conclusion of the proof of Proposition~\ref{apf:log}]
In the nonconstant case of Section~\ref{apf:digits} take a common $C_*\ge1$ bounding all $C_{6,v}$. At each of the $b_*$ places choose the allowed base $b=b_v$ with
\[
             1/b<\delta_0/2,\qquad \log_2 b\ge23040 C_* .
\]
On $\Omega_0$ take a common finite partition $Q$ whose cells in each selected scalar coordinate have diameter $<\min(\delta_0,1/(2b_v))$ at the corresponding place. Sufficiently fine cuts give such a partition by boundedness and \eqref{apf:digit}. Use one extra cell off $\Omega_0$. Choose $s$ at each place as in Section~\ref{apf:digits}, fixing $C_{1,v}$ and $C_2=\max_v C_{2,v}$ in \eqref{apf:alphabet} and \eqref{apf:cost}. These choices are independent of $D_*$.

Given $D_*>0$ take an integer $k_0\ge D_*(1+\sum_v C_{1,v})$. For large $N$ use the constructions at all the selected places with this common $N$, and set
\[
 \beta=(288 C_* N^4)^{-1/2},\qquad n=k_0N^4,\qquad
 U=\prod_v U_v,\qquad Y=\prod_v\operatorname{Sym}(X_v).
\]
Use as $\upsilon(\omega)$ the tuple of truncated columns, and put $(\pi_g y)_v=\sigma_{g,v}\circ y_v$ with the permutations of Section~\ref{apf:digits}. Then $\pi_g\pi_h=\pi_{gh}$ for $g,h,gh\in S$. Formula \eqref{apf:alphabet} proves \eqref{apf:length}, since $N^4\ge1$ and $U$ has just one factor per place.

Cycle through the $b_*$ places in $n$ positions. At each occurrence use a separate coordinate with values in $X_v$, even for repetitions of the same place. Apply Theorem~\ref{ape:product} on this entire product. At position $j$ of place $v$, given $y,u$, use the partitions $P_{u_v,i}\circ y_v$ of \eqref{apf:observ} on that coordinate, denoted $P_{j,i}$ with $y,u$ suppressed.

Let $D_j(y,u)$ be \eqref{apf:expon} for the list of odd entries $i=1,3,\ldots,2w-1$. For $L_j(y,u)$ use the same formula on the odd entries of the list of joins $\bigvee_{\nu<j} P_{\nu,i}$. By locality each $D_j$ is supported at the site of its own coordinate. The empty initial segment gives constant weight one. The chains in the different positions have independent endpoints, so \eqref{ape:g2} represents all sums for the initial segment choices together.

Adding position $j$ adds independent centred scores to the initial segment scores. Thus both the linear forms and their variance corrections add, and the weight for $L_{j+1}$ is the product of those for $L_j,D_j$. Comparing superlevel sets gives the inclusion in (ii).

For a move in (iii) pull \eqref{apf:carry} back by the common $y_v$ at each occurrence, since the new permutation is $\sigma_{g,v}\circ y_v$. By \eqref{apf:chain}, \eqref{apf:cost} and \eqref{apf:carry} the hypotheses of \eqref{apf:ramp} for the two initial segment lists hold with $\eta'=j\eta_N$ and $R=jC_2N^3$. Thus the distance in \eqref{apf:prefix} is bounded for all $j\le n$ by
\[
       2\beta\sqrt{j\eta_N}+\frac{2\beta}{N^2}\sqrt{j C_2N^3}
         \le2\sqrt{\frac{k_0}{288 C_*}}
                         \big(\sqrt{\eta_N}+\sqrt{C_2/N}\big).
\]
Taking $N$ sufficiently large after $k_0$ makes this at most $\xi$.

For (iv) use $\omega_1$ as the reference point and choose a place with a scalar difference $>2\delta_0$ between $\omega_1,\omega_2$. Every block of $b_*$ positions has an occurrence of that place. By the diameter bounds on $Q$ and truncation error $b^{-2m}$, for all sufficiently large $N$ every point of $C_1$ satisfies the positive case of Section~\ref{apf:string}, while every point of $C_2$ satisfies the negative case, with the absolute difference in the chosen coordinate still $>\delta_0-b^{-2m}\ge\delta_0/2$.

These choices of $N$ are uniform across the places. At that position pull all the marked digit descriptions back by the same $y_v$, then by the coordinate projection. The independent digit sequences and the fixed partitions $A_i,B_i$ retain their properties. Their flags are supported on that position's site. The candidate variance has
\[
                  \beta^2 V=\log_2 b/(288 C_*)\ge80 .
\]
For large $N$ we have $C_2N^3\le C_*N^4$. Equations \eqref{apf:chain}, \eqref{apf:cost} and \eqref{apf:digitcost} show that each odd partition and the corresponding candidate $D$ have both conditional entropies bounded by $2C_*N^4$. Comparing the odd list with the constant list at $D$ by the estimate following \eqref{apf:interlace} gives distance at most
\[
                        2\beta\sqrt{2C_*N^4}=1/6 .
\]
The latter list gives the one-entry density. Lemma~\ref{apf:onemark} supplies one step indicator on the required site for all of both good parts. This proves (iv) and completes the proof.
\end{proof}

\subsection{Maximizing the mass of a space}\label{apf:mass}

\sectionopening{In this subsection, we construct the largest maximizer of $f(X)-t\delta X$ for the masses arising from the densities of Section~\ref{apf:tests}.}

We now convert the conclusion of Proposition~\ref{apf:log} into a stage. Work on a distinguished space $V$ in a finite power of $H$. For distinguished subspaces $X,Y$ use the directed difference
\[
             [X:Y]=\delta X-\delta(X\cap Y)=\delta(X+Y)-\delta Y .
\]
It is increasing in $X$, decreasing in $Y$, satisfies $[X:Z]\le[X:Y]+[Y:Z]$ and contracts under a common sum, intersection, image or inverse image. For the triangle inequality,
\[
 [X:Z]\le[X:Y]+[X\cap Y:Z]\le[X:Y]+[Y:Z],
\]
since the loss on passing from $Y$ to $Y\cap Z$ bounds the loss on any subspace of $Y$. The same observation proves contraction for intersections and images, and modularity gives contraction for sums.

For a map $a$ we also have $[aX:Y]=[X:a^{-1}Y]$ by rank-nullity on $X$ and $X\cap a^{-1}Y$, giving the inverse image assertion.

Call a function $f$ of subspaces of $V$ a \emph{mass} if $f(0)=0$, $f$ is increasing and supermodular, and for some $C$ we have $f(Y)-f(X)\le C(\delta Y-\delta X)$ for $X\subseteq Y$. Thus
\[
       f(X+Y)+f(X\cap Y)\ge f(X)+f(Y),
       \qquad |f(X)-f(Y)|\le C d_1(X,Y),
\]
the second bound following by comparison with the intersection. The basic examples used below are finite nonnegative combinations of
\[
                     f_A(X)=\delta(A\cap X).
\]
Supermodularity follows from $(A\cap X)+(A\cap Y)\subseteq A\cap(X+Y)$, and the increment estimate with constant one was proved in Section~\ref{apf:tests}. In particular $f_A(Y)-f_A(X)$ increases with $A$ for $X\subseteq Y$.

For $t\ge0$ put
\[
             p_f(t)=\max_X\big(f(X)-t\delta X\big)
\]
and let $M_f(t)$ be the greatest maximizer. For existence, the supremum $p_f(t)$ is finite, and $\Delta(X)=p_f(t)-f(X)+t\delta X$ satisfies $\Delta(X+Y)\le\Delta(X)+\Delta(Y)$ by supermodularity. Choose $X_j$ with $\Delta(X_j)\le2^{-j}$. For each $i$ take the increasing rank limit of the sums $X_i+\cdots+X_j$ as $j\to\infty$. By continuity its value of $\Delta$ is at most $2^{1-i}$.

These limits decrease with $i$, so their limit attains the supremum. Sums of maximizers are maximizers. Take increasing sums of maximizers approaching the supremal maximizing dimension and then a limit to get a maximizer of this dimension. Adding any other maximizer cannot increase the dimension, so the chosen one contains it.

For $M=M_f(t)$ we have
\begin{align}
 f(X)-f(M)&\le t(\delta X-\delta M),\label{apf:peaka}\\
 f(X)-f(X\cap M)&\ge t[X:M]\quad\Longrightarrow\quad X\subseteq M .
                                                          \label{apf:peakb}
\end{align}
The first assertion is maximality. Under the hypothesis of the second, supermodularity gives $f(X+M)-f(M)\ge t(\delta(X+M)-\delta M)$, so $X+M$ is a maximizer and $X+M\subseteq M$ since $M$ is the greatest one. In particular $M_f(t')\subseteq M_f(t)$ for $t'\ge t$, by applying \eqref{apf:peaka} at $t'$ to the intersection and then \eqref{apf:peakb} at $t$.

If $a:V\to V'$ is a distinguished injection and $g$ a mass on $V'$ then
\begin{equation}\label{apf:increments}
 f(Y)-f(X)\le g(aY)-g(aX)\ \text{for all }X\subseteq Y
          \quad\Longrightarrow\quad aM_f(t)\subseteq M_g(t).
\end{equation}
Use $Y=M_f(t)$ and $X=Y\cap a^{-1}M_g(t)$. The left increment is at least $t(\delta Y-\delta X)=t[aY:M_g(t)]$ by \eqref{apf:peaka}, so \eqref{apf:peakb} gives the result.

The increment assumption cannot in general be replaced by $f\le g$ even for $a=1$. In a packing of $H$ by two copies take the two coordinate summands $A,B'$ and their diagonal $C'$, which are pairwise complementary of dimension $1/2$. Then $f=f_A+f_{B'}+f_{C'}\le f_A+\delta=g$, since the last two intersections sum directly inside each space $X$. Adding the three analogous pairwise bounds gives $f(X)\le3\delta X/2$ with equality at $H$.

For $1<t<3/2$ this makes $M_f(t)=H$, whereas $M_g(t)=A$ since $g(X)-t\delta X=\delta(A\cap X)-(t-1)\delta X$ is uniquely maximized there.

The peak $p_f(t)$ vanishes for $t>C$. For $t'>t\ge0$, evaluating each maximizer at the other level gives
\[
 (t'-t)\delta M_f(t')\le p_f(t)-p_f(t')\le(t'-t)\delta M_f(t).
\]
Summation on a mesh tending to zero, using monotonicity of the dimensions, yields
\begin{equation}\label{apf:peak}
       p_f(t)=\int_t^\infty\delta M_f(s)\,ds,\qquad p_f(0)=f(V).
\end{equation}
Define the logarithmic integral
\begin{equation}\label{apf:G}
      \mathcal G(f)=\int_0^\infty
          \big(p_f(t)-\mathbf1_{t\le1}f(V)\big)\,\frac{dt}{t}.
\end{equation}
It converges absolutely since $|p_f(t)-f(V)|\le t\delta V$ for $t\le1$ and $p_f(t)=0$ for $t>C$.

For a finite family of spaces let
\[
             \mathcal O((X_i)_i)=\sum_i\delta X_i-\delta\Big(\sum_i X_i\Big).
\]
This is $\delta\ker\big(\bigoplus_iX_i\to\sum_iX_i\big)$ for addition on the external direct sum, hence nonnegative and increasing under coordinatewise inclusion. For any finite family of masses $f_i$, using the sum of the maximizing spaces as a competitor in the peak of $f=\sum_i f_i$ gives
\begin{equation}\label{apf:overlap}
        t\mathcal O((M_{f_i}(t))_i)\le p_f(t)-\sum_i p_{f_i}(t).
\end{equation}
Indeed $f_i\big(\sum_jM_{f_j}(t)\big)\ge f_i(M_{f_i}(t))$ for each $i$, since $f_i$ is increasing. Integrating in $dt/t$ gives $\mathcal G(f)\ge\sum_i\mathcal G(f_i)$.

\subsection{The increase from mixing}\label{apf:gain}

\sectionopening{In this subsection, we use the maximizing spaces of Section~\ref{apf:mass} to bound the increase from mixing a finite family of masses by the entropy of the weights.}

Take masses $f_i$ which are finite nonnegative combinations of the $f_A$, on $V=H$. For a nonnegative weight vector $w=(w_i)_{i\in I}$ on a finite nonempty set define
\begin{equation}\label{apf:mix}
      E_f(w)=\mathcal G\left(\sum_i w_i f_i\right)
                       -\sum_i\mathcal G(w_i f_i).
\end{equation}
The functional $\mathcal G$ is convex in the mass by the maximum in the peak and linearity of the subtracted term. For $c>0$ we have $p_{cf}(t)=c\,p_f(t/c)$. Moving the cutoff in \eqref{apf:G} after this change of variables gives
\begin{equation}\label{apf:scale}
       \mathcal G(cf)=c\mathcal G(f)+c\log(c) f(H)
\end{equation}
also for $c=0$ with $0\log0=0$. Thus $E_f$ is homogeneous of degree one and is nonnegative by \eqref{apf:overlap}. If $w_*=\sum_i w_i>0$ and $f_i(H)\le1$, apply convexity with the normalized weights and use \eqref{apf:scale} to get
\begin{equation}\label{apf:upper}
  E_f(w)\le\sum_{i:w_i>0} w_i\log(w_*/w_i)\, f_i(H)
                    \le w_*\log|I|.
\end{equation}
The last inequality uses $f_i(H)\le1$ and $\sum_{i:w_i>0}w_i\log(w_*/w_i)\le w_*\log|I|$. The same bound holds for the zero vector.

\begin{lemma}\label{apf:superadd}
For all nonnegative $w,w'$,
\[
                   E_f(w+w')\ge E_f(w)+E_f(w').
\]
Consequently $E_f$ increases under coordinatewise increases of the weights.
\end{lemma}

\begin{proof}
Consider finite flags $Y$ whose scores are positive weights, and put
\[
  L_Y(A)=\int_0^\infty
   \big(\delta(A\cap Y(t))-\mathbf1_{t\le1}\delta A\big)\,\frac{dt}{t},
            \qquad T_Y=\int_0^\infty\delta Y(t)\,dt .
\]
These are respectively the sums of the log weights against the induced dimensions on $A$ and of the weights against the dimensions on $H$, by telescoping the cuts. For $g=\sum_a c_a f_{A_a}$ we claim
\begin{equation}\label{apf:var}
         \mathcal G(g)=\sup_Y\Big(\sum_a c_a L_Y(A_a)-T_Y\Big).
\end{equation}
The right side is at most the left by using $Y(t)$ as a competitor in the peak. Conversely take the full space up to a small positive level $\rho$, losing at most $\rho$ in the integral as $\delta H=1$. Set the cuts to zero above some fixed $M>\rho$ greater than the increment bound. In between use $M_g(t_j)$ on each interval $(t_{j-1},t_j]$ of a partition of $[\rho,M]$.

These are nested and give a finite flag of strictly positive weights. Both the peak and the objective at a fixed space are Lipschitz in the threshold with constant one. Thus the extra loss is at most $2\max_j(t_j-t_{j-1})\log(M/\rho)$. Take a fine enough mesh and then let $\rho$ go to zero.

Split two such flags $Y,Z$ simultaneously as in Section~\ref{ape:central}. Give the joint piece of weights $\lambda,\mu$ the weight $\lambda+\mu$, defining a flag $X$. Thus $T_X=T_Y+T_Z$. Also split the two induced flags on $A$ by the same complement argument inside $A$. Each induced piece lies in $Y(\lambda)\cap Z(\mu)$, hence in $X(\lambda+\mu)$.

The cuts for the sum of the induced weights are therefore contained in $A\cap X(t)$ at the corresponding levels. For $0<q<1$, concavity of the logarithm at $\lambda/q,\mu/(1-q)$ gives
\begin{align*}
 L_X(A)\ge{}&q L_Y(A)+(1-q)L_Z(A)\\
            &+\big(-q\log q-(1-q)\log(1-q)\big)\delta A,
\end{align*}
with the endpoints following by continuity.

Choose $Y,Z$ approaching \eqref{apf:var} for the mixtures with $w,w'$. For each $i$ with $w_i+w'_i>0$ apply the last inequality with $q=w_i/(w_i+w'_i)$ to each term representing $f_i$. Multiply by its coefficient and by $w_i+w'_i$, then sum. The extra contribution from the second line for this $i$ is
\[
   \mathcal G((w_i+w'_i)f_i)-\mathcal G(w_i f_i)-\mathcal G(w'_i f_i)
\]
by \eqref{apf:scale}. Use $X$ as a competitor in the variational formula for the combined mixture, subtract its individual terms and let both approximations approach their suprema. This gives the claimed superadditivity, and monotonicity follows from $E_f(w+w')\ge E_f(w)+E_f(w')\ge E_f(w)$.
\end{proof}

\subsection{Products and the effect of a step indicator}\label{apf:tensor}

\sectionopening{In this subsection, we determine how a product with a finite flag changes the increase of Section~\ref{apf:gain} and estimate the decrease given by a step indicator.}

For finite flags $\alpha$ of nonnegative weights, including zero, use the notation
\[
       f_\alpha(X)=\int_0^\infty\delta(\alpha(s)\cap X)\,ds
\]
without requiring total one. This is a mass of the kind used in \eqref{apf:mix}. For graded dimensions $\ell_\lambda$ of $\alpha$, $c\ge0$ and $t\ge0$,
\begin{equation}\label{apf:weight}
         p_{c f_\alpha}(t)=\sum_\lambda(c\lambda-t)_+\ell_\lambda .
\end{equation}
Indeed the corresponding induced dimensions on a space $X$ are at most $\ell_\lambda$ by the increment estimate, and they sum to $\delta X$ including the zero-weight part. The cut selecting exactly the positive coefficients $c\lambda-t$ attains the bound, using the zero space if none are positive.

Suppose the flags $\alpha_i$, $i\in I$, are supported in a fixed countable set of sites $D$ and that flags $\beta_i$ and a step indicator are supported off $D$. We allow arbitrary dependence between the $\beta_i$ and the step indicator. Put
\begin{equation}\label{apf:pr}
     \phi_i(s)=\sum_{\lambda\mu\ge s}\alpha_i(\lambda)\cap\beta_i(\mu)
                    \qquad(s>0)
\end{equation}
over their positive weights, and use the full space for nonpositive thresholds. A simultaneous splitting of the pair shows that the new weights are the products. The dimensions of their joint blocks are products of the individual dimensions, by taking mixed differences of \eqref{apb:product} for each pair of cuts. Thus
\begin{equation}\label{apf:prmass}
                   f_{\phi_i}(H)=f_{\alpha_i}(H)f_{\beta_i}(H).
\end{equation}

Write $E_\phi$ for \eqref{apf:mix} with the masses $f_{\phi_i}$, and similarly for $\alpha$. If the step indicator has chain $(X_k)_k$ and marks $(\epsilon_k)_k$, put
\[
 q_{ih}=\sum_{k:\,\epsilon_k=h}\big(f_{\beta_i}(X_k)-f_{\beta_i}(X_{k-1})\big)\qquad(h=0,1),
\]
the total increment of $f_{\beta_i}$ on the steps marked $h$.

\begin{lemma}\label{apf:product}
For all nonnegative weights,
\begin{equation}\label{apf:testineq}
                  E_\phi(w)\le\sum_{h=0,1}E_\alpha((w_iq_{ih})_i).
\end{equation}
\end{lemma}

\begin{proof}
First suppose $B_0\subseteq B_1$ are supported off $D$, and let $l=\delta B_1-\delta B_0$. For $B_0\subseteq Z\subseteq B_1$ and any finite mass $g=\sum_a c_a f_{A_a}$ with $c_a\ge0$ and $A_a$ supported in $D$ we claim
\begin{equation}\label{apf:localpeak}
 g(Z)-g(B_0)-t(\delta Z-\delta B_0)\le l\,p_g(t).
\end{equation}
Here $Z$ can have arbitrary support. Take complements $C_0,C_1$ of $B_0,B_1$ off $D$ by Lemma~\ref{apc:complement}. Then $A_a=(A_a\cap B_0)\oplus(A_a\cap C_0)$, since $\delta(A_a\cap B_0)+\delta(A_a\cap C_0)=\delta A_a$ by \eqref{apb:product}. Also $Z=B_0\oplus(Z\cap C_0)$. Thus $A_a\cap Z=(A_a\cap B_0)\oplus(A_a\cap Z\cap C_0)$ and the left side of \eqref{apf:localpeak} is the objective on $Z\cap C_0$.

The greatest maximizer $M_g(t)$ is supported on $D$ by uniqueness. Its intersection with $B_0+C_1$ has objective $(1-l)p_g(t)$, by applying \eqref{apb:product} both to $M_g(t)$ and to its intersections with the $A_a$. That intersection meets $Z\cap C_0$ in zero since $B_1\cap(B_0+C_1)=B_0$. Supermodularity bounds the sum of their objectives by the peak, proving \eqref{apf:localpeak}.

Refine the chain of the step indicator by every distinct positive-level cut $U$ of every $\beta_i$, successively inserting $B_0+(B_1\cap U)$ between each current consecutive pair $B_0,B_1$. Give both substeps the same mark and omit repetitions. On the first substep the image of $U$ fills the subquotient and on the second it is zero. Each property persists on further substeps since for $A\subseteq A'\subseteq B'\subseteq B$ one has
\[
 B\subseteq U+A\ \Longrightarrow\ B'\subseteq U+A',
 \qquad B\cap U\subseteq A\ \Longrightarrow\ B'\cap U\subseteq A'.
\]
Thus on each final step $B_0\subsetneq B_1$, of dimension $l$, for each $i$ there is a weight $b_i\ge0$ such that
\[
 B_1\subseteq\beta_i(\mu)+B_0\quad(0<\mu\le b_i),\qquad
 B_1\cap\beta_i(\mu)\subseteq B_0\quad(\mu>b_i).
\]
Namely $b_i$ is the largest weight $\mu>0$ of $\beta_i$ with $B_1\subseteq\beta_i(\mu)+B_0$, or $b_i=0$ if there is none. This step contributes $l b_i$ to its mark's total $q_{ih}$. Every space in the refinement stays supported off $D$.

We use two restricted distributive identities. For $A$ supported in $D$ and $B_*,C_*$ off $D$,
\begin{align*}
 A\cap(B_*+C_*)&=(A\cap B_*)+(A\cap C_*),\\
 (A+B_*)\cap C_*&=(A\cap C_*)+(B_*\cap C_*).
\end{align*}
In both cases $\supseteq$ is clear, so it suffices to compare dimensions. For the first use \eqref{apb:product} on $B_*,C_*$ separately and on their sum and intersection. For the second, subtract $\delta(A+B_*+C_*)$ from $\delta(A+B_*)+\delta C_*$ by modularity. Using \eqref{apb:product} the result is $\delta A\,\delta C_*+(1-\delta A)\delta(B_*\cap C_*)$, also the dimension of the right side. No distributive law for arbitrary distinguished spaces is being assumed.

On one final step write $A_i(s)=\alpha_i(s/b_i)$ if $b_i>0$ and zero otherwise. In \eqref{apf:pr} summands with $\mu\le b_i$ lie in $A_i(s)$, and those with $\mu>b_i$ lie in a single cut of $\beta_i$ meeting $B_1$ inside $B_0$, by nesting. The second distributive identity gives
\[
                 \phi_i(s)\cap B_1\subseteq A_i(s)+B_0 .
\]
Conversely for $b_i>0$ apply the first identity to $B_1\subseteq\beta_i(b_i)+B_0$ to obtain $A_i(s)\cap B_1\subseteq\phi_i(s)+B_0$, since $A_i(s)$ is zero or the cut at the next attained weight at least $s/b_i$. This last inclusion is immediate if $b_i=0$.

Consequently for $B_0\subseteq Z\subseteq B_1$,
\[
 (\phi_i(s)\cap Z+B_0)/B_0\subseteq(A_i(s)\cap Z+B_0)/B_0,
\]
with equality at $Z=B_1$. Indeed the difference of the lifts lies in $B_0\subseteq Z$. Integrating in $s$ gives
\begin{equation}\label{apf:onstep}
 f_{\phi_i}(Z)-f_{\phi_i}(B_0)
                \le b_i\big(f_{\alpha_i}(Z)-f_{\alpha_i}(B_0)\big).
\end{equation}
At $B_1$ the dimension of the image at each threshold is $l\,\delta A_i(s)$ by the product rule.

Index the refined steps by $j$, writing $l_j,b_{ij}$ for the preceding dimensions and weights. For fixed $i$, telescoping the image dimensions at $B_1$ over all steps gives
\[
                \delta\phi_i(s)=\sum_{j:b_{ij}>0}
                             l_j\delta\alpha_i(s/b_{ij}).
\]
Taking differences recovers all positive-weight dimensions. Formula \eqref{apf:weight} now gives
\[
         p_{w_i f_{\phi_i}}(t)=\sum_j l_j p_{w_i b_{ij} f_{\alpha_i}}(t).
\]
For the combined peak take an arbitrary competitor $Z_*$. On a step $B_0\subsetneq B_1$ replace the pair $Z_*\cap B_0\subseteq Z_*\cap B_1$ by $B_0\subseteq Z=B_0+(Z_*\cap B_1)$. Dimension increments agree and the mass increments can only increase by supermodularity. Apply \eqref{apf:onstep}, then \eqref{apf:localpeak} to the mass $\sum_i w_i b_{ij} f_{\alpha_i}$. Summing over steps and maximizing gives
\[
        p_{\sum_i w_i f_{\phi_i}}(t)
                    \le \sum_j l_j p_{\sum_i w_i b_{ij}f_{\alpha_i}}(t).
\]

Subtract the individual equalities and integrate the peak differences against $dt/t$, with the correction terms of \eqref{apf:G} cancelling. By homogeneity this gives
\[
             E_\phi(w)\le\sum_j E_\alpha((l_j w_i b_{ij})_i).
\]
Combining the steps of each mark by Lemma~\ref{apf:superadd} gives \eqref{apf:testineq}, since the sum of $l_j b_{ij}$ over those steps is $q_{ih}$.
\end{proof}

\subsection{A common initial segment of positions}\label{apf:round}

\sectionopening{In this subsection, we use Proposition~\ref{apf:log} and the product estimates of Section~\ref{apf:tensor} to choose a single number of positions for which the mean increase from mixing different cells is small.}

Use Proposition~\ref{apf:log} for $S,P$ and $0<\xi<1$. We will choose a sufficiently large ratio $D_*$ below. For now fix a family of length $n\ge b_*$. Round each individual density to a finite flag by
\[
 D^{[L]}(t)=D(\lceil Lt\rceil/L)\quad(0<t\le L),
\]
with zero cuts above $L$ and full cuts at nonpositive levels, for a positive integer $L$. Its total mass satisfies $1-1/L-\int_L^\infty\delta D(t)\,dt\le f_{D^{[L]}}(H)\le1$ by lower sums for the decreasing function $\delta D(t)\le1$. Both mark totals of any step indicator decrease weakly, since the new cuts are contained in the old ones and each step increment is increasing in the cut.

For fixed $y,u$ put $A_0(y,u)$ equal to the flag of constant weight one and form $A_{j+1}(y,u)$ as the product \eqref{apf:pr} of $A_j(y,u)$ with $D_j(y,u)^{[L]}$. Each product is supported in the union of sites of its factors, disjoint from the next position's sites. The weights of $A_j$ are multiples of $L^{-j}$. Choose $L$ sufficiently large that
\begin{equation}\label{apf:roundmass}
            1-\xi\le f_{A_j(y,u)}(H)\le1
                         \qquad(0\le j\le n,\ y\in Y,\ u\in U).
\end{equation}
Indeed the masses multiply by \eqref{apf:prmass}, and there are only finitely many triples $(j,y,u)$ after the family is fixed. No uniform bound on $L$ in terms of $n$ is needed.

We also have $A_j(y,u)(t)\subseteq L_j(y,u)(t)$ for all $t>0$. This holds initially since $L_0(1)=H$. For the induction use (ii) of Proposition~\ref{apf:log} on each summand in \eqref{apf:pr}. Thus for two initial segments in \eqref{apf:prefix}, writing $A,\widetilde A$ for the rounded products and $L',\widetilde L'$ for the corresponding full densities, we have
\begin{align}
 \int_0^\infty[A(t):\widetilde A(t)]\,dt
  &\le\int_0^\infty\delta\big(L'(t)+\widetilde L'(t)\big)\,dt
                                   -f_{\widetilde A}(H)\notag\\
  &=1+\tfrac12 d_+(L',\widetilde L')-f_{\widetilde A}(H)
       \le 2\xi .\label{apf:roundmove}
\end{align}
The equality uses modularity and unit total mass of the full densities.

Let $I$ index the nonempty cells of the tuple $(P,Q,\upsilon)$ on $\Omega_0$, including any nonempty null cells, and write $u_i$ for the value of $\upsilon$ on cell $i$. For fixed $y$ let $E_{j,y}$ denote \eqref{apf:mix} for the masses $f_{A_j(y,u_i)}$, $i\in I$. Suppress $y$ temporarily. At position $j$ take any step indicator supported in $S_j$ with probabilities $q_i$ on the original $D_j(y,u_i)$. Then
\begin{equation}\label{apf:splitgain}
 E_{j+1}(w)\le E_j(qw)+E_j((1-q)w)\le E_j(w)
\end{equation}
for every nonnegative $w$, with coordinatewise products. Indeed use Lemma~\ref{apf:product} with the rounded flag and increase both mark totals back to their original values by monotonicity. The second inequality is Lemma~\ref{apf:superadd}. The last bound holds even with a trivial step indicator, so a step indicator anywhere in a block gives the corresponding first bound from the end to the start of that block.

Since $n\ge b_*$, property (iv) implies that $Q$ refines $P$ on $\Omega_0$, as otherwise a step indicator would have to separate the good part of a cell from itself. Form the $h$ ordered pairs $e=(C,C')$ of $Q$-cells on $\Omega_0$ with different $P$-values. For a union $C$ of refined cells write $w(C)$ for their total weight and $w|_C$ for the weight vector set to zero off $C$. Put
\[
                           a_e(w)=\sqrt{w(C)w(C')}.
\]
For each split in \eqref{apf:splitgain} we have
\[
             a_e(qw)+a_e((1-q)w)\le a_e(w)
\]
by Cauchy--Schwarz. If the step indicator separates this pair the right side can be multiplied by $\theta=2\sqrt2/3<1$. Indeed if both weights are positive the ratio is $\sqrt{xy}+\sqrt{(1-x)(1-y)}$ with $x\ge2/3$ and $y\le1/3$ the two weighted means of the probabilities. On $x\ge y$ this decreases in $x$ and increases in $y$, by differentiation and continuity up to the endpoints. In a zero-weight case both sides vanish.

Group the mixture defining $E_j$ by $P$-cells $C$, normalizing each nonzero group by $w(C)$. Its resulting mass has total at most one by \eqref{apf:roundmass}. Applying \eqref{apf:upper} with these masses and group weights gives, by cancellation of the individual terms,
\begin{equation}\label{apf:aff}
 0\le E_j(w)-\sum_{C\in P}E_j(w|_C)
   \le\sum_{C:w(C)>0}w(C)\log\frac{w_*}{w(C)}
   \le 2\sum_e a_e(w).
\end{equation}
For the last bound use $\log(1+x^2)\le2x$ for $x\ge0$, by differentiation, with $x^2=(w_*-w(C))/w(C)$. Expand $w(C)(w_*-w(C))$ into the corresponding products of $Q$-cell weights and bound the square root of the sum by the sum of square roots. Each ordered pair occurs once.

If $h>0$, cycle through all pairs in successive blocks of length $b_*$. For every nonnegative weight vector, each block estimate \eqref{apf:splitgain} bounds the increase at the end by two copies of the bound at the start evaluated on split weights. In the first such block use \eqref{apf:aff} at the start. The terms for each $P$-group recombine with bound at most their unsplit value by Lemma~\ref{apf:superadd}.

The coefficient of the chosen pair is multiplied by $\theta$, and the others do not increase. This gives a new bound valid for all weights, so induction gives for $K$ such blocks
\begin{equation}\label{apf:cycling}
   E_{j+b_* K}(w)\le \sum_{C\in P}E_j(w|_C)+2h\,\theta^{\lfloor K/h\rfloor}
                                    \qquad(w_*\le1),
\end{equation}
using $a_e(w)\le1$. For $h=0$ the difference in \eqref{apf:aff} vanishes.

We may now specify the order of choices. With $P,Q,b_*,\Omega_0$ fixed, choose an integer $K\ge1$ making the last term in \eqref{apf:cycling} at most $\xi/2$ for every $1\le h\le |Q|^2$. Then take the family of Proposition~\ref{apf:log} with
\[
         D_* = b_*K\left(1+\frac{2(1+\log |P|+\log |Q|)}{\xi}\right).
\]
As $1\le |I|\le |P|\,|Q|\,|U|$, \eqref{apf:length} gives
\[
                \left\lfloor\frac n{b_*K}\right\rfloor
                             \ge 2(1+\log|I|)/\xi .
\]
Only now fix the rounding parameter $L$. Take $w_i=\mu(i)$, the actual cell probabilities on the good set without renormalization. For each $y$ the drops in $E_{j,y}(w)$ over consecutive disjoint blocks of length $b_*K$ sum to at most $\log |I|$, by \eqref{apf:upper}, \eqref{apf:splitgain} and nonnegativity. Thus there exists one block with mean drop over $y$ at most $\xi/2$. For its starting index $j$, \eqref{apf:cycling} gives
\begin{equation}\label{apf:commonj}
        \sum_{y\in Y}\left(E_{j,y}(w)-\sum_{C\in P}E_{j,y}(w|_C)\right)
                     \le |Y|\xi .
\end{equation}
If $h=0$ take $j=0$.

\subsection{Finite subspaces for the action}\label{apf:family}

\sectionopening{In this subsection, we use the common choice of positions in Section~\ref{apf:round} to construct finite families of subspaces for the group elements and measurable sets prescribed in Theorem~\ref{apf:ex}.}

Fix $T,\mathcal D,\eta$ as in Definition~\ref{apf:stage}. Enlarge $T$ by the identity. Choose an integer $N_0\ge6$ with $6/N_0\le\eta$ and then set
\begin{equation}\label{apf:params}
 \epsilon=1/N_0,\qquad
 0<\zeta\le\min\{\epsilon,\epsilon\log(1+\epsilon)/3\},\qquad
            0<\xi\le\frac{\zeta}{1+4|T|}.
\end{equation}
The letters $n,m$ from the digit argument will no longer be used with their old meanings.

Since $G$ is countable, choose a finite $S\subseteq G$ containing the identity with
\[
 \Omega_S=\{\omega:a(\gamma,\omega)\in S\ \text{for all }\gamma\in T\},
                      \qquad\mu(\Omega_S)\ge1-\xi ,
\]
by taking an increasing finite exhaustion. Take for $P$ the partition generated by the sets of $\mathcal D$ and the sets $\{\omega:a(\gamma,\omega)=g\}$ for $\gamma\in T$, $g\in S$. Use this $S,P,\xi$ in the preceding construction. Let $j$ be the number of positions chosen in \eqref{apf:commonj}, with rounding parameter $L$, and put
\[
                     M=L^j,\qquad V=H^Y,\qquad m=M|Y|.
\]
Choose an integer $J_0\ge M$ with $J_0/M$ at least every weight of the selected rounded products, and write $\mathcal J=\{1,\ldots,J_0\}$. On $\Omega_0$ set
\begin{equation}\label{apf:data}
        \psi(\omega,l)=\prod_{y\in Y}A_j(y,\upsilon(\omega))(l/M)
                        \ \subseteq V \qquad(l\in\mathcal J)
\end{equation}
and use the zero space elsewhere.

The weights are multiples of $1/M$, so integrals of cut dimensions, of dimensions of intersections with fixed subspaces and of directed differences between these products are exactly $1/M$ times the sums at $l/M$, using right endpoints. Thus
\begin{equation}\label{apf:sizelim}
 \sum_l\delta\psi(\omega,l)\le m\le|\mathcal J|\delta V,\qquad
       \sum_l\delta\psi(\omega,l)\ge(1-\xi)m\quad(\omega\in\Omega_0).
\end{equation}
Define on $V$, for each cell $A\in P$,
\begin{equation}\label{apf:cellmass}
 F_A(X)=\int_A\sum_{l\in\mathcal J}\delta\big(\psi(\omega,l)\cap X\big)\,d\mu,
                  \qquad F=\sum_{A\in P} F_A .
\end{equation}
All these subspace-valued maps are simple, and $F_A,F$ are finite nonnegative combinations of intersection dimensions.

For such a mass formed using products of coordinate subspaces, the peak is the sum of the coordinate peaks using the same coefficients. Using the product of the maximizing spaces as a competitor gives one inequality. For the reverse inequality order the coordinates and let $X_y$ be the projection to coordinate $y$ of the intersection of a space $X$ with the subspace of $V$ supported on the coordinates $y'\le y$.

Rank-nullity gives $\delta X=\sum_y\delta X_y$ by telescoping. Applying this also to $X\cap\prod_y V_y$ gives $\delta(X\cap\prod_yV_y)\le\sum_y\delta(X_y\cap V_y)$, because each projected intersection is contained in the corresponding intersection of projections. This bounds the objective by the sum of the coordinate objectives, as claimed.

The same additivity holds for $\mathcal G$ since the correction term is additive on these products. For $F$ the coordinate masses at $y$ are $M\sum_i w_i f_{A_j(y,u_i)}$ with the weights from \eqref{apf:commonj}. For $F_A$ restrict the weights to $A$. Formula \eqref{apf:scale} gives cancellation of the $M\log M$ terms in the difference, hence
\begin{equation}\label{apf:smallgain}
       \mathcal G(F)-\sum_{A\in P}\mathcal G(F_A)
       =M\sum_{y\in Y}\left(E_{j,y}(w)-\sum_{A\in P}E_{j,y}(w|_A)\right)
                          \le\xi m\le\zeta m.
\end{equation}

For each $A\in P$ and $\gamma\in T$ with $a(\gamma,\cdot)=g\in S$ on $A$, let $g_{\gamma A}$ be the automorphism of $V$ sending coordinate $y$ to $\pi_g y$. Use the identity in all other cases, including $\gamma\notin T$. Since $a(1,\omega)=1$ and $\pi_1=1$ by idempotence in a group, $g_{1A}=1$. Write $P\omega$ for the cell containing $\omega$. Put
\begin{align*}
        \Omega_1&=\bigcap_{\lambda\in T}\lambda^{-1}
                                      (\Omega_0\cap\Omega_S),\\
  \psi'(\omega,l)&=\bigcap_{\gamma\in T}
                      g_{\gamma,P\omega}^{-1}\psi(\gamma\omega,l)
                                      \qquad(\omega\in\Omega_1).
\end{align*}
Use zero elsewhere, and define $F'_A,F'$ from $\psi'$ by \eqref{apf:cellmass}. These maps are again simple and $\psi'\subseteq\psi$ pointwise. We have $\mu(\Omega_1^c)\le2|T|\xi$ by invariance.

For $v\in\psi'(\omega,l)$ we have the following relations at each point.
\begin{align}
 g_{\gamma,P\omega}v&\in\psi(\gamma\omega,l) &&(\gamma\in T),\label{apf:inclusion}\\
 g_{\gamma,P(\lambda\omega)}g_{\lambda,P\omega}v
          &=g_{\gamma\lambda,P\omega}v &&(\gamma,\lambda,\gamma\lambda\in T).
                                      \label{apf:mult}
\end{align}
The first is the defining intersection. On $\Omega_1$ all three cocycle values involved belong to $S$, so \eqref{apf:coc} and local multiplication of the permutations prove the second. Off $\Omega_1$ both are automatic.

At a point of $\Omega_1$, each new intersection contributes at most $2\xi m$ in total dimension over $l$, by \eqref{apf:roundmove} for each coordinate and the common denominator grid. The losses from intersecting with several subspaces are bounded by the sum of individual losses by modularity. Using \eqref{apf:sizelim} and charging $m$ for every point outside $\Omega_1$ gives
\begin{equation}\label{apf:retain}
     (1-\zeta)m\le (1-\xi-4|T|\xi)m\le F'(V)\le F(V)\le m .
\end{equation}

\subsection{One grid for the maximizing spaces}\label{apf:grid}

\sectionopening{In this subsection, we choose a single logarithmic grid for the maximizing spaces of Section~\ref{apf:mass} associated with the action and the individual cells.}

Let $\kappa$ be the set of cells of $P$ and put
\[
         R(t)=M_F(t),\qquad S_A(t)=M_{F'_A}(t),\qquad B_A(t)=M_{F_A}(t).
\]
The inclusions $\psi'\subseteq\psi$ imply the increment comparison \eqref{apf:increments} for $F'_A,F_A$ under the identity. Likewise under $g_{\gamma A}$ with $\gamma\in T$ the increments of $F'_A$ are bounded by those of $F$ on the image pair. Indeed for $X\subseteq Y$ transport both intersections in each increment by this automorphism. Replace $g_{\gamma A}\psi'(\omega,l)$ on cell $A$ by the larger $\psi(\gamma\omega,l)$ using \eqref{apf:inclusion}.

The increments increase weakly; enlarging the integration domain from $A$ to $\Omega$ and using invariance of the measure gives
\begin{equation}\label{apf:images}
      S_A(t)\subseteq B_A(t),\qquad g_{\gamma A} S_A(t)\subseteq R(t)
                                                      \quad(\gamma\in T).
\end{equation}
In particular $S_A(t)\subseteq R(t)$ by taking $\gamma=1$.

Use $\epsilon,\zeta$ from \eqref{apf:params}, $h=\log(1+\epsilon)$, $t=e^s$, $t'=e^{s+h}$. Define
\begin{align*}
   D(t)&=\delta R(t)-\sum_{A\in\kappa}\delta S_A(t),\\
   O(t)&=\mathcal O((S_A(t))_A),\qquad
   \Delta(s)=O(t)+D(t').
\end{align*}
The second summand can be negative. For example if two cell masses and their primed versions are $(1-q)\delta,q\delta$ with $0<q<1/2$, both cell maximizers are full for $0<t'\le q$, as is $R(t')$. Then $D(t')=-\delta V$. The increase in \eqref{apf:smallgain} in this example tends to zero with $q$ by \eqref{apf:scale}.

The \emph{combined} quantity $\Delta(s)$ is nonnegative. Let $K(s)$ be the tuples in $\prod_A S_A(t)$ whose sum belongs to $R(t')$. Then
\begin{align}
 \prod_A S_A(t')&\subseteq\prod_A(S_A(t)\cap R(t'))
                                    \subseteq K(s),\notag\\
 0&\le\delta K(s)-\sum_A\delta S_A(t')\le\Delta(s).
                                                    \label{apf:defect}
\end{align}
Indeed the inclusions follow from nesting and \eqref{apf:images}. The kernel of addition on $K(s)$ has dimension $O(t)$ and its image has dimension at most $\delta R(t')$. In view of \eqref{apf:overlap}, \eqref{apf:images} and monotonicity of the overlap,
\[
 0\le t'\Delta(s)\le
    e^h\left(p_F(t)-\sum_A p_{F_A}(t)\right)+t'D(t')=:J(s).
\]
In fact the first term on the right bounds $t'$ times the overlap of the $B_A(t)$ and hence $t'O(t)$. The peaks are continuous and dimensions of nested subspaces are monotone, giving measurable functions. By \eqref{apf:peak}, \eqref{apf:G}, \eqref{apf:smallgain} and \eqref{apf:retain},
\begin{align}
   \int_\R J(s)\,ds
   &=e^h\Big(\mathcal G(F)-\sum_A\mathcal G(F_A)\Big)+F(V)-F'(V)\notag\\
   &\le3\zeta m\le h\epsilon m .
                                                   \label{apf:defint}
\end{align}
Here $e^h\le2$ and the signed terms can be integrated separately using \eqref{apf:peak}.

Choose $a$ with $e^a|\kappa|\delta V\le\epsilon m$ and then $n\ge1$ with $R(e^{a-h+nh})=0$, possible by the bounded increments of $F$. The integer $n$ now counts layers. Average $\sum_{i=0}^{n-1}J(s+ih)$ over $a-h<s\le a$. These intervals of integration are adjacent after translation, so \eqref{apf:defint} gives some $s$ with sum at most $\epsilon m$. Put
\[
 t_i=e^{s+ih},\qquad R_i=R(t_i),\qquad S_{iA}=S_A(t_i),\qquad
 K_i=K(s+ih),\qquad \Delta_i=\Delta(s+ih).
\]
Thus
\begin{equation}\label{apf:gridbound}
          R_n=0,\qquad t_0|\kappa|\delta V\le\epsilon m,\qquad
                   \sum_{i<n} t_{i+1}\Delta_i\le\epsilon m .
\end{equation}
In addition, since $1+\epsilon=(N_0+1)/N_0$, we have exact integer multiplicities
\begin{equation}\label{apf:reps}
          t_{i+1}=\tau k_i,\qquad \tau=e^s/N_0^n,\qquad
          k_i=(N_0+1)^{i+1}N_0^{n-i-1}\qquad(0\le i<n).
\end{equation}

\subsection{Size and distribution of the layers}\label{apf:layers}

\sectionopening{In this subsection, we estimate the dimensions of the successive quotients on the grid of Section~\ref{apf:grid} and compare the weighted rank of an operator with the mean dimension of its images.}

For $0\le i<n$ take a distinguished complement $U_i$ of $R_{i+1}$ in $R_i$ and a projection $p_i:V\to U_i$ vanishing on $R_{i+1}$ and on a chosen complement of $R_i$. Regard $p_i$ also as an endomorphism of $V$. Put
\[
 L_{il}(\omega)=\psi'(\omega,l)\cap S_{i,P\omega},\qquad
 \beta_{il}(\omega)=p_i L_{il}(\omega),\qquad
 b_0(\omega)=\sum_{i,l}\delta\beta_{il}(\omega).
\]
These are simple and $b_0\le m$ pointwise. Indeed $\beta_{il}(\omega)\subseteq p_i(\psi(\omega,l)\cap R_i)$, of dimension $\delta(\psi(\omega,l)\cap R_i)-\delta(\psi(\omega,l)\cap R_{i+1})$. Sum over $i$ and use \eqref{apf:sizelim}.

For the other direction,
\[
 \int b_0\,d\mu
    =\sum_{i,A}\big(F'_A(S_{iA})-F'_A(S_{iA}\cap R_{i+1})\big).
\]
Replacing $S_{iA}\cap R_{i+1}$ by the smaller $S_{i+1,A}$ increases each term by at most
\[
       t_{i+1}\big(\delta(S_{iA}\cap R_{i+1})-\delta S_{i+1,A}\big)
\]
by \eqref{apf:peaka} for $F'_A$ at $t_{i+1}$. Summed over $A$ these bounds are at most $t_{i+1}\Delta_i$ by \eqref{apf:defect}. The changed sum telescopes to $\sum_A F'_A(S_{0A})$ by $S_{nA}\subseteq R_n=0$.

By \eqref{apf:peaka} at $t_0$, $\big|F'(V)-\sum_A F'_A(S_{0A})\big|\le t_0|\kappa|\delta V$. Thus \eqref{apf:retain} and \eqref{apf:gridbound} imply
\begin{equation}\label{apf:lower}
         \int b_0\,d\mu\ge(1-\zeta-2\epsilon)m\ge(1-3\epsilon)m .
\end{equation}

For arbitrary distinguished $Y_i\subseteq U_i$ put $Z_i=R_i\cap p_i^{-1}Y_i$. Then $R_{i+1}\subseteq Z_i$ and for every $X\subseteq V$,
\[
 \delta(X\cap Z_i)-\delta(X\cap R_{i+1})
                   =\delta(p_i(X\cap R_i)\cap Y_i)
\]
by restriction of the projection. Apply this to $X=\psi(\omega,l)$, sum over $l$ and integrate. Since $\beta_{il}(\omega)\subseteq p_i(X\cap R_i)$, this and \eqref{apf:peaka} give
\[
 \int\sum_l\delta(\beta_{il}(\omega)\cap Y_i)\,d\mu\le F(Z_i)-F(R_{i+1})
   \le t_{i+1}(\delta Z_i-\delta R_{i+1})=t_{i+1}\delta Y_i .
\]
Hence
\begin{equation}\label{apf:layercap}
          \int\sum_{i,l}\delta(\beta_{il}\cap Y_i)\,d\mu
                         \le\sum_{i<n} t_{i+1}\delta Y_i.
\end{equation}

Put $Z=\sum_i t_{i+1}\delta U_i$. Taking $Y_i=U_i$ gives $Z\ge(1-3\epsilon)m\ge m/2$. On the other hand $t_i\delta U_i\le F(R_i)-F(R_{i+1})$ by \eqref{apf:peaka}. Since $t_{i+1}=(1+\epsilon)t_i$, summation yields
\begin{equation}\label{apf:Z}
                    m/2\le Z\le(1+\epsilon)m .
\end{equation}

Take the ring $R=\prod_{i<n}\End(U_i)$ of tuples of distinguished endomorphisms. A zero layer contributes only its zero map and can be omitted. Write
\begin{equation}\label{apf:NN}
         N(x)=\frac1Z\sum_i t_{i+1} r(x_i),\qquad
         B_x=\int\sum_{i,l}\delta\big(x_i\beta_{il}(\omega)\big)\,d\mu .
\end{equation}
Applying \eqref{apf:layercap} to $Y_i=\ker x_i$ and using \eqref{apf:lower} gives
\[
           (1-3\epsilon)m-B_x\le Z(1-N(x)).
\]
Since $0\le N(x)\le1$, the upper bound in \eqref{apf:Z} implies
\begin{equation}\label{apf:spreadraw}
                       N(x)\le B_x/m+4\epsilon .
\end{equation}
Indeed $(1+\epsilon)m\,N(x)\le B_x+4\epsilon m$.

\subsection{Gluing maps on one layer}\label{apf:glue}

\sectionopening{In this subsection, we combine the maps on individual cells into one operator on each layer of Section~\ref{apf:layers} and bound the dimension of the space of errors.}

For any family of distinguished endomorphisms $a=(a_A)_{A\in\kappa}$ of $V$ satisfying
\[
                    a_A S_{i+1,A}\subseteq R_{i+1}
                               \qquad(A\in\kappa,\ i<n),
\]
we construct a tuple $x(a)\in R$ and error spaces $D_i(a)\subseteq U_i$ with
\begin{equation}\label{apf:glued}
     x_i(a)p_i v-p_i a_Av\in D_i(a)\quad(v\in S_{iA}),\qquad
                             \delta D_i(a)\le\Delta_i .
\end{equation}
For a fixed $i$ consider
\[
 H_a:\prod_A S_{iA}\longrightarrow U_i,\qquad
                          H_a(v)=p_i\sum_A a_Av_A .
\]
Use $H_1$ for the constant identity family. Its kernel is precisely $K_i$ of \eqref{apf:defect} since all $S_{iA}$ lie in $R_i$. Choose $u:U_i\to\prod_A S_{iA}$ with $H_1uH_1=H_1$ by splitting kernel and image. Set $x_i(a)=H_a u$ and $D_i(a)=H_a(K_i)$. Indeed for the tuple supported at $A$ with entry $v$, the difference between that tuple and its image under $uH_1$ belongs to $K_i$.

This proves the first relation. Since $H_a$ kills $\prod_A S_{i+1,A}$, the bound on the dimension follows from \eqref{apf:defect}. For the constant identity family take instead $x_i(1)=1_{U_i}$ and $D_i(1)=0$, which satisfy both conclusions.

For any $D_i^*\subseteq U_i$ with $\delta D_i^*\le3\Delta_i$ take $y_i$ to be a projection in $U_i$ onto $D_i^*$. By \eqref{apf:gridbound} and \eqref{apf:Z} the tuple $y$ satisfies
\begin{equation}\label{apf:small}
          (1-y_i)D_i^*=0,\qquad
          N(y)\le\frac{3\sum_i t_{i+1}\Delta_i}{Z}\le6\epsilon .
\end{equation}
In particular each $C\in\mathcal D$ gives $a_A=1_V$ on cells in $C$ and zero otherwise. With $x=x(a)$ and $D_i^*=D_i(a)$ we get
\begin{equation}\label{apf:colourraw}
           (1-y_i)(x_i-\mathbf1_C(\omega))\beta_{il}(\omega)=0
                                             \qquad\text{for all }\omega,i,l .
\end{equation}
The families $a_A=g_{\gamma A}$ satisfy the required inclusion by \eqref{apf:images} for $\gamma\in T$, and by their definition as identities for the remaining $\gamma$. For these families write $x_\gamma$, with components $x_{\gamma,i}$, and $D_{i,\gamma}$ for the corresponding errors. In particular $x_1=1_R$.

\subsection{Two simultaneous projected equalities}\label{apf:rel}

\sectionopening{In this subsection, we bound the loss of dimension in comparing the composite of two maps of Section~\ref{apf:glue} with the map for $\gamma\lambda$ after projection.}

Fix $\gamma,\lambda,\gamma\lambda\in T$, a point $\omega$ and an index $l\in\mathcal J$. Write
\[
 \omega'=\lambda\omega,\qquad a=g_{\lambda,P\omega},\quad
 a'=g_{\gamma,P\omega'},\quad a''=g_{\gamma\lambda,P\omega}.
\]
For $0\le i\le n$ set
\[
 E_i=\psi(\omega',l)\cap R_i\cap(a')^{-1}R_i,\qquad
                 W_i=L_{il}(\omega')+E_{i+1}\quad(i<n).
\]
The $E_i$ decrease. By \eqref{apf:images} we have $L_{il}(\omega')\subseteq E_i$ and $W_i\subseteq E_i$. Moreover $aL_{il}(\omega)\subseteq E_i$. Indeed \eqref{apf:inclusion} gives the first constraint, \eqref{apf:images} the second, and $a'a=a''$ on this source by \eqref{apf:mult}, giving the third by \eqref{apf:images}. The definition of $E_i$ uses the larger receiving space $\psi(\omega',l)$, while the source uses $\psi'(\omega,l)$.

If $v\in L_{il}(\omega)$ with $av\in W_i$, write $av=w+u$ with $w\in L_{il}(\omega')$ and $u\in E_{i+1}$. Both $u,a'u$ lie in $R_{i+1}$, so
\begin{equation}\label{apf:paired}
                     p_i av=p_i w,\qquad
                     p_i a''v=p_i a'w .
\end{equation}

Suppose for $z_i\in\End(U_i)$ and $Y_{il}\subseteq U_i$ the pairs just constructed always satisfy $z_i p_i v\in Y_{il}$. Then
\[
  [z_i\beta_{il}(\omega):Y_{il}]
       \le \delta L_{il}(\omega)-\delta\big(L_{il}(\omega)\cap a^{-1}W_i\big)
       =[aL_{il}(\omega):W_i]\le\delta E_i-\delta W_i .
\]
The first inequality uses the map to the quotient by $Y_{il}$. Also $\delta\beta_{il}(\omega')\le\delta W_i-\delta E_{i+1}$ since $p_i E_{i+1}=0$. Summing both estimates telescopes over $i$ to at most $\delta E_0\le\delta\psi(\omega',l)$. Hence if the given criterion holds for each $l$, then by \eqref{apf:sizelim}
\begin{equation}\label{apf:pairloss}
             \sum_{i,l}[z_i\beta_{il}(\omega):Y_{il}]
                          \le m-b_0(\lambda\omega).
\end{equation}

For this product use the spaces
\[
         D_i^*=D_{i,\gamma\lambda}+x_{\gamma,i}D_{i,\lambda}
                                        +D_{i,\gamma}.
\]
They are independent of $\omega,l$ and of dimension at most $3\Delta_i$. Choose the corresponding $y$ in \eqref{apf:small}. For the pairs in \eqref{apf:paired} we have
\begin{align*}
 (x_{\gamma\lambda,i}-x_{\gamma,i}x_{\lambda,i})p_i v
  ={}& (x_{\gamma\lambda,i}p_i v-p_i a''v)\\
     &-x_{\gamma,i}(x_{\lambda,i}p_i v-p_i av)
                                  -(x_{\gamma,i}p_i w-p_i a'w)
       \in D_i^*
\end{align*}
by \eqref{apf:glued}.

Apply \eqref{apf:pairloss} with $z=(1-y)(x_{\gamma\lambda}-x_\gamma x_\lambda)$ and $Y_{il}=0$. Invariance and \eqref{apf:lower} give
\begin{equation}\label{apf:mulraw}
           \int\sum_{i,l}\delta(z_i\beta_{il}(\omega))\,d\mu\le3\epsilon m .
\end{equation}

For a move by $\lambda\in T$ take $\gamma=1$ and $D_i^*=D_{i,\lambda}$ with its own $y$ as in \eqref{apf:small}, again independent of $\omega,l$. By \eqref{apf:glued} and \eqref{apf:paired},
\[
               (1-y_i)x_{\lambda,i}p_i v=(1-y_i)p_iw .
\]
Use \eqref{apf:pairloss} with $z=(1-y)x_\lambda$ and $Y_{il}=(1-y_i)\beta_{il}(\lambda\omega)$. Integration gives
\begin{equation}\label{apf:moveraw}
       \int\sum_{i,l}[(1-y_i)x_{\lambda,i}\beta_{il}(\omega):
                    (1-y_i)\beta_{il}(\lambda\omega)]\,d\mu
                                   \le3\epsilon m .
\end{equation}
The order in this directed difference will allow a factor on the right in the evaluation.

\subsection{Two choices of scale}\label{apf:finish}

\sectionopening{In this subsection, we apply the change of scale of Lemma~\ref{apd:scale} twice to verify the rank and action estimates required in Theorem~\ref{apf:ex}.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{apf:ex}]
We verify all conditions of Definition~\ref{apf:stage}. In the weighted ring $R=\prod_i \End(U_i)$ of Section~\ref{apf:layers}, regularity follows by choosing an inner inverse in each factor using complements of kernel and image. Let $x$ act by $x_i$ on the $k_i$ copies of $U_i$ in
\[
             V_1=\bigoplus_{i<n} U_i^{k_i},\qquad
                     \delta V_1=Z/\tau
\]
by \eqref{apf:reps}. Apply Lemma~\ref{apd:scale} at scale $\tau/Z$ with the prime field acting, and identify the resulting object of dimension one with $H$ by Lemma~\ref{apd:comp}. The action gives a unital homomorphism $o:R\to B$ with
\[
                  r(o(x))=\frac{\tau}{Z}\sum_i k_i r(x_i)=N(x).
\]
In particular $o$ is injective in this construction, since all multiplicities are positive.

For any finite list in $R$ take a packing of arbitrary size $l_0\ge1$ in $H$ and move its matrix units off the supports of all the $U_i$ and all component graphs of the list. The matrix units acting componentwise on $V$ preserve every $U_i$ and commute upon restriction with the given maps, by the disjoint support rule of Section~\ref{apd:actions} applied to spaces and graphs.

They give a unital map $M_{l_0}(\mathbb Z)\to R$. Their diagonal images in each $U_i$ sum directly to $U_i$ and are isomorphic by the off-diagonal units. Each diagonal unit thus has rank $\delta U_i/l_0$ there, so the image $e$ of the last one has $N(e)=Z^{-1}\sum_i t_{i+1}\delta U_i/l_0=1/l_0$. This proves the commuting matrix property.

Next form the unweighted space $\widehat V=\prod_{i<n}\prod_{l\in\mathcal J}U_i$. If necessary enlarge $\mathcal J$ by additional indices with $\beta_{il}=0$ everywhere to ensure $\delta\widehat V\ge m$. This is possible since $Z>0$, and does not change any of the estimates. Set
\[
 A=\End(\widehat V),\qquad
 \Phi(x)=\bigoplus_{0\le i<n,\ l\in\mathcal J} x_i,\qquad
                         \nu(a)=r(a)/m .
\]
Here $A$ uses the distinguished maps, $\Phi$ is unital and $\nu$ is a rank function by \eqref{apd:sylv} and subadditivity of rank. Take an idempotent $s$ of rank $m$ on $\widehat V$ by Lemma~\ref{apc:complement}. For each possible $X=\prod_{i,l}\beta_{il}(\omega)$ choose a map $b_X$ carrying $s\widehat V$ onto $X$ and zero on $(1-s)\widehat V$. This is possible by $\delta X=b_0(\omega)\le m$ and comparison. Thus $b(\omega)=b_X$ is simple with $\nu(b)\le1$ and
\begin{equation}\label{apf:fullimage}
        \im\big(\Phi(x)b(\omega)\big)
       =\Phi(x)b(\omega)(s\widehat V)
       =\prod_{i,l} x_i\beta_{il}(\omega).
\end{equation}

Use Lemma~\ref{apd:scale} again, now with scale $1/m$, writing $J_2$ for the functor and $E=J_2(\widehat V)$. The image of $J_2(s)$ has dimension one, so by comparison there are maps $i_0:H\to E$, $u:E\to H$ with
\[
                        i_0u=J_2(s),\qquad ui_0=1 .
\]

Take $J=\Hom(E,H)$ in the distinguished category and define
\[
                 \Pi(g,a)=gJ_2(a)i_0,\qquad \Theta(a)=uJ_2(a)i_0 .
\]
This evaluation is biadditive, with $r(\Pi(g,a))\le r(J_2(a))=\nu(a)$. The two parameter operations in Definition~\ref{apf:stage}(ii) are $g\mapsto b_0 g$ for $b_0\in B$ and $g\mapsto gJ_2(y)$ for $y\in A$. For $sc=c$ the identity $i_0u=J_2(s)$ gives
\[
              \Pi(g,a)\Theta(c)=\Pi(g,asc)=\Pi(g,ac).
\]
We also have $\Theta(1)=1$ and $r(\Theta(a))=r(sas)/m$, since $i_0\Theta(a)u=J_2(sas)$ and $i_0$ is injective, $u$ surjective.

For fixed $x\in R$ and each $a\in A$ put $L=\Phi(x)a$. Invert $L$ on a kernel complement in $s\widehat V$ and extend this inverse by zero on a complement of $L(s\widehat V)$, obtaining $w\in A$. Then $wL$ restricts to a projection on $s\widehat V$ of rank $\delta L(s\widehat V)$. Take $g_x(a)=u J_2(w)$, using fixed choices for each $a$. It follows that
\[
 r\big(\Pi(g_x(a),\Phi(x)a)-1\big)=r\big(\Theta(wL-1)\big)
                         =1-\frac{\delta L(s\widehat V)}{m}.
\]
At $a=b(\omega)$ integration gives $1-B_x/m\le1-r(o(x))+4\epsilon$ by \eqref{apf:fullimage} and \eqref{apf:spreadraw}. This proves \eqref{apf:spread}.

For $C\in\mathcal D$ take the $x,y$ from \eqref{apf:colourraw}. By \eqref{apf:fullimage} we obtain \eqref{apf:colour} everywhere. Put $\rho(\gamma)=x_\gamma$, so $\rho(1)=1_R$. For each product with $\gamma,\lambda,\gamma\lambda\in T$ take its correction $y$ from \eqref{apf:mulraw}. Formula \eqref{apf:fullimage} gives exactly the rank sum there upon applying $z$ in place of $x$. Division by $m$ gives \eqref{apf:mul} with error at most $3\epsilon$.

Finally for $\lambda\in T$ use the correction from \eqref{apf:moveraw} and put
\[
        L_\omega=\Phi((1-y)x_\lambda)b(\omega),\qquad
        D_\omega=\Phi(1-y)b(\lambda\omega)s .
\]
Project $\im L_\omega$ onto $\im L_\omega\cap\im D_\omega$ and lift the composite with $L_\omega$ through a section of $D_\omega$ on that intersection. This gives $v\in A$ with
\[
         r(L_\omega-D_\omega v)=[\im L_\omega:\im D_\omega].
\]
Indeed the residual map has image exactly the kernel of the chosen projection on $\im L_\omega$. Choose once for each possible pair, and set $c_\lambda(\omega)=sv$, a simple map. By \eqref{apf:fullimage} the right side equals the sum of directed differences in \eqref{apf:moveraw}. Thus \eqref{apf:move} holds with error at most $3\epsilon$. Use $c_\lambda=0$ for $\lambda\notin T$. All the maps satisfy $s c_\lambda=c_\lambda$, proving \eqref{apf:right}.

Every correction has $N(y)\le6\epsilon$ by \eqref{apf:small}, and $6\epsilon\le\eta$. This verifies all assertions of Definition~\ref{apf:stage} and completes the construction of the tower.
\end{proof}

\section{Exact actions and simultaneous evaluation}\label{apg:labels}

\sectionopening{In this section, we derive exact actions and simultaneous rank identities from the tower of Theorem~\ref{apf:ex}.}

The tower gives two kinds of operators: $\Gamma$ and the measurable sets act exactly on a regular algebra $R$, and linear maps $\alpha_i$ out of $R$ evaluate all finite columns in an algebra $M$ of functions. Both act on one coefficient category, with different roles for the projections of measurable sets.

This construction uses the tower, the exceptional multipliers and the shifts of \textit{constantterm} \cite{GLN}. We give a direct simultaneous construction and prove a rank bound also for columns with no left inverse.

\subsection{The statement}\label{apg:result}

\sectionopening{In this subsection, we state the properties of the algebras $R$ and $M$ that we shall realize together in Section~\ref{apg:actions}.}

Assume the hypotheses of Theorem~\ref{apf:ex}; only the probability preserving action and the tower in a rich system $F$ are used. Keep $k=\F_p$. Write $H$ for the generating space of $F$ and $B$ for its operator ring. For a $k$-algebra $D$ and a field extension $L/k$ write $D_L=L\otimes_k D$, $\widehat x=1\otimes x$, with the same notation for vector spaces and linear maps.

A column $(v_i)_{i<h}$ over a ring is \emph{left unimodular} if some coefficient vector $(w_i)_{i<h}$ satisfies $\sum_{i<h}w_i v_i=1$. On functions of $\omega\in\Omega$ write
\[
 P_\gamma u(\omega)=u(\gamma\omega),\qquad
            P_{\gamma\lambda}=P_\lambda P_\gamma,\qquad
            m_\gamma=P_{\gamma^{-1}}.
\]
For an operator ring $O$ let $\operatorname{Simp}(\Omega,O)$ consist of simple functions into $O$ with pointwise operations.

\begin{theorem}\label{apg:state}
There is a rich extension $F_2$ of $F$ with operator ring $O$ and the following additional structure. Matrix ranks after algebraic extension and in the function quotient below are specified in Section~\ref{apg:scalar}.
\begin{enumerate}[label=(\roman*)]
\item A regular $k$-algebra $R$ embeds by a unital map $o:R\to O$. There is a homomorphism $\gamma\mapsto\rho_\gamma$ from $\Gamma$ to $R^\times$ and for every measurable set $A$ an idempotent $e_A\in R$, satisfying
\begin{align}
  e_\Omega&=1,\qquad e_{A\cap C}=e_A e_C,\qquad
                           e_{A\sqcup C}=e_A+e_C,\label{apg:boolean}\\
  e_{\gamma A}\rho_\gamma&=\rho_\gamma e_A,\qquad
                          r(o(e_A))=\mu(A).\label{apg:equiv}
\end{align}
In \eqref{apg:boolean}, $A\sqcup C$ presupposes $A\cap C=\varnothing$.
\item For a countable list of columns $v^j$ of finite lengths $h_j$ over $R_{L_j}$, with $L_j/k$ algebraic, there is a single sequence $(g_i)_{i\ge0}$ in $R$ such that
\begin{equation}\label{apg:row}
          r_{L_j}\left(\sum_{i<h_j}\widehat g_i v_i^j\right)=r_{L_j}(v^j)
                                \qquad\text{for every }j .
\end{equation}
\item There exist an index set $I$ and ultrafilter $\mathcal V$ on $I$. Put
\begin{equation}\label{apg:M}
 M=\prod_I\operatorname{Simp}(\Omega,O)\ \bigg/
       \left\{u:\lim_{\mathcal V}\int r(u_\iota(\omega))\,d\mu=0\right\}.
\end{equation}

Write $d_A$ for the class of the constant family of functions $\mathbf1_A 1_O$. There are $k$-linear maps $\alpha_i:R\to M$ for $i\ge0$ and units $c_\gamma\in M$ for $\gamma\in\Gamma$ with
\begin{align}
        \alpha_i(x e_A)&=d_A\alpha_i(x),\qquad
        \alpha_i(x\rho_\gamma)=P_\gamma(\alpha_i(x))\,c_\gamma ,
                                               \label{apg:sym}\\
        c_1&=1,\qquad c_{\gamma\lambda}=P_\lambda(c_\gamma)c_\lambda .
                                               \label{apg:right}
\end{align}
For every algebraic $L/k$ and every finite column $v$ over $R_L$,
\begin{equation}\label{apg:all}
        r_L\left(\sum_{i<h}(\alpha_i)_L(v_i)\right)\ge r_L(v)
                                  \qquad(v\in R_L^h).
\end{equation}
\end{enumerate}
For left unimodular columns the elements in \eqref{apg:row} and \eqref{apg:all} are units. The maps in (iii) do not depend on $(L,v)$.
\end{theorem}

In (ii), $(g_i)\subset R$ depends on the countable list; in (iii), the $\alpha_i$ are linear, not necessarily multiplicative.

\subsection{The first quotient and the exceptional multipliers}\label{apg:quot}

\sectionopening{In this subsection, we construct the algebra $R$ of Theorem~\ref{apg:state} and give a criterion for vanishing in the quotient module $\mathcal L$.}

Fix a free ultrafilter $\mathcal U$ on the stage indices $n\ge0$. Denote the objects of Definition~\ref{apf:stage} by subscripts $n$, using $h_{\gamma,n}$ for the group lifts, $a_{\gamma,n}$ for the simple maps called $c_\gamma$ there, and $\eta_n=1/(n+1)$. Put
\begin{equation}\label{apg:regular}
  \mathcal P=\prod_n R_n,\qquad
  \mathcal J=\{y\in\mathcal P:\lim_{\mathcal U} N_n(y_n)=0\},
          \qquad R=\mathcal P/\mathcal J,\qquad
            N(\bar x)=\lim_{\mathcal U}N_n(x_n).
\end{equation}
By the rank inequalities, $\mathcal J$ is a two-sided ideal and $N$ a well-defined faithful normalized rank; $R$ is regular (inner inverses coordinatewise in $\mathcal P$). Apply Theorem~\ref{apd:family} to the constant family $F$ to get $F_2$ with embedding $j$ and operator map $\Psi:\prod_n B\to O$; $j$ also denotes the induced homomorphism $B\to O$.

By \eqref{apd:psi}, $o(\bar x)=\Psi((o_n(x_n))_n)$ is a well-defined unital embedding with $r(o(\bar x))=N(\bar x)$; $j$ is used for the evaluations.

For any finite list $y_1,\ldots,y_s\in\mathcal J$ there exists $z\in1+\mathcal J$ with
\begin{equation}\label{apg:kill}
                      z y_j=0\quad(1\le j\le s)
                                  \quad\text{in }\mathcal P .
\end{equation}
Start with $z=1$; at step $j$ put $v=zy_j$, take $w$ with $vwv=v$ and replace $z$ by $(1-vw)z$. Then $(1-vw)zy_j=v-vwv=0$, earlier zeros persist, and $vw\in\mathcal J$.

Now form
\[
 \mathcal A=\prod_n\operatorname{Simp}(\Omega,A_n)\ \bigg/
   \left\{u:\int\nu_n(u_n(\omega))\,d\mu\longrightarrow_{\mathcal U}0\right\}.
\]
Here $\longrightarrow_{\mathcal U}0$ means $\forall\epsilon>0:\ \{n:\int\nu_n(u_n(\omega))\,d\mu<\epsilon\}\in\mathcal U$; no uniform bound on the means is assumed. By the rank inequalities this is a ring quotient. Let $\Phi:\mathcal P\to\mathcal A$ be given by the $\Phi_n$, as constant functions, and
\[
                 \mathcal L=\mathcal A/\Phi(\mathcal J)\mathcal A,
\]
where $\Phi(\mathcal J)\mathcal A=\{\sum_j\Phi(y_j)u_j:\ y_j\in\mathcal J,\ u_j\in\mathcal A\}$ (finite sums) is a right ideal with $\Phi(\mathcal P)\Phi(\mathcal J)\mathcal A\subseteq\Phi(\mathcal J)\mathcal A$, so $\mathcal L$ is an $(R,\mathcal A)$-bimodule. Pullback $P_\gamma$ preserves both quotients, by invariance of $\mu$ and since $\Phi(x)$ is constant in $\omega$. Write $[u]\in\mathcal L$ for the class of $u$.

By \eqref{apg:kill},
\begin{equation}\label{apg:criterion}
 [u]=0\quad\Longleftrightarrow\quad
       \Phi(z)u=0\text{ in }\mathcal A\text{ for some }z\in1+\mathcal J .
\end{equation}
For $\Rightarrow$, if $u=\sum_j\Phi(y_j)u_j$ take $z$ from \eqref{apg:kill} for $y_1,\ldots,y_s$; for $\Leftarrow$, $u=\Phi(1-z)u$. This explains the position of the corrections in Definition~\ref{apf:stage}.

Put $b=(b_n)_n\in\mathcal A$ and define the left $R$-linear map
\[
                \tau:R\longrightarrow\mathcal L,\qquad
                    \tau(\bar x)=[\Phi(x)b] .
\]
The spread estimate \eqref{apf:spread} and the triangle inequality at $1$ give
\begin{equation}\label{apg:separate}
       N_n(x_n)\le
       \int\nu_n(\Phi_n(x_n)b_n(\omega))\,d\mu+\eta_n .
\end{equation}
Indeed $1-r(1-\Pi_n(g,z))\le r(\Pi_n(g,z))\le\nu_n(z)$. If $\tau(\bar x)=[\mathbf1_A b]$, take $z$ as in \eqref{apg:criterion} for $[\Phi(x)b-\mathbf1_Ab]=0$; then $\Phi(zx)b=\mathbf1_A\Phi(z)b$ in $\mathcal A$, of mean rank $\le\mu(A)$ at every stage since $\nu_n(b_n)\le1$. Applying \eqref{apg:separate} to $zx$ gives
\begin{equation}\label{apg:unique}
         \tau(\bar x)=[\mathbf1_A b]\quad\Longrightarrow\quad
                         N(\bar x)\le\mu(A).
\end{equation}
For $A=\varnothing$ this gives $\tau(\bar x)=0\Rightarrow N(\bar x)=0$; since $N$ is faithful, $\tau$ is injective.

\subsection{The group and the measurable sets}\label{apg:act}

\sectionopening{In this subsection, we prove the covariance relation $e_{\gamma A}\rho_\gamma=\rho_\gamma e_A$ of Theorem~\ref{apg:state} in the quotient of Section~\ref{apg:quot}.}

For a measurable $A$ take approximants $A_n\in\mathcal D_n$ given by Theorem~\ref{apf:ex} and choose solutions $x_n,y_n$ in \eqref{apf:colour}. Then $(y_n)_n\in\mathcal J$ and
\[
                    \tau(\bar x)=[\mathbf1_A b].
\]
Indeed replacing $\mathbf1_{A_n} b_n$ by $\mathbf1_A b_n$ changes the mean rank by $\le\mu(A_n\mathbin\triangle A)$, also after multiplication by $\Phi_n(1-y_n)$; now use \eqref{apg:criterion}. By injectivity let $e_A\in R$ be the unique element with $\tau(e_A)=[\mathbf1_Ab]$. Linearity gives $e_\Omega=1$ and $e_{A\sqcup C}=e_A+e_C$. Since indicators commute with the constant left multipliers,
\[
       \tau(e_A e_C)=e_A[\mathbf1_C b]=[\mathbf1_C\mathbf1_A b]
                         =\tau(e_{A\cap C}).
\]
This proves \eqref{apg:boolean}. By \eqref{apg:unique}, $N(e_A)\le\mu(A)$ and $N(e_{A^c})\le\mu(A^c)$, while $1=N(e_A+e_{A^c})\le N(e_A)+N(e_{A^c})$; hence $r(o(e_A))=N(e_A)=\mu(A)$.

Write $\rho_\gamma=\overline{(h_{\gamma,n})_n}\in R$ and
\[
    a_\gamma=[(a_{\gamma,n})_n]_{\mathcal A}\in\mathcal A.
\]
For all $\gamma,\lambda\in\Gamma$, \eqref{apf:mul} holds for all large $n$ with $r(y_n)\le\eta_n$; put $y_n=0$ at earlier stages. Thus \eqref{apg:criterion} gives
\[
             \tau(\rho_{\gamma\lambda}-\rho_\gamma\rho_\lambda)=0.
\]
By injectivity and $h_{1,n}=1$, $\gamma\mapsto\rho_\gamma$ is a homomorphism $\Gamma\to R^\times$. Similarly \eqref{apf:move} gives $\tau(\rho_\gamma)=[(P_\gamma b)a_\gamma]$. Since $P_\gamma$ commutes with left multiplication by $R$, for $x\in R$
\begin{equation}\label{apg:tau}
      \tau(x e_A)=\mathbf1_A\tau(x),\qquad
      \tau(x\rho_\gamma)=P_\gamma(\tau(x))a_\gamma .
\end{equation}
By \eqref{apg:tau} and $P_\gamma\mathbf1_{\gamma A}=\mathbf1_A$,
\[
      \tau(e_{\gamma A}\rho_\gamma)=P_\gamma(\mathbf1_{\gamma A}\tau(1))\,a_\gamma
          =\mathbf1_A\tau(\rho_\gamma)=\tau(\rho_\gamma e_A);
\]
injectivity gives the remaining assertion in \eqref{apg:equiv}.

\subsection{Scalar extension and ranks}\label{apg:scalar}

\sectionopening{In this subsection, we extend the matrix ranks of Section~\ref{apg:quot} to algebraic extensions of $\F_p$.}

For $D=B,O,R_n,R,M$ use ranks of rectangular matrices with $r(1_h)=h$: the image dimension for operator rings, $r\circ o_n$ and $r\circ o$ entrywise for $R_n$ and $R$, and for \eqref{apg:M} (with $I,\mathcal V$ arbitrary for now) the $\mathcal V$-limit of the mean rank over $O$. By \eqref{apd:psi}, ranks on $R$ are the $\mathcal U$-limits of the ranks on $R_n$.

These are well-defined on the quotients: $\max_{i,j}r(X_{ij})\le r(X)\le\sum_{i,j}r(X_{ij})$ (extract entries; sum single-entry matrices), so for fixed size, entrywise ranks $\to0$ imply $r(X)\to0$. In particular the ranks are faithful on $B,O,R,M$, even if some $o_n$ has a kernel.

The rings are regular; for $M$ choose inner inverses of simple functions fibrewise, then pass to the product and quotient.

All these matrix ranks are additive on block direct sums, subadditive, satisfy \eqref{apd:sylv}, and satisfy $r(X)\ge\sum_ir(X_{ii})$ for block triangular $X=(X_{ij})$. For the last, if $X$ is a lower triangular operator matrix, project $\operatorname{im}X$ onto the first target block: it maps onto $\operatorname{im}X_{11}$, with kernel containing the image of the remaining triangular matrix $(X_{ij})_{i,j\ge2}$; apply rank-nullity and induction. The same holds for the induced, integrated and limiting ranks.

Over a regular ring $D$, every finitely generated left ideal is $Df$ with $f^2=f$. Indeed $Dx=Dwx$ and $(wx)^2=wx$ if $xwx=x$. For $De+Dx$ with $e^2=e$, put $v=x(1-e)$, choose $w$ with $vwv=v$, and put $f=(1-e)wv$; then $ef=fe=0$, $vf=v$, $f^2=f$, so $Df=Dv$ and $De+Dx=D(e+f)$. Induct on the number of generators.

Every finitely generated submodule $Q$ of a finite free left module is a summand. The projection of $Q$ to the first coordinate is a summand of $D$, so $Q$ splits onto it (lift the projection from the free module $D$); the kernel is then a summand of $Q$, finitely generated by projecting a generating set.

The section of the image is a graph over that ideal. Extend its other coordinates by zero on a complement of the ideal and subtract this extension by a shear of the free module. This reduces to the first-coordinate ideal and the kernel in the remaining coordinates, proving the claim by induction. In particular every rectangular matrix acting by right multiplication between finite free left modules has image a direct summand.

Splitting the surjection onto the image and extending the section by zero on a complement gives, in matrices, a rectangular inner inverse.

For a finite extension $E/k$ of degree $d$, let $E$ act on itself by multiplication in a $k$-basis beginning with $1$. Then $D_E$ is identified with the $d\times d$ matrices over $D$ commuting with $E$: on the free right module $D^d$ such a matrix is determined by its first column, the basis columns being $E$-multiples of the first, and every first column comes from a unique element of $D_E$. Apply this blockwise to rectangular matrices, write $\widetilde X$ for the expansion, and put
\begin{equation}\label{apg:restr}
                          r_E(X)=d^{-1}r(\widetilde X).
\end{equation}

Changing basis, or applying Frobenius to the scalar coefficients, preserves $r_E$ (invertible changes of basis). For finite $E'\supseteq E$, a basis of $E'$ over $E$ followed by the basis of $E$ over $k$ repeats the old blocks up to permutation, so $r_{E'}=r_E$ on matrices over $D_E$. Hence \eqref{apg:restr} defines $r_L$ for algebraic $L/k$, via any finite subextension containing the scalars involved. For $L\subseteq L'$ one has $D_L\subseteq D_{L'}$ (extend a basis).

Regularity persists, also for rectangular matrices: given $Y$ with $\widetilde XY\widetilde X=\widetilde X$, put
\[
                      Y'=\frac1{p^d-1}\sum_{\lambda\in E^\times}\lambda_{\rm out}\,Y\,\lambda_{\rm in}^{-1}
\]
($\lambda$ acting on the target and source of $Y$; $|E^\times|=p^d-1$ is invertible in $k$). Each term satisfies the identity of $Y$ since $\widetilde X$ commutes with $E$, so $\widetilde XY'\widetilde X=\widetilde X$; and $Y'$ commutes with $E^\times$, hence with $E$, so it is the expansion of an inner inverse over $D_E$.

The same holds over $L$ via finite subextensions, and the matrix inequalities above persist by expansion. Write $N_{n,E}$ for the rank induced by $o_n$ after this operation.

For finite $E$, scalar extension commutes with the products and rank quotients defining $R,M$: use the $d$ basis coefficients in each factor (on a common refinement of the fibres of simple functions). Each coefficient is an entry of the expanded block, and each block entry is a fixed $k$-linear combination of the coefficients, so both zero-rank conditions mean vanishing limiting rank of all $d$ coefficients. Hence all fixed-size matrix ranks in these quotients are the respective ultralimits after extension.

An $h\times h$ matrix $X$ over these regular rings with faithful ranks is a unit iff $r(X)=h$. Necessity follows from the product bound. If $r(X)=h$, take $Y$ with $XYX=X$; then $r(XY)=r(YX)=h$ since $X=(XY)X=X(YX)$. For any idempotent $P$ of this size put $U=(P,1-P)$ and $V=\left(\begin{smallmatrix}P\\1-P\end{smallmatrix}\right)$. Then $UV=1$ and $VU=\operatorname{diag}(P,1-P)$.

Both are idempotent, $VU$ factors through $1_h$, and $1_h=U(VU)V$; hence $r(P)+r(1-P)=r(VU)=h$. For $P=XY,YX$ this gives $r(1-XY)=r(1-YX)=0$, so $XY=YX=1$ by faithfulness. A left unimodular column has rank $1$ by the product bound, so the unit assertions of Theorem~\ref{apg:state} follow from the rank assertions.

\subsection{Choosing one coefficient vector for many columns}\label{apg:shift}

\sectionopening{In this subsection, we use commuting matrix units to preserve the ranks of countably many columns as required in Theorem~\ref{apg:state}.}

Let $D=B$ or $R_n$, with its matrix ranks. Both admit commuting matrix rings in the sense of Section~\ref{apf:target}: for $B$, conjugate matrix units by a packing of arbitrary size and move the units off the supports of the finite set, as in Section~\ref{apf:finish}; for $R_n$ it is required in Definition~\ref{apf:stage}(i). Since $pD=0$, the homomorphisms factor through matrices over $k$.

Let $X,Y\in D_E$, $E/k$ finite. Choose commuting matrix units of size $m$ for all basis coefficients of $X,Y$, and let $S$ be the image of the forward shift on $m$ column coordinates, carrying a basis vector to the next and the last to zero. For every $b\in E$ we claim
\begin{equation}\label{apg:shiftbound}
          r_E(X+\widehat S Y)\ \ge\ r_E(X+bY)-r(E_{mm})
\end{equation}
where $E_{mm}\in D$ is the last diagonal unit. Extend the matrix homomorphism to $M_m(E)\to D_E$. Let $C$ be the matrix of multiplication by $t$ on $E[t]/(t-b)^m$ in the basis $(t^i)_{i<m}$; it differs from the forward shift only in its last column, and in the basis $((t-b)^i)_{i<m}$ it is $bI+S$.

In $D_E$, since $X,Y$ commute with the image of $M_m(E)$, $X+CY$ is conjugate to $X+bY+\widehat S Y$.

In the operator realization after expansion for $E$, the diagonal units split the space into $m$ summands, on which $X+bY$ is block diagonal and $\widehat SY$ strictly block lower triangular; the triangular bound gives $r_E(X+CY)\ge r_E(X+bY)$. Finally $(C-\widehat S)Y=Y(C-\widehat S)=Y(C-\widehat S)\widehat E_{mm}$ has rank $\le r(E_{mm})$. This proves \eqref{apg:shiftbound}; no commutation between $X$ and $Y$ is used.

\begin{lemma}\label{apg:many}
Let $T$ be a commutative additive monoid. Let $E_j/k$ be finitely many finite fields and $Y_j:T\to D_{E_j}$ additive maps admitting simultaneous left multiplication:
\[
 \forall v\in T\ \forall z\in D\ \exists v'\in T:\quad Y_j(v')=\widehat zY_j(v)\quad\text{for all }j.
\]
Given $C_j\in\operatorname{span}_{E_j}Y_j(T)$ and $\delta>0$, there is a single $v\in T$ such that
\[
                 r_{E_j}(Y_j(v))\ge r_{E_j}(C_j)-\delta
                                          \quad\text{for every }j .
\]
\end{lemma}

\begin{proof}
Write $C_j=\sum_{a=1}^l b_{ja}Y_j(v_a)$ with $b_{ja}\in E_j$, concatenating the lists and padding by zeros; if $l=0$ take $v=0$. For $a=1,\ldots,l$ replace the column $(b_{ja})_j$ by one shift $\widehat S_a$, built from commuting matrix units (of a size depending on $a$) for all basis coefficients of $Y_j(v_a)$ and of the rest of the current sum (including terms shifted earlier), for all $j$, with last diagonal rank $\le\delta/l$; this is one application of the commuting matrix ring property in $D$. By \eqref{apg:shiftbound} each $r_{E_j}$ drops by $\le\delta/l$ per step, hence by $\le\delta$ in total. By left multiplication and additivity, $\sum_a\widehat S_aY_j(v_a)=Y_j(v)$ for all $j$, for a single $v\in T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{apg:state}(ii)]
Choose a finite field $E_j\subseteq L_j$ containing the coefficients of each column $v^j$ and lift its entries to $v^j_{i,n}\in(R_n)_{E_j}$ by Section~\ref{apg:scalar}. Exhaust the countable list by increasing finite lists. At stage $n$ let $h_*$ be the maximum length in its list and apply Lemma~\ref{apg:many} with $D=R_n$, $T=R_n^{h_*}$, and
\[
               Y_j(g)=\sum_{i<h_j}\widehat g_i v^j_{i,n}.
\]
Left multiplication acts componentwise. For a rectangular inner inverse $w$ of $v^j_n$ put $C_j=wv^j_n$; then $r_{E_j}(C_j)=r_{E_j}(v^j_n)$ by $v^j_nwv^j_n=v^j_n$ and the product inequalities, and $C_j\in\operatorname{span}_{E_j}Y_j(T)$ by expanding $w$ in a basis of $E_j$.

Use loss $\delta=\eta_n$ and pad the resulting coefficient vector $(g_{i,n})_i$ by zeros (zero at empty stages). For each fixed $j$ and all large $n$,
\[
 r_{E_j}(v^j_n)-\eta_n\le r_{E_j}\Big(\sum_{i<h_j}\widehat g_{i,n}v^j_{i,n}\Big)\le r_{E_j}(v^j_n),
\]
the upper bound by the product bound. Put $g_i=\overline{(g_{i,n})_n}\in R$ and pass to ultralimits to get \eqref{apg:row}; no uniformity in $j$ is needed.
\end{proof}

\subsection{A rank inequality for left ideals}\label{apg:ideals}

\sectionopening{In this subsection, we prove the rank inequality for left ideals needed in Section~\ref{apg:evaluate} uniformly over finite extensions of $\F_p$.}

The simultaneous evaluation needs a version of \eqref{apg:separate} uniform in finite scalar extensions.

For a left ideal $I$ of any of the regular algebras $D$ above put
\[
                    \lambda_D(I)=\sup_{x\in I} r(x).
\]
Then $\lambda_D(De)=r(e)$ for $e^2=e$. If $I=\sum_iDv_i$ for a column $v$, then $I=De$ with $e^2=e$ by Section~\ref{apg:scalar}, and $e=wv$, $v=ue$ for a coefficient vector $w$ and a column $u$, so $\lambda_D(I)=r(v)$.

For finitely generated left ideals the sum and intersection are finitely generated and
\begin{equation}\label{apg:mod}
       \lambda_D(I)+\lambda_D(J)
                   =\lambda_D(I+J)+\lambda_D(I\cap J).
\end{equation}
Indeed the addition map $I\oplus J\to I+J$ splits since $I+J$ is a summand of $D$, and its kernel $\{(t,-t):t\in I\cap J\}\cong I\cap J$ is therefore finitely generated. Isomorphic summands of finite free left modules have projection matrices of equal rank: extending an isomorphism and its inverse by zero on the complements gives matrices $A,C$ (right multiplications on coefficient vectors) with $P=AQC$, $Q=CPA$ for the source and target projections $P,Q$. Now \eqref{apg:mod} follows from additivity on direct sums.

For arbitrary left ideals the needed direction of \eqref{apg:mod} is
\begin{equation}\label{apg:submod}
       \lambda_D(I)+\lambda_D(J)
                   \ge\lambda_D(I+J)+\lambda_D(I\cap J).
\end{equation}
For $x=i+j\in I+J$ and $y\in I\cap J$, \eqref{apg:mod} for $Di+Dy$ and $Dj+Dy$ gives
\[
 \lambda_D(I)+\lambda_D(J)\ge\lambda_D(Di+Dy)+\lambda_D(Dj+Dy)\ge r(x)+r(y),
\]
since $x\in Di+Dj+Dy$ and $y\in(Di+Dy)\cap(Dj+Dy)$. Take suprema over $x$ and $y$ independently to get \eqref{apg:submod}.

Fix a stage $n$ and a finite extension $E/k$ of degree $d$. For $g\in J_n$ and $a\in A_n$ put
\[
          H_{g,a}:R_n\longrightarrow B,\qquad
                 H_{g,a}(t)=\Pi_n(g,\Phi_n(t)a).
\]
This map is $k$-linear by additivity. For a finitely generated left ideal $U\subseteq(R_n)_E$ put
\[
                 W_a(U)=\sum_{t\in U,\ g\in J_n}B_E\,(H_{g,a})_E(t)\ \subseteq B_E .
\]
Use $\lambda_R,\lambda_B$ for the ideal ranks in $(R_n)_E,B_E$, respectively.

\begin{lemma}\label{apg:uniform}
For every such $U$ one has
\begin{equation}\label{apg:extend}
             \int\lambda_B(W_{b_n(\omega)}(U))\,d\mu(\omega)
                              \ge \lambda_R(U)-\eta_n .
\end{equation}
The error $\eta_n$ is independent of $d$.
\end{lemma}

\begin{proof}
The integral in \eqref{apg:extend} is a finite sum. First let $U=(R_n)_E\widehat x$ with $x\in R_n$; then $\lambda_R(U)=N_n(x)$ by the column formula. For $a\in\operatorname{range}b_n$, $W_a(U)$ contains the scalar extension of $\Pi_n(g_x(a),\Phi_n(x)a)$ from \eqref{apf:spread}, whose rank is $\ge1-r(1-\Pi_n(g_x(a),\Phi_n(x)a))$. Integrating gives \eqref{apg:extend} in this case.

For general $U$ put
\[
 \Delta(U)=\lambda_R(U)-\int\lambda_B(W_{b_n}(U))\,d\mu .
\]
Since $W_a(U+U')=W_a(U)+W_a(U')$ (additivity) and $W_a(U\cap U')\subseteq W_a(U)\cap W_a(U')$, \eqref{apg:mod} on the source and \eqref{apg:submod} on the target give
\begin{equation}\label{apg:deficit}
         \Delta(U)+\Delta(U')\le\Delta(U+U')+\Delta(U\cap U').
\end{equation}
Frobenius $\sigma$ on the $E$-factor preserves ranks and commutes with the extended maps, so $W_a(\sigma U)=\sigma W_a(U)$ and $\Delta(\sigma U)=\Delta(U)$.

Let $D_*=\sup_U\Delta(U)\le1$ over finitely generated $U$. Given $\xi>0$ choose $U$ with $\Delta(U)>D_*-\xi$. Then $U^\#=\sum_{j=0}^{d-1}\sigma^j U$ is $\sigma$-invariant, as $\sigma^d=1$ on $E$. Adding one conjugate at a time, \eqref{apg:deficit} with intersection term $\le D_*$ (finite generation) gives
\[
                           \Delta(U^\#)>D_*-d\xi .
\]
Let $y=\sum_{\ell=1}^d b_\ell\otimes y_\ell$ be a generator of $U^\#$, $(b_\ell)$ a $k$-basis of $E$. Then $\sigma^jy=\sum_\ell b_\ell^{p^j}\otimes y_\ell\in U^\#$, and $(b_\ell^{p^j})_{0\le j<d,\,1\le\ell\le d}$ is invertible: a relation $\sum_{j<d}c_jb_\ell^{p^j}=0$ for all $\ell$ with $(c_j)\ne0$ makes the $k$-linear polynomial $\sum_{j<d}c_jX^{p^j}$, of degree $\le p^{d-1}$, vanish on all $p^d$ elements of $E$.

Hence $\widehat y_\ell\in U^\#$ for all $\ell$; applied to finitely many generators, $U^\#$ is the extension of a finitely generated, hence principal (Section~\ref{apg:scalar}), left ideal of $R_n$. The first case gives $\Delta(U^\#)\le\eta_n$; letting $\xi\to0$, $D_*\le\eta_n$.
\end{proof}

\subsection{A common family of evaluation maps}\label{apg:evaluate}

\sectionopening{In this subsection, we use the inequality of Section~\ref{apg:ideals} to construct the maps $\alpha_i:R\to M$ of Theorem~\ref{apg:state}.}

Let $I=\{(n,g):n\ge0,\ g=(g_i)_{i\ge0}\text{ finitely supported in }J_n\}$. A \emph{lifted column} $v$ consists of a finite extension $E/k$, a column of length $h$ over $R_E$, denoted $\bar v$, and any lifts $v_{i,n}\in(R_n)_E$ of its entries. Taking for $E$ the field structures on $k^d$ ($d\ge1$) compatible with its $k$-vector space structure gives a set of lifted columns covering all finite extensions by transport of structure. Write
\[
          T_v(n,g,a)=\sum_{i<h}(H_{g_i,a})_E(v_{i,n}).
\]

We require of an ultrafilter $\mathcal V$ on $I$ that $\{(n,g):n\in U_0\}\in\mathcal V$ for each $U_0\in\mathcal U$, and the following, each on a member of $\mathcal V$ depending on the requirement: for each $y\in\mathcal J$,
\begin{equation}\label{apg:ann}
        \Pi_n(g_i,\Phi_n(y_n)a)=0\qquad (i\ge0,\ a\in A_n),
\end{equation}
and for each lifted column $v$ and $\delta>0$,
\begin{equation}\label{apg:test}
      \int r_E\big(T_v(n,g,b_n(\omega))\big)\,d\mu(\omega)
                                         > r_E(\bar v)-\delta.
\end{equation}

\begin{lemma}\label{apg:compatible}
Every finite list of these requirements can be met by one pair $(n,g)$.
\end{lemma}

\begin{proof}
Let $U_0$ be the intersection of the specified members of $\mathcal U$. If the list contains no requirement of the form \eqref{apg:test}, take $g=0$ and any $n\in U_0$. Otherwise let $\delta$ be the minimal tolerance, choose $z$ by \eqref{apg:kill} for the finitely many $y$ in \eqref{apg:ann}, and put $u_{i,n}=\widehat z_n v_{i,n}$ for each lifted column in the list; since $\bar z=1$, $u_n$ represents $\bar v$. Choose $n\in U_0$ with
\[
                   N_{n,E}(u_n)-3\eta_n>r_E(\bar v)-\delta
\]
for all lifted columns in the list, by the ultralimit formula in Section~\ref{apg:scalar}.

Consider the finitely many pairs $(v,a)$ with $v$ a lifted column in the list and $a\in\operatorname{range}b_n$. Let $h_*$ be the maximal length and use $T=J_n^{h_*}$ with
\[
                  Y_{v,a}(g')=\sum_{i<h}(H_{g'_i,a})_E(u_{i,n}).
\]
Simultaneous left multiplication by $B$ holds by Definition~\ref{apf:stage}(ii), the new parameter in each coordinate working for every argument. For $U_v=\sum_{i<h}(R_n)_Eu_{i,n}$,
\begin{equation}\label{apg:span}
                 \operatorname{span}_E Y_{v,a}(T)= W_a(U_v).
\end{equation}
Indeed the left side lies in $W_a(U_v)$ and is a left ideal, by the multiplication property and scalar expansion. Conversely write $t\in U_v$ as $\sum_i\sum(\lambda\otimes x)u_{i,n}$ with pure tensors $\lambda\otimes x$; the term of $(H_{g_0,a})_E(t)$ for $(\lambda\otimes x)u_{i,n}$ is $\lambda\,Y_{v,a}(g')$ with $g'$ supported at $i$, by precomposing $\Pi_n(g_0,-)$ with left multiplication by $\Phi_n(x)$. This proves \eqref{apg:span}.

For each pair choose a target in $W_a(U_v)$ of rank $\ge\lambda_B(W_a(U_v))-\eta_n$, and apply Lemma~\ref{apg:many} with $D=B$ and loss $\eta_n$; it supplies one $g'\in T$ for all pairs. Absorb $z_n$ by choosing $g_i$ with
\[
           \Pi_n(g_i,w)=\Pi_n(g'_i,\Phi_n(z_n)w)
                                  \qquad\text{for all }w\in A_n
\]
for $i<h_*$, and $g_i=0$ for $i\ge h_*$. Then \eqref{apg:ann} holds exactly since $z_n y_n=0$, and $T_v(n,g,a)=Y_{v,a}(g')$ for each pair, so the mean rank at $a=b_n$ is at least
\[
        \int\lambda_B(W_{b_n}(U_v))\,d\mu-2\eta_n
                \ \ge\ \lambda_R(U_v)-3\eta_n
                \ =\ N_{n,E}(u_n)-3\eta_n
\]
by Lemma~\ref{apg:uniform} and the column formula. This proves \eqref{apg:test}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{apg:state}]
By Lemma~\ref{apg:compatible} the required sets generate a proper filter; a maximal proper extension (union of chains) is an ultrafilter $\mathcal V$, projecting to $\mathcal U$ on the first index. Construct $M$ by \eqref{apg:M}. By invariance of $\mu$, $P_\gamma$ preserves its defining ideal; $d_A$ is central with $r(d_A)=\mu(A)$.

For $u$ represented by $(u_n)$ in $\mathcal A$ put
\[
           \Lambda_i([u])=
              \big[j\big(\Pi_n(g_i,u_n(\omega))\big)\big]_{\mathcal V}.
\]
This is independent of the representative in $\mathcal A$, since $j$ preserves ranks, $r(\Pi_n(g,w)-\Pi_n(g,w'))\le\nu_n(w-w')$, and $\mathcal V$ projects to $\mathcal U$; it vanishes on $\Phi(\mathcal J)\mathcal A$ by \eqref{apg:ann}. Thus $\Lambda_i:\mathcal L\to M$ is $k$-linear, $\Lambda_i([\mathbf1_Au])=d_A\Lambda_i([u])$, and $\Lambda_iP_\gamma=P_\gamma\Lambda_i$ ($g_i$ is constant in $\omega$). By \eqref{apf:right},
\[
  \Lambda_i([u a_\gamma])=\Lambda_i([u])c_\gamma,\qquad
  c_\gamma=\big[j\big(\Theta_n(a_{\gamma,n}(\omega))\big)\big]_{\mathcal V}.
\]
All functions involved are simple (finite ranges). Put $\alpha_i=\Lambda_i\tau$; then \eqref{apg:tau} gives \eqref{apg:sym}.

For finite $E$ and a lifted column $v$ with column $\bar v$, the sum in \eqref{apg:all} is represented by $j_E(T_v(n,g,b_n(\omega)))$ (expand each entry in a $k$-basis). Since $j$, hence $j_E$ by \eqref{apg:restr}, preserves matrix ranks, \eqref{apg:test} with $\delta\to0$ gives \eqref{apg:all} for $E$; for algebraic $L$ use a finite subextension containing the coefficients, with the same maps. The unit assertions follow from the full rank criterion in Section~\ref{apg:scalar}.

In particular $\alpha_0(1),\alpha_0(\rho_\gamma)$ are units, so by \eqref{apg:sym} $c_\gamma$ is a unit and $c_1=1$. Evaluating $\alpha_0(\rho_{\gamma\lambda})$ in two ways gives
\[
     P_{\gamma\lambda}(\alpha_0(1))c_{\gamma\lambda}
       =P_\lambda P_\gamma(\alpha_0(1))P_\lambda(c_\gamma)c_\lambda .
\]
Cancelling the unit $P_{\gamma\lambda}(\alpha_0(1))=P_\lambda P_\gamma(\alpha_0(1))$ gives \eqref{apg:right}; no group law for $\Theta_n$ at a stage is used.
\end{proof}

\begin{corollary}\label{apg:local}
Each $(\alpha_i)_L$ is injective. If in $R_L$ one has
$\sum_{i<h} w_i v_i\widehat e_A=\widehat e_A$, then
$\widehat d_A\sum_{i<h}(\alpha_i)_L(v_i)$ is a unit in the corner $\widehat d_A M_L$.
\end{corollary}

\begin{proof}
Injectivity: apply \eqref{apg:all} to columns with a single nonzero entry and use faithfulness. For the local assertion, $v'=(v_i\widehat e_A)_{i<h}$ has $r_L(v')=\mu(A)$: $\ge$ by $\sum_iw_iv'_i=\widehat e_A$, and $\le$ since $v'=v'\widehat e_A$. By \eqref{apg:sym}, $\sum_i(\alpha_i)_L(v'_i)=\widehat d_A\sum_i(\alpha_i)_L(v_i)$, of rank $\mu(A)$ by \eqref{apg:all} and factorization through $\widehat d_A$. The corner is regular (sandwich an inner inverse between copies of $\widehat d_A$), and the unit argument of Section~\ref{apg:scalar} with $r(\widehat d_A)=\mu(A)$ in place of $h$ gives the claim, also for the zero corner.
\end{proof}

\subsection{Why the stage index alone can fail}

\sectionopening{In this subsection, we give an example showing why the construction of Section~\ref{apg:evaluate} may require several choices at each stage.}

\begin{example}\label{apg:binary}
Even with faithful $o_n$ one need not be able to use a single $g_n\in J_n$ at each stage in
\[
          x\longmapsto
             [\Pi_n(g_n,\Phi_n(x_n)b_n(\omega))]_{\mathcal U}.
\]
The formula may fail to descend to $R$ whenever the value at $1$ is a unit.
\end{example}

\begin{proof}
Use the trivial group on the space of fair independent binary digits, and at stage $n$ let $t\in\{1,\ldots,l\}$ be the index given by the first $n$ digits, where $l=2^n$. Choose matrix units $E_{ij}$ from a packing of size $l$ in $B$. Put $R_n=A_n=B$, $o_n=\Phi_n=\mathrm{id}_B$, $\nu_n(w)=l r(w)$, $s=E_{11}$ and $b_n=E_{t1}$. Here $r(E_{jj})=1/l$ for all $j$.

Sets determined by the first $n$ digits are represented exactly by sums of the corresponding diagonal units, and they approximate every measurable set in measure.

Use $J_n=\Hom(H^l,H)$, and write $D(w)$ for $l$ copies of $w$ on $H^l$. The column $i_0=(E_{1j})_j$ and the $1\times l$ matrix $u=(E_{j1})_j$ have $ui_0=1$ and $i_0u=D(s)$. As in Section~\ref{apf:finish}, set
\[
          \Pi_n(g,w)=gD(w)i_0,\qquad \Theta_n(w)=uD(w)i_0.
\]
The rank bound $r(\Pi_n(g,w))\le\nu_n(w)$ and both parameter operations are immediate. Take $h_{1,n}=1$, $a_{1,n}=s$ for the conditions on the group, exact since $b_ns=b_n$ and $\Theta_n(s)=1$. The commuting matrix rings are available in $B$ by disjoint supports. For $x\in B$ use the inverse on a kernel complement as in Section~\ref{apf:finish}, giving at $b_n=E_{t1}$ a value of $\Pi_n$ that is a projection of rank $l\delta(x E_{tt}H)$.

Indeed $E_{t1}$ maps $sH$ isomorphically onto $E_{tt}H$, and the mean rank is $\sum_t\delta(x E_{tt}H)\ge r(x)$ since $\sum_t xE_{tt}H=xH$. This proves \eqref{apf:spread} with zero error.

Suppose given $g_n\in J_n$ at each index with value at $1$ a unit in the rank quotient, so that the limiting mean rank there is one. Choose $j_n$ maximizing $r(\Pi_n(g_n,E_{j1}))$ over $1\le j\le l$ and put $x_n=\sum_t E_{j_n t}$. Then $r(x_n)=1/l$ (its image is $E_{j_nj_n}H$), $x_nb_n=E_{j_n1}$ pointwise, and
\[
   r\big(\Pi_n(g_n,x_nb_n(\omega))\big)=\max_{j\le l}r\big(\Pi_n(g_n,E_{j1})\big)
       \ge\int r\big(\Pi_n(g_n,b_n(\omega))\big)\,d\mu .
\]
Thus $\bar x=0$ (as $N_n(x_n)=1/l\to0$) while its evaluation has limiting rank one. The contradiction also covers arbitrary prescribed left corrections at those indices, since the precomposition rule absorbs them in $g_n$.
\end{proof}

\subsection{The two actions on a single realization}\label{apg:actions}

\sectionopening{In this subsection, we realize the two algebras of Theorem~\ref{apg:state} on the same category while preserving the prescribed projections.}

Use the categories with real length and the convention \emph{over $F$} of Section~\ref{apd:common}. We keep the original $F$ and the particular $F_2$ constructed in Section~\ref{apg:quot}. Write $F_*\ge F$ for a rich system with a chosen embedding from $F$.

A \emph{colouring} of an object $W$ consists of endomorphisms $p_A$ for all measurable sets, satisfying \eqref{apg:boolean} with $p$ in place of $e$, and satisfying
\begin{equation}\label{apg:ac}
               r(p_A)\le C_W\mu(A)
\end{equation}
for some constant $C_W\in[0,\infty)$. A map of move $\gamma$ between coloured objects is an $f:W\to W'$ with $fp_A=p'_{\gamma A}f$ for all measurable $A$.

\begin{proposition}\label{apg:real}
Let $K$ be a field of characteristic $p$ and $\mathcal C$ a category with length over $K$, over $F_*$ for any $F_*\ge F$. There is a rich system $T\ge F_*$ with central $K$ and a scale-one realization $J:\mathcal C\to\mathcal S(T)$ over $K$ with the following simultaneous actions.
\begin{enumerate}[label=(\roman*)]
\item $R$ acts naturally on $J$, by $U_W(x)$, and for $x\in R$ and $f:W\to W'$
\begin{equation}\label{apg:nat}
            r(U_{W'}(x)J(f))=N(x)\,r(f).
\end{equation}
\item For each colouring of $W$ there is a unital action $V_W$ of $M$ on $J(W)$ with $V_W(d_A)=J(p_A)$. If $f:W\to W'$ is of move $\gamma$, then
\begin{equation}\label{apg:move}
        J(f)V_W(v)=V_{W'}(m_\gamma v)J(f)\qquad(v\in M).
\end{equation}
Moreover $r(V_W(v))\le C_W r(v)$.
\end{enumerate}
For every $k$-embedding $L\to K$ these actions extend to $R_L,M_L$ with the same intertwining laws; the numerical assertions concern only $R,M$. The realization $J$ is independent of the choices of colourings.
\end{proposition}

\begin{proof}
Choose a realization into $\mathcal S(T_0)$ with $T_0\ge F_*$. We first put this realization and $F_2$ in one system. Apply Theorem~\ref{apd:family} to the constant family $T_0$, using the same index set, ultrafilter, site blocks and relabelings as in the construction of $F_2$. In both applications take $n+1$ as the increasing integer at index $n$.

This gives $T_1$ with embeddings $T_0\to T_1$ and $F_2\to T_1$. For the latter, apply $F\to T_0$ componentwise to representatives of the retained subspaces. By equivariance it preserves the countable supports, hence restriction to a common countable list of blocks; it preserves distances at each index, hence equivalence of representatives.

It commutes with the block permutations and preserves finite operations and dimensions by passage to the limit. Both paths from $F$ agree, since each uses the same injection $s\mapsto(s,t_0)$ on a countable support. The given central $K$ of $T_0$ remains central in $T_1$.

The disjoint relabelings of Section~\ref{apd:common} now give a scale-one realization $J_0$ in $\mathcal S(T_1)$ with a natural action $a\mapsto a_W$ of $O$: one injection relabels the original realization in $T_1$, and a second injection with disjoint image relabels the embedded operator ring of $F_2$. The embedding of $F_*$ into $T_1$ used to realize the base system is unchanged. Formula \eqref{apd:natural} gives
\[
                  r(a_{W'}J_0(f))=r(a)r(f).
\]
Restrict the action along $o:R\to O$ for the first assertion at this stage.

For a colouring of $W$ and a simple $v:\Omega\to O$ put
\[
             T_W(v)=\sum_{a\in\operatorname{range}v}
                                 a_W J_0(p_{v^{-1}(a)}).
\]
They form a unital ring action: on a common refinement of two partitions the projections are orthogonal, sum to $1$ and commute with the natural action, and on each piece the operator values add and multiply in order. Moreover
\begin{align}
   r(T_W(v))&=\sum_a r(a)r(p_{v^{-1}(a)})
                               \le C_W\int r(v)\,d\mu,\label{apg:operator}\\
    J_0(f)T_W(v)&=T_{W'}(m_\gamma v)J_0(f)
                      \qquad\text{for a map of move }\gamma .\label{apg:moves}
\end{align}
In \eqref{apg:operator} the images lie in distinct summands with independently chosen domains, so the natural rank formula applies to each piece, and then \eqref{apg:ac}. The identity \eqref{apg:moves} follows from $(m_\gamma v)^{-1}(a)=\gamma v^{-1}(a)$ (whence the inverse in $m_\gamma=P_{\gamma^{-1}}$) and naturality.

Apply Theorem~\ref{apd:family} to the constant system $T_1$ and the ultrafilter $\mathcal V$. It gives the required embedding of $T_1$ into $T$, and separately the map $\Psi$ of \eqref{apd:psi}. Use $\Psi$ on constant families of projection matrices and arrow corners for $J_0$, choosing one ambient power for each object. This is a scale-one functor on the split target of $J_0$ by Proposition~\ref{apd:action}, respecting $K$ by the scalar assertion in Theorem~\ref{apd:family}. Its composite with $J_0$ is $J$. Using constant families for the first action gives \eqref{apg:nat}.

On a coloured object let $V_W(v)$ be $\Psi$ applied in the same corner to $(T_W(v_\iota))_\iota$, for a representative $(v_\iota)$ of $v\in M$. By \eqref{apg:operator} and \eqref{apd:psi} this is independent of the representative and $r(V_W(v))\le C_Wr(v)$; \eqref{apg:moves} gives \eqref{apg:move}, and constant indicator families give $V_W(d_A)=J(p_A)$. Each verification uses its own finite partitions; the functor on objects and arrows is common to all.

To extend either action send $\lambda\otimes x$ to $\lambda$ (viewed in $K$) times the operator of $x$. This is $k$-balanced since the actions are unital and $k$ is prime, multiplicative by centrality of $K$, and intertwining by linearity. No rank preservation is required after this extension.
\end{proof}

\paragraph{Ranks and the choice of scalar embedding.}
Let $E/k$ be a finite extension of degree $d$ admitting an embedding in $K$, and let $\iota_1,\ldots,\iota_d$ be the distinct embeddings there. Write $U^{(j)},V^{(j)}$ for the actions after extension by $\iota_j$. For $s\times t$ matrices $X$ over $R_E$ and $Y$ over $M_E$ one has
\[
 \begin{aligned}
 \frac1d\sum_{j=1}^d
 r\big(U_{W'}^{(j)}(X)\,J(f)^{\oplus t}\big)&= r_E(X)\,r(f),\\
 \frac1d\sum_{j=1}^d r\big(V_W^{(j)}(Y)\big)&\le C_W r_E(Y).
 \end{aligned}
\]
Here $f:W\to W'$ is arbitrary, and $W$ is coloured in the second line.

First work over $k$. For the first line factor $f$ through its image; by naturality the middle factor is the action on that image. Apply \eqref{apd:uni} to the action of $O$ there, with the matrix ranks induced by $o$; the passage to the common realization preserves ranks by \eqref{apd:psi}.

For the second line, at one index take a finite partition on whose atoms $B$ the matrix is constant; on the summand for $B$ the action has rank $r(Y(B))\,r(p_B)\le C_W\,r(Y(B))\,\mu(B)$ by the same rectangular rank formula and \eqref{apg:ac}. Sum over $B$ and take the ultralimit.

Now expand the entries into $d\times d$ multiplication matrices in a $k$-basis $(a_l)$ of $E$. The matrix $(\iota_j(a_l))_{j,l}$ simultaneously diagonalizes them: the vector $(\iota_j(a_l))_l$ evaluates products under $\iota_j$, and these $d$ vectors are linearly independent, as one sees for the power basis of a generator of the cyclic group $E^\times$.

Its $d$ Frobenius conjugates are distinct (it has order $p^d-1$), so the determinant is Vandermonde. For cyclicity, let $G$ be a finite subgroup of the multiplicative group of a field, of exponent $e$. Then some element has order $e$ (combine prime-power orders, which are coprime), and $X^e-1$ has at most $e$ roots, so $|G|=e$.

The two changes of scalar basis on the expanded source and target commute with the repeated old operators and pass across corresponding copies of $J(f)$. The resulting direct sums are precisely the actions indexed by $j$. Apply the two rules over $k$ to the expanded matrices and divide by $d$ as in Section~\ref{apg:scalar}.

Already in the example of multiplication $E\otimes_k E\to E$ with $d>1$, an individual rank can change. The evaluations on the first factor identify $E\otimes_k E$ with the product of $d$ copies of $E$ by the same determinant calculation. A primitive coordinate idempotent has normalized multiplication rank $1/d$, whereas a fixed evaluation sends it to $0$ or $1$.

In the application $e_A\in R$, so its action does not depend on the scalar embedding and has rank $\mu(A)\ell(W)$ by \eqref{apg:nat} with $f=1_W$. Unit identities persist under every unital evaluation.

\section{Formal sections and a common denominator}\label{aph:denom}

\sectionopening{In this section, we prove a common denominator theorem for formal sections and apply it to the actions of Section~\ref{apg:actions}.}

We pass from the operators of Appendix~\ref{apg:labels} to homogeneous equations on a projective variety. This needs a section with prescribed value at one lift of one closed point, which we obtain from a general denominator theorem. Its Frobenius matrices and comparison of adjacent degrees come from \textit{constantterm} \cite{GLN}.

We give the argument by checking conditions at one point and then use right module equations to produce the two families of operators from a single section.

\subsection{Local data and sheets}\label{aph:formal}

\sectionopening{In this subsection, we describe the spaces of formal sections on the sheets over $Z$ that occur in Theorem~\ref{aph:den}.}

In this appendix write $k=\overline{\F}_p$ and $k_0=\F_p$, so $k_0$ is the field denoted by $k$ in Appendix~\ref{apg:labels}. Let $X$ be an integral projective variety over $k$, of dimension $d$, and $Z$ a nonempty connected closed subset with ideal sheaf $\mathcal I$. The ideal may define a thickening of the reduced support. Assume $X$ is smooth along $Z$, i.e.\ for every closed point $y\in Z$ the maximal ideal $\mathfrak m_y$ is generated by $d=\operatorname{trdeg}_kK_X$ elements.

Write degrees of lines additively: $L_g$ is the line of degree $g$, $L_{g+h}=L_g\otimes L_h$, and $L_{-g}=L_g^\vee$. We may always work with powers of one very ample line for the new constructions.

Write $x\preceq y$ if $y\in\overline{\{x\}}$. For a countable group $\Gamma$ take elements $m(x,y)\in\Gamma$ for comparable points $x\preceq y$ of $Z$, satisfying
\[
     m(x,x)=1,\qquad m(x,y)m(y,z)=m(x,z)
                                    \quad(x\preceq y\preceq z).
\]
The lifts of $x$ are $(x,\delta)$, $\delta\in\Gamma$, and $(x,\delta)$ specializes to $(y,\delta m(x,y))$; either end of a lifted specialization determines the other. Left translations $\delta\mapsto\gamma\delta$ preserve this rule.

For a $k$-vector space $V$ a lifted formal section of degree $g$ is a family of elements
\begin{equation}\label{aph:slots}
     u_{y,n,\delta}\in (L_g/\mathcal I^nL_g)_y\otimes_k V
                 \qquad(y\in Z,\ n\ge1,\ \delta\in\Gamma)
\end{equation}
compatible with reduction and with localization along lifted specializations: localization from $y$ to $x$ sends $u_{y,n,\delta m(x,y)}$ to $u_{x,n,\delta}$. Denote the space of such sections by $\mathscr H_g(V)$, and by $S_\gamma$ the shift
\[
          (S_\gamma u)_{y,n,\delta}=u_{y,n,\gamma\delta},\qquad
                         S_\gamma S_\lambda=S_{\lambda\gamma}.
\]
A scalar algebraic section of $L_g$ also denotes its formal section, the same on every sheet. In a local trivialization the ambient $j$-jet of $u$ at a closed lift $(y,\delta)$ is $u_{y,n,\delta}\bmod\mathfrak m_y^j$ for any $n\ge j$, well defined since $\mathcal I_y^j\subseteq\mathfrak m_y^j$; the value is the case $j=1$.

Ideals with the same radical have cofinal powers on a noetherian quasi-compact open (finite generation on a finite affine cover), so $\mathscr H_g(V)$ does not depend on the defining thickening.

Linear maps of coefficients act on sections. For a $k$-algebra of coefficients, multiplication in the given order is a product $\mathscr H_g\times\mathscr H_h\to\mathscr H_{g+h}$. More generally, for $k$-linear $T:V\to\mathscr H_h(W)$ and $u\in\mathscr H_g(V)$ define the substitution $T[u]\in\mathscr H_{g+h}(W)$ indexwise:
\[
     T[u]=\sum_i f_i\,T(v_i)\quad\text{at an index of \eqref{aph:slots} where }u=\sum_i f_i\otimes v_i .
\]
It is well defined by the tensor relations, commutes with localization and reduction, and repeated substitutions associate (finite expansion). The coefficient spaces are arbitrary; no finite-dimensional subspace need suffice on all lifts simultaneously.

The sheet convention is locally a product. At a point $y$ delete the components of $Z$ not containing $y$ and the irreducible components of pairwise intersections missing $y$; on each remaining component take the lift of its generic point specializing to a given lift at $y$. This determines lifts on that component, compatibly on each remaining intersection component, whose generic lift is determined by specialization to $y$.

Doing this for all sheets gives the trivialization. On overlaps the change of sheets is locally constant: it is constant along specializations, and each point has a neighbourhood meeting only components through it.

We recall two elementary facts used to interpret \eqref{aph:slots} and to prove finiteness. Rings on affine opens and their finite type algebras are noetherian: for an ideal $I$ of $R[X]$, $R$ noetherian, the ideals $\{\text{coefficient of }X^j\text{ in }f:\ f\in I,\ \deg f\le j\}$ increase with $j$ and stabilize; lifts of finitely many generators of these ideals up to the stabilization index generate $I$, by cancelling leading terms and induction on degree.

One iterates and takes quotients and localizations. Closed points have residue field $k$ and every nonempty locally closed subset contains such a point, by the Nullstellensatz for finite type algebras over the algebraically closed field $k$ \cite[Theorem~34.1, p.~68]{ComAlg32}.

First, in a noetherian ring $R$ every ideal is a finite intersection of primary ideals. A maximal counterexample to finite decomposition into irreducible ideals would be an intersection of two strictly larger ideals, impossible. If $Q$ is irreducible, $ab\in Q$ and $a\notin Q$, choose $l\ge1$ with $(Q:b^l)=(Q:b^{l+1})$. Then
\[
                  (Q+(a))\cap(Q+(b^l))=Q .
\]
Indeed $b(Q+(a))\subseteq Q$ as $ab\in Q$, so an element $vb^l$ of the intersection (modulo $Q$) satisfies $vb^{l+1}\in Q$, i.e.\ $v\in(Q:b^{l+1})=(Q:b^l)$, hence $vb^l\in Q$. Irreducibility gives $b^l\in Q$. For $Q$ primary, elements outside $\sqrt Q$ are nonzerodivisors on $R/Q$, so $R/Q\hookrightarrow(R/Q)_{\sqrt Q}$.

Consequently compatible scalar stalk elements at a fixed order on a trivialized sheet define an ordinary section of the thickening. On an affine trivialization take a fraction representing the element at a prime $\mathfrak p$ and work where its denominator is invertible. For a primary decomposition of the defining ideal discard also the closed sets of the radicals not contained in $\mathfrak p$.

At every remaining prime the proposed fraction agrees with the specified element after localization at each surviving primary radical, by compatibility with $\mathfrak p$ and that prime. Thus the difference vanishes modulo each surviving primary factor, hence in the stalk. For vector coefficients use a basis: each representing fraction involves finitely many basis elements, and the open obtained is common to all coordinates.

Second, the projective calculation, including positive twists.

\begin{lemma}\label{aph:cech}
Let $\mathcal F$ be a coherent sheaf on $\mathbf P^N_k$ and $H^i$ the cohomology of the alternating \v Cech complex for the coordinate affines. Then $\dim_kH^i(\mathcal F)<\infty$, and $H^i(\mathcal F(n))=0$ for $i>0$, $n\gg0$. Moreover $H^i(\mathcal O(n))=0$ for $i\ne0,N$, and $H^0(\mathcal O(n))=0$ for $n<0$ if $N\ge1$. In particular every coherent sheaf on a projective scheme has a finite-dimensional space of sections.
\end{lemma}

\begin{proof}
Every intersection in the cover is affine, and sections there of a quasi-coherent sheaf recover its module; so short exact sequences give termwise exact sequences of complexes, since localization of modules is exact (exactness is checked at a maximal ideal containing the annihilator of a nonzero class). By gluing, $H^0$ is the space of global sections.

For $\mathcal O(n)$ split the complex by Laurent monomials $X^\alpha$, $|\alpha|=n$; $X^\alpha$ occurs exactly on the nonempty index sets $\supseteq D=\{i:\alpha_i<0\}$. For $\varnothing\ne D\ne\{0,\ldots,N\}$ fix $j\notin D$ and contract the alternating cochains by
\[
    (hc)(i_0,\ldots,i_{s-1})=c(j,i_0,\ldots,i_{s-1}),
\]
zero for repeated indices and extended by zero on sets missing $D$; then $dh+hd=1$, the insertion terms cancelling in pairs. For $D=\varnothing$ the same computation on the augmented complex leaves one class in degree $0$; for $D$ full only degree $N$ occurs. Finitely many monomials contribute, and none with $D$ full if $n\ge0$.

Next, every coherent $\mathcal F$ is a quotient of a finite sum of twists of $\mathcal O$. Take finitely many generators on each coordinate open; a generator on $\{X_i\ne0\}$ extends after multiplication by a high power of $X_i\in H^0(\mathcal O(1))$, which on each other coordinate affine is clearing a denominator in the localization at the ratio of the two coordinates. With a common power the extensions agree on pairwise overlaps where $X_i\ne0$, so a further common power kills all differences on these finitely many affines. This gives a surjection $\bigoplus_\nu\mathcal O(-M_\nu)\twoheadrightarrow\mathcal F$, with coherent kernel $\mathcal K$ by noetherianity. Descend on $i$, starting from $H^i=0$ for $i>N$ (length of the complex): the exact sequence
\[
   H^i\Big(\bigoplus_\nu\mathcal O(n-M_\nu)\Big)\to H^i(\mathcal F(n))\to H^{i+1}(\mathcal K(n))
\]
proves both assertions for $\mathcal F$. A closed immersion into projective space preserves global sections under direct image, and direct images of coherent sheaves are coherent (module description on affines).
\end{proof}

\begin{lemma}\label{aph:vector}
For each degree $g$ there exists a $k$-vector space $D_g$ with a natural identification
\begin{equation}\label{aph:rep}
                  \mathscr H_g(V)=\Hom_k(D_g,V)
\end{equation}
for all vector spaces $V$. In particular $\mathscr H_g(\prod_eV_e)=\prod_e\mathscr H_g(V_e)$, the functor $V\mapsto\mathscr H_g(V)$ is exact, and the image of $\mathscr H_g(V)$ in any finite list of jets is the image of $\mathscr H_g(k)$ tensored with $V$.
\end{lemma}

\begin{proof}
At an index $s=(y,n,\delta)$ of \eqref{aph:slots} let $E_s$ be the image of $\mathscr H_g(k)$. We claim $\dim_kE_s<\infty$. For each irreducible component $Y\ni y$ of $Z$, a lift of its generic point specializing to $(y,\delta)$ determines a sheet along $Y$; at any order $l$, restriction to the thickening defined by $\mathcal I_Y^l$ gives an ordinary global section there, by reduction ($\mathcal I\subseteq\mathcal I_Y$) and the stalk argument above.

In the local ring at $y$, for sufficiently large $l\ge n$,
\[
                    \bigcap_{Y\ni y}\mathcal I_{Y,y}^l
                                             \subseteq\mathcal I_y^n .
\]
Indeed the radical of each primary factor of $\mathcal I_y^n$ contains a minimal prime over $\mathcal I_y$, i.e.\ some $\mathcal I_{Y,y}$, so by finite generation the factor contains a power of it. Hence vanishing of the global sections on all $Y\ni y$ at order $l$ forces vanishing at $s$, and these spaces are finite dimensional by Lemma~\ref{aph:cech}.

The image of $\mathscr H_g(V)$ at $s$ is $E_s\otimes V$: ``$\subseteq$'' by applying all functionals on $V$, ``$\supseteq$'' by lifting a basis of $E_s$; likewise for finite lists of jets. Each compatibility of \eqref{aph:slots} induces $r:E_s\to E_t$. Put $D_g=\big(\bigoplus_sE_s^\vee\big)\big/\operatorname{span}\{r^\vee u-u:\ r:E_s\to E_t\text{ as above},\ u\in E_t^\vee\}$, where $r^\vee u\in E_s^\vee$ and $u\in E_t^\vee$.

Since $\Hom_k(E_s^\vee,V)=E_s\otimes V$ ($\dim E_s<\infty$), $\Hom_k(D_g,V)$ is the space of compatible families in $\prod_sE_s\otimes V$, which is \eqref{aph:rep}. The functor $\Hom_k(D_g,-)$ commutes with products and is exact since short exact sequences of vector spaces split.
\end{proof}

For algebras $V_e$, under $\mathscr H_g(\prod_eV_e)=\prod_e\mathscr H_g(V_e)$ products of sections in different degrees are componentwise by \eqref{aph:slots}. Afterwards one may pass to a quotient algebra by a coefficient map; this order of operations will be essential.

\subsection{Local series and propagation}\label{aph:jets}

\sectionopening{In this subsection, we show that the jets at all lifts of one closed point determine the formal sections of Section~\ref{aph:formal}.}

By \cite[Lemma~116.1, p.~276]{ComAlg32} applied to an affine open of $X$ (a domain of finite type over $k$), $\dim\mathcal O_{X,y}=d$ at every closed point $y$. We use the local generator lemma of Nakayama for a finite module over a local ring \cite[Lemma~20.1(2),(8), p.~40]{ComAlg32}.

If $M=\mathfrak mM$, then $x=Bx$ for a column $x$ of generators and a matrix $B$ over $\mathfrak m$, so the unit $\det(1-B)$ annihilates $M$ by the adjugate identity and $M=0$. Applied to the quotient by given elements, this shows that generators modulo $\mathfrak m$ lift to generators.

For every finite module $M$ over a noetherian local ring $A$ one has
\begin{equation}\label{aph:sep}
                     \bigcap_{l\ge1}\mathfrak m^l M=0 .
\end{equation}
Indeed let $P$ be the intersection. The graded ring $\bigoplus_{l\ge0}\mathfrak m^lt^l$ is of finite type over $A$ (generators of $\mathfrak m$ in degree one), $\bigoplus_l\mathfrak m^lMt^l$ is a finite graded module over it (generated in degree zero), hence so is the submodule $\bigoplus_l(P\cap\mathfrak m^lM)t^l$. Above the degrees of its generators $P\cap\mathfrak m^{l+1}M=\mathfrak m(P\cap\mathfrak m^lM)$, i.e.\ $P=\mathfrak mP$, so $P=0$ by the local generator lemma, which is \eqref{aph:sep}. Applied to $A/J$, every ideal $J$ is closed in the $\mathfrak m$-adic topology.

\begin{lemma}\label{aph:local}
At a closed point $y\in Z$ take $A=\mathcal O_{X,y}$ with maximal ideal $\mathfrak m$ generated by $z_1,\ldots,z_d$. For $q=p^e$ write $F_*^e A$ for $A$ as a module with scalar action by $q$-th powers. It is free with basis $z^\alpha$ for $0\le\alpha_i<q$. The completion of $A$ identifies with $k[[z_1,\ldots,z_d]]$, a noetherian domain.
\end{lemma}

\begin{proof}
The module $F_*^eA$ is finite: over a finite type $k$-algebra, monomials in the generators with exponents $<q$ suffice since $k$ is perfect, and localization is compatible via $f/g=fg^{q-1}/g^q$. Its generic rank is $[K_X:K_X^q]=q^d$: for a transcendence basis with $K_0=k(t_1,\ldots,t_d)$, $[K_X:K_0]=[K_X^q:K_0^q]$ via $x\mapsto x^q$, and $\{t^\alpha:0\le\alpha_i<q\}$ is a basis of $K_0$ over $K_0^q$ (separate exponent classes after clearing denominators), so
\[
   [K_X:K_X^q]=\frac{[K_X:K_0]\,[K_0:K_0^q]}{[K_X^q:K_0^q]}=q^d .
\]
Next $F_*^eA/\mathfrak mF_*^eA=A/\mathfrak m^{[q]}$ with $\mathfrak m^{[q]}=(z_1^q,\ldots,z_d^q)\supseteq\mathfrak m^{d(q-1)+1}$ (monomial count). As $A/\mathfrak m=k$, successive reduction modulo powers of $\mathfrak m$ writes every class as a $k$-combination of the $z^\alpha$, $0\le\alpha_i<q$; the scalar twist preserves spanning.

By the local generator lemma these $q^d$ monomials generate $F_*^eA$, and $A^{q^d}\to F_*^eA$ is injective since it is so generically and $A$ is a domain. Thus the monomials are a basis, also modulo $\mathfrak m$ in the twisted module.

Consequently $k[Z_1,\ldots,Z_d]/(Z_i^q)_i\xrightarrow{\ \sim\ }A/\mathfrak m^{[q]}$, $Z_i\mapsto z_i$, with the usual scalar structures. As $(\mathfrak m^{[q]})_q$ is cofinal with $(\mathfrak m^j)_j$, $\widehat A=\varprojlim_qA/\mathfrak m^{[q]}=k[[z_1,\ldots,z_d]]$. It is a domain: the product of the lowest nonzero homogeneous terms of two nonzero series is nonzero.

For noetherianity let $\mathfrak a\subseteq k[[z_1,\ldots,z_d]]$ be an ideal and choose $f_1,\ldots,f_l\in\mathfrak a$ whose lowest homogeneous terms generate the ideal of lowest terms of elements of $\mathfrak a$ in $k[z_1,\ldots,z_d]$. Every $f\in\mathfrak a$ has $f-\sum_ih_if_i\in\mathfrak a$ of strictly higher order for suitable homogeneous $h_i$. Iterating, the successive multipliers of each $f_i$ tend to $0$ in increasing degree, so $f\in(f_1,\ldots,f_l)$.
\end{proof}

\begin{lemma}[Detection at one point]\label{aph:point}
Fix a closed point $x_*\in Z$. For all $g$ and $V$, every $u\in\mathscr H_g(V)$ is determined by its ambient jets at all lifts $(x_*,\delta)$. Each index of \eqref{aph:slots} is determined by finitely many of these jets, independently of $V$.
\end{lemma}

\begin{proof}
For the first assertion reduce to $V=k$ by coefficient functionals and assume all jets at the lifts of $x_*$ vanish. At a lift and for fixed $n$, an order $\ge\max(j,n)$ shows that the entry of order $n$ lies in $(\mathfrak m^j+\mathcal I^n)/\mathcal I^n$ for every $j$, so it is $0$ by \eqref{aph:sep}. By localization all entries vanish over every generalization of $x_*$.

Next, propagation to closed specializations: let $x\preceq y$, $y$ closed, with all orders vanishing at a lift of $x$. In a local trivialization at the corresponding lift of $y$ set
\[
        A=\mathcal O_{X,y},\qquad I=\mathcal I_y,\qquad
                      \mathfrak p\subset A\ \text{the prime of }x .
\]
The ambient jets of the stalk elements at $y$ define $f\in\widehat A$. For a representative $f_n\in A$ of the order $n$ element,
\[
   f-f_n\in\bigcap_j\big(I^n\widehat A+\mathfrak m^j\widehat A\big)=I^n\widehat A
\]
by Lemma~\ref{aph:local} and \eqref{aph:sep}.

Since the order $n$ element localizes to zero at $\mathfrak p$, there is $a_n\in A\setminus\mathfrak p$ with $a_nf\in I^n\widehat A$. There is a prime $\mathfrak P\subset\widehat A$ with $\mathfrak P\cap A=\mathfrak p$: every ideal $J\subseteq A$ satisfies $J\widehat A\cap A=J$ (reduce modulo all $\mathfrak m^j$ and use \eqref{aph:sep} in $A/J$), so $\mathfrak p\widehat A$ stays proper after inverting $A\setminus\mathfrak p$, and a maximal ideal of this localization gives $\mathfrak P$.

Since $I\subseteq\mathfrak p$, $f\in\bigcap_n\mathfrak P^n\widehat A_{\mathfrak P}=0$ by \eqref{aph:sep}. As $\widehat A$ is a domain, $f=0$, and contracting $I^n\widehat A$ gives vanishing at every order at $y$.

The finite graph of irreducible components of $Z$, with edges for nonempty intersections, is connected, since a separation would give disjoint closed sets covering $Z$. Choose a closed point in each intersection. Starting from all sheets at $x_*$, we propagate along generic points and these closed points over the whole graph (sheet changes are bijective). Hence $u$ vanishes at every closed lift, and at every lift by specialization to a closed point.

Under \eqref{aph:rep} the scalar ambient jet functionals at the lifts of $x_*$ are elements of $D_g$ (built from individual stalks), and they span $D_g$: a proper span would have a nonzero annihilator in $\Hom_k(D_g,k)$, contradicting the first assertion. Each finite-dimensional image of $E_s^\vee$ in $D_g$ lies in the span of finitely many of them, which gives finite determination for every $V$.
\end{proof}

\begin{corollary}\label{aph:transfer}
Let $Z_2\subset Z$ be a nonempty closed subset with the restricted sheet data. In a fixed degree $g$ restriction from $Z$ to $Z_2$ is injective for all $V$. It is surjective for all $V$ if every finite list of jets of any \emph{lifted scalar} section on $Z_2$ is attained by some lifted scalar section on $Z$. To verify this condition one may use all lifts of one point in each connected component of $Z_2$. Under that surjectivity assumption extension commutes with shifts and coefficient maps.
\end{corollary}

\begin{proof}
With nested defining ideals (reduced supports), restriction reduces the entries over $Z_2$; injectivity follows from Lemma~\ref{aph:point} at a closed point of $Z_2$. Let $D_2,D$ be the representing spaces \eqref{aph:rep} on $Z_2,Z$. By naturality restriction is precomposition with $u:D_2\to D$, the restriction of the universal section $\mathrm{id}_D\in\mathscr H_g(D)$.

The map $u$ is onto: a proper image would have a nonzero annihilating functional, contradicting injectivity for $V=k$. If $0\ne x\in\ker u$, then $x$ is a finite combination of jet functionals by Lemma~\ref{aph:point} on each of the finitely many connected components of $Z_2$, and some scalar section on $Z_2$, i.e.\ functional on $D_2$, is nonzero on $x$; a lifted scalar section on $Z$ matching its finitely many jets gives a contradiction. Thus $u$ is an isomorphism, extension is precomposition with $u^{-1}$, and commutation follows from uniqueness.
\end{proof}

The surjectivity condition concerns all sheets; surjectivity for shift-invariant scalar sections alone would need a further argument.

\subsection{One pair of twists for every Frobenius power}\label{aph:frame}

\sectionopening{In this subsection, we choose two twists independent of the Frobenius power in the construction of the denominator in Theorem~\ref{aph:den}.}

Use $H$ for a very ample line on $X$ and also for its degree. Fix the closed point $x_*\in Z$. For $q=p^e$ put $r_e=q^d$, with coordinate set $\{\alpha\in\mathbb Z^d:0\le\alpha_i<q\}$. Write $F_*^e$ for the direct image under absolute Frobenius iterated $e$ times, so that scalar multiplication has the convention of Lemma~\ref{aph:local}.

Taking $q$-th powers of transition functions gives $F_*^e\mathcal O_X\otimes L_g=F_*^e(L_{qg})$.

\begin{lemma}\label{aph:basis}
There are a positive integer $r$ and $t\in H^0(X,L_h)$, $h=rH$, nonzero at $x_*$, such that for every $e\ge0$ there are maps of sheaves
\begin{align}
 v &: \mathcal O_X^{r_e}\longrightarrow F_*^e\mathcal O_X\otimes L_{2h},
 &\theta &: F_*^e\mathcal O_X\longrightarrow\mathcal O_X^{r_e}\otimes L_{2h},\nonumber\\
                 v\theta &=s\,1, & \theta v&=s\,1,\qquad s=t^4 .\label{aph:dual}
\end{align}
Twists on composites are understood. Near $x_*$ in the $t$-trivializations these are the monomial basis $z^\alpha$ in fixed local parameters and its coordinate projections.
\end{lemma}

\begin{proof}
Take the parameters of Lemma~\ref{aph:local} at $x_*$. For $e=1$ choose $X_{t_0}\ni x_*$, with $t_0$ a section of a positive multiple of $H$, on which these parameters, the basis and its inverse are defined; such opens form a base (projective embedding). After shrinking, the generically defined maps regular at $x_*$ exist on $X_{t_0}$ and are mutually inverse by finite presentation, $F_*\mathcal O_X$ being finite by Lemma~\ref{aph:local}.

Multiplying both maps by $t=t_0^m$, $m\gg0$, extends them to $X$ with target twist $h=\deg t$: on each of finitely many affine trivializations clear denominators in a $\Hom$ module, which commutes with localization (kernel of the map obtained from a finite presentation of the source). The extensions agree on overlaps since $X$ is integral and the targets, including $F_*\mathcal O_X$, are torsion free. In the trivialization $t$ they are the original maps.

For a general exponent $e$ write $\alpha=\sum_{i<e}p^i\alpha(i)$ in base $p$. The extended basis sections before pushforward are scalar sections $v^1_{\alpha(i)}$ of degree $ph$. Use
\[
         v_\alpha=t^{\,2q-\sum_{i<e}p^{i+1}}
                           \prod_{i<e}(v^1_{\alpha(i)})^{p^i}
\]
of degree $2qh$; the exponent of $t$ is $\ge0$ since $p\ge2$, and on $X_t$ this is $z^\alpha$ in the indicated trivialization.

For the other direction apply the extended first projections successively starting with the lowest digit. Before each projection multiply an argument of degree $a h$ by $t^{p\lceil a/p\rceil-a}$, then use the projection tensored with $L_{\lceil a/p\rceil h}$. This changes the twist index by $a\mapsto\lceil a/p\rceil+1$ and is additive, taking a factor $f^p$ out as $f$.

Starting from $a=0$, all indices are $\le2$, as $\lceil2/p\rceil+1\le2$. Pad the final twist to $2h$ using $t$. The composition takes a factor $f^q$ out as $f$, hence defines the indicated sheaf map. In the $t$-trivializations the successive projections select precisely the digits of $\alpha$, as is checked first on $z^{\alpha(0)}(z^{\lfloor\alpha/p\rfloor})^p$ and then by induction.

For $e=0$ the two maps are given by empty products and the final padding. Thus \eqref{aph:dual} holds on $X_t$, hence globally by torsion freeness.
\end{proof}

Let $A$ be a $k$-algebra with an automorphism $\sigma$ with $\sigma(\lambda)=\lambda^p$ for $\lambda\in k$. Each $\theta_\alpha$ maps scalar local sections of degree $qg$ to degree $g+2h$; with $\chi_e=\sigma^{-e}$ on coefficients it defines an additive map
\begin{equation}\label{aph:theta}
       \theta_\alpha^A:\mathscr H_{qg}(A)\longrightarrow
                                      \mathscr H_{g+2h}(A),
\end{equation}
given on pure tensors by $f\otimes x\mapsto\theta_\alpha(f)\otimes\chi_e(x)$; this is balanced since $\theta_\alpha(\lambda f)=\lambda^{1/q}\theta_\alpha(f)$ and $\chi_e(\lambda)=\lambda^{1/q}$ for $\lambda\in k$. For passage to all orders: if $J$ is generated by $l$ elements, then
\begin{equation}\label{aph:cont}
                    J^{qj+l(q-1)}\subseteq (J^{[q]})^j ,
\end{equation}
where $J^{[q]}$ is generated by the $q$-th powers of the generators $g_1,\ldots,g_l$. Indeed for $|\beta|=qj+l(q-1)$ one has $\sum_i\lfloor\beta_i/q\rfloor\ge\sum_i(\beta_i-q+1)/q=j$. Since $\theta_\alpha((J^{[q]})^j)\subseteq J^j$, applying this to the support ideal on a finite affine cover determines each jet order of the image from a finite jet order of the argument.

The sheaf maps respect localization, and reductions are compatible by the same estimate, which applies also to $\mathfrak m_y$ with $l=d$ at a closed lift. As the scalar maps do not depend on the sheet, \eqref{aph:theta} commutes with the shifts.

\subsection{Matrices of increasing size}\label{aph:mat}

\sectionopening{In this subsection, we extend the actions of Section~\ref{apg:actions} to the algebras of matrices of increasing size used in Theorem~\ref{aph:den}.}

Let $A$ be a unital $k$-algebra, possibly noncommutative. Say an $m'\times m$ matrix $Y$ over $A$ has \emph{bound $c$} if for every unital representation of the ring $A$ on an object $W$ of an abelian category with real length the induced block map $Y:W^m\to W^{m'}$ satisfies $\operatorname{rk}Y\le c\,\ell(W)$. Use the length convention of Section~\ref{apd:cat}. These bounds are independent of any choice of central action of $k$.

If $Y,Y'$ of equal size have bounds $c,c'$, then $Y+Y'$ has bound $c+c'$; $ZY$ and $YZ'$ have bound $c$ for compatible $Z,Z'$; and $\phi(Y)$ has bound $c$ for every unital ring map $\phi$ applied entrywise (precompose the representation). A matrix $P$ of size $m'\times m$ with $HP=1_m$ and $m'\ge m$ satisfies
\begin{equation}\label{aph:bound}
                        1_{m'}-PH\text{ has bound }m'-m .
\end{equation}
Indeed in any representation $W^{m'}=P(W^m)\oplus\operatorname{im}(1_{m'}-PH)$.

Use $n\ge1$, $e=n!$, $q=p^e$ and $r_e=q^d$. Put
\begin{equation}\label{aph:quotient}
   \mathcal D(A)=\bigg(\prod_{n\ge1} M_{r_e}(A)\bigg)\Big/\mathcal N,
   \qquad
   \mathcal N=\{Y:\ \forall\epsilon>0,\ \text{eventually }Y_n
                                \text{ has bound }\epsilon r_e\}.
\end{equation}
By these rules $\mathcal N$ is a two-sided ideal. Let $x\mapsto\bar x$ be the constant diagonal homomorphism $A\to\mathcal D(A)$. It is injective if $A$ acts faithfully on some $W$ with $0<\ell(W)<\infty$: for $x\ne0$ the diagonal of $x$ has rank $r_e\operatorname{rk}(x)$ with $\operatorname{rk}(x)>0$. Automorphisms of $A$ induce automorphisms of $\mathcal D(A)$, as bounds are preserved in both directions.

\begin{lemma}\label{aph:actions}
Suppose $\mathcal C$ has a scale-one realization $J_0$ over $K$ in a split system over $F_*$, with any collection of unital actions $A\to\End(J_0W)$, where $W$ and $A$ may vary. For a fixed embedding $k\hookrightarrow K$ assume the actions are compatible with scalars. We can pass to one scale-one realization $J$ over the same base, with the following operations on all the actions.
\begin{enumerate}[label=(\roman*)]
\item For an ultrafilter $\mathcal W$ on an arbitrary set $I$ we can replace each $A$ by the algebraic ultrapower $A^I/\mathcal W$.
\item Alternatively we can replace each $A$ by $\mathcal D(A)$.
\end{enumerate}
Here the index data are common to the collection. In either operation all constant actions are transported by a scale-one functor on the original split target. If $J_0(f)$ intertwines two actions along a $k$-algebra map $\lambda:A\to A'$, then $J(f)$ intertwines the new actions along the entrywise map. The actions remain compatible with scalars.
\end{lemma}

\begin{proof}
(i) Let $J$ be the composite with the functor of Corollary~\ref{apd:limit} on constant families (unit scales) on the original split target, applied also to families of endomorphisms for the actions. Families agreeing on a member of $\mathcal W$ have difference of limiting rank zero, so this gives an action of $A^I/\mathcal W$. All ring, scalar and intertwining identities hold termwise.

(ii) Use a free ultrafilter on $n$ and scales $1/r_e$ in Corollary~\ref{apd:limit}, applied to the $r_e$-fold sums of objects and the diagonal copies of arrows of the split target. Scaled lengths and ranks equal the original ones, and the functor is exact as it preserves the splitting equations. A family of matrices acts by its block maps on those sums.

This respects sums, products and identities. For $Y\in\mathcal N$ and every $\epsilon>0$ the scaled rank is eventually $\le\epsilon\ell(J_0W)$, so the action factors through \eqref{aph:quotient}. Constant diagonals act by the transported maps, giving scalar compatibility. The intertwining identity holds before the functor by block multiplication with the diagonal copies of $J_0(f)$, hence after it.

In both cases one functor on the whole bounded family category of Corollary~\ref{apd:limit} serves all actions, with no separate choice of realization for different actions on the same object.
\end{proof}

\subsection{Inverting after dilation}\label{aph:dil}

\sectionopening{In this subsection, we prove Theorem~\ref{aph:den} by constructing a two-sided inverse to $D(w)$ up to the scalar factor $b^2$.}

Let $a$ be a scalar section of degree $G$ on $X$ nonzero at $x_*$. Write
\[
                b=sa,\qquad B=4h+G
\]
with $h,s$ from Lemma~\ref{aph:basis}. Use $A,\sigma,\chi_e$ as in \eqref{aph:theta}. For $w\in\mathscr H_G(A)$ define a matrix of sections by
\begin{equation}\label{aph:formula}
                 D_n(w)_{\alpha\beta}
                   =\theta_\alpha^A(a^{q-1} w v_\beta)
                           \qquad(e=n!,\ q=p^e).
\end{equation}
Here $\deg v_\beta=2qh$ before pushforward, so the argument of $\theta_\alpha^A$ has degree $q(G+2h)$ and its image degree $G+4h=B$. Lemma~\ref{aph:vector} gives a section
\[
            D(w)\in\mathscr H_B(\mathcal D(A))
\]
by first assembling the matrices in the product and then taking the quotient.

The map $w\mapsto D(w)$ is $k$-linear: additivity holds at each index, and if $\lambda\in\F_{p^f}\subset k$ then $f\mid n!$, hence $\chi_e(\lambda)=\lambda$, for $n\ge f$; the finitely many exceptional matrices vanish in the quotient. (This is the reason for $e=n!$.) We also have
\begin{equation}\label{aph:comm}
 D(x w y)=\bar x D(w)\bar y
                        \quad(\sigma x=x,\ \sigma y=y,\ x,y\in A).
\end{equation}
This holds indexwise by the pure tensor rule. Dilation commutes with shifts and with $k$-algebra automorphisms of $A$ commuting with $\sigma$, applied entrywise on the target.

\begin{theorem}[Common denominator]\label{aph:den}
Suppose $w$ has unit value in $A$ at every lift of $x_*$ in a local trivialization of $L_G$. Then there exists $N_w\in\mathscr H_B(\mathcal D(A))$ with
\begin{equation}\label{aph:inverse}
              D(w)N_w=N_wD(w)=b^2\,1 .
\end{equation}
The maps of Lemma~\ref{aph:basis}, the forms $a,b$, the degrees and the matrix sizes are common to all such $A,w$ for this $G$.
\end{theorem}

\begin{proof}
Fix a lift of $x_*$. In a local trivialization the compatible jets of $w$ have two-sided inverses $w^{-1}$ in degree $-G$: writing $w=w_0(1-y)$ with $w_0\in A^\times$ the value and $y$ of positive order, $w^{-1}=\sum_{i<j}y^iw_0^{-1}$ on $j$-jets, compatible by uniqueness. Prescribe the jets of the prospective inverse at this lift by
\begin{equation}\label{aph:prescribe}
           \widetilde N_{n,\alpha\beta}
                      =\theta_\alpha^A(a^{q+1} w^{-1} v_\beta).
\end{equation}
By \eqref{aph:cont} these projections are defined on compatible jets. For each fixed jet order of the target apply the quotient map $\prod_nM_{r_e}(A)\to\mathcal D(A)$ to the sequence of jets; this makes sense as that scalar jet space is finite dimensional, and it is multiplicative.

On compatible local jets, \eqref{aph:formula} times \eqref{aph:prescribe} in either order is $b^2\,1$. For scalar local arguments $U,V$,
\begin{align*}
 \sum_\gamma\theta_\alpha(U v_\gamma)\theta_\gamma(V v_\beta)
   &=\theta_\alpha\Big(U\sum_\gamma v_\gamma
                                     \theta_\gamma(V v_\beta)^q\Big)\\
   &=\theta_\alpha(U s^q V v_\beta)
      =s\theta_\alpha(UV v_\beta).
\end{align*}
Indeed the middle sum is $v\theta=s\,1$, with $s$ acting by $s^q$ on the twisted module. With coefficients expand on pure tensors, using $\chi_e(x)\chi_e(y)=\chi_e(xy)$ in this order; the identities pass to jets by continuity. In either product $UV=a^{2q}$, and $\theta v=s\,1$ gives
\[
   s\,\theta_\alpha(a^{2q}v_\beta)=s\,a^2\theta_\alpha(v_\beta)
          =s^2a^2\,\delta_{\alpha\beta}=b^2\,\delta_{\alpha\beta}.
\]
No power map on noncommuting coefficients is used.

It remains to realize all prescriptions over $x_*$ by a global lifted formal section. Enumerate the lifts of $x_*$ and let $S_n$ be the first $n$ of them (all, if fewer), so $|S_n|\le n$. Put
\[
                       j=n,\qquad l=q(j+d).
\]
The scalar space of simultaneous ambient $l$-jets on $S_n$ of a line has dimension $\le|S_n|\,l^d$, as monomials of total degree $<l$ in $d$ parameters have exponents $<l$. For $0\le i\le q$ let $J_i$ be the image there of $\mathscr H_{2qh+iG}(k)$ (sections on the whole lifted support), and $m_i=\dim_kJ_i$.

Since $a(x_*)\ne0$, multiplication by $a$ gives injections $J_i\hookrightarrow J_{i+1}$, and $\sum_{i<q}(m_{i+1}-m_i)\le m_q\le|S_n|\,l^d$. Choose $0\le i<q$ with
\begin{equation}\label{aph:tel}
                  0\le m_{i+1}-m_i\le |S_n|\,l^d/q .
\end{equation}

By Lemma~\ref{aph:vector} the images with coefficients are $J_i\otimes_kA$, and left multiplication by $w$ gives a right $A$-linear map
\[
                       P:J_i\otimes A\to J_{i+1}\otimes A .
\]
Indeed products of global sections are global, and products of jets depend only on the jets. Left multiplication by the local inverses $w^{-1}$ at the lifts in $S_n$, followed by a scalar retraction onto $J_i$, gives $H_0$ with $H_0P=1$. In bases of $J_i,J_{i+1}$, \eqref{aph:bound} shows that $1-PH_0$ has bound $m_{i+1}-m_i$.

Let $Y$ be the matrix of $r_e$ columns of jets of $a^{i+1}v_\beta$ in $J_{i+1}\otimes A$. Lift the columns of $H_0Y$ to global sections $t_\beta\in\mathscr H_{2qh+iG}(A)$. Then the residual jets of $w t_\beta-a^{i+1}v_\beta$ are the columns of
\[
                     E=-(1-PH_0)Y ,
\]
of bound at most $m_{i+1}-m_i$. Define the global matrices
\[
                       N_{n,\alpha\beta}=
                                \theta_\alpha^A(a^{q-i} t_\beta)
\]
in degree $B$ and assemble them by Lemma~\ref{aph:vector} and the quotient into $N_w$.

In $j$-jets on $S_n$ the differences from \eqref{aph:prescribe} are
\[
   N_{n,\alpha\beta}-\widetilde N_{n,\alpha\beta}
     =\theta_\alpha^A\big(a^{q-i}w^{-1}(wt_\beta-a^{i+1}v_\beta)\big),
\]
computed from the $l$-jets of $E$ by \eqref{aph:cont}. For every lift and every scalar jet coordinate form the corresponding matrix of values, and stack these vertically, keeping the $r_e$ columns.

The stack is $C_n\chi_e(E)$ for a matrix $C_n$ over $A$: the operation $T$ on a residual column satisfies $T(vx)=T(v)\chi_e(x)$, so take for $C_n$ the images of the standard columns. By the bound rules the stack has bound $\le m_{i+1}-m_i$; dividing by $r_e$, \eqref{aph:tel} gives the normalized bound
\[
                  \frac{|S_n|(j+d)^d}{q}
                    \le\frac{n(n+d)^d}{p^{n!}}\longrightarrow0.
\]
Each fixed jet coordinate at a fixed lift occurs for $n\gg0$, and by projection onto its block its difference matrix has the same normalized bound (use compatible monomial jet coordinates, or compose with the scalar map to a prescribed lower-order coordinate). Hence for every fixed jet the difference lies in $\mathcal N$.

Thus $N_w$ has the prescribed jets, both products in \eqref{aph:inverse} have the jets of $b^2\,1$ over $x_*$, and Lemma~\ref{aph:point} gives \eqref{aph:inverse}.
\end{proof}

\subsection{Two systems of sections from one equivariant section}\label{aph:operator}

\sectionopening{In this subsection, we apply Theorem~\ref{aph:den} to obtain two systems of sections from a single equivariant section normalized at one lift of $x_*$.}

Return to the probability space and group of Appendix~\ref{apg:labels}, using this $\Gamma$ for the sheets. Use the notation
\[
          \Lambda=k\otimes_{k_0}R,\qquad
          \Xi=k\otimes_{k_0}M,\qquad
          \tau_\gamma=\widehat\rho_\gamma,\qquad
          \epsilon_A=\widehat e_A .
\]
Here $A$ again denotes a measurable set. On $\Lambda$ and $\Xi$ let $\sigma$ be Frobenius on the factor $k$, and extend $m_\gamma$ $k$-linearly from $M$ to $\Xi$; then $m_\gamma\sigma=\sigma m_\gamma$.

Call $\varphi\in\mathscr H_G(\Lambda)$ a \emph{normalized equivariant section} for $a$ at $x_*$ if
\begin{equation}\label{aph:primitive}
          S_\gamma\varphi=\varphi\tau_\gamma^{-1}\quad(\gamma\in\Gamma),
                   \qquad (\varphi/a)(x_*,1)=1 .
\end{equation}
Here $a$ is the scalar section of Theorem~\ref{aph:den}, and $\varphi/a$ is taken only in the fibre at $x_*$. A sufficient geometric condition for \eqref{aph:primitive} is given below.

\begin{theorem}\label{aph:labels}
Assume the data of Theorem~\ref{apg:state} with the realization property of Proposition~\ref{apg:real}, the geometry of Section~\ref{aph:formal} and a normalized equivariant section as in \eqref{aph:primitive}. Put $V=\mathcal D(\Lambda)$ and use $b,B$ as in Theorem~\ref{aph:den}. There exist the following data.
\begin{enumerate}[label=(\roman*)]
\item Two sections $\Phi,\Psi$ in $\mathscr H_B(V)$, with
\begin{equation}\label{aph:prod}
 S_\gamma\Phi=\bar\tau_\gamma\Phi,\qquad
 S_\gamma\Psi=\Psi\bar\tau_\gamma^{-1},\qquad
                  \Phi\Psi=\Psi\Phi=b^2\,1.
\end{equation}

\item Coordinates $E_A\in\mathscr H_{2B}(V)$ for all measurable sets, with $E_{A\sqcup C}=E_A+E_C$ and $S_\gamma E_{\gamma A}=E_A$.
\item A $k$-algebra $V'$ with an action of $\Gamma$ by automorphisms denoted $m_\gamma$, elements $d'_A$ and a $k$-linear family
\[
                    \Sigma:V\to\mathscr H_{4B}(V')
\]
with
\begin{equation}\label{aph:symb}
        S_\gamma\Sigma(v)=m_\gamma(\Sigma(v)),\qquad
                       \Sigma[E_A]=b^6 d'_A .
\end{equation}
In the second identity the square brackets denote substitution of a linear family.
\end{enumerate}
These data are chosen before any further extension $F_*\ge F$, embedding $k\hookrightarrow K$ or category $\mathcal C$ over $F_*$ with coefficients in $K$. For every such choice there is a single scale-one realization $J$ over $K$ in a split system over $F_*$ on which
\begin{enumerate}[label=(\alph*)]
\item $V$ acts naturally, with group $\bar\tau_\gamma$ and projections $\bar\epsilon_A$ satisfying \eqref{apg:boolean}--\eqref{apg:equiv} with the rank on $J(W)$ of $\bar\epsilon_A$ equal to $\mu(A)\ell(W)$,
\item for each colouring of $W$ the algebra $V'$ acts on $J(W)$ with $d'_A$ acting by $J(p_A)$, and every map of move $\gamma$ intertwines this action along $m_\gamma$ as in \eqref{apg:move}.
\end{enumerate}
Both actions are compatible with scalars via $k\hookrightarrow K$. The scalar sections $b^2,b^6$ are nonzero at $x_*$, hence generically nonzero.
\end{theorem}

\begin{lemma}\label{aph:retract}
The diagonal map $\Lambda\to V$ is injective. There exist a set $I_0$, an ultrafilter $\mathcal W$ on it and a right $\Lambda$-linear map
\begin{equation}\label{aph:pi}
             \pi:V\longrightarrow\Lambda^{I_0}/\mathcal W
                           \quad\text{with}\quad\pi(\bar x)=x
\end{equation}
where the right side denotes the constant class.
\end{lemma}

\begin{proof}
By Section~\ref{apg:scalar}, $\Lambda$ is regular with faithful matrix ranks, and every rectangular matrix has an inner inverse. We show that finitely generated projective right $\Lambda$-modules form an abelian category with real length (with details also for later use with left modules). Write objects as summands of finite free modules, given by projections $P$.

A map between summands is a matrix $A=QAP$. If $ALA=A$, then $L'=PLQ$ satisfies $AL'A=A$ and $L'=PL'Q$. The image and kernel of $A$ are the summands given by the projections $AL'$ and $P-L'A$, and the cokernel is the complementary summand $Q-AL'$ in $Q$ (the actual module image and kernel, and a model of the quotient). Thus the category is abelian with split exact sequences.

Define the length of $P$ to be $r_k(P)$, in the notation for scalar extension from $k_0$. It is intrinsic by the two factorizations of isomorphic projections as in the proof of \eqref{apg:mod}, exactly additive by additivity on direct sums, and positive by faithfulness. The same argument with matrices acting on the right on finite free left modules gives the corresponding assertion for left modules. One can use the small category of projection matrices throughout.

The free right module of rank one has length one, and $\Lambda$ acts faithfully on it by left multiplication; the criterion after \eqref{aph:quotient} gives injectivity of $\Lambda\to V$.

Let $XA=C$ be a finite linear system over $\Lambda$ in an unknown vector $X$, with a solution over $V$, and let $ALA=A$. Then $CLA=XALA=XA=C$ over $V$, hence over $\Lambda$ by injectivity, so $CL$ is a solution over $\Lambda$. In variables $Y_v$, $v\in V$, impose
\[
          Y_1=1,\qquad Y_{v+w}=Y_v+Y_w,\qquad
                             Y_{v\bar x}=Y_v x\quad(x\in\Lambda).
\]
Each finite subsystem is such a system over $\Lambda$, solved over $V$ by $Y_v=v$. Let $I_0$ be the set of finite subsystems, $\mathcal W$ an ultrafilter extending their tail filter under inclusion as in Section~\ref{apg:evaluate}, and at each index take a solution over $\Lambda$ of that subsystem, with zeros for the other variables. The classes $\pi(v)$ of $(Y_v)$ satisfy every equation, each holding on its own tail. This gives \eqref{aph:pi}; $\pi$ is in particular $k$-linear. Only right linearity is asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{aph:labels}]
First normalize one evaluation. Put $u=\alpha_0(1)\in M^\times$ and
\[
       \beta(x)=(\alpha_0)_k(x)\widehat u^{-1},\qquad
       z_\gamma=m_\gamma(\widehat u)\widehat c_{\gamma^{-1}}\widehat u^{-1}.
\]
Here $\beta:\Lambda\to\Xi$ is $k$-linear. By \eqref{apg:sym} and $m_\gamma=P_{\gamma^{-1}}$,
\begin{equation}\label{aph:beta}
 \beta(1)=1,\qquad \beta(x\epsilon_A)=\widehat d_A\beta(x),
 \qquad \beta(x\tau_\gamma^{-1})=m_\gamma(\beta(x))z_\gamma.
\end{equation}
In particular $z_\gamma$ is a unit with $\sigma z_\gamma=z_\gamma$; likewise the entrywise scalar Frobenius fixes $\bar\tau_\gamma$, and $\sigma\widehat d_A=\widehat d_A$.

Use Lemma~\ref{aph:retract} and put
\[
        \Xi'=\Xi^{I_0}/\mathcal W,\qquad
                    \beta':V\longrightarrow\Xi'
\]
where $\beta'$ is $\beta$ applied termwise after $\pi$. In the $k$-algebra $\Xi'$ (scalars as constant classes) use the same letters for diagonal elements and for the termwise automorphisms $m_\gamma,\sigma$. By right linearity of $\pi$ in \eqref{aph:pi}, $\beta'$ is $k$-linear and satisfies \eqref{aph:beta} with $\epsilon_A,\tau_\gamma$ replaced by $\bar\epsilon_A,\bar\tau_\gamma$. No assumption is made that $\beta$ applied entrywise to growing matrices preserves $\mathcal N$.

Writing $\bar\varphi$ for the diagonal coefficient image of $\varphi$, define a linear family
\[
             U(v)=\beta'[\bar\varphi v]\in\mathscr H_G(\Xi')
                                             \qquad(v\in V).
\]
Here substitution by a coefficient map applies it at each index. We have
\begin{align}
 S_\gamma U(\bar\tau_\gamma v\bar\tau_\gamma^{-1})
                 &=m_\gamma(U(v))z_\gamma,\label{aph:shift}\\
 U(\bar\epsilon_A)&=\widehat d_A U(1).\label{aph:color}
\end{align}
Indeed by \eqref{aph:primitive},
\[
   S_\gamma\big(\bar\varphi\,\bar\tau_\gamma v\bar\tau_\gamma^{-1}\big)=\bar\varphi\,v\,\bar\tau_\gamma^{-1},
\]
and the third identity of \eqref{aph:beta} applies to the right factor $\bar\tau_\gamma^{-1}$; \eqref{aph:color} is the colour identity there. At $(x_*,\delta)$ the values of $\varphi$ and $U(1)$ in the trivialization $a$ are $\tau_\delta^{-1}$ and $z_\delta$ (using $\pi$ only on the diagonal subring); all are units.

Apply Theorem~\ref{aph:den} twice with the same $a$. Set
\[
       \Psi=D(\varphi),\qquad \Phi=N_\varphi,\qquad
       V'=\mathcal D(\Xi'),\qquad T(v)=D(U(v)),\qquad N=N_{U(1)} .
\]
Here $T(v),N\in\mathscr H_B(V')$. The products in \eqref{aph:prod} hold and $T(1)N=NT(1)=b^2\,1$. Multiplication by $b$ is injective on all our spaces of formal sections: $b$ is a unit on all jets over $x_*$ in a local trivialization, so $bu=0\Rightarrow u=0$ by Lemma~\ref{aph:point}.

By \eqref{aph:comm}, $S_\gamma\Psi=\Psi\bar\tau_\gamma^{-1}$. Shifting $\Psi\Phi=b^2\,1$ and multiplying on the left by $\Phi$ gives
\[
    b^2\bar\tau_\gamma^{-1}S_\gamma\Phi=b^2\Phi.
\]
Cancellation gives the other shift formula in \eqref{aph:prod}. Likewise \eqref{aph:shift} yields
\[
           S_\gamma T(\bar\tau_\gamma v\bar\tau_\gamma^{-1})
                                      =m_\gamma(T(v))\bar z_\gamma .
\]
Set $v=1$, shift $T(1)N=b^2\,1$ and multiply on the left by $m_\gamma(N)$. Cancellation now gives
\[
           \bar z_\gamma S_\gamma N=m_\gamma(N).
\]
Consequently the $k$-linear map $\xi(v)=T(v)N$ of degree $2B$ satisfies
\begin{align}
       S_\gamma\xi(\bar\tau_\gamma v\bar\tau_\gamma^{-1})
                         &=m_\gamma(\xi(v)),\label{aph:ratio}\\
        \xi(\bar\epsilon_A)&=b^2 d'_A,\qquad
                           d'_A=\overline{\widehat d_A} .\label{aph:ratioA}
\end{align}
The second formula follows from \eqref{aph:color} and \eqref{aph:comm}.

Finally use
\begin{equation}\label{aph:coords}
       E_A=\Psi\bar\epsilon_A\Phi,\qquad
       Q(v)=\Phi v\Psi,\qquad
       \Sigma(v)=\xi[Q(v)] .
\end{equation}
Then $E_A,Q(v)\in\mathscr H_{2B}(V)$ and $\Sigma(v)\in\mathscr H_{4B}(V')$. Moreover $E_{A\sqcup C}=E_A+E_C$ by \eqref{apg:boolean}, and $S_\gamma E_{\gamma A}=E_A$ by \eqref{aph:prod} and \eqref{apg:equiv}. For constant $v$,
\[
    S_\gamma Q(v)=\bar\tau_\gamma Q(v)\bar\tau_\gamma^{-1}.
\]
Since shifting a substitution shifts both the outer family and the inner section, \eqref{aph:ratio} gives the first formula of \eqref{aph:symb} by finite expansion at each index. The second follows by associativity of substitution:
\[
             Q[E_A]=\Phi\Psi\bar\epsilon_A\Phi\Psi=b^4\bar\epsilon_A,
       \qquad
             \Sigma[E_A]=\xi[Q[E_A]]=b^6 d'_A
\]
by \eqref{aph:ratioA}. In particular no Frobenius operation is applied to the function factors of $Q(v)$ in the substitution.

For the actions first use Proposition~\ref{apg:real} extending along $k\hookrightarrow K$, so that $\Lambda$ acts naturally and $\Xi$ acts on the images of coloured objects. Apply Lemma~\ref{aph:actions}(i) with $I_0,\mathcal W$ to implement $\Xi'$ and transport the natural action of $\Lambda$ by constants. Apply part (ii) to both, giving actions of $V$ and $V'$ on the same realization.

All intertwining identities follow from that lemma; in particular $d'_A$ acts by the transported original projector, and the rank of $\bar\epsilon_A$ on $J(W)$ is $\mu(A)\ell(W)$ by \eqref{apg:nat} for $e_A$ and $1_W$, these actions being transported at every step.
\end{proof}

\subsection{Comparison with a factorization}\label{aph:fac}

\sectionopening{In this subsection, we compare the degrees and scalar factors in Section~\ref{aph:operator} with those obtained from a finite factorization of $c_0\,1$.}

For comparison consider the stronger hypothesis of a finite factorization at $x_*$: a scalar $c_0$ of degree $C$ with $c_0(x_*)\ne0$ and
\begin{align}
 &P_i\in\mathscr H_D(\Lambda),\quad
         G_i\in\mathscr H_{C-D}(\Lambda),\quad
                        \sum_i P_iG_i=c_0\,1,\label{aph:factor}\\
 & S_\gamma P_i=\tau_\gamma P_i,\qquad
                           S_\gamma G_i=G_i\tau_\gamma^{-1}
                                            \qquad(1\le i\le m).\nonumber
\end{align}
Choose scalar sections $a,t'$ of degrees $G,G-C+D$ nonzero at $x_*$. One may take $G$ a sufficiently high multiple of the very ample degree $H$, by the generation argument in Lemma~\ref{aph:cech} applied after closed immersion to the line of degree $D-C$. The formal section
\[
              \varphi=\sum_i w_i t'G_i,\qquad
                 w_i=\left(\frac{aP_i}{t' c_0}\right)(x_*,1)
\]
satisfies \eqref{aph:primitive}: $S_\gamma\varphi=\varphi\tau_\gamma^{-1}$ is immediate, and by the chosen ordering $(\varphi/a)(x_*,1)=\big(\sum_iP_iG_i/c_0\big)(x_*,1)=1$. The coefficients $w_i$ need not be fixed by $\sigma$ since they enter before dilation.

Here use the coordinate space $M_m(\Lambda)$ directly and $U(x)=\beta[\varphi x]$ ($x\in\Lambda$), with the original $\beta$ and without Lemma~\ref{aph:retract}. The proof of \eqref{aph:shift}--\eqref{aph:ratioA} applies unchanged with $\Lambda$ as source algebra, no bars on the constants from $\Lambda$, and $\mathcal D(\Xi)$ as target algebra. With this $\xi$ put
\[
        E_A^0=(G_i\epsilon_A P_j)_{ij},\qquad
        Q^0(Y)=\sum_{i,j}P_iY_{ij}G_j,\qquad
                   \Sigma^0(Y)=\xi[Q^0(Y)] .
\]
Here $\deg E_A^0=\deg Q^0(Y)=C$. The family $E_A^0$ satisfies $E^0_{A\sqcup C}=E^0_A+E^0_C$ and $S_\gamma E^0_{\gamma A}=E^0_A$, while $S_\gamma Q^0(Y)=\tau_\gamma Q^0(Y)\tau_\gamma^{-1}$ for constant $Y$. Thus $S_\gamma\Sigma^0(Y)=m_\gamma(\Sigma^0(Y))$. Substitution gives
\[
         Q^0[E_A^0]=\sum_{i,j}P_iG_i\epsilon_A P_jG_j
                   =c_0^2\epsilon_A,\qquad
          \Sigma^0[E_A^0]=c_0^2 b^2\overline{\widehat d_A}.
\]
The natural action of $\mathcal D(\Lambda)$ on the coefficients of $\Phi,\Psi$ and the coloured action of $\mathcal D(\Xi)$ again follow from Lemma~\ref{aph:actions}(ii). The coordinate space itself only needs its vector space structure.

Multiplying $\Phi$ and $\Sigma^0$ separately by $b^2$ gives the degrees and scalar powers of the factorization construction of the authors credited above; the degrees in the table are checked by addition.
\[
\begin{array}{lcccc}
\toprule
  \text{Construction}&(\deg\Phi,\deg\Psi)&\Phi\Psi&
             (\deg E_A,\deg\Sigma)&\Sigma[E_A]\text{ scalar factor}\\
\midrule
  \text{One section}&(B,B)& b^2&(2B,4B)&b^6\\
  \text{Factorization}&(B,B)& b^2&(C,C+2B)&c_0^2 b^2\\
  \text{After multiplication}&(3B,B)& b^4&(C,C+4B)&c_0^2 b^4\\
\bottomrule
\end{array}
\]
The top line alone suffices when the subsequent conditions are the shift laws, action laws, indicated degrees and two nonzero scalar sections of Theorem~\ref{aph:labels}. It does not assert a factorization over the original algebra $\Lambda$.

\subsection{A criterion on a surface}\label{aph:criterion}

\sectionopening{In this subsection, we give an ample flag criterion for the existence of the normalized section required in Section~\ref{aph:operator}.}

We prove the existence of the equivariant section in \eqref{aph:primitive} on the support of an ample flag. The strategy of using a flag, counting jets and extracting coefficients by Frobenius is due to the authors credited at the start of this appendix. We use a finite projection to a plane, work first over the group algebra, and count the loss in the image at a single point; no duality theorem for noncommutative coefficients is used.

Keep $X,Z,x_*$ as in Section~\ref{aph:formal}. Let $Z_2\subseteq Z$ be closed, possibly disconnected, with $x_*\in Z_2$ and $\dim Z_2\le2$. Write $\mathscr H_g^{(2)}$ for lifted formal sections along $Z_2$, with the restricted sheet data. An \emph{ample flag} consists of the following data. Assume $d=c+2$, $c\ge0$, and let $P$ be an ample degree on $X$.

On open sets $U_i$ of $X$ covering $Z_2$ take sections $f_{ij}$ of degree $a_j P$, $1\le j\le c$, with integers $a_j>0$ independent of $i$. Require at every closed point $y\in U_i\cap Z_2$ that
\begin{enumerate}[label=(\roman*)]
\item in $\Spc\mathcal O_{X,y}$ the common zero set of these $c$ sections is the inverse image of $Z_2$,
\item if $y\in U_{i'}$ also, then $f_{ij}-f_{i'j}$ vanishes on the common zero set in this local spectrum of the $f_{il}$ for $l<j$.
\end{enumerate}
Vanishing here means membership in each of the indicated primes, in local line bundle trivializations; thus (ii) reads $f_{ij}-f_{i'j}\in\sqrt{(f_{il}:l<j)}$ in $\mathcal O_{X,y}$, a condition on the \emph{earlier} equations. Agreement merely on the final zero set is insufficient. For instance $(x,y)$ and $(x,y^2)$ in affine four-space with coordinates $x,y,u,v$ have the same zero set, but $y-y^2$ fails the required condition modulo $(x)$ at the origin.

\begin{theorem}\label{aph:surf}
Under these hypotheses, for every sufficiently large integer $m$ there is a scalar form $a$ of degree $G=mP$, nonzero at $x_*$, such that on $Z_2$ there is a normalized equivariant section
\[
  \varphi_2\in\mathscr H_{G}^{(2)}(\Lambda),\qquad
  S_\gamma\varphi_2=\varphi_2\tau_\gamma^{-1},\qquad
                       (\varphi_2/a)(x_*,1)=1.
\]
One may choose the threshold and $a$ independently of $R,\rho$ of Appendix~\ref{apg:labels}, keeping the geometric sheets fixed. In fact the conclusion holds for any $k_0$-algebra $R$ and group representation $\rho$ for which $\Lambda=k\otimes_{k_0}R$ has the regularity, faithful normalized matrix rank and scalar Frobenius invariance established in Section~\ref{apg:scalar}.
\end{theorem}

If $Z_2=Z$ this supplies the section in Theorem~\ref{aph:labels}. In general it suffices that the lifted scalar surjectivity criterion of Corollary~\ref{aph:transfer} hold in one such degree. Indeed the unique extension of $\varphi_2$ then has the same shift rule by injectivity, since restriction commutes with shifts and constant multipliers, and the same value at the chosen lift.

\begin{proof}[Proof of Theorem~\ref{aph:surf}, first step]
Take a finite cover (quasi-compactness) and discard from each open the irreducible components of its common zero locus missing $Z_2$. A component meeting $Z_2$ lies in $Z_2$, by (i) at its generic point in the local spectrum of a closed point of intersection; conversely the common zero set contains $Z_2$ on this open by (i) and density of closed points. If $c=0$, integrality gives $Z_2=X$.

Choose powers $w_j$ of $p$ successively so that on the overlaps near $Z_2$,
\begin{equation}\label{aph:glue}
      f_{ij}^{w_j}-f_{i'j}^{w_j}
                        \in (f_{il}^{w_l}:l<j)
\end{equation}
in local trivializations. Indeed raising the earlier generators to the chosen powers preserves the radical, so by (ii) a power of the difference lies in this ideal in each indicated local ring; membership persists on a neighbourhood (clearing denominators), and these neighbourhoods cover the overlap on $Z_2$, as they contain all its closed points.

By quasi-compactness and finiteness of the set of overlaps, a single sufficiently large $p$-power works in \eqref{aph:glue}, as $(f-f')^w=f^w-f'^w$ for $p$-powers $w$.

Hence, by triangular substitution, the ideals $(f_{ij}^{w_j})_j$ agree on the overlaps near $Z_2$; with the unit ideal off $Z_2$ they give a coherent ideal $\mathcal J\subseteq\mathcal O_X$ with $\operatorname{supp}(\mathcal O_X/\mathcal J)=Z_2$, whose powers are cofinal with those of the defining ideal of $Z_2$. Write $Y_l$ for the closed subscheme of ideal $\mathcal J^l$, $l\ge1$, and $Y=Y_1$. We use the positive integer weights
\[
                            b_j=a_j w_j .
\]
For $c=0$ take $\mathcal J=0$, so all $Y_l=X$.
\end{proof}

\subsection{A finite projection and its layers}\label{aph:layers}

\sectionopening{In this subsection, we use a finite projection to $\mathbf P^2$ to describe the successive quotients of the ideal powers in the proof of Theorem~\ref{aph:surf}.}

Choose $u\ge1$ for which $H=uP$ is very ample and fix an embedding by $H$. Choose three hyperplanes whose common intersection with $Z_2$ is empty: as $k$ is infinite, each can be chosen to contain none of the finitely many current components (avoid a finite union of proper linear subspaces of the space of forms), so the dimension drops by $\ge1$ at each step, since a chain in a proper closed subset of an irreducible component extends by that component. Use the resulting maps
\[
                    \pi_l:Y_l\to\mathbf P^2,\qquad \pi=\pi_1.
\]
Then $L_{uP}|_{Y_l}=\pi_l^*\mathcal O(1)$. Each map is finite: the homogeneous coordinate ring of $Y_l$ modulo the three forms vanishes in high degree, since in its affine cone their zero set is the origin, so their ideal contains a power of the irrelevant ideal (Nullstellensatz and finite generation). By induction on degree the ring is generated, as a module over the polynomial ring acting through the three forms, by finitely many homogeneous elements.

Localizing at one form and taking degree zero (dividing those generators by powers of that form) gives finiteness on the three plane affines, also for the nonreduced schemes.

\begin{lemma}\label{aph:graded}
The sheaf $\pi_*\mathcal O_Y$ is locally free over $\mathbf P^2$. For each $l\ge0$ the layer $\mathcal J^l/\mathcal J^{l+1}$ on $Y$ has a finite filtration by subbundles whose quotients are
\begin{equation}\label{aph:weights}
                L_{-(\sum_j b_j\alpha_j)P}|_Y,
          \qquad \alpha\in\mathbb N^c,\quad|\alpha|=l ,
\end{equation}
one for each indicated index.
\end{lemma}

\begin{proof}
At a closed point $y\in Y$, the $c$ local powered equations followed by pullbacks of two affine parameters at $\pi(y)$ form a list of $d$ elements generating an $\mathfrak m_y$-primary ideal of $\mathcal O_{X,y}$, since the fibre is finite. We show it is a regular sequence in every order: each element is a nonzerodivisor modulo its predecessors, and the total ideal is proper.

For a list $x_1,\ldots,x_d$ in a local ring $A$ consider the Koszul complex $K_\bullet=\bigwedge^\bullet A^d$ with differential given by contraction with the list. If the ideal of the list contains a regular sequence of length $r$, then $H_i(K_\bullet)=0$ for $i>d-r$. This is clear for $r=0$. For $r>0$ let $z$ be the first element of such a sequence; multiplication by $z$ is injective on each $K_i$.

Modulo $z$ the case $r-1$ gives $H_{i+1}(K_\bullet/zK_\bullet)=0$ for $i>d-r$, so by the long exact sequence $z$ is injective on $H_i(K_\bullet)$. But $z$ is homotopic to zero on $K_\bullet$ (for $z=\sum a_jx_j$ the homotopy is exterior multiplication by $(a_j)$), so $H_i(K_\bullet)=0$. 

In our case the ideal contains high powers of the $d$ local parameters of Lemma~\ref{aph:local}. They form a regular sequence in the completion (successive monomial quotients), hence in the original ring by contraction of ideals as in Lemma~\ref{aph:point}. So $H_i(K_\bullet)=0$ for $i>0$ for the original list.

For any chosen last element the complex of the list is the cone of multiplication by that element on the preceding complex (separate terms using its basis vector). By the exact sequence this multiplication is surjective on all positive homology of the preceding complex, which is finite by noetherianity, hence zero by the local generator lemma; and it is injective on the preceding degree zero homology, which is the last nonzerodivisor condition. Induction on the length, in any chosen order, proves the assertion.

Let $A$ now be the plane local ring at a closed point with affine coordinates $u_1,u_2$ centered there, and $S$ the finite $A$-algebra of the inverse image on $Y$. Multiplication by $u_1$ is injective on $S$, and multiplication by $u_2$ is injective on $S/u_1S$, by checking at all maximal ideals of $S$, which lie over the closed point by finiteness (if a field is integral over a subdomain, the subdomain is a field: apply a monic relation to the inverse of each nonzero element). Hence $S/u_1 S$ is free over the discrete valuation ring $A/(u_1)$ with uniformizer $u_2$: lift a basis modulo $u_2$ to generators; a nonzero relation divided by the common power of $u_2$ in its coefficients would contradict independence modulo $u_2$.

Lifting the free basis modulo $u_1$ gives a surjection $A^m\to S$ whose kernel $D$ satisfies $D\subseteq u_1 A^m$ (freeness modulo $u_1$) and $u_1 x\in D\Rightarrow x\in D$ (injectivity on $S$). Thus $D=u_1D$, so $D=0$ by the local generator lemma. This proves local freeness at all closed points. It holds everywhere since an isomorphism at one stalk between finitely presented modules extends to a neighbourhood by clearing denominators in both maps and both identities.

Layers: if $I$ is generated by a sequence regular in every order, the degree $l$ monomials in the generators form a basis of $I^l/I^{l+1}$ over $A/I$. We induct on the number of generators and then on $l$, the empty sequence and $l=0$ being immediate. Write $I=J+(z)$ with $z$ the last generator.

Multiplication by $z$ is injective modulo every $J^a$ by the induction assertion for the layers of $J$ and injectivity on $A/J$. Since $I^{l+1}=J^{l+1}+zI^l$, this gives
\[
                              (I^{l+1}:z)=I^l .
\]
Reduce a relation modulo $z$: by the assertion in $A/(z)$ for the remaining generators, the coefficients of the monomials free of $z$ lie in $I$; discard those terms. The colon identity reduces the remaining relation to degree $l-1$, proving independence. Generation is the definition of $I^l$.

Apply this at the closed points to the powered equations. The basis result holds locally on $Y$ by finite presentation as before. By \eqref{aph:glue} the changes of generators modulo $\mathcal J^2$ are triangular, with diagonal given by the transition functions of the dual lines $L_{-b_jP}$. Indeed each local function for a section is the image of a local generator of its dual line under evaluation.

Order the monomials lexicographically by reading exponents from the last generator to the first. Replacing a generator by an earlier one moves to a strictly earlier monomial. Thus the successive spans give the required filtration by subbundles with \eqref{aph:weights} as quotients.
\end{proof}

\subsection{The plane calculation with coefficients}\label{aph:plane}

\sectionopening{In this subsection, we prove the cohomology bounds needed in Theorem~\ref{aph:surf} uniformly in the coefficient algebra and the action of $\Gamma$.}

Write $B_0=k[\Gamma]$ for the group algebra. On $Y_l$ use the locally constant system $\mathcal V_0$ of free left $B_0$-modules of rank one determined by the sheets. More precisely choose local sheet trivializations as in Section~\ref{aph:formal}. If the chosen sheet on chart $j$ is the left translate by $\gamma_{ji}$ of the chosen sheet on chart $i$, the local sections satisfy
\[
                         f_j=f_i[\gamma_{ji}]^{-1}
\]
with $[\gamma]$ the group element in $B_0$. On triple overlaps the two right factors multiply to $[\gamma_{kj}\gamma_{ji}]^{-1}$ as required. The transition functions are locally constant and the underlying space is the same on each thickening. Use $\mathcal V_\Lambda=\Lambda\otimes_{B_0}\mathcal V_0$ for the extension by $[\gamma]\mapsto\tau_\gamma$.

For a scalar sheaf $\mathcal F$ write
\[
    \mathcal F_\Lambda=\mathcal F\otimes_k\mathcal V_\Lambda,\qquad
    \mathcal F_0=\mathcal F\otimes_k\mathcal V_0.
\]
Both operations are exact by local triviality, and give quasi-coherent $\mathcal O$-modules (choose a $k$-basis of the coefficient ring on each trivialization), in general not finite over $\mathcal O$.

The formal sections $f$ on the lifted support $Z_2$ with $S_\gamma f=f\tau_\gamma^{-1}$ form the inverse limit of
\begin{equation}\label{aph:rowspace}
              H^0\big(Y_l,(L_g|_{Y_l})_\Lambda\big)
\end{equation}
for the chosen degree $g$. Indeed at each order the transformation law determines the values on all sheets from the value on the chosen sheet, and the chosen-sheet values glue by the transitions just given and the stalk calculation in Section~\ref{aph:formal}. Conversely those values recover a family \eqref{aph:slots} satisfying the law. Cofinality of the powered ideal gives the same inverse limit.

For this calculation $H^i$ denotes cohomology of the \v Cech complex for the inverse images of the three plane coordinate affines, with $H^0$ intrinsically the space of global sections. The intersections are affine by finiteness of $\pi_l$, giving termwise exactness on short exact sequences as in Lemma~\ref{aph:cech}. These complexes are the coordinate affine complexes for the direct images; in particular they vanish in degrees $>2$. No comparison with derived functor cohomology is used.

\begin{lemma}\label{aph:van}
For all integers $n$ the groups
\[
                   H^i\big(Y,(L_{nP}|_Y)_\Lambda\big)
\]
are finite projective left $\Lambda$-modules. They vanish for $i=1,2$ and $n$ sufficiently positive, and for $i=0,1$ and $n$ sufficiently negative. Both thresholds and bounds on the lengths of $H^1$ at all the intervening twists can be chosen independently of $\Lambda,\tau$ under the hypotheses of Theorem~\ref{aph:surf}.
\end{lemma}

\begin{proof}
For $0\le s<u$ consider on the plane the sheaves
\[
    \mathcal E_s=\pi_*\big((L_{sP}|_Y)_0\big),\qquad
               \mathcal A_0=\mathcal O_{\mathbf P^2}\otimes_k B_0 .
\]
We claim $\mathcal E_s$ gives a finite projective left module over $\mathcal A_0$ on each coordinate affine. Write this affine as $\Spc A$, with preimage $\Spc S$. By Lemma~\ref{aph:graded}, $S$ is finite projective over $A$. Over $S\otimes B_0$ the module of the twisted line is free of rank one upon localization on a finite principal cover in the scalar variables, by local triviality of the line and of the sheets.

Sections localize at these central elements (affine module description, or localization of the equalizer diagram on that finite cover).

Projectivity, without a noetherian hypothesis on $B_0$: let $s_i\in S$ define the principal cover. For a module free of finite rank on this cover, clear denominators of a list of generators on each open. The resulting list generates globally: the cokernel vanishes after inverting each $s_i$, and $(s_i^{n_i})_i$ generates the unit ideal of $S$ for all integers $n_i\ge1$.

The kernel of the resulting surjection from a finite free module is, locally on this cover, a summand of a finite free module, hence likewise finitely generated; so the given module is finitely presented. For a finitely presented source, $\Hom$ commutes with central localization by taking the kernel from a finite presentation. Thus each local splitting, after clearing denominators and multiplying by a further power to kill the discrepancy, gives a global map splitting the surjection up to a power of $s_i$.

Taking a linear combination with central coefficients yields a splitting. This also proves the assertion for finite locally free scalar modules used above. Finally $S\otimes B_0$ is a summand of a finite free $A\otimes B_0$-module by the scalar splitting for $S$. Hence a finite projective module over $S\otimes B_0$ remains finite projective over $A\otimes B_0$, proving the claim.

Extension of left modules by $\Lambda\otimes_{B_0}-$ takes $\mathcal E_s$ to $\pi_*((L_{sP}|_Y)_\Lambda)$. Indeed on the affine preimage the natural map becomes the claimed identification upon each central localization of the preceding paragraph, where the line with coefficients is free of rank one. Isomorphism can be checked on that cover. We will extend only sequences split on each coordinate affine, so there is no flatness requirement on this change of coefficients.

Any such sheaf $\mathcal E$ on the plane, finite projective over $\mathcal A_0$ on the coordinate affines, admits a surjection from a finite sum of twists of $\mathcal A_0$. Indeed extend affine generators by powers of the corresponding coordinate exactly as in Lemma~\ref{aph:cech}. The denominators and twists in this proof are central, and every extension problem for a generator uses only finitely many localizations.

The surjection splits on each coordinate affine by projectivity there, and the kernel there is finite projective. The same construction works for right modules. Applying it to the right dual and dualizing the local splittings back gives an injection into a finite sum of twists, with finite projective cokernel on each affine. Here the double dual evaluation is an isomorphism since this holds on finite free modules and their summands. The duals localize by the same finite presentation argument.

Apply both constructions twice starting with $\mathcal E_s$, the second time to the kernel and cokernel respectively. This gives sequences
\[
     \mathcal F_1\longrightarrow\mathcal F_0
          \longrightarrow\mathcal E_s\longrightarrow0,
     \qquad
     0\longrightarrow\mathcal E_s\longrightarrow\mathcal F^0
          \longrightarrow\mathcal F^1,
\]
with each $\mathcal F$ a finite sum of twists and each image and kernel locally a summand on the coordinate affines. The sequences are exact at the two inner positions of each display. Extend coefficients to $\Lambda$ and twist throughout by $\mathcal O(t)$, keeping notation for the resulting sheaves. This gives degree $n=ut+s$ on $Y$ since $L_{uP}|_Y=\pi^*\mathcal O(1)$, by scalar trivializations on the three affines. Write $\mathcal K=\ker(\mathcal F_0\to\mathcal E_s)$ and
\[
    \mathcal L=\operatorname{coker}(\mathcal E_s\to\mathcal F^0).
\]

By Lemma~\ref{aph:cech} tensored over $k$ with $\Lambda$, the cohomology of each $\mathcal F$ is finite free over $\Lambda$, with $H^1=0$ for every twist on the plane. The two presentations yield
\begin{align*}
   H^0(\mathcal E_s)&=\ker\big(H^0(\mathcal F^0)\to H^0(\mathcal F^1)\big),\\
   H^2(\mathcal E_s)&=\operatorname{coker}\big(H^2(\mathcal F_1)
                                                   \to H^2(\mathcal F_0)\big),\\
   H^1(\mathcal E_s)&\simeq\ker\big(H^2(\mathcal K)\to H^2(\mathcal F_0)\big),\\
   H^1(\mathcal E_s)&\simeq\operatorname{coker}\big(H^0(\mathcal F^0)
                                                    \to H^0(\mathcal L)\big).
\end{align*}
For the second line $H^2(\mathcal F_1)\to H^2(\mathcal K)$ is onto by absence of degree three. The first two lines give finite projective modules by the split category calculation in Lemma~\ref{aph:retract}. The same second line applied to a presentation of $\mathcal K$ gives finite projectivity of $H^2(\mathcal K)$, and now the third line gives it for $H^1(\mathcal E_s)$. This last step avoids assuming that arbitrary submodules of finite free modules are finitely generated.

For $t\gg0$, $H^2(\mathcal F_1)=H^2(\mathcal F_0)=0$, giving the positive assertion. For $t\ll0$, $H^0(\mathcal F^0)=H^0(\mathcal F^1)=0$ and $H^0(\mathcal L)\hookrightarrow H^0(\mathcal F^1)$, giving the negative assertion. For every intervening twist, $\ell(H^1(\mathcal E_s))\le\ell(H^2(\mathcal F_1))$ by the third line and the surjection $H^2(\mathcal F_1)\to H^2(\mathcal K)$.

This upper bound and the two thresholds depend only on finite lists of scalar twists chosen over $B_0$ for the $u$ residues, and $\ell(\Lambda)=1$. 
\end{proof}

\subsection{Generation and obstructions}\label{aph:generate}

\sectionopening{In this subsection, we use the bounds of Section~\ref{aph:plane} to estimate the obstruction to extending prescribed jets to formal sections.}

Write
\[
         \mathcal U_l(n)=(L_{nP}|_{Y_l})_\Lambda,\qquad
         \mathcal G_l(n)=
         \big((\mathcal J^l/\mathcal J^{l+1})\otimes L_{nP}\big)_\Lambda .
\]
In particular $\mathcal G_0(n)=\mathcal U_1(n)$. Write $\mathcal R(n)$ for the left $\Lambda$-module of equivariant formal sections of degree $nP$ on $Z_2$, without a value requirement. Measure finite projective left modules by their length as in Lemma~\ref{aph:retract}, denoted $\ell_\Lambda$.

\begin{lemma}\label{aph:stabilize}
For fixed $n$ the inverse system \eqref{aph:rowspace} with $g=nP$ stabilizes by isomorphisms of finite projective left modules. For any $N\ge1$ the image of $\mathcal R(n)$ in $H^0(\mathcal U_N(n))$ has codimension in length at most
\begin{equation}\label{aph:total}
             \sum_{l\ge N}\ \sum_{|\alpha|=l}
                       \ell_\Lambda H^1(\mathcal U_1(n-\omega(\alpha))),
                   \qquad \omega(\alpha)=\sum_{j=1}^c b_j\alpha_j .
\end{equation}
For $n\ge0$, $c>0$ this is $O((1+n)^{c-1})$ uniformly in $N,\Lambda,\tau$. For $c=0$ the sum is empty.
\end{lemma}

\begin{proof}
By Lemmas~\ref{aph:graded} and~\ref{aph:van} and the long exact sequences for the successive factors, the cohomology of each $\mathcal G_l(n)$ is finite projective (images, kernels and extensions of finite projectives are finite projective, extensions being split), and, comparing with \eqref{aph:total},
\[
   \ell_\Lambda H^1(\mathcal G_l(n))\le\sum_{|\alpha|=l}\ell_\Lambda H^1(\mathcal U_1(n-\omega(\alpha))) .
\]

For $l\ge1$ use the sequences
\begin{equation}\label{aph:thick}
          0\to\mathcal G_l(n)\to\mathcal U_{l+1}(n)
                             \to\mathcal U_l(n)\to0,
\end{equation}
on the common support, giving finiteness at all levels. For fixed $n$, $\max_{|\alpha|=l}(n-\omega(\alpha))\le n-l\min_jb_j\to-\infty$ as $l\to\infty$, so $H^0$ and $H^1$ of $\mathcal G_l(n)$ vanish for $l\gg0$ by Lemma~\ref{aph:van}; for $c=0$, $\mathcal G_l(n)=0$ for $l\ge1$. Hence $H^0(\mathcal U_{l+1}(n))\to H^0(\mathcal U_l(n))$ is eventually an isomorphism, and the inverse limit is a finite projective module.

By exactness, $\operatorname{coker}\big(H^0(\mathcal U_{l+1}(n))\to H^0(\mathcal U_l(n))\big)$ has length $\le\ell_\Lambda H^1(\mathcal G_l(n))$. For composable maps $f,g$ one has $\ell_\Lambda\operatorname{coker}(gf)\le\ell_\Lambda\operatorname{coker}f+\ell_\Lambda\operatorname{coker}g$, since $\operatorname{im}g/\operatorname{im}(gf)$ is a quotient of $\operatorname{coker}f$. Summing to any level of stabilization proves \eqref{aph:total}.

By the two vanishings in Lemma~\ref{aph:van} only finitely many values of $n-\omega(\alpha)$ contribute. For each such value and $c>0$, each of $\alpha_1,\ldots,\alpha_{c-1}$ has $O(1+n)$ choices and then $\alpha_c$ has at most one. This gives the asserted estimate with its uniformity.
\end{proof}

\begin{lemma}\label{aph:jetlift}
There is a constant $C_1$ independent of $\Lambda,\tau$ such that for all $N\ge1$ and $n\ge C_1N$, the global sections of $\mathcal U_N(n)$ realize every ambient $N$-jet at $(x_*,1)$ in degree $nP$ with coefficients in $\Lambda$.
\end{lemma}

\begin{proof}
First work on $Y$. Take a homogeneous form $s$ in the embedding by $uP$ with $s(x_*)\ne0$, vanishing on the complement of a trivialization of the sheets, so $x_*\in Y_s$. On the sheet through $(x_*,1)$, extend the local section with constant value $1\in B_0$ after multiplying by a high power of $s$.

Indeed on a finite affine cover trivializing the line of $s$, the section is given locally in a localization, so denominators can be cleared. On each intersection the differences vanish on inverting $s$ and are killed by another common power, using a finite affine refinement. This needs only quasi-coherence of the twisted sheaf. For each residue class modulo $u$ multiply this section by a scalar global section of a sufficiently high degree in that class nonzero at $x_*$.

Such sections exist by the generation argument in Lemma~\ref{aph:cech} on the projective embedding applied to each residue line. This gives a fixed finite list of global sections on $Y$ whose germs in the chosen trivialization at $x_*$ are scalar units. Extension of coefficients from $B_0$ gives the same list over $\Lambda$.

Let $s_0$ be an embedding coordinate not vanishing at $x_*$. The ratios of the other coordinates to $s_0$, after subtracting their values there, generate the maximal ideal of $Y$ at $x_*$, including its nilpotents, since this is a closed embedding. Their monomials of degree $<N$ span the scalar $N$-jets on $Y$. Homogenize them with $s_0$, multiply by the section in the given residue class, and pad by powers of $s_0$.

Thus in each degree $nP$ with $n\ge C_0N$ these sections generate every $N$-jet on $Y$ using left coefficients in $\Lambda$, for a fixed $C_0$. Indeed if the list has degrees $n_sP$, it suffices to have $n\ge\max_s n_s+u(N-1)$. The scalar unit germ of the chosen section is invertible on jets.

For $0\le l<N$ take $C_1$ large enough that for $n\ge C_1N$ all twists $n-\omega(\alpha)$ with $|\alpha|=l$ are at least $C_0N$ and above the threshold for positive vanishing. This is possible by $\omega(\alpha)\le N\max_j b_j$ with maximum zero for the empty list. Then $H^1(\mathcal G_l(n))=0$ and every $N$-jet of this layer on $Y$ is attained, by induction on the filtration of Lemma~\ref{aph:graded}: realize the jet in the last quotient, lift the resulting global section using $H^1=0$ for the preceding subbundle, and correct in that subbundle. The filtration splits locally before coefficient extension, so these sequences remain exact on taking jets.

Now work in $\mathcal O_{X,x_*}$ with maximal ideal $\mathfrak m$. Correct a prescribed ambient jet in successive quotients modulo $\mathcal J^{l+1}+\mathfrak m^N$ for $0\le l<N$. At step $l$ the residual error has coefficients in
\[
      (\mathcal J^l+\mathfrak m^N)/(\mathcal J^{l+1}+\mathfrak m^N),
\]
in local trivializations and tensored with $\Lambda$. This is a \emph{quotient} of the $N$-jet of the layer, since
\[
    \mathfrak m^N\mathcal J^l\subseteq\mathfrak m^N.
\]
Thus it is attained by a global section of that layer. Regard it as a section on $Y_{l+1}$ by \eqref{aph:thick}, or directly on $Y_1$ for $l=0$. It lifts to $Y_N$ since $H^1$ of each subsequent layer up to $l=N-1$ vanishes; adding the lift corrects the error without changing earlier steps. At the end use $\mathcal J^N\subseteq\mathfrak m^N$.
\end{proof}

\subsection{Extracting the constant coefficient}\label{aph:extract}

\sectionopening{In this subsection, we complete the proof of Theorem~\ref{aph:surf} by extracting the constant coefficient in the Frobenius expansion at $x_*$.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{aph:surf}]
Apply Lemma~\ref{aph:basis} with $H=uP$, so $h=rH=r_0P$ where $r_0=ru$. Choose once and for all a positive multiple $a_0$ of $r_0$ with $a_0\ge d C_1$. For $q=p^e$ tending to infinity put
\[
          n=a_0 q,\qquad N=d(q-1)+1,\qquad
          m_0=a_0+2r_0,\qquad a=t^{m_0/r_0}.
\]
Then $n=a_0q\ge dC_1q\ge C_1N$. At $x_*$ use the trivialization $t^{n/r_0}$ and the parameters $z_1,\ldots,z_d$ of Lemma~\ref{aph:basis}. The \emph{box} is $\mathcal O_{X,x_*}/(z_i^q)_i$, with basis $\{z^\alpha:0\le\alpha_i<q\}$ as in Lemma~\ref{aph:local}; it is a quotient of the ambient $N$-jet since $\mathfrak m^N\subseteq(z_i^q)_i$, and with coefficients it is a free left $\Lambda$-module of length $q^d$.

By Lemma~\ref{aph:jetlift} the image of $H^0(\mathcal U_N(n))$ fills this box. By Lemma~\ref{aph:stabilize} the image of the formal sections in $\mathcal R(n)$ has codimension $o(q^d)$. Indeed for a submodule $Q'\subseteq Q$ and a map $\phi$ on $Q$, $\ell_\Lambda\phi(Q)-\ell_\Lambda\phi(Q')\le\ell_\Lambda(Q/Q')$, by the surjection $Q/Q'\twoheadrightarrow\phi(Q)/\phi(Q')$. Here every module and image is finite projective. For $c>0$ the bound in \eqref{aph:total} is $O(q^{c-1})$ with $d=c+2$, and for $c=0$ there is no loss.

Let $J\subseteq\Lambda$ be the left ideal of values at $(x_*,1)$ of the equivariant sections in the \emph{fixed} degree $m_0P$, in the trivialization $a$. It is finitely generated by Lemma~\ref{aph:stabilize}, hence $J=\Lambda f$ for an idempotent $f$ by Section~\ref{apg:scalar}. For each $\alpha$ in the box apply $\theta_\alpha^\Lambda$ of \eqref{aph:theta} to an equivariant formal section of degree $nP$ along $Z_2$.

This map is defined on that support by the same local argument. The resulting section is equivariant of degree $m_0P$, since $\sigma^{-e}$ fixes every $\tau_\gamma$. At our lift its value in the trivialization $a$ is $\sigma^{-e}$ of the original coefficient of $z^\alpha$, as the coordinate projection in the $t$-trivializations is the digit projection of Lemma~\ref{aph:basis}.

It sends $\lambda z^{q\nu+\beta}\mapsto\delta_{\alpha\beta}\lambda^{1/q}z^\nu$ ($\lambda\in k$), so only $\nu=0,\ \beta=\alpha$ contributes to the value. The same formula on the coefficient algebra follows from the balanced rule for \eqref{aph:theta}.

Consequently the image in the box lies in $(\sigma^eJ)^{q^d}$, of length $q^dr_k(f)$, since $\ell(\Lambda f)=r_k(f)$ and scalar Frobenius preserves $r_k$. Therefore
\[
                     q^d(1-r_k(f))\le o(q^d).
\]
As $f$ does not depend on $e$, dividing by $q^d$ and letting $q\to\infty$ gives $r_k(f)=1$, so $1-f=0$ by faithfulness and $1\in J$ is an actual value in degree $m_0P$. Finite generation is essential here. For example the finite-support ideal of $\prod_{i\ge1}\F_p$ has supremal rank one with the weights $2^{-i}$ on the nonzero entries but omits the identity.

For every sufficiently large $m$ multiply the equivariant section and $a$ by a common scalar form of degree $(m-m_0)P$ nonzero at $x_*$. Such forms exist by applying the generation argument of Lemma~\ref{aph:cech} to each of the finitely many residues modulo $u$. This preserves normalization. The uniformity in the statement follows from the choices over the group algebra in Lemmas~\ref{aph:van} and~\ref{aph:jetlift}, and the scalar choice in Lemma~\ref{aph:basis}.
\end{proof}

\begin{corollary}\label{aph:geo}
Suppose the action satisfies the hypotheses of Theorem~\ref{apf:ex}. Suppose the integral projective $X$ is smooth along the connected support $Z$ and the sheets there are as in Section~\ref{aph:formal}. Assume there is an ample flag as in Section~\ref{aph:criterion} cutting out $Z_2\subseteq Z$ with $x_*\in Z_2$. If lifted scalar restriction from $Z$ to $Z_2$ is surjective in arbitrarily high positive multiples of $P$, then all the conclusions of Theorem~\ref{aph:labels} hold on $Z$.

It suffices also to use its finite jet version in Corollary~\ref{aph:transfer} in a single degree past the threshold of Theorem~\ref{aph:surf}.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{apg:state} to the tower and use Proposition~\ref{apg:real}. Regularity, faithfulness and scalar Frobenius invariance for $\Lambda$ follow from Section~\ref{apg:scalar}. Apply Theorem~\ref{aph:surf} and the extension argument immediately following its statement. This gives the only further hypothesis \eqref{aph:primitive} of Theorem~\ref{aph:labels}.
\end{proof}

For galleries the intended $Z_2$ is the support of paths with at most two moves. Corollary~\ref{aph:geo} separates the need for actual equations with the prescribed radical agreement from the need for extension on the lifted sheets. It does not infer either condition from dimension alone.

\subsection{Combining the actions in the prescribed order}\label{aph:colour}

\sectionopening{In this subsection, we combine the two actions of Section~\ref{aph:operator} to obtain an invariant family of degree $6B$.}

The following consequence of Theorem~\ref{aph:labels} is used to pass from lifted sections to operators on the base. Keep the embedding $\iota:k\hookrightarrow K$. The category to which the theorem is first applied can itself be the target of an exact $K$-linear functor $D$ of scale $w>0$, over the stipulated $F_*$. One can take $D$ to be the identity. Assume the categories have sets of objects, or use small equivalent categories as before.

\begin{proposition}\label{aph:couple}
Under the hypotheses of Theorem~\ref{aph:labels} there is an exact $K$-linear functor $T$ of scale $w$ from the source of $D$ to a split system over $F_*$. In the algebra $C=\End(T)$ of natural endomorphisms, with $k$ acting by $\iota$, there are unital $k$-algebra maps
\[
                         j:V\to C,\qquad j':V'\to C
\]
with $j'(d'_A)=j(\bar\epsilon_A)$ of rank $w\ell(W)\mu(A)$ on $T(W)$. For any $v\in V$ and $\gamma\in\Gamma$ such that $v\bar\epsilon_A=\bar\epsilon_{\gamma A}v$ for every $A$ one has
\begin{equation}\label{aph:movetwo}
              j(v)j'(z)=j'(m_\gamma z)j(v)\qquad(z\in V').
\end{equation}
Put $a_1=j[\Psi]$, $a_2=j[\Phi]$, and define the linear family
\[
                   H(v)=a_1\, j'[\Sigma(v)]\,a_2 .
\]
It has degree $6B$, is invariant under all shifts, and satisfies
\begin{align}
      a_1a_2=a_2a_1&=b^2\,1,\qquad P_A=a_1j(\bar\epsilon_A)a_2,
                                            \label{aph:both}\\
      H[E_A]&=b^6 P_A,\qquad [H(v),P_A]=0. \label{aph:central}
\end{align}
Here each $P_A$ has degree $2B$ and $S_\gamma P_{\gamma A}=P_A$.
\end{proposition}

\begin{proof}
Apply the theorem first to the target of $D$, writing $J$ for the resulting functor and $a_{DW}$ for the natural action of $V$ on $JDW$. On this object put
\[
                          p_A=a_{DW}(\bar\epsilon_A).
\]
These operators form a colouring of $JDW$ with constant $C_{JDW}=\ell(DW)=w\ell(W)$ in \eqref{apg:ac}, by \eqref{apg:boolean} and the rank formula. Apply the theorem a second time to the split target of $J$, itself over $F_*$, with the same $k$-embedding. This gives $J'$ on that target and, for this particular colouring, an action $a'_{JDW,p}$ of $V'$ on $J'JDW$. Set
\[
         T=J'JD,\quad j(v)_W=J'(a_{DW}(v)),\quad
                        j'(z)_W=a'_{JDW,p}(z).
\]
Naturality of $a$ gives naturality of the first action and shows that every $JD(f)$ intertwines the indicated colourings with move $1$; the move law then gives naturality of the second action. The scalar convention in $C$ makes both algebra maps $k$-linear. The functors $J,J'$ have scale one, so the rank of $p_A$ is preserved by $J'$ and $j'(d'_A)_W=J'(p_A)$.

Finally $a_{DW}(v)$ has move $\gamma$ under the stated hypothesis. Applying the move law to this arrow gives \eqref{aph:movetwo}, without any invertibility requirement.

In particular $[j(\bar\epsilon_A),j'(z)]=0$, by move $1$ for $\bar\epsilon_A$ (all the projections commute). For $\bar\tau_\gamma$ take move $\gamma$. Writing $t=j(\bar\tau_\gamma)$, the three factors of $S_\gamma H(v)$ are consequently
\[
             a_1t^{-1},\qquad t\,j'[\Sigma(v)]\,t^{-1},\qquad ta_2
\]
by \eqref{aph:prod} and \eqref{aph:symb}. This proves invariance. The product and shift assertions in \eqref{aph:both} and for $P_A$ follow from \eqref{aph:prod} and \eqref{aph:coords}. Substitution gives $H[E_A]=a_1j'[\Sigma[E_A]]a_2=b^6P_A$, and multiplication in the two orders gives
\[
           [H(v),P_A]=b^2a_1[j'[\Sigma(v)],j(\bar\epsilon_A)]a_2=0 .
\]
The proof does not use that $j(V)$ and $j'(V')$ commute.
\end{proof}

\begin{corollary}\label{aph:alglift}
Suppose a nonzero scalar algebraic section $s$ of degree $h$ satisfies: for every ordinary scalar formal section $f$ along $Z$ of degree $6B$, $sf$ is the restriction of a global section on $X$. Then one can choose a linear map
\[
             \mathcal A:V\longrightarrow
                         H^0(X,L_{h+6B})\otimes_k C
\]
whose restriction to all the sheets equals $sH$. Thus, if a subscript $\mathrm f$ denotes formal restriction,
\[
           \mathcal A_{\mathrm f}[E_A]=s b^6 P_A,\qquad
                    [\mathcal A_{\mathrm f}(v),P_A]=0 .
\]
The multiplier $s b^6$ is generically nonzero.
\end{corollary}

\begin{proof}
By shift invariance all sheet values of $H(v)$ at each index agree, so forgetting $\delta$ in \eqref{aph:slots} makes $H(v)$ an ordinary formal section. Use \eqref{aph:rep} for the trivial sheet group in degree $h+6B$, with representing space $D_0$. The image of $H^0(X,L_{h+6B})$ in $D_0^\vee$ is a finite-dimensional subspace $E$ by Lemma~\ref{aph:cech}.

Choose a basis $f_1,\ldots,f_t$ of $E$ and elements $x_i\in D_0$ with $f_j(x_i)=\delta_{ij}$, possible by linear independence. Let $u_v:D_0\to C$ correspond to $sH(v)$. For every linear functional $\lambda$ on $C$, $\lambda u_v\in E$ by the scalar hypothesis, whence
\[
                          u_v(x)=\sum_i f_i(x)u_v(x_i)
\]
by separation. Replacing each $f_i$ by a fixed algebraic lift in this expression gives the desired linear map. The two equations follow from \eqref{aph:central}, and the last assertion uses integrality of $X$ and $b(x_*)\ne0$.
\end{proof}

\section{Extending sections across affine strata}\label{api:extension}

\sectionopening{In this section, we extend formal sections from galleries with at most two moves and construct the ample flag required in Section~\ref{aph:criterion}.}

This appendix treats restriction from a closed support to a smaller one, first without sheets. We retain the two-move support because the strata to be added then have smooth affine parametrizations of dimension $\ge2$. The finite parametrization matters in positive characteristic, since its image can be singular.

We give a direct proof using cohomology of powers of boundary ideals. The use of the two-move support and the filtration of galleries is due to \textit{constantterm} \cite{GLN}.

\subsection{Restriction over one stratum}\label{api:ordinary}

\sectionopening{In this subsection, we state the restriction theorem for a single stratum that we shall apply to galleries in Section~\ref{api:balls}.}

Keep $k=\overline{\F}_p$ and let $X$ be an integral projective variety over $k$. For any closed support $S\subseteq X$, a vector bundle $L$ and a $k$-space $V_0$ put
\[
          \mathcal H_S(L,V_0)=
          \varprojlim_m\big(H^0(X,L/\mathcal I_S^m L)\otimes_k V_0\big).
\]
Here $\mathcal I_S$ is the ideal of $S_{\rm red}$. This gives ordinary formal sections with the coefficient convention of \eqref{aph:slots}: global sections are the kernel of a finite affine \v Cech complex, and $-\otimes_kV_0$ preserves finite products and kernels. Hence a compatible sheet over a closed piece allows restriction there with values in this space. We never commute $-\otimes_kV_0$ with $\varprojlim$.

\begin{theorem}\label{api:remove}
Let $T\subset S$ be closed subsets of $X$ and $U=S\setminus T$ with its reduced structure. Suppose $X$ is smooth along $U$ and there is a finite morphism
\[
                                \nu:V\longrightarrow U
\]
bijective on closed points, with $V$ a finite disjoint union of smooth integral affine varieties of dimension $\ge2$. Then the restriction map
\begin{equation}\label{api:rest}
              \mathcal H_S(L,V_0)\longrightarrow\mathcal H_T(L,V_0)
\end{equation}
is an isomorphism for every $L,V_0$ as above.
\end{theorem}

Smoothness at closed points is meant as in Lemma~\ref{aph:local}, with the dimension of the variety in question. If $U=\varnothing$, then $S=T$.

We use finite affine \v Cech complexes on separated noetherian schemes; intersections are affine since the diagonal is closed. On an affine base the augmented complex of a finite affine cover and a quasi-coherent sheaf is exact. Indeed, localize at a prime $\mathfrak q$ of the base; sections on affine intersections commute with localization. A member containing $\mathfrak q$ contains its generalizations, hence pulls back to the whole local spectrum, and inserting it contracts the augmented complex. For two covers the double complex on all mutual intersections identifies their cohomology via the augmentations.

The total complex of a bounded double complex with exact columns is exact (successively subtract coboundaries to remove the leftmost surviving column of a cocycle); apply this to the augmented double complex in either direction. Naturality follows from common refinements or the analogous triple complex. Short exact sequences give long exact sequences by termwise exactness on affines.

For $Y$ projective over a noetherian $\Spc A$ and $\mathcal F$ coherent, $H^i(Y,\mathcal F)$ is finite over $A$ and commutes with localization in $A$: localization by the same affine complexes; finiteness by Lemma~\ref{aph:cech} on $\mathbf P^N_A\supseteq Y$, where each contributing monomial class of a line twist gives one free $A$-summand, and the finite presentations and descending induction work since $A$ is noetherian.

In particular projective direct images of coherent sheaves between noetherian schemes are coherent (degree zero on affine opens of the target).

\subsection{Cohomology of powers of the boundary ideal}\label{api:boundary}

\sectionopening{In this subsection, we establish the comparison of inverse limits of cohomology groups needed in the proof of Theorem~\ref{api:remove}.}

For a projective scheme $Y$ over $k$, a closed subset $D$ with defining ideal $J$ and a coherent sheaf $\mathcal E$ put
\begin{equation}\label{api:K}
           K_i(Y,D;\mathcal E)=\varprojlim_n H^i(Y,J^n\mathcal E).
\end{equation}
Transitions are inclusions, and $J^n\mathcal E\subseteq\mathcal E$ is the image. If $\sqrt{J'}=\sqrt J$, then $J'$ gives naturally isomorphic groups: the powers are cofinal, and cofinal filtrations give mutually inverse maps of limits, defined termwise via contained terms of the other filtration and independent of choices.

For $\mathcal E'\subseteq\mathcal E$ there is $c$ with
\begin{equation}\label{api:AR}
          J^n\mathcal E'\ \subseteq\
           J^n\mathcal E\cap\mathcal E'\ \subseteq\ J^{n-c}\mathcal E'\qquad(n\ge c).
\end{equation}
On each affine this is the argument of \eqref{aph:sep}: $\bigoplus_n(J^n\mathcal E\cap\mathcal E')$ is a graded submodule of $\bigoplus_nJ^n\mathcal E$, which is generated in degree $0$ over the noetherian algebra $\bigoplus_nJ^n$, hence is finite. If $c$ bounds its generator degrees on a finite affine cover, the second inclusion follows by multiplying generators by $J^{n-c}$; the first is clear.

\begin{lemma}\label{api:change}
A morphism of coherent sheaves on $Y$ that is an isomorphism on $Y\setminus D$ induces isomorphisms on \eqref{api:K}. If coherent $\mathcal B,\mathcal C$ satisfy $\mathcal B|_{Y\setminus D}\simeq\mathcal C|_{Y\setminus D}$, then $K_i(Y,D;\mathcal B)\simeq K_i(Y,D;\mathcal C)$. If a global morphism $f:\mathcal B\to\mathcal C$ factors on $Y\setminus D$ through $\mathcal E|_{Y\setminus D}$ and $K_i(Y,D;\mathcal E)=0$, then $K_i(f)=0$.
\end{lemma}

\begin{proof}
A coherent sheaf supported on $D$ is killed by a power of $J$ (finite generation and the radical containment on finitely many affines). Factor the morphism as $\mathcal E_1\twoheadrightarrow\mathcal E_2\hookrightarrow\mathcal E_3$. For $\mathcal N=\ker(\mathcal E_1\to\mathcal E_2)$ we get $J^n\mathcal E_1\cap\mathcal N\subseteq J^{n-c}\mathcal N=0$ for $n\gg0$ by \eqref{api:AR}, so $J^n\mathcal E_1\to J^n\mathcal E_2$ is eventually an isomorphism. If $J^{c'}\operatorname{coker}(\mathcal E_2\to\mathcal E_3)=0$, then $J^{n+c'}\mathcal E_3\subseteq J^n\mathcal E_2\subseteq J^n\mathcal E_3$, so the filtrations are cofinal.

For coherent $\mathcal B,\mathcal C$ and $\phi:\mathcal B|_{Y\setminus D}\to\mathcal C|_{Y\setminus D}$ put
\[
                 G=\{(v,w):\ w=\phi(v)\text{ on }Y\setminus D\}\subseteq\mathcal B\oplus\mathcal C .
\]
It is coherent: on an affine, choose finitely many principal opens covering the complement of $D$; then $G$ is the kernel of finitely many difference maps to localized modules, a submodule of a finite module over a noetherian ring, compatible with localization. The projection $G\to\mathcal B$ is an isomorphism off $D$; if $\phi$ is an isomorphism, so is $G\to\mathcal C$, proving the second assertion.

For a global map $f:\mathcal B\to\mathcal C$ factoring on the open through $\mathcal E$, take these graph sheaves $G\subseteq\mathcal B\oplus\mathcal E$ and $G'\subseteq\mathcal E\oplus\mathcal C$ for the two open maps. Then
\[
                  G\to G',\qquad (v,w)\mapsto (w,f(v))
\]
is a global map. Both first projections induce isomorphisms on $K_i$, so $K_i(G')\simeq K_i(\mathcal E)=0$. From $f\circ{\rm pr}_1={\rm pr}_2\circ(G\to G')$ on $G$ we get $K_i(f)\circ K_i({\rm pr}_1)=0$, and $K_i({\rm pr}_1)$ is an isomorphism, so $K_i(f)=0$.
\end{proof}

\begin{lemma}\label{api:project}
Suppose $g:Y\to Y'$ is a projective morphism of projective schemes, finite over the complement of $D'\subseteq Y'$, and $D=g^{-1}D'$ as closed sets. Then for $i=0,1$ one has natural isomorphisms
\begin{equation}\label{api:compact}
            K_i(Y',D';g_*\mathcal E)\ \simeq\
                             K_i(Y,D;\mathcal E).
\end{equation}
\end{lemma}

\begin{proof}
Use $J$ both for the ideal of $D'$ and its extended ideal on $Y$. Fix an affine $U=\Spc A$ of $Y'$ with $\mathfrak a=J(U)$. For $i=0,1$,
\begin{equation}\label{api:rees}
           \bigoplus_{n\ge0}H^i(g^{-1}U,J^n\mathcal E)t^n
                             \quad\text{is finite over }A[\mathfrak a t].
\end{equation}
Indeed on the base change of $g^{-1}U$ by $\Spc A[\mathfrak a t]\to\Spc A$ form the sheaf whose module on the base change of each affine $\Spc B\subseteq g^{-1}U$ is
\[
             \bigoplus_{n\ge0}\mathfrak a^n M t^n,\qquad
                              M=\mathcal E(\Spc B).
\]
This is a module over $B\otimes_A A[\mathfrak a t]$ via the images of $\mathfrak a$ in $B$ (this ring need not inject into $B[t]$), generated in degree $0$ by finitely many elements. These modules glue, the construction commuting with localization in $B$. The base change is projective over the noetherian ring $A[\mathfrak a t]$, so its cohomology is finite; its affine \v Cech complex is the direct sum over $n$ of those for $J^n\mathcal E$, proving \eqref{api:rees}.

For $i=0$ choose $c$ bounding the generator degrees in \eqref{api:rees} on a finite affine cover of $Y'$. Then
\begin{equation}\label{api:cofinal}
               J^n g_*\mathcal E\subseteq g_*(J^n\mathcal E)
                           \subseteq J^{n-c}g_*\mathcal E\qquad(n\ge c).
\end{equation}
The second inclusion follows by expanding in homogeneous generators of degree $\le c$. Cofinality of the filtrations proves the case $i=0$.

For $i=1$ the transition by inclusion
\[
       H^1(g^{-1}U,J^m\mathcal E)\longrightarrow H^1(g^{-1}U,J^n\mathcal E)
\]
is zero for fixed $n$ and $m\gg n$. Indeed the finite $A$-module on the right vanishes after inverting any generator of $\mathfrak a$, since over that principal open $g$ is finite and so has affine preimage; hence $\mathfrak a^{b_n}H^1(g^{-1}U,J^n\mathcal E)=0$ for some $b_n$. Let $c$ bound generator degrees in \eqref{api:rees} with $i=1$, and put $n'=\max(n,c)$.

For $m\ge n'$ the degree $m$ part lies in $\mathfrak a^{m-n'}H^1(g^{-1}U,J^{n'}\mathcal E)$, so its image in degree $n$ lies in $\mathfrak a^{m-n'}H^1(g^{-1}U,J^n\mathcal E)$. Thus $m\ge n'+b_n$ suffices.

For any coherent $\mathcal B$ on $Y$ the natural map
\[
         H^1(Y',g_*\mathcal B)\longrightarrow H^1(Y,\mathcal B)
\]
is injective with image $\{\xi:\ \xi|_{g^{-1}U_\alpha}=0\ \forall\alpha\}$, where $(U_\alpha)$ is our affine cover of $Y'$. Refine each $g^{-1}U_\alpha$ by affine charts. If a cocycle from $Y'$ is a coboundary on $Y$, the primitives agree on charts over the same $U_\alpha$ (the cocycle vanishes there), hence glue to primitives on $Y'$.

Conversely, if a cocycle splits on each $g^{-1}U_\alpha$, subtract these local coboundaries; it then vanishes between charts over the same $U_\alpha$, and by the cocycle identity its values between charts over $U_\alpha$ and $U_\beta$ glue to a section over $g^{-1}(U_\alpha\cap U_\beta)$. These sections form a cocycle on $Y'$ representing the class.

Apply this to $\mathcal B=J^n\mathcal E$. By the transition calculation every compatible family in $\varprojlim_nH^1(Y,J^n\mathcal E)$ restricts to zero on each $g^{-1}U_\alpha$, so it has unique, hence compatible, preimages in $H^1(Y',g_*J^n\mathcal E)$. Now \eqref{api:cofinal} gives \eqref{api:compact} for $i=1$.
\end{proof}

\subsection{Reduction to the hyperplane at infinity}\label{api:inf}

\sectionopening{In this subsection, we reduce the vanishing in degrees $0$ and $1$ needed for Theorem~\ref{api:remove} to a calculation at the hyperplane at infinity.}

\begin{lemma}\label{api:aff}
Put $P=X\setminus T$. Suppose $h:W\to P$ is finite and $W$ also admits a finite locally free map to a smooth integral affine $k$-variety $V$ of dimension $r\ge2$. If $\mathcal E$ is a vector bundle on $W$, there exists a coherent extension of $h_*\mathcal E$ to $X$, and for any such extension $\mathcal B$ one has
\[
                       K_i(X,T;\mathcal B)=0\qquad (i=0,1).
\]
The same holds for finite disjoint unions of such sources, allowing the dimensions to vary.
\end{lemma}

\begin{proof}
First, $V$ has a finite locally free map to $\mathbf A^r$. For finiteness: if generators $y_1,\ldots,y_n$ of the coordinate ring of $V$ satisfy a relation $f\ne0$, an invertible linear change over the infinite field $k$ makes the top homogeneous part of $f$ nonzero at $(0,\ldots,0,1)$; dividing by this constant makes $f$ monic in $y_n$, so the ring is finite over $k[y_1,\ldots,y_{n-1}]$. Repeat until the generators are algebraically independent; their number is the transcendence degree $r$.

At each closed point of $V$ the pullbacks of the $r$ centred parameters of $\mathbf A^r$ at the image generate an $\mathfrak m$-primary ideal by finiteness. By the Koszul argument of Lemma~\ref{aph:graded} with Lemma~\ref{aph:local} on $V$ (whose proof uses only a finite type domain and the parameter count), they form a regular sequence in the local ring of $V$. As in Lemma~\ref{aph:graded}, they then act regularly on the finite module over the local ring of $\mathbf A^r$, checking at all maximal ideals above it.

A finite module $N$ over the local ring $\mathcal O$ of $\mathbf A^r$ at a closed point, on which the centred parameters are regular, is free. Induct on $r$ ($r=0$: a field). For the first parameter $z$, lift a basis of $N/zN$ by the local generator lemma to a surjection $\mathcal O^n\to N$ with kernel $N'$. Then $N'\subseteq z\mathcal O^n$, and $zx\in N'\Rightarrow x\in N'$ as $z$ is injective on $N$; so $N'=zN'$, and $N'=0$ by the local generator lemma. Freeness spreads to neighbourhoods by finite presentation. Thus $W$ is finite locally free over $\mathbf A^r$, and the direct image of $\mathcal E$ to $\mathbf A^r$ is a summand of a finite free module. Indeed $\mathcal E$ is a summand of a finite free module on the affine $W$ by the splitting argument of Lemma~\ref{aph:van}, and restriction of scalars preserves this projectivity for a finite locally free algebra.

Embed $W$ as a closed subscheme of $\mathbf A^N$ and take the scheme-theoretic closure $\overline W$ of the combined graph in
\[
                          X\times\mathbf P^r\times\mathbf P^N .
\]
Then $\overline W\times_XP=W=\overline W\times_{\mathbf P^r}\mathbf A^r$. Indeed over either open the map from $W$ to the product is finite: it is the closed graph into the product of its source with the other two factors followed by a base change of the given finite map. Hence its image is closed, finite maps being closed (on affines the image of a closed subscheme is the support of a finite module, by the local generator lemma).

Into the chart $\mathbf A^N$ the graph map is a closed immersion by the chosen embedding and separatedness; so over either open it is a closed immersion scheme-theoretically, for the original (possibly non-reduced) structure on $W$. In particular the inverse images of $T$ and of the hyperplane at infinity in $\overline W$ coincide as closed sets.

The sheaf $\mathcal E$ extends coherently to $\overline W$: lift the matrix of a finite presentation on $W$ to polynomials on $\mathbf A^N$, homogenize each column to one degree, and take the cokernel of the resulting map of sums of line bundles on $\overline W$. Its direct image to $X$ extends $h_*\mathcal E$.

Apply Lemma~\ref{api:project} to the two projections (projective by the product embedding). With Lemma~\ref{api:change} on either side, $K_i(X,T;\mathcal B)$ identifies with $K_i$ on $\mathbf P^r$ with boundary at infinity of any coherent extension of the projective summand on $\mathbf A^r$.

Extending a complement in the same way, the direct sum is trivial on $\mathbf A^r$, so its groups are sums of
\[
                   \varprojlim_n H^i(\mathbf P^r,\mathcal O(-n))=0
                                  \qquad(i=0,1)
\]
by Lemma~\ref{aph:cech} and $r\ge2$. Passing to the summand proves the lemma; for several disjoint sources use finite direct sums and Lemma~\ref{api:change}.
\end{proof}

\subsection{Killing the obstruction by one Frobenius transition}\label{api:frob}

\sectionopening{In this subsection, we complete the proof of Theorem~\ref{api:remove} by showing that one fixed power of Frobenius kills the obstruction to extension.}

Return to the notation of Theorem~\ref{api:remove}. On $P=X\setminus T$ let $I$ be the ideal of the reduced $U$. Regard $A=\mathcal O_U$ and $B=\nu_*\mathcal O_V$ also as algebras on $P$ by closed pushforward.

\begin{lemma}\label{api:power}
There are an injection $A\hookrightarrow B$ and a fixed $e\ge1$ with $b^{p^e}\in A$ for every local section $b$ of $B$.
\end{lemma}

\begin{proof}
Work on an affine of $U$, using the same letters for rings of sections. The map $A\to B$ is injective since $U$ is reduced and $\nu$ is surjective on closed points. For $b\in B$, $b\otimes1-1\otimes b$ is nilpotent in $B\otimes_AB$ by the Nullstellensatz: it vanishes at each closed point, that is, at each pair of $k$-points of $V$ over one $k$-point of $U$, and these are equal. A common $p$-power $q_0$ for finitely many algebra generators gives
\[
                  b^{q_0}\otimes1=1\otimes b^{q_0}\qquad(b\in B).
\]
For a minimal prime $\mathfrak p$ of $A$, $A_{\mathfrak p}$ is a field (reduced with unique prime $0$). As $B_{\mathfrak p}\ne0$, applying to the second factor of the display an $A_{\mathfrak p}$-linear functional with $1\mapsto1$ gives $b^{q_0}\in A_{\mathfrak p}$.

Put $A'=A[B^{q_0}]$. Then $A'/A$ is a finite $A$-module vanishing at every minimal prime, so by finite generation
\[
            J=\operatorname{Ann}_A(A'/A)=\{x\in A:\ xA'\subseteq A\}
\]
lies in no minimal prime; it is also an ideal of $A'$. If $A'=A$ we are done. Otherwise $A/J\subseteq A'/J$ is a finite injection with $\dim A/J<\dim A$, again bijective on closed points.

Indeed in a finite injective extension every prime has a prime above it: after localizing, the fibre algebra is nonzero by the local generator lemma, and a maximal ideal of it gives the prime, closed over a closed point since the residue extension is finite. So closed points lift through $A\subseteq A'\subseteq B$, and imposing $J$ restricts the bijection.

Induct on dimension, applying the assertion (for finite injections of reduced finite type $k$-algebras bijective on closed points) to the reductions of $A/J\subseteq A'/J$; this stays injective, since an element of $A/J$ nilpotent in $A'/J$ is nilpotent in $A/J$. In dimension zero $A'=A$, as $A'/A$ vanishes at every prime. By induction there is a $p$-power $q_1$ with $x^{q_1}\in A+\mathfrak n$ for all $x\in A'$, where $\mathfrak n\subseteq A'$ is the preimage of the nilradical of $A'/J$.

By finite generation of the nilradical, $\mathfrak n^{q_2}\subseteq J\subset A$ for a $p$-power $q_2$, so $x^{q_1q_2}\in A$. With $q_0$ this gives the assertion on the affine; it persists under localization in $A$, local answers agree by injectivity, and we take the maximal exponent on a finite affine cover.
\end{proof}

Let $F$ denote absolute Frobenius on $P$ and put
\[
      A_m=F^{m*}A=\mathcal O_P/I^{[p^m]},\qquad B_m=F^{m*}B,
              \qquad \mathcal B_m=L/\mathcal I_S^{[p^m]}L
\]
for $m\ge0$, the last on $X$. Here $I^{[q]}=(f^q:f\in I)$; these are cofinal with ordinary powers by \eqref{aph:cont} with $j=1$.

\begin{lemma}\label{api:kill}
For $e$ of Lemma~\ref{api:power} the transition maps
\[
       K_i(X,T;\mathcal B_{m+e})\longrightarrow K_i(X,T;\mathcal B_m)
\]
are zero for $i=0,1$ and every $m\ge0$.
\end{lemma}

\begin{proof}
On $P$ the transition $A_{m+e}\to A_m$ factors through $B_{m+e}$. When $m=0$ take $A_e\to B_e$ by the inclusion, and then
\[
                  B_e\to A,\qquad f\otimes b\mapsto f b^{p^e}
\]
where $f$ acts via $A$; it is well defined by Lemma~\ref{api:power} and $f\otimes ab=fa^{p^e}\otimes b$. The composite $A_e\to B_e\to A$ is the quotient map. Applying $F^{m*}$ and then $L|_P\otimes-$ (without Frobenius twist of $L$) factors the restriction to $P$ of the global transition through $L|_P\otimes B_{m+e}$.

The relative spectrum $W_l=\mathop{\underline{\mathrm{Spec}}}_P B_l=P\times_{F^l,P}V$, with $k$-structure from the first factor, is finite over $P$ and finite locally free over $V$ by base change of $F^l:P\to P$: Frobenius is finite by the monomial proof of Lemma~\ref{aph:local}, and locally free along $U$ (the only locus needed) by that lemma and finite presentation.

Give the second target $V$ the scalar map $\lambda\mapsto\lambda^{1/p^l}$ into its original scalars, since $1\otimes c=c^{p^l}\otimes1$. This twist by a field automorphism preserves affineness, smoothness, dimension and the finite projection argument.

For $l=m+e$, $L|_P\otimes B_l$ is the direct image of the pullback of $L|_P$ to $W_l$, so by Lemma~\ref{api:aff}, applied over each component of $V$, it has a coherent extension to $X$ with $K_0=K_1=0$. Conclude by the last assertion of Lemma~\ref{api:change}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{api:remove}]
Write $J=\mathcal I_T$. For each $m$ put
\[
            E_m=\varprojlim_n H^0(X,\mathcal B_m/J^n\mathcal B_m).
\]
There is a natural exact sequence
\begin{equation}\label{api:exact}
 0\to K_0(X,T;\mathcal B_m)\to H^0(X,\mathcal B_m)
                      \to E_m\to K_1(X,T;\mathcal B_m).
\end{equation}
Indeed, take the connecting maps of $0\to J^n\mathcal B_m\to\mathcal B_m\to\mathcal B_m/J^n\mathcal B_m\to0$. If all connecting classes of a compatible family vanish, its sets of lifts to $H^0(X,\mathcal B_m)$ at precision $n$ form a decreasing sequence of nonempty affine subspaces of a finite-dimensional space (projectivity), hence stabilize; a common lift gives exactness at $E_m$. Finally $\ker(H^0(X,\mathcal B_m)\to E_m)=\bigcap_nH^0(X,J^n\mathcal B_m)=K_0(X,T;\mathcal B_m)$.

Let $(u_m)\in\varprojlim_mE_m$. The obstruction of $u_m$ in \eqref{api:exact} is the image of that of $u_{m+e}$, hence $0$ by Lemma~\ref{api:kill} for $i=1$. At $m$ take the reduction of any lift of $u_{m+e}$; it is independent of the lift by Lemma~\ref{api:kill} for $i=0$, and reductions of lifts from larger indices agree with it by first reducing to $m+e$. These choices are compatible and give a unique lift. The left limit $\varprojlim_mH^0(X,\mathcal B_m)$ is $\mathcal H_S(L,k)$ by cofinality. On the right we take the double limit for the ideals
\[
                          \mathcal I_S^{[p^m]}+J^n .
\]
Here $J^n\subseteq\mathcal I_S^{[p^m]}+J^n\subseteq J^{\min(p^m,n)}$ as $\mathcal I_S\subseteq J$, so this double limit is $\mathcal H_T(L,k)$. This proves the case $V_0=k$.

For arbitrary coefficients, a system of finite-dimensional spaces $H_n$ has
\[
  \varprojlim_n(H_n\otimes V_0)=
        \Hom_k\big(\varinjlim_n H_n^\vee,V_0\big).
\]
Indeed $H_n\otimes V_0=\Hom_k(H_n^\vee,V_0)$, and compatibility is the universal property of $\varinjlim$. Restriction is precomposition with the map of these direct limits, whose dual is bijective by the case $V_0=k$; hence it is bijective, as linear functionals extend from subspaces and separate points. This proves \eqref{api:rest}.
\end{proof}

\subsection{Reduction to two moving panels}\label{api:balls}

\sectionopening{In this subsection, we formulate the reduction to galleries with at most two moves for the projective supports of Theorem~\ref{thm:projectivesupport}.}

We apply Theorem~\ref{api:remove} to the closed galleries of Theorem~\ref{thm:projectivesupport}, allowing a change of projective embedding in which the maps on the reduced parameter schemes may be inseparable. This separates the properties needed of the reduced support from the ambient formal neighbourhoods, which are always taken in the same variety.

Write $Z_{\rm gal}$ for the support in that theorem, $w=s_1\cdots s_d$ for the word, with $d\ge2$, and use \eqref{eq:radii}--\eqref{eq:separation}. In the rest of this appendix $d$ is the length of the word, and we specify the dimension of $X$ separately. Set
\[
                       a=n_0(d)+6,\qquad 3a\le R .
\]
Use the ordered list in \eqref{eq:twistedspace} with its given first chamber throughout. A move at $j$ means $x_{j-1}\ne x_j$. Let $X$ be an integral projective variety smooth along a reduced closed subscheme $Z$ with the same closed points, indexed by these lists modulo $\Gamma$. We require: for each rational centre $g\mathcal I$ and initial segment $u$ of length $\le3a$ the map on closed points
\begin{equation}\label{api:compat}
                       D_u(w)_{\rm red}\longrightarrow Z
\end{equation}
given by the bounded comparison at $g$ and forgetting the initial segment is a morphism. Here $D_u(w)$ is the based gallery with closing condition of Section~\ref{sec:frobtrace}. This holds for any closed embedding of $Z_{\rm gal}$ by Section~\ref{sec:projectivesupport}, and is preserved by composition with a morphism onto another reduced support bijective on closed points (for example a power of the rational Frobenius, with the resulting indexing of closed points).

Then there is a canonical homeomorphism $Z_{\rm gal}\to Z$ inducing this correspondence. Indeed, a disjoint union $\Pi$ of projective schemes, over representatives of the finitely many rational centres modulo $\Gamma$ and initial segments of length $\le a$, maps to both supports by maps that are closed (projectivity) and surjective (Lemma~\ref{lem:rationalcentre}). Pulling back a closed subset of one support to $\Pi$ and taking the image gives a closed subset of the other with exactly the corresponding closed points, since a nonempty fibre over a closed point has a closed point. Closed subsets of a reduced finite type $k$-scheme are determined by their closed points, so these are mutually inverse inclusion-preserving bijections of closed sets; they preserve irreducibility, hence induce the homeomorphism on generic points. We transport \eqref{eq:chartlabels} in this way, using the sheet convention of Section~\ref{aph:formal}.

\begin{theorem}\label{api:two}
Under these hypotheses the lists with at most two moves give a closed subset $Z_2\subseteq Z$ with $\dim Z_2\le2$. If every affine simple reflection occurs in $w$, both $Z$ and $Z_2$ are connected. For any line $L$ on $X$ and any coefficient space $V_0$, one has an isomorphism by restriction
\begin{equation}\label{api:lift}
            \widetilde{\mathcal H}_Z(L,V_0)
                      \ \longrightarrow\
                      \widetilde{\mathcal H}_{Z_2}(L,V_0).
\end{equation}
The tilde denotes the spaces on all sheets defined by \eqref{aph:slots}. The inverse commutes with shifts, linear coefficient maps, products and substitution. The isomorphism also holds with trivial sheets, without the condition on the letters of $w$ in either case.
\end{theorem}

For closed $S_1,S_2\subseteq X$,
\begin{equation}\label{api:glue}
 \mathcal H_{S_1\cup S_2}\ \simeq\
 \mathcal H_{S_1}\times_{\mathcal H_{S_1\cap S_2}}\mathcal H_{S_2},
\end{equation}
suppressing $(L,V_0)$. Indeed, for the ideals $I,J$ of $S_1,S_2$ use the sequence
\[
 \mathcal O_X/(I^m\cap J^m)\ \longrightarrow\
 \mathcal O_X/I^m\oplus\mathcal O_X/J^m\ \xrightarrow{\ -\ }\
                         \mathcal O_X/(I^m+J^m),
\]
exact at the first two terms (locally, a difference of lifts is a sum from the two ideals). Tensoring with $L$, global sections, $-\otimes V_0$ and $\varprojlim_m$ preserve kernels. Moreover $(I+J)^{2m}\subseteq I^m+J^m\subseteq(I+J)^m$, and $(I\cap J)^m\subseteq I^m\cap J^m$, while for fixed $n$ and $m\gg n$
\[
       I^m\cap J^m\subseteq I^m\cap J^n\subseteq I^n J^n
                                    \subseteq(I\cap J)^n
\]
by \eqref{api:AR} for $J^n\subseteq\mathcal O_X$ and the ideal $I$. This proves \eqref{api:glue}; the same argument applies on noetherian opens, and induction gives gluing along finite closed covers with pairwise compatibility. Below, agreement on an intersection means agreement on its whole system of neighbourhoods in $X$.

\subsection{Positions and free coordinates}\label{api:positions}

\sectionopening{In this subsection, we describe the affine varieties parametrizing galleries of fixed relative positions in the balls of Section~\ref{api:balls}.}

Fix a rational centre and $b\in\{a,3a\}$. Work in the ball $Z_g^b$ of Section~\ref{sec:projectivesupport}, viewed in $Z$ via the homeomorphism above. By \eqref{eq:separation} a list has a unique lift with first chamber at distance $\le b$ from the centre; by Proposition~\ref{prop:balltransfer} we work in the split gallery model relative to it.

Initial segments and tails together have length $\le3a+d$, and $4b_M(3a+d)<e$ by \eqref{eq:radii}, so position, movement and the closing equation are preserved. Write the resulting tail chambers as $C_0,\ldots,C_d$, and let $v_j$ be the position of $C_j$ relative to the base chamber $o$. Thus
\[
                    v_j\in\{v_{j-1},v_{j-1}s_j\},\qquad v_d=v_0 .
\]
The first relation holds by Sections~\ref{sec:panel} and~\ref{sec:balls}, the second since $C_0=\mathfrak F C_d$ and the rational Frobenius preserves positions. Put
\begin{align*}
 F&=\{j:v_j\text{ is the longer choice}\},\\
 D&=\{j:v_j\ne v_{j-1}\},\qquad M=\{j:C_j\ne C_{j-1}\}.
\end{align*}
As $\ell(v_{j-1}s_j)=\ell(v_{j-1})\pm1$, we have $j\in F\iff v_ja_{s_j}<0$. We call the $j\in F$ free indices.

For a simple affine root $a_s=\alpha+m\delta$ write $X_{-s}(c)=x_{-\alpha}(t^{-m}c)$ in the linked coordinates. For a chamber representative of the form $i\dot v$ with $i\in I$, the two panel charts are represented by
\[
           n_s^\epsilon X_{-s}(c)\quad(\epsilon=0,1),\qquad
                [1:c],\quad [-c:1],
\]
respectively. If $v'=vs^\epsilon$ is the longer option, every $c$ in that chart gives position exactly $v'$: as $-v'a_s>0$, the root factor moved to the left of $\dot vn_s^\epsilon$ lies in $I$, and the Weyl product differs from $\dot v'$ by a torus unit, also moved left. This gives a representative of the same form for the next step, regular in $(i,c)$.

The shorter option is the missing point $c=0$ of the other chart. These manipulations are regular on reduced families by Section~\ref{sec:galleries}. Hence a free step either changes position and moves for all $c$, or keeps position and moves exactly when $c\ne0$. Outside $F$ every move decreases length, and $v_d=v_0$ gives $|F\cap D|=|D\setminus F|$ (increases and decreases), so
\begin{equation}\label{api:moves}
                 D\subseteq M,\qquad |M|\le 2|F\cap M| .
\end{equation}

For each possible $v_0$ fix a reduced word $u$, of length $l=\ell(v_0)\le b$. The increasing initial segment of type $u$ to $C_0$ is unique by Section~\ref{sec:balls}, and its coordinates $x_1,\ldots,x_l$ in the longer charts are regular in the representative $i\dot v_0$. Indeed, act by $i$ on the left on the fixed gallery of type $u$ built from simple representatives, absorbing the fixed torus discrepancy into the initial $I$-factor; this has the prescribed endpoint. Recover successive panel coordinates from first-column ratios via the regular action \eqref{eq:affinepanel}, carrying the change of representative along. Each step increases, so the denominator for the longer chart is invertible at every closed point, hence everywhere. By uniqueness the result is independent of the representative. The simple representatives and charts are rational over $\F_Q$.

Fix a possible position sequence and $J\subseteq F$; use variables $z_j$ ($j\in J$) and set the other free coordinates to $0$. Before closing, this is a locally closed affine space in $P_{uw}$ with coordinates $(x,z)$: at each step the representative just constructed gives panel coordinates, and we use either an affine chart or a closed section.

As $v_d=v_0$, the coordinates of the increasing initial segment to $C_d$ are regular functions, hence polynomials, $P_i(x,z)$. The closed lists in this chart are exactly the solutions of
\begin{equation}\label{api:polys}
                       x_i=P_i(x,z)^Q,\qquad 1\le i\le l .
\end{equation}
Indeed the increasing initial segment to $\mathfrak F C_d$ is $\mathfrak F$ of the one to $C_d$, and $C_0=\mathfrak F C_d$ exactly when its parameters equal those of the segment to $C_0$.

\begin{lemma}\label{api:cell}
The scheme defined by \eqref{api:polys} is a finite disjoint union of smooth integral affine varieties of dimension $|J|$, possibly empty. Its image in the based tower is the indicated locally closed locus of $D_u(w)$ with the reduced structure. For $J=F$ call these the full charts. Every closed list in the ball comes from a unique point in a unique full chart.
\end{lemma}

\begin{proof}
At a closed solution $(x^0,z^0)$ the change of variables
\[
                (x-x^0,z-z^0)\longmapsto (x-P^Q,z-z^0)
\]
of the power series ring has identity linear part, as $Q>1$ is a power of $p$, so it is invertible degree by degree (subtract the discrepancy in each degree). Hence the completed local ring is $k[[z-z^0]]$, and the local ring embeds into a domain by \eqref{aph:sep}.

Since nonempty closed sets contain closed points, the scheme is reduced and distinct irreducible components are disjoint; so each component is open, closed and affine.

On each component the $z_j$ are algebraically independent (by their images in the completion), and the function field $K_1$ satisfies $K_1=K_1^Q(z_j:j\in J)$ by \eqref{api:polys} and perfectness of $k$. Thus $[K_1:K_1^Q]\le Q^{|J|}$, and $\dim\le|J|$ by the field computation in Lemma~\ref{aph:local}. Hence $\dim=|J|$, and maximal ideals at closed points have $|J|$ generators by the linear calculation and Nakayama's lemma; this is the smoothness needed.

The locally closed assertion follows from reducedness and equality at closed points. For the last assertion use the unique lift to the ball, its position sequence, the unique increasing initial segment and the unique parameters in each chart.
\end{proof}

\subsection{Filtering by movements before rank}\label{api:rank}

\sectionopening{In this subsection, we order the strata of Section~\ref{api:positions} first by the number of moves and then by rank to apply Theorem~\ref{api:remove}.}

For a given position sequence introduce the integer
\[
              r=2^d\ell(v_0)+\sum_{j\in F}2^{d-j},
                    \qquad 0\le r<R_b=(b+1)2^d .
\]
Call $r$ the rank of the list in this ball; it consists of $\ell(v_0)$ followed by the binary digits of $F$. We order lexicographically by $(|M|,r)$; then each single restriction step is an isomorphism.

For a possible exact movement set $\Delta$ put $N=|\Delta|$; then $D\subseteq\Delta\subseteq D\cup F$. Use the chart of Lemma~\ref{api:cell} with
\begin{equation}\label{api:exactmoves}
             J=F\cap\Delta,\qquad
                   \prod_{j\in\Delta\setminus D} z_j\ne0 ,
\end{equation}
with empty product $1$. These conditions hold exactly when $M=\Delta$; no nonvanishing is imposed on $F\cap D$, where $z_j=0$ also moves. The extra condition is principal open, so each surviving component is smooth integral affine, and by \eqref{api:moves} its dimension satisfies
\begin{equation}\label{api:dim}
                  N\ \ge\ |J|=N-\tfrac12|D|\ \ge\ \lceil N/2\rceil .
\end{equation}
Indeed $|J|=|F\cap D|+|\Delta\setminus D|$ and $|F\cap D|=|D\setminus F|=\tfrac12|D|$ since $v_d=v_0$. In particular $|J|\ge2$ when $N\ge3$.

For $0\le h\le R_b$ and $0\le N\le d$ let, initially,
\[
           B(h,N)=\{\text{closed lists in this ball}:\ r<h,\ |M|\le N\};
\]
it is replaced below by a closed subset with these closed points.

\begin{lemma}\label{api:frontier}
The sets $B(h,N)$ are the closed points of closed subsets of $Z$ of dimension $\le N$. For each component of \eqref{api:exactmoves} of rank $r$, take its reduced closure in $D_u(w)$. Every closed point in its boundary has $|M|\le N$ and rank $\le r$, with at least one inequality strict. For the chart with prescribed zeros alone, before imposing nonvanishing, the boundary of each component has strictly smaller rank.
\end{lemma}

\begin{proof}
Forced stays persist, equality of two chambers being closed. For each $C_j$, reachability from $o$ by a fixed reduced word for $v_j$, allowing stays, is closed: in the product with the projective tower of that word impose equality with its last chamber and project, using the closed incidence condition of Section~\ref{sec:galleries} and the projectivity of Section~\ref{sec:projectivesupport}.

For closedness of projections work in relative projective space over an affine: a fibre is empty exactly when a large graded piece of its homogeneous coordinate ring vanishes (the positive generators being nilpotent), and vanishing of that finite module at a point persists nearby by Nakayama's lemma.

Reachability holds on the chart by the position calculation, hence on its closure, so each length $\ell(v_j)$ can only drop, and equality forces the original $v_j$ (every step of the auxiliary word must then increase). If $\ell(v_0)$ drops, $r$ drops. Otherwise, at the first drop the preceding position is unchanged and the longer option is replaced by the shorter, so the first changed binary digit decreases and again $r$ drops.

If all lengths are retained, the initial segment is increasing and the point lies in the same position chart, where the imposed zeros persist. Without the nonvanishing condition the component is closed in that chart. With \eqref{api:exactmoves}, if also the number of moves is retained, the required coordinates stay nonzero and the point lies in the open where the component is closed. So there is no other boundary.

Position sequences in the ball are finitely many (entries in a finite set, lengths $\le b+d$), as are the choices of sets and the components. For $B(h,N)$ take the union of the images under \eqref{api:compat} of the projective closures of all exact components with rank $<h$ and at most $N$ moves.

These images are closed by the graph and projection argument, and by the boundary statement they have no extra closed points. They have dimension $\le N$ by \eqref{api:dim}, since a dominant morphism onto a reduced irreducible image injects function fields. 
\end{proof}

Hence the locus of lists in $Z$ with at most $N$ moves is closed of dimension $\le N$: take $B(R_a,N)$ in each ball of a finite cover by balls of radius $a$; movement is translation invariant, so the intersection with any ball of either radius is its $B(R_b,N)$. In particular $Z_2$ is well defined.

\begin{proposition}\label{api:ball}
For either radius the ordinary restriction
\[
       \mathcal H_{B(R_b,d)}(L,V_0)
                        \longrightarrow\mathcal H_{B(R_b,2)}(L,V_0)
\]
is an isomorphism.
\end{proposition}

\begin{proof}
For $3\le N\le d$ filter from $N-1$ moves to $N$ moves by
\[
          T_{N,h}=B(R_b,N-1)\cup B(h,N)\qquad(0\le h\le R_b).
\]
Each $T_{N,h}$ is closed, and $U=T_{N,r+1}\setminus T_{N,r}$ consists of the lists with $|M|=N$ and rank $r$. Take the disjoint union of the exact components for these data; we check that its map to $U$ (reduced structure) is finite.

In each projective closure the inverse image of $X\setminus T_{N,r}$ is the component itself, by Lemma~\ref{api:frontier} and uniqueness of rank and moves in the ball (equality of locally closed subsets is checked on closed points); the component is open in its reduced closure.

The morphism to $X\setminus T_{N,r}$ is projective by base change, and affine via its closed graph in the product of the affine component with the separated target; over each affine of the target its ring of sections is finite by the projective finiteness in Section~\ref{api:ordinary}. So it is finite.

It factors through $U$ (reducedness and checking on closed points), remaining finite, and is bijective on closed points by Lemma~\ref{api:cell} and \eqref{api:exactmoves}. As $N\ge3$, \eqref{api:dim} gives dimension $\ge2$, so Theorem~\ref{api:remove} applies. Composing these restriction isomorphisms gives the assertion (empty composition for $d=2$).
\end{proof}

\subsection{Connectivity and agreement on lifted balls}\label{api:lifts}

\sectionopening{In this subsection, we prove the connectivity and restriction assertions of Theorem~\ref{api:two} by comparing the extensions on intersecting lifted balls.}

First, connectivity in Theorem~\ref{api:two}. Suppose every affine simple reflection occurs in $w$. Claim: in one ball, for $1\le N\le d$, each list with $|M|\le N$ is joined to the constant list at the centre by a finite chain of irreducible closed subsets of lists with $|M|\le N$. If $F=\varnothing$, then $M=\varnothing$ by \eqref{api:moves}. If the common position $v$ were $\ne1$, a right descent of $v$ occurs as some $s_j$, and there the unchanged position $v$ is the longer option, contradicting $F=\varnothing$. So the list is at the centre.

If $F\ne\varnothing\ne M$, take $J=F\cap M$ in Lemma~\ref{api:cell}, without nonvanishing conditions: by \eqref{api:moves} this gives a positive-dimensional affine component through the point, with moves only in $D\cup J=M$. If $M=\varnothing$, take a singleton $J\subseteq F$, allowing one move.

In both cases the projective closure has a closed boundary point; otherwise the component would be projective with finite-dimensional coordinate ring by Lemma~\ref{aph:cech}, contradicting positive dimension. By the last assertion of Lemma~\ref{api:frontier} the image of the closure joins our point to a point of strictly lower rank, within the same movement bound. Induction on the rank proves the claim.

Rational chambers are joined by finite galleries (Section~\ref{sec:balls}). For rational centres adjacent of type $s$ choose $j$ with $s_j=s$; letting $C$ range over the projective line of the split panel at the first centre, put $x_i=\mathfrak F C$ for $i<j$ and $x_i=C$ for $i\ge j$. This is a closed list with at most one move.

It gives an irreducible family joining the two constant lists, as both centres are rational: take the one-step initial segment to $\mathfrak F C$ followed by this tail, regular by Section~\ref{sec:galleries}, and apply \eqref{api:compat} ($a\ge1$). Hence any two closed points are joined within the movement bound via their rational centres.

As a separation would have closed points in both parts, this proves connectedness, even for the one-move bound.

Next we prove \eqref{api:lift}, with no condition on the alphabet. Over the ball $Z_g^b$ take the distinguished lift
\[
                     x\longmapsto (x,\epsilon_g(x)^{-1})
\]
in the notation of \eqref{eq:chartlabels}. Indeed $\epsilon_g(x)^{-1}m(x,y)=\epsilon_g(y)^{-1}$, and at a closed point $\epsilon_g(x)$ carries the list at $g$ to the reference list. Translating by $\delta\in\Gamma$ gives the lift with actual centre $\delta g\mathcal I$. Use all translates of the small balls ($b=a$) and their enlargements ($b=3a$) at the same centres. They cover all sheets: the projected small balls for representative centres form a finite cover, and the translates cover every fibre.

If lifted small balls $A,B$ meet upstairs, take a closed specialization of a common lift; by its first chamber the centres are within $2a$, so $B\subseteq A^+$, the enlargement of $A$. At closed points this is the triangle inequality and uniqueness in radius $3a$; it extends to the bases by closedness, and to the chosen lifts by passing to closed specializations and bijectivity of right transport. Only a common lift gives this comparison of actual centres.

Given a lifted formal section on $Z_2$, restrict it to the distinguished two-move part of each $A^+$ (via the specified translate), extend to $A^+$ by Proposition~\ref{api:ball}, and restrict to $A$. For meeting $A,B$, the extension on $A^+$ restricts on $B$ to a section agreeing on its two-move part with the one from $B^+$; by uniqueness on $B$ they agree on $B$, hence on the formal intersection of $A$ and $B$. No connectedness of the intersection, nor that it meets $Z_2$, is needed.

For gluing work in a local trivialization of Section~\ref{aph:formal}, one sheet at a time; the cover has finitely many projected small balls. On each restricted ball the change to the given sheet is compatible with every specialization, hence constant on irreducible components and equal on meeting ones, so constant on each of finitely many open and closed parts.

With the appropriate translate on each part we get a finite closed cover of the trivialization, and \eqref{api:glue} with the agreement above gives a lifted section with the prescribed restriction, unique by the same argument. The operations listed in the theorem commute with restriction by the local formulas in \eqref{aph:slots}, hence with its inverse.

Taking shift invariants gives ordinary sections as in Corollary~\ref{aph:alglift}, proving the trivial-sheet assertion. This completes the proof of Theorem~\ref{api:two}.

\begin{corollary}\label{api:row}
Suppose all letters occur, $X$ and $Z$ satisfy the hypotheses of Theorem~\ref{api:two}, and $Z_2$ admits the ample flag of Section~\ref{aph:criterion} in $X$. For any action of $\Gamma$ satisfying the hypotheses of Theorem~\ref{apf:ex}, the conclusions of Theorem~\ref{aph:labels} and Proposition~\ref{aph:couple} hold along $Z$.
\end{corollary}

\begin{proof}
Theorem~\ref{api:two} supplies the dimension, connectivity and lifted restriction in every required degree. Apply Corollary~\ref{aph:geo} and then Proposition~\ref{aph:couple}.
\end{proof}

The ample flag hypothesis can be restrictive: a projective embedding of the support of large codimension does not by itself give the equations or their agreement modulo the earlier radicals.

\begin{lemma}\label{api:blocks}
The conclusions of Theorem~\ref{api:two} hold also under the following replacement for \eqref{api:compat}. There is a morphism $\pi$ from $Z$ to a finite product of projective spaces separating closed points, and the prescribed composites of the closed-point maps in \eqref{api:compat} with $\pi$ are induced by morphisms on the reduced towers. The lists separated here are the orbits of \emph{ordered} closed lists. No assertion of regularity of \eqref{api:compat} on the original untwisted sources is required in this version.
\end{lemma}

\begin{proof}
Let $Y$ be the reduced image; $\pi:Z\to Y$ is finite. Indeed, for a closed $y\in Y$ choose a hyperplane $H$ in a projective embedding of $Z$ avoiding the single closed point of $\pi^{-1}(y)$; then $\pi(Z\cap H)$ is closed and misses $y$, and over its complement $\pi$ is affine, its graph being closed in the product with the affine space complementary to $H$. Finiteness follows by projectivity as in Proposition~\ref{api:ball}. The block maps on the reduced towers factor through $Y$ by the equations at closed points.

By the proof of Lemma~\ref{api:power} there is $q=p^u$ with $b^q\in\mathcal O_Y$ for every local section $b$ of $\pi_*\mathcal O_Z$. As $\pi$ is a homeomorphism (closed set argument after \eqref{api:compat}), $b\mapsto b^q$ defines a morphism $Y\to Z$ over $\F_p$, inverse to $\pi$ on underlying spaces; both composites are the $u$-fold absolute Frobenius. Compose the tower maps to $Y$ with it; to get $k$-morphisms, give the sources the scalar maps $\lambda\mapsto\lambda^q$ into their original scalars. The indexing by underlying closed points is unchanged.

All arguments above apply with this common twist on the reduced parameter schemes: form position charts, closing equations and projective closures with the original $k$-structures, then change scalars by a field automorphism, which preserves projectivity, smoothness, dimension, irreducible components and principal affine opens.

The maps to $Z$ send the same underlying points to the required lists, so the finite parametrizations in Proposition~\ref{api:ball} have the required properties. No $q$-th root of a regular function is extracted.
\end{proof}

\subsection{Simultaneous opposition for two panel types}\label{api:pair}

\sectionopening{In this subsection, we choose a rational centre opposite to all chambers of a gallery with two prescribed panel types to construct the surfaces used in Section~\ref{api:identify}.}

We verify a dimension criterion at each closed list, used below to identify the radical of explicit equations. It uses only the reduced support $Z$ of \eqref{api:compat}, neither a smooth ambient variety nor the extension theorem. As in Section~\ref{sec:single}, assume the diagram has no isolated vertices.

For $J\subseteq\{1,\ldots,d\}$ with $|J|=2$ let $S=\{s_j:j\in J\}$, so $|S|\in\{1,2\}$. Let $Z^J\subseteq Z$ be the reduced support of the lists stationary outside $J$; it is closed since equalities of chambers are closed on the projective towers and there is a finite projected cover. Thus
\[
                           Z_2=\bigcup_{|J|=2} Z^J .
\]

\begin{lemma}\label{api:opposite}
Given a closed point $z\in Z^J$ and an actual lift $x_0,\ldots,x_d$, there is a rational centre from which \emph{every} $x_j$ has the longest position $w_S$ of the group $W_S$ generated by $S$; $\ell(w_S)\le6$.
\end{lemma}

\begin{proof}
The walls of $S$ have a common point in the closed fundamental alcove. In a factor without the extra wall take the origin. Otherwise choose an ordinary simple root $\alpha$ of that factor whose wall is not prescribed (possible as the factor has rank $\ge2$), and take the point $\xi$ with $\alpha(\xi)=1/n_\alpha$ and $\alpha'(\xi)=0$ for the other simple roots $\alpha'$, where $n_\alpha$ is the coefficient of $\alpha$ in the highest root $\theta$ of that factor.

Here $n_\alpha>0$, since the support of $\theta$ is the whole connected diagram: a missing vertex adjacent to the support has simple coroot pairing negatively with $\theta$, and its reflection would increase $\theta$. As $W_S$ fixes this point, linear parts embed $W_S$ in the finite Weyl group.

For $|S|=1$ the longest length is $1$. For two walls the fundamental wedge has angle $\pi/m$, $m\in\{2,3,4,6\}$: the product of the two off-diagonal root pairings is $4\cos^2$ of the angle, in $\{0,1,2,3\}$ by integrality and independence of the wall normals, and the inward normals have nonpositive inner product by the simple root inequalities and dominance of $\theta$.

The normals are independent even if one is $-\theta$, by the support statement. The two reflections generate the dihedral group $W_S$; the two alternating words of length $m$ both equal $w_S$, and there are exactly two elements of each length $1,\ldots,m-1$, as these words successively give the wedges on either side of the initial wedge up to the opposite one.

The crossed walls are distinct and separate the initial and final alcoves, so these are also the ambient lengths. Hence every $v\in W_S\setminus\{1,w_S\}$ has exactly one right descent in $S$, its last letter. For $|S|=1$ put $m=1$.

The $S$-residue of $x_0$ (chambers reachable using only panel types in $S$) is the residue of every $x_j$, and is $\sigma$-stable since $\sigma x_d=x_0$. Relative positions in it lie in $W_S$ by the panel rule, and two of its chambers are joined along any reduced word in $S$ for their relative position (Section~\ref{sec:balls}).

The residue contains a rational chamber. Let $r$ minimize the distance to a fixed rational base chamber $o$, with position $y$ relative to $o$. Minimality gives $\ell(ys)>\ell(y)$ for $s\in S$, and consequently $\ell(yv)=\ell(y)+\ell(v)$ for $v\in W_S$: along a reduced word for $v$ the crossed positive roots are nonnegative combinations of the simple affine roots in $S$ (wedge description), so their $y$-images are positive, and the length rule applies. Hence a reduced gallery from $r$ to any other chamber of the residue increases the length from $o$ at every step, so $r$ is unique.

Hence $\sigma r=r$, and $r$ is rational: the unique increasing gallery of a fixed reduced type from $o$ to $r$ is $\sigma$-fixed, and a $\sigma$-fixed step from a rational chamber has rational parameter by the residue parametrization in Section~\ref{sec:panel}; induct along the gallery.

Starting at $r$, follow a fixed reduced word of length $m$ for $w_S$ through rational chambers, at each step choosing a chamber of the panel that is the longer option as seen from every $x_j$: keep the current chamber if all $x_j$ see it as longer, otherwise move. On rational choices, $x_0=\sigma x_d$ and $x_d$ impose the same restriction, since $\sigma$ fixes the types and each rational choice.

There are at most three distinct $x_j$, at most one besides $x_0,x_d$, and each excludes at most one chamber; so at most two of the $Q+1\ge3$ rational choices are forbidden. For each $x_j$ the position $v$ of the new centre seen from $x_j$ is replaced according to
\[
                           v\longmapsto\max\{v,vs\}
\]
in length, and reaches $w_S$ by the last step for every initial $v$: in the alternating word an initial descent can make the first step keep length only if $\ell(v)>0$, and after the first increase each next letter is an ascent until $w_S$, which is then fixed. The singleton case is immediate. As $w_S=w_S^{-1}$, the rational chamber obtained has the property in the reverse direction as well.
\end{proof}

\begin{corollary}\label{api:planes}
Under the hypotheses above, each closed point $z\in Z^J$ has a preimage $y$ under a morphism from a smooth integral affine surface to $Z^J$, injective on closed points. Here the compatibility of Lemma~\ref{api:blocks} suffices.
\end{corollary}

\begin{proof}
Use the centre of Lemma~\ref{api:opposite}, at distance $\le6\le a$. For the constant sequence $v_j=w_S$ every $j\in J$ is free, as each $s\in S$ is a right descent of $w_S$, and steps outside $J$ are stays. Take the chart of Lemma~\ref{api:cell} with variables $z_j$ ($j\in J$) and all other free variables $0$.

Impose no nonvanishing condition, even if a step in $J$ moves at the given point. The component through this list is a smooth affine surface, with completed local ring $k[[u,v]]$ at the given lift. Its image lies in $Z^J$ by checking on closed points, and it is injective on closed points by the recovery in the full chart containing it.

If using Lemma~\ref{api:blocks}, apply its scalar change after forming the chart. The resulting completed ring is again a power series ring over $k$.
\end{proof}

For the role of the rank condition, take a single factor of type $A_1$ and $J$ consisting of one occurrence each of the two distinct affine letters. A closed list stationary off $J$ cannot move at both: from any rational centre $v_0=v_d$, so both steps changing position would force the product of the two letters to be $1$, and one change alone is impossible; with no change, two moves need a common position with both letters as right descents, impossible in the infinite dihedral group, where every nonidentity reduced word is uniquely alternating. Thus $\dim Z^J\le1$ by Lemma~\ref{api:frontier}. This is why passing to components of rank at least two in the spectral reduction matters at this geometric step.

\subsection{Detecting the coordinate planes}\label{api:identify}

\sectionopening{In this subsection, we use the surfaces of Section~\ref{api:pair} to identify the radicals of the local ideals defining the loci on which moves are confined to two prescribed positions.}

Fix $z\in Z_2$ closed with actual movement set $J_0$. Consider a continuous local surjection
\begin{equation}\label{api:localmap}
                R_z=k[[X_1,\ldots,X_d]]
                                  \longrightarrow\widehat{\mathcal O}_{Z,z}.
\end{equation}
For reduced closed $Y\subset Z$ through $z$ put $K_Y=\ker(R_z\to\widehat{\mathcal O}_{Y,z})$. All completions here are $\mathfrak m$-adic. For $J\supseteq J_0$ of size two put $P_J=(X_i:i\notin J)$.

\begin{lemma}\label{api:test}
Suppose the surfaces of Corollary~\ref{api:planes} exist. If for every such $J$ and $i\notin J$ we have $X_i^n\in K_{Z^J}$ for some $n>0$, then
\[
                    K_{Z^J}\subseteq P_J,\qquad
                   \sqrt{K_{Z^J}}=P_J,\qquad
                   \sqrt{K_{Z_2}}=\bigcap_J P_J .
\]
\end{lemma}

\begin{proof}
Map $R_z\to\widehat{\mathcal O}_{Z^J,z}\to B=k[[u,v]]$, the completed local ring at $y$ of a surface of Corollary~\ref{api:planes}. As $B$ is reduced, $X_i\mapsto0$ for $i\notin J$. The images of $X_j$ ($j\in J$) generate an ideal $I$ primary to $\mathfrak m_B$, since the fibre over $z$ has one closed point: on an affine neighbourhood over an affine of the target the pullback of $\mathfrak m_z$ contains a power of $\mathfrak m_y$ (Nullstellensatz, finite generation); this persists in the completion, where the pulled back $\mathfrak m_z$ is generated by the images of the $X_i$ by surjectivity of \eqref{api:localmap} (completion preserves local surjections: lift differences order by order).

The map $A=R_z/P_J\to B$ is injective. First, $B$ is finite over $A$, spanned by lifts of a $k$-basis of $B/I$: write each remainder in $I$ as a combination of the two generators with coefficients in $B$, repeat with the coefficients, and use completeness. If $0\ne f\in A$ of order $r$ maps to $0$, then for $n>r$
\[
   \dim_k B/I^n \ \le\ (\dim_k B/I)
             \left(\binom{n+1}{2}-\binom{n-r+1}{2}\right).
\]
Indeed multiplication by $f$ maps the polynomials of degree $<n-r$ injectively into $A/\mathfrak m_A^n$, since orders add; combine with the spanning list for $B$. The right side is linear in $n$, whereas $\dim_kB/I^n\ge\dim_kB/\mathfrak m_B^n=\binom{n+1}{2}$ as $I\subseteq\mathfrak m_B$. Thus $K_{Z^J}\subseteq P_J$, proving the first two assertions.

Finally the local ideal of $Z_2$ in $Z$ is the intersection of those of the finitely many $Z^J\ni z$, and contains their product; both containments persist after completion and inverse image under \eqref{api:localmap}, because for an ideal $I'$ of a noetherian local ring $\mathcal O$ the kernel of $\widehat{\mathcal O}\to\widehat{\mathcal O/I'}$ is $I'\widehat{\mathcal O}$. Indeed this kernel consists of limits of elements of $I'$, Cauchy in the $\mathfrak m$-adic topology of the module $I'$ by \eqref{api:AR}; expand successive differences in a fixed finite generating list with coefficients in increasing powers of $\mathfrak m$ and take limits of coefficients. Taking radicals gives the stated intersection.
\end{proof}

The radicals on the left can be dropped, since the completion $\widehat A$ of the local ring $A$ of a reduced finite type $k$-scheme at a closed point is reduced. Indeed absolute Frobenius embeds $A$ as an $A$-submodule of $F_*A$, finite by the monomial argument of Lemma~\ref{aph:local}; the embedding stays injective on completions by \eqref{api:AR}, the induced and module filtrations on the submodule being cofinal. As $\mathfrak m^nF_*A=F_*\big((\mathfrak m^n)^{[p]}\big)$, cofinal with ordinary powers, the completion of $F_*A$ is $F_*\widehat A$, so the completed map is the Frobenius of $\widehat A$, and it is injective. In particular
\begin{equation}\label{api:actualplanes}
               K_{Z^J}=P_J,\qquad K_{Z_2}=\bigcap_J P_J .
\end{equation}

The power hypothesis holds if at each stay $i$ there is a regular function near $z$ on $Z$, vanishing wherever step $i$ stays, whose image in the completion is that of a unit times $X_i^n$, $n>0$: it vanishes on each $Z^J$ with $i\notin J$ by reducedness. We ensure this by keeping the individual terms of a system of equations before summing.

\subsection{Positive degrees for the movement equations}\label{api:weights}

\sectionopening{In this subsection, we choose a common positive multidegree for the equations defining the ample flag in Theorem~\ref{api:flag}.}

The use of matched lists at adjacent cuts and the choice of a common degree for the successive equations are due to the authors credited at the beginning of this appendix. Keeping all subset terms in one additional block also gives the criterion of Lemma~\ref{api:test}.

Number the cuts $0,\ldots,d$ and the steps $1,\ldots,d$. Put $\beta_i$ equal to the finite root part of $a_{s_i}$, using $-\theta$ in the appropriate factor for an extra letter. Define
\[
      p_{il}=\pair{\beta_i}{\beta_l^\vee},\qquad
      M_{il}=\begin{cases}
                  Q+1 & i=l,\\
                  Qp_{il}&i<l,\\
                  p_{il}&i>l .
              \end{cases}
\]
There are repetitions of roots when a letter is repeated. Use the free lattice of cut degrees with basis $e_0,\ldots,e_d$, and write $\varepsilon_1,\ldots,\varepsilon_d$ for the basis of the separate lattice of step weights. Fix positive integers $c,A_l$. The weight homomorphism is
\begin{equation}\label{api:weight}
 E(e_j)_l=-c A_l
        \begin{cases}1& l\le j,\\ Q& l>j,\end{cases}
 \qquad E(e_l-e_{l-1})=b_l\varepsilon_l,\qquad b_l=c A_l(Q-1).
\end{equation}
Equalities of weights do not identify different cut degrees.

The matrix $M$ comes from a change of trivialization. Convention: the $Q$-th power of an entry of weight $e$ transforms by $\prod_l u_l^{e_l}$ for units $u_l$. Suppose the scalars $m_i$ measuring the moves and a torus value $\tau$ have comparison with primed data by torus elements $t_0,\ldots,t_d$ satisfying
\begin{equation}\label{api:changerule}
 \begin{aligned}
   (m'_i)^Q &= \beta_i(t_{i-1})u_i m_i^Q,\\
   t_j&=t_0\prod_{l\le j}\beta_l^\vee(u_l),\qquad
   t_0=(\tau^{-1}t_d\tau')^Q .
 \end{aligned}
\end{equation}
Then $D_i=m_i^{Q-1}\beta_i(\tau)$ has weight $-M_{i\bullet}$. Indeed in the formula for $(D'_i)^Q$ the multiplier of $D_i^Q$ is
\[
  \big(\beta_i(t_{i-1})u_i\big)^{Q-1}\beta_i(t_0t_d^{-Q})
      =\left(u_i\prod_{l<i}u_l^{p_{il}}\right)^{Q-1}
                           \prod_l u_l^{-Qp_{il}} .
\]
At $l=i$ the exponent is $Q-1-2Q=-Q-1$, as $p_{ii}=2$; the possibly vanishing $m_i$ is not cancelled. At a closed list we use $m_i\in R_z^\times$ at a move and $m_i\in X_iR_z^\times$ at a stay: this is the lower left entry of a determinant-one panel matrix $\mu_i$ after right multiplication by a lower unipotent of parameter $X_i$ in residue coordinates. That entry becomes $\bar\mu_{i,21}+\bar\mu_{i,22}X_i$, and $\bar\mu_{i,22}\ne0$ when $\bar\mu_{i,21}=0$.

\begin{lemma}\label{api:num}
Put $A_*=\max_l A_l$ and $B_*=\max_{i,l}|p_{il}|$. Choose an integer
\[
                       b>3d(d+1)A_*B_*,\qquad Q\ge b^{d+1}.
\]
There is a single cut degree $h$ with $h_j>0$ for all $j$ such that for every subset $J$ of the steps there are $U_i(J)\in\Z_{\ge0}$ and $v_l(J)\in\Z$ with
\begin{equation}\label{api:balance}
 \begin{aligned}
 U_i(J)>0&\ \Longleftrightarrow\ i\in J,\qquad v_l(J)=0\quad(l\in J),\\
 E(h)_l+\sum_i U_i(J) M_{il}&=b_l v_l(J)\qquad(1\le l\le d).
 \end{aligned}
\end{equation}
In particular the threshold for $Q$ is independent of $c$.
\end{lemma}

\begin{proof}
First solve over $\Q$ for $h_j=b^j$. Put $\eta_l=-E(h)_l/c$, so that
\[
            Q b^{l-1}\le\eta_l\le(d+1)A_* Q b^{l-1}.
\]
The lower bound is the term $j=l-1$; for the upper bound use $b^j\le b^d\le Q$ ($j\ge l$). For $J\ne\varnothing$ put, on $J\times J$,
\[
                 T_{il}=\frac{\eta_i M_{il}}{(Q+1)\eta_l}.
\]
Then $T_{ii}=1$, and for $i\ne l$
\[
     |T_{il}|\le(d+1)A_*B_*\cdot
        \begin{cases}b^{i-l}&i<l\\ b^{i-l}/Q&i>l\end{cases}
        \ \le\ \frac{(d+1)A_*B_*}{b}.
\]
Hence right multiplication by $T-1$ has norm $<1/3$ on real covectors with the maximum norm, and by the geometric series the solution $x$ of $xT=(1,\ldots,1)$, rational as $T$ is, satisfies $\max_i|x_i-1|<1/2$. Set
\[
               U_i(J)=c\eta_i x_i/(Q+1)\quad (i\in J)
\]
and $U_i(J)=0$ for $i\notin J$. Then $U_i(J)>0$ on $J$, and \eqref{api:balance} holds for $l\in J$ with $v_l(J)=0$. For $l\notin J$ (all $l$ if $J=\varnothing$) define $v_l(J)$ by \eqref{api:balance}, dividing by $b_l$. Finally multiply $h$ and all solutions by one positive integer clearing denominators for the finitely many $J$.
\end{proof}

If $Q\mid c$, then $Q\mid U_i(J)$ in \eqref{api:balance}, since $E(h)\equiv0$, $b_l\equiv0$, and $M$ is lower triangular with unit diagonal modulo $Q$. Then every power of $D_i$ used is a power of $D_i^Q$, hence has an unpowered change law from \eqref{api:changerule}. More generally an entry whose weight is divisible by $Q$ and whose $Q$-th power has the prescribed change law transforms on reduced rings by the weight divided by $Q$, since Frobenius there is injective.

\subsection{A flag from matched cut coordinates}\label{api:equations}

\sectionopening{In this subsection, we construct the ample flag of Section~\ref{aph:criterion} from the equations relating coordinates at consecutive cuts.}

Local data: for each closed $z\in Z$ let $R_z$ and its map be as in \eqref{api:localmap}. We specify entries of $R_z$, indexed uniformly in $z$; where obtained from changes of trivialization, their weights refer to the convention of \eqref{api:changerule}.
\begin{enumerate}[label=(\roman*)]
\item For each cut $j$ there is a finite list $C_j$ of weight $E(e_j)$, with some entry a unit.
\item For each step $l$ there are two finite lists $A_{l\lambda},B_{l\lambda}$, respectively of weights $E(e_{l-1}),E(e_l)$, indexed by the same $\lambda$ for that pair. Each has a unit entry. At a stay at $l$ require
\begin{equation}\label{api:matched}
             A_{l\lambda}B_{l\mu}-A_{l\mu}B_{l\lambda}
                                             \ \in (X_l)
                          \qquad\text{for all }\lambda,\mu .
\end{equation}
These lists may be $C_{l-1},C_l$ with a matching of entries. The condition concerns the whole hypersurface of the completed ring.
\item There are $D_i$ of weight $-M_{i\bullet}$ with $D_i\in R_z^\times$ at moving steps and $D_i\in X_i^{Q-1}R_z^\times$ at stationary steps.
\end{enumerate}
For the local calculation the entries may be specified power series in fixed trivializations. We describe separately which projective realization of their homogeneous polynomials is required.

Use $h,U,v$ of Lemma~\ref{api:num}. For each $l$ let $A_l(t)=\sum_{\lambda\in t_l}A_{l\lambda}$ and $B_l(t)=\sum_{\lambda\in t_l}B_{l\lambda}$ for a subset $t_l$ of the indices, where $t=(t_l)_l$. At each $z$ some $t$ makes all these sums units: take a common unit index if one exists; otherwise take one unit index of each list, as that entry of the other list vanishes in the residue field.

Choose a positive integer $K>\max_{J,l}|v_l(J)|$ and set
\begin{equation}\label{api:terms}
 \begin{aligned}
 g_0&=K\sum_{l=1}^d (e_{l-1}+e_l),\qquad
       s_t=\prod_l (A_l(t)B_l(t))^K,\\
 u_{t,J}&=\prod_i D_i^{U_i(J)}
       \prod_l A_l(t)^{K-v_l(J)} B_l(t)^{K+v_l(J)},\qquad
 u_{t,r}^{\rm sum}=\sum_{|J|=r} u_{t,J}.
 \end{aligned}
\end{equation}
Then $s_t$ has weight $E(g_0)$, and each $u_{t,J}$ and $u_{t,r}^{\rm sum}$ has weight $E(g_0+h)$, since the extra weight of $u_{t,J}$ is $-\sum_i U_i(J)M_{i\bullet}+\sum_l b_l v_l(J)\varepsilon_l=E(h)$ by \eqref{api:balance}; weights add under products, and sums of entries of equal weight keep it as $Q$ is a power of the characteristic.

For a choice $\nu$ of one entry of each $C_j$ let $\xi_\nu(g)$ be the monomial of multidegree $g\ge0$ in the chosen entries. Take $k_1$ with $R'=k_1h-g_0\ge0$ entrywise and put $m=k_1+1$. Keep the original blocks and add one block with entries
\begin{equation}\label{api:added}
 \begin{aligned}
 T_{0,\nu}&=\xi_\nu(h)^m,\qquad
 T_{1,\nu,t}=s_t\,\xi_\nu(R'+h),\\
 T_{2,\nu,t,J}&=u_{t,J}\,\xi_\nu(R') .
 \end{aligned}
\end{equation}
They have common weight $mE(h)$, and the first list has a unit. This enlargement precedes the choice of a projective model and retains the point and tangent conditions of the original blocks when these hold.

View the $T$ and the $C$ as variables in the corresponding product of projective spaces. On the open $T_{1,\nu,t}\ne0$ take the expressions
\begin{equation}\label{api:equation}
 f_{\nu,t,r}
   =T_{0,\nu}\,\xi_\nu(mh)
      \left(\frac{\sum_{|J|=r}T_{2,\nu,t,J}}{T_{1,\nu,t}}\right)^{2m},
                       \qquad r=d,d-1,\ldots,3 .
\end{equation}
These are sections of multidegree $P=(1,mh)$ (new block first), strictly positive in every block.

\begin{theorem}\label{api:flag}
Assume the gallery hypotheses of Section~\ref{api:pair}, Lemma~\ref{api:num} and the local data (i)--(iii). Suppose the projective blocks defined by $T,C$ give a morphism on the reduced support $Z$, with their evaluations in $\widehat{\mathcal O}_{Z,z}$ given by the indicated series under \eqref{api:localmap}, up to a common unit in each block. Then at each closed $z\in Z_2$ the expressions \eqref{api:equation} evaluated in $R_z$ have common radical $\,\sqrt{K_{Z_2}}$, and at each step agree on the common zero set of the earlier steps.

Suppose further that $Z$ lies in an integral projective $d$-fold $X$ smooth along $Z$, with a finite morphism from $X$ to that product of projective spaces inducing the given morphism on $Z$. Require that $R_z$ at $z\in Z_2$ identify with $\widehat{\mathcal O}_{X,z}$ compatibly with \eqref{api:localmap}, and that the projective evaluations hold there, up to block units.

Then \eqref{api:equation} on the inverse images of the indicated opens gives an ample flag for $Z_2$ as in Section~\ref{aph:criterion}.
\end{theorem}

\begin{proof}
Fix $z$ and evaluate in one trivialization for all choices at $z$. The opens cover $Z$ by the unit choices of $t,\nu$. On such an open through $z$, $T_{1,\nu,t}=s_t\,\xi_\nu(R'+h)$ is a unit and $R'+h>0$, so $s_t$, all $A_l(t),B_l(t)$ and all chosen entries are units. Then
\[
                  f_{\nu,t,r}=(u_{t,r}^{\rm sum}/s_t)^{2m}
\]
since $T_{0,\nu}\,\xi_\nu(mh)=\xi_\nu(h)^{2m}$ cancels. Rescaling the projective blocks multiplies all local expressions for a fixed line by the same unit, their multidegrees being equal.

For a stay at $i$ use the regular function on the indicated open of $Z$
\[
                      T_{2,\nu,t,\{i\}}/T_{1,\nu,t}.
\]
It vanishes on every $Z^J$ with $i\notin J$ by checking on closed points and (iii). Its image in the completion is the image of
\[
                   \frac{u_{t,\{i\}}}{s_t\,\xi_\nu(h)} ,
\]
a unit times $X_i^{(Q-1)U_i(\{i\})}$ (as $U_j(\{i\})=0$ for $j\ne i$), with positive exponent. So Lemma~\ref{api:test} applies, with no numbering of the branches needed after mapping the parameter surfaces to $Z$.

For a prime $\mathfrak p$ of $R_z$ put
\[
     \Delta=\{i:D_i\notin\mathfrak p\}=J_0\cup\{i\notin J_0:X_i\notin\mathfrak p\}.
\]
The term $J$ of the sum in \eqref{api:equation} survives modulo $\mathfrak p$ $\iff J\subseteq\Delta$. Hence the sum vanishes if $|\Delta|<r$, and if $|\Delta|=r$ only $J=\Delta$ survives, nonzero modulo $\mathfrak p$ by the unit conditions and primality. By downward induction from $r=d$, the common zero set of the steps preceding $r$ is $\{\mathfrak p:|\Delta|\le r\}$, and the common radical of all steps is
\[
          \bigcap_{\substack{J\supseteq J_0\\ |J|=2}}P_J
                         =\sqrt{K_{Z_2}},
\]
including the empty list of equations for $d=2$.

For agreement at step $r$ take $\mathfrak p$ with $|\Delta|\le r$; if $|\Delta|<r$ the step vanishes, so let $|\Delta|=r$. Modulo $\mathfrak p$ the unpowered ratio is
\[
                 \frac{u_{t,r}^{\rm sum}}{s_t}
                  =\prod_i D_i^{U_i(\Delta)}
                     \prod_{l\notin\Delta}
                      \left(\frac{B_l(t)}{A_l(t)}\right)^{v_l(\Delta)}
\]
since $v_l(\Delta)=0$ for $l\in\Delta$. For $l\notin\Delta$ we have $X_l\in\mathfrak p$, and summing \eqref{api:matched} over the two index subsets and dividing by the unit denominators shows that $B_l(t)/A_l(t)$ is independent of $t$ modulo $\mathfrak p$. This gives agreement at every prime over the preceding equations; no agreement of ratios at moving steps is assumed.

For $X$ as in the second assertion, $I\widehat{\mathcal O}\cap\mathcal O=I$ for ideals $I$ of $\mathcal O=\mathcal O_{X,z}$ by \eqref{aph:sep} in $\mathcal O/I$, and completed ideals of closed subschemes are extended ideals by the end of the proof of Lemma~\ref{api:test}. Hence both radical statements contract to the local rings of $X$ at the closed points of $Z_2$.

At the first step agreement holds on the whole local spectrum. This gives both local conditions of Section~\ref{aph:criterion}.

The line of degree $P$ is ample. On the product it is very ample (Segre and Veronese). For finite $\pi_X$ and coherent $\mathcal E$ on $X$, $\pi_X^*\pi_{X*}\mathcal E\to\mathcal E$ is surjective (module description on affines) and $\pi_{X*}\mathcal E$ is coherent. Take $\mathcal E$ the inverse of a very ample line on $X$ and apply the generation argument of Lemma~\ref{aph:cech} after the product embedding: a high power of the pullback tensored with $\mathcal E$ is generated, and tensoring with $\mathcal E^{-1}$ gives a very ample power, via the graph of the map of the generated line and the Segre embedding. 
\end{proof}

In particular Theorem~\ref{api:flag} and Corollary~\ref{api:row} reduce the geometric hypotheses for the equivariant section to the specified projective model and cut systems. The first assertion of Theorem~\ref{api:flag} is deliberately stated before that model is assumed, so that it can be used with local power series charts while constructing the model. Neither a finite morphism on an ambient variety nor a cotangent isomorphism follows from the weights alone.

\section{A finite projective model for simultaneous series}\label{apj:model}

\sectionopening{In this section, we construct a projective variety with the prescribed completed local rings and verify the scalar denominator condition of Section~\ref{aph:colour}.}

We give a criterion which constructs the ambient variety and supplies the scalar hypothesis of Corollary~\ref{aph:alglift} at the same time. The data consist of power series at the prescribed points, including a comparison on parameter families. In particular we do not assume a common formal neighbourhood has already been algebraized. The use of simultaneous approximations, a growth estimate and normalization in the field they determine comes from \textit{constantterm} \cite{GLN}. We give a proof using excellence and a finite criterion to select the required points of the normalization.

\subsection{Series with simultaneous approximations}\label{apj:setup}

\sectionopening{In this subsection, we state the simultaneous approximation hypotheses under which Theorem~\ref{apj:main} identifies the spaces $F_g$ with formal sections along $Z$.}

Keep $k=\overline{\F}_p$. Let $P$ be a product of $r\ge1$ projective spaces over $k$, with polynomial ring $A$ in their homogeneous coordinates graded by $G=\Z^r$, using a different basis degree for each block. Write $h=(1,\ldots,1)$. Fix a nonempty index set $\mathcal Z$. For each $z\in\mathcal Z$ take a homomorphism of $k$-algebras
\[
               T_z:A\longrightarrow R_z=k[[X_1,\ldots,X_d]],
                      \qquad \mathfrak m_z=(X_1,\ldots,X_d),
\]
where $d\ge1$ is fixed. Every block is required to have a unit entry, so the constants define $p_z\in P(k)$. Choose one coordinate $s_i$ in each block. We call $s=\prod_i s_i$ a coordinate product and use the $s_i$ to trivialize the corresponding line bundles on $s\ne0$. Write $s^{[g]}=\prod_i s_i^{g_i}$, allowing negative entries of $g$ when the factors are units. We use $\nu_z$ for total order in $R_z$, with $\nu_z(0)=+\infty$.

For $g\in G$ let $F_g$ be the set of $v=(v_z)\in\prod_z R_z$ such that for each $z$ and $n\ge1$ there are $b\in G$, $t\in A_b$ and $u\in A_{g+b}$ with
\begin{equation}\label{apj:approx}
       T_z(t)(0)\ne0,\qquad
       T_y(t)v_y-T_y(u)\in\mathfrak m_y^n\quad\text{for every }y\in\mathcal Z.
\end{equation}
The second condition is imposed for all $y$, including those with $T_y(t)(0)=0$. Multiplying denominators at the same precision gives
\[
       F_g+F_g\subseteq F_g,\qquad F_gF_{g'}\subseteq F_{g+g'},\qquad
       (T_z(f))_z\in F_g\quad(f\in A_g).
\]
Elements of $F_g$ and $F_{g'}$ with $g\ne g'$ are distinct even if their entries coincide.

Use the following hypotheses.
\begin{enumerate}[label=(\roman*)]
\item At each $z$ the elements $T_z(a)/T_z(s_i)-\big(T_z(a)/T_z(s_i)\big)(0)$, $a$ a coordinate of block $i$, span $\mathfrak m_z/\mathfrak m_z^2$. By the quotient rule this does not depend on the choice of the unit $s_i$.
\item At any $z,z'$ with $p_z=p_{z'}$, every homogeneous $f\in A$ satisfies $\nu_z(T_z(f))=\nu_{z'}(T_{z'}(f))$.
\item There are finitely many reduced projective parameter schemes with a finite affine open cover on each. On each such affine $\Spc D$ the coordinates have series in $D[[X_1,\ldots,X_d]]$ specializing at every closed point to the series of some $z\in\mathcal Z$. The constant tuples give morphisms to $P$ agreeing on the overlaps. Together they cover the $p_z$. It is enough to have one index over each projected point in this cover.
\item For $m\ge0$: if $v\in F_{mh}$ and $v_z=0$ for some $z$, then $v=0$. For some $C$ and an unbounded set of nonnegative integers $m$,
\begin{equation}\label{apj:growth}
                         \dim_k F_{mh}\le C(m+1)^d .
\end{equation}
\end{enumerate}
Condition (iii) requires regular coefficients of the deformations, as well as the morphisms given by their constants.

\begin{theorem}\label{apj:main}
Under (i)--(iv) there is a normal integral projective $d$-fold $X$ with a finite morphism $\pi:X\to P$ and a reduced closed support $Z\subseteq X$. There are closed points $x_z\in Z$ ($z\in\mathcal Z$) such that $\{x_z\}$ is the set of closed points of $Z$, $\pi(x_z)=p_z$, and $x_z=x_{z'}$ if $p_z=p_{z'}$. The variety $X$ is smooth along $Z$ and has isomorphisms
\[
                    \widehat{\mathcal O}_{X,x_z}\simeq R_z
\]
taking the coordinate ratios to their prescribed series. Each closed subscheme of $X$ supported on $Z$ maps by a closed immersion to $P$.

Write $L_g=\pi^*\mathcal O_P(g)$ and $A'$ for the graded image of $A$ in $\bigoplus_g F_g$. There is a graded domain $N$ finite over $A'$ whose degree $g$ elements give global sections of $L_g$. In every degree there are natural identifications
\begin{equation}\label{apj:ordinary}
 F_g \simeq \mathcal H_Z(L_g,k)
     \simeq \{\text{rational sections of }L_g\text{ regular near }Z\}
\end{equation}
respecting products, given by the series in the prescribed trivializations. In particular for every $g\in G$ and every scheme point $x\in Z$ there exist $l>0$ and $t\in N_{lh}$ with
\begin{equation}\label{apj:den}
                   t(x)\ne0,\qquad t F_g\subseteq N_{g+lh}.
\end{equation}
Moreover $\dim_kF_g<\infty$ for all $g$, and $Z$ is connected.
\end{theorem}

The field of the normalization matters: a model with the correct completions may have too small a function field for \eqref{apj:ordinary}. The field below is built from the growth of the approximable series, before any rationality of formal sections is used.

\subsection{Counting homogeneous elements by multidegree}\label{apj:field}

\sectionopening{In this subsection, we use the dimension bound of Section~\ref{apj:setup} to estimate the degree of the function field over $k(y_1,\ldots,y_d)$.}

First, $0\ne v\in F_g$ implies $v_z\ne0$ for all $z$. Otherwise choose $z,z'$ with $v_z=0\ne v_{z'}$, in each block a linear form $\ell_i$ with $\ell_i(p_z)\ell_i(p_{z'})\ne0$ ($k$ is infinite), and $m\ge\max_ig_i$. Then $\prod_i\ell_i^{m-g_i}\,v\in F_{mh}$ vanishes at $z$ but not at $z'$, contradicting (iv).

Hence for any $z$ and linear forms $\ell_i$ with $\ell_i(p_z)\ne0$, multiplication by $\prod_i\ell_i^{m-g_i}$ injects $F_g$ into $F_{mh}$ for $m\ge\max_ig_i$; choosing such $m$ in the unbounded set of \eqref{apj:growth} gives $\dim_kF_g<\infty$.

If $v\in F_g$ and $p_z=p_{z'}$, then $\nu_z(v_z)=\nu_{z'}(v_{z'})$: in \eqref{apj:approx} the denominator $t$ has $T_z(t),T_{z'}(t)$ units, and (ii) gives $\nu_z(T_z(u))=\nu_{z'}(T_{z'}(u))$, so the orders agree after truncation at every $n$. Consequently a homogeneous fraction of two nonzero such tuples, with order defined by subtraction, also has equal orders at $z,z'$.

Put $\mathcal F=\bigoplus_{g\in G} F_g$. Each evaluation with degrees retained,
\[
         \mathcal F\longrightarrow R_z[t_1^{\pm1},\ldots,t_r^{\pm1}],
                         \qquad v\in F_g\longmapsto v_z t^g,
\]
is injective. Thus $\mathcal F$ is a domain and $F_0=k$, since the latter is a finite-dimensional domain over an algebraically closed field. Put $L=\operatorname{Frac}\mathcal F$, and let $E$ be the field of homogeneous fractions of equal numerator and denominator degrees, including zero. For a coordinate product $s$ nonzero at $p_z$ for fixed $z$ use the same symbols for its classes. Then
\begin{equation}\label{apj:label}
               L=E(s_1,\ldots,s_r).
\end{equation}
Indeed $v=(v/s^{[g]})\,s^{[g]}$ with $v/s^{[g]}\in E$ for $v\in F_g$. The $s_i$ are algebraically independent over $E$, since under the displayed evaluation $E\to\operatorname{Frac}R_z$ and $s_i\mapsto T_z(s_i)t_i$ with $T_z(s_i)\in R_z^\times$.

\begin{lemma}\label{apj:degree}
For any coordinate product $s$ nonzero at $p_z$ there are $Y_1,\ldots,Y_d\in A'_h$ with $y_i=Y_i/s$ algebraically independent and
\[
                      [E:k(y_1,\ldots,y_d)]\le d!\,C .
\]
In particular $L/\operatorname{Frac}A'$ is finite.
\end{lemma}

\begin{proof}
By (i) choose $d$ centred ratios with linearly independent images in $\mathfrak m_z/\mathfrak m_z^2$, and insert the remaining factors of $s$ to write them as $y_i-y_i(p_z)$ with $y_i=Y_i/s$, $Y_i\in A'_h$. They are parameters of $R_z$ (invert the linear part and solve degree by degree as in Lemma~\ref{api:cell}); hence $y_1,\ldots,y_d$ are algebraically independent.

Let $v_1,\ldots,v_a\in E$ be linearly independent over $k(y_1,\ldots,y_d)$. Write $v_i=f_i/f$ with $f,f_i\in F_{bh}$, $b\ge0$ (common denominator, then a common monomial in the $s_i$). For $m\ge b$ the elements
\[
           f_i Y^\alpha s^{m-b-|\alpha|}\in F_{mh},\qquad
                1\le i\le a,\quad |\alpha|\le m-b
\]
are linearly independent: dividing a relation by $fs^{m-b}$ gives $\sum_iP_i(y)v_i=0$ with $P_i\in k[y_1,\ldots,y_d]$, so all $P_i=0$, and all coefficients vanish by algebraic independence of the $y_i$. Hence for $m$ in the unbounded set of \eqref{apj:growth},
\[
                    a\binom{m-b+d}{d}\le C(m+1)^d .
\]
Letting $m\to\infty$ in that set with $a,b$ fixed gives $a\le d!\,C$, hence the bound (inseparable degree included). Since $k(y_1,\ldots,y_d,s_1,\ldots,s_r)\subseteq\operatorname{Frac}A'$, finiteness follows from \eqref{apj:label}.
\end{proof}

\subsection{Normalization and the completed local rings}\label{apj:normal}

\sectionopening{In this subsection, we normalize the projective image in the field of Section~\ref{apj:field} and identify the completed local rings at the prescribed points.}

A field is excellent, as is any localization of a finite type algebra over it, by \cite[Proposition~54.3(1) and Lemma~54.2, p.~138]{MoreAlg32}. In particular such a ring is quasi-excellent by Definition~54.1 there. It is Nagata by \cite[Lemma~54.5, p.~139]{MoreAlg32}. For a domain this implies finiteness of the integral closure in every finite extension of its fraction field, by applying \cite[Definitions~162.1(2), p.~446 and 161.1(2), p.~441]{ComAlg32} at the zero prime.

For a normal local ring of this class the maximal ideal completion is normal by \cite[Lemma~54.6, p.~139]{MoreAlg32}. These results will be used on finite type algebras over $k$ and their local rings.

Let $N$ be the integral closure of $A'$ in $L$. By Lemma~\ref{apj:degree} and the preceding facts $N$ is finite over $A'$, and $\operatorname{Frac}N=L$: if $a_nw^n+\cdots+a_0=0$ with $a_i\in A'$, $a_n\ne0$, then $a_nw$ is integral over $A'$. By transitivity $N$ is integrally closed (finitely many integral elements generate a finite module, reducing powers by their monic equations, and the adjugate identity gives monic equations for elements of a finite algebra).

We have $N\subset E[s_1^{\pm1},\ldots,s_r^{\pm1}]$, since this Laurent polynomial ring contains $A'$ and is integrally closed in $L$. Indeed it is a localization of $E[s_1,\ldots,s_r]$, a unique factorization domain by Gauss's lemma (products of primitive polynomials are primitive, by reduction modulo each prime divisor), and in a unique factorization domain a reduced fraction satisfying a monic equation has unit denominator.

The action $s_i\mapsto\lambda_is_i$ of $\lambda\in(k^\times)^r$ fixes $E$ and preserves $A'$, hence $N$. Each homogeneous component of $b\in N$ is a $k$-linear combination of the translates $\lambda\cdot b$: for the finitely many degrees $g$ of $b$ the functions $\lambda\mapsto\lambda^g$ on $(k^\times)^r$ are linearly independent ($k$ infinite), so their evaluation vectors span the coordinate space.

Thus $N=\bigoplus_{g\in G}N_g$. For $0\ne b\in N_g$ take the degree-$ng$ part of a monic relation $b^n+\sum_{j<n}a_jb^j=0$; since $b^n\ne0$, some $a_j$ ($j<n$) has nonzero component in $A'_{(n-j)g}$, so $g\ge0$ entrywise. Splitting a finite list of module generators gives homogeneous generators $b_i$. Hence $\dim_kN_g<\infty$ and $N_0=k$.

Each element of $N_g$ lies in $E\,s^{[g]}$, hence is a homogeneous fraction of $\mathcal F$; at $z$ it evaluates to an element of $\operatorname{Frac}R_z$, integral over $R_z$ by its homogeneous monic relation. Now $R_z$ is integrally closed. Directly: for $w=a/b$ integral choose $0\ne c\in R_z$ with $cw^n\in R_z$ for all $n\ge0$ (clear the denominators of a finite spanning list of powers), and take $q=p^e>\nu_z(c)$. In the unique expression
\[
                       c=\sum_{0\le\alpha_i<q}X^\alpha c_\alpha^q
\]
some $c_\alpha$ is a unit. Extracting the coefficient of $X^\alpha$, with $q$-th root, from $a^qc=b^q(cw^q)$ gives $ac_\alpha\in bR_z$, so $w\in R_z$. Hence $T_z$ extends to $\widetilde T_z:N\to R_z$, injective on each $N_g$ and independent of the presentation as a fraction, since the evaluation retaining multidegrees is injective.

For each coordinate product $s\ne0$ in $A'$ put $D_s=(N[1/s])_0$. We have
\[
                 N[1/s]=D_s[s_1^{\pm1},\ldots,s_r^{\pm1}]
\]
as a Laurent polynomial algebra by the grading, and $D_s$ is finite over $(A'[1/s])_0$, generated by the $b_i/s^{[\deg b_i]}$. Moreover $\operatorname{Frac}D_s=E$: if $f\in E$ and $0\ne d\in N$ with $fd\in N$, a nonzero component $d_{g'}$ gives $f=(fd)_{g'}/d_{g'}$, and both terms can be divided by $s^{[g']}$.

The ring $D_s$ is normal: an element of $E$ integral over $D_s$ lies in $N[1/s]$ (normality persists under localization, by clearing denominators in a monic equation) and has degree zero.

The spectra of these $D_s$ glue by localizing at ratios of coordinate products, giving an integral normal $X$ finite over $P$. All the nonempty charts have a common generic point. The rings $(A'[1/s])_0$ are quotients of the ordinary polynomial chart rings of $P$, and coordinate products vanishing in $A'$ give empty charts. The pullback lines $L_g$ have trivializations $s^{[g]}$.

Division by the trivializations $s^{[g]}$ gives $N_g\hookrightarrow H^0(X,L_g)$, injective as $N$ is a domain.

For projectivity choose $m_0>0$ with $m_0h\ge\deg b_i$ for all $i$. Then
\[
          N_{l m_0h}= A'_{(l-1)m_0 h}\,N_{m_0 h}\qquad(l\ge1),
\]
(span of products), by splitting each monomial multiplying some $b_i$. Thus $\bigoplus_{l\ge0}N_{lm_0h}$ is generated in degree one, and its projective scheme is covered by the opens $s^{m_0}\ne0$: for $l\gg0$ each monomial of multidegree $(l-1)m_0h$ has in every block a coordinate with exponent $\ge m_0$.
The rings on these opens are the $D_s$, by raising any denominator exponent to a multiple of $m_0$ with the same adjustment of its numerator. This identifies $X$ with that projective scheme and $L_{m_0 h}$ with the embedding line.

Each index $z$ defines a point $x_z\in X$ over $p_z$ by $f\mapsto\widetilde T_z(f)(0)$ on $D_s$, $s(p_z)\ne0$. If $p_z=p_{z'}$ then $x_z=x_{z'}$: for $f\in D_s$ and $c=\widetilde T_z(f)(0)$, either $f=c$ in $E$ or $\nu_z(\widetilde T_z(f)-c)>0$, hence $\nu_{z'}(\widetilde T_{z'}(f)-c)>0$ by order agreement for homogeneous fractions. Only equality of orders is used, not an identification of the variables.

\begin{lemma}\label{apj:local}
At $x_z$ evaluation induces an isomorphism
\[
                      \widehat{\mathcal O}_{X,x_z}\simeq R_z .
\]
In particular $X$ is smooth there, and the maximal ideal from $P$ generates the maximal ideal of $\mathcal O_{X,x_z}$.
\end{lemma}

\begin{proof}
Let $\mathcal O=\mathcal O_{X,x_z}=(D_s)_{x_z}$ with maximal ideal $\mathfrak m_{\mathcal O}$. Evaluation $\mathcal O\to R_z$ is local, and $\widehat{\mathcal O}\to R_z$ is surjective since the centred ratios of Lemma~\ref{apj:degree} are parameters of $R_z$. The ring $\mathcal O$ is normal, essentially of finite type over $k$, and $\dim\mathcal O=d$ by Lemma~\ref{apj:degree} and \cite[Lemma~116.1, p.~276]{ComAlg32} applied to $D_s$.

The completion $\widehat{\mathcal O}$ is noetherian by \cite[Lemma~97.6, p.~228]{ComAlg32} and normal by the excellence result above, hence a domain. Moreover $\dim\widehat{\mathcal O}\le d$: by \cite[Proposition~60.9(1),(3), pp.~142--143]{ComAlg32} $\mathcal O$ has an ideal of definition with $d$ generators, which extends to one of $\widehat{\mathcal O}$ (it contains a power of $\mathfrak m_{\mathcal O}$), and the same reference bounds the dimension.
Also $\mathcal O/\mathfrak m_{\mathcal O}^n\simeq\widehat{\mathcal O}/\mathfrak m_{\mathcal O}^n\widehat{\mathcal O}$ by the finite generating list argument at the end of Lemma~\ref{api:test}. As $R_z$ has the prime chain $0\subsetneq(X_1)\subsetneq\cdots\subsetneq(X_1,\ldots,X_d)$, a nonzero kernel of $\widehat{\mathcal O}\to R_z$ would give a chain of length $d+1$ in $\widehat{\mathcal O}$, a contradiction.

Hence $\widehat{\mathcal O}\simeq R_z$, so $\dim_k\mathfrak m_{\mathcal O}/\mathfrak m_{\mathcal O}^2=d$ and $\mathcal O$ is regular. Smoothness on a neighbourhood follows from \cite[Lemma~140.2(1),(4), p.~375]{ComAlg32} for the finite type algebra $D_s$ over the algebraically closed field $k$. Finally the centred ratios already span that cotangent space, giving the maximal ideal assertion by Nakayama's lemma.
\end{proof}

\subsection{Selecting the points by finitely many coefficients}\label{apj:branch}

\sectionopening{In this subsection, we prove that the points selected in Section~\ref{apj:normal} form a closed support by comparing finitely many coefficients in families.}

It remains to prove that the $x_z$ are the closed points of a closed subset of $X$; this is not automatic, since $\pi^{-1}(p_z)$ may contain other points.

Let $\Spc D$ be a reduced finite type parameter chart with series $T_D$ as in (iii). Every $v\in F_g$ has a unique $v_D\in D[[X_1,\ldots,X_d]]$ specializing to $v_z$ at each closed point over $z$. Modulo $(X_1,\ldots,X_d)^n$: the opens $U_t=\{T_D(t)(0)\ne0\}$, for the denominators $t$ of \eqref{apj:approx} at precision $n$, cover $\Spc D$ (check on closed points), and on $U_t$ put $v_D\equiv T_D(u)/T_D(t)$. These agree on overlaps since their coefficients agree at all closed points by \eqref{apj:approx} and $D$ is reduced. The same argument gives compatibility in $n$, uniqueness, and independence of a choice of indices with identical series.

In particular $T_D(t)v_D\equiv T_D(u)\bmod(X_1,\ldots,X_d)^n$ over $D$ for \emph{each} pair $(t,u)$ in \eqref{apj:approx}, also off $U_t$.

Choose homogeneous $0\ne c\in\mathcal F$ with $cN\subseteq\mathcal F$: write each $b_i$ as a homogeneous fraction of $\mathcal F$ and let $c$ be the product of the denominators (using $A'\subseteq\mathcal F$). By (iv), extended to all degrees, $c_z\ne0$ for all $z$.

Hence the opens where some coefficient of $c_D$ is nonzero cover each parameter chart. Taking finite subcovers over the finite atlas, choose a power $q$ of $p$ larger than every total degree used; then $\nu_z(c_z)<q$ at every closed parameter.

For a projective parameter scheme $Y$ in (iii), form the fibre product $Y\times_P X$. Restrict to one of the affine parameter charts and an open where the coordinate product $s$ is nonzero. For $g_i=\deg b_i$ use the regular functions
\[
                V_i=(b_i/s^{[g_i]})\ T_D(s^{[g_i]})(0)
\]
on this part of the fibre product. The two factors are from the second and first projections, respectively. Impose the finitely many equations
\begin{equation}\label{apj:select}
            [X^\alpha](c b_i^q)_D
                          =V_i^q[X^\alpha]c_D\qquad(|\alpha|<q,\ \text{all }i) .
\end{equation}
Here $[X^\alpha]$ is the coefficient of $X^\alpha$; the left sides are regular since $cb_i^q\in\mathcal F$. At a closed parameter over $z$ the point $x_z$ satisfies \eqref{apj:select}, since
\[
       (cb_i^q)_z=c_z\widetilde T_z(b_i)^q,\qquad
       \widetilde T_z(b_i)^q\equiv\widetilde T_z(b_i)(0)^q\bmod\mathfrak m_z^q .
\]
Conversely $[X^\alpha]c_z\ne0$ for some $|\alpha|<q$, so \eqref{apj:select} determines each $V_i^q$, hence each $V_i$. As the ratios of the $b_i$ generate $D_s$ over the base chart ring, $x_z$ is the only point over this closed parameter.

In fact the zero scheme $W$ of \eqref{apj:select} on that open is, as a scheme, the graph of a morphism to $X$. Indeed $W$ is finite over the open, and its fibre over a closed parameter is the single point $x_z$ (other points of $\pi^{-1}(p_z)$ are excluded by \eqref{apj:select}), with local ring a quotient of that of $\pi^{-1}(p_z)$ at $x_z$, which is $k$ by the maximal ideal assertion of Lemma~\ref{apj:local}. By Nakayama's lemma $1$ generates the finite algebra of $W$ at each such point, so the map from the base algebra is surjective (check the cokernel at closed points), and injective by reducedness of the base and surjectivity on points. The resulting maps to $X$ agree on overlaps by checking on closed points and separatedness.

The images of these graphs in $X$ are closed since the parameter schemes are projective. Let $Z$ be their union with reduced structure. By (iii) the closed points of $Z$ are exactly the $x_z$ (each nonempty fibre over a closed point has a closed point), and the smooth opens of Lemma~\ref{apj:local} cover $Z$. This holds even if $c_z(0)=0$ for all $z$.

Let $Y'\subseteq X$ be a closed subscheme supported on $Z$, possibly nonreduced. Then $Y'\to P$ is finite, and over a closed point of its image the finite algebra over the local base is local with residue field $k$ (the selected point is unique) and maximal ideal generated from the base (Lemma~\ref{apj:local}); so its fibre is $k$. By Nakayama's lemma $1$ generates this finite module, so the cokernel of the ring map vanishes at every closed point, hence everywhere. Thus $Y'\to P$ is a closed immersion.

\subsection{All thickenings and one denominator}\label{apj:scalar}

\sectionopening{In this subsection, we complete the proof of Theorem~\ref{apj:main} by comparing sections on all thickenings of $Z$ and clearing denominators in each degree.}

\begin{proof}[Conclusion of the proof of Theorem~\ref{apj:main}]
Let $I$ be the ideal of $Z$ and $Y_n=V(I^n)\subseteq X$. For $v=(v_n)\in\mathcal H_Z(L_g,k)$ define its expansion at $x_z$: with $s(p_z)\ne0$ write $v_n=f_ns^{[g]}$, map $f_n$ to $R_z/I^nR_z$ by Lemma~\ref{apj:local}, and multiply by $T_z(s^{[g]})$.

The answers are independent of the trivialization and define a series $v_z$, since $I^n R_z\subseteq\mathfrak m_z^n$ and $R_z$ is complete. The series agrees with each prescribed quotient modulo $I^n R_z$ since the latter ideal is closed by \eqref{aph:sep} on the quotient. The expansions determine $v$, by contracting these ideals back to the local rings at all closed points of each $Y_n$ as in the proof of Theorem~\ref{api:flag}.

Since $Y_n\to P$ is a closed immersion, on $\{s\ne0\}$ the function $v_n/s^{[g]}$ is a polynomial in the block ratios; clearing their denominators and the negative exponents of $s^{[g]}$ gives $b$ and $u\in A_{g+bh}$ with $s^bv_n-u=0$ on $Y_n\cap\{s\ne0\}$. Then $s^l(s^bv_n-u)=0$ on $Y_n$ for some $l$ (finitely many affine trivializations), so $(t,u)=(s^{b+l},s^lu)$ satisfies \eqref{apj:approx} at precision $n$ for \emph{all} indices, with $T_z(t)(0)\ne0$ at the chosen $z$. Hence the expansions lie in $F_g$.

Conversely let $v\in F_g\subseteq L=\operatorname{Frac}N$. Then $v=u/t$ with $u\in N_{g+g'}$, $0\ne t\in N_{g'}$ (project a cleared equality to the degree $g'$ of a nonzero component of the denominator, and to $g+g'$ for the numerator), a rational section of $L_g$. In the trivializations at $x_z$ the numerator is divisible by the denominator in $R_z$, since
\[
                         \widetilde T_z(u)=\widetilde T_z(t)v_z .
\]
Divisibility by this principal ideal contracts to the local ring by \eqref{aph:sep}, even if the denominator has zero constant. The rational section is therefore regular on an open containing every $x_z$, hence on a neighbourhood of $Z$. Its formal restriction has the prescribed expansions, by cancellation of the nonzero denominator series in the domain $R_z$.

Conversely a rational section regular near $Z$ is determined by its formal restriction, since vanishing to all orders at a single $x_z$ implies vanishing in its local ring and $X$ is integral. This proves \eqref{apj:ordinary} with its compatibility with products. In particular all elements of $N_g$ give tuples in $F_g$ as claimed.

Let $x\in Z$, $s(x)\ne0$, and $v$ a basis vector of $F_g$. Then $v/s^{[g]}\in(D_s)_x$, say $v/s^{[g]}=a/b$ with $a,b\in D_s$, $b(x)\ne0$. For $l\gg0$,
\[
             a s^l s^{[g]}\in N_{g+lh},\qquad b s^l\in N_{lh}
\]
since $D_s=(N[1/s])_0$; so $bs^l$ is a homogeneous denominator of $v$ with $(bs^l)(x)\ne0$. The product of these denominators over a basis, times $s$ if needed to make $l>0$, gives \eqref{apj:den}, products being taken on the whole formal completion by \eqref{apj:ordinary}. Finally, if $Z=Z_1\sqcup Z_2$ with $Z_1,Z_2$ nonempty and closed, the sections equal to $0$ on $Z_1$ and $1$ on $Z_2$ in each thickening give an idempotent of $F_0=k$ other than $0,1$, a contradiction.
\end{proof}

\begin{corollary}\label{apj:use}
Take the systems in Section~\ref{api:equations}, including the individual subset entries in \eqref{api:added}. Suppose they have the properties (i)--(iv) of Section~\ref{apj:setup} with the constants identifying exactly the prescribed orbits of closed galleries. Require the bounded families of \eqref{api:compat} to give morphisms to the product of blocks and the hypotheses of Section~\ref{api:pair} and Lemma~\ref{api:num}.

If all letters occur, then for an action as in Corollary~\ref{api:row} we obtain on the resulting model the operators of Corollary~\ref{aph:alglift}, with the algebraic entries of $\mathcal A$ in the homogeneous ring $N$ tensored by the coefficient algebra.
\end{corollary}

\begin{proof}
Take $X,Z$ from Theorem~\ref{apj:main}. The projected closed point correspondence is bijective on $Z$ and $Z\to P$ is a closed immersion. The maps from the reduced towers therefore factor through $Z$ by checking on closed points. Lemma~\ref{apj:local} supplies the series isomorphisms. In comparing projective blocks use a unit coordinate per block to choose the local trivialization; its evaluated series in $R_z$ is a unit, so the prescribed entries agree up to the common block units required in Theorem~\ref{api:flag}. The surjection \eqref{api:localmap} used here is the one induced by $Z\subset X$. We need no prior identification of its kernel. Apply Theorem~\ref{api:flag} and Corollary~\ref{api:row}.

Use the embedding line $L_{m_0h}$ for Lemma~\ref{aph:basis}. In that proof one may take $t_0$ to be a polynomial in its embedding coordinates, hence $t$ belongs to $N$. In Theorem~\ref{aph:surf} the normalizing form can be chosen as a scalar multiple of a monomial in the chosen coordinates in its positive multidegree by matching its value at $x_*$. Thus $b$ of Theorem~\ref{aph:den} can also be taken in $N$.

Equation~\eqref{apj:den} in degree $6B$ gives the scalar multiplier $s$ of Corollary~\ref{aph:alglift}, of degree $lh$. In its proof take $E=\operatorname{im}(N_{lh+6B}\to D_0^\vee)$, with representatives in $N_{lh+6B}$; this suffices since $s\lambda H(v)\in E$ for every linear functional $\lambda$ by \eqref{apj:den}.
\end{proof}

The application requires the cut systems and verification of the series hypotheses, including \eqref{apj:growth}. We make the reduction to transforming sections precise in Theorem~\ref{apj:rules}. A point-separating projective map of the reduced support alone would give no control of the dimension of the resulting field.

\subsection{Substitution to arbitrary finite precision}\label{apj:transfer}

\sectionopening{In this subsection, we extend the substitution identities for homogeneous coordinates to the simultaneous approximations of Section~\ref{apj:setup} at every finite precision.}

Here and below we work before the construction of $X$. Use Section~\ref{apj:setup} up to and including \eqref{apj:approx}, with none of (i)--(iv) assumed unless stated. Fix a weight homomorphism $e:G\to\Z^d$ and a power $Q>1$ of $p$. In the application to \eqref{api:added} this extends \eqref{api:weight} by giving the additional block the weight there.

A parameter chart is a reduced affine scheme of finite type $\Spc D$ with series $T_D$ specializing to the prescribed series of some $z\in\mathcal Z$ at each closed point. It need not be part of the cover in (iii). The interpolation $v_D$ in Section~\ref{apj:branch} uses only \eqref{apj:approx}, so it is available for every such chart and respects restriction to reduced closed subschemes. Let $\mathfrak a$ be the maximal ideal of a closed point of this chart. Put
\[
                B=\widehat{D_{\mathfrak a}}[[X_1,\ldots,X_d]],
                      \qquad\mathfrak n=\mathfrak a B+(X_1,\ldots,X_d).
\]
We include $D=k$, the chart of a single index. Call a comparison from the chart at $\mathfrak a$ to an index $z$ of precision $n\ge1$ a choice in $B/\mathfrak n^n$ of $Y_i\in\mathfrak n/\mathfrak n^n$ and units $u_i$ satisfying for every block coordinate $a$
\begin{equation}\label{apj:comp}
              T_z(a)(Y)^Q=u^{e(\deg a)}\, T_D(a)^Q,\qquad
                         u^\lambda=\prod_i u_i^{\lambda_i}.
\end{equation}
Such comparisons will be required at arbitrarily high precision $n$, with choices depending on $n$. Modulo $\mathfrak n$, \eqref{apj:comp} shows that the centre projects to $p_z$, since $c\mapsto c^Q$ is injective on $k$.

\begin{lemma}\label{apj:law}
The same choices in any comparison of precision $n$ give
\begin{equation}\label{apj:tuple}
                       v_z(Y)^Q=u^{e(g)} v_D^Q
                \quad\text{in } B/\mathfrak n^n,\qquad v\in F_g .
\end{equation}
Suppose the parameter schemes in (iii) have connected union of images in $P$. Suppose further that the following comparisons exist to arbitrarily high precision.
\begin{enumerate}[label=(\alph*)]
\item There are comparisons in both directions for indices over the same projected point.
\item For each closed point in each affine chart of (iii), there is a comparison to an index over its projected point.
\end{enumerate}
Then (ii) and the vanishing assertion of (iv) hold, the latter in every degree.
\end{lemma}

\begin{proof}
By additivity of $Q$-th powers and of $e$, \eqref{apj:comp} holds for all homogeneous $a\in A$. Take $(t,u')$ as in \eqref{apj:approx} for $v$ at $z$ and precision $n$, with $\deg t=b$. Then
\[
 \begin{aligned}
 T_z(t)(Y)^Q v_z(Y)^Q
    &=T_z(u')(Y)^Q=u^{e(b+g)}T_D(u')^Q\\
    &=u^{e(b+g)}T_D(t)^Q v_D^Q
       =T_z(t)(Y)^Q u^{e(g)} v_D^Q
 \end{aligned}
\]
in $B/\mathfrak n^n$, using $Y_i\in\mathfrak n$ and the interpolated congruence $T_D(t)v_D\equiv T_D(u')$ over $D$. Cancelling the unit $T_z(t)(Y)^Q$ gives \eqref{apj:tuple}.

For a comparison from an index $y$ to an index $z$: substitution of $Y\in\mathfrak n$ does not decrease total order and $u$ is a unit, so \eqref{apj:tuple} gives $\min(n,Q\nu_y(v_y))\ge\min(n,Q\nu_z(v_z))$; letting $n\to\infty$, $\nu_y(v_y)\ge\nu_z(v_z)$. By (a) in both directions this gives (ii) and order agreement for tuples.

Suppose $v_z=0$ at the index $z$ of (b). Then $v_D^Q\in\bigcap_n\mathfrak n^n=0$ in $B$ by \eqref{apj:tuple}. For each irreducible component through that closed point, with coordinate domain $D'$, the map $D'[[X_1,\ldots,X_d]]\to\widehat{D'_{\mathfrak a}}[[X_1,\ldots,X_d]]$ is injective (localization in a domain and \eqref{aph:sep}). Hence $v_{D'}^Q=0$, so $v_{D'}=0$ on the whole component. Smoothness of the parameter schemes is not needed.

On any irreducible component of a projective parameter scheme, the affine pieces meeting it have nonempty mutual intersections containing closed points. By (a) the vanishing therefore propagates over that component, even with different choices of the representing indices. The images of the finitely many projective components are closed, with connected intersection graph by the connectedness hypothesis. Again use (a) at closed points of their intersections. Since they cover all the $p_z$, the vanishing assertion follows.
\end{proof}

For the galleries, if the morphisms from the projective towers in (iii) are the bounded maps to the blocks of Lemma~\ref{api:blocks}, and all letters occur, the required connectedness follows from Section~\ref{api:lifts} applied to $Z_{\rm gal}$. Indeed the image with its reduced structure and $Z_{\rm gal}$ have the same underlying space by the common tower argument of Section~\ref{api:balls} when the blocks distinguish the prescribed orbits. This argument precedes the choice of any ambient $X$.

\begin{lemma}\label{apj:coherent}
Let $B=k[[t_1,\ldots,t_l]]$ and let an arbitrary collection of identities of series involve unknown series, specified units and substitutions by unknown series of zero constant term. Allow addition, multiplication and inversion of units and prescription of constants. Suppose every finite list of the identities can be solved modulo every power of the maximal ideal, with the indicated conditions on constants and units. Then the identities admit an exact simultaneous solution in $K[[t_1,\ldots,t_l]]$ for some field extension $K/k$.
\end{lemma}

\begin{proof}
Use one indeterminate per unknown coefficient, replacing the indicated constants by their prescribed values. Use additional series for inverses of units, adjoining the product equations with right hand side one. Every coefficient equation is polynomial in finitely many indeterminates, since substitutions into series use zero constant terms. The ideal of all these equations in the polynomial ring is proper.

Indeed an expression for $1$ involves finitely many coefficient equations, which have a solution through their highest order. Let $K$ be the residue field of a maximal ideal containing the ideal; the images of the indeterminates solve all equations.
\end{proof}

In particular for $B$ of this form the comparisons of Lemma~\ref{apj:law} may be used in an exact calculation over an extension, together with any extra identities verified for the same choices at finite precision. This includes \eqref{apj:tuple}, by that lemma. We use this only to deduce identities and orders of polynomials over $k$, and do not require compatible comparisons over $k$ itself.

\subsection{The panel comparisons}\label{apj:lines}

\sectionopening{In this subsection, we compare the orders of vanishing along panel families to prove the dimension bound required in Theorem~\ref{apj:main}.}

The growth estimate needs only few families. Continue with the matrix $M$ in Section~\ref{api:weights}. Set
\[
                   K_0=Q(Q-1),\qquad r(c)=c-c^Q .
\]
Here $r(c)$ is a polynomial and the earlier integer $r$ still counts blocks. Choose a nonempty collection of distinguished indices $z_o$, called stationary, with only finitely many different projections. The index $o$ includes the choice of chamber representative. Assume for each $o$ and step $j$ a chart over $D=k[c]$, giving indices $z_{o,j}(c)$ at closed parameters. At zero it gives the series at $z_o$, and at each $c_0\in\F_Q$ it gives those of a stationary index. Put
\[
                 m_i(c,X)= X_i+\mathbf 1_{i=j} r(c) .
\]
For these charts require comparisons \eqref{apj:comp} to arbitrarily high precision $n$ with the following additional equations at the same precision.
\begin{enumerate}[label=(\alph*)]
\item At $c=c_0+t$ for $c_0\in\F_Q$, compare to the stationary index at $c_0$, over $B=k[[t,X_1,\ldots,X_d]]$. Require
\begin{equation}\label{apj:station}
          Y_i^{K_0}=m_i(c_0+t,X)^{K_0}\prod_l u_l^{-M_{il}}
                         \qquad(1\le i\le d).
\end{equation}
\item For each $o,j$ there is one opposite representative $o'$ such that for each $c\in k^\times$ with $r(c)\ne0$, the index $z_{o,j}(c)$ compares to $z_{o',j}(-1/c)$ over $B=k[[X_1,\ldots,X_d]]$. Require
\begin{equation}\label{apj:other}
         m_i(-1/c,Y)^{K_0}=m_i(c,X)^{K_0}\prod_l u_l^{-M_{il}},
                \qquad u_i(0)=1\ \ (i\ne j).
\end{equation}
\end{enumerate}

At a rational chamber representative $o$ the constant gallery is stationary. For a panel of type $s_j$ let $L(c)$ denote its lower rank-one unipotent. Put the chambers before the chosen step on the line $[1:c^Q]$ in that panel, and those from the end of the step on the line $[1:c]$. This gives the prescribed closing, and the step has representative $L(c-c^Q)$.

In a presentation with multiplicative lifts $[c]$ and $\sigma([c])=[c]^Q$, take terminal representative $o L([c])$, initial discrepancy $1$ and panel representative $L([c]-[c]^Q)$ with identities elsewhere. The product with $\sigma(o L([c]))$ is $oL([c])$ already before reduction. This uses subtraction in the ring of lifts. After the right lower deformations the move scalars are the indicated $m_i(c,X)$.

For $c_0\in\F_Q$ the panel representative is the identity. Take $o'=o n_{s_j}$, using the matrix in Section~\ref{sec:panel}. The two first-column lines for $-1/c$ transform into the two lines just displayed, since that matrix sends $[1:-1/c]$ to $[1:c]$. The Frobenius relation uses the same matrix, including in characteristic two. Thus the two indices in (b) represent the same ordered chambers. Only finitely many stationary chamber classes occur, by the final assertion of Section~\ref{sec:balls}.

Here the initial factors have $\tau=\tau^{\prime}=1$, so $t_0=t_d^Q$, which need not equal one. Hence \eqref{api:changerule} gives exactly \eqref{apj:station} and the power equations of \eqref{apj:other} by the calculation for $D_i$. For the constants $u_i(0)$ in (b), the same first-column law must preserve the top entry at a stay. If the top and bottom entries in the powered comparison change by a triangular matrix with first diagonal entry $1$, followed by the multiplier $u_i$, then evaluation at the column $(1,0)^{\mathsf t}$ on both sides gives the additional normalization $u_i(0)=1$.

These computations motivate the conditions imposed on a proposed comparison; they do not prove existence of comparisons for deformations from equivalence of two closed lists alone.

\begin{theorem}\label{apj:ord}
Assume the hypotheses of Lemma~\ref{apj:law} giving order agreement and propagation, and both panel comparisons above. Let $b>2d\max_{i,l}|p_{il}|$ be an integer with $Q\ge b^d$. For every nonzero $v\in F_g$ there is a stationary index $z_o$ with
\begin{equation}\label{apj:order}
     \nu_{z_o}(v_{z_o})\ \le\
           2d(1-Q^{-1})\max_{1\le i\le d} b^{d-i}|e(g)_i| .
\end{equation}
In particular \eqref{apj:growth} holds for every $m\ge0$ with one $C$. The hypotheses (ii) and (iv) of Theorem~\ref{apj:main} are thereby verified.
\end{theorem}

\begin{proof}
Use $E_i=e(g)_i$ in this proof, and let $\mathcal A$ be the union over \emph{all} stationary representatives of the exponent supports of $v_{z_o}^Q$. It is nonempty by propagation. Write $H_i=b^{d-i}$. Choose $\gamma\in\mathcal A$ of minimum total degree and $j$ maximizing $H_j\gamma_j$. In the set of $\alpha\in\mathcal A$ with $\alpha_i\le\gamma_i$ for $i\ne j$, choose $\beta$ minimizing the pair
\[
                        \left(\sum_{i\ne j}\alpha_i,\alpha_j\right)
\]
lexicographically. We have $\beta_j\ge\gamma_j$ by minimality of the total degree of $\gamma$. Hence
\begin{equation}\label{apj:lead}
 \begin{aligned}
                  H_i\beta_i&\le H_j\beta_j,\\
 \alpha\in\mathcal A,\quad \alpha_i\le\beta_i\ (i\ne j)
                &\quad\Longrightarrow\quad \alpha\ge\beta
                       \quad\text{coordinatewise}.
 \end{aligned}
\end{equation}
Indeed a smaller transverse entry would decrease the first quantity in the pair and, upon equality in all those entries, a smaller $j$-th entry would decrease the second.

Let $o$ attain $\beta$, so that the coefficient at $\beta$ in $v_{z_o}^Q$ is nonzero. Write $v_{o,j}(c,X)$ for the interpolated series of the panel chart and $\widehat\beta$ for $\beta$ with entry $j$ replaced by zero. For this and any other representative put
\[
                 P_o(c)=[X^{\widehat\beta}] v_{o,j}(c,X)^Q
                         \ \in k[c].
\]
Use Lemma~\ref{apj:coherent} with \eqref{apj:station} and \eqref{apj:tuple} at $c_0\in\F_Q$. Over the resulting extension field,
\[
                Y_i=X_i W_i\ \ (i\ne j),\qquad
                Y_j=(t-t^Q+X_j)W_j
\]
with units $W_i$. Indeed each displayed factor is prime as its quotient ring is a series ring. Reduce the power equation modulo the factor, divide out its $K_0$-th power and use that a series with a unit power is a unit.

Consider the quotient modulo $(X_i^{\beta_i+1}:i\ne j)$, retaining \emph{all} powers of $X_j$. At the stationary index $z$ at $c_0$, \eqref{apj:lead} gives
\[
                      v_z^Q\equiv
                  X^{\widehat\beta} X_j^{\beta_j} H(X_j)
\]
for some $H$, possibly zero. The substitution preserves this ideal. By \eqref{apj:tuple},
\[
 P_o(c_0+t)=\left(u^{-E}\prod_{i\ne j}W_i^{\beta_i}\right)_{X=0}
                 Y_j(t,0)^{\beta_j}H(Y_j(t,0)).
\]
Since $\operatorname{ord}_tY_j(t,0)=1$, $P_o$ vanishes to order $\ge\beta_j$ at each $c_0\in\F_Q$, with equality at $c_0=0$, where $H(0)\ne0$. Thus $P_o\ne0$ and $\deg P_o\ge Q\beta_j$. For \emph{every} representative the same calculation about $c_0=0$ before setting $X_j=0$ gives zero for each coefficient with transverse index bounded by $\widehat\beta$ and different from it.

These coefficients, taken one power of $X_j$ at a time, vanish identically as polynomials in $c$ by injection into the series ring in $t$.

Now take $c\ne0$ with $r(c)\ne0$ and use Lemma~\ref{apj:coherent} for \eqref{apj:other} and \eqref{apj:tuple}. Again $Y_i=X_iW_i$ for $i\ne j$. Put $\xi=u_j(0)$ and $w_i=W_i(0)$. Using $M_{jj}=Q+1$ gives
\[
               w_i^{K_0}=\xi^{-M_{ij}}\ \ (i\ne j),\qquad
                \xi^{Q+1}r(-1/c)^{K_0}=r(c)^{K_0}.
\]
Thus $\xi^{Q+1}=c^{K_0(Q+1)}$ since $r(-1/c)=r(c)/c^{Q+1}$. By the transverse vanishing for the opposite representative and $Y_j(0)=0$, only the term of index $\widehat\beta$ on that side contributes to the indicated coefficient after substitution. Hence
\[
        P_o(c)=\xi^{-E_j}\prod_{i\ne j} w_i^{\beta_i}P_{o'}(-1/c).
\]
Let $T=K_0(Q+1)$ and $D=K_0 E_j+\sum_{i\ne j} M_{ij}\beta_i$. Then
\[
                    P_o(c)^T=c^{-DT}P_{o'}(-1/c)^T.
\]
Both sides lie in $k$ for each such $c$, although the extension field depends on $c$. As $o'$ is fixed and only finitely many $c$ are excluded, this is an identity in $k[c^{\pm1}]$. The right side has degree $\le-DT$, so $\deg P_o\ge Q\beta_j$ gives
\begin{equation}\label{apj:column}
                   Q\beta_j+\sum_{i\ne j} M_{ij}\beta_i
                                \le -K_0 E_j .
\end{equation}

By \eqref{apj:lead}, $\beta_i\le\beta_j/b$ for $i<j$ and $\beta_i\le b^{d-1}\beta_j\le Q\beta_j/b$ for $i>j$. Thus, with $B_*=\max_{i,l}|p_{il}|$ and $b>2dB_*$,
\[
   \sum_{i\ne j}|M_{ij}|\beta_i\le(d-1)B_*Q\beta_j/b\le Q\beta_j/2 ,
\]
so the left side of \eqref{apj:column} is at least $Q\beta_j/2$, and $\beta_j\le2K_0|E_j|/Q=2(Q-1)|E_j|$. Since
\[
                 \nu_{z_o}(v_{z_o})\le |\beta|/Q\le d H_j\beta_j/Q ,
\]
this proves \eqref{apj:order}.

Let $z_1,\ldots,z_s$ be stationary indices representing all their projections; by order agreement for tuples \eqref{apj:order} holds at one of them. With the integer $C_h=\lceil2d\max_i b^{d-i}|e(h)_i|\rceil$ and $e(mh)=me(h)$, the map $v\mapsto(v_{z_\kappa}\bmod\mathfrak m_{z_\kappa}^{mC_h+1})_{\kappa\le s}$ is injective on $F_{mh}$, so
\[
       \dim_kF_{mh}\le s\binom{mC_h+d}{d},
\]
which gives \eqref{apj:growth}.
\end{proof}

\subsection{One set of denominators in all degrees}\label{apj:uniform}

\sectionopening{In this subsection, we strengthen Theorem~\ref{apj:main} by choosing finitely many denominators whose powers suffice in every multidegree.}

We strengthen \eqref{apj:den}. The argument uses Frobenius extraction as in Appendix~\ref{aph:denom}, here in the graded field of the model.

\begin{proposition}\label{apj:oneopen}
Under the hypotheses of Theorem~\ref{apj:main} there are integers $D,C'>0$ and finitely many nonzero $w_i\in N_{Dh}$ whose nonvanishing loci cover $Z$ such that, for every $g\in G$,
\begin{equation}\label{apj:linear}
               w_i^{M(g)} F_g \ \subseteq\ N_{g+M(g)Dh},
                  \qquad M(g)=C'(1+\max_j |g_j|).
\end{equation}
Consequently all the spaces in \eqref{apj:ordinary} are given by regular sections on a \emph{single} open neighbourhood of $Z$ in $X$.
\end{proposition}

\begin{proof}
Fix $x=x_z$ and the $s_i,s,y_j,Y_j$ of Lemma~\ref{apj:degree} at that index. In $E$ the $p^d$ elements $y^\alpha$ with $0\le\alpha_i<p$ form a basis over $E^p$. Indeed they are independent after passage to $\operatorname{Frac} R_z$ over its $p$-th powers by clearing denominators and grouping the monomials in the parameters $y_i$ by exponents modulo $p$. To count the degree, use
\[
                 [E^p:k(y^p)]=[E:k(y)]<\infty,
                     \qquad [k(y):k(y^p)]=p^d .
\]
The first holds since Frobenius $E\to E^p$ is an isomorphism and $k=k^p$; the second since the same monomials form a basis of $k[y]$ over $k[y^p]$. Hence $[E:E^p]=p^d$, with no separability hypothesis on $E/k(y)$.

Write $f=\sum_\alpha y^\alpha \kappa_\alpha(f)^p$ for $f\in E$. Then $f\in\mathcal O_{X,x}\Rightarrow\kappa_\alpha(f)\in\mathcal O_{X,x}$ for all $\alpha$: in $R_z$ the expansion of $f$ in the parameters gives such a decomposition with coefficients in $R_z$, equal to the $\kappa_\alpha(f)$ by the independence just proved, and $\operatorname{Frac}\mathcal O_{X,x}\cap R_z=\mathcal O_{X,x}$ by contraction of the denominator ideal as in Section~\ref{apj:scalar}.

On homogeneous fractions define additive operations in each degree by
\[
      \phi_\alpha(s^{[g]} f)=
       \begin{cases}
           s^{[g/p]}\kappa_\alpha(f)&g\in pG,\\
           0&g\notin pG .
       \end{cases}
\]
Here $f\in E$. They satisfy $\phi_\alpha(a^p v)=a\phi_\alpha(v)$ for homogeneous $a,v$. There is one $u\in N_{lh}$, with $l\ge1$ and $u(x)\ne0$, such that
\begin{equation}\label{apj:extract}
                  u\phi_\alpha(v)\in N
                      \qquad\text{for all homogeneous }v\in N
                           \text{ and all }\alpha .
\end{equation}
Indeed, let $\mu$ range over the finitely many monomials with exponents $<p$ in fixed homogeneous algebra generators of $N$. Every homogeneous $v\in N$ is a sum $\sum_\mu\mu\,a_\mu^p$ with $a_\mu\in N$ homogeneous, so $\phi_\alpha(v)=\sum_\mu a_\mu\phi_\alpha(\mu)$. The fractions $\phi_\alpha(\mu)$ in their trivializations lie in $\mathcal O_{X,x}$ by the preceding paragraph; multiplying the denominators given at $x$ by the last construction of Section~\ref{apj:scalar} gives $u$ in \eqref{apj:extract}.

One denominator suffices even for iterated extraction. For homogeneous terms we have
\[
        \phi_\alpha(u^{-2}N)\subseteq \phi_\alpha(u^{-p}N)
                    =u^{-1}\phi_\alpha(N)\subseteq u^{-2}N.
\]
Here the first inclusion uses $p\ge2$. For $q=p^j$ and $0\le\beta_i<q$, let $\phi_{\beta,q}$ be the successive application of these operations using the base $p$ digits of $\beta$, starting with the least significant digit in each coordinate. For $q=1$ this is the identity. We obtain
\begin{equation}\label{apj:allpowers}
     u^2\phi_{\beta,q}(N)\subseteq N,\qquad
     w=\sum_\beta y^\beta\phi_{\beta,q}(w)^q
                          \quad(\deg w\in qG),
\end{equation}
where the first assertion is on homogeneous terms and the second on homogeneous fractions. For the second assertion expand the fraction at the first digit, then expand each coefficient and take its $p$-th power. This multiplies all the new exponents by $p$, giving precisely the stated digit rule by induction. The composite takes $q$-th powers of homogeneous multipliers outside as the original multipliers.

For $w\in F_{qh}$ set $w_\beta=u^2\phi_{\beta,q}(w)$. Then $w_\beta\in F_{(1+2l)h}$: at any $x'\in Z$ take $t$ as in \eqref{apj:den} for $F_{qh}$ there. Then $t^q w\in N$ and
\[
                     w_\beta=\frac{u^2\phi_{\beta,q}(t^q w)}{t}
\]
is regular at $x'$ by \eqref{apj:allpowers}, and \eqref{apj:ordinary} applies. Let $c$ be given by \eqref{apj:den} at $x$ for the fixed space $F_{(1+2l)h}$. Then for all $q$
\[
          (s^d u^2 c)^q w
                 =\sum_\beta (s^{dq} y^\beta)(c w_\beta)^q \in N ,
\]
since $|\beta|\le d(q-1)$ and $y_i=Y_i/s$.

Given $v\in F_g$, take $q$ the least $p$-power at least $\max(1,\max_i|g_i|)$. Apply the last identity to $w=s^{[qh-g]}v$ and multiply by $s^{[qh+g]}$. Both monomials have nonnegative exponents. This gives
\[
                         (s^{d+2}u^2 c)^q v\in N .
\]
Here $(s^{d+2}u^2c)(x)\ne0$. Take a finite subcover of $Z$ from these opens and raise the forms to positive powers so that their diagonal degrees agree. Since $q\le p(1+\max_i|g_i|)$ and increasing a power only multiplies by a further form in $N$, this proves \eqref{apj:linear} with $C'=p$. Hence each $v\in F_g$ is a regular section on the union $U$ of these opens (the quotients agree as rational sections), and conversely regular sections on $U$ lie in $F_g$ by \eqref{apj:ordinary}.
\end{proof}

\subsection{Mixed families and the ordinary panel calculation}\label{apj:mixed}

\sectionopening{In this subsection, we compute the change of panel coordinates for families of chambers used in Section~\ref{apj:lines}.}

We supply the changes of variables used in Sections~\ref{apj:transfer} and \ref{apj:lines} for families of chambers. This will separate their existence from the construction of particular systems of sections transforming under them. The use of a Frobenius equation for a change of representatives and of changes after coefficient Frobenius is due to \textit{constantterm} \cite{GLN}. We include a two-step estimate which applies even when $Q=p$.

Use Section~\ref{sec:truncation}, with $e$ now denoting the ramification index and $e(g)$ still denoting the step weight of a block degree $g$. Put
\[
                   c_0=b_M d,\qquad w_0=2c_0,\qquad e>2w_0 .
\]
The last inequality follows from \eqref{eq:radii} in the intended application. For a reduced noetherian $k$-algebra $S$ complete and separated for a radical ideal $J$, use the mixed ring $\Delta(S)$, the uniformizer $\varpi$ and the map $\theta$ in \eqref{eq:wittflat}. Use $t$ as loop variable, independent of any parameter in $S$. A family over $(S,J)$ consists of an initial $h_x\in I_\varpi(S)$, integral panel parameters $\mu_i^x\in\SL_2(\Delta(S))$ and a terminal representative $D_x\in\mathcal G(\Delta(S)[1/\varpi])$, with relative products and closing condition
\begin{equation}\label{apj:family}
 r_j(x)=h_x\prod_{i=1}^j\sigma_{s_i}^{\varpi}(\mu_i^x),\qquad
              \sigma(D_x)r_d(x)=D_x\quad\text{over } S/J .
\end{equation}
The notation over $S/J$ means in the group over $\Delta(S/J)[1/\varpi]$. Use only terminal representatives within the specified bound of a rational representative whenever such a bound is imposed. The bound of $r_j$ is at most $c_0$. A path means the case $J=0$. For $S=k$ its actual chambers are $\sigma(D_x)r_j(x)I_\varpi$, so the closing in \eqref{eq:twistedspace} holds.

Conversely, for a closed list choose $D_x$ lifting the last chamber and lifts by the panel parametrization
\[
       \gamma_d=D_x,\qquad \gamma_{i-1}=\gamma_i\,\sigma_{s_i}^{\varpi}(\mu_i^x)^{-1}\quad(i=d,\ldots,1).
\]
Then $\gamma_0=\sigma(D_x)h_x$, giving exact equality in \eqref{apj:family}.

A path over $S$ has a deformation over $S[[X_1,\ldots,X_d]]$ with ideal $(X_1,\ldots,X_d)$, by keeping $h_x,D_x$ and using
\begin{equation}\label{apj:bend}
                    \mu_i^x L([X_i]),\qquad
                 L(a)=\begin{pmatrix}1&0\\a&1\end{pmatrix}.
\end{equation}
Here brackets denote the multiplicative lift. The closing holds modulo the given ideal. For a family write $(a_i(x),m_i(x))^t$ for the first column of $\mu_i^x$ reduced by the constant term of $\theta$, and $\tau(x)$ for the torus reduction of $h_x$. In particular the $m_i$ in \eqref{apj:bend} have the form required after \eqref{api:changerule} at every closed path.

We need a panel formula over ordinary loop rings. Write $I_t(S)$ for the Iwahori as defined for \eqref{eq:matchedI}. We use the same entry conditions even for nonreduced coefficient rings on the loop side.

\begin{lemma}\label{apj:panel}
Let $A,B'\in\SL_2(S)$ have first columns $(a,m)^{\mathsf t},(a',m')^{\mathsf t}$, and $H\in I_t(S)$ have torus $T_H$. Use a letter $s$ with finite root part $\beta$, and put
\[
        \lambda=\beta(T_H),\qquad b=b_s(H),\qquad
        H'=\sigma_s^t(A)^{-1}H\sigma_s^t(B').
\]
Over a reduced ring $H'\in I_t(S)$ if and only if the two unimodular columns satisfy
\begin{equation}\label{apj:rankone}
             \binom{\lambda a'+bm'}{m'}=\ell\binom{a}{m}
                          \quad\text{for some }\ell\in S^\times .
\end{equation}
When they do, $T_{H'}=T_H\beta^\vee(\ell/\lambda)$. The implication from \eqref{apj:rankone}, including the torus formula, works over every $k$-algebra.
\end{lemma}

\begin{proof}
Over algebraically closed fields the equivalence is Section~\ref{sec:galleries}, in particular \eqref{eq:affinepanel}. Necessity over reduced rings follows by applying this at the algebraic closures of all prime residue fields. Indeed the determinant of the two columns in \eqref{apj:rankone} then vanishes, and applying $A^{-1}$ on the left gives the multiplier, which is a unit by unimodularity.

For sufficiency and the torus formula we give a universal calculation. An $I_t$-element is a product in the open cell of negative root factors of parameters in $tS[[t]]$, torus factors with invertible constant and positive root factors with integral parameters. Indeed reduction lies in the open cell, and $t$ is in the Jacobson radical of $S[[t]]$. Take independent variables for all coefficients in this description, inverting the constant coordinates of the torus. Include an independent $\SL_2$ matrix $B'$, a unit $\ell$ and one further scalar. With
\[
              D=\begin{pmatrix}\lambda&b\\0&1\end{pmatrix}
\]
all possible $A$ satisfying \eqref{apj:rankone} are
\[
              D B'\operatorname{diag}(\ell^{-1},\ell/\lambda)
                          \begin{pmatrix}1&z\\0&1\end{pmatrix}
\]
with that scalar $z$, by comparing determinant and first column.

The parameter ring is a domain. For the $\SL_2$ factor, the polynomial $a'd'-b'm'-1$ is primitive linear in $d'$ and irreducible, hence prime. It is therefore enough to verify the required identities over an algebraic closure of the fraction field. They are identities of coefficients of Laurent series, including vanishing of the forbidden entries in the Iwahori condition. The torus coordinates can be checked on the diagonal by Lemma~\ref{lem:faithful}.

There $m'$ and hence $m$ are nonzero. Up to right multiplication by an upper unipotent each rank-one matrix in the group is
\[
              X_s(a/m)n_s\beta^\vee(m)
\]
or its primed version, using the convention with first column $(0,1)^{\mathsf t}$ for the rank-one Weyl matrix. A simultaneous sign change of both representatives cancels in the quotient. The element
\[
                    X_s(a/m)^{-1} H X_s(a'/m')
\]
has $b_s=0$ by \eqref{eq:affinepanel} and \eqref{apj:rankone}, and torus $T_H$. Conjugating by $n_s$ gives an Iwahori element with torus $s_\beta(T_H)$, where $s_\beta$ is the finite reflection. Indeed conjugation carries the weight blocks to the reflected blocks and the scalar diagonal reductions to the corresponding scalar reductions. The powers of $t$ cancel within each diagonal block. Therefore
\[
          T_{H'}=s_\beta(T_H)\beta^\vee(m'/m)
                     =T_H\beta^\vee(\ell/\lambda).
\]
The universal assertion specializes as claimed.
\end{proof}

We can use this lemma for $A,B'\in\SL_2(S[[t]])$ by using the first columns at $t=0$. Indeed each matrix differs from its constant matrix on the right by one congruent to the identity modulo $t$. Its rank-one image lies in $I_t$ with torus one. For an extra letter the possible constant term after division of the lower left entry by $t$ lies in the positive highest-root subgroup, and ordinary letters give identity on reduction.

We also record how to choose matches of bound zero. For a mixed integral Iwahori matrix use its image modulo $t^e$ by $\theta$, write it in the open cell and lift each parameter by the polynomial of degree $<e$. This gives an ordinary Iwahori lift with the same truncation. For $\mu\in\SL_2(\Delta(S))$ lift its truncated entries similarly and multiply the second column by the inverse determinant.

That determinant is one modulo $t^e$. For the deformations \eqref{apj:bend} take the chosen lift of the undeformed matrix times $L(X_i)$. The rank-one images match with bound $b_M$ by the cleared polynomials in Section~\ref{sec:balls}. These rules for lifts respect every congruence on the coefficients in $S$, since inversion of a unit and the open cell parameters commute with reduction.

For an integral Iwahori pair of bound zero the torus reductions agree. More generally, for any match $(g,H)$ of bound $<e$ with $H\in I_t$, the mixed torus of $\sigma g$ equals $T_H^Q$, by \eqref{eq:matchedI} and comparison of the degree-zero diagonal coefficients after clearing. Here the power on the torus amounts to applying coefficient Frobenius.

\subsection{Solving the Frobenius equation for a change of representatives}\label{apj:solve}

\sectionopening{In this subsection, we solve the Frobenius equation for a change of coordinates relating a family of Section~\ref{apj:mixed} to a deformation of its closed fibre.}

In this subsection take $S$ complete local as above, $J=\mathfrak n$ its maximal ideal and $S/\mathfrak n=k$. A bar means passage to $k$. On the mixed group use the term \emph{torus value} for an element of $I_\varpi(S)$ to mean the torus after reduction by the constant term of $\theta$. This is available since reduction modulo $\varpi$ factors further to that map. We keep the divisibility by $\varpi$ in the definition of $I_\varpi(S)$.

\begin{theorem}\label{apj:fixed}
Let $x$ be a family over $(S,\mathfrak n)$ and $z$ a path over $k$. Suppose $\delta\in\Gamma$ takes the ordered chambers of $\bar x$ to those of $z$. Then there are $Y_1,\ldots,Y_d\in\mathfrak n$ and $\kappa\in\mathcal G(\Delta(S)[1/\varpi])$ with the following properties. Write $y$ for the deformation \eqref{apj:bend} of $z$ evaluated at $Y$, so $D_y=D_z$ and $h_y=h_z$ are constant. We have
\begin{equation}\label{apj:change}
 \begin{aligned}
             \sigma(\kappa)r_d(y)&=r_d(x)\kappa,\qquad
                              D_z=\delta\bar D_x\bar\kappa,\\
       i_j&=r_j(x)^{-1}\sigma(\kappa)r_j(y),\qquad
                         \sigma(i_j)\in I_\varpi(S)\quad (0\le j\le d).
 \end{aligned}
\end{equation}
Moreover the torus values $t_j$ of $\sigma(i_j)$ satisfy \eqref{api:changerule} with $x,y$ the unprimed and primed data and $u_i=v_i^Q$ for units $v_i\in S^\times$. The upper entries satisfy
\begin{equation}\label{apj:upper}
                a_i(y)^Q+b'_i m_i(y)^Q=u_i a_i(x)^Q
                       \qquad (b'_i\in S).
\end{equation}
The pair $(Y,\kappa)$ with \eqref{apj:change} is unique for this $\delta$.
\end{theorem}

\begin{proof}
Set $\kappa_0=(\delta\bar D_x)^{-1} D_z$. It is in $I_\varpi(k)$ by the terminal chambers. Since $\sigma\delta=\delta$, equality of the successive chambers gives
\[
       \bar r_j(x)^{-1}\sigma(\kappa_0)r_j(z)\in I_\varpi(k),
                 \qquad \bar r_d(x)^{-1}\sigma(\kappa_0)r_d(z)=\kappa_0.
\]
The last equality uses exact closing on the residue. We solve for $K=\sigma(\kappa)$, iterating in the closed set of admissible matrices
\[
       \{K\in\mathcal G(\Delta(S)):\ \bar K=\sigma(\kappa_0),\ \text{constant term of }\theta(K)\text{ in the Borel}\}.
\]
This suffices for a bound-zero lift $K^\flat\in I_t(S)$ by the open cell prescription above, and the set contains the constant lift.

For such a $K$ choose $Y_i=Y_i(K)$ in order so that, writing $y=z(Y)$,
\begin{equation}\label{apj:aligned}
           B_j(K)=r_j(x)^{-1}K r_j(y),\qquad
                      \sigma(B_j(K))\in I_\varpi(S).
\end{equation}
Use the chosen ordinary matches of both lists of factors and of $K$. By \eqref{eq:matchedI} this is the Iwahori condition on the corresponding ordinary products $B_j^\flat$, since the comparison bound is $w_0<e$. It holds initially for $j=0$ by the choices of the lifts. On reduction to $k$ it holds at every step with all $Y_i=0$, by the displayed chamber equalities.

Assume $B_{i-1}^\flat$ has been obtained. Let $D$ be its two by two upper triangular action as in Lemma~\ref{apj:panel}. Denote the constant terms in $t$ of the matched ordinary parameters at step $i$ for $x,z$ by $A,B'$ respectively. To solve \eqref{apj:rankone} the line of $(1,Y_i)^{\mathsf t}$ must be the line of
\[
                       (D B')^{-1} A\binom{1}{0}.
\]
By the residual comparison this vector is $(\epsilon_1,\epsilon_2)^{\mathsf t}$ with $\epsilon_1\in S^\times$, $\epsilon_2\in\mathfrak n$, so $Y_i=\epsilon_2/\epsilon_1$ is the unique solution. The lemma supplies the new ordinary Iwahori element and the torus multiplier $v_i=\ell/\lambda$ there.

Precision property: for an ideal $I\subseteq\mathfrak n$, if two admissible matrices $K,\widetilde K$ satisfy
\begin{equation}\label{apj:depth}
               \theta(K-\widetilde K)\in(t^{e-w_0})
                    \quad\text{over } S/I ,
\end{equation}
then $Y(K)\equiv Y(\widetilde K)\bmod I$. In fact their ordinary lifts differ by entries in $(t^{e-w_0})$ over that quotient. If the first $i-1$ bends agree modulo $I$, the two ordinary relative products at $i-1$ agree there to depth at least
\[
           e-w_0-2b_M(i-1)\ \ge\ e-2w_0+2b_M\ \ge\ 2 .
\]
This follows by multiplying the difference of the lifts by the two initial segments. The matrix $D$ depends only on the reduction modulo $t^2$ by \eqref{eq:affinepanel}, so the unit-pivot formula gives agreement of the next bend. In particular this argument over $S/I$ requires no converse to Frobenius on that quotient.

Define
\[
                          \mathcal T(K)=\sigma(B_d(K)).
\]
By \eqref{apj:aligned} and $\bar Y=0$, $\mathcal T(K)$ lies in the mixed Iwahori with residue $\sigma(\kappa_0)$, so $\mathcal T$ preserves the set of admissible matrices. For an ideal $I\subseteq\mathfrak n$ put
\[
          \mathcal D(I)=\ker\big(\Delta(S)\longrightarrow\Delta(S/I)\big).
\]
Thus $x\in\mathcal D(I)$ $\iff$ every digit of each power-basis component of $x$ lies in $I$; for matrices this is imposed entrywise. We claim
\begin{equation}\label{apj:contract}
 \begin{aligned}
 K-\widetilde K\in\mathcal D(I)\quad\Longrightarrow\quad
    \mathcal T(K)-\mathcal T(\widetilde K)&\in\mathcal D(I),\\
    \mathcal T^2(K)-\mathcal T^2(\widetilde K)&\in\mathcal D(I^{[Q]}).
 \end{aligned}
\end{equation}

Write $Z=\mathcal T(K)-\mathcal T(\widetilde K)$. By \eqref{apj:depth} the bends agree modulo $I$, so
\[
                   C=\varpi^{w_0}(B_d(K)-B_d(\widetilde K))
                               \in\mathcal D(I),\qquad
                   \varpi^{w_0}Z=\sigma C .
\]
Indeed clearing each initial segment at $c_0$ gives integral polynomial products of the initial factor and the panel entries, including the multiplicative lifts of the bends. We use the following general digit rule. Put $C'=(p/\varpi^{w_0})C\in\mathcal D(I)$. Then $pZ=\sigma C'$. By \eqref{eq:wittshift} and injectivity of the $p$-power on $S$, in each of the $e$ components digit $j$ of $Z$ is digit $j+1$ of $C'$ raised to $Q/p$. Thus
\[
                             Z\in\mathcal D(I^{[Q/p]}).
\]
This proves the first assertion and by itself suffices for a strict increase if $Q>p$.

To prove the second assertion put $I'=I^{[Q]}$. Over $\Delta(S/I')$ we have $\varpi^{w_0}Z=0$, so also $pZ=0$. In particular each Witt component of $Z$ in the power basis is killed by $p$ there. Thus all components of indices $i<e-w_0$ vanish there. Indeed multiplication by $\varpi^{w_0}$ shifts those components to distinct basis positions and kills the rest, since the coefficients of the relation for $\varpi^e$ are divisible by $p$. Splitting off the higher components gives
\begin{equation}\label{apj:high}
                      Z=\varpi^{e-w_0}Z_1+Z_2,\qquad
            Z_1\in\mathcal D(I),\quad Z_2\in\mathcal D(I').
\end{equation}
This argument uses the free power basis over $W(S/I')$; no uniformizer has been cancelled over that ring.

Now \eqref{apj:depth} applies to the new iterates modulo $I'$ by \eqref{apj:high}. The new bends agree modulo $I'$. In the new difference of the products $B_d$ first vary just the central matrix $K$ between the new iterates, keeping the bends of the first one. The contribution of $\varpi^{e-w_0}Z_1$ is integral in $\mathcal D(I)$ before $\sigma$, since both initial segments together contribute at most $w_0$ and $e\ge2w_0$.

Its image under $\sigma$ lies in $\mathcal D(I')$. The other contributions, from $Z_2$ and from changing the bends, are in $\mathcal D(I')$ after clearing at $w_0$. Their sum after applying $\sigma$ to the uncleared terms is integral, being the difference of integral values of $\mathcal T$ less the contribution just treated. The general digit rule with $I'$ in place of $I$ thus puts this sum in $\mathcal D(I')$. This proves \eqref{apj:contract}.

The set of admissible matrices is complete and separated for congruence by $\mathcal D(\mathfrak n^a)$. Indeed use completeness of $S$ on all digits, the polynomial laws for finite digit initial segments and the closed equations in determinant-one matrices, including those for the Borel on the constant term. Starting at the constant lift, successive iterates agree at least modulo $\mathcal D(\mathfrak n)$, and each two further iterations increase the exponent by a factor at least $Q$.

By \eqref{apj:contract} the iterates converge to a fixed point $K$, unique by the same estimate; $K$ lies in the mixed Iwahori, being a value of $\mathcal T$.

Use the bends of the fixed point and put $\kappa=B_d(K)$. Then $K=\sigma\kappa$, $\bar\kappa=\kappa_0$ and \eqref{apj:aligned} proves \eqref{apj:change}. Conversely any solution of \eqref{apj:change} has $\sigma\kappa$ in the mixed Iwahori from $i_d=\kappa$, and reduces as required. By \eqref{eq:matchedI} the ordinary alignments must hold, so their unique bends have been used and this is a fixed point.

Finally $t_j$ is the $Q$-th power of the ordinary torus of $B_j^\flat$ by the matching calculation. Taking $Q$-th powers in Lemma~\ref{apj:panel}, with $\ell=\lambda v_i$, gives
\[
    t_i=t_{i-1}\beta_i^\vee(v_i^Q),\qquad
              m_i(y)^Q=\beta_i(t_{i-1})v_i^Q m_i(x)^Q
\]
and \eqref{apj:upper} with $b'_i=(b/\lambda)^Q$. At the two ends, $i_0=h_x^{-1}K h_y$ and $K=\sigma(i_d)$, giving $t_0=(\tau(x)^{-1}t_d\tau(y))^Q$.
\end{proof}

\begin{remark}\label{rem:bendunique}
The uniqueness here is for prescribed $\delta$, terminal representative of $z$ and prescribed deformation \eqref{apj:bend}. Changing the lift of the terminal chamber may change the bends. Also \eqref{apj:change} requires agreement of the representatives only on the marked reduction. The fixed point does not assert $D_z=\delta D_x\kappa$ over $S$.
\end{remark}

\begin{example}\label{apj:loss}
When $Q=p$ a one-step increase for the full matrix can fail, even with arbitrarily large $e$. Take $\SL_2$ and the extra affine letter. Use its panel family from Section~\ref{apj:lines} with $c\in k\setminus\F_p$, all other steps stays and $o=1$. Thus in the standard representation
\[
                r_d=1+(m/\varpi)E_{12},\qquad
                       m=\pm([c]-[c]^p)
\]
with the sign from the linked parameter and $m$ a unit. Over $S=k[[x]]$ take the constant family and the same closed path with $\delta=1$. Compare the two matrices
\[
             K=1+\varpi V E_{21},\qquad \widetilde K=1,\qquad
                        V=(0,x,0,\ldots)\in W(S).
\]
Both have residue $1$ and $\theta$-image $1$, so all bends vanish for both by the ordinary first-column procedure. By conjugation and $\sigma V=p[x]$, the upper right entry of $\mathcal T(K)-\mathcal T(\widetilde K)$ is
\[
                         -\sigma(m)^2 (p/\varpi)[x].
\]
Its $\theta$-image has coefficient of $t^{e-1}$ a nonzero scalar times $x$, since $p/\varpi^e$ is a unit. The two matrices agree modulo $\mathcal D((x))$ but their images under $\mathcal T$ do not agree modulo $\mathcal D((x^2))$. This example concerns the comparison only. Its use of a rank-one group has no bearing on the rank hypothesis of Lemma~\ref{api:opposite}.
\end{example}

\subsection{From transforming sections to the ambient model}\label{apj:consequence}

\sectionopening{In this subsection, we show how the transformation laws for sections imply the hypotheses of Theorem~\ref{apj:main} for the gallery construction of Section~\ref{api:equations}.}

Use the hypotheses on the galleries of Section~\ref{api:balls}, with $d\ge2$, every letter occurring, no isolated vertices in the finite diagram, and the sizes in Lemma~\ref{api:num}. We give an implication in which the required systems are specified on families \eqref{apj:family}. For this implication it suffices to use terminal representatives $D_x$ such that $g^{-1}D_x$ has bound at most $b_M R$ for some rational representative $g\in\mathcal G(F)$.

Indeed for paths over $k$ Lemma~\ref{lem:rationalcentre} gives this with $b_M(n_0(d)+d)$ by including the tail. For tower families with length of the initial segment $i\le 3a$ we will use $b_M(i+d)$. Standard deformations leave the terminal representative unchanged.

For a step weight $\eta\in\Z^d$ consider rules $f$ giving an element $f(x)\in S$ for each such family, under the following two conditions.
\begin{enumerate}[label=(\alph*)]
\item Values commute with base change of the data by $k$-algebra homomorphisms $S\to S'$ sending $J$ into the new ideal $J'$.
\item Over the complete local bases of Theorem~\ref{apj:fixed} require, in the comparisons \eqref{apj:change} with the indicated torus multipliers,
\begin{equation}\label{apj:cov}
                         f(y)^Q=\left(\prod_{i=1}^d u_i^{\eta_i}\right) f(x)^Q .
\end{equation}
\end{enumerate}
Since (b) involves only the comparisons of that theorem, one can use it even for rules defined only on the paths, their indicated deformations, their base changes to the complete local rings used below and the corresponding pairs of families.

\begin{theorem}\label{apj:rules}
Suppose that at each cut $j$ we have a finite block $C_j$ of rules of the same weight $E(e_j)$ as in \eqref{api:weight}. Suppose further that the following conditions hold.
\begin{enumerate}[label=(\roman*)]
\item Each block has some nonzero coordinate on every path over $k$. If at two such paths the vectors are proportional separately in each block, a single element of $\Gamma$ takes one entire ordered list of chambers to the other.
\item At every path $z$ over $k$ take the vectors $C_j(z(X))$ on the deformation \eqref{apj:bend}. If $\xi\in k^d$ has
\[
                \sum_{i=1}^d \xi_i [X_i] C_j(z(X))
                         \ \in\ k\,C_j(z)
                               \qquad\text{for each }j,
\]
then $\xi=0$. Here $[X_i]$ extracts that monomial coefficient.
\item For each step $l$ there are equally indexed sublists $A_{l\lambda},B_{l\lambda}$ from $C_{l-1},C_l$ as in Section~\ref{api:equations}, each nonvanishing as a vector on every path over $k$, satisfying \eqref{api:matched} on the deformations at stays.
\end{enumerate}
Then the original blocks together with \eqref{api:added} satisfy Theorem~\ref{apj:main}, with the required tower maps after one common Frobenius relabelling. The conclusion of Corollary~\ref{apj:use} follows, and Proposition~\ref{apj:oneopen} holds for the resulting model.
\end{theorem}

One may concatenate several finite lists of the \emph{same} weight at each cut, including the adjacent sublists. A unit entry persists, and any scalar proportionality for the concatenation gives proportionality on every constituent. The same applies to (ii). This permits keeping just one projective block per cut before \eqref{api:added}.

\begin{proof}
For each family set $D_i=m_i^{Q-1}\beta_i(\tau)$ as in Section~\ref{api:weights}. Here the subscript $i$ denotes a scalar, distinct from the terminal representative $D_x$. These are rules of weights $-M_{i\bullet}$ by Theorem~\ref{apj:fixed} and \eqref{api:changerule}. Products with addition of weights and sums of the same weight satisfy (a),(b), the latter by additivity of $Q$-th powers.

Consequently all entries of \eqref{api:added} are rules of one weight. Keep the original $C_j$ with this additional block. In the notation of Section~\ref{apj:setup} the degree group now has $d+2$ independent generators. Its last added generator has step weight $m E(h)$ with $m,h$ from \eqref{api:added}. The diagonal ray for Theorem~\ref{apj:main} uses all $d+2$ blocks.

Let $\mathcal Z$ be the set of paths $z$ over $k$, and let $T_z$ send each coordinate variable to its rule evaluated on $z(X)$. Each block has a unit since specialization to the origin agrees by (a) with the value on the path, and \eqref{api:added} includes $T_{0,\nu}$. The tangent-space condition (i) of Section~\ref{apj:setup} follows from (ii) on the original blocks: by the quotient rule, $\xi\in k^d$ annihilates the differentials of all ratios in block $j$ if and only if $\sum_i\xi_i[X_i]C_j(z(X))\in k\,C_j(z)$. Also the minors \eqref{api:matched} and the required orders of the $D_i$ hold in the full series rings.

For equivalent ordered lists take $S=k$ in Theorem~\ref{apj:fixed}; then $Y=0$, and (b) with injectivity of Frobenius gives proportional values in each block. Conversely equal projections imply equivalence by (i). Thus the projected points distinguish exactly the required orbits.

For the parameter schemes take the reduced projective towers $D_u(w)$ at rational centres. Choose the finitely many centre representatives and initial segments of length at most $a$ for the covering assertion, and also use each of the prescribed towers up to $3a$ for the compatibility assertion. For length of the initial segment $i$, a lift chart on the reduction has the matrices $m_l$ of \eqref{eq:integraltail}. On such an affine $\Spc D$ set
\[
        D_x=Z_d,\qquad h_x=(\sigma Z_d)^{-1} Z_0,\qquad
                         \mu_l^x=\sigma\widetilde m_{i+l}
                           \quad(1\le l\le d)
\]
using precisely the lifts there. This is a path over $D$ with $\sigma(D_x)r_j(x)=Z_j$. The tower equation gives the ordinary Iwahori condition on this reduced affine by the closed-point equations of Section~\ref{sec:galleries}. The comparison bound $b_M(2i+d)<e$ puts $h_x$ in $I_\varpi(D)$ by \eqref{eq:integraltail}, and $D_x$ has the required bound from the centre.

On the deformed path over $D[[X_1,\ldots,X_d]]$, (a) gives series specializing to the prescribed ones at every closed point. In particular the constant terms are regular, and give a morphism into the product of blocks since no block vanishes at any closed point. The morphisms agree on overlaps by the equivalence of the lists at closed points, reducedness and separatedness.

At a closed parameter the actual chambers $Z_j I_\varpi$ in this construction are $\sigma$ of the ones given by the direct comparison of Proposition~\ref{prop:balltransfer}. This is the extra $\sigma$ in \eqref{eq:integraltail}, and the rational centre is fixed. Accordingly index the new projected support by assigning to a list $C$ the projected point for $\sigma C$.

This is one bijective change on all lists, commuting with $\Gamma$, preserving positions and moves and fixing rational chambers. It preserves each radius condition and the closing equation. In particular the small towers still cover all projected points by Lemma~\ref{lem:rationalcentre}. On this indexing the tower maps are exactly those required in \eqref{api:compat} after projection.

Equivalently, to retain the original indexing one can use on the $Z_{\rm gal}$ side of the common tower argument the tower maps precomposed with $\mathfrak F$. No inverse to $\mathfrak F$ on a parameter ring is used. Thus we have (iii) of Section~\ref{apj:setup}, and connectedness as required after Lemma~\ref{apj:law}.

For any closed parameter in $\Spc D$ enlarge the ideal of the deformation to the maximal ideal in
\[
                     S=\widehat{D_{\mathfrak a}}[[X_1,\ldots,X_d]] .
\]
This is a complete local ring with residue $k$, reduced by the Frobenius argument before \eqref{api:actualplanes} and the power series construction. Indeed a series ring over a reduced ring embeds coefficientwise into the product over its prime quotients. It is noetherian, for it is the completion of the local ring of the corresponding product with affine $d$-space, using the quotients by total powers of the maximal ideal.

The same construction includes single paths by taking $D=k$. By (a) the values over $S$ are the images of the chart series. For a path $z$ giving the same projected point, use (i) and Theorem~\ref{apj:fixed} to obtain $Y,u$. On the deformed target, (a) identifies the values with the series $T_z$ evaluated at $Y$. Therefore (b) gives \eqref{apj:comp} exactly, in particular in both directions between individual indices. This verifies the comparison conditions of Lemma~\ref{apj:law}.

For the additional comparisons of Section~\ref{apj:lines} use the stated path over $k[c]$ directly, with entry parameter $[c]-[c]^Q$ and no additional coefficient Frobenius. Its terminal representative is within bound $b_M$ of $o$. At $c_0\in\F_Q$ its path is the stationary path with representative $oL([c_0])$, writing the panel embedding implicitly.

The two reciprocal paths represent the same lists by the first-column computation there. Thus we can apply the same comparison over the two complete local bases of that section. In both cases $\tau(x)=\tau(y)=1$. The transformation law of $D_i$ proves the power equations \eqref{apj:station}, \eqref{apj:other}. For the reciprocal comparison every $i\ne j$ has $a_i=1$ and $m_i=0$ at both origins, so \eqref{apj:upper} gives $u_i(0)=1$. Finiteness of the stationaries up to projection follows from finiteness of the centre classes.

The numerical hypothesis of Theorem~\ref{apj:ord} follows from Lemma~\ref{api:num}. Applied to the \emph{enlarged} system, that theorem gives (ii) and (iv) of Section~\ref{apj:setup}. Theorem~\ref{apj:main} then gives the model with the full set of series, and with the indexing above the hypotheses of Corollary~\ref{apj:use} hold.
\end{proof}

The construction and verification of the blocks $C_j$ are in Sections~\ref{sec:gcut}--\ref{sec:gtests}. In particular the conditions on first derivatives concern ordinary coefficients of degree one. Replacing every coordinate by its $p$-th power would preserve point separation over $k$ and make all these first derivatives vanish. Also the use of reduced complete bases in the proof gives no comparison of values on an arbitrary intersection of nonreduced charts by checking its closed points.

\subsection{Homogeneous coordinates on the thickenings}\label{apj:hom}

\sectionopening{In this subsection, we prove the lifting property of the homogeneous coordinate ring on the thickenings of $Z$ needed in Section~\ref{apj:whole}.}

We use Theorem~\ref{apj:main} throughout this subsection. Put $\mathfrak b\subset A'$ equal to the ideal generated by all coordinate products $s$, and use its inverse image or extension as indicated. Let $I\subseteq N$ be the homogeneous ideal with
\[
      I_g=\{a\in N_g:\ \widetilde T_z(a)(0)=0\ \text{for every }z\}.
\]

On $X$ it defines the reduced support $Z$. Indeed on a chart $s\ne0$ any function vanishing there can be written $a/s^n$ in degree zero, and $sa$ then vanishes at every selected point including those off the chart. The converse is immediate. On the chart, $I N[1/s]$ is generated by its degree-zero part by the Laurent description, so the same chart construction for $I^n$ gives the ordinary $n$-th power of the ideal sheaf. Define the homogeneous ideals
\[
      (K_n)_g=\{a\in N_g:\ \nu_z(\widetilde T_z(a))\ge n
                       \ \text{for every }z\},\qquad n\ge1 .
\]
We have $I^n\subseteq K_n\subseteq I$.

\begin{proposition}\label{apj:ringfull}
The following assertions hold.
\begin{enumerate}[label=(\roman*)]
\item For $g\ge0$ coordinatewise, $N_g=H^0(X,L_g)$. For all $g$ and all coefficient spaces $V$,
\[
                         \mathcal H_Z(L_g,V)=F_g\otimes_k V .
\]
This second assertion concerns ordinary coefficients with trivial sheets.
\item There is an integer $c\ge1$ such that for all $n\ge1$ and $0\le j\le n$ we have
\begin{equation}\label{apj:polyclear}
                  \mathfrak b^{c(2n-j-1)} I^j\subseteq A'+I^n
                        \qquad\text{as submodules of }N .
\end{equation}
\item For a homogeneous ideal $H\subseteq N$ containing $I^n$ let $H_A$ be its inverse image in $A$. On inverting any coordinate product $s$,
\begin{equation}\label{apj:conelift}
                           (A/H_A)[1/s]\simeq (N/H)[1/s]
\end{equation}
in all degrees. For every $k$-algebra $B$, any homomorphism $A\to B$ killing $H_A$ and taking the coordinate products to generators of the unit ideal extends uniquely through $N$ subject to killing $H$. This applies in particular to $K_n$. The assertion allows nilpotents in $B$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), any global section $v$ of $L_g$ gives a homogeneous element of $L$ by multiplying its rational function on a chart $s\ne0$ by $s^{[g]}$. For $g\ge0$ let $a_1,\ldots,a_b$ be the monomials $s^{[g]}$ of degree $g$ as the chosen coordinates vary. They have no common zero, so the map
\[
                         X\longrightarrow\mathbf P^b,\qquad
                        [v:a_1:\cdots:a_b]
\]
is defined everywhere. Its image is closed by projectivity and omits $[1:0:\cdots:0]$. A homogeneous equation of the image nonvanishing at that point thus has a nonzero pure power of its first variable. Scale the coefficient to one and evaluate at the generic point to get a monic relation for $v$ over $A'$. This gives $v\in N_g$. The opposite inclusion was proved in Section~\ref{apj:normal}.

Let $H_n=H^0(V(I^n),L_g)$. As in the proof of Theorem~\ref{api:remove}, $\mathcal H_Z(L_g,V)=\Hom_k(\varinjlim H_n^\vee,V)$. For $V=k$ this is $F_g$ by Theorem~\ref{apj:main}, finite dimensional; hence so is $\varinjlim H_n^\vee$, which gives the tensor formula, compatibly with coefficient products (evaluate on pure tensors).

For (ii) it is enough to start with the closed immersion of $V(I^2)$ into $P$. On every chart $s\ne0$ this gives surjectivity from $(A'[1/s])_0$ onto $((N/I^2)[1/s])_0$. By multiplying by the Laurent units $s^{[g]}$ this holds in all degrees. Thus the finite $A'$-module $N/(A'+I^2)$ vanishes after each such localization. Clearing powers on finitely many generators gives $s^{a_s}\big(N/(A'+I^2)\big)=0$ for each coordinate product $s$ and some $a_s\ge0$. A sufficiently long product of coordinate products contains one of these powers, so for a fixed $c\ge1$ we have
\[
               \mathfrak b^c N\subseteq A'+I^2,\qquad
                \mathfrak b^c I\subseteq(A'\cap I)+I^2 .
\]
The second follows by intersecting with $I$. Induct on $2n-j-1$ in \eqref{apj:polyclear}. For $j=n$ it is immediate. For $j=0<n$ use one factor $\mathfrak b^c$ to reach $A'+I$ and apply the assertion for $(n,1)$. For $1\le j<n$ use
\[
               \mathfrak b^c I^j\subseteq(A'\cap I)I^{j-1}+I^{j+1}.
\]
For the first summand apply the assertion for $(n-1,j-1)$ and use $(A'\cap I)(A'+I^{n-1})\subseteq A'+I^n$. For the second use $(n,j+1)$. This proves the induction.

Finally \eqref{apj:conelift} is injective by definition and exactness of localization. Surjectivity follows by clearing with $s^{c(2n-1)}$ in (ii). Localize $B$ at the image of each coordinate product. The extensions supplied by the isomorphism agree after inverting any two coordinate products, by uniqueness. They therefore give a unique map on $B$ by gluing on its affine spectrum, proving (iii).
\end{proof}

\subsection{Evaluation on a whole family}\label{apj:whole}

\sectionopening{In this subsection, we extend evaluation on a family of Theorem~\ref{apj:rules} uniquely to $N$ and prove its compatibility with change of base.}

We apply the lifting property without imposing a uniform bound on orders of vanishing on the parameter schemes.

\begin{corollary}\label{apj:eval}
In Theorem~\ref{apj:rules}, let $x$ be a family over $(S,J)$ for which $S/J$ is of finite type over $k$. Assume the prescribed rules are defined on this family and its base changes used below. Then evaluation of the blocks has a unique extension
\[
             \psi_x:N\longrightarrow S,\qquad \psi_x(I)\subseteq J .
\]
It is compatible with base changes between such families. Suppose $x,x'$ are two such families and their evaluations on $A$ are compared over a common $k$-algebra $B$ by a character $\chi:G\to B^\times$ on degrees. Use maps $S,S'\to B$ sending the respective marking ideals into a common ideal $J_B$. If $B$ is separated for $J_B$, the extended evaluations on $N$ are compared over $B$ by the same character. This includes nilpotent $J_B$.
\end{corollary}

\begin{proof}
Every maximal ideal $\mathfrak m$ of $S$ contains $J$, since $1-b\in S^\times$ for $b\in J$ by completeness. Thus all residue fields are $k$. Write $\psi:A\to S$ for the given evaluation. The images of the coordinate products generate the unit ideal, and $\psi(I_A)\subseteq J$, where $I_A\subseteq A$ is the inverse image of $I$, since all closed path values of such forms are zero and $S/J$ is reduced of finite type.

To check reducedness of $T=\widehat{S_{\mathfrak m}}$, first present $S$ as a quotient of $k[t_1,\ldots,t_a][[u_1,\ldots,u_b]]$. Map the two lists to lifts of generators of $S/J$ and to generators of $J$, respectively. To lift a remainder in $J^i$ modulo $J^{i+1}$, use monomials of degree $i$ in the latter generators with coefficients polynomial in the former, then pass to the limit.

Grouping monomials by their exponents modulo $p$ and using perfectness of $k$ shows finiteness of Frobenius, also after quotient and localization. Thus the argument before \eqref{api:actualplanes} applies to the local ring $S_{\mathfrak m}$, proving reducedness of $T$.

Use the maximal ideal of $T$ as its marking. At the closed path $z$ obtained by specializing $x$, apply Theorem~\ref{apj:fixed} with $\delta=1$. Conditions (a),(b), the equality $u_i=v_i^Q$ and injectivity of $Q$-th powers in $T$ give for homogeneous $a\in A_g$
\begin{equation}\label{apj:atpoint}
          \psi(a)=\left(\prod_i v_i^{-e(g)_i}\right)T_z(a)(Y)
                                \quad\text{in }T.
\end{equation}
This follows first for coordinates, then for homogeneous polynomials. With $\widetilde T_z$ in place of $T_z$ the right side defines an extension $N\to T$ by multiplication and addition on homogeneous terms. The substitution converges since all $Y_i$ lie in the maximal ideal. Let $H$ be the ideal of $T$ generated by the images of $I$ under this extension.

It is contained in the maximal ideal by the constant terms. From $\mathfrak b^c I\subseteq (A'\cap I)+I^2$ and the invertibility of a coordinate product we obtain
\[
                           H\subseteq JT+H^2.
\]
Nakayama's lemma on $(H+JT)/JT$ gives $H\subseteq JT$.

Consequently $\psi((I^n)_A)\subseteq J^nT$ after mapping to $T$ for every $\mathfrak m$. Contracting to $S_{\mathfrak m}$ by \eqref{aph:sep} and using all maximal ideals gives $\psi((I^n)_A)\subseteq J^n$ in $S$. Apply Proposition~\ref{apj:ringfull}(iii) to $S/J^n$ with $H=I^n$ for each $n$. Uniqueness gives compatibility on reduction, so the limit defines $\psi_x$, with the asserted marking property by $n=1$. A second extension with that property would agree modulo each $J^n$, hence be identical.

Compatibility with base change follows by uniqueness. For the last assertion rescale one extended evaluation in $B$ by the given character on homogeneous terms. This gives a ring map, and both maps send $I$ into $J_B$ by homogeneity. They agree modulo each $J_B^n$ by the uniqueness assertion of Proposition~\ref{apj:ringfull}(iii), proving agreement in $B$ by separatedness.
\end{proof}

In particular the conclusion applies when $S$ is the completion of a reduced finite type $k$-algebra $D$ along a radical ideal and $J$ is the extended ideal. Indeed the argument by Frobenius before \eqref{api:actualplanes} works also for this completion, so $S$ is reduced. At each maximal ideal of $S$ the further local completion equals the maximal ideal completion of $D$ at the corresponding point.

Indeed the extended maximal ideal is the maximal ideal of $S$ there since the first ideal of completion is contained in it. Modulo any fixed power of that maximal ideal the original ideal is nilpotent, so completion for the original ideal leaves this quotient unchanged, by the completed quotient calculation in Lemma~\ref{api:test}. This gives the claim and reducedness again.

In the corollary one must establish the comparison of the \emph{given} coordinates in $B$ before lifting. A comparison only after reduction of $B$ does not give its hypothesis.

\begin{proposition}\label{apj:finitecomp}
For the same model and $(S,J)$ as in Corollary~\ref{apj:eval}, let $\psi:A\to S$ be any evaluation for which the images of the coordinate products generate the unit ideal and $\psi(I_A)\subseteq J$. At each maximal completion $(T,\mathfrak n)$ suppose that for arbitrarily large $L$ there are an index $z$, a tuple $Y\in\mathfrak n^d$ and units $v_i\in T^\times$ such that on each coordinate $a$ of degree $g$
\begin{equation}\label{apj:finiteprecision}
      T_z(a)(Y)^Q \equiv
         \left(\prod_i v_i^{Q e(g)_i}\right)\psi(a)^Q
                                      \pmod{\mathfrak n^L}.
\end{equation}
The choices are common to all coordinates at that precision. Then $\psi$ has the same unique extension taking $I$ into $J$, even without compatibility of the choices at different precisions.
\end{proposition}

\begin{proof}
Frobenius on $T$ is finite, also by direct expansion in generators of $\mathfrak n$ with coefficients in $k$. Let $h'$ be the number of those generators. Apply \eqref{api:AR} to the injection $T\to F^f_* T$, $b\mapsto b^Q$. For some $a_0\ge0$, the intersection of its image with $\mathfrak n^{q+a_0} F^f_* T$ lies in $\mathfrak n^q$ times the image for every $q\ge1$. Also
\[
              \mathfrak n^{Q(q+a_0)+h'(Q-1)}
                       \subseteq(\mathfrak n^{q+a_0})^{[Q]},
\]
by dividing each monomial exponent by $Q$ with remainder. Thus for $L\ge Q(q+a_0)+h'(Q-1)$ the unpowered formula \eqref{apj:atpoint} holds modulo $\mathfrak n^q$. This argument uses the injection on $T$ itself.

The right side of \eqref{apj:atpoint} with $\widetilde T_z$ in place of $T_z$ defines a homomorphism $N\to T/\mathfrak n^q$ extending the given coordinates at that order. The substituted series are finite there and $e$ is additive in degrees. The ideal generated by the image of $I$ is in the maximal ideal by constant terms. As in the preceding proof, the containment $\mathfrak b^c I\subseteq(A'\cap I)+I^2$ and Nakayama put that image in $J(T/\mathfrak n^q)$. Hence
\[
                \psi((I^n)_A)\subseteq J^n T+\mathfrak n^q
                                 \quad\text{in } T
\]
for every $q$. The ideal $J^n T$ is closed by \eqref{aph:sep} in the quotient. Contracting at all maximal ideals as before gives $\psi((I^n)_A)\subseteq J^n$. The unique maps modulo $J^n$ of Proposition~\ref{apj:ringfull}(iii) are now compatible, and their limit proves the proposition.
\end{proof}

\phantomsection

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}